\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=24mm,right=24mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage{aliascnt}
\usepackage{microtype}
\usepackage{graphicx,booktabs,longtable,array,tabularx}
\usepackage[section]{placeins}
\usepackage[svgnames,dvipsnames]{xcolor}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing,shapes.geometric,backgrounds}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{xurl}
\definecolor{inkblue}{HTML}{193D55}
\definecolor{warmorange}{HTML}{AD5B27}
\definecolor{quietgray}{HTML}{5A6570}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=warmorange,
 pdftitle={Infinite Overhang},pdfauthor={Eren Ercan},
 pdfsubject={Balanced stacks, martingale transport and the information carried by forces},
 bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true}
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{2.4em}}
\makeatother
\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\titleformat{\section}{\normalfont\large\bfseries\color{inkblue}}{\thesection}{.7em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{7pt plus 1pt}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.6em}{}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 2pt}{5pt plus 1pt}
\titleformat{\subsubsection}[runin]{\normalfont\normalsize\bfseries}{\thesubsubsection}{.6em}{}[.]
\titlespacing*{\subsubsection}{0pt}{8pt plus 2pt minus 1pt}{.7em}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{claim}{theorem}

\aliascntresetthe{claim}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{problem}{theorem}
\newtheorem{problem}[problem]{Problem}
\aliascntresetthe{problem}
\newaliascnt{question}{theorem}
\newtheorem{question}[question]{Question}
\aliascntresetthe{question}
\newaliascnt{construction}{theorem}

\aliascntresetthe{construction}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{claim}{claim}{claims}
\Crefname{claim}{Claim}{Claims}
\crefname{question}{question}{questions}
\Crefname{question}{Question}{Questions}
\crefname{construction}{construction}{constructions}
\Crefname{construction}{Construction}{Constructions}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cN}{\mathcal N}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\providecommand{\Cq}{\mathfrak C_q}
\providecommand{\ph}{\varphi}
\providecommand{\scm}{\sigma_{\mathrm{sc}}}
\providecommand{\Ber}{\operatorname{Ber}}
\providecommand{\one}{\mathbf1}
\providecommand{\ran}{\operatorname{ran}}

\numberwithin{equation}{section}
\numberwithin{figure}{section}

\begin{document}
\title{\textbf{Infinite Overhang}\\[5pt]
\large Balanced Stacks, Martingale Transport\\
and the Information Carried by Forces}
\author{Eren Ercan\\[2pt]
\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{12 December 2026}
\maketitle

\begin{abstract}
Balanced blocks realize martingale transport and carry arbitrary
stochastic processes. We derive the connection from force and torque
balance, beginning with a stack of total mass one and unbounded reach.
A second stack stays inside a unit square: its physical positions
converge to zero, its quadratic energy can be arbitrarily small, and
every noiseless tail determines an arbitrary prescribed finite-alphabet
process. The coordinates can match any prescribed finite orders of
semicircle moments after rescaling. Fixed Gaussian observation noise
leaves the posterior of the prescribed process equivalent to its prior.

When force routes merge, a canonical martingale retains their different
histories. Its squared distance from physical position equals the
accumulated merge energy, with a sharp entropy bound. In every finite
dimension, one four-row geometry with fixed positive masses and contact
sites has the martingale coupling polytope of two finitely supported
marginals as its equilibrium polytope.

For compact boundary laws $\pi=\mathcal L(X,Z)$ in the finite-energy
class, physical realization is equivalent to
\[
 \mathbb E_\pi[Z\mid\mathcal I_\pi]=X,
\]
where $\mathcal I_\pi$ is the local translation invariant in the lifted
coordinate. We characterize approximation with the terminal marginal
fixed in every dimension, and with both marginals fixed in one
dimension. Smooth vector marginals can have no physical coupling,
although every scalar projection of a displayed martingale is physical.
Observation of an unoriented spherical direction permits contraction of
the whole variance, while every countable quantization has value zero.
The quantitative theory includes entropy and depth frontiers, finite
analytic Bellman phases, sharp route capacities and optimal quadrature
complexity.
\end{abstract}

\medskip
\noindent\textit{Origin.}
This began with my cat pushing things off the table. I wanted to
understand the balance just before an object falls, and how far a stack
could extend beyond an edge. I have been working on the questions that
followed for about a year. At first I was just exploring: change the
masses, move a contact, try another arrangement. The mathematical model
assumes that the blocks remain still long enough to write down their
forces. Obtaining this cooperation from the original experimentalist
remains difficult.


\clearpage

\tableofcontents
\clearpage
\section*{Principal results}
\phantomsection\addcontentsline{toc}{section}{Principal results}
\markboth{Principal results}{}

Here $X$ is physical position, $Z$ its martingale lift, $W_o$ the root
load and $C_v$ the load-weighted variance of incoming contacts.
The set $\Pi_M(\mu,\nu)$ consists of couplings satisfying
$\mathbb E[Z\mid X]=X$. Boundary laws are escape-conditioned in the
finite-energy class; $\mathcal I$ is the local translation invariant of
Section~\ref{bd:v:main-theorem-exact-vector-boundary-classification}.

\small
\renewcommand{\arraystretch}{1.05}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.65\textwidth}>{\raggedright\arraybackslash}p{.09\textwidth}@{}}
\toprule
Subject & Conclusion & Proof\\
\midrule\endfirsthead
\toprule Subject & Conclusion & Proof\\\midrule\endhead
\bottomrule\endfoot
Unlimited reach & Unit-length blocks with $m_n=2^{-n}$ have
$R_n=n/4$, mass and material depth moment one, and zero load at infinity.
& \ref{op:geometric_chain}\\[3pt]
Lost route history &
$\mathbb E\|Z_n-X_n\|^2=W_o^{-1}\sum_{1\leq|v|\leq n}C_v$.
For footprints of diameter $L$, the sharp entropy constant is
$L^2/(4\log2)$. & \ref{prob:sharp-information}\\[3pt]
A transport polytope & Fixed masses and contact sites in four rows give
an equilibrium polytope affinely isomorphic to $\Pi_M(\mu,\nu)$ for
finite marginals in $\mathbb R^k$ in convex order. Every linear transport
cost becomes a linear force objective. & \ref{tr:polytope}\\[3pt]
Arbitrary processes & In a unit square, physical positions tend to zero
and every noiseless tail determines any prescribed finite-alphabet
process. Gross split energy can be arbitrarily small. Rescaled
coordinates retain the prescribed polynomial moments.
& \ref{prob:finite-energy-universal}\\[3pt]
Compact process encoding & A compact lifted boundary of Hausdorff
dimension zero determines the whole route. A variant has translation
invariant equal to the prescribed process sigma-algebra.
& \ref{prob:compact-process-code}, \ref{prob:invariant-process-quotient}\\[3pt]
Moment complexity & For $n\geq2$, $r\geq1$, the least total support
size of $n$ disjoint positive quadratures sharing moments through $r$ is
$n(\lceil r/2\rceil+1)-\mathbf1_{\{r\text{ odd}\}}$.
& \ref{prob:r24:thm:common-support}\\[3pt]
Boundary laws & A compact law $\pi$ is physical iff
$\mathbb E[Z\mid\mathcal I_\pi]=X$. One auxiliary horizontal coordinate
suffices and has boundary value zero. Finite martingale laws admit their
target dimension. Every compact martingale coupling with countably
atomic terminal law is physical.
& \ref{bd:classification}, \ref{bd:finite_dimension}, \ref{bd:countable_terminal}\\[3pt]
Optimal contraction & With lifted law $\nu$ fixed,
$X=\mathbb E[Z\mid\mathcal I_\nu]$ uniquely maximizes quadratic
contraction. Its marginal minimizes every convex original-boundary
cost, and a covariance identity measures every competitor's deficit.
& \ref{bd:canonical}\\[3pt]
Fixed terminal marginal & In every dimension, weak and $W_\infty$
closures use $\mathbb E[Z\mid X,\mathcal I_\nu(Z)]=X$. The approximation
keeps $Z$ and replaces $X$ by conditional expectations approaching it
uniformly and increasingly in convex order.
& \ref{cl:one_marginal}\\[3pt]
Fixed scalar marginals & For compact scalar marginals, weak and $W_\infty$ closures coincide and use
$\mathbb E[Z\mid X,\mathcal I_\nu(Z)]=X$. Both marginals are preserved,
and the approximation can keep $Z$ unchanged. & \ref{cl:fixed_marginal}\\[3pt]
A lost optimum & A left-curtain coupling with smooth marginals uniquely maximizes
$\mathbb E[XZ^2]$ and has no physical realization. Physical couplings
with the same marginals approach its value with error at most
$12\delta^2$. & \ref{cl:nonattainment}\\[3pt]
A vector obstruction & Smooth vector marginals can have no physical
coupling, while every nonzero scalar projection of a displayed
martingale has one. & \ref{cl:vector_obstruction}\\[3pt]
Observation & Dominated observations obey a conditional-variance
identity. General observations attain every expected contraction from
zero to the prior variance. Countable quantizations can all have value
zero while their limit permits the whole variance.
& \ref{bd:posterior}, \ref{bd:observation_range}\\[3pt]
Height and material & Relative entropy controls mean reach at the mean
selected depth. Bellman policies admit finite analytic phase partitions
on compact positive parameter intervals.
& \ref{reg:F095}, \ref{reg:F096}\\[3pt]
Affine envelopes & Optimal Euclidean affine envelopes are classified by
centred isotropic sphere measures. The minimum support is $d+1$,
attained precisely by a regular simplex. A family of $m$ centred laws
in a symmetric $d$-body needs enlargement at most $\min(m,d)$, sharply.
& \ref{reg:F093}, \ref{reg:F094}\\[3pt]
Route capacity & An optimal one-root planar width-two compressor uses
$2m+1$ blocks to erase $m$ fair bits, $m\geq1$. A spatial crown retains
its internal forces and its cubic material cost in reach.
& \ref{prob:fair-crown}\\[3pt]
Noisy observations & Fixed Gaussian noise makes the shrinking encoding's
observed tail trivial and leaves the whole-path posterior equivalent to
the prior. Spatial limits remain recoverable whenever the empirical
noise law converges to a known deterministic law.
& \ref{prob:gaussian-universal-posterior}, \ref{prob:empirical-noise-limit}\\[3pt]
Uniform averaging & On nonatomic invariant fibres, every stationary
orbit kernel has essential-norm distance one from invariant averaging.
Strong convergence can be arbitrarily slow.
& \ref{bd:essential_norm}, \ref{bd:slow_averaging}\\
\end{longtable}
\renewcommand{\arraystretch}{1}
\normalsize

\clearpage

\section{Two ways for a stack to be infinite}
\label{op:chapter}

A horizontal block can extend beyond the edge of a table if its centre
of mass remains above the support. A second block changes the condition:
the lower block must now support the combined mass above it. Repeating
this observation gives the harmonic stack, in which $n$ equal unit blocks
can extend by $\frac12\sum_{j=1}^n1/j$. Allowing several blocks in a row
changes the scale of the optimum to order $n^{1/3}$, as established by
Paterson and Zwick and by Paterson, Peres, Thorup, Winkler and Zwick
\cite{overhang,maximum-overhang}.

What changes if the masses decrease as the stack grows? What happens
to a force that keeps passing upward through infinitely many blocks?
The first question has a short answer that can be drawn. The second will
lead to the probability process used throughout the paper.

\subsection{A finite amount of material with unlimited horizontal reach}

Take unit-length blocks indexed from the bottom by $n\geq1$, with
\[
 m_n=2^{-n},\qquad
 c_n=\frac n4-\frac12,\qquad
 R_n=c_n+\frac12=\frac n4.
\]
Place block $n$ on $[R_n-1,R_n]$, and put the table edge at zero. The
mass of the tail starting at $n$ is $2^{1-n}$. Its centre of mass is
\begin{equation}\label{op:tail_barycentre}
 \frac{\sum_{j\geq n}2^{-j}c_j}{\sum_{j\geq n}2^{-j}}
 =\frac{n-1}{4}=R_{n-1},\qquad R_0=0.
\end{equation}
Indeed, a geometric tail beginning at $n$ has mean index $n+1$.
Thus every tail is balanced at the right edge of its supporting
block. The whole stack is balanced at the edge of the table.

\begin{proposition}\label{op:geometric_chain}
This infinite stack has total mass one, finite material depth moment,
finite absolute horizontal material first moment, and unbounded reach.
Its residual load at infinity is zero.
\end{proposition}
\begin{proof}
The total mass is $\sum_{n\geq1}2^{-n}=1$, and
\[
 \sum_{n\geq1}(n-1)2^{-n}=1,\qquad
 \sum_{n\geq1}2^{-n}|c_n|
 \leq\sum_{n\geq1}2^{-n}(n/4+1/2)=1.
\]
Equation~\eqref{op:tail_barycentre} gives equilibrium at every contact.
The right edges $R_n=n/4$ are unbounded, while the load remaining above
row $n$ is $\sum_{j>n}2^{-j}=2^{-n}\to0$.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \path[use as bounding box] (0,-1.65) rectangle (14.0,12.35);
 \fill[inkblue!3] (0,-1.65) rectangle (14.0,12.35);
 \node[anchor=west,font=\Large\bfseries,text=inkblue] at (.55,11.65)
  {One unit of mass. Unbounded reach.};
 \node[anchor=west,font=\small,text=quietgray] at (.55,11.02)
  {Unit-length blocks, with the mass halved at every level.};
 % Front elevations are to scale horizontally; the depth is an oblique view.
 \begin{scope}[shift={(3.2,1.25)},x=2.05cm,y=.52cm]
  \fill[inkblue!17] (-1.3,-.9) rectangle (0,0);
  \fill[inkblue!10] (-1.3,0)--(-1.08,.38)--(.22,.38)--(0,0)--cycle;
  \fill[inkblue!28] (0,0)--(.22,.38)--(.22,-.52)--(0,-.9)--cycle;
  \draw[inkblue,line width=1pt] (-1.3,0)--(0,0)--(0,-.9);
  \foreach \n in {1,...,16}{
   \pgfmathsetmacro{\r}{\n/4}
   \pgfmathsetmacro{\l}{\r-1}
   \pgfmathsetmacro{\b}{\n-1}
   \pgfmathsetmacro{\t}{\n}
   \ifnum\n>7
    \def\blockcolour{warmorange}
   \else
    \def\blockcolour{inkblue}
   \fi
   \filldraw[fill=\blockcolour!12,draw=\blockcolour!75,line width=.55pt]
    (\l,\b) rectangle (\r,\t);
   \filldraw[fill=\blockcolour!7,draw=\blockcolour!70,line width=.45pt]
    (\l,\t)--(\l+.22,\t+.38)--(\r+.22,\t+.38)--(\r,\t)--cycle;
   \filldraw[fill=\blockcolour!27,draw=\blockcolour!75,line width=.45pt]
    (\r,\b)--(\r+.22,\b+.38)--(\r+.22,\t+.38)--(\r,\t)--cycle;
  }
  \foreach \n in {1,4,8,12,16}{
   \pgfmathsetmacro{\r}{\n/4}
   \pgfmathsetmacro{\z}{\n-.5}
   \node[anchor=east,font=\footnotesize,text=inkblue] at (\r-1.12,\z)
    {$m_{\n}=2^{-\n}$};
  }
  \draw[inkblue,dashed] (0,-.9)--(0,-1.6);
  \node[below,font=\small,text=inkblue] at (0,-1.6) {table edge $0$};
  \draw[warmorange,very thick,->] (1.75,9.1)--(1.75,7.12);
  \fill[warmorange] (1.75,7) circle (1.8pt);
  \draw[warmorange,line width=.7pt] (1.75,7)--(2.45,6.25)--(3.0,6.25);
  \node[anchor=west,align=left,font=\small,text=warmorange] at (3.04,6.25)
   {tail $n\geq8$\\mass $2^{-7}$\\mean position $7/4$};
  \draw[inkblue,thick,->] (4.17,16.75)--(4.48,18.0);
  \node[anchor=west,font=\small,text=inkblue] at (3.8,18.25) {$R_n=n/4\longrightarrow\infty$};
 \end{scope}
 \node[anchor=north west,text width=4.5cm,font=\small,align=left,text=inkblue]
  at (.55,9.75) {Each tail balances at the right edge of the block below it.};
 \node[anchor=west,text=inkblue,font=\large] at (.6,-.48)
  {$\displaystyle\sum_{n\geq1}m_n=1$};
 \node[anchor=west,text=inkblue,font=\large] at (4.5,-.48)
  {$\displaystyle\sum_{n\geq1}(n-1)m_n=1$};
 \node[anchor=west,text=inkblue,font=\large] at (10.0,-.48)
  {$\displaystyle W_{>n}=2^{-n}$};
 \node[anchor=west,font=\small,text=quietgray] at (.6,-1.12) {total material};
 \node[anchor=west,font=\small,text=quietgray] at (4.5,-1.12) {material depth moment};
 \node[anchor=west,font=\small,text=quietgray] at (10.0,-1.12) {remaining load};
\end{tikzpicture}
\caption{A finite total mass reaches arbitrarily far. The first sixteen
blocks of the infinite construction are shown; the orange blocks begin
one of its tails. Its total mass is $2^{-7}$ and its barycentre is $7/4$,
so the supporting force acts at the right edge of block seven. The same
calculation applies to every tail. Horizontal lengths and offsets are
shown in proportion; the depth is a perspective aid. Every block has the
same displayed height, while its density halves at each step.}
\label{op:flagship}
\end{figure}

\begin{remark}[At the edge]
Every supporting resultant lies at a contact endpoint, so a small outward
displacement can tip a tail. The cat has identified the difference between
a balanced configuration and a stable experiment. Later constructions
will state positive contact clearance when they require it.
\end{remark}

The finite first moments make every material force and torque sum
absolutely convergent, even though the right edges are unbounded.
\FloatBarrier

\subsection{A bounded region that carries an arbitrary process}

The second construction keeps all horizontal footprints inside a unit
square. Its rows are finite, its masses are positive, and its total
material mass and material depth moment are both one. The root load is
two, of which one unit is absorbed by the material and one unit persists
to infinity.

For a block $v$, write $W_v$ for its upward supporting load, $x_v$ for
the supporting resultant, $m_v$ for its mass and $c_v$ for its centre.
If its forces to blocks above it are $f_e$ at contacts $y_e$, then
\begin{equation}\label{op:balance}
 W_v=m_v+\sum_e f_e,\qquad
 W_vx_v=m_vc_v+\sum_e f_ey_e.
\end{equation}
Divide the first equation by $W_v$. It defines a random route: stop at
$v$ with probability $m_v/W_v$, or follow edge $e$ with probability
$f_e/W_v$. Division of the second equation says that the next contact
or stopping centre has conditional mean $x_v$.

An escaping route can encode any prescribed process on a finite alphabet,
with arbitrary dependence on its past. At row $j$, the contact coordinate
determines the first $j$ symbols. Consequently every tail of the physical
coordinates determines the entire prescribed process.

The positions may nevertheless converge to zero, and the quadratic
energy of the whole stack may be arbitrarily small. To achieve this,
multiply the coordinate in row $j$ by a positive scale $\alpha_j$ with
$\sum_j\alpha_j<\infty$. Distinct coordinates remain distinct at every
finite row. Their separations shrink, so the decoder needs increasing
precision as it reads farther along the stack.

Different prefixes use disjoint positive quadratures with common moments.
After division by $\alpha_j$, the coordinate identifies the prefix, while
polynomials through the chosen degree have the moments of a semicircular
variable. Products at finitely many rows have the corresponding
independent moments. Section~\ref{prob:universal} constructs both the
unscaled and shrinking versions; Figure~\ref{prob:fig:shrinking-tail}
shows how a visible position can tend to zero while retaining a growing
prefix. The shrinking version belongs to the finite-energy class used
in the boundary classification.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & The unbounded chain & The bounded process construction\\
\midrule
Material mass & $1$ & $1$\\
Material depth moment & $1$ & $1$\\
Root load & $1$ & $2$\\
Load remaining at infinity & $0$ & $1$\\
Footprints & unit intervals & variable rectangles in a unit square\\
What continues indefinitely & horizontal reach & a prescribed state process\\
\bottomrule
\end{tabular}
\end{center}

The additional unit is a boundary load included in every finite balance.
It gives the route probability $1/2$ of continuing forever. All process
decoding statements refer to this escaping event. Positive contact
clearance holds at each finite row, although no uniform lower bound is
required. The distinction matters: with a uniform positive clearance,
convergent physical state routes can form only a countable set.

\subsection{Physical position and accumulated displacement}

At a vertex reached by a unique incoming route, its supporting resultant
is the previous outgoing contact. The position process obtained from
\eqref{op:balance} is then a stopped martingale. At a merge, several
contacts can enter the same block, whose supporting resultant is their
force-weighted average. A route arriving at a particular contact no
longer carries enough information in the physical state to identify that
contact.

Write $o$ for the root block. Define $X_n$ to be the current supporting resultant while the route is
live, and the material centre after it stops. Starting with $Z_0=x_o$,
define the canonical lift by adding
\[
 y_e-x_v\quad\text{on an edge from }v,
 \qquad c_v-x_v\quad\text{on absorption at }v.
\]
The conditional mean increment is zero by \eqref{op:balance}, so $Z_n$
is a martingale. If $S_n$ denotes the current state, including the
absorbing state when appropriate, the force equations also give
\[
 \mathbb E[Z_n\mid S_n]=X_n.
\]
This is the relation that survives coalescence. The lifted coordinate
retains the translations associated with incoming histories; their
conditional mean is the physical position.

The local merge energy at $u$ is
\[
 C_u=\sum_{e:v\to u}f_e\|y_e-x_u\|^2.
\]
At every finite cut,
\begin{equation}\label{op:energy}
 \mathbb E\|Z_n-X_n\|^2
 =\frac1{W_o}\sum_{1\leq|u|\leq n}C_u.
\end{equation}
It follows from the orthogonality of the reverse merge differences,
proved in the coalescence section. It measures precisely the spread of
lifted positions hidden by a physical state. With footprints of diameter
at most $L$, one also has the sharp information bound
\[
 \mathbb E\|Z_n-X_n\|^2
 \leq\frac{L^2}{4\log2}\,H(\Gamma_n\mid S_n),
\]
where $\Gamma_n$ records the route and entropy uses natural logarithms.
The geometric and information quantities can behave differently: some
Pascal constructions erase many routes while every merge contact already
agrees with its resultant, making the quadratic merge energy zero.

\subsection{What the construction must remember}

If two histories merge, their later physical routes can be coupled to
agree. The difference of their lifted positions then remains a fixed
translation. This places a restriction on a limiting joint law: its
conditional means must be compatible with the translations along which
parts of that law overlap. Section~\ref{bd:v:main-theorem-exact-vector-boundary-classification}
turns this observation into a necessary and sufficient criterion.
The proof needs measure theory because the possible histories form a
continuum, even though each row has only finitely many blocks.

\begin{remark}[An unnecessarily elaborate hiding place]
Give the cat a hidden state and an observer a fixed list of polynomial
moments. The moments can reveal nothing about the state even though the
coordinate reveals it completely. The cat must follow a prescribed
probability law, and the decoder must know the row and resolve its
contacts. This is an appalling amount of preparation for knocking
something over. The observation results determine what survives noise.
\end{remark}

\subsection{Position in the classical overhang problem}

The classical equal-block maximum overhang has order $n^{1/3}$.
Paterson, Peres, Thorup, Winkler and Zwick already identify the optimized
$27/125$ threshold and the asymptotic upper constant
$5^{5/2}/(2\cdot3^{5/3})\approx4.479$ following their
Theorem~5.15 \cite{maximum-overhang}. The finite sections retain that
attribution when developing the richer height, reach and material
frontiers. Constants of a Bellman relaxation are stated with the
relaxation to which they apply.

The recent single-root study of Zha, Zhuang and Chang
\cite{ZZC} combines closed-form spinal constructions with numerical bounds for
the finite optimization problem. Its structural restriction and numerical
optimality qualifications are distinct from the infinite, variable-mass
and boundary-law questions developed here.

In the infinite theory, the equations specify which additional resources
are allowed: shrinking widths, variable masses, a boundary load, and the
quadratic dispersion of splitting and merging. Keeping those resources visible
lets the same elementary balance equations support precise comparisons
between geometry, martingale transport and information.

\section{Force balance and local moment transport}
\label{part:probability}
\label{finite:chap:mechanics}
A block balances when its upward and downward loads have the same total force
and horizontal first moment. Dividing a force while preserving its barycentre
gives a martingale step; combining forces discards their separate arrival
positions. We describe both operations on one footprint.

We begin with unit masses and unit horizontal lengths. Forces are read upward
from the table: the lower support enters a block, while its weight and the
forces transmitted to blocks above it are outgoing. Later constructions will
state explicitly when masses or dimensions vary.

\subsection{Geometric model}

Fix a block height $\eta>0$. A unit block is a rectangle
\[
B_i=[a_i,a_i+1]\times[\ell_i\eta,(\ell_i+1)\eta],
\qquad \ell_i\in\mathbb Z_{\ge0},
\]
of unit mass. The table is $B_0=(-\infty,0]\times(-\infty,0]$.
Distinct block interiors are disjoint. A block at level $\ell+1$ may rest on a block at level $\ell$ when their horizontal intervals intersect. A level-zero block may rest on the table when its horizontal interval intersects $(-\infty,0]$. Every block is required to have a path of contacts to the table.

If block $i$ rests on block $j$, let $I_{ij}\subset\R$ be their horizontal contact interval. An upward contact force from $j$ to $i$ is a finite nonnegative Borel measure $\lambda_{ij}$ supported on $I_{ij}$. Its total force and first moment are
\[
M_0(\lambda_{ij})=\lambda_{ij}(I_{ij}),
\qquad
M_1(\lambda_{ij})=\int_{I_{ij}}x\,d\lambda_{ij}(x).
\]
Point forces are atomic measures, and the horizontal centre is $c_i=a_i+\frac12$.

\begin{definition}[Balance]
A stack is \emph{balanced} if there are nonnegative contact-force measures such that every block $i$ satisfies
\begin{align}
\sum_{j:i/j}M_0(\lambda_{ij})
&=1+\sum_{u:u/i}M_0(\lambda_{ui}),
\label{finite:eq:force-balance}\\
\sum_{j:i/j}M_1(\lambda_{ij})
&=c_i+\sum_{u:u/i}M_1(\lambda_{ui}).
\label{finite:eq:moment-balance}
\end{align}
Here $i/j$ means that $i$ rests on $j$, and $u/i$ means that $u$ rests on $i$.
\end{definition}

Moving the horizontal origin adds the same multiple of the force equation
to both sides of the torque equation, so equilibrium is independent of that
choice.

For a fixed block $i$, define the lower support measure and the upper load measure
\[
\lambda_i^-:=\sum_{j:i/j}\lambda_{ij},
\qquad
\lambda_i^+:=\delta_{c_i}+\sum_{u:u/i}\lambda_{ui}.
\]
Equilibrium says
\[
M_0(\lambda_i^-)=M_0(\lambda_i^+),
\qquad
M_1(\lambda_i^-)=M_1(\lambda_i^+).
\]
Both measures lie in $[a_i,a_i+1]$. A block therefore replaces a measure
within a unit interval while preserving mass and first moment, the local
operation in the classical mass-movement bound \cite{maximum-overhang}.

\begin{remark}[Two paws are still subject to torque balance]
A single vertical contact can be replaced by two contacts if their total
force and force-weighted mean position remain the same. The cat may use
both paws, but receives no exemption from either equality. This elementary
replacement is the local operation encoded by the two measures.
\end{remark}

\subsection{Canonical endpoint envelope and split--coalesce factorisation}

Let $I=[a,b]$, with $L=b-a>0$. For $x\in I$, define the endpoint kernel
\begin{equation}
K_I(x,\cdot)
=\frac{b-x}{L}\,\delta_a
 +\frac{x-a}{L}\,\delta_b.
\label{finite:eq:endpoint-kernel}
\end{equation}
Its barycentre is $x$. After averaging, the two endpoint weights depend only
on the input mass and first moment.
Here a probability kernel measurably assigns a probability measure to each input
position. For a measure $\alpha$, the notation $\alpha K_I$ means
averaging those measures against $\alpha$:
\[
 (\alpha K_I)(A)=\int_I K_I(x,A)\,\alpha(dx).
\]

\begin{theorem}[Canonical endpoint envelope]\label{reg:F001}
Let $\mu$ and $\nu$ be finite nonnegative measures on $I$ with equal total mass and equal first moment. Then
\begin{equation}
\mu K_I=\nu K_I=:\eta,
\label{finite:eq:common-envelope}
\end{equation}
and $\eta$ is the unique measure supported on $\{a,b\}$ with those two moments. Hence every local block move has the canonical diagram
\begin{equation}
\mu\longrightarrow\eta\longleftarrow\nu,
\label{finite:eq:split-coalesce}
\end{equation}
where both displayed arrows are martingale splittings toward the common endpoint envelope. Reading the second arrow backwards gives a local coalescence from $\eta$ to $\nu$.
\end{theorem}

\begin{proof}
For any finite measure $\alpha$ on $I$, direct integration in \eqref{finite:eq:endpoint-kernel} gives
\[
(\alpha K_I)(\{b\})
=\frac{M_1(\alpha)-aM_0(\alpha)}L,
\qquad
(\alpha K_I)(\{a\})
=\frac{bM_0(\alpha)-M_1(\alpha)}L.
\]
Thus $\alpha K_I$ depends only on the first two moments. This proves \eqref{finite:eq:common-envelope} and uniqueness. For positive total mass, if $X\sim\alpha/M_0(\alpha)$ and $Y$ is sampled from $K_I(X,\cdot)$, then $\mathbb E[Y\mid X]=X$, so each forward arrow is a martingale coupling. Reversing the coupling associated with $\nu$ gives the coalescence arrow.
\end{proof}

Reversing the second splitting conditions the barycentre on the destination.
This change of conditioning will matter when force routes merge.

Write $M_2(\alpha)=\int x^2\,d\alpha(x)$ for the second moment.

\begin{proposition}[Quadratic split--coalesce accounting]\label{reg:F002}
For a finite nonnegative measure $\alpha$ on $I$, define its endpoint gap
\[
\mathcal E_I(\alpha)
:=\int_I(x-a)(b-x)\,d\alpha(x).
\]
Then
\begin{equation}
M_2(\alpha K_I)-M_2(\alpha)=\mathcal E_I(\alpha).
\label{finite:eq:endpoint-gap}
\end{equation}
Consequently, if $\mu$ and $\nu$ have common endpoint envelope $\eta$, then
\begin{equation}
M_2(\nu)-M_2(\mu)
=\mathcal E_I(\mu)-\mathcal E_I(\nu).
\label{finite:eq:quadratic-coalescence}
\end{equation}
\end{proposition}

\begin{proof}
For the endpoint random variable in \eqref{finite:eq:endpoint-kernel},
\[
\mathbb E[Y^2\mid X=x]-x^2=(x-a)(b-x).
\]
Integrating proves \eqref{finite:eq:endpoint-gap}. Apply it to $\mu$ and $\nu$ and subtract, using their common envelope $\eta$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 every node/.style={font=\small},
 split/.style={->,draw=inkblue,line width=.8pt},
 merge/.style={->,draw=warmorange,line width=1.05pt}]
 \fill[black!2] (-1.95,-2.02) rectangle (11.2,4.15);
 \node[font=\normalsize\bfseries,text=inkblue] at (5.05,3.85)
   {The mean stays fixed while the second moment changes};
 \draw[->,gray!65] (-.45,-.12)--(-.45,3.25);
 \node[rotate=90,text=quietgray] at (-1.57,1.5) {position in $[0,1]$};
 \foreach \y/\lab in {0/0,.75/{1/4},1.5/{1/2},2.25/{3/4},3/1}{
   \draw[gray!65] (-.52,\y)--(-.38,\y);
   \node[anchor=east,font=\scriptsize] at (-.56,\y) {$\lab$};
 }
 \foreach \x in {1.3,5.1,9.3}
   \draw[gray!35] (\x,0)--(\x,3);
 \draw[gray!40,dashed] (.5,1.5)--(10.1,1.5);
 \node[anchor=south,text=quietgray,font=\scriptsize] at (9.3,1.82) {common mean};
 \draw[split,line width=1.15pt] (1.3,.75)--node[pos=.52,below,sloped] {$3/8$}(5.1,0);
 \draw[split] (1.3,.75)--node[pos=.12,above,sloped] {$1/8$}(5.1,3);
 \draw[split] (1.3,2.25)--node[pos=.12,below,sloped] {$1/8$}(5.1,0);
 \draw[split,line width=1.15pt] (1.3,2.25)--node[pos=.52,above,sloped] {$3/8$}(5.1,3);
 \draw[merge] (5.1,0)--node[pos=.58,below,sloped] {$1/2$}(9.3,1.5);
 \draw[merge] (5.1,3)--node[pos=.58,above,sloped] {$1/2$}(9.3,1.5);
 \foreach \y in {.75,2.25}\fill[inkblue] (1.3,\y) circle (2.5pt);
 \foreach \y in {0,3}\fill[inkblue] (5.1,\y) circle (2.5pt);
 \fill[warmorange] (9.3,1.5) circle (3pt);
 \node[anchor=north,align=center] at (1.3,-.23)
   {$\mu=\tfrac12\delta_{1/4}+\tfrac12\delta_{3/4}$\\[3pt]$M_2(\mu)=5/16$};
 \node[anchor=north,align=center] at (5.1,-.23)
   {$\eta=\tfrac12\delta_0+\tfrac12\delta_1$\\[3pt]$M_2(\eta)=1/2$};
 \node[anchor=north,align=center] at (9.3,-.23)
   {$\nu=\delta_{1/2}$\\[3pt]$M_2(\nu)=1/4$};
 \node[text=inkblue] at (3.2,-1.65) {splitting adds $3/16$};
 \node[text=warmorange] at (7.2,-1.65) {coalescence removes $1/4$};
\end{tikzpicture}
\caption{Three measures on the same interval, drawn in separate columns.
Each arrow is labelled by its transported mass. The blue arrows split
each input point towards the endpoints with that point as conditional
mean. The orange arrows combine both endpoints at their mean. Thus
$\mu$ and $\nu$ have mass one and mean $1/2$, while
$M_2(\nu)-M_2(\mu)=3/16-1/4=-1/16$.
Reversing the orange arrows is another martingale splitting. The
vertical axis records horizontal position; the columns are stages of
the measure calculation.}
\label{finite:fig:endpoint-accounting}
\end{figure}

The two terms in \eqref{finite:eq:quadratic-coalescence} have separate
roles. Splitting records the increase in second moment, while reversing
a splitting removes it. Their difference can have either sign even
though the two operations preserve the same first moment. The later
split and merge energies apply this accounting at every block.

\begin{proposition}[Global base equations]\label{reg:F003}
For a balanced stack of $N$ unit blocks, let $\lambda_0$ be the total upward force exerted by the table. Then
\[
M_0(\lambda_0)=N,
\qquad
M_1(\lambda_0)=\sum_{i=1}^N c_i.
\]
In particular, since $\supp\lambda_0\subset(-\infty,0]$,
\[
\sum_{i=1}^N c_i\le0.
\]
\end{proposition}

\begin{proof}
Sum \eqref{finite:eq:force-balance} and \eqref{finite:eq:moment-balance} over all blocks. Every internal contact occurs once on each side and cancels. The remaining lower forces are the table forces, while the remaining gravitational terms are $N$ and $\sum_i c_i$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \fill[blue!5] (0,0) rectangle (7,.55);
 \draw[thick] (0,0) rectangle (7,.55);
 \draw[->,very thick,blue!70!black] (4.375,-1) -- (4.375,0);
 \node[below] at (4.375,-1) {$W=2$ at $x=5/8$};
 \draw[->,thick] (3.5,1.4) -- (3.5,.55);
 \node[above left] at (3.5,1.4) {$m=1$ at $c=1/2$};
 \draw[->,thick,red!70!black] (5.25,1.4) -- (5.25,.55);
 \node[above right] at (5.25,1.4) {$f=1$ at $y=3/4$};
 \node at (3.5,-1.75) {$W=m+f,\qquad Wx=mc+fy$};
\end{tikzpicture}
\caption{A block replaces its lower support by its own weight and the load above
it. In this example the two downward loads are equal, so their resultant
lies halfway between their application points. The upward force acts there
and has twice their magnitude. Multiple outgoing contacts are handled by
summing their forces and moments.}
\label{finite:fig:local-balance}
\end{figure}

\FloatBarrier
The endpoint kernel raises a further geometric question: can one contact
distribution receive every force distribution with a given barycentre?
Appendix~\ref{affine:chapter} answers it for convex footprints, classifies
the optimal Euclidean kernels, and identifies the least enlargement for
a prescribed finite family. We next follow the forces through successive
rows, using only the local balance equations above.

\section{Following a force to infinity}
\label{prob:tree:sec:boundary-loads}

Follow a randomly selected part of the supporting load upwards. At each
block, choose absorption into its weight or passage to a child in proportion
to the corresponding force. Torque balance makes the expected next position
equal to the present resultant, so the position process is a martingale.
The randomness belongs to our bookkeeping; the cat still gets one ordinary
stack to push.

For an infinite stack, two questions remain: how much force survives every
finite cut, and where its surviving paths converge. Force balance answers
the first; the sum of local variances controls the second.

Let $T$ be a locally finite rooted tree with root $o$. The children of a vertex
$v$ are denoted by $\operatorname{ch}(v)$, and $T_v$ is the descendant subtree
rooted at $v$. At $v$ let
\[
 m_v\ge0,
 \qquad c_v\in\R^d,
 \qquad W_v>0,
 \qquad x_v\in\R^d
\]
be respectively the block mass, block centre, total load entering from below,
and position of the lower resultant. The loads transmitted to the children
act at their lower resultants. Local equilibrium is
\begin{equation}
 W_v=m_v+\sum_{u\in\operatorname{ch}(v)}W_u,
 \qquad
 W_vx_v=m_vc_v+\sum_{u\in\operatorname{ch}(v)}W_ux_u.
 \label{prob:tree:eq:infinite-tree-local-equilibrium}
\end{equation}
Every point on the right side is required to lie in the footprint of the block
at $v$. The scalar equation is a flow with absorption, while the vector
equation is its barycentric refinement.

For $n\ge0$, let $L_n(v)$ be the vertices at graph distance $n$ above $v$ and
let $T_v^{<n}$ be the vertices at distance less than $n$. Iterating
\eqref{prob:tree:eq:infinite-tree-local-equilibrium} gives the cut identities
\begin{align}
 W_v
 &=\sum_{w\in T_v^{<n}}m_w+\sum_{u\in L_n(v)}W_u,
 \label{prob:tree:eq:tree-cut-load}\\
 W_vx_v
 &=\sum_{w\in T_v^{<n}}m_wc_w+\sum_{u\in L_n(v)}W_ux_u.
 \label{prob:tree:eq:tree-cut-moment}
\end{align}
Thus an infinite cut carries whatever load and moment have not yet been
absorbed by finite blocks.

\subsection{Boundary decomposition of the load flow}

Write $\partial T$ for the space of infinite rooted rays and
$\partial T_v$ for the cylinder of rays passing through $v$.

\begin{theorem}[Boundary-load decomposition]
\label{prob:tree:thm:boundary-load-decomposition}
Assume $W_o<\infty$. Put
\begin{equation}
 M_v:=\sum_{w\in T_v}m_w,
 \qquad
 e_v:=W_v-M_v.
 \label{prob:tree:eq:tree-tail-mass-excess}
\end{equation}
Then $0\le M_v\le W_v$ and
\begin{equation}
 e_v=\sum_{u\in\operatorname{ch}(v)}e_u.
 \label{prob:tree:eq:boundary-flow-consistency}
\end{equation}
There is a unique finite Borel measure $\nu$ on $\partial T$ such that
\begin{equation}
 \boxed{\nu(\partial T_v)=e_v}
 \label{prob:tree:eq:boundary-cylinder-load}
\end{equation}
for every vertex $v$. Consequently,
\begin{equation}
 \boxed{
 W_v=M_v+\nu(\partial T_v).
 }
 \label{prob:tree:eq:load-riesz-decomposition}
\end{equation}
In particular,
\begin{equation}
 \nu(\partial T)=W_o-\sum_{v\in T}m_v.
 \label{prob:tree:eq:total-boundary-load}
\end{equation}
Conversely, any nonnegative masses with finite total mass and any finite
measure $\nu$ on $\partial T$ define a load flow through
\eqref{prob:tree:eq:load-riesz-decomposition}.
\end{theorem}

\begin{proof}
The cut identity gives $M_v\le W_v$ by monotone convergence. Subtracting
$M_v=m_v+\sum_uM_u$ from local force balance gives
\eqref{prob:tree:eq:boundary-flow-consistency}. These consistent masses on the
finite cylinder partitions extend uniquely to $\partial T$. Conversely,
\eqref{prob:tree:eq:load-riesz-decomposition} satisfies local force balance
because descendant masses and boundary cylinders both partition by children.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.72cm,>=Latex,
  every node/.style={font=\small},
  vertex/.style={circle,draw=inkblue,fill=white,inner sep=2.5pt},
  force/.style={->,draw=inkblue,thick}]
 \node[vertex] (o) at (0,0) {$o$};
 \node[vertex] (l) at (-1.65,2) {$v_1$};
 \node[vertex] (r) at (1.65,2) {$v_2$};
 \foreach \x/\name in {-2.5/a,-.8/b,.8/c,2.5/d}
   \node[vertex,inner sep=2pt] (\name) at (\x,4) {};
 \draw[force] (0,-.85)--node[right] {$W_o=1$}(o);
 \draw[force] (o)--node[left] {$3/8$}(l);
 \draw[force] (o)--node[right] {$3/8$}(r);
 \draw[force] (l)--node[left] {$1/8$}(a);
 \draw[force] (l)--node[right] {$1/8$}(b);
 \draw[force] (r)--node[left] {$1/8$}(c);
 \draw[force] (r)--node[right] {$1/8$}(d);
 \draw[dashed,quietgray] (-3.2,3.45)--(3.2,3.45);
 \node[anchor=west,align=left,text=inkblue] at (3.3,3.45)
   {load crossing\\the cut: $1/2$};
 \node[text=warmorange,anchor=east] at (-.45,-.1) {$m_o=1/4$};
 \node[text=warmorange,anchor=east] at (-2.15,2) {$m_{v_1}=1/8$};
 \node[text=warmorange,anchor=west] at (2.15,2) {$m_{v_2}=1/8$};
 \node[align=center] at (.5,-1.8)
   {$\displaystyle
      1=\underbrace{\frac14+\frac18+\frac18}_{\text{absorbed below the cut}}
        +\underbrace{4\cdot\frac18}_{\text{crossing the cut}}$};
\end{tikzpicture}
\caption{A finite cut partitions the root load. The orange terms account
for block weights; the blue edges carry the remaining force. Internal loads
cancel when the local force equations are added. The boundary measure is
obtained by moving the cut upwards and retaining the load that never
disappears. Horizontal placement in this flow diagram is schematic.}
\label{prob:fig:tree-cut}
\end{figure}

Thus an infinite geometric route can carry zero boundary load, as in the
opening chain. A positive boundary force is additional data; its horizontal
moments require further hypotheses.

\subsection{Absorption martingale and the law at infinity}

Normalize by the root load. When the process reaches a live vertex $v$, it is
absorbed at $c_v$ with probability $m_v/W_v$, and otherwise moves to child $u$
with probability $W_u/W_v$. After absorption it remains fixed at the block
centre.

\begin{theorem}[Infinite splitter representation]
\label{prob:tree:thm:infinite-splitter-representation}
The resultant process $(X_n)$ defined above is a martingale. The probability
of reaching a vertex $v$ is $W_v/W_o$, the probability of absorption at $v$ is
$m_v/W_o$, and the distribution of the escaping ray is
\begin{equation}
 \frac{\nu}{W_o}.
 \label{prob:tree:eq:escape-boundary-law}
\end{equation}
Thus
\begin{equation}
 \mathbb P(\text{escape})
 =\frac{\nu(\partial T)}{W_o}.
 \label{prob:tree:eq:escape-probability}
\end{equation}
\end{theorem}

\begin{proof}
Torque balance gives $\E[X_{n+1}\mid X_0,\ldots,X_n]=X_n$.
The probabilities of reaching and being absorbed at $v$ are $W_v/W_o$ and
$m_v/W_o$. Subtracting all descendant absorption probabilities from the
reach probability leaves $e_v/W_o=\nu(\partial T_v)/W_o$, the mass of the
escaping cylinder.
\end{proof}

Let $\tau$ be the absorption depth, with $\tau=\infty$ on escape, and define
the live-load fraction at depth $n$ by
\begin{equation}
 s_n:=\frac1{W_o}\sum_{|v|=n}W_v.
 \label{prob:tree:eq:tree-survival-sequence}
\end{equation}
Then $s_n=\mathbb P(\tau\ge n)$ and
$s_n\downarrow\nu(\partial T)/W_o$. The vertical first moment has the tail representation
\begin{equation}
 \boxed{
 \frac1{W_o}\sum_{v\in T}|v|m_v
 =\sum_{n\ge1}
 \left(s_n-\frac{\nu(\partial T)}{W_o}\right).
 }
 \label{prob:tree:eq:tree-vertical-tail-sum}
\end{equation}
The subtraction removes permanent boundary load, leaving the tail sum for
absorbed mass. We reserve lower-case $s_n$ for survival probabilities and
$S_n$ for physical states.

\subsection{Quadratic variation as mechanical dispersion}

Define the local dispersion paid by block $v$ by
\begin{equation}
 D_v
 :=m_v\lVert c_v-x_v\rVert_2^2
 +\sum_{u\in\operatorname{ch}(v)}
 W_u\lVert x_u-x_v\rVert_2^2.
 \label{prob:tree:eq:local-dispersion-energy}
\end{equation}
This is the incoming load times the conditional variance of one step.
Here energy has units of force times length squared; root-load normalization
turns it into a variance. A cat can introduce dynamics with one paw, at which
point velocities enter the calculation. For the static identity, summing
local variances cancels internal child loads and leaves only the cut and
absorbed terms.

\begin{theorem}[Second-moment telescoping]
\label{prob:tree:thm:dispersion-energy-identity}
For every vertex $v$ and every finite cut depth $n$,
\begin{align}
 &\sum_{w\in T_v^{<n}}m_w\lVert c_w\rVert_2^2
 +\sum_{u\in L_n(v)}W_u\lVert x_u\rVert_2^2
 \notag\\
 &\hspace{22mm}
 =W_v\lVert x_v\rVert_2^2
 +\sum_{w\in T_v^{<n}}D_w.
 \label{prob:tree:eq:finite-dispersion-telescoping}
\end{align}
Equivalently, for the stopped martingale from the root,
\begin{equation}
 \boxed{
 \mathbb E\lVert X_n\rVert_2^2
 =\lVert x_o\rVert_2^2
 +\frac1{W_o}\sum_{|v|<n}D_v.
 }
 \label{prob:tree:eq:martingale-second-moment-energy}
\end{equation}
The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\sum_vD_v<\infty$;
\item $(X_n)$ is bounded in $L^2$;
\item $(X_n)$ converges in $L^2$ to a finite random vector $Y$.
\end{enumerate}
When these conditions hold, there is a boundary position
$b\in L^2(\partial T,\nu;\R^d)$ such that $Y=c_v$ on absorption at $v$ and
$Y=b(\omega)$ on escape through $\omega$. Moreover,
\begin{align}
 W_ox_o
 &=\sum_vm_vc_v+\int_{\partial T}b\,d\nu,
 \label{prob:tree:eq:boundary-first-moment}\\
 \sum_vD_v
 &=\sum_vm_v\lVert c_v-x_o\rVert_2^2
 +\int_{\partial T}\lVert b-x_o\rVert_2^2\,d\nu.
 \label{prob:tree:eq:boundary-variance-decomposition}
\end{align}
\end{theorem}

\begin{proof}
The one-block weighted variance formula is
\[
 m_v\lVert c_v\rVert_2^2+\sum_uW_u\lVert x_u\rVert_2^2
 =W_v\lVert x_v\rVert_2^2+D_v.
\]
Summing cancels internal child terms, giving both finite-cut identities.
The equivalence follows from $L^2$ martingale convergence. The terminal law
is $\sum_vm_v\delta_{c_v}/W_o$ on absorption and $b_\#\nu/W_o$ on escape;
its mean and variance give the two boundary identities.
\end{proof}

Conversely, suppose the terminal data satisfy
\begin{equation}
 \sum_vm_v\lVert c_v\rVert_2^2
 +\int_{\partial T}\lVert b\rVert_2^2\,d\nu<\infty.
 \label{prob:tree:eq:square-integrable-terminal-data}
\end{equation}
Conditional expectation gives
\begin{equation}
 x_v
 =\frac{
 \displaystyle\sum_{w\in T_v}m_wc_w
 +\displaystyle\int_{\partial T_v}b\,d\nu
 }{W_v}.
 \label{prob:tree:eq:conditional-expectation-resultant}
\end{equation}
This conditional-expectation martingale is the unique finite-energy
assignment with the prescribed terminal data, since every $L^2$-bounded
martingale is the conditional expectation of its limit. Almost-sure terminal
values alone need not give uniqueness without uniform integrability. Each
$x_v$ also minimizes the local weighted least-squares functional
\eqref{prob:tree:eq:local-dispersion-energy}. Thus terminal data determine a
harmonic extension on the weighted tree; vertical residence and horizontal
spread are measured by \eqref{prob:tree:eq:tree-vertical-tail-sum} and
\eqref{prob:tree:eq:boundary-variance-decomposition}.

\subsection{Cylinder surprisal, branching entropy, and dispersion}

A child retaining most of its parent's load must remain close to the
parent's barycentre. The resulting displacement bound adds along a path,
as does its \emph{surprisal}, the logarithm of reciprocal probability.
The local estimate will also control incoming contacts when routes merge.

\begin{lemma}[Barycentric atom displacement]
\label{prob:dag:lem:barycentric-atom-displacement}
Let a probability measure of diameter at most $L$ have barycentre $x$, and
let $z$ be an atom of mass $q$. Then
\begin{equation}
 \lVert z-x\rVert_2\le L(1-q).
 \label{prob:dag:eq:barycentric-atom-displacement}
\end{equation}
\end{lemma}

\begin{proof}
For $q<1$, write $x=qz+(1-q)\bar z$, where $\bar z$ averages the remaining
mass. The convex hull has diameter at most $L$, giving
$\|z-x\|=(1-q)\|z-\bar z\|\le L(1-q)$. The case $q=1$ is immediate.
\end{proof}

Let
$v_0=o,v_1,\ldots,v_n$ be a root-to-vertex path and put
\begin{equation}
 q_j:=\frac{W_{v_{j+1}}}{W_{v_j}}.
 \label{prob:tree:eq:path-continuation-ratio}
\end{equation}
Suppose the footprint at $v_j$ has Euclidean diameter at most $L_j$.

\begin{theorem}[Cylinder surprisal controls path variation]
\label{prob:tree:thm:cylinder-surprisal-variation}
For every finite root-to-vertex path,
\begin{equation}
 \boxed{
 \sum_{j=0}^{n-1}
 \frac{\lVert x_{v_{j+1}}-x_{v_j}\rVert_2}{L_j}
 \le
 \sum_{j=0}^{n-1}(1-q_j)
 \le
 \log\frac{W_o}{W_{v_n}}.
 }
 \label{prob:tree:eq:normalized-variation-surprisal}
\end{equation}
If $L_j\le L$, then
\begin{equation}
 \sum_{j=0}^{n-1}
 \lVert x_{v_{j+1}}-x_{v_j}\rVert_2
 \le L\log\frac{W_o}{W_{v_n}}.
 \label{prob:tree:eq:path-variation-cylinder-load}
\end{equation}
Consequently, a vertex whose resultant is displaced by at least $R$ from the
root along such a path has
\begin{equation}
 \boxed{W_{v_n}\le W_oe^{-R/L}.}
 \label{prob:tree:eq:single-cylinder-exponential-thinning}
\end{equation}
For every end $\omega=(v_n)$ with $\nu(\partial T_{v_n})>0$,
\begin{equation}
 \limsup_{n\to\infty}
 \frac{\lVert x_{v_n}-x_o\rVert_2}{n}
 \le
 L\limsup_{n\to\infty}
 \frac1n\log\frac{W_o}{\nu(\partial T_{v_n})}.
 \label{prob:tree:eq:speed-information-rate}
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{prob:dag:lem:barycentric-atom-displacement} to the
chosen child's position, which has probability at least $q_j$ in the
local outcome law. It gives
$\lVert x_{v_{j+1}}-x_{v_j}\rVert_2\le L_j(1-q_j)$. Also
\[
 \sum_{j<n}(1-q_j)\le-\log\prod_{j<n}q_j
 =\log(W_o/W_{v_n}).
\]
The remaining conclusions follow by bounding displacement by total variation
and using $W_{v_n}\ge\nu(\partial T_{v_n})$.
\end{proof}

The same local probabilities also determine the entropy of a finite route. Define
\begin{equation}
 \pi_v
 :=\left(\frac{m_v}{W_v},
 \left(\frac{W_u}{W_v}\right)_{u\in\operatorname{ch}(v)}\right),
 \qquad
 h_v:=-\sum_a\pi_v(a)\log\pi_v(a).
 \label{prob:tree:eq:local-branching-entropy}
\end{equation}
Let $\mathcal P_n$ be the terminal partition consisting of absorption at every
vertex of depth less than $n$ and survival at every vertex of depth $n$.

\begin{proposition}[Entropy and dispersion budgets]
\label{prob:tree:prop:entropy-dispersion-budget}
The entropy of the truncated terminal law is
\begin{equation}
 \boxed{
 H(\mathcal P_n)
 =\frac1{W_o}\sum_{|v|<n}W_vh_v.
 }
 \label{prob:tree:eq:tree-entropy-chain-rule}
\end{equation}
If the footprint at $v$ has diameter at most $L_v$, then
\begin{equation}
 \boxed{
 \frac{D_v}{W_v}
 \le
 \frac{L_v^2}{2}
 \left(1-\sum_a\pi_v(a)^2\right)
 \le
 \frac{L_v^2}{2}(1-e^{-h_v}).
 }
 \label{prob:tree:eq:local-entropy-dispersion-bound}
\end{equation}
In particular,
\begin{equation}
 \sum_{|v|<n}D_v
 \le
 \frac12\sum_{|v|<n}W_vL_v^2(1-e^{-h_v}).
 \label{prob:tree:eq:global-entropy-dispersion-bound}
\end{equation}
\end{proposition}

\begin{proof}
The entropy identity is the chain rule applied at every reached vertex: the
probability of reaching $v$ is $W_v/W_o$, and the conditional outcome law is
$\pi_v$. For the second assertion, let $Y_v$ be the local outcome position,
equal to $c_v$ on absorption and $x_u$ on transition to child $u$. Then
\[
 \frac{D_v}{W_v}
 =\mathbb E\lVert Y_v-\mathbb EY_v\rVert_2^2
 =\frac12\mathbb E\lVert Y_v-Y_v'\rVert_2^2,
\]
where $Y_v'$ is an independent copy. The footprint diameter gives the first
inequality. The second follows from
$-\log\sum_a\pi_v(a)^2\le h_v$.
\end{proof}

\subsection{Atomic and diffuse boundary load}

An end carrying a positive atom of load cannot move indefinitely through
bounded footprints.

\begin{corollary}[Atomic-end finite-variation bound]
\label{prob:tree:thm:atomic-end-finite-variation}
Let $\omega=(v_0=o,v_1,v_2,\ldots)$ be an end with
\begin{equation}
 p:=\nu(\{\omega\})>0.
 \label{prob:tree:eq:atomic-end-load}
\end{equation}
If the footprint diameters satisfy $L_n\le L$, then
\begin{equation}
 \boxed{
 \sum_{n\ge0}\lVert x_{v_{n+1}}-x_{v_n}\rVert_2
 \le L\log\frac{W_o}{p}.
 }
 \label{prob:tree:eq:atomic-end-total-variation}
\end{equation}
In particular, $x_{v_n}$ converges. A bounded-width end that goes sideways to
infinity necessarily carries zero atomic load.
\end{corollary}

\begin{proof}
The nested cylinder loads satisfy
$W_{v_n}\downarrow p$: the descendant block mass tends to zero and
$\nu(\partial T_{v_n})\downarrow\nu(\{\omega\})$. Apply
\eqref{prob:tree:eq:path-variation-cylinder-load} and pass to the limit.
\end{proof}

For a one-child chain with centred absorption and half-length $a_n$, the
complementary barycentre is the block centre and the one-step estimate improves
to
\begin{equation}
 |x_{n+1}-x_n|\le a_n(1-q_n).
 \label{prob:tree:eq:centered-chain-boundary-step}
\end{equation}
With constant half-length $a$, a residual load fraction $\varepsilon$ after
$n$ levels therefore obeys
\begin{equation}
 R_n
 \le a\sum_{j=0}^{n-1}(1-q_j)
 \le an(1-\varepsilon^{1/n}),
 \label{prob:tree:eq:boundary-chain-finite-retention}
\end{equation}
by the arithmetic--geometric mean inequality. Letting $n\to\infty$ gives
\begin{equation}
 \boxed{R\le a\log(1/\varepsilon).}
 \label{prob:tree:eq:boundary-chain-log-retention}
\end{equation}
Thus infinite chain reach forces $\varepsilon=0$. Diffuse boundary measures
can retain positive total load while assigning zero mass to every end; the
following estimate controls their collective displacement.

\begin{theorem}[Load-weighted frontier at infinity]
\label{prob:tree:thm:boundary-load-azuma}
Fix a covector $u\in(\R^d)^*$. Suppose every footprint in level $j$ has
directional width at most $L_j(u)$. Then for every $n$ and $R>0$,
\begin{equation}
 \boxed{
 \frac1{W_o}
 \sum_{\substack{|v|=n\\
 \langle u,x_v-x_o\rangle\ge R}}W_v
 \le
 \exp\left(
 -\frac{2R^2}{\sum_{j=0}^{n-1}L_j(u)^2}
 \right).
 }
 \label{prob:tree:eq:boundary-cut-load-frontier}
\end{equation}
The same bound holds for the $\nu/W_o$-measure of ends whose level-$n$
resultant satisfies the displayed inequality. If $L_j(u)\le L$, then for every
$\delta>0$,
\begin{equation}
 \frac{\langle u,x_{v_n}-x_o\rangle}{n^{1/2+\delta}}
 \longrightarrow0
 \qquad\text{for $\nu$-almost every end.}
 \label{prob:tree:eq:boundary-subballistic}
\end{equation}
More explicitly, for every $\eps>0$,
\begin{equation}
 |\langle u,x_{v_n}-x_o\rangle|
 \le
 L\sqrt{\frac{1+\eps}{2}n\log n}
 \label{prob:tree:eq:boundary-sqrt-n-log-n}
\end{equation}
for all sufficiently large $n$, for $\nu$-almost every end.
\end{theorem}

\begin{proof}
Given a live vertex in level $j$, the next projected position has conditional
range at most $L_j(u)$. Azuma--Hoeffding gives the tail bound for the stopped
martingale and hence for its live cut. Restriction to escaping paths gives
the boundary version. Apply the bound to $u$ and $-u$ and use Borel--Cantelli
at thresholds $n^{1/2+\delta}$ and
$L\sqrt{(1+\eps)n\log n/2}$ to obtain the almost-sure assertions.
\end{proof}

\subsection{Bernoulli boundary loads and the energy threshold}

Take the infinite binary tree, give every depth-$n$ cylinder load $2^{-n}$,
and place its two children at
\[
 x_{v0}=x_v-a_{n+1},
 \qquad
 x_{v1}=x_v+a_{n+1}.
\]
There is no finite absorption, so $\nu(\partial T)=W_o=1$. The boundary
resultant is the random series
\begin{equation}
 X_n=\sum_{j=1}^n\eps_ja_j,
 \qquad
 \mathbb P(\eps_j=\pm1)=\frac12.
 \label{prob:tree:eq:boundary-bernoulli-series}
\end{equation}
The total dispersion through level $n$ is 
\begin{equation}
 \sum_{j=1}^na_j^2.
 \label{prob:tree:eq:bernoulli-dispersion-series}
\end{equation}
Hence a finite boundary position exists in $L^2$ if and only if
\begin{equation}
 \sum_{j\ge1}a_j^2<\infty.
 \label{prob:tree:eq:bernoulli-square-summability}
\end{equation}
For $a_j=(1-\theta)\theta^{j-1}$, the boundary law is the Bernoulli
convolution with parameter $\theta$. For constant $a_j$, the energy grows linearly and the force path is a
nonconvergent random walk. Thus the same martingale describes both terminal
pressure laws and the energy needed to support them.

\section{Coalescence, martingales and the cost of lost history}
\label{prob:dag:sec:coalescing-dag-boundary}

On a tree, the current block determines its past route. At a merge, several
incoming forces are replaced by their total and resultant, losing both route
labels and the spread of their contact positions. Conditional entropy
measures the first loss and incoming variance the second. We will construct
a martingale that retains the discarded displacements and prove that its
mean-square distance from the physical resultant equals the accumulated
merge variance. A sharp entropy bound then compares the two losses.

\subsection{Layered flow model}

Let
\[
 V=\bigsqcup_{n\ge0}V_n
\]
be a locally finite layered directed acyclic graph, abbreviated DAG, with one root $o\in V_0$.
Every edge $e=(v,u)$ joins $V_n$ to $V_{n+1}$ and carries a load $f_e\ge0$ at
a horizontal contact point $y_e\in\R^d$.  A vertex $v$ carries block mass
$m_v\ge0$, centre $c_v$, total entering load $W_v$, and lower resultant
$x_v$.  For $v\ne o$, the incoming forces satisfy
\begin{equation}
 W_v=\sum_{e\in\operatorname{in}(v)}f_e,
 \qquad
 W_vx_v=\sum_{e\in\operatorname{in}(v)}f_ey_e.
 \label{prob:dag:eq:dag-incoming-equilibrium}
\end{equation}
The root load $W_o$ and root resultant $x_o$ are prescribed by the base.  The
outgoing equilibrium equations are
\begin{equation}
 W_v=m_v+\sum_{e\in\operatorname{out}(v)}f_e,
 \qquad
 W_vx_v=m_vc_v+\sum_{e\in\operatorname{out}(v)}f_ey_e.
 \label{prob:dag:eq:dag-outgoing-equilibrium}
\end{equation}
All points in \eqref{prob:dag:eq:dag-incoming-equilibrium}--\eqref{prob:dag:eq:dag-outgoing-equilibrium}
lie in the horizontal footprint of the block at $v$.  Write $L_v$ for the
diameter of that footprint.

Incoming contacts and outgoing contacts together with absorption have the
same barycentre $x_v$. Define their respective quadratic spreads by
\begin{align}
 C_v
 &:={\sum_{e\in\operatorname{in}(v)}}
 f_e\lVert y_e-x_v\rVert_2^2,
 \label{prob:dag:eq:dag-merge-credit}\\
 D_v
 &:={m_v\lVert c_v-x_v\rVert_2^2}
 +{\sum_{e\in\operatorname{out}(v)}}
 f_e\lVert y_e-x_v\rVert_2^2.
 \label{prob:dag:eq:dag-split-energy}
\end{align}
Set $C_o=0$. Both quantities are nonnegative; their difference alone does
not control either gross sum.

\begin{theorem}[Split--coalesce convex ledger]
\label{prob:dag:thm:dag-convex-ledger}
Let $\varphi:\R^d\to\R$ be convex.  Define
\begin{align}
 D_v^\varphi
 &:={m_v\varphi(c_v)}
 +{\sum_{e\in\operatorname{out}(v)}}f_e\varphi(y_e)
 -W_v\varphi(x_v),
 \label{prob:dag:eq:dag-convex-split-gap}\\
 C_v^\varphi
 &:={\sum_{e\in\operatorname{in}(v)}}f_e\varphi(y_e)
 -W_v\varphi(x_v).
 \label{prob:dag:eq:dag-convex-merge-gap}
\end{align}
Then $D_v^\varphi,C_v^\varphi\ge0$.  For every finite cut
at level $n$,
\begin{align}
 &\sum_{|v|<n}m_v\varphi(c_v)
 +\sum_{|v|=n}W_v\varphi(x_v)
 \notag\\
 &\qquad=
 W_o\varphi(x_o)
 +\sum_{|v|<n}D_v^\varphi
 -\sum_{1\le |v|\le n}C_v^\varphi.
 \label{prob:dag:eq:dag-convex-ledger}
\end{align}
For $\varphi(x)=\lVert x\rVert_2^2$, this becomes
\begin{align}
 &\sum_{|v|<n}m_v\lVert c_v\rVert_2^2
 +\sum_{|v|=n}W_v\lVert x_v\rVert_2^2
 \notag\\
 &\qquad=
 W_o\lVert x_o\rVert_2^2
 +\sum_{|v|<n}D_v
 -\sum_{1\le |v|\le n}C_v.
 \label{prob:dag:eq:dag-quadratic-ledger}
\end{align}
\end{theorem}

\begin{proof}
Jensen's inequality makes both gaps nonnegative. Sum the outgoing convex
moments below the cut and subtract the incoming moments: every internal
$f_e\varphi(y_e)$ cancels. The remaining terms give
\eqref{prob:dag:eq:dag-convex-ledger}. For $\varphi=\|\cdot\|^2$, the
weighted variance formula identifies the gaps with $D_v$ and $C_v$.
\end{proof}

The tree identity is the case $C_v=0$. In a DAG, the terminal second moment
reveals only $\sum D_v-\sum C_v$.

\subsection{The route boundary and the vertical survival sum}

At a live vertex $v$, absorb with probability $m_v/W_v$ and traverse an
outgoing edge $e$ with probability
\begin{equation}
 q_e^+:=\frac{f_e}{W_v}.
 \label{prob:dag:eq:dag-forward-transition}
\end{equation}
This defines a killed Markov chain on the layered graph.  Let
\[
 F_n:=\sum_{v\in V_n}W_v.
\]
Summing \eqref{prob:dag:eq:dag-outgoing-equilibrium} over a level gives
\begin{equation}
 F_{n+1}=F_n-\sum_{v\in V_n}m_v.
 \label{prob:dag:eq:dag-survival-recursion}
\end{equation}
Hence $F_n\downarrow F_\infty$ and
\begin{equation}
 F_\infty=W_o-\sum_{v\in V}m_v.
 \label{prob:dag:eq:dag-boundary-load-total}
\end{equation}

\begin{theorem}[Route-boundary load]
\label{prob:dag:thm:dag-route-boundary}
There is a unique finite measure $\nu_{\rm rt}$ on the space of infinite
directed routes from $o$ such that $\nu_{\rm rt}(\partial_{\rm rt}G)=F_\infty$
and whose normalized law is the nonabsorption law of the killed Markov chain.
For a finite route
\[
 \gamma=(v_0=o,v_1,\ldots,v_n),
\]
define its live route load by
\begin{equation}
 \ell(\gamma)
 :=W_o\prod_{i=0}^{n-1}q_{(v_i,v_{i+1})}^+.
 \label{prob:dag:eq:dag-live-route-load}
\end{equation}
If $h(v)$ is the probability of never being absorbed after arrival at $v$,
then
\begin{equation}
 \nu_{\rm rt}([\gamma])
 =\ell(\gamma)h(v_n).
 \label{prob:dag:eq:dag-route-cylinder-load}
\end{equation}
The boundary load through a vertex is
\begin{equation}
 e_v:=W_vh(v),
 \label{prob:dag:eq:dag-vertex-boundary-load}
\end{equation}
and satisfies the boundary-flow equations
\begin{equation}
 e_v=\sum_{e=(v,u)}f_eh(u),
 \qquad
 e_u=\sum_{e=(v,u)}f_eh(u).
 \label{prob:dag:eq:dag-boundary-flow-equations}
\end{equation}
The second identity sums over incoming edges of $u$.
\end{theorem}

\begin{proof}
Construct the killed Markov chain from its local transition and absorption
probabilities. Restrict its law to nonabsorption and multiply by $W_o$.
The Markov property gives the cylinder formula; summing it over outgoing or
incoming edges gives the two boundary-flow identities. Cylinder probabilities
also give uniqueness.
\end{proof}

The vertical first-moment identity does not depend on unique paths.  If
$\tau$ is the absorption level, with $\tau=\infty$ on the boundary event,
then
\begin{equation}
 \frac1{W_o}\sum_v |v|m_v
 =\sum_{n\ge1}\frac{F_n-F_\infty}{W_o}.
 \label{prob:dag:eq:dag-vertical-tail-sum}
\end{equation}
Thus the tree survival sum extends to DAGs, with the boundary measure
carried by directed routes.

\subsubsection{Adding positive masses to centred routing}

The following normalization inserts positive masses into centred routing
systems while preserving their geometry and their route law conditional on
escape.

\begin{lemma}[Positive masses for centred routing]
\label{prob:centred-routing-masses}
Suppose a layered routing system has a single root and finitely many states
in each row. Let $p_v>0$ be its probability of occupying $v$, and let
$q_e\ge0$ be its edge probabilities. All incoming identities below concern
nonroot vertices. Assume $p_o=1$ and
\[
 \sum_{e\in\operatorname{out}(v)}q_e=p_v,
 \qquad
 \sum_{e\in\operatorname{in}(u)}q_e=p_u.
\]
The transition probability on an edge leaving $v$ is $q_e/p_v$.
Assume that its prescribed contact positions lie in their two footprints
and have barycentres
\begin{equation}
 \sum_{e\in\operatorname{out}(v)}q_ey_e=p_vc_v,
 \qquad
 \sum_{e\in\operatorname{in}(u)}q_ey_e=p_uc_u.
 \label{prob:eq:centred-routing-barycentres}
\end{equation}
For $v$ in row $n\ge0$ and an edge $e$ from row $n$ to row $n+1$, put
\begin{equation}
 R_n=1+2^{-n},\qquad a_n=2^{-n-1},\qquad
 W_v=R_np_v,\quad m_v=a_np_v,\quad f_e=R_{n+1}q_e.
 \label{prob:eq:centred-routing-masses}
\end{equation}
These data give a balanced stack with incoming resultants $x_v=c_v$.
Its total material mass, vertical first moment in row-height units, and
boundary load are all one; its root load is two. Its escape probability is
$1/2$, and conditional on escape its route has the prescribed transition law.
Footprints, centres and contact positions are unchanged.
\end{lemma}

\begin{proof}
The row-$n$ incoming and outgoing forces are $R_np_v$ and $R_{n+1}p_v$;
their difference is $a_np_v$. Both contact barycentres equal $c_v$, so adding
this mass at $c_v$ balances torque. Choose the root resultant to be $c_o$.
Since each row has total probability one,
$\sum_na_n=\sum_nna_n=1$ and the limiting cut load is $\lim_nR_n=1$.
Survival to the next row has state-independent probability $R_{n+1}/R_n$,
after which routing uses $q_e/p_v$. These survival factors telescope, giving
$\mathbb P(\gamma,\mathrm{escape})=\frac12\mathbb P_{\rm routing}(\gamma)$
for every prefix. All conclusions follow.
\end{proof}

Finite total split energy still requires a bound on the contact
displacements; the scalar normalization alone does not provide one.

\subsection{Entropy loss and dispersion recovery}

For a vertex $v$, define the outgoing outcome distribution
\begin{equation}
 \pi_v^+
 :=\left(\frac{m_v}{W_v},
 \left(\frac{f_e}{W_v}\right)_{e\in\operatorname{out}(v)}\right)
 \label{prob:dag:eq:dag-split-law}
\end{equation}
and, for $v\ne o$, the incoming parent distribution
\begin{equation}
 \pi_v^-
 :=\left(\frac{f_e}{W_v}\right)_{e\in\operatorname{in}(v)}.
 \label{prob:dag:eq:dag-merge-law}
\end{equation}
Write $h_v^+=H(\pi_v^+)$ and $h_v^-=H(\pi_v^-)$. Let $\Gamma_n$ record the
complete stopped route through level $n$, and let $S_n$ retain only its live
vertex or its absorbed block label. Absorbed labels remain fixed thereafter.

\begin{theorem}[Split-minus-merge entropy ledger]
\label{prob:dag:thm:dag-entropy-ledger}
For every finite cut,
\begin{equation}
 H(S_n)
 =\frac1{W_o}\sum_{|v|<n}W_vh_v^+
 -\frac1{W_o}\sum_{1\le|v|\le n}W_vh_v^-.
 \label{prob:dag:eq:dag-entropy-ledger}
\end{equation}
The first sum is the entropy of the complete route history through the cut.
The second is the conditional entropy of that history given the terminal
state $S_n$.  Thus coalescence erases route information at rate
$W_vh_v^-/W_o$.
\end{theorem}

\begin{proof}
For one level,
\[
 H(S_{j+1})-H(S_j)
 =H(S_{j+1}\mid S_j)-H(S_j\mid S_{j+1}).
\]
The forward conditional entropy is the load-weighted sum of the split
entropies $h_v^+$ in level $j$.  Given a live child $u$, the previous parent
has law $\pi_u^-$; absorbed labels identify their predecessor and contribute
zero.  Summing the one-level identity proves \eqref{prob:dag:eq:dag-entropy-ledger}.
The two history interpretations follow from the forward and reversed chain
rules.
\end{proof}

\begin{proposition}[Information cost of dispersion and coalescence]
\label{prob:dag:prop:dag-information-energy}
At every vertex,
\begin{align}
 \frac{D_v}{W_v}
 &\le
 \frac{L_v^2}{2}
 \left(1-\sum_a\pi_v^+(a)^2\right)
 \le
 \frac{L_v^2}{2}(1-e^{-h_v^+}),
 \label{prob:dag:eq:dag-split-information-energy}\\
 \frac{C_v}{W_v}
 &\le
 \frac{L_v^2}{2}
 \left(1-\sum_a\pi_v^-(a)^2\right)
 \le
 \frac{L_v^2}{2}(1-e^{-h_v^-}).
 \label{prob:dag:eq:dag-merge-information-energy}
\end{align}
Whenever $2C_v<W_vL_v^2$,
\begin{equation}
 h_v^-
 \ge
 -\log\left(1-\frac{2C_v}{W_vL_v^2}\right).
 \label{prob:dag:eq:dag-required-merge-information}
\end{equation}
\end{proposition}

\begin{proof}
Apply the pairwise-variance and entropy bound from
\cref{prob:tree:prop:entropy-dispersion-budget} to $\pi_v^+$ and $\pi_v^-$.
Their variances are $D_v/W_v$ and $C_v/W_v$. Rearrangement gives
\eqref{prob:dag:eq:dag-required-merge-information}.
\end{proof}

The quadratic ledger and entropy ledger now have identical signs:
\begin{equation}
 \begin{aligned}
 \text{terminal spread}
 &=\text{split expenditure}-\text{merge credit},\\
 \text{state information}
 &=\text{split entropy}-\text{merge entropy}.
 \end{aligned}
 \label{prob:dag:eq:dag-energy-entropy-parallel}
\end{equation}
\subsection{Repeated diamonds: one graph end and a Cantor route boundary}

Split unit load equally to contacts $\pm a_1$, merge it into a central
vertex, and repeat with amplitudes $a_2,a_3,\ldots$.

\begin{proposition}[Repeated-diamond identities]
\label{prob:dag:prop:repeated-diamond-identities}
After $n$ diamonds,
\begin{align}
 \sum D_v
 &=\sum_{j=1}^na_j^2,
 &
 \sum C_v
 &=\sum_{j=1}^na_j^2,
 \label{prob:dag:eq:diamond-energy-cancellation}\\
 \sum W_vh_v^+
 &=n\log2,
 &
 \sum W_vh_v^-
 &=n\log2.
 \label{prob:dag:eq:diamond-entropy-cancellation}
\end{align}
At every central cut, the live second moment and state entropy are both zero.
Nevertheless the route boundary is the Bernoulli product space
$\{\pm1\}^{\N}$ with its fair product measure, while the graph has only one
end because the two branches reunite after every split.
\end{proposition}

\begin{proof}
Each central split has variance $a_j^2$ and entropy $\log2$.  Each subsequent
merge has the same incoming variance and parent entropy.  The identities
follow from \cref{prob:dag:thm:dag-convex-ledger,prob:dag:thm:dag-entropy-ledger}.  Independent
left--right choices label the route boundary, while every pair of routes meets
again at all later central vertices and hence represents the same
undirected graph end.
\end{proof}

The graph-end compactification therefore collapses a nonatomic route
boundary, while zero net variance can conceal divergent gross energies.
Route data or consistent cut laws are needed to retain this distinction.
If $a_j\to0$, all contact paths converge to the origin despite their full
Bernoulli history; otherwise each path fails to converge. Spatial limits,
route information and gross dispersion remain distinct boundary data.

\subsection{When copying a force history preserves equilibrium}
A copy receiving a single incoming contact must balance about that contact,
although the original block balances about the average of all its contacts.

\begin{proposition}[Criterion for the proportional Markov unfolding]
\label{prob:r22:prop:markov-unfolding}
The proportional route unfolding preserves force and torque at every copy
if and only if every positive incoming contact at every reachable block $v$
acts at the same point $x_v$. Equivalently, all local incoming merge
variances vanish.
\end{proposition}
\begin{proof}
A copy with load $\ell$ arriving at $y$ has incoming moment $\ell y$.
Proportional division of the original outgoing forces and mass gives moment
$\ell x_v$. Equality at every positive incoming edge is necessary and
sufficient.
\end{proof}

A single block already shows the obstruction. The fair two-track construction
of Section~\ref{prob:capacity} realizes the following measures in a congruent
unit-mass stack. At its left terminal mixing block, the normalized incoming and outgoing laws are
\begin{equation}
 \alpha=\tfrac12\delta_{-1}+\tfrac12\delta_0,
 \qquad \beta=\delta_{-1/2}.\label{prob:r22:eq:unfolding-counterexample}
\end{equation}
Both means equal $-1/2$, but a copy arriving at $-1$ cannot balance at
$-1/2$. Even nonproportional splitting fails here: the incoming variance
exceeds the outgoing variance by $1/4$.

\subsection{The convex-order criterion when route probabilities may change}

For a block $v$, normalize its incoming contact measure and its outgoing
contact-plus-absorption measure to probabilities:
\begin{equation}
 \alpha_v=\frac1{W_v}\sum_{e\in\operatorname{in}(v)}f_e\delta_{y_e},
 \qquad
 \beta_v=\frac1{W_v}\left(m_v\delta_{c_v}+
       \sum_{e\in\operatorname{out}(v)}f_e\delta_{y_e}\right).
 \label{prob:r22:eq:unfolding-measures}
\end{equation}
At the root use $\alpha_o=\delta_{x_o}$. Write $\alpha\cx\beta$ when
$\int f\,d\alpha\le\int f\,d\beta$ for every convex $f$.

\begin{theorem}[Convex-order criterion for an abstract force-tree unfolding]
\label{prob:r22:thm:convex-unfolding}
A finite support DAG admits an abstract tree unfolding preserving every
aggregate edge force at its original contact point and every aggregate
absorbed mass at its original block centre if and only if
\begin{equation}
 \alpha_v\cx\beta_v\qquad\hbox{at every reachable block }v.
 \label{prob:r22:eq:unfolding-convex-order}
\end{equation}
Copies may carry nonnegative, unequally split masses. The history law may
change, and a nonoverlapping planar embedding of the copies is not asserted.
\end{theorem}
\begin{proof}
In any such tree, each copy receives its load at one incoming contact and
has the same outgoing barycentre. Combining copies therefore gives a
martingale coupling from $\alpha_v$ to $\beta_v$, so Jensen's inequality
proves necessity.

For completeness, the finite martingale-coupling criterion is the finite
case of Strassen's theorem \cite{Strassen}. Let
$\alpha=\sum_i\alpha_i\delta_{x_i}$ and
$\beta=\sum_j\beta_j\delta_{z_j}$. Seek $\pi_{ij}\ge0$ with row sums
$\alpha_i$, column sums $\beta_j$, and
$\sum_j\pi_{ij}(z_j-x_i)=0$. The finite alternative theorem for linear
inequalities reduces feasibility to the following: whenever
\[
 A_i+B_j+\langle C_i,z_j-x_i\rangle\ge0\quad\hbox{for every }i,j,
\]
one must have $\sum_i\alpha_iA_i+\sum_j\beta_jB_j\ge0$.
Set $f(z)=\max_i\{-A_i-\langle C_i,z-x_i\rangle\}$. Then $B_j\ge f(z_j)$ and
$A_i\ge-f(x_i)$, so convex order proves the required inequality.
Thus a martingale coupling exists at each block.

Disintegrate that coupling according to the incoming contact. For every
arriving tree copy, distribute its load among absorption at $c_v$ and the
outgoing edges by this conditional law, distinguishing outcome labels even
when positions coincide. The conditional mean equals its incoming point,
so each copy balances. Aggregating the copies reproduces the prescribed
outgoing forces and absorbed masses. Induction over the finite levels
constructs the tree.
\end{proof}

The test $f(x)=x^2$ rules out the preceding example. Preserving the full
route law instead requires translating the copies.

\subsection{Translating copies to retain the route history}
Translate each child copy until its resultant meets the incoming contact.
Its centre and outgoing contacts move together, preserving torque. Iteration
gives a balanced route tree whose accumulated translations record merging.

\begin{proposition}[Translated route-faithful realization]\label{prob:translated}
Every DAG in this model has a balanced route-prefix tree with its
original route law.  Copies are independent horizontal translations of the
original footprints, with proportionally divided masses and forces.  The
construction preserves aggregate masses, edge-force magnitudes, and their
aggregate first spatial moments.  It need not preserve original contact
points, unit copy masses, or same-row nonoverlap.
\end{proposition}

\begin{proof}
A route prefix $\gamma$ ending at $v$ carries
$\ell_\gamma=W_o\prod_{e\in\gamma}(f_e/W_{\mathrm{parent}(e)})$.
Set $z_o=x_o$ and recursively put
\[
 z_{\gamma e}=z_\gamma+y_e-x_v,
 \qquad b_\gamma=z_\gamma-x_v.
\]
Give the copy footprint $K_v+b_\gamma$, centre $c_v+b_\gamma$, mass
$\ell_\gamma m_v/W_v$, and outgoing force $\ell_\gamma f_e/W_v$ at
$y_e+b_\gamma$.  That contact belongs to its parent footprint and equals
$z_{\gamma e}=x_u+b_{\gamma e}$, so it also belongs to the child footprint.
Force balance is immediate; torque is
\[
 \frac{\ell_\gamma}{W_v}
 \left[m_v(c_v+b_\gamma)+\sum_ef_e(y_e+b_\gamma)\right]
 =\ell_\gamma(x_v+b_\gamma)=\ell_\gamma z_\gamma.
\]
Routing probabilities are unchanged. To check aggregate first moments,
write
\[
 \bar b_v=\frac1{W_v}\sum_{\gamma\text{ ending at }v}
             \ell_\gamma b_\gamma.
\]
At the root $\bar b_o=0$. If every parent has $\bar b_v=0$, the
recursion for a copy arriving along $e:v\to u$ gives
\[
 \bar b_u=\frac1{W_u}\sum_{e:v\to u}f_e
                 (\bar b_v+y_e-x_u)=0
\]
by the incoming moment equation at $u$. Induction proves $\bar b_v=0$
at every vertex. Thus the copies of mass $m_v$ retain aggregate first
moment $m_vc_v$, and the copies of an edge force $f_e$ retain first
moment $f_ey_e$. This proves the asserted preservation.
\end{proof}

Shapes and diameters are preserved. So is clearance when all original
incident contacts lie in a prescribed convex inner core, since child
resultants are convex combinations of those contacts. Copies can overlap
within a row; this is an abstract support-tree realization.

Let $\mathcal F_n$ record the full stopped history.  Let $S_n$ be its original
coarse state, retaining absorbed labels forever, and let $X_n=x_v$ on a live
vertex or $X_n=c_v$ on absorption.  Define $Z_0=x_o$ and increments
\[
 A_{n+1}=\begin{cases}
 y_e-x_v,&e:v\to u\text{ is selected},\\
 c_v-x_v,&\text{absorption at }v,\\
 0,&\text{already absorbed},
 \end{cases}
 \qquad Z_n=x_o+\sum_{j\le n}A_j.
\]
Local balance centres $A_{n+1}$, making $Z_n$ a martingale. Record the
incoming contact's displacement from the child resultant by
\[
 B_{n+1}=\begin{cases}
 y_e-x_u,&e:v\to u\text{ is selected},\\
 0,&\text{on or after absorption},
 \end{cases}
 \qquad T_n=\sum_{j\le n}B_j.
\]
At each transition the two increments satisfy
$A_{n+1}=(X_{n+1}-X_n)+B_{n+1}$. Summation gives
$Z_n=X_n+T_n$. Thus $T_n$ is both a sum of merge displacements and the
translation of the current copy.

\begin{proposition}[Conditional barycentre and variance identities]\label{prob:lift-identities}
For every finite cut,
\begin{align*}
 \E[T_n\mid S_n]&=0,& \E[Z_n\mid S_n]&=X_n,\\
 \E\|Z_n-x_o\|^2&=\frac1{W_o}\sum_{|v|<n}D_v,&
 \E\|T_n\|^2&=\frac1{W_o}\sum_{1\le|v|\le n}C_v.
\end{align*}
In particular, the original cut law is convex-dominated by the translated
martingale law, and cumulative merge energy is the mean squared
translation cost.
\end{proposition}

\begin{proof}
On a live vertex, $T_n$ is the translation $b_\gamma$ of its route copy,
so the induction in Proposition~\ref{prob:translated} gives
$\E[T_n\mid S_n=v]=\bar b_v=0$. Absorption at $v$ has the same
probability for every prefix ending there and leaves the translation
unchanged. Its conditional mean is therefore zero as well; previously
absorbed labels stay fixed. Since $Z_n=X_n+T_n$, both conditional
barycentre identities follow.

The martingale increments have total expected squared norm
$W_o^{-1}\sum_{|v|<n}D_v$.  For translation increments, the cross term
$\E\langle T_n,B_{n+1}\rangle$ vanishes by conditioning on the live parent
and its selected edge.  Also
$\E\|B_{n+1}\|^2=W_o^{-1}\sum_{|u|=n+1}C_u$.
Summing proves the variance identities. Finally, conditional Jensen gives
convex domination.
\end{proof}

Orthogonality of $T_n$ to functions of $S_n$ recovers the original ledger:
\[
 W_o\E\|X_n-x_o\|^2
 =\sum_{|v|<n}D_v-\sum_{1\le|v|\le n}C_v.
\]
Thus translations vanish at every cut if and only if all $C_v=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,>=Latex,
 every node/.style={font=\small},
 state/.style={circle,draw=inkblue,fill=white,inner sep=3pt},
 route/.style={->,draw=inkblue,thick}]
 \node[font=\small\bfseries] at (2.1,4.3) {one physical merge};
 \node[font=\small\bfseries] at (8.3,4.3) {two translated copies};
 \node[state] (o) at (2.1,0) {$0$};
 \node[state] (l) at (.8,1.7) {$-a$};
 \node[state] (r) at (3.4,1.7) {$a$};
 \node[state] (m) at (2.1,3.4) {$0$};
 \draw[route] (o)--node[left] {$1/2$}(l);
 \draw[route] (o)--node[right] {$1/2$}(r);
 \draw[route] (l)--node[sloped,above] {$y=-a$}(m);
 \draw[route] (r)--node[sloped,above] {$y=a$}(m);
 \node[anchor=west,text=warmorange] at (2.55,3.4) {$X_2=0$};
 \node[state] (oo) at (8.3,0) {$0$};
 \node[state] (ll) at (7,1.7) {$-a$};
 \node[state] (rr) at (9.6,1.7) {$a$};
 \node[state] (ml) at (7,3.4) {$-a$};
 \node[state] (mr) at (9.6,3.4) {$a$};
 \draw[route] (oo)--node[left] {$1/2$}(ll);
 \draw[route] (oo)--node[right] {$1/2$}(rr);
 \draw[route] (ll)--node[left] {$A_2=0$}(ml);
 \draw[route] (rr)--node[right] {$A_2=0$}(mr);
 \node[text=warmorange,above] at (7,3.65) {$T_2=-a$};
 \node[text=warmorange,above] at (9.6,3.65) {$T_2=a$};
 \node[align=center] at (5.2,-1.05)
   {$\displaystyle Z_2=X_2+T_2,\qquad
      \E[T_2\mid S_2]=0,\qquad \E T_2^2=a^2$};
 \node[align=center] at (5.2,-2.15)
   {$\displaystyle H(\Gamma_2\mid S_2)=\log 2,\qquad
      \frac{\E T_2^2}{H(\Gamma_2\mid S_2)}=\frac{(2a)^2}{4\log 2}$};
\end{tikzpicture}
\caption{Why the lift needs translations. At the physical merge, equal
forces act at $-a$ and $a$, whose resultant is zero. Each copied child must
instead keep the particular incoming contact as its resultant. Its
translation is therefore $-a$ or $a$. The second lifted increment vanishes
because each branch sends force at its own centre. The displayed expectations
use the fair routing law, with absorption omitted or conditioned away.
The incoming contact diameter is $2a$, so this single merge attains the
entropy--variance constant. This is a diagram of states and contacts;
translated footprints may overlap.}
\label{prob:fig:lift-diamond}
\end{figure}

\subsection{The sharp linear information bound}

The sharp comparison starts with a fair binary law and extends by splitting
off one probability at a time.

\begin{lemma}\label{prob:entropy-variance}
For a finite probability vector $p$, using natural logarithms,
\[
 H(p)\ge2\log 2\left(1-\sum_i p_i^2\right).
\]
Consequently, a distribution supported in a set of diameter $L$ has variance
at most $L^2H(p)/(4\log 2)$.  This constant is sharp.
\end{lemma}

\begin{proof}
Zero weights can be discarded. For a binary law the assertion is
$h(t)\ge4\log 2\,t(1-t)$.
Writing $x=2t-1$, use
\[
 h((1+x)/2)=\log 2-\sum_{k\ge1}\frac{x^{2k}}{2k(2k-1)},
 \qquad \sum_{k\ge1}\frac1{2k(2k-1)}=\log 2.
\]
The difference from $\log 2(1-x^2)$ is a sum of nonnegative multiples of
$x^2-x^{2k}$.  For general $p$, split off weight $t$, with remaining weight
$q=1-t$ and normalized law $r$.  Induction gives
\[
 H(p)=h(t)+qH(r)
 \ge2\log 2\left[2tq+q(1-\sum_i r_i^2)\right]
 \ge2\log 2\left(1-t^2-q^2\sum_i r_i^2\right).
\]
The last inequality uses $q\ge q^2$ and $1-\sum_i r_i^2\ge0$.
For points $z_i$, the variance identity gives
\[
 \frac12\sum_{i,j}p_ip_j\|z_i-z_j\|^2
 \le\frac{L^2}{2}(1-\sum_i p_i^2)
 \le\frac{L^2}{4\log 2}H(p).
\]
Two equal weights at distance $L$ attain equality.
\end{proof}

A fair merge across distance $L$ loses one bit and has variance $L^2/4$;
the lemma bounds every incoming distribution by this ratio.

\begin{theorem}[Sharp information bound for the translated lift]
\label{prob:sharp-information}
Suppose every footprint through level $n$ has diameter at most $L$, and use
the canonical route law with absorption retained in the state $S_n$. Then
\[
 \boxed{\E\|Z_n-X_n\|^2
 \le\frac{L^2}{4\log 2}H(\Gamma_n\mid S_n).}
\]
The coefficient is sharp.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{prob:entropy-variance} to every incoming contact distribution, multiply by its visit probability $W_v/W_o$, and sum the merge-energy and backward-entropy identities. Fair endpoint diamonds have equality at each merge, which proves sharpness.
\end{proof}

The nonlinear local bound $(L_v^2/2)(1-e^{-h_v^-})$ remains useful when smaller.
In the Pascal construction of Theorem~\ref{prob:mat:thm:exact-pascal-stack},
all incoming contacts at a block coincide, so $C_v=0$ while the block
still merges different histories. Repeated fair diamonds of amplitude
$L/2$ attain the global linear bound at their central cuts.

The conclusion also localizes to a specified live endpoint $v$:
\[
 \E[\|Z_n-x_v\|^2\mid S_n=v]
 =\E\left[\sum_{j=1}^n\frac{C_{S_j}}{W_{S_j}}
             \,\middle|\,S_n=v\right]
 \le\frac{L^2}{4\log 2}H(\Gamma_n\mid S_n=v).
\]
Conditioned on $S_n=v$, the reversed history uses the incoming edge law
$f_e/W_u$. Hence each merge increment is centred given its future, with
conditional variance $C_u/W_u$, and distinct increments are orthogonal.
The reverse entropy chain rule gives the same sum with $h_u^-$ in place of
$C_u/W_u$; apply the local sharp bound. No infinite-energy hypothesis is
needed for this finite-cut conclusion.

\subsection{Finite gross energy and the original spatial boundary}

The correction $T_n$ has increments centred conditional on the future.
This reverse martingale structure gives almost-sure convergence.

\begin{lemma}[Convergence of the merge correction]\label{prob:merge-convergence}
If $\sum_vC_v<\infty$, then $T_n$ converges both in $L^2$ and almost surely.
\end{lemma}

\begin{proof}
Let $E_j$ record the edge, absorption, or frozen choice at transition $j$.
Define decreasing sigma fields
\[
 \mathcal G_n=\sigma(S_n,E_{n+1},S_{n+1},E_{n+2},S_{n+2},\ldots).
\]
The increment $B_j$ is $\mathcal G_{j-1}$-measurable, and
$\E[B_j\mid\mathcal G_j]=0$.  Indeed, past and future are conditionally
independent given the current state.  At a live child the backward edge law
is $f_e/W_u$ with contact barycentre $x_u$; at an absorbed state the increment
vanishes.  Thus the increments are reverse martingale differences.  For
$i<j$, $B_j$ is $\mathcal G_i$-measurable, proving orthogonality.  Moreover
\[
 \E\|B_j\|^2=\frac1{W_o}\sum_{|u|=j}C_u.
\]
Finite merge energy therefore gives an $L^2$ sum $T_\infty$.

Continuity of conditional expectation in $L^2$ now gives
\[
 R_n:=\E[T_\infty\mid\mathcal G_n]
 =\sum_{j>n}B_j=T_\infty-T_n.
\]
Terms with $j\le n$ have conditional mean zero; future terms are measurable.
The reverse martingale convergence theorem makes $R_n$ converge almost surely
to its tail conditional expectation.  But
\[
 \E\|R_n\|^2=\frac1{W_o}\sum_{|v|>n}C_v\longrightarrow0.
\]
Its almost-sure limit is therefore zero.  This proves the asserted almost-sure
convergence as well as the already obtained $L^2$ convergence.
\end{proof}

\begin{theorem}[Finite-energy boundary theorem for coalescing DAGs]\label{prob:finite-energy}
If $\sum_vD_v<\infty$, then the original resultant process $X_n$ converges
almost surely and in $L^2$.  Its limit is $c_v$ on absorption at $v$ and a
square-integrable spatial boundary map $b$ on escape routes.  With route
boundary measure $\nu$,
\begin{align*}
 W_ox_o&=\sum_vm_vc_v+\int b\,d\nu,\\
 \sum_vD_v-\sum_vC_v
 &=\sum_vm_v\|c_v-x_o\|^2+\int\|b-x_o\|^2\,d\nu.
\end{align*}
Equivalently, finite gross split energy means finite gross merge energy
together with bounded original cut second moments.
\end{theorem}

\begin{proof}
The finite-cut ledger gives cumulative $C\le D$, so total merge energy is
finite.  The lifted $Z_n$ is an $L^2$-bounded martingale and converges almost
surely and in $L^2$.  The lemma gives the same convergence for $T_n$, hence
for $X_n=Z_n-T_n$.  The route law identifies absorption and boundary parts;
passing to first and second moments proves the formulas.  Conversely,
finite total $C$ and bounded cut second moments bound cumulative $D$ by the
same ledger.
\end{proof}

The terminal conditional expectation is
$x_v=\E[Z_\infty\mid S_n=v]$. In general $X_n$ is not a martingale,
and $X_\infty$ cannot replace $Z_\infty$ in this identity.

Repeated diamonds show both the power and limits of the theorem.  At central
cuts their original position is zero, whereas the translated tree has
\[
 Z_{2n}=T_{2n}=\sum_{j=1}^n\varepsilon_ja_j
\]
for independent fair signs.  The Bernoulli-series tree of Section~\ref{prob:tree:sec:boundary-loads} is
therefore the translated unfolding of the repeated-diamond construction.  Square-summable
amplitudes permit a nontrivial lifted boundary law, a point-valued original
spatial boundary, infinitely many route bits, and finite equal split and
merge energies.  If $a_j\to0$ but $\sum a_j^2=\infty$, the original positions
still converge while gross energy diverges.  Original convergence alone is
therefore weaker than the finite-energy condition.

\subsubsection{Uniform clearance and atomic routes}

The distinction between a limiting position and a full route tail requires
fine spatial resolution. Uniform clearance gives a geometric obstruction.

\begin{theorem}[Uniform clearance forces atomic state routes]
\label{prob:uniform-clearance-tail}
Suppose a stack has finitely many blocks in each row, convex footprints with disjoint interiors
within each row, and finite gross split energy. Assume escape has positive
probability and that every positive incoming block contact, from some row
onwards, has clearance at least $\varepsilon>0$ in its receiving footprint.
Under the escape-conditioned law,
\begin{equation}
 \bigcap_{N\ge1}\sigma(S_n:n\ge N)=\sigma(X_\infty)
 \label{prob:clearance-tail}
\end{equation}
after completion, and the complete physical state-route law is countably
atomic. The spatial limit is supported on a $2\varepsilon$-separated set;
its support is finite if all footprints lie in one common compact region.

If every contact increment is determined by the consecutive physical
vertices, the lifted boundary law is countably atomic as well.
\end{theorem}

\begin{proof}
The incoming resultant $x_v$ is a convex combination of its contact
positions. For $\|b\|<\varepsilon$, each contact plus $b$ lies inside
the receiving footprint, so convexity puts $x_v+b$ there too.
Disjoint row interiors imply
$\|x_v-x_w\|\ge2\varepsilon$ for distinct states in the same row.

Write $\delta=2\varepsilon$. For each row choose the nearest state
position to $x$, breaking ties in a fixed order, and denote the resulting
Borel selector by $s_n^*(x)$. The finite-energy theorem gives
$X_n\to X_\infty$ on escape. Once
$\|X_n-X_\infty\|<\delta/3$, every other row position is farther than
$2\delta/3$ from the limit. Hence
\begin{equation}
 S_n=s_n^*(X_\infty)\quad\text{for all sufficiently large }n.
 \label{prob:clearance-suffix}
\end{equation}
A raw tail event has the same value on any finite-prefix modification
of a path, so its value is determined by $s^*(X_\infty)$.
For a completed tail event, take the limsup of representatives in the
successive raw tails. The reverse inclusion in
\eqref{prob:clearance-tail} follows by taking the limit of $X_n$.

Two convergent paths cannot have distinct limits at distance less than
$\delta$: their sufficiently late row positions would be distinct and
closer than $\delta$. Thus the set of limits on a probability-one
convergence set is $\delta$-separated. Such a subset of Euclidean space
is countable, and a compact region contains only finitely many of its
points. Given any limit $x$, \eqref{prob:clearance-suffix} restricts the
path to countably many finite-prefix modifications of $s^*(x)$.
This proves atomicity. When contact increments are determined by the
state route, its lifted limit is a measurable image of that atomic law.
\end{proof}

The theorem concerns live physical vertices. Retaining separate random
labels for parallel contact atoms can add information invisible to the
state route. Absorbing block identities also require the stated escape
conditioning: a one-column stack can have a random stopping depth and
constant spatial coordinate.

Consequently a nonatomic process decoded from physical row states,
with finite gross energy, requires contact clearances with no positive
uniform lower bound. The shrinking construction of
\cref{prob:finite-energy-universal} realizes precisely this possibility.
The noisy-limit theorem in \cref{prob:empirical-noise-limit} also shows
that, under its noise hypotheses, the whole state tail in
\eqref{prob:clearance-tail} is recoverable.

The boundary sections classify $(X_\infty,Z_\infty)$: physical position after
merging paired with accumulated martingale displacement.

\section{A transport polytope made of blocks}
\label{part:boundary}
\label{tr:finite}

The force equations are linear when the contact sites and the block masses
have been fixed. Their solutions therefore form a polytope. A second
polytope appears in probability: the set of all martingale couplings of two
finite distributions. This section constructs a single mechanical system
whose equilibrium polytope is affinely isomorphic to that probabilistic polytope.

The construction starts with a coupling table. Its columns become one row
of strips and its rows become another; the entry $p(x,z)$ becomes the
force at their crossing. This already realizes a chosen coupling. To keep
the same geometry for every coupling, two small contact offsets fix the
intermediate loads, and a simplex of balancing blocks absorbs the changing
transverse moment. The hard step is to show that every equilibrium of the resulting
stack comes from a coupling. Otherwise the mechanical optimization would
have extra feasible points.

\subsection{Convex order and finite martingale couplings}

For probability measures $\mu,\nu$ on $\mathbb R^k$ with finite first moments,
write $\mu\preceq_{\mathrm{cx}}\nu$ if
\[
 \int\varphi\,d\mu\leq\int\varphi\,d\nu
\]
for every convex function for which these integrals exist. Affine functions
show that the two means must agree. Let $\Pi(\mu,\nu)$ be the set of
all joint laws with these marginals. A martingale coupling is a joint law
$p$ of $(X,Z)$ with these marginals and
$\mathbb E[Z\mid X]=X$. We denote the set of such couplings by
$\Pi_M(\mu,\nu)$. With finite supports its defining equations are
\begin{equation}\label{tr:coupling_equations}
 p(x,z)\geq0,\qquad
 \sum_zp(x,z)=\mu(x),\qquad
 \sum_xp(x,z)=\nu(z),\qquad
 \sum_z zp(x,z)=x\mu(x).
\end{equation}

\begin{proposition}[Convex-order criterion]\label{tr:strassen}
For compactly supported probability measures on $\mathbb R^k$,
$\Pi_M(\mu,\nu)$ is nonempty
if and only if $\mu\preceq_{\mathrm{cx}}\nu$.
\end{proposition}
\begin{proof}
Conditional Jensen proves necessity. For finite supports, sufficiency is the
martingale-coupling argument proved by Farkas duality in
Theorem~\ref{prob:r22:thm:convex-unfolding}, applied to
\eqref{tr:coupling_equations}.

For compact supports, use a cubical grid of mesh tending to zero.
Replace $\mu$ in each positive-mass cell by its conditional barycentre,
giving a finite law $\mu_n\preceq_{\mathrm{cx}}\mu$. Replace each
point under $\nu$ by the vertices of its grid cube with barycentric
weights, giving $\nu\preceq_{\mathrm{cx}}\nu_n$. Both replacements
move points by at most a cell diameter. Thus
\[
 \mu_n\preceq_{\mathrm{cx}}\mu
 \preceq_{\mathrm{cx}}\nu\preceq_{\mathrm{cx}}\nu_n.
\]
The finite case gives couplings $p_n\in\Pi_M(\mu_n,\nu_n)$ in one
fixed compact box. Pass to a weakly convergent subsequence. Its limit
has marginals $\mu,\nu$, and the identities
\[
 \int f(x)(z-x)\,p_n(dx,dz)=0
\]
pass to the limit for every continuous $f$. These tests determine the
conditional mean, so the limit is a martingale coupling.
\end{proof}

This is the compact form of Strassen's martingale theorem
\cite{Strassen}. The finite proof identifies the optimization variables
before any blocks are placed, and the approximation argument will also
be used when the prescribed marginals have continuous parts.

We first draw the construction for scalar laws. Translate and scale the
two supports by one common affine map so that their common mean is zero
and both lie in $[-1/8,1/8]$. The inverse map
recovers the original scalar variables. For a coupling $p$, set
\[
 m(z)=\mathbb E[X\mid Z=z],\qquad v=\mathbb E[X^2].
\]
The identities
\begin{equation}\label{tr:reverse_moments}
 \mathbb E[m(Z)]=0,\qquad
 \mathbb E[Zm(Z)]=\mathbb E[XZ]=v
\end{equation}
will balance the auxiliary coordinate.

\subsection{Crossed strips realize a chosen coupling}

\begin{theorem}[Finite-cut realization]\label{tr:three_rows}
Every finitely supported scalar martingale coupling has, after common
affine normalization, a realization at a designated cut of a finite closed
stack in two horizontal coordinates. The masses are positive, the
rectangular footprints lie in a unit square, their interiors are disjoint
within each row, and every used block-to-block contact has positive clearance. The stack
uses $1+|\operatorname{supp}\nu|+|\operatorname{supp}\mu|$ blocks in three
rows. The first coordinates of the physical and canonical lifted positions,
conditioned on reaching the top row, have the prescribed joint law.
\end{theorem}
The two horizontal coordinates have separate jobs. One distinguishes the
$z$-blocks within their row, and the other distinguishes the $x$-blocks.
Their crossing permits a contact for every entry of the coupling table.

\begin{proof}
Fix $0<s<1$ and put $t=\sqrt{s}$. Use the following blocks:
\begin{center}
\begin{tabular}{llll}
\toprule
Row & Centre & Incoming load & Mass\\
\midrule
0 & $(0,0)$ & $1$ & $1-t$\\
1, indexed by $z$ & $(z,m(z))$ & $t\nu(z)$ & $(t-s)\nu(z)$\\
2, indexed by $x$ & $(x,x)$ & $s\mu(x)$ & $s\mu(x)$\\
\bottomrule
\end{tabular}
\end{center}
The root is the unit square. The middle footprints are vertical rectangles
with long side $3/4$ and short side $w$; the top footprints are horizontal
rectangles with the same side lengths. Here
\[
 w=\min\{1/16,\Delta_X/4,\Delta_Z/4\},
\]
where $\Delta_X,\Delta_Z$ are the smallest gaps between distinct support
points, with a singleton gap interpreted as infinity.

Send $t\nu(z)$ from the root to the $z$-block at $(z,m(z))$, and send
$sp(x,z)$ from that block to the $x$-block at $(z,x)$. At the middle block,
\[
 (t-s)\nu(z)(z,m(z))+s\sum_xp(x,z)(z,x)
 =t\nu(z)(z,m(z)).
\]
At the top block, the martingale equation gives
\[
 s\sum_zp(x,z)(z,x)=s\mu(x)(x,x).
\]
The root balances by \eqref{tr:reverse_moments}. All masses are positive
and their sum is one, so the construction is closed above the table.

The narrow intervals in each row are disjoint. Every centre coordinate
has absolute value at most $1/8$; hence every long side lies in the unit
square. A used contact is centred in the appropriate short direction, and
its long-direction distance from the centre is at most $1/4$. Its
clearance is therefore at least $w/2$.

The probability of reaching the top is $s$, and the probability of the
route $z\to x$ is $sp(x,z)$. Along that route the canonical lifted
positions are $(z,m(z))$ and $(z,x)$, whereas the physical top position is
$(x,x)$. Their first-coordinate pair is $(x,z)$, as required.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=4.7,>=Latex]
 \draw[rounded corners=2pt,fill=blue!3,draw=blue!45] (-.5,-.5) rectangle (.5,.5);
 \foreach \z in {-.28,0,.28}{
  \filldraw[fill=blue!12,draw=blue!70] (\z-.045,-.43) rectangle (\z+.045,.43);
 }
 \foreach \x in {-.22,.22}{
  \filldraw[fill=orange!16,draw=orange!80!black,fill opacity=.75] (-.43,\x-.045) rectangle (.43,\x+.045);
  \foreach \z in {-.28,0,.28}{\fill (\z,\x) circle (.008);}
 }
 \node[anchor=west,align=left,font=\small] at (.58,.28) {middle row: narrow in $z$};
 \node[anchor=west,align=left,font=\small] at (.58,.08) {top row: narrow in $x$};
 \draw[->] (.57,-.13)--(.29,-.22);
 \node[anchor=west,align=left,font=\small] at (.58,-.15) {contact $(z,x)$\\force $sp(x,z)$};
 \node[font=\small] at (0,-.59) {plan view; the two colours occupy different heights};
\end{tikzpicture}
\caption{Crossed strips turn a coupling table into contact forces. The
two coordinates separate blocks within their own rows while allowing every
required middle-to-top contact. The diagram illustrates the incidence
pattern; the proof specifies the normalized dimensions.}
\label{tr:crossed_figure}
\end{figure}

\begin{remark}[What the cat is allowed to optimize]
For a chosen coupling, the middle blocks can move with the conditional
means $m(z)$. The next theorem fixes their positions. The cat may then
choose a feasible force pattern, but moving a block would change the
optimization problem. This is a restrictive set of laboratory rules for
an animal whose main contribution so far has been moving things.
\end{remark}

The intermediate centres depend on $p$ through $m(z)$. To represent all
couplings with one geometry, we must make these centres independent of
the coupling and allow balancing forces to absorb the changing second
moments.

\subsection{One fixed geometry for the entire polytope}

\begin{theorem}[Equilibrium polytope]\label{tr:polytope}
Let $\mu,\nu$ be finitely supported probability measures on
$\mathbb R^k$ in convex order, where $k\geq1$. There is a four-row
stack in $2k$ horizontal coordinates, with fixed positive masses and
fixed contact sites, whose complete polytope of nonnegative force
equilibria at those sites is affinely isomorphic to $\Pi_M(\mu,\nu)$.

After common affine normalization the footprints lie in a unit cube,
have disjoint interiors within each row, and have positive clearance at
every prescribed contact. The stack has
\[
 k+2+2|\operatorname{supp}\nu|+|\operatorname{supp}\mu|
\]
blocks, total mass one and root load one, with no load at infinity.
The coupling is the law of the first $k$ coordinates at the designated
target cut, conditioned on reaching that cut.
\end{theorem}

The prescribed sites are part of the mechanical data, alongside the
masses and footprints. A feasible point assigns a nonnegative force to
each site. The theorem identifies the whole set of assignments,
including its faces and extreme points. The number of rows stays four
as the supports and the dimension grow.

\paragraph{Why the offsets matter.}
A strip with all its contacts aligned would leave its total load free.
Moving one contact a short distance gives torque balance a second,
independent equation. The first offset fixes the load entering each
column; the second fixes how much reaches the target row. Once these
loads are forced, the remaining equations are the row sums, column sums
and conditional means of a martingale coupling.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \begin{scope}[shift={(2.4,1.5)}]
  \filldraw[fill=inkblue!8,draw=inkblue] (-2.0,0) rectangle (2.0,.8);
  \draw[inkblue,very thick,->] (1.125,-1.35)--(1.125,-.06);
  \node[below,text=inkblue] at (1.125,-1.35) {$A_z$};
  \draw[warmorange,very thick,->] (1.5,2.0)--(1.5,.86);
  \node[above,text=warmorange] at (1.5,2.0) {$W_z$};
  \draw[warmorange,thick,->] (0,.4)--(0,-.7);
  \node[below,text=warmorange] at (0,-.7) {$m=\nu(z)/5$};
  \fill[inkblue] (1.125,0) circle (1.6pt);
  \fill[warmorange] (1.5,.8) circle (1.6pt);
  \fill[warmorange] (0,.4) circle (1.6pt);
  \node[above,font=\small] at (0,.8) {$p_z+4\epsilon$};
  \node[below,font=\small] at (1.0,-.15) {$p_z+\epsilon$};
  \node[above,font=\small] at (1.6,.86) {$p_z$};
 \end{scope}
 \node[anchor=west,align=left] at (7.2,3.0)
  {$A_z=m+W_z$};
 \node[anchor=west,align=left] at (7.2,2.0)
  {$A_z\epsilon=4m\epsilon$};
 \draw[->,inkblue,thick] (8.8,1.5)--(8.8,.9);
 \node[anchor=west,align=left,text=inkblue] at (7.2,.3)
  {$A_z=4m,\quad W_z=3m$};
\end{tikzpicture}
\caption{A contact offset fixes a load. Taking moments about $p_z$
removes $W_z$ from the torque equation. Since $\epsilon\ne0$, the
remaining equation fixes the incoming load at four times the block mass.
The second offset repeats this mechanism to fix the target outflow.
Offsets are enlarged for readability; the construction takes
$\epsilon=-w/64$.}
\label{tr:offset_figure}
\end{figure}

\paragraph{Why the balancing blocks stay fixed.}
In dimension one, two balancing blocks cancel the changing transverse
moment. In dimension $k$, their place is taken by the $k+1$ vertices
of a simplex. Their incoming forces depend on the coupling, but their
centres depend only on
\begin{equation}\label{tr:reverse_covariance}
 \mathbb E[Zm(Z)^\top]=\mathbb E[ZX^\top]
 =\mathbb E[XX^\top]=:\Sigma,
 \qquad m(z)=\mathbb E[X\mid Z=z].
\end{equation}
The martingale identity fixes this cross moment. This is what lets one
geometry accommodate every feasible coupling.

\begin{proof}
\textit{A simplex for the transverse forces.}
Normalize the common mean to zero and both supports into the Euclidean
ball of radius $b=1/(8k)$. Choose vertices $a_0,\ldots,a_k$ of a
regular simplex centred at zero, with circumradius $R=1/4$. Its
barycentric coordinates are
\begin{equation}\label{tr:simplex_weights}
 \ell_i(y)=\frac{1+k\langle a_i,y\rangle/R^2}{k+1},\qquad
 \sum_i\ell_i(y)=1,\qquad \sum_i\ell_i(y)a_i=y.
\end{equation}
Since $\|m(z)\|\leq b$, every $\ell_i(-m(z))$ is at least
$1/[2(k+1)]$.

\textit{Geometry and forces.}
Let $e$ be the first coordinate vector in $\mathbb R^k$. Choose
$0<w\leq1/16$ no larger than one quarter of each positive sup-norm
separation within $\operatorname{supp}\nu$ and within
$\operatorname{supp}\mu\cup\{a_0,\ldots,a_k\}$. The latter set has
no collisions because $\|x\|\leq b<R=\|a_i\|$. Set
\begin{equation}\label{tr:offsets}
 \delta=-w/8,\quad \epsilon=-w/64,\quad
 p_z=z+(\delta/3)e,\quad q_z=p_z+\epsilon e,\quad
 d_z=p_z+4\epsilon e.
\end{equation}
The four rows contain the following blocks:
\begin{center}
\begin{tabular}{lll}
\toprule
Block & Centre & Mass\\
\midrule
Root & $(0,0)$ & $1/5$\\
$U_z$ & $(d_z,0)$ & $\nu(z)/5$\\
$V_z$ & $(z,0)$ & $\nu(z)/5$\\
$T_x$ & $(x,x)$ & $\mu(x)/5$\\
$B_i$ & $(\delta e-k\Sigma a_i/R^2,a_i)$ & $1/[5(k+1)]$\\
\bottomrule
\end{tabular}
\end{center}
The root receives force one at
\begin{equation}\label{tr:root_resultant}
 x_o=\bigl(\tfrac45(\delta/3+\epsilon)e,0\bigr).
\end{equation}
Its $e$ coordinate lies inside the table half-space. Prescribe the sites
\begin{equation}\label{tr:sites}
\begin{array}{ll}
 o\to U_z:(q_z,0),&U_z\to V_z:(p_z,0),\\
 V_z\to T_x:(z,x),&V_z\to B_i:(z+\delta e,a_i).
\end{array}
\end{equation}
For $p\in\Pi_M(\mu,\nu)$, assign
\begin{align}
 f_{oU_z}&=\tfrac45\nu(z),& f_{U_zV_z}&=\tfrac35\nu(z),&
 f_{V_zT_x}&=\tfrac15p(x,z),\label{tr:main_forces}\\
 f_{V_zB_i}&=\tfrac15\nu(z)\ell_i(-m(z)).
 \label{tr:balance_forces}
\end{align}
The balancing forces are positive, sum to $\nu(z)/5$, and have
transverse moment $-\nu(z)m(z)/5$. They therefore cancel the target
moment at $V_z$. The first-coordinate balance at the two middle blocks
reduces, in the direction $e$, to
\[
 \tfrac45\epsilon=\tfrac15(4\epsilon),\qquad
 \tfrac35(\delta/3)=\tfrac15\delta.
\]
All other coordinates cancel without an offset.

At $B_i$ the incoming mass is $1/[5(k+1)]$, since
$\mathbb E m(Z)=0$. Its first-coordinate moment is
\[
 \sum_z(z+\delta e)\tfrac15\nu(z)\ell_i(-m(z))
 =\frac{\delta e-k\Sigma a_i/R^2}{5(k+1)}
\]
by \eqref{tr:reverse_covariance}. The target equations are the coupling
equations, and the root equation is \eqref{tr:root_resultant}. Every
coupling thus gives an equilibrium.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 % Drawing scale: eight centimetres per auxiliary-coordinate unit.
 \coordinate (O) at (2.7,2.4);
 \coordinate (A0) at (4.7,2.4);
 \coordinate (A1) at (1.7,{2.4+sqrt(3)});
 \coordinate (A2) at (1.7,{2.4-sqrt(3)});
 \coordinate (M) at (2.95,{2.4+sqrt(3)/12});
 \draw[quietgray!35,dashed] (O) circle[radius=2];
 \filldraw[fill=inkblue!3,draw=inkblue,line width=.8pt]
  (A0)--(A1)--(A2)--cycle;
 \filldraw[fill=warmorange!12,draw=warmorange!65]
  (O) circle[radius=.5];
 \draw[warmorange,line width=1.25pt] (M)--(A0);
 \draw[warmorange,line width=1pt] (M)--(A1);
 \draw[warmorange,line width=.75pt] (M)--(A2);
 \node[fill=white,inner sep=1.5pt,text=warmorange,font=\small]
  at (3.84,2.47) {$5/12$};
 \node[fill=white,inner sep=1.5pt,text=warmorange,font=\small]
  at (2.32,3.34) {$1/3$};
 \node[fill=white,inner sep=1.5pt,text=warmorange,font=\small]
  at (2.31,1.59) {$1/4$};
 \foreach \v/\lab/\pos in {A0/a_0/right,A1/a_1/above,A2/a_2/below}{
  \fill[inkblue] (\v) circle[radius=1.8pt];
  \node[\pos,text=inkblue] at (\v) {$\lab$};
 }
 \fill[quietgray] (O) circle[radius=1.1pt];
 \node[below left,font=\small,text=quietgray] at (O) {$0$};
 \fill[warmorange] (M) circle[radius=2pt];
 \draw[warmorange!75] (3.15,2.78)--(M);
 \node[above,text=warmorange] at (3.15,2.78) {$-m$};

 \node[anchor=west,text=inkblue] at (6.05,4.35)
  {$k=2,\qquad R=1/4,\quad b=1/16$};
 \node[anchor=west,align=left] at (6.05,3.55)
  {$a_0=\tfrac14(1,0),\qquad
    a_{1,2}=\tfrac14\bigl(-\tfrac12,\,\pm\tfrac{\sqrt3}{2}\bigr)$};
 \node[anchor=west,text=warmorange] at (6.05,2.78)
  {$-m=\bigl(\tfrac1{32},\tfrac{\sqrt3}{96}\bigr),\qquad
    \ell(-m)=\bigl(\tfrac5{12},\tfrac13,\tfrac14\bigr)$};
 \node[anchor=west] at (6.05,1.98)
  {$\displaystyle\sum_i\ell_i(-m)a_i=-m,\qquad
    \ell_i(-m)\ge\tfrac16$};
 \node[anchor=west] at (6.05,1.16)
  {$\displaystyle f_{V_zB_i}=\frac{\nu(z)}5\ell_i(-m(z))$};
 \node[anchor=west,text=inkblue] at (6.05,.42)
  {$\displaystyle\sum_z f_{V_zB_i}=\frac1{15}$};
\end{tikzpicture}
\caption{Balancing a reverse mean when $k=2$. The orange disk is
$\|m\|\le1/16$; the displayed point has barycentric weights
$(5/12,1/3,1/4)$ on the fixed triangle. As the coupling varies, the
weights change. The identities $\mathbb E[m(Z)]=0$ and
$\mathbb E[Zm(Z)^\top]=\Sigma$ keep each $B_i$ at mass $1/15$ and
centre $(\delta e-2\Sigma a_i/R^2,a_i)$. This picture shows the two
auxiliary coordinates of the four-dimensional horizontal geometry.}
\label{tr:simplex_figure}
\end{figure}

\textit{Recovering the coupling from the forces.}
Let any nonnegative equilibrium on the prescribed sites be given.
If $A_z,W_z$ are the incoming and outgoing loads of $U_z$, force
balance gives $A_z=\nu(z)/5+W_z$. Its moment equation in direction
$e$, after cancelling $p_z$, is
$A_z\epsilon=4\nu(z)\epsilon/5$. Hence
\[
 A_z=4\nu(z)/5,\qquad W_z=3\nu(z)/5.
\]
At $V_z$, let $Q_z$ be the target outflow and $B_z$ the balancing
outflow. Force balance and the offset moment give
\[
 W_z=\nu(z)/5+Q_z+B_z,\qquad W_z\delta/3=B_z\delta.
\]
Thus $Q_z=B_z=\nu(z)/5$. Setting $p(x,z)=5f_{V_zT_x}$ gives the
$\nu$ marginal. The top mass and vector moment equations give the
$\mu$ marginal and $\sum_z zp(x,z)=x\mu(x)$. Finally the total
balancing force and its transverse moment determine the $k+1$ forces
uniquely, because the $a_i$ are affinely independent. They must be
\eqref{tr:balance_forces}. This proves the affine isomorphism.

\textit{Nonoverlap and clearance.}
Use the unit-cube root. A middle block has side $w$ in its first $k$
coordinates and side $3/4$ in its last $k$; a top block has the
complementary side lengths. The separated narrow cubes give disjoint
same-row interiors. Every centre in a long direction has sup norm at
most $1/8$. For a balancing block this follows from
\[
 \|\delta e-k\Sigma a_i/R^2\|
 \leq w/8+4kb^2\leq1/128+1/(16k)<1/8.
\]
At a target contact the long-direction displacement is at most
$2b\leq1/4$; at a balancing contact it is at most
$b+4kb^2=3/(16k)$. Middle-block transverse contacts have norm at most
$R=1/4$. The largest short-direction offset is $w/8$, so every
block-to-block contact has clearance at least $3w/8$. All footprints
lie in the unit cube. The root supporting point lies $11w/240$ inside
the table edge.

The target cut is reached with probability $1/5$. Along the route
$o,U_z,V_z,T_x$, the lifted positions are $(q_z,0)$, $(p_z,0)$ and
$(z,x)$, while the physical target is $(x,x)$. Conditioning on that cut
gives the prescribed pair $(X,Z)$ in the first $k$ coordinates.
\end{proof}

For $k=1$, the simplex consists of $a_0=1/4$ and $a_1=-1/4$.
The balancing centres become $(\delta\mp4v,\pm1/4)$, and their forces
are $\nu(z)/10\mp2\nu(z)m(z)/5$. These are the two balancing strips
in the planar picture.

\subsection{A one-parameter example}

Let
\[
 \mu=\tfrac12\delta_{-1/16}+\tfrac12\delta_{1/16},\qquad
 \nu=\tfrac13(\delta_{-1/8}+\delta_0+\delta_{1/8}).
\]
Every martingale coupling is a matrix
\begin{equation}\label{tr:interval_example}
 P(t)=\begin{pmatrix}
 1/4+t&1/4-2t&t\\
 1/12-t&1/12+2t&1/3-t
 \end{pmatrix},\qquad 0\leq t\leq1/12.
\end{equation}
Rows correspond to the two values of $X$, and columns to the three
values of $Z$. The row and column sums are fixed, and the first row has
first moment $-1/32$. Nonnegativity gives precisely the displayed
interval. Theorem~\ref{tr:polytope} represents that entire interval by one
eleven-block geometry. Its six target forces are $P(t)/5$; all other
forces are determined by them. A linear transport objective becomes an
affine function of $t$ and is optimized at an endpoint unless it is
constant.

\begin{corollary}[Linear objectives and extreme equilibria]\label{tr:mot}
For fixed finite marginals, minimizing or maximizing
$\sum_{x,z}c(x,z)p(x,z)$ over $\Pi_M(\mu,\nu)$ is equivalent to the
optimization of
\[
 5\sum_{x,z}c(x,z)f_{V_zT_x}
\]
over the equilibrium polytope of Theorem~\ref{tr:polytope}. Extreme
martingale couplings correspond to extreme force assignments.
\end{corollary}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \node[anchor=west,font=\large\bfseries,text=inkblue] at (0,4.2)
  {The blocks stay put while the coupling varies};
 \foreach \j/\tt in {0/{0},1/{1/24},2/{1/12}}{
  \pgfmathsetmacro{\sx}{.5+4.4*\j}
  \begin{scope}[shift={(\sx,0)}]
   \fill[inkblue!3] (-.2,-.3) rectangle (3.6,3.6);
   \node[text=inkblue] at (1.7,3.16) {$t=\tt$};
   \foreach \i/\z in {0/{-1/8},1/{0},2/{1/8}}{
    \node[font=\small] at (.55+1.1*\i,2.4) {$\z$};
   }
   \draw[inkblue!25] (.1,1.8)--(3.2,1.8);
   \draw[inkblue!25] (.1,.65)--(3.2,.65);
   \ifnum\j=0
    \def\vals{0/1.8/{3/12}/.25,1/1.8/{3/12}/.25,2/1.8/{0}/0,0/.65/{1/12}/.08333,1/.65/{1/12}/.08333,2/.65/{4/12}/.33333}
   \fi
   \ifnum\j=1
    \def\vals{0/1.8/{7/24}/.29167,1/1.8/{4/24}/.16667,2/1.8/{1/24}/.04167,0/.65/{1/24}/.04167,1/.65/{4/24}/.16667,2/.65/{7/24}/.29167}
   \fi
   \ifnum\j=2
    \def\vals{0/1.8/{4/12}/.33333,1/1.8/{1/12}/.08333,2/1.8/{1/12}/.08333,0/.65/{0}/0,1/.65/{3/12}/.25,2/.65/{3/12}/.25}
   \fi
   \foreach \i/\yy/\lab/\mass in \vals{
    \pgfmathsetmacro{\mass}{\lab}
    \pgfmathsetmacro{\rad}{.64*sqrt(\mass)}
    \ifdim\mass pt>0pt
      \filldraw[fill=warmorange!18,draw=warmorange!75] (.55+1.1*\i,\yy) circle[radius=\rad];
    \else
      \draw[quietgray] (.55+1.1*\i-.08,\yy-.08)--(.55+1.1*\i+.08,\yy+.08);
      \draw[quietgray] (.55+1.1*\i-.08,\yy+.08)--(.55+1.1*\i+.08,\yy-.08);
    \fi
    \node[font=\footnotesize,below] at (.55+1.1*\i,\yy-.38) {$\lab$};
   }
  \end{scope}
 }
 \draw[->,inkblue,thick] (.7,-.9)--(12.9,-.9);
 \node[below,text=inkblue,font=\small] at (6.8,-.9)
  {one line segment in the equilibrium polytope};
\end{tikzpicture}
\caption{Three force assignments on the same eleven-block geometry.
Columns correspond to $z=-1/8,0,1/8$, and the upper and lower rows to
$x=-1/16,1/16$. Circle areas are proportional to the displayed coupling
entries $p(x,z)$; each target contact carries force $p(x,z)/5$. A cross
marks a zero force. Changing $t$ changes the forces and the balancing
loads while every block, mass and contact site stays fixed.}
\label{tr:polytope_figure}
\end{figure}

\subsection{Which mechanical costs depend on the coupling?}

At a target block $x$, the incoming contacts have first coordinate $z$
and the resultant has first coordinate $x$. If the total probability of
reaching the target cut is $s$, its aggregate projected merge energy is
\begin{equation}\label{tr:target_energy}
 \frac1s\sum_x C_x
 =\mathbb E\|Z-X\|^2
 =\int\|z\|^2\nu(dz)-\int\|x\|^2\mu(dx).
\end{equation}
For a convex function $\varphi$, define the local Jensen gap by
\[
 C_x^\varphi
 =s\left(\sum_zp(x,z)\varphi(z)-\mu(x)\varphi(x)\right).
\]
Its sum is
\[
 \frac1s\sum_x C_x^\varphi
 =\int\varphi\,d\nu-\int\varphi\,d\mu.
\]
If $\varphi$ is differentiable, this equals the expected Bregman
divergence
\[
 \mathbb E\bigl[\varphi(Z)-\varphi(X)-\langle\nabla\varphi(X),Z-X\rangle\bigr].
\]
The cancellation is the martingale identity
$\mathbb E[\langle\nabla\varphi(X),Z-X\rangle]=0$. It explains why a visible change in
force routes need not change the target merge energy. These quantities
are fixed by the marginals. Optimizing among couplings
therefore calls for a different resource, such as the number of used
contacts, a displacement bound, or a cost depending on $(x,z)$ beyond
this Jensen form. In the four-row construction the balancing blocks also
have merge energy. Equation~\eqref{tr:target_energy} concerns precisely
the designated target cut.

\paragraph{A connection with the second-order Beckmann problem.}
For a compact martingale coupling $p$, define the positive semidefinite
matrix-valued measure
\begin{equation}\label{tr:beckmann_tensor}
 \mathsf S_p=\int\!\int_0^1(1-t)(z-x)(z-x)^\top
             \delta_{x+t(z-x)}\,dt\,p(dx,dz).
\end{equation}
Taylor's formula and the martingale identity give
\[
 \operatorname{div}^2\mathsf S_p=\nu-\mu,\qquad
 \int\operatorname{tr}\mathsf S_p
 =\tfrac12\left(\int\|z\|^2\,d\nu-\int\|x\|^2\,d\mu\right).
\]
The quadratic potential $\|x\|^2/2$ gives the matching lower bound
for the total nuclear norm of any matrix-valued measure with this
second divergence. Thus $\mathsf S_p$ minimizes that norm. This is the
convex-order case of Bo\l botowski and Bouchitt\'e's Hessian duality
\cite[Section~4.1]{BolbotowskiBouchitte}, which connects such measures
to optimal grillages in two dimensions. Theorem~\ref{tr:polytope}
places the whole finite family $\{\mathsf S_p:p\in\Pi_M(\mu,\nu)\}$
under the control of one fixed block geometry.

\subsection{From a finite cut to an escaped boundary}

The three-row construction has a useful infinite extension. Regard its
transitions as a zero-mass routing system: choose $z$ with law $\nu$, then
choose $x$ with probability $p(x,z)/\nu(z)$, and continue forever by unary
copies of the target block. At every vertex the centre, incoming resultant
and outgoing barycentre agree. If $p_v$ is its occupancy probability at
depth $n$, assign
\begin{equation}\label{tr:row_schedule}
 R_n=1+2^{-n},\qquad a_n=2^{-n-1},\qquad
 W_v=R_np_v,\qquad m_v=a_np_v,
\end{equation}
and force $R_{n+1}p_vK(v,u)$ to a child $u$. Lemma~\ref{prob:centred-routing-masses} applies because both contact
barycentres equal the block centre. It gives material mass and depth
moment one, root load two, boundary load one, and the original routing
kernel $K$ after conditioning on escape.
The full escaped boundary pair is
\[
 \bigl((X,X),(Z,X)\bigr).
\]
In particular its first-coordinate pair has the prescribed scalar law.
Writing $b=1/8$, direct calculation gives
\begin{align}
 D&=\tfrac32\mathbb E[Z^2]+\tfrac54\mathbb E[X^2]
       +\tfrac14\mathbb E[m(Z)^2]\leq3b^2,\label{tr:finite_energy}\\
 C&=\tfrac54\bigl(\mathbb E[Z^2]-\mathbb E[X^2]\bigr).
\end{align}
The root contributes $\frac32\mathbb E[Z^2+m(Z)^2]$ to $D$, and the
middle row contributes $\frac54\mathbb E[(X-m(Z))^2]$; the unary tail
contributes zero. This also verifies the displayed energy formula.

For finite vector couplings the same crossed-strip construction works in
$2k$ horizontal coordinates by using complementary product boxes.
Theorem~\ref{bd:finite_dimension} will reduce the physical dimension to
the target dimension $k$. Arbitrary compact laws require the invariant
criterion of Section~\ref{bd:v:main-theorem-exact-vector-boundary-classification}.

The next section repeats a finite routing operation at every height.
The finite construction chooses $z$ and then $x$. In the infinite
construction, successive choices will extend a prefix of a prescribed
process, and the row state will record that prefix.
The centred-routing lemma applies the same positive mass schedule in
both cases. The new task is to choose disjoint coordinate supports that
encode the states while sharing the required moments.

\section{Arbitrary stochastic processes in a unit square}
\label{part:processes}\label{prob:universal}
Replace each target symbol by a disjoint set of positions with the same
prescribed moments. The position identifies its symbol, while polynomial
tests of those degrees have the same expectation for every symbol. Positive
quadrature gives the minimum number of positions. Alternating rectangular
rows then converts their conditional mean identities into torque balance,
and successive prefix states allow the target law to have arbitrary memory.

A block has a rectangular footprint in $\R^2$, a common positive height,
and positive mass concentrated at its centre. Blocks in a row have disjoint
footprint interiors. All contact forces are vertical and nonnegative.
For a block $v$, let $m_v$, $c_v$, $W_v$, and $x_v$ denote its mass,
centre, entering load, and entering resultant. A force $f_{vu}$ at
$y_{vu}$ joins $v$ to the next-row block $u$. Equilibrium is
\begin{align}
 W_v&=m_v+\sum_u f_{vu},&
 W_vx_v&=m_vc_v+\sum_u f_{vu}y_{vu},\label{prob:r24:eq:balance}\\
 W_u&=\sum_v f_{vu},&
 W_ux_u&=\sum_v f_{vu}y_{vu}.\label{prob:r24:eq:enter}
\end{align}
Several atoms between the same pair are combined when defining the
canonical transition probability $f_{vu}/W_v$. The absorption probability
is $m_v/W_v$. A history records blocks, so subdividing a force atom creates
no additional history.

Every infinite stack below has root mass $1/2$. Row $j\ge1$ has total
material mass, tail mass, and entering load
\begin{equation}
 a_j=2^{-j-1},\qquad T_j=2^{-j},\qquad R_j=1+2^{-j}.
 \label{prob:r24:eq:row-data}
\end{equation}
These are the weights of Lemma~\ref{prob:centred-routing-masses}, with
boundary load one and root load two. Thus
\begin{equation}
 m_{\rm total}=\frac12+\sum_{j\ge1}a_j=1,
 \qquad \sum_{j\ge1}j a_j=1.\label{prob:r24:eq:material}
\end{equation}
The second equality measures vertical first moment in row-height units.
Masses vary between blocks; the unit-mass bounds of
Section~\ref{prob:capacity} concern a different class.

A \emph{transverse position} is the short-axis coordinate of a block.
Odd rows contain vertical rectangles centred at $(x,0)$; even rows contain
horizontal rectangles centred at $(0,x)$. Every rectangle has long side
one. Its short side may depend on the row. A contact between these blocks
is placed at the crossing of their centre lines. This makes its coordinates
$(x,x')$, with the roles of the axes exchanged on alternate rows.
The construction reduces torque balance to two conditional mean identities.

For three target symbols and quadratic observations, take, for $a>0$,
\begin{equation}
 \kappa_a=\frac{1}{1+a^2}\delta_{-a/8}
       +\frac{a^2}{1+a^2}\delta_{1/(8a)}
 \label{prob:r24:eq:two-node-example}
\end{equation}
This measure has mean zero and second moment $1/64$. Taking $a=1,3/2,2$ gives six
pairwise distinct positions. These six positions realize every stationary
three-state chain while preserving the quadratic force observations.
The lower bound in \cref{prob:r24:thm:optimal-stationary} proves that six is optimal
for the stated temporal observation requirements.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.8cm,y=1cm,>=Latex,
 every node/.style={font=\small}]
 \draw[densely dashed,quietgray] (0,-.55)--(0,3.7);
 \node[above,text=quietgray] at (0,3.7) {$x=0$};
 \foreach \yy in {0,1.55,3.1}
   \draw[->,quietgray] (-2.2,\yy)--(1.35,\yy);
 \node[anchor=east,text=inkblue] at (-2.35,3.1) {symbol $A$};
 \node[anchor=east,text=warmorange] at (-2.35,1.55) {symbol $B$};
 \node[anchor=east,text=quietgray] at (-2.35,0) {symbol $C$};
 \foreach \xx/\yy/\cc in {-1/3.1/inkblue,1/3.1/inkblue,
  -1.5/1.55/warmorange,.666667/1.55/warmorange,-2/0/quietgray,.5/0/quietgray}
   \fill[\cc] (\xx,\yy) circle (3pt);
 \node[above,text=inkblue] at (-1,3.18) {$1/2$};
 \node[above,text=inkblue] at (1,3.18) {$1/2$};
 \node[below] at (-1,3.02) {$-1/8$};
 \node[below] at (1,3.02) {$1/8$};
 \node[above,text=warmorange] at (-1.5,1.63) {$4/13$};
 \node[above,text=warmorange] at (.666667,1.63) {$9/13$};
 \node[below] at (-1.5,1.47) {$-3/16$};
 \node[below] at (.666667,1.47) {$1/12$};
 \node[above,text=quietgray] at (-2,.08) {$1/5$};
 \node[above,text=quietgray] at (.5,.08) {$4/5$};
 \node[below] at (-2,-.08) {$-1/4$};
 \node[below] at (.5,-.08) {$1/16$};
 \node[anchor=west,align=left] at (1.6,1.55)
   {Each row has\\[4pt]
    $\E X=0$,\\[4pt]
    $\E X^2=1/64$.};
\end{tikzpicture}
\caption{Six coordinates encode three symbols while preserving the first
two moments. Numbers above the atoms are probabilities and numbers below
are coordinates. The three supports are disjoint, so a measured coordinate
identifies its symbol. Their common moment vector $(1,0,1/64)$ makes every
polynomial of degree at most two have the same expectation. This is the
two-node construction \eqref{prob:r24:eq:two-node-example} with
$a=1,3/2,2$.}
\label{prob:fig:three-quadratures}
\end{figure}

\subsection{The minimum total support for common moments}

For $n\ge2$ and $r\ge1$, let $L(n,r)$ be the minimum of
$\sum_{i=1}^n|\supp\kappa_i|$ over finitely supported probability measures
on $\R$ with pairwise disjoint supports and common moments through degree
$r$. All atoms have positive weight. The locations of the supports are
chosen as part of the construction.

\begin{theorem}[Sharp common-moment support count]\label{prob:r24:thm:common-support}
For every $n\ge2$ and $r\ge1$,
\begin{equation}
 \boxed{L(n,r)=n\bigl(\lceil r/2\rceil+1\bigr)
             -\one_{\{r\text{ odd}\}}.}\label{prob:r24:eq:support-count}
\end{equation}
The measures can be supported in $(-1/4,1/4)$ with the moments of the
semicircle probability measure on $[-1/4,1/4]$. Write
$m=\lceil r/2\rceil+1$. The construction below gives separation at least
\begin{equation}
 \Delta(n,r)=\frac{3}{16m^3(n+1)}\label{prob:r24:eq:node-separation}
\end{equation}
between every two distinct support points in their union.
\end{theorem}

\begin{lemma}[Support lower bounds]\label{prob:r24:lem:support-lower}
If $r=2s$, every measure in such a family has at least $s+1$ atoms.
If $r=2s-1$, every measure has at least $s$ atoms and at most one measure
has $s$ atoms.
\end{lemma}
\begin{proof}
If one support has $d$ atoms, let $p$ be their monic vanishing polynomial.
When $2d\le r$, common moments give $\int p^2\,d\kappa_k=0$ for every
$k$, forcing all supports into its zero set. Disjoint nonempty supports
exclude this. Thus each support has at least $s+1$ atoms for $r=2s$,
and at least $s$ for $r=2s-1$.

Two disjoint $s$-atom measures agreeing through degree $2s-1$ would have
a signed difference on $2s$ points annihilating degrees $0,\ldots,2s-1$.
The invertible Vandermonde matrix forces every weight to vanish.
\end{proof}

The construction uses the spectral-measure description of positive
quadrature rules. The relation between Jacobi matrices, orthogonal
polynomials, and quadrature weights is classical
\cite{GolubWelsch,DLMF}. The one-parameter family of minimum-node rules in
even degree also has a generalized-eigenvalue description
\cite{BKR}. The special matrices below allow an elementary walk-counting
proof of every moment identity used here.

Matrix powers count walks from the first vertex back to itself. Changing
a distant entry moves the spectral support while leaving every shorter
returning walk unchanged, and hence preserves the corresponding moments.

Let $J_d(t)$ be the $d\times d$ tridiagonal matrix with ones immediately
above and below the diagonal, zero diagonal entries except for the final
entry $t$, and $|t|\le1$. Let $\mu_{d,t}$ be its spectral probability
measure at the first coordinate vector $e_1$. If $\lambda_\ell$ and
$v_\ell$ are its eigenvalues and orthonormal eigenvectors, then
\begin{equation}
 \mu_{d,t}=\sum_{\ell=1}^d|(v_\ell)_1|^2\delta_{\lambda_\ell},
 \qquad \int x^a\,d\mu_{d,t}(x)=e_1^{\mathsf T}J_d(t)^a e_1.
 \label{prob:r24:eq:spectral-measure}
\end{equation}
The case $d=1$ means $J_1(t)=(t)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=1cm,>=Latex,every node/.style={font=\small}]
 \foreach \i in {1,2,3,4}{\node[circle,draw,minimum size=.55cm] (v\i) at (\i,0) {$\i$};}
 \draw (v1)--node[above] {$1$}(v2);
 \draw (v2)--node[above] {$1$}(v3);
 \draw (v3)--node[above] {$1$}(v4);
 \draw[->] (v4) edge[loop right,looseness=7] node[right] {$t$}(v4);
 \node[below=.18cm] at (v1) {base point};
\end{tikzpicture}
\caption{The matrix $J_4(t)$. A closed walk from vertex $1$ first encounters
the loop $t$ at length $7$: three steps outward, one loop and three steps
back. Its spectral measures therefore share moments through degree $6$,
although their supports move with $t$.}
\label{prob:fig:jacobi-walk}
\end{figure}

\begin{lemma}[Disjoint positive quadratures]\label{prob:r24:lem:jacobi}
Every $\mu_{d,t}$ has $d$ positive atoms in $(-2,2)$. For $d\ge2$ its
moments through degree $2d-2$ are independent of $t$ and equal to
\begin{equation}
 b_{2a}=\frac{1}{a+1}\binom{2a}{a},\qquad b_{2a+1}=0.
 \label{prob:r24:eq:catalan}
\end{equation}
The measure $\mu_{d,0}$ agrees with these moments through degree $2d-1$.
For distinct $t,t'$, the supports of $\mu_{d,t}$ and $\mu_{d,t'}$ are
disjoint. For $d\ge2$, the support of $\mu_{d-1,0}$ is disjoint from every
$\supp\mu_{d,t}$.
\end{lemma}
\begin{proof}
The tridiagonal recurrence determines an eigenvector from its first
coordinate, which cannot vanish. Symmetry therefore gives simple real
eigenvalues and positive spectral weights. Absolute row sums bound the
spectrum by $[-2,2]$; an eigenvalue of modulus two would force equality
along the whole path, contradicting the degree-one first endpoint.
For $d=1$, the sole atom is $t\in[-1,1]$.

A closed walk from vertex one uses the final loop only at length
$2d-1$ or greater, and reaches the missing vertex $d+1$ only at length
$2d$ or greater. The earlier moments therefore count nonnegative
nearest-neighbour walks. Odd counts vanish; the reflection principle
gives the Catalan numbers \eqref{prob:r24:eq:catalan}, which are also the
semicircle moments by integration.

Put $p_0=1$, $p_1=x$, and $p_d=xp_{d-1}-p_{d-2}$. Expanding a
tridiagonal determinant gives
\begin{equation}
 \det(xI-J_d(t))=p_d(x)-t p_{d-1}(x).\label{prob:r24:eq:char-poly}
\end{equation}
Consecutive $p_d,p_{d-1}$ have no common zero, since a common zero would
propagate backwards to $p_0$. If two polynomials in
\eqref{prob:r24:eq:char-poly} with distinct parameters shared a zero, their
difference would make that zero common to $p_d$ and $p_{d-1}$.
The same argument handles the comparison with $J_{d-1}(0)$.
\end{proof}

\begin{proof}[Proof of \cref{prob:r24:thm:common-support}, apart from separation]
For $r=2s$, set $d=s+1$ and choose $n$ distinct parameters
\begin{equation}
 t_i=\frac{2i-n+1}{n+1},\qquad 0\le i<n.\label{prob:r24:eq:even-parameters}
\end{equation}
Use the $n$ measures $\mu_{s+1,t_i}$, with every location divided by
 eight. They have $n(s+1)$ distinct atoms and common moments through
$2s$. For $r=2s-1$, use $\mu_{s,0}$ together with
$\mu_{s+1,t_i}$ for
\begin{equation}
 t_i=\frac{2i-n+2}{n},\qquad 0\le i<n-1.\label{prob:r24:eq:odd-parameters}
\end{equation}
Again divide locations by eight. The count is $s+(n-1)(s+1)$.
The common moments are $8^{-a}b_a$. Both constructions attain the
bounds in \cref{prob:r24:lem:support-lower}.
\end{proof}

\begin{lemma}[A quantitative separation estimate]\label{prob:r24:lem:spacing}
For $d\ge2$ and $t\in[-1,1]$, every increasing eigenvalue branch
$\lambda_\ell(t)$ of $J_d(t)$ satisfies
\begin{equation}
 \lambda_\ell'(t)\ge\frac{3}{d(4d^2-1)}\ge\frac{3}{4d^3}.
 \label{prob:r24:eq:derivative}
\end{equation}
The supports chosen in \eqref{prob:r24:eq:even-parameters} and
\eqref{prob:r24:eq:odd-parameters}, before division by eight, have union separation
at least $3/[2m^3(n+1)]$.
\end{lemma}
\begin{proof}
Differentiate the normalized eigenvector equation and multiply by the
same eigenvector. Simplicity gives
$\lambda_\ell'(t)=|(v_\ell)_d|^2$. Read the recurrence backwards from
its final coordinate:
\[
 (v_\ell)_{d-k}=
 \bigl(p_k(\lambda_\ell)-t p_{k-1}(\lambda_\ell)\bigr)(v_\ell)_d,
 \qquad 0\le k<d,
\]
where $p_{-1}=0$. On $[-2,2]$, the identity
$p_k(2\cos\theta)=\sin((k+1)\theta)/\sin\theta$ gives
$|p_k|\le k+1$. Hence
\[
 1\le |(v_\ell)_d|^2\sum_{k=0}^{d-1}(2k+1)^2
 =|(v_\ell)_d|^2\frac{d(4d^2-1)}3,
\]
which proves \eqref{prob:r24:eq:derivative}.

The eigenvalues of the principal submatrix $J_{d-1}(0)$ strictly
interlace those of $J_d(t)$. One way to see strictness is to combine
Cauchy interlacing with the absence of common roots established above.
Thus consecutive branches for arbitrary parameters lie on opposite sides
of one fixed eigenvalue of $J_{d-1}(0)$.

For even $r$, parameter gaps are $2/(n+1)$, and every parameter is at
least $2/(n+1)$ from each relevant endpoint of $[-1,1]$. The derivative
bound gives separation $3/[2d^3(n+1)]$ on one branch. For points on
adjacent branches, compare the lower point to its value at $t=1$ and the
upper point to its value at $t=-1$. Interlacing places the two comparison
values in increasing order. The two derivative increments give at least
$3/[d^3(n+1)]$.

For odd $r$, put $d=s+1=m$. The parameter gaps and distances from the
endpoints are $2/n$. A fixed eigenvalue of $J_s(0)$ is separated from a
neighbouring branch value by at least $3/(2d^3n)$, by comparison with
that branch at $t=1$ or $t=-1$. The same-branch estimate has this bound,
and adjacent variable branches have a larger bound. Two consecutive
fixed eigenvalues enclose a whole variable branch, whose change from
$t=-1$ to $1$ is at least $3/(2d^3)$. The claimed uniform estimate follows.
For $s=1$ there is only one fixed eigenvalue, so this last comparison is
unnecessary. Dividing by eight proves \eqref{prob:r24:eq:node-separation} and
completes \cref{prob:r24:thm:common-support}.
\end{proof}

For even order $r=2d-2$ and at least three symbols,
\cref{prob:quadrature-spacing-optimal} proves that the separation order
$1/(nd^3)$ is optimal at minimum node count. Two symbols permit order
$d^{-2}$.

The optimized counts, compared with the equally spaced construction, are
\begin{center}
\begin{tabular}{@{}ccc@{}}\toprule
Moment order & Optimal count & Equally spaced count\\\midrule
$1$ & $2n-1$ & $2n-1$\\
$2$ & $2n$ & $3n-2$\\
$3$ & $3n-1$ & $4n-3$\\
$4$ & $3n$ & $5n-4$\\
$5$ & $4n-1$ & $6n-5$\\\bottomrule
\end{tabular}
\end{center}
The equally spaced construction uses a Tverberg partition
(Section~\ref{prob:observations}); optimizing the locations permits the
smaller quadrature counts above.

\subsection{Balanced realization with changing state spaces}
A transition first chooses the next target state, then samples one atom
from that state's quadrature. Common moments give the two conditional
means needed for the incoming and outgoing torque equations.

Let $(H_j)_{j\ge1}$ be a time-inhomogeneous Markov chain on finite sets
$S_j$. Write $\pi_j(h)>0$ for its one-time probabilities and $Q_j(h,k)$
for its transition probabilities, so
\begin{equation}
 \sum_kQ_j(h,k)=1,\qquad
 \sum_h\pi_j(h)Q_j(h,k)=\pi_{j+1}(k).\label{prob:r24:eq:flow}
\end{equation}
A target output at row $j$ can be any prescribed function $\ell_j(H_j)$.
This allows the state to retain more information than the visible symbol.

At each row choose probability measures $\kappa_{j,h}$, indexed by
$h\in S_j$, with disjoint finite supports in $(-1/4,1/4)$ and common
moments through an integer $r_j\ge1$. Their common mean is zero.
Let $\mathcal U_j$ be the union of their supports, considered as physical labels;
write $x_{j,u}$ for a label's position and $h_j(u)$ for its unique target
state. Define
\begin{align}
 \rho_j(u)&=\pi_j(h_j(u))\kappa_{j,h_j(u)}(u),\label{prob:r24:eq:physical-rho}\\
 P_j(u,v)&=Q_j(h_j(u),h_{j+1}(v))\kappa_{j+1,h_{j+1}(v)}(v).
 \label{prob:r24:eq:physical-kernel}
\end{align}
Here $\kappa_{j,h}(u)$ means the mass at the position belonging to $u$.
The supports are disjoint within each row; different rows may reuse positions.
Write $U_j\in\mathcal U_j$ for the random physical label in row $j$.
The next lemma shows that $\rho_1$ and the $P_j$ define its Markov law
and identifies its coupling with the target path.

\begin{lemma}[Two-sided moment identities]\label{prob:r24:lem:two-sided}
The matrices in \eqref{prob:r24:eq:physical-kernel} are stochastic and
$\rho_jP_j=\rho_{j+1}$. If $b_{j,a}$ is the common degree-$a$ moment at
row $j$, then
\begin{align}
 \sum_v P_j(u,v)x_{j+1,v}^a&=b_{j+1,a}
       &&(0\le a\le r_{j+1}),\label{prob:r24:eq:forward-moments}\\
 \sum_u\rho_j(u)P_j(u,v)x_{j,u}^a&=\rho_{j+1}(v)b_{j,a}
       &&(0\le a\le r_j).\label{prob:r24:eq:backward-moments}
\end{align}
Conditional on the whole target path $(H_j)$, the physical positions are
independent, with law $\kappa_{j,H_j}$ at row $j$.
\end{lemma}
\begin{proof}
Sum first within each target state. Normalization of $\kappa$ gives
stochasticity; the marginal identity \eqref{prob:r24:eq:flow} gives
$\rho_jP_j=\rho_{j+1}$. Inserting $x^a$ gives the two moment identities.
The finite path probability factors as
\begin{equation}
 \pi_1(h_1)\prod_{j<N}Q_j(h_j,h_{j+1})
 \prod_{j\le N}\kappa_{j,h_j}(u_j).\label{prob:r24:eq:path-factor}
\end{equation}
Thus all cylinder probabilities agree with sampling the target path
first and then the physical positions independently with the stated laws.
\end{proof}

At degree one, the two identities read
\[
 \E[x_{j+1,U_{j+1}}\mid U_j]=0,
 \qquad \E[x_{j,U_j}\mid U_{j+1}]=0.
\]
The crossings have the same geometric role as in
Figure~\ref{tr:crossed_figure}: one coordinate comes from each row.
The forward conditional mean balances the lower block, and the backward
conditional mean balances the upper block. Here both means vanish, so
each resultant stays at its block's centre. The conditional independence
in the lemma will also give the temporal moment identities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8cm,y=8cm,>=Latex,
 every node/.style={font=\small}]
 \draw[quietgray,densely dashed] (-.55,0)--(.55,0);
 \draw[quietgray,densely dashed] (0,-.55)--(0,.55);
 \draw[draw=inkblue,fill=inkblue!12,thick] (-.22,-.5) rectangle (-.14,.5);
 \foreach \yy in {-.2,0,.2}
   \draw[draw=warmorange,fill=warmorange!12,fill opacity=.65,thick]
     (-.5,\yy-.04) rectangle (.5,\yy+.04);
 \draw[draw=inkblue,thick] (-.18,-.5)--(-.18,.5);
 \foreach \yy in {-.2,0,.2}
   \fill[inkblue] (-.18,\yy) circle (2pt);
 \node[above] at (-.18,.51) {$x_i$};
 \node[anchor=west] at (.53,.2) {$y=1/5,\quad p=1/4$};
 \node[anchor=west] at (.53,0) {$y=0,\quad p=1/2$};
 \node[anchor=west] at (.53,-.2) {$y=-1/5,\quad p=1/4$};
 \node[anchor=east,text=inkblue,align=right] at (-.25,.39)
   {one block\\in row $j$};
 \node[anchor=west,text=warmorange,align=left] at (.08,.43)
   {three blocks\\in row $j+1$};
 \node[below,align=center] at (.08,-.61)
   {$\displaystyle \sum_kp_k(x_i,y_k)=(x_i,0)=c_i$};
\end{tikzpicture}
\caption{Torque balance from a conditional mean, shown from above.
All contact points are crossings of centre lines. The selected vertical
block sees a fixed first coordinate $x_i$ and a centred distribution of
second coordinates, so its outgoing resultant is its centre. The backward
conditional mean gives the incoming resultant of each horizontal block.
Blocks of the same orientation belong to the same row; overlaps between
the two orientations are the intended contacts. Narrow positive widths
leave every used contact in both interiors.}
\label{prob:fig:conditional-torque}
\end{figure}

\begin{theorem}[Balanced realization]\label{prob:r24:thm:general-realization}
Every system \eqref{prob:r24:eq:flow} with the common-moment measures above has a
balanced realization inside $[-1/2,1/2]^2$. Row $j$ contains $|\mathcal U_j|$
rectangles of long side one and common short side $w_j>0$. Every mass is
positive, every resultant is its block centre, and
\begin{equation}
 m_{j,u}=a_j\rho_j(u),\qquad W_{j,u}=R_j\rho_j(u).
 \label{prob:r24:eq:block-data}
\end{equation}
The total material mass and vertical first moment are both one. The
boundary load is explicitly $E=1$, the root load is two, and escape has
probability $1/2$. Conditional on escape, the physical chain has 
the law \eqref{prob:r24:eq:physical-rho}--\eqref{prob:r24:eq:physical-kernel}, and its target
projection has the prescribed $(H_j)$ law.

One can take any $w_j\le1/2$ no greater than the separation of $\mathcal U_j$.
Every contact between rows $j$ and $j+1$ then has clearance at least
$\frac12\min(w_j,w_{j+1})$. If the quadratures of
\cref{prob:r24:thm:common-support} are used, with $n_j=|S_j|\ge2$ and
$m_j=\lceil r_j/2\rceil+1$, the explicit choice
\begin{equation}
 w_j=\frac{3}{32m_j^3(n_j+1)}\label{prob:r24:eq:width-choice}
\end{equation}
is valid. The same formula gives a valid construction for $n_j=1$;
in that case its atom count is a chosen quadrature count, rather than a
claim of minimum support for one measure.
\end{theorem}
\begin{proof}
Alternate vertical and horizontal rectangles. Positions in $(-1/4,1/4)$
and widths at most $1/2$ give containment; separation gives disjoint
same-row interiors. Use a horizontal root of footprint $1\times1/2$,
centred at zero and of mass $1/2$. At each interface put
\begin{equation}
 f^{(j)}_{uv}=R_{j+1}\rho_j(u)P_j(u,v)
 \quad\text{at}\quad
 y^{(j)}_{uv}=c_{j,u}+c_{j+1,v}.\label{prob:r24:eq:forces}
\end{equation}
The root sends $R_1\rho_1(u)$ at $c_{1,u}$. The common mean zero
balances its outgoing moment.

At every centre-line crossing, the block's own coordinate is fixed.
The other coordinate has forward and backward conditional mean zero
by \cref{prob:r24:lem:two-sided}. Incoming and outgoing resultants
therefore equal the block centre. Apply
Lemma~\ref{prob:centred-routing-masses} with
$p_u=\rho_j(u)$ and $q_{uv}=\rho_j(u)P_j(u,v)$ to obtain the masses,
loads, material totals and escape-conditioned path law. In particular,
\begin{equation}
 h_{j,u}=\frac1{R_j},
 \label{prob:r24:eq:escape-h}
\end{equation}
and each prefix satisfies
\begin{equation}
 \PP(\mathrm{escape},U_1=u_1,\ldots,U_N=u_N)
 =\frac12\rho_1(u_1)\prod_{j<N}P_j(u_j,u_{j+1}).
 \label{prob:r24:eq:escape-prefix}
\end{equation}
Its target projection follows from \eqref{prob:r24:eq:path-factor}.

Each crossing is central in both short directions and at least $1/4$
from the long-side endpoints. This proves the clearance bound; root
contacts have clearance at least $w_1/2$. The stated $w_j$ is half
\eqref{prob:r24:eq:node-separation}. For $n_j=1$, use one Gaussian
quadrature; its separation follows from the principal-eigenvalue
comparisons in \cref{prob:r24:lem:spacing}, or is vacuous for one atom.
\end{proof}

\begin{proposition}[What the local observations preserve]\label{prob:r24:prop:observations}
For a fixed row system of supports and weights, varying $(\pi_j,Q_j)$
subject to \eqref{prob:r24:eq:flow} preserves the following data. At every
row-$j$ block with $j\ge2$, its incoming spatial force measure divided
by $W_{j,u}$ has fixed moments through degree $r_{j-1}$. Its outgoing
spatial measure, including the absorbed mass atom and divided by
$W_{j,u}$, has fixed moments through degree $r_{j+1}$. Its centre and
resultant also remain fixed. The first-row incoming measure is a fixed
unit atom at the block centre. The root's outgoing moments through
$r_1$ remain fixed.

When all $\pi_j$ are held fixed, every mass and load stays fixed, and the
same statements concern absolute force moments without normalization.
For any distinct times $j_1<\cdots<j_s$ and polynomials
$\deg g_a\le r_{j_a}$,
\begin{equation}
 \E\prod_{a=1}^s g_a(x_{j_a,U_{j_a}})
 =\prod_{a=1}^s\int g_a\,d\kappa_{j_a,h_a},\label{prob:r24:eq:temporal}
\end{equation}
where each integral is independent of the arbitrary choice of $h_a$.
All expectations in \eqref{prob:r24:eq:temporal} use the escape-conditioned law.
\end{proposition}
\begin{proof}
At a fixed block one contact coordinate is fixed; the other has the
forward or backward moments of \cref{prob:r24:lem:two-sided}. Normalized
outgoing force and absorption have row-dependent weights $R_{j+1}/R_j$
and $a_j/R_j$. This proves the stated spatial moment identities,
including the root and first row. Fixing $\pi_j$ fixes the absolute
scale in \eqref{prob:r24:eq:block-data}.

Conditional on the target path, physical positions are independent.
Each integral in \eqref{prob:r24:eq:temporal} is independent of the
target state, so taking expectation of their product gives the formula.
\end{proof}

\begin{proposition}[Finite completions and their vertical cost]\label{prob:r24:prop:completion}
After retaining the root and rows $1,\ldots,n$, keep the original incoming
forces into row $n+1$ and replace each mass there by
$R_{n+1}\rho_{n+1}(u)$. Delete every higher row. This is a finite balanced
self-weight completion of total mass two. Its terminal mass is
\begin{equation}
 B_n=1+2^{-n-1}.\label{prob:r24:eq:terminal-mass}
\end{equation}
Every self-weight completion preserving the root load two and the material
below this cut must place $B_n$ mass above it and incur vertical
first moment at least $(n+1)B_n$ there.
\end{proposition}
\begin{proof}
Replace each terminal block's outgoing load by mass at its entering
resultant, which is its centre. This preserves balance. Retained material
has mass $1-2^{-n-1}$, leaving $B_n$ to complete the root load two.
Every completion places this mass at row index at least $n+1$.
\end{proof}

\begin{remark}[The last load in a finite demonstration]
The boundary load becomes terminal material when the construction is cut
short. A cat recruited to provide that last load would count toward both
mass and vertical moment. Being the original investigator grants no
exemption from the balance equations.
\end{remark}

\subsection{One stack for an arbitrary process law}
Use the entire prefix as the state. Appending one symbol with its
conditional probability produces a Markov chain on changing finite sets,
to which Theorem~\ref{prob:r24:thm:general-realization} applies.

Let $\mathcal A$ be a finite alphabet with $q\ge2$ symbols, and let $\nu$
be any probability measure on $\mathcal A^{\N}$. No stationarity or finite
memory assumption is imposed. Write $\nu[h]$ for the probability of a
finite word $h$. For row $j$ define
\begin{equation}
 S_j=\{h\in\mathcal A^j:\nu[h]>0\},\qquad
 \pi_j(h)=\nu[h],\qquad n_j=|S_j|.\label{prob:r24:eq:prefix-states}
\end{equation}
There is a transition from $h$ to $hb$ with probability
\begin{equation}
 Q_j(h,hb)=\frac{\nu[hb]}{\nu[h]}.\label{prob:r24:eq:prefix-transition}
\end{equation}
The visible output of $h$ is its last symbol. The consistency of cylinder
probabilities gives \eqref{prob:r24:eq:flow}.

\begin{theorem}[Realization of every finite-alphabet process]\label{prob:r24:thm:all-processes}
For every $\nu$ on $\mathcal A^{\N}$ and every sequence of integers
$r_j\ge1$, one balanced stack realizes $\nu$ as a deterministic
row-by-row projection of its escape-conditioned force path. It lies in
a unit horizontal square, has positive masses, total material mass one,
vertical material first moment one, and prescribed boundary load one.
Every row is finite and every used contact has positive clearance.

The construction may use
\begin{equation}
 K_j=n_j(\lceil r_j/2\rceil+1)-\one_{\{r_j\text{ odd}\}}
 \label{prob:r24:eq:universal-width}
\end{equation}
blocks in row $j$. Here $n_j\le q^j$, and the one-state convention is as
in \cref{prob:r24:thm:general-realization}. Formula \eqref{prob:r24:eq:width-choice} gives
explicit positive short sides. Its normalized local force moments have
the invariance described in \cref{prob:r24:prop:observations}, and all temporal
moments in \eqref{prob:r24:eq:temporal} are those of independent semicircle
variables on $[-1/4,1/4]$.

For all full-support laws on a fixed alphabet, one can use the same
geometry, decoder, and quadrature weights. The individual masses and
loads then vary with the cylinder probabilities in \eqref{prob:r24:eq:prefix-states}.
For fixed $r_j$, every finite substack and its finite completion are
specified by finitely many cylinder probabilities.
\end{theorem}
\begin{proof}
Choose the common-moment quadratures separately at each row and apply
\cref{prob:r24:thm:general-realization} to
\eqref{prob:r24:eq:prefix-transition}. The target states are successive
prefixes. Reading their last symbols gives cylinder probability $\nu[h]$
for every word $h$, hence law $\nu$; escape has probability $1/2$.

All quadratures match the same scaled semicircle moments, so
\cref{prob:r24:prop:observations} gives the temporal identities.
Under full support $S_j=\mathcal A^j$, so quadratures and decoder depend
only on the alphabet, row and chosen ordering. Loads and masses depend
on $\nu$ through \eqref{prob:r24:eq:block-data}.
\end{proof}

Rectangle widths may decrease with the row, while block heights stay
fixed. An arbitrary cylinder law is an analytic input without a
computability requirement. Applying the theorem to the one-sided
restriction of a two-sided stationary law realizes all its finite word
distributions.

\subsection{Finite energy and the information in a tail}
\label{prob:finite-energy-processes}

The preceding realization keeps its coordinate scale fixed. Shrinking the
scale at each row makes the total quadratic energy finite. The decoder
still reads the same quadrature support, but it must resolve smaller
distances. This permits the physical position to approach zero while every
late row retains the whole target prefix.

Throughout this subsection, probabilities and sigma-fields refer to the
force path conditioned on escape. Let
\[
 \mathcal T_X=\bigcap_{N\ge1}\sigma(X_j:j\ge N)
\]
be the completed tail sigma-field of its physical coordinates.

\begin{theorem}[Universal realization with finite energy]
\label{prob:finite-energy-universal}
Let $\nu$ be any law on $\mathcal A^{\N}$, let $r_j\ge2$, and choose
$0<\alpha_j\le1$ with $\sum_j\alpha_j<\infty$.
The realization of \cref{prob:r24:thm:all-processes} can be modified,
with the same row counts, material mass one, vertical material moment
one, root load two and boundary load one, so that
\[
 X_j=\alpha_jV_je_j,\qquad
 e_j=\begin{cases}(1,0),&j\text{ odd},\\(0,1),&j\text{ even},\end{cases}
 \qquad X_j\longrightarrow0.
\]
Every row is finite, all masses are positive, and every used contact
has positive clearance. The coordinate $V_j\in(-1/4,1/4)$ identifies
the target prefix $Y_1\cdots Y_j$. Conditional on the entire target
process $Y$, the $V_j$ are independent and have the semicircle moments
through degree $r_j$. In particular,
\begin{equation}
 \mathcal T_X=\sigma(Y_1,Y_2,\ldots).
 \label{prob:universal-tail}
\end{equation}

With $R_j=1+2^{-j}$, the unnormalized gross split and merge energies are
\begin{equation}
 D=\frac1{64}\sum_{j\ge1}R_j\alpha_j^2,\qquad
 C=\frac1{64}\sum_{j\ge1}R_{j+1}\alpha_j^2.
 \label{prob:universal-energies}
\end{equation}
The canonical lift satisfies
\begin{equation}
 Z_n=\sum_{j\le n}\alpha_jV_je_j,\qquad
 Z_\infty=\sum_{j\ge1}\alpha_jV_je_j,\qquad
 \|Z_\infty\|\le\frac14\sum_j\alpha_j,
 \label{prob:universal-lift}
\end{equation}
and, under escape,
\begin{equation}
 \E[Z_\infty\mid Y]=0,\qquad
 \E\|Z_\infty\|^2=\frac1{64}\sum_j\alpha_j^2.
 \label{prob:universal-lift-moments}
\end{equation}
A common positive rescaling makes both gross energies arbitrarily small.
\end{theorem}

\begin{proof}
Keep the prefix transition law and quadrature weights from
\cref{prob:r24:thm:all-processes}, but multiply every transverse position
in row $j$ by $\alpha_j$. Choose the common short width $w_j>0$
smaller than the scaled minimum separation and at most $1/2$.
Use centres $c_{j,u}=\alpha_jx_{j,u}e_j$ and contacts
\[
 y^{(j)}_{uv}=c_{j,u}+c_{j+1,v}.
\]
The long sides remain one. Each contact is central in both short
directions and at least $1/4$ from the long-side endpoints, giving
clearance at least $\frac12\min(w_j,w_{j+1})$.

The two conditional mean identities
\eqref{prob:r24:eq:forward-moments}--\eqref{prob:r24:eq:backward-moments}
survive this scaling. Incoming and outgoing resultants are still the
block centres. Thus the masses, loads and forces in
\eqref{prob:r24:eq:block-data} and \eqref{prob:r24:eq:forces} remain
balanced, and all material totals are unchanged.
The escape-prefix formula \eqref{prob:r24:eq:escape-prefix} is unchanged
as well: escape has probability $1/2$, and conditioning on it restores
the target law and independent conditional quadrature choices.

Put $v_j=\alpha_j^2/64$. At the root the split energy is $R_1v_1$.
Across the interface from row $j$ to $j+1$, contact minus parent
resultant is $c_{j+1,v}$, whereas contact minus child resultant is
$c_{j,u}$. Summing the corresponding squared displacements gives
\[
 D_{\text{row }j}=R_{j+1}v_{j+1},\qquad
 C_{\text{row }j+1}=R_{j+1}v_j,\qquad C_{\text{row }1}=0.
\]
This proves \eqref{prob:universal-energies}. The canonical increment is
$c_{j+1,v}$, proving \eqref{prob:universal-lift}. Absolute summability
bounds every partial sum, including stopped paths. Conditional centring
and independence eliminate cross terms and give
\eqref{prob:universal-lift-moments}.

For \eqref{prob:universal-tail}, a coordinate in any row
$j\ge\max(m,N)$ identifies $Y_1,\ldots,Y_m$. Hence $\sigma(Y)$ lies
in every coordinate tail. Conversely, condition on a target sequence
$y$. The coordinate law $K_y$ is a product, so every tail event $A$
has $K_y(A)\in\{0,1\}$. The measurable set
$B=\{y:K_y(A)=1\}$ satisfies
$\PP(A\triangle\{Y\in B\})=0$ by disintegration.
Completed tails cause no additional difficulty: choose one
representative of $A$ in each raw tail and take their limsup.
\end{proof}

The moment identities concern $V_j$, the physical transverse coordinate
divided by $\alpha_j$. A degree-$a$ moment of the physical transverse coordinate
has the additional factor $\alpha_j^a$. The construction retains
positive clearance at every finite row, while the decoder must resolve
gaps tending to zero. All tail assertions are conditioned on escape;
an absorbed path can remain at a nonzero block centre indefinitely.

\begin{theorem}[A compact lifted boundary that decodes the path]
\label{prob:compact-process-code}
The scales in \cref{prob:finite-energy-universal} can be chosen so that
$Z_\infty$ determines every row coordinate and therefore the entire
prescribed process. Its law is nonatomic and has compact support of
Hausdorff dimension zero. The code and its inverse on its image are
continuous. These conclusions are compatible with arbitrarily small
positive gross energy.
\end{theorem}

\begin{proof}
Let $\mathcal U_j$ be the finite support alphabet of $V_j$, let
$\delta_j>0$ be its minimum separation, and put $M=1/4$.
Choose the scales recursively so that
\begin{equation}
 2M\sum_{\ell>j}\alpha_\ell<\alpha_j\delta_j.
 \label{prob:code-separation}
\end{equation}
For example, require $\alpha_{j+1}\le\alpha_j/2$ and then make
$\alpha_{j+1}$ small enough that
$4M\alpha_{j+1}<\alpha_j\delta_j$.
The map
\[
 F:\prod_j\mathcal U_j\longrightarrow\R^2,\qquad
 F(u)=\sum_j\alpha_ju_je_j
\]
is continuous by uniform absolute convergence. At the first differing
coordinate $j$ of $u,v$,
\[
 \|F(u)-F(v)\|\ge
 \alpha_j|u_j-v_j|-2M\sum_{\ell>j}\alpha_\ell>0.
\]
Thus $F$ is injective. Compactness of its domain makes its inverse on
the image continuous.

Put $N_j=\prod_{\ell\le j}|\mathcal U_\ell|$ and
$\rho_j=M\sum_{\ell>j}\alpha_\ell$. In the same recursion also impose
\[
 \rho_j\le2^{-j^2}N_j^{-j}.
\]
There are $N_j$ prefix cylinders, whose images lie in balls of radius
$\rho_j$. For every $s>0$,
\[
 N_j(2\rho_j)^s\le2^s2^{-sj^2}N_j^{1-sj}\longrightarrow0.
\]
The compact image therefore has Hausdorff dimension zero.

To exclude atoms, consider any conditional quadrature and an atom of
weight $p$ at $u$. Its mean and variance give
\[
 1/64+u^2=\E(V_j-u)^2\le4M^2(1-p),
\]
so $p\le15/16$. Given the target path, any prescribed first $n$
quadrature choices have probability at most $(15/16)^n$.
Every infinite coordinate sequence consequently has probability zero,
even after averaging over the target law. Injectivity of $F$ proves
nonatomicity of the lifted law.
\end{proof}

The physical limiting position is zero, while the lifted endpoint can
retain every coordinate used along the route. The additional
information is stored at progressively smaller spatial scales.

\FloatBarrier
\input{prob_tail_figure}
\FloatBarrier

Write $A=(\alpha_jV_j)_{j\ge1}$ for the clean scalar trajectory.

\begin{theorem}[Gaussian observations preserve the prior measure class]
\label{prob:gaussian-universal-posterior}
In \cref{prob:finite-energy-universal}, observe the scalar transverse
coordinates with independent Gaussian noise,
\[
 O_j=\alpha_jV_j+\sigma G_j,\qquad
 G_j\overset{\rm iid}{\sim}N(0,1),\qquad \sigma>0.
\]
The complete observed law is equivalent to
$Q_\sigma=N(0,\sigma^2)^{\otimes\N}$ and has a trivial tail sigma-field.
Almost surely, the posterior law of the entire target process satisfies
\begin{equation}
 \mathcal L(Y\mid O_1,O_2,\ldots)\sim\nu.
 \label{prob:universal-posterior}
\end{equation}
The posterior lifted law is likewise equivalent to its prior.
Thus any prior-nonconstant function of $Y$ cannot be recovered almost
surely from the complete noisy trajectory. The same geometry works
for every fixed $\sigma>0$.
\end{theorem}

\begin{proof}
Every possible clean scalar path $x_j=\alpha_jV_j$ belongs to $\ell^2$.
For a fixed such path, the finite output likelihood ratios under
$Q_\sigma$ are
\[
 L_n(o)=\exp\left(
   \sigma^{-2}\sum_{j\le n}x_jo_j
   -\frac1{2\sigma^2}\sum_{j\le n}x_j^2\right).
\]
The Gaussian series converges almost surely, and
\[
 \sup_n\E_{Q_\sigma}L_n^2
 =\exp\left(\sigma^{-2}\sum_jx_j^2\right)<\infty.
\]
The likelihood martingale therefore converges in $L^1$ to a strictly
positive density of mean one. Its finite marginals are the prescribed
shifted Gaussian laws, proving equivalence for every clean path.

Let $P_A$ denote its law. Fubini on measurable sections gives
$\mathcal L(A,O)\sim P_A\otimes Q_\sigma$ in both directions.
Disintegration then gives posterior equivalence for $A$, and hence
for its measurable functions $Y$ and $Z_\infty$.
In particular, every event of prior probability strictly between zero
and one retains posterior probability strictly between zero and one
almost surely. Finally, the marginal observed law is equivalent to
$Q_\sigma$, so its tail is trivial by the product zero--one law.
\end{proof}

There is also a quantitative bound. With mutual information measured
in natural units, the Gaussian relative-entropy chain rule gives
\begin{equation}
 I(Y;O_1,O_2,\ldots)
 \le\frac1{128\sigma^2}\sum_j\alpha_j^2.
 \label{prob:universal-noisy-information}
\end{equation}
Indeed, the mean squared occupation of the transverse coordinate is
$\sum_j\alpha_j^2/64$. Comparing finite Gaussian output prefixes with
$Q_\sigma$ and passing to the limit proves
\[
 I(A;O)+D(P_O\|Q_\sigma)
 =\frac1{128\sigma^2}\sum_j\alpha_j^2.
\]
Here $D(P\|Q)=\int\log(dP/dQ)\,dP$ and
$I(A;B)=D(P_{A,B}\|P_A\otimes P_B)$; the information identity is
developed further in \cref{prob:occupation-information}.
For the injective code of \cref{prob:compact-process-code}, $A$ and
$Z_\infty$ determine one another, so the same identity holds with
$I(Z_\infty;O)$ in place of $I(A;O)$.

The spatial limit is zero, and
Theorem~\ref{prob:empirical-noise-limit} recovers that limit from noisy
observations. Reading $Y$ requires resolving the shrinking differences
before taking the limit. The uniform-clearance obstruction in
Theorem~\ref{prob:uniform-clearance-tail} explains why those small
scales are necessary when the prescribed process law is nonatomic.

\subsection{Moment tests and empirical laws}\label{prob:moment-limits}
We now study the unscaled labels $V_j=x_{j,U_j}$ in
Theorem~\ref{prob:r24:thm:all-processes}. Increasing the moment order makes
every fixed polynomial test eventually independent of the target state.
Polynomial approximation gives convergence for continuous tests, while the
coordinate still identifies its disjoint support at a resolution that may
shrink with the row.

In the finite-energy version, these same labels give physical positions
$X_j=\alpha_jV_je_j$. The conclusions below concern $V_j$; they are
compatible with $X_j\to0$ because they examine positions after dividing
by the row scale $\alpha_j$.

Let $\scm$ denote the semicircle probability measure on $[-1/4,1/4]$,
obtained from the usual radius-two semicircle law by scaling by $1/8$.
Its moments are $\int x^a\,d\scm(x)=8^{-a}b_a$.

\begin{lemma}[Finite moments control bounded-resolution tests]\label{prob:r24:lem:bernstein}
Let $\alpha,\beta$ be probability measures on $[-1/4,1/4]$ with common
moments through degree $r\ge1$. For every Lipschitz function $g$,
\begin{equation}
 \left|\int g\,d\alpha-\int g\,d\beta\right|
 \le\frac{\operatorname{Lip}(g)}{2\sqrt r}.\label{prob:r24:eq:bernstein-error}
\end{equation}
\end{lemma}
\begin{proof}
Write $x=z/2-1/4$ with $0\le z\le1$, and let $B$ be binomial with
parameters $r,z$. The Bernstein polynomial
\[
 p_r(x)=\E\,g\left(\frac{B}{2r}-\frac14\right)
\]
has degree at most $r$ in $x$. Since $\Var(B/r)=z(1-z)/r$, Cauchy--Schwarz
gives
\[
 |p_r(x)-g(x)|\le\frac{\operatorname{Lip}(g)}2
       \sqrt{\frac{z(1-z)}r}
 \le\frac{\operatorname{Lip}(g)}{4\sqrt r}.
\]
Integrating the error twice and using $\int p_r\,d\alpha=\int p_r\,d\beta$
proves \eqref{prob:r24:eq:bernstein-error}.
\end{proof}

\begin{theorem}[Arbitrary decoded laws with asymptotically independent coordinates]
\label{prob:r24:thm:asymptotic-iid}
In \cref{prob:r24:thm:all-processes}, suppose $r_j\to\infty$, and put
$V_j=x_{j,U_j}$ under the escape-conditioned law. The decoder still
recovers the prescribed process. At the same time, the following
statements hold for every prescribed law $\nu$.

For any distinct indices $j_1,\ldots,j_s$ and polynomials
$\deg g_a\le r_{j_a}$,
\begin{equation}
 \E\prod_{a=1}^s g_a(V_{j_a})
 =\prod_{a=1}^s\int g_a\,d\scm.\label{prob:r24:eq:exact-semimoments}
\end{equation}
For functions satisfying $|g_a|\le1$ and
$\operatorname{Lip}(g_a)\le1$,
\begin{equation}
 \left|\E\prod_{a=1}^s g_a(V_{j_a})
       -\prod_{a=1}^s\int g_a\,d\scm\right|
 \le\sum_{a=1}^s\frac1{2\sqrt{r_{j_a}}}.\label{prob:r24:eq:product-error}
\end{equation}
For every fixed $s\ge1$, the late-window laws and the empirical window
measures satisfy
\begin{align}
 \mathcal L(V_j,\ldots,V_{j+s-1})&\Longrightarrow\scm^{\otimes s}
             &&(j\to\infty),\label{prob:r24:eq:window-weak}\\
 \frac1N\sum_{j=1}^N\delta_{(V_j,\ldots,V_{j+s-1})}
    &\Longrightarrow\scm^{\otimes s}
             &&\text{almost surely as }N\to\infty.\label{prob:r24:eq:empirical-weak}
\end{align}
All integer window lengths can be included on the same probability-one set.
\end{theorem}
\begin{proof}
Conditional on the target path, the $V_j$ are independent and their laws
match $\scm$ through degree $r_j$. This proves
\eqref{prob:r24:eq:exact-semimoments}. Apply
\cref{prob:r24:lem:bernstein} to each conditional integral and telescope
the product to obtain \eqref{prob:r24:eq:product-error}.

Every fixed multivariate monomial has its product semicircle expectation
in all sufficiently late windows. Uniform polynomial approximation on
the compact cube gives \eqref{prob:r24:eq:window-weak}.

For empirical convergence, fix a monomial on $s$ coordinates and condition
on the target path. Partition window starts modulo $s$. Within each
class the windows use disjoint coordinates, so their monomial values
are independent, bounded and eventually have the product semicircle
mean. The independent strong law applies since the variances divided
by squared indices are summable. Combine the $s$ residue classes and
integrate the conditional probability-one assertion. Intersect over
all monomials and integer $s$, then use uniform polynomial approximation
to obtain \eqref{prob:r24:eq:empirical-weak} on one probability-one set.
\end{proof}

The decoder depends on the row and resolves increasingly close points.
The limits concern weak convergence; each finite-row law remains discrete.
Full-support target laws share the normalized polynomial observations
while their cylinder probabilities and block loads vary.

\begin{corollary}[Increasingly high moments with explicit geometric control]
\label{prob:r24:cor:growing-orders}
For the universal prefix realization on $q$ symbols, choose $r_j=j$.
Then
\begin{equation}
 K_j\le q^j(\lceil j/2\rceil+1),\qquad
 w_j\ge\frac{3}{32(\lceil j/2\rceil+1)^3(q^j+1)}.
 \label{prob:r24:eq:universal-growth}
\end{equation}
Every fixed-degree normalized local force moment is independent of the
full-support target law above a sufficiently high row. The same stack
satisfies all conclusions of \cref{prob:r24:thm:asymptotic-iid}.
\end{corollary}
\begin{proof}
Use $n_j\le q^j$ in \eqref{prob:r24:eq:universal-width} and
\eqref{prob:r24:eq:width-choice}. For local degree $d$, both neighbouring moment
orders exceed $d$ once the row is sufficiently high, so
\cref{prob:r24:prop:observations} applies. The temporal conclusions follow from
$r_j\to\infty$.
\end{proof}

\section{Which boundary laws can forces carry?}\label{bd:v:main-theorem-exact-vector-boundary-classification}

When $\sum_vD_v<\infty$, Theorem~\ref{prob:finite-energy} gives limits
for the original position and its canonical lift. Their escaped pair
$(X,Z)$ records the eventual physical position together with the
displacements retained from merged histories. We now ask which joint
laws of these two quantities a balanced physical system can produce.

The martingale condition $\mathbb E[Z\mid X]=X$ is one necessary test.
Further constraints come from the way a merger treats its arriving
histories. Suppose two histories enter a state with lifted positions
$a$ and $b$. From that state onward they have the same conditional
future. If the future lifted increment is $R$, their terminal pairs are
$(X,a+R)$ and $(X,b+R)$. They differ by the fixed translation $b-a$ in
the lifted coordinate. A physical merger can therefore identify parts
of a proposed law only where that law has positive measure in common
with such a translate.

For this classification, escape has positive probability and boundary
laws are conditioned on escape. The physical systems have positive
variable masses, finite rows, finite point
contacts, nonoverlapping box interiors in each row, geometric mass centres,
and finite gross split energy. A boundary pair may be a specified vector
projection of the full physical pair. The theorem below also prescribes
all the additional boundary coordinates in its constructed realization.

Let \(\pi\) be a compact probability on
\(\mathbb R^k\times\mathbb R^k\), with coordinates \((X,Z)\). For
\(h\in\mathbb R^k\), put \[
T_h(x,z)=(x,z+h),\qquad
\rho_h^\pi=\pi\wedge(T_{-h})_\#\pi.
\] Here $T_h$ moves the lifted coordinate while retaining the original
coordinate. For finite measures $\alpha,\beta$, their greatest common submeasure is
$\alpha\wedge\beta$, whose density relative to $\alpha+\beta$ is the
minimum of their two densities. The completed
sigma-algebra \(\mathcal I_\pi\) is defined by \begin{equation}
L^2(\mathcal I_\pi)
=\left\{f\in L^2(\pi):
\int|f(x,z+h)-f(x,z)|^2\,d\rho_h^\pi=0
\text{ for every }h\right\}.
\label{bd:v:eq:T.1}
\end{equation} Each condition is imposed only on the indicated local overlap. Every
function of \(X\) is \(\mathcal I_\pi\)-measurable.

For a finite measure $\nu$ on $\mathbb R^k$, we use the same notation
$\mathcal I_\nu$ with ordinary translations $\tau_hz=z+h$ and overlap
$\rho_h^\nu=\nu\wedge(\tau_{-h})_\#\nu$. Joint laws use $T_h$, which
keeps $X$ fixed; marginal laws use $\tau_h$. All invariant sigma-algebras
are completed under the measure in question.

The phrase ``common submeasure'' matters. Two curves can intersect at a
point while the probabilities carried by them have no common positive
mass. Such an intersection imposes no invariance condition. If a
translation carries a positive part of one branch of the law onto
another, every invariant function must take the same values on those
matched parts. Figure~\ref{bd:fig:fixed_variable_gap} illustrates this
difference for two binary martingale laws.

The sigma-algebra $\mathcal I_\pi$ records all measurable distinctions
that survive these identifications. The classification will require
\[
 \mathbb E[Z\mid\mathcal I_\pi]=X.
\]
Thus after every surviving distinction has been specified, the mean
lifted position must still be the original position. If
$\mathcal I_\pi=\sigma(X)$ modulo null sets, this is the usual
martingale condition. If $\mathcal I_\pi$ is the full sigma-algebra,
the condition becomes $Z=X$. The theorem determines all intermediate
cases through the same conditional expectation.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.55cm,y=.61cm,>=Stealth,font=\small]
 \begin{scope}
  \node[align=center,font=\small\bfseries] at (1.5,5.0)
    {A fixed gap};
  \draw[->,gray!65] (.65,-.55)--(2.45,-.55) node[right] {$X$};
  \draw[->,gray!65] (.65,-.55)--(.65,3.8) node[above] {$Z$};
  \draw[blue!65!black,very thick] (1,0)--(2,1);
  \draw[orange!80!black,very thick] (1,2)--(2,3);
  \node[anchor=west] at (2.05,1) {$Z=X-1$};
  \node[anchor=west] at (2.05,3) {$Z=X+1$};
  \draw[<->,black] (1.45,.45)--(1.45,2.45)
    node[midway,left] {$h=2$};
  \node[below] at (1,-.55) {$1$};
  \node[below] at (2,-.55) {$2$};
  \node[align=center] at (1.55,-3.25)
    {The same translation matches\\the branches for every $X$.};
 \end{scope}
 \begin{scope}[xshift=7.8cm,y=.29cm]
  \node[align=center,font=\small\bfseries] at (1.5,10.5)
    {A varying gap};
  \draw[->,gray!65] (.65,-3.1)--(2.45,-3.1) node[right] {$X$};
  \draw[->,gray!65] (.65,-3.1)--(.65,7.9) node[above] {$Z$};
  \draw[blue!65!black,very thick] (1,-1)--(2,-2);
  \draw[orange!80!black,very thick] (1,3)--(2,6);
  \draw[blue!65!black,dashed,thick] (1,5)--(2,4);
  \fill[black] (1.5,4.5) circle (1.9pt);
  \draw[->,black] (1.5,-1.5)--(1.5,4.4)
    node[midway,left] {$h=6$};
  \node[anchor=west] at (2.05,-2) {$Z=-X$};
  \node[anchor=west] at (2.05,6) {$Z=3X$};
  \node[below] at (1,-3.1) {$1$};
  \node[below] at (2,-3.1) {$2$};
  \node[align=center] at (1.55,-6.85)
    {A fixed translation matches\\the branches at at most one $X$.};
 \end{scope}
\end{tikzpicture}
\caption{Two scalar martingale laws, with $X$ uniform on $[1,2]$ and
equal probabilities on the displayed branches. On the left, translation
by $2$ matches the lower branch to the upper branch on a set of positive
mass. The invariant is generated by $X$, and the law is realizable. On
the right, the gap is $4X$; any fixed nonzero translation meets the
opposite branch at at most one value of $X$, a null event. The invariant
is then full and the law fails the criterion. The dashed line is the
lower branch translated by $6$. The two panels use different vertical
scales.}
\label{bd:fig:fixed_variable_gap}
\end{figure}

The definition is independent of the representatives of $f$, since
$\rho_h^\pi\leq\pi$ and $(T_h)_\#\rho_h^\pi\leq\pi$. Each quadratic
form is bounded by $4\|f\|_2^2$. Equality along every overlap is preserved
under countable Boolean operations on indicator functions. It therefore
defines a completed sigma-algebra; level sets and approximation by simple
functions identify its $L^2$ space with the displayed intersection.

A countable family of translations determines this same space. Indeed,
the complements of the closed kernels form an open cover of the complement
of their intersection in the separable metric space $L^2(\pi)$. A
countable subcover suffices. The group generated by those translations is
countable. This reduction preserves every overlap constraint that matters
to the measure and makes the subsequent extraction countable.

A translated-simplex kernel has a fixed affinely independent offset tuple
$v_0=0,v_1,\ldots,v_r\in\mathbb R^k$, with $r\le k$, and the form
\[
 X=A+\sum_{i=0}^rP_iv_i,\qquad Z=A+v_B,
 \qquad \mathbb P(B=i\mid A,P)=P_i.
\]
The translation $A$ and positive probabilities $P_i$ may vary, with
$\sum_iP_i=1$. They are latent variables: conditioning on them leaves a
finite simplex whose barycentre is $X$. A countable mixture permits a
countable list of fixed offset tuples. The case $r=0$ is diagonal.
This is the finite building block in condition 3 below.

\begin{theorem}[Classification of compact boundary laws]\label{bd:v:theorem}\label{bd:classification}
The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The pair \((X,Z)\) is a prescribed vector projection of the original
  and canonical lifted escaped boundaries of a finite-energy support
  system in some finite horizontal dimension.
\item
  \(\mathbb E_\pi[Z\mid\mathcal I_\pi]=X\).
\item
  The law \(\pi\) is a countable sum of a diagonal measure and
  translated-simplex martingale measures with at most \(k+1\) affinely
  independent atoms in each latent simplex kernel, using countably many
  fixed vector offset patterns.
\item
  There is a physical system in \(k+1\) horizontal coordinates whose
  full escaped boundary pair is \begin{equation}
  (\mathbf X_\infty,\mathbf Z_\infty)=((X,0),(Z,0)).
  \label{bd:v:eq:T.2}
  \end{equation}
\end{enumerate}

The realization in condition 4 uses axis-aligned rectangular boxes with
geometric mass centres, positive variable masses, finite rows, disjoint
footprint interiors within each row, and positive clearance at every
used contact. After a common affine normalization of the target
endpoints into \([-1/8,1/8]^k\), its footprints lie in the unit
horizontal box and \begin{equation}
\sum_vm_v=1,\qquad \sum_v|v|m_v=1,
\qquad W_o=2,\qquad E=1,
\qquad D\le\frac{4k+1}{128}.
\label{bd:v:eq:T.3}
\end{equation} Both boundary coordinates of the one auxiliary dimension are zero. Arbitrarily many finite padding stages may be inserted between
successive finite refinements. The theorem does not prescribe a common
bound on those delays or assert realization in \(k\) horizontal
coordinates.
\end{theorem}

\begin{corollary}[Translation rigidity]\label{bd:rigidity}
If $\pi\perp(T_h)_\#\pi$ for every $h\ne0$, a physical boundary law
$\pi$ is supported on $X=Z$. Likewise, if a compact lifted marginal
$\nu$ is singular to each nonzero translate, every physical coupling with
lifted law $\nu$ has $X=Z$.
\end{corollary}
\begin{proof}
In the joint case all nonzero overlap measures vanish, so every function
is invariant and Theorem~\ref{bd:classification} gives $Z=X$. In the marginal
case every joint overlap projects to a submeasure of the corresponding
marginal overlap, so the same argument applies to each possible coupling.
\end{proof}

\subsection{Why invariant balance is necessary}\label{bd:v:necessity}

The common-future argument is independent of dimension. At an escaping
vertex \(v\), let \(\Lambda_v(dx,dr)\) be the law of the eventual
original projected boundary and the future projected lifted increment.
It is independent of the arriving prefix. If two positive-probability
prefixes have lifted positions \(a,b\), their translated future laws
\((T_a)_\#\Lambda_v\) and \((T_b)_\#\Lambda_v\) are dominated by
positive multiples of \(\pi\). Consequently \((T_a)_\#\Lambda_v\) is
dominated by a positive multiple of \(\rho_{b-a}^\pi\).

The sigma-algebra \(\mathcal I_\pi\) is countably generated modulo null
sets, because its indicators form a separable subset of \(L^2(\pi)\).
Encode it by a measurable label \(J\). Every generator takes the same
value at \((x,a+r)\) and \((x,b+r)\) for almost every common future.
Each finite state has finitely many prefixes, so the invariant label
depends on the common future independently of the arriving prefix.

Conditioning on \(S_n\) and \(J\) therefore preserves the prefix law.
Its mean is the incoming resultant, including after conditioning on
escape. Thus \[
\mathbb E[Z_n-X_n\mid S_n,J,\mathrm{escape}]=0.
\] Finite gross energy gives \(L^2\) convergence of both processes.
Testing against bounded functions of \(J\) and passing to the limit
gives \[
\mathbb E[Z-X\mid J,\mathrm{escape}]=0.
\] Since \(X\) is invariant, this is condition 2.

\subsection{How sufficiency is proved}\label{bd:v:sufficiency-and-equivalence}

Section~\ref{bd:v:part-a.-invariant-balance-and-countable-simplex-decomposition} proves \(2\Longleftrightarrow3\). Its proof reduces the overlap
conditions to a countable translation group, forms the convex hull of
accessible orbit displacements, places zero in its relative interior by
invariant mean balance, and extracts dominated simplex components. The
extraction exhausts the original measure.

Theorem~\ref{bd:geometry} realizes every component in condition 3 and their countable
compactly bounded mixtures, proving condition 4. Its exponent intervals
separate the auxiliary blocks while their positions tend to zero; the
conditional absorption drift is balanced by their geometric mass
centres. Condition 4 immediately implies condition 1 by projection.

For \(k=1\), this strengthens the scalar case to the full
pair \(((X,0),(Z,0))\) in two horizontal coordinates. More generally,
every admissible \(k\)-dimensional projection from any
finite-dimensional physical system has a realization in \(k+1\)
dimensions with all additional boundary coordinates fixed to zero.

\subsection{Local overlaps and globally invariant functions}\label{bd:v:d.2.-local-overlaps-and-globally-invariant-functions}\label{bd:local_global}

Local overlap conditions can be expressed by globally invariant Borel
functions. We state the bridge for a countable group $\Gamma$ acting by
Borel automorphisms on a standard Borel space $Y$, with finite measure
$\mu$. Let $\mathcal I_\Gamma$ be the completed sigma-algebra of
globally invariant Borel sets, and put \[
\rho_g=\mu\wedge(g^{-1})_\#\mu.
\] A measurable function \(H\) is the restriction of a globally
invariant Borel function, modulo \(\mu\)-null sets, if and only if \begin{equation}
H(gy)=H(y)\quad\rho_g\text{-almost everywhere for every }g\in\Gamma.
\label{bd:v:eq:D.6}
\end{equation} The forward implication is immediate. For the converse, set
$\bar\mu=\sum_gw_g g_\#\mu$, where all $w_g>0$ and $\sum_gw_g=1$,
and $f=d\mu/d\bar\mu$. For any \(a,b\in\Gamma\),
the common measure \[
\lambda_{a,b}=(a^{-1})_\#\mu\wedge(b^{-1})_\#\mu
\] is equivalent on its carrier to \(\bar\mu\) restricted to the set
where \(f(ay)>0\) and \(f(by)>0\). Moreover, \[
a_\#\lambda_{a,b}
\le\mu\wedge(ab^{-1})_\#\mu
=\rho_{ba^{-1}}.
\] Equation \eqref{bd:v:eq:D.6} gives \(H(ay)=H(by)\) on that common carrier.
Countability removes all exceptions simultaneously. Define
\(\widetilde H(y)\) to be \(H(gy)\) for the first accessible group
element in a fixed enumeration. Outside one invariant \(\bar\mu\)-null
set, this value is independent of the choice and is globally invariant.
Extend it by zero on the exceptional invariant set. It agrees with \(H\)
almost everywhere under \(\mu\).

Thus the sigma-algebra obtained from local overlaps for this countable
group is \(\mathcal I_\Gamma\) modulo null sets. The conditional expectations in the two formulations therefore agree.

\subsection{Decomposing the invariant balance condition}\label{bd:v:part-a.-invariant-balance-and-countable-simplex-decomposition}

Subtracting $x$ reduces the problem to decomposing displacement into
centred simplices. Finite-dimensional convexity finds a simplex;
countability finds a positive measure with that pattern. Removing such
pieces exhausts the law. This measure decomposition requires only
integrable displacement; compactness enters the physical construction.

\label{bd:v:a.1.-statement-for-one-countable-translation-group}

Let \(k\ge1\), let \(G\subseteq\mathbb R^k\) be a countable additive
subgroup, and put \[
T_g(x,z)=(x,z+g).
\] Let \(\mu\) be a finite positive Borel measure on
\(\mathbb R^k\times\mathbb R^k\) such that \[
\int\|z-x\|\,\mu(dx,dz)<\infty.
\] Suppose that \begin{equation}
\int_A(z-x)\,\mu(dx,dz)=0
\quad\text{for every globally $G$-invariant Borel set }A.
\label{bd:v:eq:A.1}
\end{equation}

\begin{theorem}[Countable translated-simplex decomposition]\label{bd:v:theorem-1}\label{bd:simplex_decomposition}
There is a countable decomposition \begin{equation}
\mu=\mu_\Delta+\sum_{n\ge1}\eta_n,
\label{bd:v:eq:A.2}
\end{equation} where \(\mu_\Delta=\mu|_{\{x=z\}}\), and every \(\eta_n\) is a
martingale measure of the form \begin{equation}
\eta_n(dx,dz)
=\int\sum_{i=0}^{m_n}p_{n,i}(x,a)
\,\delta_{(x,a+g_{n,i})}(dx,dz)\,\lambda_n(dx,da).
\label{bd:v:eq:A.3}
\end{equation} Here \(1\le m_n\le k\), the offsets
\(g_{n,0}=0,g_{n,1},\ldots,g_{n,m_n}\in G\) are affinely independent,
and \begin{equation}
p_{n,i}>0,\qquad \sum_i p_{n,i}=1,
\qquad a+\sum_i p_{n,i}g_{n,i}=x
\label{bd:v:eq:A.4}
\end{equation} hold \(\lambda_n\)-almost everywhere. Every component is supported on
the support of \(\mu\). In particular, for compact \(\mu\), all
endpoints retain the original compact bound.

The number \(k+1\) of atoms is sharp: for a nondegenerate \(k\)-simplex
containing \(x\) in its relative interior, a probability on its vertices
with barycentre \(x\) uses all \(k+1\) vertices. Every nonzero centred
submeasure has the same property.

The decomposition allows arbitrary latent variation of the translation
\(a\) and the barycentric probabilities. Its countability concerns the
list of offset patterns.
\end{theorem}

\subsection{A quasi-invariant envelope}\label{bd:v:a.2.-a-quasi-invariant-envelope}

Choose strictly positive weights \(w_g\) with \(\sum_{g\in G}w_g=1\) and
define \begin{equation}
\bar\mu=\sum_{g\in G}w_g(T_g)_\#\mu.
\label{bd:v:eq:A.5}
\end{equation} The measures \((T_h)_\#\bar\mu\) and \(\bar\mu\) are equivalent for
every \(h\in G\). Also \(\mu\ll\bar\mu\). Choose a Borel version \[
f=\frac{d\mu}{d\bar\mu}.
\] At a basepoint \(y=(x,z)\), define the accessible displacement set \begin{equation}
S_y=\{z+g-x:g\in G,\ f(T_g y)>0\},
\qquad C_y=\overline{\operatorname{conv}}S_y.
\label{bd:v:eq:A.6}
\end{equation} The set \(S_y\) is nonempty on a \(G\)-invariant set of full
\(\bar\mu\)-measure. Indeed, the saturation of \(\{f>0\}\) is invariant,
has full \(\mu\)-measure, and therefore has full \(\bar\mu\)-measure by
\eqref{bd:v:eq:A.5}.

The map \(y\mapsto C_y\) is measurable as a map into the nonempty closed
convex subsets of \(\mathbb R^k\). One direct verification is to
enumerate all rational convex combinations of the countable vectors in
\eqref{bd:v:eq:A.6}, retaining a combination only when all its entries are accessible.
These give a countable measurable dense subset of \(C_y\), from which
distances to rational points are measurable.

Moreover, \begin{equation}
S_{T_hy}=S_y,\qquad C_{T_hy}=C_y
\quad(h\in G).
\label{bd:v:eq:A.7}
\end{equation} This is a literal reindexing of \(G\). Thus all constructions below
that depend only on \(C_y\) are globally invariant; no measurable orbit
quotient is needed.

If \(\mu\) is compactly supported, a Borel density version can be chosen
to vanish off that compact support. Every \(C_y\) then lies in one fixed
compact ball. The unbounded case uses only closed convexity and the
integrability in Theorem~\ref{bd:simplex_decomposition}.

\subsection{Invariant balance puts zero in the relative interior}\label{bd:v:a.3.-invariant-balance-puts-zero-in-the-relative-interior}

The set $S_y$ consists of the displacement vectors reachable from the
same basepoint by the chosen translations; $C_y$ is their closed convex
hull. Reindexing the group leaves this set unchanged along an orbit.
If zero lay on the wrong side of a supporting hyperplane, its normal
would give an invariant choice of a scalar displacement that is
nonnegative everywhere and positive somewhere. Invariant mean balance
rules this out. The measurable construction below lets us apply that
hyperplane argument simultaneously to the changing sets $C_y$.

\begin{lemma}[Relative interior of the accessible convex hull]\label{bd:v:lemma-2}
Under \eqref{bd:v:eq:A.1}, \begin{equation}
0\in\operatorname{ri}C_y
\quad\text{for $\bar\mu$-almost every }y.
\label{bd:v:eq:A.8}
\end{equation}
\end{lemma}

\subsubsection{A measurable choice of separator}\label{bd:v:a-measurable-choice-of-separator}

For a nonempty closed convex set \(C\subseteq\mathbb R^k\), one can
choose a bounded Borel vector \(u(C)\) such that \begin{equation}
u(C)\cdot v\ge0\quad(v\in C),
\label{bd:v:eq:A.9}
\end{equation} and \begin{equation}
0\notin\operatorname{ri}C
\quad\Longrightarrow\quad
\sup_{v\in C}u(C)\cdot v>0.
\label{bd:v:eq:A.10}
\end{equation} The vector can be zero when \(0\in\operatorname{ri}C\).

Here is an explicit way to obtain such a Borel choice. Choose a
countable dense sequence \((q_j)\) in \(\mathbb R^k\) and strictly
positive weights \(b_j\) with \(\sum_jb_j=1\) and
\(\sum_jb_j\|q_j\|<\infty\). Let \[
c_j(C)=P_C(q_j),\qquad c(C)=\sum_jb_jc_j(C),
\] where \(P_C\) is Euclidean metric projection. The projected points
are dense in \(C\), and the sum converges since \[
\|P_C(q_j)\|\le\|q_j\|+\|P_C(0)\|.
\] Every proper supporting face omits at least one projected point. The
positive weighted average therefore belongs to \(\operatorname{ri}C\).

Set \begin{equation}
K_C=\{u:u\cdot v\ge0\text{ for every }v\in C\},
\qquad u(C)=P_{K_C\cap\overline B(0,1)}c(C).
\label{bd:v:eq:A.11}
\end{equation} The dependence on \(C\) is Borel. Metric projection onto \(C\) can be
recovered by approximate minimizers in the countable dense set described
above. The last projection can be recovered by minimizing over finer
finite nets of the unit ball, imposing the first \(N\) inequalities
\(u\cdot c_j(C)\ge-1/N\), and choosing the net mesh smaller than \[
\frac{1}{N(1+\max_{j\le N}\|c_j(C)\|)}.
\] Any cluster point satisfies all inequalities, and uniqueness of the
minimum forces convergence to \eqref{bd:v:eq:A.11}. All finite choices can use a fixed
ordering to be Borel.

If \(0\notin\operatorname{ri}C\), finite-dimensional separation gives
\(w\in K_C\) with \(w\cdot c(C)>0\). A sufficiently small positive
multiple of \(w\) is closer to \(c(C)\) than zero is, so \(u(C)\ne0\).
The projection inequality against the feasible point zero gives \[
u(C)\cdot c(C)\ge\|u(C)\|^2>0.
\] Thus \eqref{bd:v:eq:A.9}-\eqref{bd:v:eq:A.10} hold. This construction also applies to unbounded
closed convex sets.

\subsubsection{Proof of Lemma~\ref{bd:v:lemma-2}}\label{bd:v:proof-of-lemma-2}

Put \(u(y)=u(C_y)\) on the invariant full-measure domain above, and zero
elsewhere. This is bounded, Borel, and \(G\)-invariant. Equation \eqref{bd:v:eq:A.1},
first for invariant simple functions and then by bounded approximation,
implies \begin{equation}
\int u(y)\cdot(z-x)\,d\mu(y)=0.
\label{bd:v:eq:A.12}
\end{equation} At \(\mu\)-almost every \(y\), the identity displacement is
accessible, so \(z-x\in C_y\). Hence the integrand is nonnegative by
\eqref{bd:v:eq:A.9}, and \begin{equation}
u(y)\cdot(z-x)=0
\quad\mu\text{-almost everywhere}.
\label{bd:v:eq:A.13}
\end{equation}

Let \(N\) be the exceptional Borel null set. Since \(f>0\) on the
accessible carrier, \[
\bar\mu(N\cap\{f>0\})=0.
\] Quasi-invariance and countability imply that, outside one
\(\bar\mu\)-null set, every accessible translate \(T_gy\) avoids this
exception. Invariance of \(u\) then gives \begin{equation}
u(y)\cdot(z+g-x)=0
\quad\text{whenever }f(T_gy)>0.
\label{bd:v:eq:A.14}
\end{equation} Thus \(u(y)\) vanishes on \(S_y\) and on \(C_y\). By \eqref{bd:v:eq:A.10}, this
excludes \(0\notin\operatorname{ri}C_y\), proving \eqref{bd:v:eq:A.8}.

The use of relative interior is essential. It allows degenerate
configurations in proper affine subspaces while excluding the case in
which zero is only an unattained boundary point of a closed convex hull.

\subsection{A positive centred component exists}\label{bd:v:a.4.-a-positive-centred-component-exists}

Figure~\ref{bd:fig:simplex_extraction} shows the finite-dimensional
step. Turning its triangle into a piece of measure requires an
additional check: all its vertices must occur on a common set of
basepoints with positive measure. Countability of the allowed tuples
and the common translated submeasure will provide that set.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=1.16cm,>=Stealth,font=\small]
 \filldraw[fill=blue!4,draw=blue!40!black]
   (-2,-1)--(2,-1)--(3,.5)--(1,2.5)--(-1,2.5)--(-3,.5)--cycle;
 \draw[->,gray!60] (-3.45,0)--(3.6,0);
 \draw[->,gray!60] (0,-1.45)--(0,2.9);
 \filldraw[fill=orange!12,draw=orange!80!black,thick]
   (-2,-1)--(2,-1)--(0,2)--cycle;
 \foreach \x/\y in {-3/.5,-1/2.5,1/2.5,3/.5,-.8/.6,1.3/.35}
   {\fill[blue!60!black] (\x,\y) circle (1.7pt);}
 \fill[orange!80!black] (-2,-1) circle (2.4pt)
   node[below left] {$s_0=(-2,-1)$};
 \fill[orange!80!black] (2,-1) circle (2.4pt)
   node[below right] {$s_1=(2,-1)$};
 \fill[orange!80!black] (0,2) circle (2.4pt)
   node[above right] {$s_2=(0,2)$};
 \fill[black] (0,0) circle (2.4pt) node[below right] {$0$};
 \node[anchor=west] at (2.3,2.15) {$C_y$};
 \node[align=center] at (0,-2.0)
   {$\frac13s_0+\frac13s_1+\frac13s_2=0$};
\end{tikzpicture}
\caption{The convexity step in dimension two. Invariant mean balance
puts zero in the relative interior of the accessible convex hull $C_y$.
Carath\'eodory's theorem then gives at most three accessible vectors
with positive barycentric weights and mean zero; the highlighted
triangle is one example. The proof groups basepoints with the same
translation tuple and uses their common submeasure to remove a centred
piece. Thus the geometric simplex is accompanied by a positive amount
of the original measure.}
\label{bd:fig:simplex_extraction}
\end{figure}

Subtract the diagonal part of \(\mu\) first. It contributes zero to
\eqref{bd:v:eq:A.1}, so the residual remains invariant-balanced. Assume the residual
is nonzero and gives no mass to \(\{x=z\}\). Choose its density version
to vanish on that diagonal.

In finite-dimensional space, \begin{equation}
\operatorname{ri}\overline{\operatorname{conv}}S
=\operatorname{ri}\operatorname{conv}S
\subseteq\operatorname{conv}S
\label{bd:v:eq:A.15}
\end{equation} for every nonempty set \(S\). Lemma~\ref{bd:v:lemma-2} and Carathéodory's theorem
therefore imply that, at almost every basepoint, zero is a strictly
positive convex combination of at most \(k+1\) affinely independent
points of \(S_y\). No chosen point is zero, since the residual density
vanishes on the diagonal.

Reanchor at one selected point. The resulting offset pattern has the
form \[
g_0=0,g_1,\ldots,g_m\in G,\qquad 1\le m\le k,
\] with affinely independent offsets, and its basepoint \((x,a)\)
satisfies \begin{equation}
x-a\in\operatorname{ri}\operatorname{conv}\{g_0,\ldots,g_m\}.
\label{bd:v:eq:A.16}
\end{equation} There are only countably many such patterns and reanchoring
translations. Quasi-invariance therefore implies that at least one
pattern occurs on a set of positive \(\bar\mu\)-measure at its own
anchored basepoints.

For a fixed pattern \(\gamma=(g_0,\ldots,g_m)\), define \[
D_\gamma=\{(x,a):x-a\in\operatorname{ri}\operatorname{conv}\{g_0,\ldots,g_m\}\},
\] and the common translated submeasure \begin{equation}
\rho_\gamma^\mu
=\left(\bigwedge_{i=0}^m(T_{-g_i})_\#\mu\right)\bigg|_{D_\gamma}.
\label{bd:v:eq:A.17}
\end{equation} Its density with respect to \(\bar\mu\) is positive wherever all the
selected points are accessible. Indeed, each translated measure has
density \[
f(T_{g_i}y)\,\frac{d(T_{-g_i})_\#\bar\mu}{d\bar\mu}(y),
\] whose second factor is positive almost everywhere. The greatest
common submeasure has the minimum of these densities. Thus at least one
\(\rho_\gamma^\mu\) has strictly positive mass.

The barycentric coordinates \(p_i(x,a)\) in \eqref{bd:v:eq:A.16} are unique, strictly
positive, and Borel. They depend only on the pattern and the point
\((x,a)\), not on the residual measure.

Define \begin{equation}
\eta_\gamma^\mu
=\frac1{m+1}\sum_{i=0}^m(T_{g_i})_\#(p_i\rho_\gamma^\mu).
\label{bd:v:eq:A.18}
\end{equation} Each summand before the factor is dominated by \(\mu\), so \begin{equation}
0\le\eta_\gamma^\mu\le\mu,
\qquad
\eta_\gamma^\mu(\mathbb R^{2k})
=\frac{\rho_\gamma^\mu(\mathbb R^{2k})}{m+1}>0.
\label{bd:v:eq:A.19}
\end{equation} The common factor compensates for possible overlaps among the
translated pieces.

Every fibre is centred at \(x\). A globally \(G\)-invariant set contains
all vertices of a selected simplex or none of them. Consequently
\(\eta_\gamma^\mu\) satisfies \eqref{bd:v:eq:A.1}, and subtracting it preserves that
balance.

\subsection{Exhaustion}\label{bd:v:a.5.-exhaustion}

Starting from the off-diagonal residual, at each stage choose an offset
pattern whose component mass in \eqref{bd:v:eq:A.19} is at least half the supremum
over all patterns, and subtract that component. If the residual
vanishes, stop.

The residuals decrease to a measure \(\mu_\infty\). Displacement
integrability passes to the limit, and dominated convergence preserves
\eqref{bd:v:eq:A.1}. The limit is still off the diagonal.

If \(\mu_\infty\) were nonzero, Section~\ref{bd:v:a.4.-a-positive-centred-component-exists} would give one fixed pattern
\(\gamma\) with \[
\eta_\gamma^{\mu_\infty}(\mathbb R^{2k})>0.
\] Greatest common submeasures are monotone in their arguments. The
fixed simplex domain and barycentric functions do not change. Hence \[
\eta_\gamma^{\mu_n}(\mathbb R^{2k})
\ge\eta_\gamma^{\mu_\infty}(\mathbb R^{2k})
\] at every stage. The greedy rule would remove at least half this fixed
positive mass at each later step, contradicting finiteness of the
starting mass. Therefore \(\mu_\infty=0\), proving Theorem~\ref{bd:simplex_decomposition}.

\subsection{Intrinsic formulation using all vector translation overlaps}\label{bd:v:a.6.-intrinsic-formulation-using-all-vector-translation-overlaps}

Let $\pi$ be a probability on $(X,Z)\in\mathbb R^k\times\mathbb R^k$
with integrable displacement. Use $\mathcal I_\pi$ from
\eqref{bd:v:eq:T.1} and a countable group $G$ determining that invariant.
Section~\ref{bd:local_global} identifies its completed invariant
sigma-algebra with the local-overlap definition.

\begin{theorem}[Intrinsic and countable-orbit formulations]\label{bd:v:theorem-3}
The following conditions are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\mathbb E_\pi[Z-X\mid\mathcal I_\pi]=0\).
\item
  There is a countable subgroup \(G\subseteq\mathbb R^k\) such that
  \eqref{bd:v:eq:A.1} holds for \(\pi\).
\item
  \(\pi\) is a countable sum of a diagonal measure and translated
  simplex martingale measures of the form \eqref{bd:v:eq:A.3}, using at most \(k+1\)
  atoms in each fibre and countably many fixed offset patterns.
\end{enumerate}

If \(X\) and \(Z\) are integrable separately, condition 1 is
equivalently \begin{equation}
\mathbb E_\pi[Z\mid\mathcal I_\pi]=X.
\label{bd:v:eq:A.20}
\end{equation}
\end{theorem}

\paragraph{Proof.}

The preceding countable reduction proves \(1\Rightarrow2\), and Theorem~\ref{bd:simplex_decomposition} proves \(2\Rightarrow3\).

For \(3\Rightarrow1\), consider one component and let \(J\) be a bounded
\(\mathcal I_\pi\)-measurable function. At every pair of its vertices,
the two translated source measures are absolutely continuous with
respect to \(\pi\). Because the barycentric weights are strictly
positive, the source measure is absolutely continuous with respect to
the corresponding local overlap after translating to either vertex.
Hence \[
J(x,a+g_i)=J(x,a+g_j)
\] for almost every latent point and every \(i,j\). Multiplying this
common value by the centred barycentric relation gives \[
\int J(x,z)(z-x)\,d\eta=0.
\] The diagonal part contributes zero. Summation is justified by
integrable displacement, and proves condition 1.

Together with the necessity argument in Section~\ref{bd:v:necessity}
and the construction of Theorem~\ref{bd:geometry}, this proves the
classification.

\subsection{Restriction of invariants under domination}\label{bd:d:b.1.-invariants-restrict-exactly-under-domination}

The local-to-global extension identifies the invariant after restricting
or reweighting a measure. This will let us use a common invariant for
fixed-marginal approximation and for dominated posterior laws.

\begin{theorem}[Restriction of invariants under domination]\label{bd:d:theorem-1-restriction}\label{bd:restriction}
Let \(\nu\ll\lambda\) be finite positive Borel measures on
\(\mathbb R^k\). Then \begin{equation}
{\mathcal I_\nu=\text{the $\nu$-completed trace of }\mathcal I_\lambda.}
\label{bd:d:eq:B.2}
\end{equation} Thus an invariant measurable function for \(\nu\) has an
\(\mathcal I_\lambda\)-measurable version modulo \(\nu\)-null sets. The
conclusion does not require equivalence of the two measures.
\end{theorem}

\begin{proof}
For every translation $h$, absolute continuity gives
$\rho_h^\nu\ll\rho_h^\lambda$, so every invariant of $\lambda$
restricts to an invariant of $\nu$.

Conversely, choose a countable translation group $G$ determining
$\mathcal I_\lambda$, using the separability reduction above. An
$\mathcal I_\nu$-measurable indicator satisfies all local $G$-overlap
conditions. Section~\ref{bd:local_global}, applied with measure $\nu$,
extends it to a globally $G$-invariant Borel function. That extension is
$\mathcal I_\lambda$-measurable and agrees with the indicator
$\nu$-almost everywhere. Completions prove \eqref{bd:d:eq:B.2}; rational
level sets give the function version.
\end{proof}

\paragraph{Atomic and absolutely continuous marginals.}
\label{bd:basic_invariants}
The invariant of a countably atomic probability is trivial: the
translation joining any two atoms equates every invariant function at
those atoms. The same holds for an absolutely continuous probability
$\nu(dz)=w(z)\,dz$ on $\mathbb R^k$. For a bounded invariant $f$, the
$h$-overlap condition gives $f(z+h)=f(z)$ almost everywhere where
$w(z)w(z+h)>0$. Tonelli and the substitution $(z,h)\mapsto(z,z+h)$
make $f$ equal at almost every pair under $\nu\otimes\nu$.
For compact $\nu$ of either type, the joint law
$(\mathbb E_\nu Z,Z)$ therefore meets the classification criterion.

\begin{corollary}[Countably supported lifted marginals]
\label{bd:countable_terminal}
Every compact martingale coupling $(X,Z)$ in $\mathbb R^k$ whose lifted
marginal is concentrated on a countable set is physically realizable. The full pair
$((X,0),(Z,0))$ can be realized in $k+1$ horizontal coordinates with the
normalization of Theorem~\ref{bd:classification}.
\end{corollary}
\begin{proof}
Write $\pi(dx,dz)=\mu(dx)\kappa_x(dz)$ and let $A$ be a countable
support for $Z$. For each $a,b\in A$, the joint overlap for translation
$b-a$ has at $(x,a)$ the weight
$\min\{\kappa_x(\{a\}),\kappa_x(\{b\})\}\mu(dx)$. Every bounded
joint invariant therefore has the same value at $(x,a)$ and $(x,b)$
whenever both conditional masses are positive, outside a $\mu$-null
set. Countability permits one exceptional set for all pairs. Thus every
joint invariant is constant under $\kappa_x$, and
$\mathcal I_\pi=\sigma(X)$ modulo $\pi$. The martingale identity is
the classification criterion.
\end{proof}

\begin{lemma}[Conditional densities]
\label{bd:conditional_density}
Let
\[
 \pi(dx,dz)=\mu(dx)p(x,z)\,dz
\]
be a probability law on $\mathbb R^k\times\mathbb R^k$, where
$p$ is a jointly measurable conditional probability density. Then
$\mathcal I_\pi=\sigma(X)$ modulo $\pi$. Consequently every compact
martingale pair with such conditional densities is physically realizable.
\end{lemma}
\begin{proof}
For a bounded joint invariant $f$, the overlap condition for $h$ is
\[
 \int|f(x,z+h)-f(x,z)|^2
       \min\{p(x,z),p(x,z+h)\}\,\mu(dx)\,dz=0.
\]
Integrate in $h$ and substitute $z'=z+h$. Tonelli shows that
$f(x,z')=f(x,z)$ for $\mu$-almost every $x$ and almost every pair
$(z,z')$ for which $p(x,z)p(x,z')>0$. Thus $f$ is conditionally
constant given $X$. Every function of $X$ is already invariant, proving
the sigma-algebra identity. The martingale condition is then the
criterion of Theorem~\ref{bd:classification}.
\end{proof}

The density in this lemma is conditional on $X$. Two smooth marginal
densities can still have singular conditional laws; the varying-gap
example in Figure~\ref{bd:fig:fixed_variable_gap} exhibits the relevant
obstruction when its $X$ law is chosen smooth.

Marginal measure type is only one possible invariant label. A stronger
test separates the measure types inside each conditional law.

\begin{proposition}[Conditional measure types preserve their means]
\label{bd:conditional_types}
Let $\pi(dx,dz)=\mu(dx)\kappa_x(dz)$ be a compact physical boundary
law in $\mathbb R^k$. Decompose each conditional law into its pure-point,
absolutely continuous, and singular continuous parts,
\[
 \kappa_x=\kappa_x^{\rm pp}+\kappa_x^{\rm ac}+\kappa_x^{\rm sc}.
\]
Then, for each type $t$ and $\mu$-almost every $x$,
\[
 \int (z-x)\,\kappa_x^t(dz)=0.
\]
In particular, every nonzero component, after normalization, has mean $x$.
\end{proposition}
\begin{proof}
The components admit a jointly measurable type label $J(x,z)$.
Indeed, the set $\{(x,z):\kappa_x(\{z\})>0\}$ identifies the atoms.
After removing them, the Lebesgue decomposition of the joint measure
relative to $\mu(dx)\,dz$ gives the other two types; Fubini identifies
their conditional components. A vertical translation preserves all
three types. Consequently every joint overlap joins points with the
same type label, so $\sigma(X,J)\subseteq\mathcal I_\pi$.
Theorem~\ref{bd:classification} gives $\mathbb E[Z\mid X,J]=X$, which
is the displayed identity.
\end{proof}

For example, let $X$ have a smooth compact density in $(1,2)$, and let
$U$ independently have a smooth density in $(1/2,3/2)$ with mean one.
Given $X$, choose $Z=X-1$ or $Z=X+U$ with equal probabilities. This is
a martingale coupling with smooth marginal densities. Its conditional
atomic and density components have means $X-1$ and $X+1$, respectively,
so Proposition~\ref{bd:conditional_types} excludes its realization.

\subsection{What finite dimension contributes}\label{bd:v:a.7.-what-finite-dimension-contributes}

The proof uses finite dimension twice: relative interior of a nonempty
convex set is nonempty, and Carathéodory's theorem gives a bounded
finite number of atoms. There is a simple failure of finite-simplex
decomposition in an infinite-dimensional Hilbert space.

Let \((e_n)\) be the standard basis of \(\ell^2\). Choose \(p_n>0\) with
\(\sum_np_n=1\) and \(a_n>0\) tending to zero. Put
\(b=\sum_np_na_ne_n\), take \(X=0\), and let \(Z=a_ne_n-b\) with
probability \(p_n\).

The support together with its limit \(-b\) is compact. All positive
atoms are connected by the countable group generated by their pairwise
differences, so the overlap invariant sigma-algebra is trivial modulo
the law, and \(\mathbb E Z=0\). However, zero lies in the convex hull of
no finite subset of the positive atoms, since every omitted coordinate
is strictly negative in each such convex combination. Thus no nonzero
finite-support centred component exists. The finite-dimensional theorem
cannot be extended to arbitrary Hilbert spaces with the same conclusion.

\subsection{The scalar crossing argument}\label{bd:scalar_crossing}
The scalar extraction has an especially direct form. Let $G$ be a
countable additive subgroup of $\mathbb R$, and let $\mu$ satisfy invariant
mean balance. Remove its diagonal part. For $g\in G$, $g>0$, define
\[
 \rho_g=\bigl(\mu\wedge(T_{-g})_\#\mu\bigr)
             \big|_{\{(x,a):a<x<a+g\}},\qquad p(x,a)=\frac{x-a}{g}.
\]
Then
\[
 \eta_g=(1-p)\rho_g+(T_g)_\#(p\rho_g)\leq\mu.
\]
The two pieces occupy opposite sides of $z=x$, so no compensating factor
is required. Each pair has barycentre $x$.
If every $\rho_g$ vanished, the negative-displacement part of $\mu$ would
be singular to every translate of its positive-displacement part. Choose
a carrier of the negative part null for all those translates, and saturate
it under $G$. The resulting invariant Borel set carries the negative
part and no positive part. Its displacement integral is strictly negative
unless that part vanishes, contrary to invariant balance. Thus every
nonzero residual has a crossing pair. The exhaustion argument of
Section~\ref{bd:v:a.5.-exhaustion} now gives the scalar two-point
decomposition.

The conditional two-point gap therefore matters. If the conditional law
of $Z$ given $X=x$ has two distinct atoms, realization requires its
gap to take countably many values almost surely. With countably many gaps,
the binary kernels provide the realization. A continuously varying gap
can obstruct realization even when both marginal laws have smooth densities.
\subsection{An explicit criterion for conditionally atomic laws}\label{bd:s:c.1.-an-explicit-criterion-for-conditionally-atomic-laws}

Let \(\pi(dx,dz)=\mu(dx)\kappa_x(dz)\) be a compact martingale coupling
whose conditional laws \(\kappa_x\) are purely atomic for \(\mu\)-almost
every \(x\).

\begin{theorem}[Conditionally atomic scalar laws]\label{bd:s:theorem-1}\label{bd:atomic_criterion}
The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The coupling is physically realizable.
\item
  There is a countable additive subgroup \(G\subset\mathbb R\) such
  that, for almost every \(x\), every \(G\)-equivalence class of atoms
  of \(\kappa_x\) separately has barycentre \(x\).
\item
  The coupling is a countable mixture of latent two-point martingale
  laws with fixed positive gaps, together with a diagonal law.
\end{enumerate}

Here two atoms \(z,z'\) are \(G\)-equivalent when \(z-z'\in G\). Each
class is normalized by its positive conditional mass before its
barycentre is taken.
\end{theorem}

\paragraph{Proof.}

For $1\Rightarrow2$, choose a countable group $G$ determining
$\mathcal I_\pi$. Enumerate the conditional atoms by Borel functions
$z_i$ on Borel domains $D_i$: retain positive-mass conditional quantiles
at rational levels and discard repetitions. Every atom appears because its jump interval
contains a rational level.

Let $J(x,z)$ be the least $i$ with $x\in D_i$ and $z-z_i(x)\in G$,
using a separate value when no such atom exists. This is Borel and globally
$G$-invariant. Hence $\sigma(X,J)\subseteq\mathcal I_\pi$ by the
countable reduction, and Theorem~\ref{bd:classification} gives
$\mathbb E[Z\mid X,J]=X$. These conditional means are precisely the
barycentres in condition 2.

To prove \(2\Rightarrow3\), fix one conditional orbit and use its
unnormalized atomic masses \(r_i(x)\), whose barycentre is \(x\). Its
negative and positive moment totals agree:

\[
M(x)=\sum_{z_i<x}(x-z_i)r_i
=\sum_{z_j>x}(z_j-x)r_j.
\]

When \(M>0\), for each pair \(z_i<x<z_j\) in that orbit, put

\[
t_{ij}=\frac{(x-z_i)r_i\,(z_j-x)r_j}{M}.
\]

The subkernel

\[
\frac{t_{ij}}{x-z_i}\delta_{z_i}
+\frac{t_{ij}}{z_j-x}\delta_{z_j}
\]

has mean \(x\). Summing over all such pairs recovers the orbit, apart
from any diagonal atom at \(x\). Every gap \(z_j-z_i\) belongs to
\(G\cap(0,\infty)\).

Group these measurable subkernels by their gap. The group has only
countably many positive elements. For a fixed gap \(d\), the resulting
law has the latent form

\[
X=A+dP,\qquad Z=A+dB,\qquad
\mathbb P(B=1\mid A,P)=P.
\]

The lower endpoint \(A\) can vary even at a fixed \(X\). The compact realization theorem applies, and the countable list of
gaps gives the translated-simplex representation. This proves
\(3\Rightarrow1\). 

For a nondegenerate binary conditional law, its two atoms must lie in
the same orbit, so this specializes to the countable-gap
criterion. The orbit criterion also covers conditional distributions
with arbitrarily many atoms.

\subsection{Failure of closure under composition}\label{bd:s:c.3.-failure-of-closure-under-composition}

Physical realizability is not preserved by composition of martingale
kernels.

Choose \(0<r<a\) and

\[
\nu=\tfrac12\delta_{-a}
+\tfrac12\operatorname{Unif}[a-r,a+r],
\qquad
\mu=\tfrac12\delta_{-a}+\tfrac12\delta_a.
\]

There is a physical martingale coupling from \(\mu\) to \(\nu\): keep
the atomic component at \(-a\), and completely contract the uniform
component to \(a\), using the atomic and density calculation in Section~\ref{bd:d:b.1.-invariants-restrict-exactly-under-domination}.
There is also a physical martingale coupling from
\(\delta_0\) to \(\mu\), given by a single centred split followed by
merging.

The composed martingale kernel has pair law \((0,Z)\) with \(Z\sim\nu\).
It is physically impossible. The atomic/absolutely continuous component label is invariant under
translation overlaps. Its conditional means are $-a$ and $a$, so the
original value zero fails the classification criterion.

Thus two individually realizable boundary couplings can have an
unrealizable composition. The conditional-mean relation itself is
preserved under composition, by the tower property.

If

\[
\mathfrak C(\nu)=\mathcal L\bigl(\mathbb E[Z\mid\mathcal I_\nu]\bigr),
\]

then this example has \(\mathfrak C(\nu)=\mu\) and
\(\mathfrak C(\mu)=\delta_0\), so the invariant-mean map is not
idempotent. Theorem~\ref{bd:canonical} identifies it as the least
attainable original law in convex order.

\subsection{Countable mixtures and arbitrary mixtures}\label{bd:s:c.4.-countable-mixtures-and-arbitrary-mixtures}

The boundary realization theorem shows that physical compact
boundary couplings in any finite target dimension are closed under
countable convex mixtures with a common compact coordinate bound. Each
component has a countable translated-simplex decomposition, and the
union of those decompositions is countable. The single normalized
physical construction retains a
uniformly bounded canonical vector lift.

Arbitrary mixtures can fail. For each \(x\in[1,2]\), the finite law

\[
\pi_x=\delta_x\otimes
\left(\tfrac12\delta_{-x}+\tfrac12\delta_{3x}\right)
\]

is physically realizable. The map $x\mapsto\pi_x$ is continuous in
$W_\infty$, the infimum over couplings of the essential supremum of the
distance between coupled points. If $\mu$ is nonatomic on $[1,2]$, the
mixture

\[
\pi=\int\pi_x\,\mu(dx)
\]

has a nonatomic conditional-gap distribution \(4X\), and is therefore
unrealizable. Choosing \(\mu\) with a smooth compact density gives the
martingale transport example of Section~\ref{cl:nonattainment}.

This establishes the precise countable-mixture scope of the
construction.

\section{Realizing compact boundary laws by nonoverlapping boxes}\label{bd:v:part-b.-physical-realization-with-one-zero-auxiliary-coordinate}

We realize the translated simplex kernels of
Theorem~\ref{bd:simplex_decomposition} by boxes and contact forces. The target coordinates perform the splitting
and merging; one added coordinate separates blocks with overlapping
target positions and tends to zero along escape.

The moment equation fixes each block's mass centre once its forces and
contacts are chosen. A footprint symmetric about that centre must
contain every contact in its interior. Small contacts can demand a
large centre correction when the block's own mass is small, so the
auxiliary construction must also control this correction. For a target
pair in \(\mathbb R^k\), we prescribe the full physical boundary by
\begin{equation}
(\mathbf X_\infty,\mathbf Z_\infty)=((X,0),(Z,0)).
\label{bd:v:eq:B.1}
\end{equation} The realization uses \(k+1\) horizontal coordinates and axis-aligned
rectangular boxes with geometric mass centres. Finite padding between
successive refinements is permitted; no uniform depth or row-count
budget is asserted.

Appendix~\ref{bd:two_auxiliary_chapter} uses an auxiliary plane instead,
separating cells by angular sectors. It requires $k+2$ horizontal
coordinates but only two physical rows per abstract refinement; both
added boundary coordinates are zero.

\begin{theorem}[One auxiliary coordinate, with zero boundary value]\label{bd:v:theorem-2}\label{bd:geometry}
Every compactly bounded countable mixture of latent translated-simplex
kernels \begin{equation}
X=A+\sum_{i=0}^rP_iv_i,\qquad Z=A+v_B,
\qquad \mathbb P(B=i\mid A,P)=P_i,
\label{bd:v:eq:B.2}
\end{equation} where \(v_0=0,v_1,\ldots,v_r\in\mathbb R^k\) are affinely independent
and \(r\le k\), has a realization \eqref{bd:v:eq:B.1}. It has finite rows, positive
masses, pairwise disjoint footprint interiors within each row, and
positive clearance at every used contact.

After a common affine normalization putting all target endpoints in
\([-1/8,1/8]^k\), all boxes fit in \([-1/2,1/2]^{k+1}\), and \begin{equation}
\sum_vm_v=1,\qquad \sum_v|v|m_v=1,\qquad W_o=2,\qquad E=1,
\qquad D\le\frac{4k+1}{128}.
\label{bd:v:eq:B.3}
\end{equation} More generally, the auxiliary stopped canonical coordinate can be
confined to any prescribed interval \([0,h]\), while its escaped limit
remains zero.
\end{theorem}

\subsection{The target finite-state construction}\label{bd:v:b.1.-the-target-finite-state-construction}

Let $\mu$ denote the joint latent law of $(A,P)$ for one component.
Here $A$ translates the simplex and $P$ specifies the probabilities of
its vertices. We reveal the translation $A$ through
finer finite partitions. The grid state starts at the selected vertex
$v_B$ and approaches its barycentre $M=\sum_iP_iv_i$. The physical
position will consequently approach $A+M$, while the canonical lift
retains the initial vertex and approaches $A+v_B$.

For a simplex \(S=\operatorname{conv}\{v_i\}\), choose nested finite
simplicial triangulations with mesh tending to zero. Their nodal
barycentric functions $q_n(y\mid m)$ are the weights expressing $m$ as
a convex combination of the vertices of its containing grid simplex.
They form a partition of unity and reproduce affine functions. A coarse
nodal function is affine on each finer simplex, so these functions satisfy \begin{equation}
q_n(y\mid m)=\sum_zq_n(y\mid z)q_{n+1}(z\mid m),
\qquad \sum_y yq_n(y\mid m)=m.
\label{bd:v:eq:B.4}
\end{equation} If $q_n(y\mid m)>0$, then $y$ and $m$ lie in one grid
simplex, so their distance is at most the mesh. This will force the grid
state to converge to $M$. Choose finite nested partitions of the latent \(A\)-space into cells
\(C\) of \(\ell^\infty\)-diameter \(\varepsilon_n\to0\), with
\(\varepsilon_n\le1/100\) and less than one hundredth of the minimum
\(\ell^\infty\) distance between distinct grid vertices. For a
zero-dimensional simplex there is one grid vertex, so the separation
condition is omitted. A finite initial partition handles the first such
constraint.

With \(M=\sum P_iv_i\), state \(s=(C,y)\) has occupancy and conditional
mean \[
p_n(s)=\int_Cq_n(y\mid M)\,d\mu,
\qquad a_s=\frac{\int_C A q_n(y\mid M)\,d\mu}{p_n(s)}.
\] The flow to \(t=(D,z)\), \(D\subseteq C\), is \[
J(s,t)=p_{n+1}(t)q_n(y\mid z),\qquad K(s,t)=J(s,t)/p_n(s).
\] Its two moment identities are \begin{equation}
\sum_tK(s,t)a_t=a_s,
\qquad
\sum_s\frac{J(s,t)}{p_{n+1}(t)}y=z.
\label{bd:v:eq:B.5}
\end{equation} The first identity is a forward conditional mean for the
latent translation. The second is a reverse conditional mean for the
grid vertex. Both are needed: outgoing moments balance each parent,
while incoming moments determine each child's resultant.

To verify both identities, use the joint laws \[
\mu(dA,dP)q_n(y_n\mid M)\prod_{j<n}q_j(y_j\mid y_{j+1}).
\] The cells are determined by \(A\), and consistency follows from
\eqref{bd:v:eq:B.4}. Given the current state, the terminal latent variable
is independent of earlier states, so \(a_s\) is a forward martingale.
Affine reproduction gives the reverse identity. Iteration gives the
initial vertex law \(q_0(v_i\mid M)=P_i\), by affine independence; hence
that vertex is \(v_B\) with the prescribed joint law.

Thus target incoming positions and contacts \begin{equation}
x_s=a_s+y,\qquad c_{st}=a_t+y
\label{bd:v:eq:B.6}
\end{equation} have the required barycentres. The lifted increments are
$a_t-a_s$ and telescope to $a_s+v_B$. The child's original coordinate
instead averages the incoming grid vertices to $z$. Since $a_s\to A$
and $y\to M$ along escape, the two limits are \eqref{bd:v:eq:B.2}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=1.1cm,>=Stealth,font=\small]
 \draw[->,blue!65!black,thick] (-2.25,2.35)--(-2.95,.24)
   node[midway,left,align=right] {contact\\$0$};
 \draw[->,blue!65!black,thick] (-2.13,2.42)--(-.18,.18);
 \draw[->,orange!80!black,thick] (2.13,2.42)--(.18,.18);
 \draw[->,orange!80!black,thick] (2.25,2.35)--(2.95,.24)
   node[midway,right,align=left] {contact\\$1$};
 \draw[blue!65!black,fill=blue!5,thick] (-2.25,2.6) circle (.23);
 \draw[orange!80!black,fill=orange!5,thick] (2.25,2.6) circle (.23);
 \node at (-2.25,2.6) {$0$}; \node at (2.25,2.6) {$1$};
 \node[above,align=center] at (-2.25,2.96) {coarse state\\mass $1/2$};
 \node[above,align=center] at (2.25,2.96) {coarse state\\mass $1/2$};
 \draw[blue!65!black,fill=blue!5,thick] (-3,0) circle (.23);
 \draw[black,fill=black!4,thick] (0,0) circle (.28);
 \draw[orange!80!black,fill=orange!5,thick] (3,0) circle (.23);
 \node at (-3,0) {$0$}; \node at (0,0) {$1/2$}; \node at (3,0) {$1$};
 \node[below] at (-3,-.38) {mass $1/4$};
 \node[below,align=center] at (0,-.42) {mass $1/2$\\two arriving histories};
 \node[below] at (3,-.38) {mass $1/4$};
 \node[align=center] at (0,-1.55)
   {$X_n=Y_n\longrightarrow M,\qquad Z_n=B\in\{0,1\}$};
\end{tikzpicture}
\caption{The first refinement of the target state graph when $A=0$,
$v_0=0$, $v_1=1$, and $M$ is uniform on $[0,1]$. Each arrow carries
probability flow $1/4$. Its target contact is the coarse vertex from
which it starts. The middle child receives equal loads at $0$ and $1$,
so its original resultant is $1/2$. Its two lifted histories remain at
$0$ and $1$. Subsequent grid refinements make the original position
converge to $M$, while the lift retains the initial Bernoulli vertex
$B$, with $\mathbb P(B=1\mid M)=M$. The drawing shows states and flows;
the physical footprints are constructed afterward.}
\label{bd:fig:grid_refinement}
\end{figure}

Within a cell, target cubes of half-side \(2\varepsilon_n\) centred at
the distinct \(x_s\) have disjoint interiors. Every outgoing target
contact has clearance at least \(\varepsilon_n\) in its parent cube.

The auxiliary construction separates different latent cells and permits
identity transitions between refinements. Each state then goes to its
copy, retaining its occupancy, target position, and target lift.

For countable mixtures, schedule the binary component selector and
finitely many already started components at each abstract refinement
stage. Each started component advances its finite-state construction at
every later abstract stage. Hence each abstract stage has finitely many
cells and states, and every selected component reaches all of its
refinements.

\subsection{Ordered intervals of exponents}\label{bd:v:b.2.-ordered-intervals-of-exponents}

Assign to each active latent cell \(C\) a closed exponent interval \[
J_C=[t_C,u_C]\subset[1,2],\qquad t_C<u_C.
\] Intervals belonging to distinct active cells have disjoint closures
and positive gaps. When a cell refines, assign its finitely many child
cells disjoint closed intervals lying strictly inside \begin{equation}
(t_C+(u_C-t_C)/4,\ t_C+(u_C-t_C)/2).
\label{bd:v:eq:B.7}
\end{equation} In particular, a child \(D\) satisfies \(t_D\ge t_C\) and
\(t_D\le u_C\). A cell that persists through a transition can retain its
interval. Selector branches use the same subdivision rule.

These exponent intervals are labels for the construction, not physical
footprint intervals. The physical auxiliary points will approach zero at
rates determined by their exponents.

Let the active cells be ordered by increasing exponent: \[
t_1<u_1<t_2<u_2<\cdots<t_m<u_m.
\] Define \begin{equation}
\sigma=\min\bigl(1,\min_{j<m}(t_{j+1}-u_j)\bigr),
\qquad c=1+\sigma/8,
\qquad d=3\sigma/4.
\label{bd:v:eq:B.8}
\end{equation} For \(m=1\), take \(\sigma=1\). If a child of cell \(j\) has exponent
\(t\in[t_j,u_j]\), then \begin{equation}
t_{j+1}-ct\ge t_{j+1}-cu_j\ge3\sigma/4=d
\quad(j<m),
\label{bd:v:eq:B.9}
\end{equation} because \(u_j\le2\).

\subsection{The clock lemma}\label{bd:v:b.3.-the-clock-lemma}

The outgoing auxiliary contacts will lie much closer to zero than their
parent's incoming point. Force balance then puts the parent's mass
centre to the right of its incoming point. Its displacement is of order
$b_C/\alpha_{2N}$, where $\alpha_{2N}$ is the small material mass per
unit occupancy. The separation estimates must leave room for that whole
footprint. This explains the factor $1/\alpha_{2N}$ in the lower bound
separating a child point from the footprint assigned to a neighbouring
cell.

The parameter $g$ controls ratios of exponentially small positions.
Waiting keeps the target law unchanged while increasing $g$. Because
these ratios improve exponentially in the number of waiting stages,
they can overtake the depth-dependent bounds imposed by the mass
schedule.

Physical rows alternate vertical and horizontal blocks. Logical stage
\(N\) has vertical blocks in row \(2N\). Put \[
R_\ell=1+2^{-\ell},\qquad \alpha_\ell=2^{-\ell-1}.
\] At logical stage \(N\), write \(g>0\) for a common parameter, and put
\begin{equation}
b_C=e^{-g t_C},\qquad q_s=b_C(1+\eta_s),
\quad 0<\eta_s<1/100.
\label{bd:v:eq:B.10}
\end{equation} Choose the finitely many \(\eta_s\) to make the points \(q_s\)
distinct. Within a cell this just requires distinct \(\eta_s\); the
separation estimates below also separate different cells.

A transition replaces \(g\) by \(g'=cg\), where \(c\) is computed from
the current cell intervals. Its child points have the form \[
q_t=e^{-cg t_D}(1+\eta_t).
\] Suppose the current clock satisfies
\begin{align}
(c-1)g&\ge\log32,
\label{bd:v:eq:B.11}
\\
dg&\ge\log16+(2N+1)\log2,
\label{bd:v:eq:B.12}
\\
d(c-1)g&\ge2\log2.
\label{bd:v:eq:B.13}
\end{align}
Then every child of \(C\) satisfies \begin{equation}
q_t\le b_C/16,
\label{bd:v:eq:B.14}
\end{equation} and every child of cell \(j<m\) satisfies \begin{equation}
q_t\ge\frac{16b_{j+1}}{\alpha_{2N}}.
\label{bd:v:eq:B.15}
\end{equation} Indeed, \eqref{bd:v:eq:B.14} follows from \(t_D\ge t_C\ge1\) and \eqref{bd:v:eq:B.11}. For
\eqref{bd:v:eq:B.15}, the logarithm of the ratio of the base child point to
\(b_{j+1}\) is at least \(dg\), by \eqref{bd:v:eq:B.9}, while
\(\alpha_{2N}=2^{-2N-1}\).

An identity transition retains \(c,d\) and increases \(g\), preserving
\eqref{bd:v:eq:B.11} and \eqref{bd:v:eq:B.13}. It also preserves
\eqref{bd:v:eq:B.12}: the left side increases by at least $2\log2$,
matching the right side's increase when $N$ rises by one. Thus $j$
identity transitions replace $g$ by $c^jg$ and $N$ by $N+j$.
Before any prescribed refinement, choose its child intervals and
constants $c',d'>0$. Exponential growth of $c^jg$ overtakes all their
thresholds, of which only \eqref{bd:v:eq:B.12} depends linearly on depth.
Starting from a sufficiently large clock, finitely many waiting stages
therefore make every refinement admissible. Each occurs at finite
physical depth, preserving the target limit.

One may also impose initially \begin{equation}
\max_C b_C/\alpha_{2N}\le h/4.
\label{bd:v:eq:B.16}
\end{equation} This remains true: \eqref{bd:v:eq:B.14} decreases the largest child base point by
at least a factor of \(16\), while \(\alpha_{2N+2}=\alpha_{2N}/4\). Thus
the ratio decreases by at least a factor of \(4\) at every logical
transition.

\begin{remark}[Padding costs height]
An identity transition is implemented by further physical rows. It
leaves the target state and its lifted history unchanged while the
auxiliary positions shrink. Those rows prevent different cells from
occupying the same space. The cat's usual solution to overcrowding
would change the boundary conditions.
\end{remark}

\subsection{Axis-aligned auxiliary intervals}\label{bd:v:b.4.-axis-aligned-auxiliary-intervals}

At vertical state \(s\) in row \(\ell=2N\), the auxiliary incoming point
is \(q_s\), and the contact to a child is \(q_t\). The required
auxiliary geometric mass centre is \begin{equation}
T_s=\frac{R_\ell q_s-R_{\ell+1}\sum_tK(s,t)q_t}{\alpha_\ell}.
\label{bd:v:eq:B.17}
\end{equation} For a cell \(C\), let \(m_C\) be the minimum of the finitely many
child auxiliary points reachable from any state in \(C\). Give every
parent state in that cell an auxiliary footprint interval centred at
\(T_s\), with left endpoint \(m_C/2\). Its right endpoint is
\(2T_s-m_C/2\).

All outgoing auxiliary contacts lie strictly to the right of its left
endpoint. By \eqref{bd:v:eq:B.14}, they are at most \(b_C/16\). Also
\(b_C\le q_s\le1.01b_C\). Since \(R_\ell=\alpha_\ell+R_{\ell+1}\), \begin{equation}
T_s\ge
\left(1+\frac{15R_{\ell+1}}{16\alpha_\ell}\right)b_C
>q_s.
\label{bd:v:eq:B.18}
\end{equation} Here \(R_{\ell+1}/\alpha_\ell\ge3\). Thus both the incoming point and
every outgoing point lie strictly between the endpoints. This proves
positive auxiliary contact clearance.

For the opposite bound, \begin{equation}
0<T_s\le\frac{2.02b_C}{\alpha_\ell},
\qquad
2T_s-m_C/2<\frac{4.04b_C}{\alpha_\ell}.
\label{bd:v:eq:B.19}
\end{equation} For adjacent cells \(j\) and \(j+1\), \eqref{bd:v:eq:B.15} gives \begin{equation}
m_j/2\ge\frac{8b_{j+1}}{\alpha_\ell}
>\frac{4.04b_{j+1}}{\alpha_\ell}.
\label{bd:v:eq:B.20}
\end{equation} Every vertical interval belonging to cell \(j\) is therefore strictly
to the right of every vertical interval belonging to cell \(j+1\). This
separates all distinct cells.

Figure~\ref{bd:fig:auxiliary_packing} records the two interval relations
used in this step. The first contains all the forces while fixing the
geometric mass centre; the second separates different latent cells.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.88cm,y=.85cm,>=Stealth,font=\small]
 \node[anchor=west,font=\small\bfseries] at (0,4.0)
   {(a) One parent interval};
 \draw[->,gray!65] (0,1.55)--(11.3,1.55);
 \filldraw[fill=blue!5,draw=blue!65!black,line width=.8pt]
   (.5,1.30) rectangle (10.5,1.80);
 \foreach \x in {1.0,1.4,1.8}
   {\fill[blue!65!black] (\x,1.55) circle (2pt);}
 \draw[decorate,decoration={brace,amplitude=3pt}]
   (1.0,2.03)--(1.8,2.03);
 \node[anchor=south,align=center] at (1.4,2.20) {outgoing\\contacts $q_t$};
 \fill[orange!80!black] (3.3,1.55) circle (2.5pt);
 \node[below,align=center] at (3.3,1.20) {incoming\\point $q_s$};
 \draw[black,line width=.8pt] (5.5,1.08)--(5.5,2.02);
 \fill[black] (5.5,1.55) circle (2pt);
 \node[above,align=center] at (5.5,2.02) {geometric centre\\$T_s$};
 \draw[gray!70] (.5,1.30)--(.5,.96);
 \draw[gray!70] (10.5,1.30)--(10.5,.96);
 \node[below] at (.5,.96) {$m_C/2$};
 \node[below] at (10.5,.96) {$2T_s-m_C/2$};
 \node[align=center] at (5.5,-.25)
   {$m_C/2<q_t\le b_C/16<q_s<T_s<2T_s-m_C/2$};

 \node[anchor=west,font=\small\bfseries] at (0,-.90)
   {(b) Adjacent latent cells};
 \draw[->,gray!65] (0,-2.05)--(11.3,-2.05);
 \filldraw[fill=blue!5,draw=blue!65!black,line width=.8pt]
   (.5,-2.30) rectangle (3.1,-1.80);
 \filldraw[fill=orange!8,draw=orange!80!black,line width=.8pt]
   (6.1,-2.30) rectangle (10.6,-1.80);
 \node[above] at (1.8,-1.80) {cell $j+1$};
 \node[above] at (8.35,-1.80) {cell $j$};
 \draw[<->,gray!75] (3.1,-2.70)--(6.1,-2.70)
   node[midway,below] {positive gap};
 \node[align=center] at (5.5,-3.90)
   {$\sup I_{j+1}<\dfrac{4.04b_{j+1}}{\alpha_\ell}
     <\dfrac{8b_{j+1}}{\alpha_\ell}\le\inf I_j$};
\end{tikzpicture}
\caption{Schematic of the one-dimensional auxiliary placement, with
distances rescaled for visibility. In (a), the footprint interval is
symmetric about the mass centre forced by the moment equation; every
incoming and outgoing contact has positive clearance. In (b), $I_j$
denotes the union of auxiliary intervals belonging to cell $j$.
The clock bounds place that entire union to the right of the union for
cell $j+1$. Within a single latent cell, separation is given by the
target cubes.}
\label{bd:fig:auxiliary_packing}
\end{figure}

Within one cell the target cubes already have disjoint interiors, so
their auxiliary intervals may overlap. The vertical footprint is the
product of its target cube and the auxiliary interval just constructed.
Its geometric centre is \((x_s,T_s)\).

A horizontal block at a child state has target cube of side \(3/4\), and
a sufficiently small positive auxiliary interval centred at \(q_t\). The
finitely many auxiliary points are distinct and lie in \((0,h)\), so
these intervals can be made pairwise disjoint and can remain inside
\((0,h)\). Its full geometric centre and incoming resultant are
\((x_t,q_t)\). Its unary contact to the next vertical row is the same
point. All incoming contacts to this horizontal block have auxiliary
coordinate \(q_t\).

The force and target moment equations are \eqref{bd:v:eq:B.5}. The auxiliary moment
equation is \eqref{bd:v:eq:B.17}. The small horizontal intervals give positive contact
clearance in the child, while the estimates above give it in the parent.
The construction therefore satisfies every equilibrium and packing
constraint.

\subsection{Selectors, boundedness, and the full boundary law}\label{bd:v:b.5.-selectors-boundedness-and-the-full-boundary-law}

During a selector stage, use the conditional mean of the target \(X\) as
target incoming position, and the child conditional means as target
contacts. Their weighted average is the current mean. Give the selector
vertical block a target cube of side \(3/4\). Different active selector
or component cells are separated by their auxiliary intervals. Each
selector cell has only one target state, so no within-cell separation is
needed.

A finite selector introduces the initial \(A\)-partition. A subsequent
finite split chooses the initial simplex vertex with probabilities
determined by the latent law. Its target contacts are \(a_s+v_B\). A
binary selector introduces countably many components. At each abstract
stage, only finitely many components have started; every selected
component starts after finitely many stages. The clock lemma inserts
only finitely many physical stages before each abstract stage, so all
physical rows remain finite.

The conditional mean identities ensure that no additional target
canonical displacement is introduced when a route enters a component.
Its target canonical prefix is then \(a_s+v_B\). During padding
stages that prefix is unchanged.

The auxiliary canonical coordinate equals \(q_s\) at every live state:
its increment is the difference between the child and parent incoming
points. At absorption in a vertical block it becomes \(T_s\); at
absorption in a horizontal block it remains \(q_s\). Equations \eqref{bd:v:eq:B.16}
and \eqref{bd:v:eq:B.19} give \[
0<T_s\le0.505h<h,
\] and the live points are smaller still. The auxiliary footprint right
endpoints are less than \(1.01h\). Taking \(h=1/16\) keeps all auxiliary
intervals inside \([-1/2,1/2]\).

Every transition decreases the largest live auxiliary point by at least
a fixed factor, by \eqref{bd:v:eq:B.14}. Therefore both auxiliary escape limits equal
zero. The target convergence from Section~\ref{bd:v:b.1.-the-target-finite-state-construction} survives the finite
padding at each abstract stage. This proves \eqref{bd:v:eq:B.1}.

At every physical row \(\ell\), assign load \(R_\ell p_s\) and mass
\(\alpha_\ell p_s\). The row occupancies sum to one, and
\(R_\ell=\alpha_\ell+R_{\ell+1}\). Hence the normalization \eqref{bd:v:eq:B.3} holds.
The escape probability from any row-\(\ell\) state is \(1/R_\ell\), so
conditioning on escape recovers the intended skeleton including its
deterministic padding.

The complete stopped canonical process has its first \(k\) coordinates
in \([-1/8,1/8]^k\), and its auxiliary coordinate in \([0,h]\). It is a
bounded martingale. Its gross energy therefore satisfies \[
D=2\bigl(\mathbb E\|\mathbf Z_\infty\|^2-\|\mathbf Z_0\|^2\bigr)
\le\frac{k}{32}+2h^2.
\] With \(h=1/16\), this is \eqref{bd:v:eq:B.3}.

Every auxiliary contact into a child equals the child's auxiliary
incoming resultant. The auxiliary merge energy is consequently zero.

\subsection{Sharp energy infima}\label{bd:v:b.6.-sharp-energy-infima}

The first \(k\) coordinates of every mass centre equal the target
incoming resultant. Target absorption increments vanish, and the escaped
target canonical process is a bounded martingale with terminal law
\(Z\).

Begin the whole construction after \(H\) unary rows, with target
coordinate \(\mathbb EZ\). Use the mass ratio at that delayed
depth in the clock lemma, and choose the initial clock large enough for
any prescribed \(h>0\). All nonzero target splitting and merging occurs
beyond depth \(H\), so \[
D\le(1+2^{-H-1})\,\mathbb E\|Z-\mathbb EZ\|^2+2h^2,
\] \begin{equation}
C\le(1+2^{-H-1})\,\mathbb E\|Z-X\|^2.
\label{bd:v:eq:B.21}
\end{equation} The unary prefix can remain at the starting incoming point of the
construction and has zero energy. The row mass schedule and all
normalization identities remain unchanged.

The universal vector variance and escaped-merge identities give the
matching lower bounds. Therefore \[
\inf D=\mathbb E\|Z-\mathbb EZ\|^2,
\qquad
\inf C=\mathbb E\|Z-X\|^2,
\qquad
\inf(D-C)=\mathbb E\|X-\mathbb EX\|^2.
\] One sequence approaches all three while retaining the prescribed full
boundary \eqref{bd:v:eq:B.1}.

\section{The optimal contraction of a boundary law}\label{bd:v:part-c.-optimal-contraction-projections-and-discontinuity}

Fix the lifted boundary law $\nu$. We can now ask how much of its
variation a physical system can remove from the original boundary. For
a martingale pair, the quadratic contraction is
\[
 \mathbb E\|Z-X\|^2=\operatorname{Var}(Z)-\operatorname{Var}(X).
\]
Thus maximizing contraction means making the original boundary as
concentrated as the mechanics permits. The answer is the conditional
mean of $Z$ given its translation-overlap invariant. That choice attains
the largest contraction and minimizes every convex cost of the original
boundary.

The optimal joint law is unique, although its geometry can vary. Small
uniform movements of the lifted law can change this optimizer abruptly.
All boundaries below are conditioned on escape.

\subsection{Definitions and the universal vector upper bound}\label{bd:v:c.1.-definitions-and-the-universal-vector-upper-bound}

Write
\[
 \mathcal V(\nu)=\sup\{\mathbb E\|Z-X\|^2:
       (X,Z)\text{ is a physical boundary pair and }Z\sim\nu\}.
\]
The diagonal law is realizable by Theorem~\ref{bd:classification}, so
the class is nonempty. For compact $\nu$ on $\mathbb R^k$, use its
marginal invariant $\mathcal I_\nu$ defined alongside \eqref{bd:v:eq:T.1} and
define \begin{equation}
m_\nu(Z)=\mathbb E[Z\mid\mathcal I_\nu],
\qquad
M_\nu=\mathbb E[(Z-m_\nu(Z))(Z-m_\nu(Z))^T].
\label{bd:v:eq:C.1}
\end{equation} Here conditional expectation is taken coordinatewise; \(M_\nu\) is a
positive semidefinite covariance matrix.

Total covariance splits as
\[
 \operatorname{Cov}(Z)=\operatorname{Cov}(m_\nu(Z))+M_\nu.
\]
The first term measures variation between invariant means; $M_\nu$
measures the remaining variation, which can be physically contracted.

Every physical boundary coupling $(X,Z)$, including a projection of a
system with additional coordinates, satisfies \begin{equation}
\mathbb E[Z\mid X,\mathcal I_\nu(Z)]=X.
\label{bd:v:eq:C.2}
\end{equation} Indeed, projection of a joint overlap to $Z$ is dominated by the
corresponding marginal overlap. Hence
$\sigma(X,\mathcal I_\nu(Z))\subseteq\mathcal I_\pi$, and the tower
property applied to Theorem~\ref{bd:classification} proves
\eqref{bd:v:eq:C.2}.

Taking the conditional expectation on \(\mathcal I_\nu\) gives \begin{equation}
\mathbb E[X\mid\mathcal I_\nu(Z)]=m_\nu(Z).
\label{bd:v:eq:C.3}
\end{equation} Consequently \begin{equation}
\mathcal L(m_\nu(Z))\preceq_{\rm cx}\mathcal L(X)\preceq_{\rm cx}\nu.
\label{bd:v:eq:C.4}
\end{equation} The symbol \(\preceq_{\rm cx}\) denotes multivariate convex order:
expectations of every finite convex function are ordered.

The lower law in \eqref{bd:v:eq:C.4} is therefore the candidate for
optimal contraction. To compare joint laws quantitatively, for
probabilities $\alpha,\beta$ on the same Euclidean space define
\begin{equation}\label{bd:wasserstein}
 W_p(\alpha,\beta)=\inf\bigl(\mathbb E\|U-V\|^p\bigr)^{1/p}
 \quad(p=1,2),
 \qquad
 W_\infty(\alpha,\beta)=\inf\operatorname*{ess\,sup}\|U-V\|.
\end{equation}
Both infima range over all couplings $(U,V)$ with marginal laws
$\alpha,\beta$. We use the Euclidean norm, including its product norm
when the laws themselves describe pairs.

\subsection{Canonical optimal coupling}\label{bd:v:c.2.-canonical-optimal-coupling}

\begin{theorem}[Optimal contraction and its deficit]\label{bd:canonical}
Let $\nu$ be a compact probability on $\mathbb R^k$ and let $Z\sim\nu$.
The joint law
\begin{equation}
 \pi_\nu^*=\mathcal L(m_\nu(Z),Z),\qquad
 \mathcal V(\nu)=\operatorname{tr}M_\nu
\label{bd:v:eq:C.7}
\end{equation}
is physical, with one auxiliary coordinate whose full boundary pair is
zero. It is the unique projected joint law attaining the largest
quadratic contraction among physical pairs with lifted marginal $\nu$.

Every such pair $(X,Z)$ satisfies the matrix deficit identity
\begin{equation}
 M_\nu-\mathbb E[(Z-X)(Z-X)^T]
 =\mathbb E[(X-m_\nu(Z))(X-m_\nu(Z))^T]
\label{bd:v:eq:C.5}
\end{equation}
and, with $\pi=\mathcal L(X,Z)$,
\begin{equation}
 \mathcal V(\nu)-\mathbb E\|Z-X\|^2
 =\mathbb E\|X-m_\nu(Z)\|^2
 \ge W_2^2(\pi,\pi_\nu^*).
\label{bd:v:eq:C.8}
\end{equation}
The same law maximizes every positive semidefinite quadratic
displacement cost. Its original marginal is the least attainable law
in convex order, so it simultaneously minimizes
$\mathbb E\varphi(X)$ for every finite convex function $\varphi$.
\end{theorem}

The conditional mean removes all variation that can be removed within
the invariant. The deficit measures how far another original boundary
still lies from that mean. Its matrix form compares all directions at
once.

\begin{proof}
Set $F(z)=(m_\nu(z),z)$. For each $h$, invariance of $m_\nu$ means
$m_\nu(z+h)=m_\nu(z)$ on the $h$-overlap. Thus adjoining the invariant
mean preserves the overlap identifications:
\begin{equation}
 \pi_\nu^*\wedge(T_{-h})_\#\pi_\nu^*
 =F_\#(\nu\wedge\tau_{-h}\nu).
\label{bd:v:eq:C.6}
\end{equation}
The right side is a common submeasure because $F$ commutes with
translation on the overlap. Conversely, projection to $Z$ sends every
common submeasure on the left to a common submeasure of $\nu$ and
$\tau_{-h}\nu$. This proves equality. The pullback of
$\mathcal I_{\pi_\nu^*}$ is consequently $\mathcal I_\nu$, so
\[
 \mathbb E_{\pi_\nu^*}[Z\mid\mathcal I_{\pi_\nu^*}]=m_\nu(Z)=X.
\]
The classification realizes this pair with zero auxiliary boundary
coordinates.

For an arbitrary physical pair, expand
$Z-m_\nu=(Z-X)+(X-m_\nu)$. Equation~\eqref{bd:v:eq:C.2} makes both
cross terms vanish, proving \eqref{bd:v:eq:C.5}. Taking the trace gives
the value and scalar deficit. Equality forces $X=m_\nu(Z)$ almost
surely, which proves uniqueness. Coupling the two joint laws with the
same $Z$ costs $\mathbb E\|X-m_\nu(Z)\|^2$ and gives the
$W_2$ bound. The matrix identity proves simultaneous quadratic
optimality, while \eqref{bd:v:eq:C.4} proves the convex-cost conclusion.
\end{proof}

For a differentiable convex function $\varphi$, the expected Bregman
divergence satisfies
\[
 \mathbb E[\varphi(Z)-\varphi(X)-\nabla\varphi(X)\cdot(Z-X)]
 =\mathbb E\varphi(Z)-\mathbb E\varphi(X).
\]
Thus the same realization maximizes every such expected divergence.

\subsection{Behaviour under linear maps}\label{bd:v:c.3.-exact-behavior-under-linear-maps}

Projection can create translation overlaps. Their additional contraction
is the conditional covariance of the invariant mean lost under projection.

Let \(L:\mathbb R^k\to\mathbb R^\ell\) be linear, put
\(\lambda=L_\#\nu\), and write \[
\mathcal J=\sigma\{LZ\in A:A\in\mathcal I_\lambda\},
\] completed modulo \(\nu\). Then \begin{equation}
{\mathcal J\subseteq\mathcal I_\nu.}
\label{bd:v:eq:C.9}
\end{equation} Indeed, \[
L_\#\rho_h^\nu\le\lambda\wedge\tau_{-Lh}\lambda.
\] Every invariant function of \(LZ\) is therefore unchanged across the
\(h\)-overlap of \(\nu\), for every \(h\).

The tower property now gives \begin{equation}
{
m_\lambda(LZ)=\mathbb E[Lm_\nu(Z)\mid\mathcal J].
}
\label{bd:v:eq:C.10}
\end{equation} The residual \(L(Z-m_\nu)\) is orthogonal to all
\(\mathcal I_\nu\)-measurable vector functions. Expanding its sum with
\(Lm_\nu-m_\lambda(LZ)\) yields \begin{equation}
{
M_\lambda=LM_\nu L^T+
\mathbb E[(Lm_\nu(Z)-m_\lambda(LZ))(Lm_\nu(Z)-m_\lambda(LZ))^T].
}
\label{bd:v:eq:C.11}
\end{equation} Thus projection can increase the available contraction. The
additional covariance is the variance of the invariant
conditional mean lost under the projection.

For injective \(L\), invariants are preserved. Translations outside the
image subspace have zero overlap, while translations inside it
correspond uniquely to translations before applying \(L\). Hence \begin{equation}
m_{L_\#\nu}(LZ)=Lm_\nu(Z),\qquad M_{L_\#\nu}=LM_\nu L^T.
\label{bd:v:eq:C.12}
\end{equation} Translations of the entire law add the same constant to its
conditional mean and leave the covariance matrix unchanged. These
statements give affine covariance under injective affine maps, including
adjoining zero coordinates.

\subsection{General nonlinear maps require an invariant compatibility condition}\label{bd:d:b.7.-general-nonlinear-maps-require-an-invariant-compatibility-condition}

Let $K$ be a compact carrier of $\nu$. For a bounded Borel map
\(F:K\to\mathbb R^\ell\), there are two distinct
conditional-variance objects. Averaging the observable \(F\) along the
original translation relation gives \begin{equation}
\mathbb E[(F(Z)-\mathbb E[F(Z)\mid\mathcal I_\nu])
(F(Z)-\mathbb E[F(Z)\mid\mathcal I_\nu])^T],
\label{bd:d:eq:B.27}
\end{equation} which measures the conditional variance of $F$ within the original
invariant. The physical contraction matrix of the image law \(F_\#\nu\) uses its own
translation-overlap invariant, which need not be related to
\(\mathcal I_\nu\).

If the pullback \(\mathcal J=F^{-1}\mathcal I_{F_\#\nu}\) satisfies
\(\mathcal J\subseteq\mathcal I_\nu\), the tower property does give a
precise extension of the linear-map identity. With
\(n=\mathbb E[F(Z)\mid\mathcal I_\nu]\), \begin{equation}
M_{F_\#\nu}=\mathbb E[(F-n)(F-n)^T]
+\mathbb E[(n-\mathbb E[n\mid\mathcal J])(n-\mathbb E[n\mid\mathcal J])^T].
\label{bd:d:eq:B.28}
\end{equation} The inclusion is automatic for linear maps by the overlap-pushforward argument in Section~\ref{bd:v:c.3.-exact-behavior-under-linear-maps}. It is not automatic for nonlinear maps,
even when they are smooth and injective.

For example, take \(T\) uniform on \([-1,1]\) and \(F(t)=(t,t^2)\). The
scalar law is fully collapsible with value \(1/3\). The image law on the
parabola is translation-rigid: a translate with nonzero horizontal
displacement intersects the original parabola in at most one point,
while a nonzero purely vertical translate has no intersection. These
intersections have zero measure under the image law. Therefore
\(\mathcal V(F_\#\nu)=0\), although the map retains all information
about \(T\) and its inverse on the image is the first-coordinate
projection. Intrinsic translation contraction consequently has no
general data-processing rule under nonlinear changes of coordinates.

\subsection{Products}\label{bd:v:c.4.-products}

For compact laws \(\nu_1\) and \(\nu_2\), \begin{equation}
{\mathcal I_{\nu_1\otimes\nu_2}=\mathcal I_{\nu_1}\otimes\mathcal I_{\nu_2}}
\label{bd:v:eq:C.13}
\end{equation} with completion under the product probability.

For a coordinate translation \((h,0)\), its overlap measure is \((\nu_1\wedge\tau_{-h}\nu_1)\otimes\nu_2\). The subspace fixed by all
first-coordinate overlap constraints is
\(L^2(\mathcal I_{\nu_1})\otimes L^2(\nu_2)\). One can verify this by
choosing a countable orthonormal basis in the second factor: every
coefficient in the first factor must lie in the intersection of its
overlap kernels. The analogous second-coordinate constraints leave
\(L^2(\mathcal I_{\nu_1})\otimes L^2(\mathcal I_{\nu_2})\).

For a general translation \((h_1,h_2)\), the product-law overlap is
equivalent to \[
(\nu_1\wedge\tau_{-h_1}\nu_1)\otimes
(\nu_2\wedge\tau_{-h_2}\nu_2).
\] This follows by taking densities with respect to the product of the
two sums of translated measures: both common-submeasure densities are
positive if and only if both factor overlaps have positive density.
Products of invariant functions are invariant on this overlap.
Their finite linear combinations are dense in the displayed
tensor-product space, and the forms are bounded. Thus these functions
satisfy all general translation constraints, proving \eqref{bd:v:eq:C.13}.

In particular, \begin{equation}
m_{\nu_1\otimes\nu_2}(z_1,z_2)=(m_{\nu_1}(z_1),m_{\nu_2}(z_2)),
\label{bd:v:eq:C.14}
\end{equation} \begin{equation}
M_{\nu_1\otimes\nu_2}=\begin{pmatrix}M_{\nu_1}&0\\0&M_{\nu_2}\end{pmatrix}.
\label{bd:v:eq:C.15}
\end{equation} The off-diagonal blocks vanish because the residuals are independent
and each has mean zero. The canonical optimal joint law is the product
of the canonical optimal joint laws, and the quadratic values add.

\begin{corollary}[Contraction under independent addition]
\label{bd:convolution}
For independent compact vectors $Z_i\sim\nu_i$, put
$S=Z_1+Z_2$, $\nu=\nu_1*\nu_2$, and
$a=m_{\nu_1}(Z_1)+m_{\nu_2}(Z_2)$. Then
\begin{equation}\label{bd:convolution_matrix}
 M_\nu=M_{\nu_1}+M_{\nu_2}
       +\mathbb E[(a-m_\nu(S))(a-m_\nu(S))^T].
\end{equation}
In particular, $\mathcal V(\nu_1*\nu_2)\geq
\mathcal V(\nu_1)+\mathcal V(\nu_2)$. Equality holds precisely when
$m_{\nu_1}(Z_1)+m_{\nu_2}(Z_2)$ is measurable with respect to the
translation invariant of $S$.
\end{corollary}
\begin{proof}
Apply the product formula and then \eqref{bd:v:eq:C.11} to the addition
map $(z_1,z_2)\mapsto z_1+z_2$. Its conditional invariant mean is
$m_\nu(S)$ by \eqref{bd:v:eq:C.10}. The remaining covariance vanishes
precisely under the stated measurability condition.
\end{proof}

\subsection{A countably atomic convolution with a translation-rigid law}\label{bd:v:c.5.-a-countably-atomic-convolution-with-a-translation-rigid-law}

Adding an independent discrete displacement to a translation-rigid law
leaves the rigid variable recoverable from the sum. It survives as
invariant information, while the discrete displacement contracts to its
mean.

Let \(\sigma\) be a compact probability on \(\mathbb R^k\) such that \begin{equation}
\sigma\perp\tau_h\sigma\qquad(h\ne0).
\label{bd:v:eq:C.16}
\end{equation} Let \(\alpha=\sum_i p_i\delta_{a_i}\) be a compact countably atomic
probability with distinct atoms and positive weights. Take independent
\(S\sim\sigma\), \(A\sim\alpha\), and let \(Z=S+A\), with law
\(\nu=\sigma*\alpha\).

The translated probabilities \(\tau_{a_i}\sigma\) are mutually singular.
Countability permits disjoint Borel carriers of full component measure,
so the component index \(i\), and hence \(A\) and \(S=Z-A\), are
measurable functions of \(Z\) almost surely.

For a fixed \(h\), any component of \(\nu\) is singular to any component
of \(\tau_{-h}\nu\), unless \(a_j-h=a_i\). Consequently \begin{equation}
\rho_h^\nu=
\sum_{i:\,a_i+h\in\{a_j\}}
\min(p_i,p_{j(i,h)})\,\tau_{a_i}\sigma,
\quad a_{j(i,h)}=a_i+h.
\label{bd:v:eq:C.17}
\end{equation} The components on the right are mutually singular.

Functions of \(S\) are invariant under all these overlaps. Conversely,
fix an atom \(a_0\). The overlap for \(h=a_i-a_0\) forces \[
f(s+a_i)=f(s+a_0)\qquad\sigma\text{-almost surely}.
\] Countability permits one common full-measure set for all \(i\). Hence
every invariant function is a function of \(S\), and \begin{equation}
{\mathcal I_\nu=\sigma(S),\qquad m_\nu(Z)=S+\mathbb EA.}
\label{bd:v:eq:C.18}
\end{equation} It follows that \begin{equation}
{M_\nu=\operatorname{Cov}(A),\qquad\mathcal V(\nu)=\operatorname{tr}\operatorname{Cov}(A).}
\label{bd:v:eq:C.19}
\end{equation} The canonical optimal pair is \((S+\mathbb EA,S+A)\). It contracts
the discrete translate variable completely and retains the
translation-rigid variable. This includes countable mixtures of
translates of one sphere surface measure.

\subsection{Uniform spheres and failure of projectionwise tests}\label{bd:v:c.6.-uniform-spheres-and-failure-of-projectionwise-tests}

Let \(k\ge2\), and let \(\sigma\) be uniform surface measure on the unit
sphere \(S^{k-1}\subset\mathbb R^k\). For \(h\ne0\), any point shared by
the sphere and its translate satisfies \[
\|z\|^2=\|z+h\|^2=1,
\qquad
2z\cdot h+\|h\|^2=0.
\] Thus the intersection is contained in a proper affine hyperplane. It
has zero \((k-1)\)-dimensional sphere surface measure. Therefore
\(\sigma\perp\tau_h\sigma\) for every nonzero \(h\).

All nonzero overlap forms vanish identically, and the zero-displacement
form imposes no condition. Hence \begin{equation}
{\mathcal I_\sigma\text{ is the full sigma-algebra},\qquad m_\sigma(Z)=Z,\qquad M_\sigma=0.}
\label{bd:v:eq:C.20}
\end{equation} Every physical vector coupling with lifted law \(\sigma\) has
\(X=Z\), by \eqref{bd:v:eq:C.2}. This rigidity holds in every finite ambient physical
dimension, even when the specified vector law is only a projection.

For every nonzero linear functional \(z\mapsto u\cdot z\), the projected
law is absolutely continuous on \([-\|u\|,\|u\|]\). For the unit
direction, its density is \[
c_k(1-t^2)^{(k-3)/2}\mathbf1_{(-1,1)}(t),
\] where the normalizing constant \(c_k\) is the reciprocal of the
integral. In dimension two this is the arcsine density
\(1/(\pi\sqrt{1-t^2})\). This formula follows directly from spherical
coordinates (or the angle parameter in dimension two).

Its invariant is trivial by the density argument in
Section~\ref{bd:d:b.1.-invariants-restrict-exactly-under-domination}.
Every projected law therefore permits complete scalar contraction, of
value \begin{equation}
\mathcal V(\mathcal L(u\cdot Z))=\mathbb E(u\cdot Z)^2=\frac{\|u\|^2}{k},
\label{bd:v:eq:C.21}
\end{equation} whereas the vector contraction value is zero. In particular the
vector martingale coupling \((0,Z)\) is physically impossible even
though each of its one-dimensional projected couplings \((0,u\cdot Z)\)
is physically realizable.

The Cram\'er--Wold theorem concerns determination of a probability law by
its scalar projections. This example shows that physical realizability
cannot be tested separately on those projections.

Combining the sphere with an independent compact absolutely continuous
law \(\lambda\) on \(\mathbb R^j\), the product theorem gives \begin{equation}
m_{\sigma\otimes\lambda}(s,y)=(s,\mathbb E Y),\qquad
\mathcal V(\sigma\otimes\lambda)=\mathbb E\|Y-\mathbb EY\|^2.
\label{bd:v:eq:C.22}
\end{equation} Thus a cylinder retains its sphere coordinate and contracts its
independent Euclidean density coordinate completely. Triviality of the
overlap invariant for densities holds in every finite dimension.

\paragraph{Independent addition of two sphere laws.}
The increase can use all the available variance. In dimension $k\geq2$,
two independent uniform sphere laws of radius $R$ each have contraction
zero by \eqref{bd:v:eq:C.20}, whereas their convolution has contraction $2R^2$.
To see this, the sum map on the product of the two spheres has
differential with image $u^\perp+v^\perp$. This is $\mathbb R^k$
unless $u,v$ are parallel, an event of product surface measure zero.
Local submersion coordinates and Fubini therefore give an absolutely
continuous image law. Its invariant is trivial, and its variance is
$2R^2$. Addition has removed the invariant information that prevented
either sphere law from contracting.

\subsection{Components separated by every translation}
\label{bd:separated_components}

Suppose a compact law has a countable decomposition
$\nu=\sum_iw_i\nu_i$, with positive weights summing to one, such that
\begin{equation}
 \nu_i\perp(\tau_h)_\#\nu_j
 \quad\text{for every }h\in\mathbb R^k\text{ and every }i\ne j.
 \label{bd:cross_translation_singularity}
\end{equation}
Choose disjoint Borel carriers for the $\nu_i$, and write $J=i$ on the
$i$-th carrier. Every overlap of $\nu$ with a translate remains within
one component. Thus $J$ is invariant, and the restriction of
$\mathcal I_\nu$ to that carrier is $\mathcal I_{\nu_i}$.
This gives the identities
\begin{equation}
 m_\nu(z)=m_{\nu_i}(z)\quad\nu_i\text{-almost everywhere},
 \qquad
 M_\nu=\sum_iw_iM_{\nu_i},
 \qquad
 \mathcal V(\nu)=\sum_iw_i\mathcal V(\nu_i).
 \label{bd:component_value}
\end{equation}
To justify the statement about restrictions directly, decompose each
overlap into its component measures. The cross terms vanish by
\eqref{bd:cross_translation_singularity}; its $i$-th remaining term is
$w_i(\nu_i\wedge(\tau_{-h})_\#\nu_i)$. Equality on every overlap of
$\nu$ is therefore equivalent to equality on every overlap within each
$\nu_i$. Countability allows these componentwise measurable functions to
be joined into one function.

There is also a constraint on every physical coupling with lifted law
$\nu$. The joint invariant contains both $X$ and $J(Z)$, so
Theorem~\ref{bd:classification} gives
\begin{equation}
 \mathbb E[Z\mid X,J]=X.
 \label{bd:component_martingale}
\end{equation}
Consequently $\mathcal L(X\mid J=i)\preceq_{\rm cx}\nu_i$, and each
component's mean is preserved separately. This explains why complete
contraction of the components need not contract their different means.

For example, split any compact law into its normalized pure-point,
absolutely continuous, and singular continuous parts, with respective
weights $w_{\rm pp},w_{\rm ac},w_{\rm sc}$. Translation preserves these
measure types, so \eqref{bd:cross_translation_singularity} holds.
Atomic and absolutely continuous components have trivial invariants,
as proved in Section~\ref{bd:d:b.1.-invariants-restrict-exactly-under-domination}. Hence
\begin{equation}
 \mathcal V(\nu)
 =w_{\rm pp}\operatorname{Var}(\nu_{\rm pp})
  +w_{\rm ac}\operatorname{Var}(\nu_{\rm ac})
  +w_{\rm sc}\mathcal V(\nu_{\rm sc}),
 \label{bd:lebesgue_decomposition_value}
\end{equation}
with zero-weight terms omitted. In one dimension, the concrete law
\[
 \nu=\tfrac12\delta_{-a}
       +\tfrac12\operatorname{Unif}[a-r,a+r],
 \qquad 0<r<a,
\]
has $\mathcal V(\nu)=r^2/6$ and
$\operatorname{Var}(\nu)=a^2+r^2/6$.

\subsection{Singular continuous laws with intermediate contraction}\label{bd:singular_mixture}
The singular continuous case admits a range of contraction values. Let
$\varepsilon_n$ be independent fair signs and, for $0<r<1/2$, set
\[
 Y_r=(1-r)\sum_{n\geq1}r^{n-1}\varepsilon_n,
 \qquad \lambda_r=\mathcal L(Y_r).
\]
This law is supported on a compact Cantor set in $[-1,1]$ and has variance
$(1-r)/(1+r)$. Finite-prefix replacements of its independent signs are
translations between equivalent cylinder restrictions. Every overlap
invariant is therefore a tail function, hence constant by the tail
zero-one law. The canonical coupling gives
$\mathcal V(\lambda_r)=\operatorname{Var}(\lambda_r)$.

The laws $\lambda_{1/4}$ and $\lambda_{1/3}$ are mutually singular after
every relative translation. To verify this directly, put
$s=\log 2/\log 3$. Level-$n$ intervals for the second Cantor set have
length comparable to $3^{-n}$, disjoint gaps of comparable size, and mass
$2^{-n}$. Therefore any sufficiently short interval $I$ satisfies
$\lambda_{1/3}(I)\leq C|I|^s$. The support of $\lambda_{1/4}$ is covered
by $2^n$ intervals of length $2\cdot4^{-n}$. Every translate of this
cover has $\lambda_{1/3}$-mass at most
\[
 C2^s\bigl(2\cdot4^{-s}\bigr)^n\longrightarrow0,
\]
because $2\cdot4^{-s}<1$. Both laws are nonatomic, since their largest
level-$n$ atom masses are bounded by $2^{-n}$, and their Cantor supports
have zero Lebesgue measure.

For $c,t>0$, consider
\[
 \nu=\tfrac12\mathcal L(-c+tY_{1/4})
       +\tfrac12\mathcal L(c+tY_{1/3}).
\]
The two components are separated by every translation-overlap invariant:
there are no cross-component overlaps. Within each component the
invariant conditional mean equals its mean, since that component admits
complete contraction. Consequently
\begin{equation}
 \mathcal V(\nu)=\frac{11t^2}{20},\qquad
 \operatorname{Var}(\nu)=c^2+\frac{11t^2}{20}.
 \label{bd:singular_values}
\end{equation}
The ratio $\mathcal V(\nu)/\operatorname{Var}(\nu)$ takes every value in
$(0,1)$ as $c/t$ varies. If $c=0$, the mixture is completely contractible,
although its two positive components never overlap under translation.
Triviality of the full invariant sigma-algebra is therefore sufficient
for complete contraction; the necessary and sufficient condition is constancy of its
conditional mean.

\subsection{The value is neither upper nor lower semicontinuous}\label{bd:v:c.7.-the-value-is-neither-upper-nor-lower-semicontinuous}

Small spatial perturbations can remove every overlap or make the
invariant trivial. We first exhibit both changes with radial laws, then
prove density and pointwise semicontinuity statements.

These examples all have mean zero and support in the closed unit disk of
\(\mathbb R^2\). Their value is given by \(\operatorname{tr}M_\nu\).

For failure of upper semicontinuity, let \(\nu_n\) be normalized planar
Lebesgue measure on the annulus \(1-1/n\le\|z\|\le1\). Its overlap
invariant is trivial, so \[
\mathcal V(\nu_n)=\mathbb E\|Z_n\|^2
=\frac{1+(1-1/n)^2}{2}\longrightarrow1.
\] The laws converge in \(W_2\) to uniform circle measure, whose value
is zero by \eqref{bd:v:eq:C.20}.

For failure of lower semicontinuity, let \begin{equation}
\eta_n=\frac1n\sum_{i=1}^n\sigma_{\sqrt{(i-1/2)/n}},
\label{bd:v:eq:C.23}
\end{equation} where \(\sigma_r\) is uniform measure on the centred circle of radius
\(r\). For a nonzero translation, any one of these finitely many circles
meets any translated one in at most two points. Hence \(\eta_n\) is
singular to every nonzero translate and \(\mathcal V(\eta_n)=0\).

The squared radii converge in distribution to the uniform law on
\([0,1]\), independently of the uniform angle. Thus \(\eta_n\) converges
in \(W_2\) to uniform area measure \(\eta\) on the unit disk. Its
invariant is trivial and \[
\mathcal V(\eta)=\mathbb E\|Z\|^2=\frac12.
\] Every nonzero scalar projection of every \(\eta_n\) is an absolutely
continuous mixture of arcsine laws and is completely collapsible. The
discontinuity concerns the joint vector law.

\subsubsection{Dense approximation and the complete pointwise semicontinuity classification}\label{bd:v:dense-approximation-and-the-complete-pointwise-semicontinuity-classification}

The preceding radial examples are instances of a general phenomenon in
every positive target dimension.

\begin{theorem}[Pointwise semicontinuity and dense extreme values]\label{bd:v:theorem-4}\label{bd:semicontinuity}
Let \(k\ge1\), and let \(\mathcal P_c(\mathbb R^k)\) be the compactly supported probability
laws, and let \(\operatorname{Var}(\nu)=\mathbb E\|Z-\mathbb EZ\|^2\).
Each of the following classes is dense in \(\mathcal P_c(\mathbb R^k)\)
for \(W_\infty\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Laws singular to every nonzero translate, for which \(\mathcal V=0\).
\item
  Compact absolutely continuous laws, for which
  \(\mathcal V=\operatorname{Var}\).
\end{enumerate}

For any fixed compact target support, both approximating sequences can
lie in one fixed compact neighborhood of that support. Consequently, in
the \(W_2\) topology on \(\mathcal P_c(\mathbb R^k)\),

\begin{equation}
\mathcal V\text{ is lower semicontinuous at }\nu
\quad\Longleftrightarrow\quad
\mathcal V(\nu)=0,
\label{bd:v:eq:C.24}
\end{equation} \begin{equation}
\mathcal V\text{ is upper semicontinuous at }\nu
\quad\Longleftrightarrow\quad
\mathcal V(\nu)=\operatorname{Var}(\nu).
\label{bd:v:eq:C.25}
\end{equation} In particular, \begin{equation}
{\mathcal V\text{ is continuous at }\nu\quad\Longleftrightarrow\quad\nu\text{ is a point mass}.}
\label{bd:v:eq:C.26}
\end{equation}
\end{theorem}

\paragraph{Dense rigid approximants}\label{bd:v:dense-rigid-approximants}

First suppose $k\geq2$. Fix \(\varepsilon>0\). Partition the compact support into finitely many
Borel cells of diameter at most \(\varepsilon\), discard null cells,
choose a distinct representative \(a_i\) in each retained cell, and let
\(p_i\) be its mass. The resulting finite atomic quantization is coupled
to \(\nu\) within distance \(\varepsilon\).

Choose pairwise distinct radii \(0<r_i<\varepsilon\), and replace the
atom at \(a_i\) by uniform surface measure on the sphere with centre
\(a_i\) and radius \(r_i\). Let the resulting mixture be
\(\rho_\varepsilon\). Coupling the sphere point to its centre gives \[
W_\infty(\rho_\varepsilon,\nu)\le2\varepsilon.
\]

For any \(h\ne0\), no sphere in the original mixture equals any sphere
in its translate. Equality would require equal radii, which forces the
same index, and then equality of centres would force \(h=0\). Two
distinct spheres either do not meet or meet in a set of zero surface
measure. For unequal centres this follows by subtracting their quadratic
defining equations, which places the intersection in a proper affine
hyperplane; concentric spheres of unequal radii are disjoint. Thus each
original component is singular to each translated component. Finiteness
gives \[
\rho_\varepsilon\perp\tau_h\rho_\varepsilon\qquad(h\ne0),
\] so \(\mathcal V(\rho_\varepsilon)=0\). All supports lie in the
\(\varepsilon\)-neighborhood of the target support.

\paragraph{Scalar rigid approximants}\label{bd:scalar_rigid_density}

For $k=1$, use the same finite quantization $\sum_i p_i\delta_{a_i}$.
Choose disjoint open intervals $U_i$ of radius less than $\varepsilon$
around the $a_i$. We construct compact perfect sets $K_i\subset U_i$
whose union $K$ has the following property: equality of two unordered
pair sums implies equality of the unordered pairs, including repetitions.

At each stage choose two child centres in the interior of every parent
interval. For distinct unordered multisets of child indices, the equation
$t_\alpha+t_\beta=t_\gamma+t_\delta$ is a proper affine hyperplane
in these choices. Avoid the finitely many such hyperplanes, then take
disjoint closed child intervals sufficiently short that their distinct
pair-sum intervals are disjoint. Make their diameters and their total
length tend to zero. Distinct unordered pairs of limit points are
separated at some finite stage, proving the property of $K$.

If $h\ne0$, two distinct points $x,y\in K\cap(K+h)$ would give
$x+(y-h)=y+(x-h)$ with different unordered pairs. Thus this intersection
has at most one point. Give $K_i$ mass $p_i$ and split the mass equally
between its two children at every refinement. The resulting probability
$\rho_\varepsilon$ is nonatomic, singular with respect to Lebesgue
measure, and singular to every nonzero translate. Coupling through the
initial cell index gives
$W_\infty(\rho_\varepsilon,\nu)\leq2\varepsilon$.

\paragraph{Dense full-collapse approximants}\label{bd:v:dense-full-collapse-approximants}

Let \(U_\varepsilon\) be uniform on the closed ball of radius
\(\varepsilon\), independently of \(Z\sim\nu\), and set
\(\lambda_\varepsilon=\mathcal L(Z+U_\varepsilon)\). This law is compact
and absolutely continuous. The density argument in Section~\ref{bd:d:b.1.-invariants-restrict-exactly-under-domination} makes its
overlap invariant trivial, so its canonical original boundary is its
mean and \[
\mathcal V(\lambda_\varepsilon)=\operatorname{Var}(\lambda_\varepsilon).
\] The same coupling gives
\(W_\infty(\lambda_\varepsilon,\nu)\le\varepsilon\), and independence
with centred noise gives \[
\operatorname{Var}(\lambda_\varepsilon)
=\operatorname{Var}(\nu)+\operatorname{Var}(U_\varepsilon)
\longrightarrow\operatorname{Var}(\nu).
\] These supports also lie in the \(\varepsilon\)-neighborhood of the
target support.

\paragraph{Semicontinuity at every law}\label{bd:v:semicontinuity-at-every-law}

Variance is continuous for \(W_2\) convergence, and \[
0\le\mathcal V(\eta)\le\operatorname{Var}(\eta)
\] for every compact law \(\eta\). Therefore \(\mathcal V\) is lower
semicontinuous at any zero-value law and upper semicontinuous at any
full-variance law. The rigid approximants force failure of lower
semicontinuity whenever \(\mathcal V(\nu)>0\). The absolutely continuous
approximants force failure of upper semicontinuity whenever
\(\mathcal V(\nu)<\operatorname{Var}(\nu)\). This proves \eqref{bd:v:eq:C.24}-\eqref{bd:v:eq:C.26}.

For clarity, \(\mathcal V(\nu)=0\) is equivalent to translation
rigidity. One implication was proved above. Conversely, zero value means
\(Z=m_\nu(Z)\) almost surely, so each coordinate function is overlap
invariant. For any \(h\), summing its coordinate forms gives \[
0=\|h\|^2\rho_h^\nu(\mathbb R^k).
\] Every nonzero translation has zero overlap. Full variance is
equivalent to \(m_\nu\) being constant, by orthogonal decomposition of
variance.

\subsubsection{Every intermediate value occurs arbitrarily close to every law}\label{bd:v:every-intermediate-value-occurs-arbitrarily-close-to-every-law}

The dense constructions also determine the closure of the graph of
\(\mathcal V\). Fix \(\nu\in\mathcal P_c(\mathbb R^k)\), \(k\ge1\), and
let \(\rho_\varepsilon\) and \(\lambda_\varepsilon\) be the rigid
approximant and absolutely continuous smoothing above. The rigid law is
singular with respect to Lebesgue measure. Translation preserves
absolute continuity and singularity, so there are no overlaps between
either measure type and a translate of the other.

For \(0\le t\le1\), put \[
\zeta_{\varepsilon,t}=(1-t)\rho_\varepsilon+t\lambda_\varepsilon.
\] Its invariant sigma-algebra is full on the rigid component and
trivial on the absolutely continuous component. Thus \begin{equation}
{\mathcal V(\zeta_{\varepsilon,t})=t\operatorname{Var}(\lambda_\varepsilon).}
\label{bd:v:eq:C.27}
\end{equation} A mixture of the two couplings to \(\nu\) gives
\(W_\infty(\zeta_{\varepsilon,t},\nu)\le2\varepsilon\), uniformly in
\(t\). Since centred smoothing satisfies
\(\operatorname{Var}(\lambda_\varepsilon)\ge\operatorname{Var}(\nu)\),
every fixed \(v\in[0,\operatorname{Var}(\nu)]\) is realized by
choosing \[
t=\frac{v}{\operatorname{Var}(\lambda_\varepsilon)}
\] when that denominator is positive. The point-mass zero-value case is
immediate from the rigid approximants.

Conversely, if \(\nu_n\to\nu\) in \(W_2\) and
\(\mathcal V(\nu_n)\to v\), continuity of variance and
\(0\le\mathcal V\le\operatorname{Var}\) imply
\(0\le v\le\operatorname{Var}(\nu)\). Therefore the fibre over \(\nu\)
of the closure of the graph of \(\mathcal V\) is \begin{equation}
{[0,\operatorname{Var}(\nu)].}
\label{bd:v:eq:C.28}
\end{equation} These sequences can converge in $W_\infty$ within one compact
neighbourhood.

\section{Fixed marginals and the limits of realization}
\label{part:observation}
\label{cl:chapter}

Every finite coupling polytope has a mechanical realization. For compact laws at
infinity, the joint translation invariant imposes a further condition.
We ask what remains true under approximation when one marginal, or both,
must stay fixed. With the lifted marginal fixed, its invariant determines
the answer in every dimension. Preserving both marginals requires a
further argument that uses the order of the line. This gives a precise explanation of how a
mechanical transport problem can retain the classical optimum as a
supremum while losing its optimizer.

Throughout this section, a physical coupling means an escaped boundary
pair in the finite-energy, positive variable-mass class of
Theorem~\ref{bd:classification}. A specified common vector projection is
allowed. Equivalently, an admissible $k$-dimensional pair has a full
realization $((X,0),(Z,0))$ in $k+1$ horizontal dimensions. Each used
contact has positive clearance, which may decrease along the stack.

We use the Wasserstein distances defined in \eqref{bd:wasserstein}.
For the joint laws here, take the product norm
$\|(x,z)\|=\max\{\|x\|,\|z\|\}$. In particular, constructing the
old and new pairs with the same $Z$ and
$\|X'-X\|\leq\varepsilon$ proves a $W_\infty$ bound of
$\varepsilon$. This common-variable comparison will be used in each
approximation below.

\subsection{Smooth marginals with an unattained physical optimum}

\begin{theorem}[A lost optimizer with fixed smooth marginals]
\label{cl:nonattainment}
Let $\mu$ have a smooth probability density compactly supported in
$(1,2)$, and set
\[
 \nu=\tfrac12(-\operatorname{id})_\#\mu
       +\tfrac12(3\operatorname{id})_\#\mu.
\]
The unique maximizer of $\mathbb E[XZ^2]$ over $\Pi_M(\mu,\nu)$ is
\begin{equation}\label{cl:lc}
 X\sim\mu,\qquad
 Z=-X\ \hbox{or}\ 3X,\quad\hbox{each with probability }1/2.
\end{equation}
Its value is $5\int x^3\mu(dx)$. This coupling has no physical boundary
realization. Nevertheless, for every $\delta>0$ there is a physical
coupling $\pi_\delta$ with these same marginals such that
\begin{equation}\label{cl:quantitative}
 W_\infty(\pi_\delta,\pi_{\mathrm{lc}})\leq\delta,
 \qquad
 0<5\int x^3\mu(dx)-\mathbb E_{\pi_\delta}[XZ^2]
 \leq12\delta^2.
\end{equation}
Here $W_\infty$ uses the maximum norm on the two coordinates. The coupling
of the two joint laws can keep the lifted variable $Z$ unchanged.
\end{theorem}

The two values of $Z$ have mean $X$. Their varying gap $4X$ prevents a
fixed translation from identifying positive mass on the two branches
(Figure~\ref{cl:lc_figure}). The polynomial dual certificate below proves
that this excluded coupling is the unique optimizer.

\begin{proof}
\textit{The obstruction.} The pair in \eqref{cl:lc} is a martingale. For any fixed nonzero vertical
translation $h$, a point of its support can meet its translate only by
moving between the two graphs. This requires $h=4x$ or $h=-4x$.
Since $\mu$ is nonatomic, every such overlap has zero measure. The joint
invariant is consequently the full sigma-algebra, and
Theorem~\ref{bd:classification} would require $Z=X$. Thus the coupling
is excluded.

\textit{The optimal value and its unique optimizer.} Define
\[
 \phi(x)=2x^3,\qquad h(x)=x^2,\qquad
 \psi(z)=\begin{cases}-z^3,&z<0,\\5z^3/27,&z>0.\end{cases}
\]
For $x,u\in[1,2]$ the two dual slacks factor as
\begin{align}
 \phi(x)+\psi(-u)+h(x)(-u-x)-xu^2
   &=(x-u)^2(x+u),\label{cl:dual_negative}\\
 \phi(x)+\psi(3u)+h(x)(3u-x)-9xu^2
   &=(x-u)^2(x+5u).\label{cl:dual_positive}
\end{align}
They are nonnegative. Integrating against a martingale coupling removes
$h(x)(z-x)$ and gives the bound $5\int x^3\mu(dx)$. Equality forces
$u=x$ on both components of the lifted support. The conditional mean
then forces equal probabilities, proving uniqueness.

\textit{Approximation with both marginals preserved.}
Partition $[1,2]$ into cells $A$ of diameter at most $\delta$, discarding
zero-mass cells, and let $a_A=\mathbb E[X\mid X\in A]$.
Given $X=x\in A$, sample $U$ independently from the normalized
restriction of $\mu$ to $A$ and put
\[
 w(x)=\tfrac12+\frac{x-a_A}{4a_A},\qquad
 Z=\begin{cases}3U,&\text{with probability }w(x),\\
                 -U,&\text{with probability }1-w(x).\end{cases}
\]
Resampling makes each conditional lifted law absolutely continuous. The
correction in $w(x)$ restores its mean to $x$. Both weights lie in $(0,1)$,
and their cell averages are $1/2$, since
\[
 \mathbb E[Z\mid X=x]=-a_A+4a_Aw(x)=x.
\]
Thus both marginals are preserved. Every conditional law of $Z$ given
$X$ has a density, so Lemma~\ref{bd:conditional_density} realizes the
coupling.

The pair $(U,Z)$ has law \eqref{cl:lc}, and $|U-X|\leq\delta$.
This proves the asserted $W_\infty$ estimate with the same lifted
variable. The dual slacks are bounded above by $12\delta^2$ because
$x+u\leq4$ and $x+5u\leq12$. Their integral is strictly positive by
uniqueness of the excluded optimum.
\end{proof}

The support of \eqref{cl:lc} is left-monotone: whenever $x<x'$, both
$-x'$ and $3x'$ lie outside $(-x,3x)$. By the support criterion and
uniqueness theorem of Beiglb\"ock and Juillet \cite[Definition~1.4 and
Theorem~1.5]{BJ}, it is the left-curtain coupling of its marginals.
The physical exclusion and approximation above are additional properties
of this classical coupling.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.4cm,y=.65cm,>=Latex]
 \draw[->] (.85,-2.5)--(2.23,-2.5) node[right] {$x$};
 \draw[->] (.85,-2.5)--(.85,6.7) node[above] {$z$};
 \draw[very thick,blue!75!black] (1,-1)--(2,-2);
 \draw[very thick,orange!85!black] (1,3)--(2,6);
 \draw[dashed,gray] (1.4,-1.4)--(1.4,4.2);
 \fill[blue!75!black] (1.4,-1.4) circle (1.5pt);
 \fill[orange!85!black] (1.4,4.2) circle (1.5pt);
 \draw[<->] (1.48,-1.4)--(1.48,4.2);
 \node[anchor=west,font=\small] at (1.5,1.5) {gap $4x$};
 \node[anchor=west,font=\small] at (2.03,6) {$z=3x$};
 \node[anchor=west,font=\small] at (2.03,-2) {$z=-x$};
 \node[below] at (1,-2.5) {$1$};\node[below] at (2,-2.5) {$2$};
\end{tikzpicture}
\caption{The excluded optimizer. Each conditional pair has mean $x$,
but its gap varies continuously with $x$. A fixed vertical translation
can identify the two branches only on a null set. Small horizontal
redistributions preserve both marginals and restore physical realization.}
\label{cl:lc_figure}
\end{figure}

The approximation changes the association between nearby initial
positions and endpoints. Both endpoint distributions and the initial
distribution stay fixed. The quadratic error comes from the squared
factor $(x-u)^2$ in the dual slacks. The next argument isolates the
conditional-product step so that this replacement can be used for
general compact laws.

\subsection{Approximation with one marginal fixed}

Let $\nu$ be a compact probability on $\mathbb R^k$, let
$K=\operatorname{conv}(\operatorname{supp}\nu)$, and choose a standard
Borel label $J=J(Z)$ generating $\mathcal I_\nu$ modulo null sets.
Such a label exists because the measure algebra is separable. Write
\[
 \nu(dz)=\int\nu_j(dz)\,\eta(dj),\qquad \eta=\mathcal L(J).
\]
The next lemma applies in every finite dimension. It identifies a class
of joint laws for which the marginal invariant already controls all
joint invariants.

\begin{lemma}[Conditional-product domination]\label{cl:domination}
For a probability kernel $K_j(dx)$ on a common compact subset of
$\mathbb R^k$, set
\begin{equation}\label{cl:dominating_product}
 \lambda(dx,dz)=\int K_j(dx)\nu_j(dz)\,\eta(dj).
\end{equation}
If a nonzero finite positive measure $\theta\ll\lambda$ satisfies
$\mathbb E_\theta[Z\mid X,J]=X$ after normalization, its normalization
is physical.
\end{lemma}
\begin{proof}
Choose a countable translation group $G$ determining $\mathcal I_\nu$.
Section~\ref{bd:local_global} extends every bounded joint invariant $f$
of $\theta$ to a globally vertically $G$-invariant Borel function
$\widetilde f$, agreeing with $f$ $\theta$-almost surely.

There is a measurable map $F(j,u)$ such that $F(j,U)$ has law $K_j$
for a uniform $U$ on $(0,1)$. For vectors, embed the compact state space
as a Borel subset of $[0,1]$, take the conditional quantile there, and
invert the embedding. Thus $X=F(J(Z),U)$ with independent $U$ samples
\eqref{cl:dominating_product}. For each fixed $u$,
\[
 z\longmapsto\widetilde f(F(J(z),u),z)
\]
satisfies the $G$-overlap identities for $\nu$. It is therefore
$J$-measurable modulo $\nu$. Integrating its conditional variance over
$u$ gives
\[
 \widetilde f(X,Z)=\int\widetilde f(X,z')\nu_J(dz')
 \qquad\lambda\text{-almost surely}.
\]
Consequently every joint invariant of $\theta$ is a function of $(X,J)$
modulo $\theta$. Since $X$ is itself invariant, the conditional mean
hypothesis gives $\mathbb E_\theta[Z\mid\mathcal I_\theta]=X$.
Apply Theorem~\ref{bd:classification}.
\end{proof}

Let $P_\nu$ be the physical joint laws with lifted marginal $\nu$, while
the physical marginal may vary. Every such law has $X\in K$ almost
surely, by the martingale condition.

\begin{theorem}[Closure with the lifted marginal fixed]
\label{cl:one_marginal}
For every compact $\nu$ on $\mathbb R^k$, $k\geq1$,
\begin{equation}\label{cl:one_marginal_identity}
 \overline{P_\nu}^{\,W_\infty}
 =\overline{P_\nu}^{\,\mathrm{weak}}
 =\{\mathcal L(X,Z):Z\sim\nu,\ X\in K,
             \ \mathbb E[Z\mid X,J(Z)]=X\}.
\end{equation}
For every pair on the right, physical approximants can keep the same
$Z$ and have the form
\begin{equation}\label{cl:conditional_quantization}
 X_n=\mathbb E[X\mid C_n(X),J(Z)],\qquad
 \|X_n-X\|\leq\varepsilon_n\longrightarrow0,
\end{equation}
where $C_n$ are nested finite partitions of mesh $\varepsilon_n$.
Their initial laws increase in convex order to $\mathcal L(X)$:
\[
 \mathcal L(X_n)\preceq_{\mathrm{cx}}\mathcal L(X_{n+1})
 \preceq_{\mathrm{cx}}\mathcal L(X).
\]
\end{theorem}

The construction replaces nearby initial positions by their conditional
barycentre, separately within each invariant class. Keeping $Z$ is then
automatic. The extra task is to prove that this small averaging makes
the pair physical; that is the role of the domination lemma.

\begin{proof}
\textit{The obstruction survives limits.}
Every function of $(X,J(Z))$ is invariant on joint overlaps, because
projecting a common submeasure onto $z$ gives a common submeasure of
$\nu$ and its translate. Classification proves necessity.
To pass the mean identity through a weak limit, test against
$a(X)b(J(Z))$, where $a$ is continuous and $b$ is bounded Borel.
Approximate $b\circ J$ in $L^1(\nu)$ by continuous functions of $z$.
The error is uniform over these joint laws because their lifted marginal
is fixed and $X,Z$ stay in compact sets. Continuous tests pass to the
limit; a monotone-class argument recovers the conditional identity.
Thus the right side of \eqref{cl:one_marginal_identity} is weakly closed.

\textit{Conditional barycentres give physical approximants.}
Partition $K$ by a finite cubical grid with cell diameters at most
$\varepsilon$, and write $C=C(X)$ for its cell index. Set
\[
 X'=\mathbb E[X\mid C,J]=\mathbb E[Z\mid C,J].
\]
It belongs to the closed convex hull of its cell, so
$\|X'-X\|\leq\varepsilon$. Given $J=j$, let $p_i(j)$ be the cell
probabilities, $x_i(j)$ the conditional means, and $\beta_{i,j}$ the
conditional laws of $Z$ in the positive-probability cells. Then
$\beta_{i,j}\ll\nu_j$, and
\[
 \mathcal L(X',Z)
 =\int\sum_i p_i(j)\delta_{x_i(j)}\otimes\beta_{i,j}\,\eta(dj)
 \ll\int\Bigl(\sum_i p_i(j)\delta_{x_i(j)}\Bigr)
                      \otimes\nu_j\,\eta(dj).
\]
The tower property gives $\mathbb E[Z\mid X',J]=X'$, so
Lemma~\ref{cl:domination} proves physical realization. Coupling through
the same $Z$ gives the $W_\infty$ estimate and both closure identities.

Choose nested dyadic grids for \eqref{cl:conditional_quantization}.
Their sigma-algebras increase, and
$\mathbb E[X_{n+1}\mid C_n,J]=X_n$. Conditional Jensen gives the
convex-order assertions. Orthogonality also gives the quantitative bound
\[
 \mathbb E[XX^\top]-\mathbb E[X_nX_n^\top]
 =\mathbb E[(X-X_n)(X-X_n)^\top]
 \preceq\varepsilon_n^2 I_k.
\]
\end{proof}

When $\nu$ has a density, its invariant is trivial, so
\eqref{cl:one_marginal_identity} contains every martingale coupling with
that lifted marginal. If $\nu$ is countably atomic, every such
coupling already has a realization: the countably many differences
between its atoms connect all positive conditional atoms at each $X$,
so the joint invariant is $\sigma(X)$ modulo the coupling.

Conditional expectation is also used in martingale-preserving
quantization; see Jourdain and Pag\`es \cite{JourdainPages}.
Here conditioning on the marginal invariant is what makes the
approximants belong to the physical class.

\begin{corollary}[Approximation with the initial marginal fixed]
\label{cl:initial_marginal}
Every compact martingale pair $(X,Z)$ in $\mathbb R^k$ can be
approximated physically in $W_\infty$ while keeping $X$ unchanged.
For an independent centred vector $U$ with a smooth density and
$\|U\|\leq1$, the pair $(X,Z+\varepsilon U)$ is physical and its
$W_\infty$ distance from $(X,Z)$ is at most $\varepsilon$.
\end{corollary}
\begin{proof}
Independence and $\mathbb EU=0$ preserve the martingale equation.
Convolution gives a density to each conditional lifted law, so
Lemma~\ref{bd:conditional_density} proves physical realization.
The same $X,Z,U$ give the distance bound.
\end{proof}

\subsection{Closure with both scalar marginals fixed}

Now let $\mu,\nu$ be scalar and compact, and denote their physical
couplings by $P(\mu,\nu)$. Preserving the first marginal requires
redistributing endpoints within each small cell instead of replacing
that cell by its barycentre.

\begin{theorem}[Closure with both scalar marginals fixed]
\label{cl:fixed_marginal}
For compact scalar probability measures $\mu,\nu$,
\begin{equation}\label{cl:closure_identity}
 \overline{P(\mu,\nu)}^{\,W_\infty}
 =\overline{P(\mu,\nu)}^{\,\mathrm{weak}}
 =\left\{\pi\in\Pi(\mu,\nu):
       \mathbb E_\pi[Z\mid X,J(Z)]=X\right\}.
\end{equation}
More precisely, for every law on the right and every $\varepsilon>0$,
there is a physical pair $(X',Z)$ on an extension of the same probability
space such that
\begin{equation}\label{cl:same_z}
 |X'-X|\leq\varepsilon\quad\text{almost surely},\qquad
 \mathcal L(X',J)=\mathcal L(X,J).
\end{equation}
In particular, both prescribed marginals are preserved.
\end{theorem}

The realization criterion uses $\mathcal I_\pi$, which can remember how
the two coordinates are tied together. Equation~\eqref{cl:closure_identity}
uses the invariant of $\nu$ and the original coordinate $X$.
The proof redistributes conditional two-point martingales within small
intervals of original positions. The endpoints can be singular or atomic;
their full distributions remain unchanged. The adjustable quantities are
the two barycentric weights. Once the replacement is physical, coupling
old and new samples through the same endpoint gives the uniform error
bound in one line.

Lemma~\ref{cl:domination} is the measure-theoretic step. It lets us
prove physical realization by arranging absolute continuity relative to
conditional product laws, whose remaining invariants can be identified.
The interval construction below is designed to meet that hypothesis.

\begin{proof}
\textit{Necessity and weak closedness.}

The necessary conditional identity and its weak closedness were proved
in Theorem~\ref{cl:one_marginal}. Fixing the first marginal imposes an
additional weakly closed constraint. It remains to construct physical
approximants that preserve it.

\smallskip
\textit{Preserving the endpoints while moving the barycentre.}

Let $\pi$ satisfy the right side of \eqref{cl:closure_identity}, and
disintegrate it given $(x,j)$. The conditional law $\kappa$ of $Z$ has
mean $x$. Keep its atom at $x$ on the diagonal. Write $\kappa^-$ and
$\kappa^+$ for its restrictions below and above $x$, and set
\[
 m=\int(x-l)\kappa^-(dl)=\int(r-x)\kappa^+(dr).
\]
If $m=0$, the conditional law is diagonal. If $m>0$, the measure
\begin{equation}\label{cl:binary_decomposition}
 \frac{r-l}{m}\,\kappa^-(dl)\kappa^+(dr)
\end{equation}
mixes the two-point martingales
\[
 K_{x,l,r}=\frac{r-x}{r-l}\delta_l+
            \frac{x-l}{r-l}\delta_r
\]
to recover $\kappa^-+\kappa^+$, including its mass. For example,
integrating the coefficient of $\delta_l$ gives
$\kappa^-(dl)\int(r-x)\kappa^+(dr)/m=\kappa^-(dl)$.
The formula is measurable in $(x,j)$, and both endpoints have label $j$
almost surely. This decomposition makes each conditional mean visible
as a balance between one left endpoint and one right endpoint. The next
step changes how those endpoints are paired with nearby values of $x$.

Cover $\{l<x<r\}$ by countably many products of rational bounded
intervals $L\times I\times R$ whose closures are strictly separated in
that order and with $\operatorname{diam}I\leq\varepsilon$. Taking the
first applicable product makes a Borel partition. Keep each entire
two-point martingale in one cell.

Fix a cell of positive mass, normalize its law, and condition on $j$.
Let $A_j$ be the law of $X$ in this cell. Let $B_j^-,B_j^+$ be the
normalized left and right parts of its \emph{weighted} lifted marginal,
and let $a_j,b_j$ be their means. Both parts have positive mass before
normalization. Replace the conditional kernel by
\begin{equation}\label{cl:cell_replacement}
 \kappa'_{x,j}=
 \frac{b_j-x}{b_j-a_j}B_j^-+
 \frac{x-a_j}{b_j-a_j}B_j^+,
 \qquad x\sim A_j.
\end{equation}
This is the decisive replacement. The endpoint \emph{laws} $B_j^-$ and
$B_j^+$ no longer depend on $x$ within the cell, while their weights do.
Separation makes both weights positive, and the conditional mean is $x$.
The original weighted endpoint law has mean $\int xA_j(dx)$. Its two
total masses are uniquely determined by that mean and $a_j,b_j$.
Averaging the new weights therefore reproduces the original masses and
the entire lifted marginal in this cell and label. The law of $(X,J)$
also remains fixed.

The cell's unnormalized $(J,Z)$ law is a submeasure of the original
$(J,Z)$ law. Hence $B_j^\pm\ll\nu_j$ almost everywhere, and the cell
label law is dominated by $\eta$. Its replacement is consequently
dominated by \eqref{cl:dominating_product} with $K_j=A_j$.
Lemma~\ref{cl:domination} realizes it physically. The diagonal part is
physical by the realization criterion. Countable compactly bounded mixtures
preserve that criterion: every invariant of the sum restricts to an
invariant of each summand, and the mean identities add.

Finally glue the old and new samples conditionally on the cell, the label
and the value of $Z$. Both original coordinates lie in the same
interval $I$, so $|X-X'|\leq\varepsilon$. Keep the diagonal unchanged.
This proves \eqref{cl:same_z} and the reverse inclusion in
\eqref{cl:closure_identity}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.0cm,y=.9cm,>=Latex]
 \fill[blue!12] (0,-.18) rectangle (1.4,.18);
 \fill[orange!18] (3.1,-.18) rectangle (4,.18);
 \fill[blue!12] (5.7,-.18) rectangle (7.1,.18);
 \draw[->] (-.2,0)--(7.5,0);
 \node[above] at (.7,.22) {$B_j^-$};
 \node[above] at (3.55,.22) {$A_j$};
 \node[above] at (6.4,.22) {$B_j^+$};
 \fill (.8,0) circle (2pt) node[below=5pt] {$a_j$};
 \fill (3.5,0) circle (2pt) node[below=5pt] {$x$};
 \fill (6.3,0) circle (2pt) node[below=5pt] {$b_j$};
 \draw[->,blue!70!black,bend left=25] (3.5,.12) to node[above,font=\small] {$\frac{b_j-x}{b_j-a_j}$} (.8,.12);
 \draw[->,blue!70!black,bend left=25] (3.5,.12) to node[above,font=\small] {$\frac{x-a_j}{b_j-a_j}$} (6.3,.12);
 \draw[<->] (3.1,-.9)--(4,-.9) node[midway,below,font=\small] {$|I|\leq\varepsilon$};
\end{tikzpicture}
\caption{The scalar replacement. The two endpoint distributions remain
fixed. Their barycentric weights vary with $x$ so that the conditional
mean remains $x$. Averaging the weights over the central cell preserves
the full lifted marginal.}
\label{cl:replacement_figure}
\end{figure}

\begin{remark}[Moving the force without changing the inventory]
In \eqref{cl:cell_replacement}, the two endpoint laws remain fixed and
only their relative weights change with $x$. Torque balance prescribes
those weights. The cat may redistribute its attention between the two
sides, but every endpoint is still accounted for at the end of the
experiment. This is a demanding interpretation of ``leave everything
where you found it.''
\end{remark}

\subsection{Feasibility and transport values}

\begin{corollary}[Feasibility at fixed scalar marginals]\label{cl:feasibility}
The class $P(\mu,\nu)$ is nonempty if and only if there are probability
measures $\mu_j$ such that
\[
 \mu=\int\mu_j\eta(dj),\qquad
 \mu_j\preceq_{\mathrm{cx}}\nu_j\quad\eta\text{-almost everywhere}.
\]
\end{corollary}
\begin{proof}
Necessity follows by conditioning a physical pair on $J$ and applying
Jensen. Conversely, Proposition~\ref{tr:strassen} gives a martingale
coupling of $\mu_j,\nu_j$ on each fibre. A measurable choice exists on a common
compact interval: the set of martingale laws is compact metrizable, the
marginal map is continuous, and one can select a point in each nonempty
compact fibre by descending a fixed finitely branching family of compact
covers with diameters tending to zero. The first child meeting a fibre
is a Borel choice because images of compact sets are compact. Integrate
these couplings and apply Theorem~\ref{cl:fixed_marginal} for any
$\varepsilon>0$.
\end{proof}

\begin{corollary}[Absolutely continuous lifted marginals]
\label{cl:ac_dense}
If the compact scalar law $\nu$ is absolutely continuous, then
\[
 \overline{P(\mu,\nu)}^{W_\infty}=\Pi_M(\mu,\nu).
\]
More generally this holds whenever $\mathcal I_\nu$ is trivial.
For every bounded Borel cost $c(x,z)$ uniformly continuous in $x$
uniformly over $z$, the infimum and supremum over physical couplings
equal those over all martingale couplings. The approximation error is at
most the modulus of continuity in $x$ at $\varepsilon$.
\end{corollary}
\begin{proof}
For a density $p$, integrate the overlap identity over $h$ and change
variables $w=z+h$. The weight $\min\{p(z),p(w)\}$ is positive on the
product of the positive-density sets. Every invariant function is
therefore constant. Apply \eqref{cl:closure_identity} and the coupling
\eqref{cl:same_z} to the cost.
\end{proof}

Density results depend on the imposed subclass. Nutz, Wang and Zhang
\cite{NWZ} prove density for backward Monge martingale transports. Here
the restriction comes from force equilibrium and the joint translation
invariant. The fixed-$Z$ approximation above records the additional
control furnished by the scalar construction.

\subsection{Smooth vector marginals with an empty physical class}

The order structure of the line is essential to the replacement
\eqref{cl:cell_replacement}. In higher dimensions, equality in a convex
constraint can confine every martingale coupling to a family of thin
sets whose directions vary continuously.

\begin{theorem}[A smooth vector obstruction invisible to scalar projections]
\label{cl:vector_obstruction}
Let $k\geq2$. Let $U$ be uniform on the unit sphere in $\mathbb R^k$,
let $R$ have a smooth probability density compactly supported in $(1,2)$,
and let $B$ be a fair sign, all independent. Fix $0<a<1/2$ and define
\[
 X=RU,\qquad Z=(R+aB)U.
\]
Their vector marginals are smooth and compactly supported, and $(X,Z)$
is a martingale coupling. No physical vector coupling has these two
marginals, even when arbitrary finite auxiliary physical dimension is
allowed. Nevertheless, every nonzero scalar projection of the displayed
coupling has a physical realization.
\end{theorem}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \node[font=\bfseries,text=inkblue,align=center] at (3.15,6.5) {Vector law\\confined to positive rays};
 \node[font=\bfseries,text=inkblue,align=center] at (10.25,6.5) {Scalar projection\\has a joint density};
 \begin{scope}[shift={(3.15,3.25)}]
  \fill[inkblue!7,even odd rule] (0,0) circle[radius=2.0] (0,0) circle[radius=1.0];
  \foreach \th in {0,25,60,90,120,150,180,210,240,270,300,330}{
   \draw[inkblue!22] (0,0)--(\th:2.5);
  }
  \draw[inkblue,thick,->] (0,0)--(38:2.6);
  \fill[warmorange] (38:1.15) circle[radius=2.2pt];
  \fill[inkblue] (38:1.5) circle[radius=2.2pt];
  \fill[warmorange] (38:1.85) circle[radius=2.2pt];
  \node[anchor=north west,font=\small,text=warmorange] at (38:1.1) {$(R-a)U$};
  \node[anchor=south east,font=\small,text=inkblue] at (38:1.5) {$RU$};
  \node[anchor=south west,font=\small,text=warmorange] at (38:1.95) {$(R+a)U$};
  \draw[->,warmorange,thick] (38:1.85)--++(.75,0) node[right,font=\small] {$+h$};
  \fill[warmorange] ({1.85*cos(38)+.75},{1.85*sin(38)}) circle[radius=1.7pt];
  \node[below,font=\small] at (0,-2.55) {$\mathbb E\|Z\|=\mathbb E\|X\|$};
 \end{scope}
 \begin{scope}[shift={(10.25,3.25)}]
  \draw[->,quietgray] (-2.4,0)--(2.5,0) node[right] {$x$};
  \draw[->,quietgray] (0,-2.55)--(0,2.65) node[above] {$z$};
  \draw[dashed,quietgray] (-2.2,-2.2)--(2.2,2.2);
  \filldraw[fill=warmorange!22,draw=warmorange] (0,0)--(1,1.35)--(2,2.35)--cycle;
  \filldraw[fill=warmorange!22,draw=warmorange] (0,0)--(-1,-1.35)--(-2,-2.35)--cycle;
  \filldraw[fill=inkblue!18,draw=inkblue] (0,0)--(1,.65)--(2,1.65)--cycle;
  \filldraw[fill=inkblue!18,draw=inkblue] (0,0)--(-1,-.65)--(-2,-1.65)--cycle;
  \node[anchor=west,font=\small,text=warmorange] at (.15,2.35) {$B=+1$};
  \node[anchor=east,font=\small,text=inkblue] at (-.2,-2.35) {$B=-1$};
  \node[below,font=\small] at (0,-2.55) {$\left|\det\frac{\partial(x,z)}{\partial(r,v)}\right|=a|v|$};
 \end{scope}
\end{tikzpicture}
\caption{A vector obstruction that every scalar projection misses.
At left, equality of expected norms forces $Z$ onto the positive ray
through $X$ for every martingale coupling of the marginals. A fixed translation $h$
can stay on that ray only if $h$ is parallel to it, an event of
probability zero. At right, a scalar projection has coordinates
$(x,z)=(rv,(r\pm a)v)$. The colored regions show the ranges for
$1\leq r\leq2$, $|v|\leq1$, with $a=0.35$; their nonzero Jacobian
away from $v=0$ gives a joint density and hence a physical scalar law.}
\label{cl:vector_figure}
\end{figure}

\begin{proof}
The radii stay positive and bounded away from zero. The radial densities
give smooth vector densities, and independence of $B$ gives
$\mathbb E[Z\mid X]=X$.

Consider any martingale coupling $(X',Z')$ of the same marginals. Since
$\mathbb E\|Z'\|=\mathbb E\|X'\|$, the nonnegative variable
\[
 \|Z'\|-\left\langle\frac{X'}{\|X'\|},Z'\right\rangle
\]
has expectation zero. It vanishes almost surely, so $Z'$ lies on the
positive ray through $X'$. The expected norms depend only on the marginals, so every candidate
martingale coupling obeys this ray constraint.
For a fixed nonzero $h$, both $Z'$ and
$Z'+h$ can lie on that ray only when $X'$ is parallel to $h$.
The direction of $X'$ is diffuse, so this event has probability zero.
Every nonzero joint translation overlap therefore vanishes. The realization
criterion forces $X'=Z'$, contradicting
\[
 \mathbb E\|Z'\|^2-\mathbb E\|X'\|^2=a^2>0.
\]

For a nonzero projection vector $e$, the variable $V=\langle e,U\rangle$
has a density and is independent of $R$. On either sign branch the map
\[
 (r,v)\longmapsto(rv,(r\pm a)v)
\]
has absolute Jacobian $a|v|$ and is invertible off $v=0$. The projected
pair has a joint density. It is a martingale by the tower property, and
its conditional lifted laws are absolutely continuous.
Lemma~\ref{bd:conditional_density} realizes it.
\end{proof}

The common ray constraint is an instance of the convex component
decompositions in multidimensional martingale transport
\cite{DeMarchTouzi}; the additional obstruction here is the vanishing
of joint translation overlaps on the diffuse family of rays.

\section{Averaging within countable orbits}\label{bd:v:part-d.-countable-group-actions-and-exact-reversible-averaging}

The simplex decomposition has a consequence beyond the geometry of
stacks. Suppose a state $y$ may move only within its orbit under a
countable group. Given finitely many observables $F_1,\ldots,F_k$, we
can choose a random allowed move so that their expected output values are
their invariant conditional means. The transition
preserves the original probability law, is reversible, and retains
precisely the invariant functions as its fixed functions.

For a Markov kernel $P$, the expected output observable is
\[
 (PF)(y)=\int F(y')\,P(y,dy').
\]
The equality $PF=\mathbb E[F\mid\mathcal I]$ concerns this conditional
expectation at almost every input state. The output state itself remains
random. The construction chooses transition probabilities that preserve
the measure even when the individual group elements change it.

The proof uses the same centred simplices as the boundary
classification. Express the measure as a mixture of finite laws with
the required mean, then take two independent samples from each finite
law. Their symmetric joint distribution defines a reversible kernel.
We will also ensure that every available orbit edge is represented, so
that no extra fixed functions remain.

\subsection{Finite barycentric decomposition within orbits}\label{bd:v:d.1.-finite-barycentric-decomposition-within-orbits}

Let a countable group \(\Gamma\) act by Borel automorphisms on a
standard Borel space \(Y\). Write \(gy\) for the action. Let
\(\mathcal I_\Gamma\) be the completion under a finite measure \(\mu\)
of the sigma-algebra of globally invariant Borel sets. Let
\(F:Y\to\mathbb R^k\) be Borel and \(\mu\)-integrable.

The orbit $\Gamma y=\{gy:g\in\Gamma\}$ is countable. A globally
invariant function is constant on each orbit; the completed
sigma-algebra $\mathcal I_\Gamma$ allows the usual changes on null
sets. All mean conditions below are conditional on this invariant
information, so the action may have many invariant components.

\begin{theorem}[Decomposition into centred finite orbit kernels]\label{bd:v:theorem-1-1}\label{bd:orbit_decomposition}
The condition \begin{equation}
\mathbb E_\mu[F\mid\mathcal I_\Gamma]=0
\label{bd:v:eq:D.1}
\end{equation} is equivalent to a countable decomposition into finite
orbit-supported probability kernels of zero \(F\)-mean. Precisely, there
are finite positive base measures \(\lambda_n\) and fixed tuples \[
g_{n,0}=e,g_{n,1},\ldots,g_{n,m_n}\in\Gamma,
\qquad m_n\le k,
\] such that \begin{equation}
\mu=\sum_n\int\kappa_{n,y}\,\lambda_n(dy),
\qquad
\kappa_{n,y}=\sum_{i=0}^{m_n}p_{n,i}(y)\delta_{g_{n,i}y},
\label{bd:v:eq:D.2}
\end{equation} and \begin{equation}
p_{n,i}>0,\qquad \sum_i p_{n,i}=1,
\qquad \sum_i p_{n,i}(y)F(g_{n,i}y)=0.
\label{bd:v:eq:D.3}
\end{equation} The vectors \(F(g_{n,i}y)\) can be taken affinely independent. The
part of \(\mu\) on \(\{F=0\}\) uses the singleton kernel \(\delta_y\).
\end{theorem}

\paragraph{Proof.}

Choose an envelope \(\bar\mu=\sum_gw_g g_\#\mu\) with all \(w_g>0\) and
total weight one. It is quasi-invariant under the action. Let
\(f=d\mu/d\bar\mu\) and define \[
S_y=\{F(gy):g\in\Gamma,\ f(gy)>0\},
\qquad C_y=\overline{\operatorname{conv}}S_y.
\] These sets are nonempty on an invariant set of full
\(\bar\mu\)-measure. The equality \(C_{hy}=C_y\) follows by reindexing
\(g\mapsto gh\).

Apply the measurable separator of
Section~\ref{bd:v:a.3.-invariant-balance-puts-zero-in-the-relative-interior}
with $F(y)$ in place of $z-x$. Invariant mean balance makes its
nonnegative pairing with $F$ vanish. Quasi-invariance and countability
propagate this to every accessible orbit point, proving \begin{equation}
0\in\operatorname{ri}C_y
\quad\bar\mu\text{-almost everywhere}.
\label{bd:v:eq:D.4}
\end{equation}

In finite dimensions,
\(\operatorname{ri}\overline{\operatorname{conv}}S\subseteq\operatorname{conv}S\).
Carathéodory therefore gives a centred simplex among the accessible
values. Reanchoring from \(y\) to \(g_0y\) replaces a tuple
\((g_0,\ldots,g_m)\) by \((e,g_1g_0^{-1},\ldots,g_mg_0^{-1})\). This is
valid for nonabelian groups, and no freeness assumption is used.

For a fixed tuple \(\gamma=(e,g_1,\ldots,g_m)\), let \(D_\gamma\) be the
Borel set where the observable values are affinely independent and zero
belongs to their relative interior. Its unique positive barycentric
probabilities \(p_i(y)\) are Borel, by finite-dimensional linear
algebra. Put \begin{equation}
\rho_\gamma^\mu
=\left(\bigwedge_{i=0}^m(g_i^{-1})_\#\mu\right)\bigg|_{D_\gamma},
\qquad
\eta_\gamma^\mu
=\frac1{m+1}\sum_i(g_i)_\#(p_i\rho_\gamma^\mu).
\label{bd:v:eq:D.5}
\end{equation} Then \(\eta_\gamma^\mu\le\mu\), its mass is
\(\rho_\gamma^\mu(Y)/(m+1)\), and it has zero \(F\)-mean on every
invariant set. The common translated submeasure has positive density
wherever all points of the tuple are accessible. Countability and
reanchoring thus ensure a positive component whenever the residual
outside \(\{F=0\}\) is nonzero.

Subtract $\mu|_{\{F=0\}}$ and apply the half-supremum exhaustion from
Section~\ref{bd:v:a.5.-exhaustion}. Its hypotheses hold: the residual
remains invariant-balanced, every nonzero residual has a positive
component, and the barycentric functions and domains are independent of
the residual. Monotonicity of common submeasures therefore exhausts
$\mu$.

Conversely, an invariant bounded test function is constant on every
orbit-supported kernel. Its product with \(F\) therefore integrates to
zero in \eqref{bd:v:eq:D.2}, proving \eqref{bd:v:eq:D.1}.

\subsection{Reversible averaging of a finite family}\label{bd:v:d.3.-exact-reversible-averaging}

A kernel is stationary when its joint measure
$Q(dy,dy')=\mu(dy)P(y,dy')$ has both marginals equal to $\mu$.
Reversibility means that $Q$ is symmetric. Positive semidefiniteness is
the operator condition $\langle h,Ph\rangle\ge0$ for every $h\in L^2$.
For a reversible Markov contraction, it places the spectrum in $[0,1]$,
which will make powers of $P$ converge to the projection onto its fixed
space.

\begin{theorem}[Reversible averaging of finitely many observables]\label{bd:v:theorem-2-1}\label{bd:orbit_averaging}
Let \(\mu\) be a probability on a standard Borel \(\Gamma\)-space, where
\(\Gamma\) is countable. For every integrable \(F:Y\to\mathbb R^k\),
there is a \(\mu\)-stationary reversible Markov kernel \(P\) such that:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(P(y,\Gamma y)=1\) for \(\mu\)-almost every \(y\).
\item
  \(PF=\mathbb E_\mu[F\mid\mathcal I_\Gamma]\) almost everywhere.
\item
  The operator \(P\) on \(L^2(\mu)\) is positive semidefinite and has \begin{equation}
  \operatorname{Fix}(P)=L^2(\mathcal I_\Gamma).
  \label{bd:v:eq:D.7}
  \end{equation}
\item
  Its reversible measure has a representation \begin{equation}
  Q(dy,dy')=\int\kappa_\theta(dy)\kappa_\theta(dy')\,\lambda(d\theta),
  \label{bd:v:eq:D.8}
  \end{equation} in which every \(\kappa_\theta\) is supported on one orbit and has
  at most \(k+2\) atoms.
\item
  For any strictly positive summable weights \((w_g)\), the measure
  \(Q\) is equivalent to \begin{equation}
  R=\sum_{g\in\Gamma}w_g
  (y\mapsto(y,gy))_\#\bigl(\mu\wedge(g^{-1})_\#\mu\bigr).
  \label{bd:v:eq:D.8a}
  \end{equation} Thus every available orbit transition is charged in measure class.
\end{enumerate}

Consequently, \begin{equation}
P^nh\longrightarrow\mathbb E[h\mid\mathcal I_\Gamma]
\quad\text{in }L^2(\mu)
\label{bd:v:eq:D.9}
\end{equation} for every \(h\in L^2(\mu)\), while the specified observable vector is
averaged after one application.
\end{theorem}

\subsubsection{Centring the observables}\label{bd:v:centring-the-observables}

Choose a globally invariant Borel version \[
m(y)=\mathbb E[F\mid\mathcal I_\Gamma](y),
\qquad F_0=F-m.
\] Such a version exists because an \(\mathcal I_\Gamma\)-measurable
function is, modulo completion, a limit of simple functions of globally
invariant Borel sets. Set the version to zero on the invariant set where
its finite limit is undefined.

Theorem~\ref{bd:orbit_decomposition} applied to \(F_0\) already gives a reversible kernel
satisfying orbit support, one-step averaging, and positivity: if
\(\mu=\int\kappa_\theta\,d\lambda\) is its centred decomposition, form
\eqref{bd:v:eq:D.8}. Both marginals of \(Q\) are \(\mu\), and disintegration in its
first coordinate defines \(P\). Symmetry gives reversibility, while \begin{equation}
\langle h,Ph\rangle
=\int\left|\int h\,d\kappa_\theta\right|^2d\lambda\ge0.
\label{bd:v:eq:D.10}
\end{equation} Also \(PF_0=0\), because each \(\kappa_\theta\) has zero
\(F_0\)-mean. Since \(m\) is invariant and the kernel stays in an orbit,
\(Pm=m\), giving \(PF=m\).

To obtain the required fixed space, enrich the decomposition so that its
reversible measure charges every local overlap edge.
Figure~\ref{bd:fig:averaging_edges} shows why this extra step is needed:
a kernel can average the chosen observable while keeping two classes of
states permanently separate.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \node[font=\bfseries,align=center] at (2.65,3.55)
   {The mean is already zero};
 \node[font=\bfseries,align=center] at (9.45,3.55)
   {Every orbit edge is charged};
 \begin{scope}[shift={(.65,1.85)}]
  \draw[<->,blue!65!black,thick]
    (0,.15) .. controls (.8,1.25) and (3.2,1.25) .. (4,.15);
  \draw[->,blue!65!black,thick]
    (1.85,.15) .. controls (1.2,1.0) and (2.8,1.0) .. (2.15,.15);
  \foreach \x/\lab in {0/-1,2/0,4/1}{
   \filldraw[fill=white,draw=blue!65!black,thick]
     (\x,0) circle (.23);
   \node at (\x,0) {$\lab$};
  }
  \node[below,align=center] at (2,-.42) {two invariant classes};
 \end{scope}
 \begin{scope}[shift={(7.45,1.85)}]
  \draw[<->,blue!65!black,thick]
    (0,.15) .. controls (.8,1.25) and (3.2,1.25) .. (4,.15);
  \draw[<->,orange!80!black,very thick] (.24,0)--(1.76,0);
  \draw[<->,orange!80!black,very thick] (2.24,0)--(3.76,0);
  \foreach \x/\lab in {0/-1,2/0,4/1}{
   \filldraw[fill=white,draw=blue!65!black,thick]
     (\x,0) circle (.23);
   \node at (\x,0) {$\lab$};
  }
  \node[below,align=center] at (2,-.42) {one invariant class};
 \end{scope}
 \node[align=center] at (2.65,-.05)
   {$P_0=\begin{pmatrix}\frac12&0&\frac12\\
                0&1&0\\\frac12&0&\frac12\end{pmatrix}$};
 \node[align=center] at (9.45,-.05)
   {$P_\varepsilon=(1-\varepsilon)P_0
        +\dfrac{\varepsilon}{3}\mathbf1\mathbf1^T$\\[5pt]
    $0<\varepsilon<1$};
 \draw[gray!35] (0,-1.28)--(12.1,-1.28);
 \node[align=center] at (6.05,-1.85)
   {$F=(-1,0,1)^T,\qquad P_0F=P_\varepsilon F=0$\\[5pt]
    $\operatorname{Fix}(P_0)=\{h:h(-1)=h(1)\},\qquad
     \operatorname{Fix}(P_\varepsilon)=\mathbb R\mathbf1$};
\end{tikzpicture}
\caption{A finite example of the edge-reservation step. The three states
form one orbit and have the uniform stationary law. Both kernels are
reversible and positive semidefinite, and both average the coordinate
observable in one step. The left kernel leaves the middle state fixed.
Adding a positive amount of uniform resampling gives every matrix entry
positive, so only constants remain fixed. The added resampling law is
centred and has three atoms, the bound $k+2$ for one observable. The
drawing shows off-diagonal edges and the middle self-loop; the matrices
specify all transition probabilities.}
\label{bd:fig:averaging_edges}
\end{figure}

\begin{remark}[An untouched middle state]
For the left-hand kernel in the figure, the expected position is zero
from every starting point, while the middle state stays fixed forever.
A cat assessed only on that average could pass without going near the
middle block. Charging all available orbit edges removes this extra
invariant.
\end{remark}

\subsubsection{Including any prescribed accessible pair}\label{bd:v:including-any-prescribed-accessible-pair}

To determine the fixed space, we must charge every available orbit
edge. We can include its two endpoints in a centred law by adding at
most $k$ points, which explains the bound $k+2$.

Work with the accessible orbit values of \(F_0\) under the
quasi-invariant envelope. Almost everywhere, their closed convex hull
contains zero in its relative interior. It follows that \begin{equation}
\operatorname{cone}S_y=\operatorname{lin}C_y.
\label{bd:v:eq:D.11}
\end{equation} Indeed, \(\operatorname{conv}S_y\) contains a relative neighbourhood
of zero in this linear span, so its positive cone is the whole span.

Fix \(g\in\Gamma\) and an accessible pair \(y,gy\). Set \[
v_1=F_0(y),\qquad v_2=F_0(gy).
\] If \(v_1+v_2=0\), the equally weighted pair is centred. Otherwise,
\eqref{bd:v:eq:D.11} and conic Carathéodory give accessible points
\(h_1y,\ldots,h_ry\), with \(r\le k\), whose observable vectors are
linearly independent, and strictly positive coefficients \(b_i\) such
that \begin{equation}
-v_1-v_2=\sum_{i=1}^r b_iF_0(h_i y).
\label{bd:v:eq:D.12}
\end{equation} Assign the unnormalized weights \(1,1,b_1,\ldots,b_r\), then divide
by \(2+\sum_i b_i\). This gives a centred probability supported on at
most \(k+2\) points and assigns positive weight to both prescribed
points.

For a fixed tuple \((e,g,h_1,\ldots,h_r)\), the domain of \eqref{bd:v:eq:D.12}, with
linear independence and positive coefficients, is Borel. The
coefficients are unique Borel linear solves. There are only countably
many such tuples. Repeated points can be combined, or retained as
repeated entries without changing the construction.

For each tuple \(\gamma\), form its common translated submeasure,
restrict it to that Borel domain, and use the centred probabilities just
defined. Dividing the resulting measure by the tuple length \(q\le k+2\)
gives a centred component \(\eta_\gamma\le\mu\).

For each \(g\), these tuple domains cover, modulo \(\bar\mu\)-null sets,
the carrier where both \(y\) and \(gy\) are accessible. On each such
domain the common translated submeasure has positive density. Thus those
common measures together cover the measure class of \begin{equation}
\rho_g=\mu\wedge(g^{-1})_\#\mu.
\label{bd:v:eq:D.13}
\end{equation}

\subsubsection{Reserving all overlap edges}\label{bd:v:reserving-all-overlap-edges}

Enumerate all tuple components as \(\eta_1,\eta_2,\ldots\), and choose
\(\varepsilon_j>0\) with \(\sum_j\varepsilon_j\le1/2\). Since every
\(\eta_j\le\mu\), \[
\sigma=\sum_j\varepsilon_j\eta_j\le\frac12\mu.
\] Every component is invariant-balanced for \(F_0\), so \(\mu-\sigma\)
is invariant-balanced as well. Apply Theorem~\ref{bd:orbit_decomposition} to the residual and
combine its simplex decomposition with the reserved components. This
represents all of \(\mu\) by centred orbit kernels with at most \(k+2\)
atoms.

In \eqref{bd:v:eq:D.8}, each reserved component contributes to the ordered pair
\((y,gy)\) the product of the two strictly positive distinguished
barycentric weights times its base measure. Equation \eqref{bd:v:eq:D.13} therefore
implies \begin{equation}
(y\mapsto(y,gy))_\#\rho_g\ll Q
\quad\text{for every }g\in\Gamma.
\label{bd:v:eq:D.14}
\end{equation}

\subsubsection{Fixed space and convergence}\label{bd:v:fixed-space-and-convergence}

Reversibility expresses the energy of an observable as the mean squared
difference of its values across an edge. A fixed function has zero such
energy, hence agrees at the endpoints of every charged edge. Because the
construction has charged the full available edge measure class, these
are precisely the orbit-invariant functions.

For \(h\in L^2(\mu)\), \begin{equation}
\langle h,(I-P)h\rangle
=\frac12\int|h(y)-h(y')|^2\,Q(dy,dy').
\label{bd:v:eq:D.15}
\end{equation} If \(Ph=h\), equations \eqref{bd:v:eq:D.14}-\eqref{bd:v:eq:D.15} imply the local overlap
condition \eqref{bd:v:eq:D.6} for every group element. Section~\ref{bd:v:d.2.-local-overlaps-and-globally-invariant-functions} then gives
\(h\in L^2(\mathcal I_\Gamma)\). The reverse inclusion follows from
orbit support. This proves \eqref{bd:v:eq:D.7}.

The positive self-adjoint Markov contraction has spectrum in \([0,1]\).
The spectral theorem gives strong convergence of its powers to the
orthogonal projection onto its fixed space, proving \eqref{bd:v:eq:D.9}.

No ergodicity or freeness assumption is needed. The action may have
arbitrary invariant components, and the same kernel averages the
specified finite vector to its conditional mean on those components.

\subsubsection{Equivalence to all available orbit edges}\label{bd:v:equivalence-to-all-available-orbit-edges}

Equation \eqref{bd:v:eq:D.14} gives \(R\ll Q\). Conversely, partition the orbit
relation into Borel pieces by assigning each pair \((y,y')\) to the
first group element \(g\) for which \(y'=gy\). Restrict \(Q\) to one
such piece and project it to the first coordinate, obtaining a measure
\(\xi_g\). Both marginals of \(Q\) equal \(\mu\), so \[
\xi_g\le\mu,\qquad g_\#\xi_g\le\mu.
\] Hence \(\xi_g\le\mu\wedge(g^{-1})_\#\mu=\rho_g\). The corresponding
piece of \(Q\) is dominated by the \(g\)-graph measure occurring in
\(R\), up to its positive weight. Countable summation proves \(Q\ll R\).
This proves conclusion 5.

\subsubsection{Sharp size of the finite kernels}\label{bd:v:sharp-size-of-the-finite-kernels}

The bound \(k+2\) is sharp for the centred finite kernels in the
mixture-of-products representation when \(Q\) charges all available
orbit edges. This is a bound on those kernels, and places no finite
bound on the number of possible outgoing transitions of \(P\).

For the example, take a transitive action on a set of \(k+2\) points.
Assign the observable values \[
v_0=e_1,\qquad v_1=2e_1,\qquad
v_{j+1}=-e_1+w_j\quad(1\le j\le k),
\] where \(w_1,\ldots,w_k\) are affinely independent in \(e_1^\perp\),
sum to zero, and span that \((k-1)\)-dimensional space. For \(k=1\), use
\(w_1=0\). Give the first two points mass \(1/5\) each and every
remaining point mass \(3/(5k)\). The mean of \(F\) is zero.

All points have positive mass, so conclusion 5 requires
\(Q(v_0,v_1)>0\). In any representation of \(Q\) as a mixture
\(\int\kappa\otimes\kappa\) with \(\int F\,d\kappa=0\), a positive set
of component kernels must give positive weight to both \(v_0\) and
\(v_1\).

For such a kernel, the transverse coordinates of the zero-mean equation
force all \(k\) remaining weights to be equal. The \(e_1\) coordinate
then gives \[
\kappa(v_0)+2\kappa(v_1)
=k\kappa(v_{j+1})>0.
\] Every remaining weight is therefore positive. That component has all
\(k+2\) atoms, proving sharpness in the stated sense.

\subsection{Randomizing a finite partition within its orbit}\label{bd:v:d.4.-exact-randomization-of-a-finite-partition-within-the-same-orbit}

Let \(A_1,\ldots,A_r\) be a finite Borel partition of \(Y\). Apply
Theorem~\ref{bd:orbit_averaging} to the \(r-1\) indicators \[
F=(\mathbf1_{A_1},\ldots,\mathbf1_{A_{r-1}}).
\] The remaining indicator follows from preservation of constants. The
kernel satisfies \begin{equation}
P(y,A_i)=\mathbb E[\mathbf1_{A_i}\mid\mathcal I_\Gamma](y)
\quad\text{for every }i,
\label{bd:v:eq:D.16}
\end{equation} while preserving \(\mu\), remaining within the same orbit, being
reversible and positive, and having the invariant fixed space.

If \(Y\sim\mu\) and \(Y'\mid Y\sim P(Y,\cdot)\), the partition label of
\(Y'\) is conditionally independent of the full input \(Y\) given
\(\mathcal I_\Gamma\), with the correct conditional label frequencies.
For an ergodic action, this label is independent of \(Y\) without
conditioning. The finite kernels in the product representation require
at most \(r+1\) atoms.

\subsection{Why the finite list of observables matters}\label{bd:v:d.5.-why-the-finite-list-of-observables-matters}

One kernel averaging a countable determining family would have to
resample the whole invariant conditional law. A countable orbit cannot
carry that transition when the conditional law is diffuse.

Consider an irrational rotation acting on the circle with Lebesgue
measure. Its invariant sigma-algebra is trivial, and every orbit is
countable and has measure zero. If an orbit-supported Markov kernel
satisfied \[
Ph=\int h\,d\mu
\] for every indicator in a countable generating algebra of arcs, then
after removing the union of countably many null exceptions, the measures
\(P(y,\cdot)\) and \(\mu\) would agree on that algebra. Uniqueness of
probability extension would force \(P(y,\cdot)=\mu\), contradicting
\(P(y,\Gamma y)=1\).

Thus the theorem permits arbitrary finite collections, with the kernel
depending on that collection. Iteration of the constructed kernel still
converges to invariant conditional expectation for every \(L^2\)
observable.

\subsection{Application to the vector boundary invariant}\label{bd:v:d.6.-application-to-the-vector-boundary-invariant}

For a compact vector law \(\nu\) on \(\mathbb R^k\), choose the
countable translation group that represents its full overlap invariant
sigma-algebra. Section~\ref{bd:v:d.2.-local-overlaps-and-globally-invariant-functions} identifies that sigma-algebra with
\(\mathcal I_\Gamma\). Theorem~\ref{bd:orbit_averaging} gives a reversible positive Markov
operator with \begin{equation}
P(z\mapsto z)=m_\nu,
\qquad m_\nu=\mathbb E_\nu[Z\mid\mathcal I_\nu],
\qquad\operatorname{Fix}(P)=L^2(\mathcal I_\nu).
\label{bd:v:eq:D.17}
\end{equation} One application of $P$ to the coordinate vector gives the
canonical conditional mean. The same operator
converges to invariant conditional expectation on all of \(L^2(\nu)\)
under iteration.

Its transitions are countably supported along translation orbits, and
its reversible measure is a mixture of product measures on
configurations of at most \(k+2\) points. These conclusions follow from
the hypotheses of the vector decomposition, independently of
physical realization.

\section{What an observation changes}\label{bd:d:part-b.-domination-regularity-and-observation}

Observing $Y=y$ replaces a prior boundary law $\nu$ by its posterior
$\nu_y$. We compare the prior's largest physical contraction with the
average of the posterior optima. Dominated posteriors share the prior's
invariant sigma-algebra, so better prediction reduces the variance
available for contraction. Singular posteriors can change that invariant.
For a sphere, observing an unoriented direction leaves an antipodal pair
and makes the entire variance contractible.

All measures below are Borel probabilities on a fixed nonempty compact set
\(K\subset\mathbb R^k\), unless otherwise stated. Put
\(C=\operatorname{conv}K\) and
\(D=\operatorname{diam}K=\operatorname{diam}C\). Write \begin{equation}
m_\nu=\mathbb E_\nu[Z\mid\mathcal I_\nu],\qquad
M_\nu=\mathbb E_\nu[(Z-m_\nu)(Z-m_\nu)^T],\qquad
\mathcal V(\nu)=\operatorname{tr}M_\nu.
\label{bd:d:eq:B.1}
\end{equation} Here \(\mathcal I_\nu\) is the completed sigma-algebra of all local
translation-overlap invariants. The scalar variance of a vector means
\(\operatorname{Var}(Z)=\mathbb E\|Z-\mathbb EZ\|^2\). Total variation
is normalized as \[
\operatorname{TV}(\mu,\nu)=\sup_A|\mu(A)-\nu(A)|=\tfrac12\|\mu-\nu\|_{\mathrm{var}}.
\]

\subsection{A common regression problem for a dominated family}\label{bd:d:a-common-regression-problem-for-a-dominated-family}

Fix a finite measure \(\lambda\) and set
\(\mathcal J=\mathcal I_\lambda\). For every \(\nu\ll\lambda\) supported
on \(K\), \begin{equation}
m_\nu=\mathbb E_\nu[Z\mid\mathcal J]\quad\nu\text{-a.e.},
\label{bd:d:eq:B.3}
\end{equation} and \begin{equation}
{\mathcal V(\nu)=\inf_{f\in\mathscr F_\lambda}\int\|z-f(z)\|^2\,d\nu(z),}
\qquad
\mathscr F_\lambda=\{f:\mathbb R^k\to C:\ f\text{ is }\mathcal J\text{-measurable}\}.
\label{bd:d:eq:B.4}
\end{equation} The class \(\mathscr F_\lambda\) is independent of \(\nu\).
Conditional means lie in \(C\), and Euclidean projection onto \(C\)
cannot increase squared error, so restricting to this bounded class
loses nothing. The same statement holds for the scalar observable
\(u\cdot Z\) and its conditional squared error, for every fixed
\(u\in\mathbb R^k\).

Thus $\mathcal V$ is the quadratic Bayes risk after revealing
$\mathcal J$. Separability represents $\mathcal J$ by a countably
generated Borel sigma-algebra modulo $\lambda$; absolute continuity
preserves this representation for every model member.

\subsection{Mixture covariance and concavity}\label{bd:d:b.2.-exact-mixture-covariance-and-concavity}

A finite or countable mixture dominates its components. Revealing the
component label changes the conditional mean within the common invariant,
and conditional variance measures the resulting change in contraction.

Let \((\nu_i)_{i\ge1}\) be a finite or countable family on \(K\), let
\(w_i>0\) sum to one, and put \(\lambda=\sum_iw_i\nu_i\). On a joint
space take \(B\) with probabilities \(w_i\) and \(Z\mid B=i\sim\nu_i\).
Set \(\mathcal J=\mathcal I_\lambda\) and \[
p_i(Z)=\mathbb P(B=i\mid\mathcal J),\qquad
m_i(Z)=\mathbb E[Z\mid\mathcal J,B=i].
\] Theorem~\ref{bd:restriction} identifies \(m_i\) with the intrinsic mean \(m_{\nu_i}\) on
\(\nu_i\). Versions may be chosen in \(C\) wherever their corresponding
conditional weight vanishes. Write \(m=\sum_i p_i m_i=m_\lambda\).
Conditional variance decomposition gives \begin{equation}
{
M_\lambda=\sum_iw_iM_{\nu_i}
+\mathbb E_\lambda\!\left[\sum_i p_i(m_i-m)(m_i-m)^T\right].
}
\label{bd:d:eq:B.5}
\end{equation} All sums converge because \(K\) is bounded. In particular, \begin{equation}
M_{(1-t)\mu+t\nu}\succeq(1-t)M_\mu+tM_\nu,
\qquad
\mathcal V((1-t)\mu+t\nu)\ge(1-t)\mathcal V(\mu)+t\mathcal V(\nu).
\label{bd:d:eq:B.6}
\end{equation} For two components the excess in \eqref{bd:d:eq:B.5} is \begin{equation}
\mathbb E_\lambda\!\left[p_0p_1(m_0-m_1)(m_0-m_1)^T\right].
\label{bd:d:eq:B.7}
\end{equation} Equality in the scalar concavity inequality holds precisely when the
two component conditional means agree wherever both conditional
component probabilities are positive. 

This is a finite and countable mixture theorem. It does not extend to
arbitrary continuous mixtures. Section~\ref{bd:d:b.6.-arbitrary-observations-attain-the-entire-variance-interval} gives an example in which
every law in a continuous mixture has value \(R^2\), while the mixture
itself has value zero.

\subsection{Sharp total variation regularity and analytic mixture curves}\label{bd:d:b.3.-sharp-total-variation-regularity-and-analytic-mixture-curves}

\begin{theorem}[Sharp total variation continuity]\label{bd:d:theorem-2-total-variation-bound}\label{bd:tv}

For all \(\mu,\nu\) supported on \(K\), \begin{equation}
{|\mathcal V(\mu)-\mathcal V(\nu)|\le D^2\operatorname{TV}(\mu,\nu).}
\label{bd:d:eq:B.8}
\end{equation} The constant \(D^2\) is sharp. More precisely, for every
\(u\in\mathbb R^k\), \begin{equation}
|u^T(M_\mu-M_\nu)u|
\le\bigl(\operatorname{diam}(u\cdot K)\bigr)^2\operatorname{TV}(\mu,\nu).
\label{bd:d:eq:B.9}
\end{equation} Consequently
\(\|M_\mu-M_\nu\|_{\mathrm{op}}\le D^2\operatorname{TV}(\mu,\nu)\).

\end{theorem}

\begin{proof}
Use the common regression class \eqref{bd:d:eq:B.4} with \(\lambda=(\mu+\nu)/2\).
Every loss \(\|z-f(z)\|^2\) lies in \([0,D^2]\) on \(K\). The difference
between its two integrals is at most \(D^2\operatorname{TV}(\mu,\nu)\).
Taking infima gives \eqref{bd:d:eq:B.8}. Applying the same argument to \(u\cdot Z\)
proves \eqref{bd:d:eq:B.9}.

For sharpness choose \(a,b\in K\) with \(\|a-b\|=D\), and compare
\(\mu=\delta_a\) with
\(\nu_\varepsilon=(1-\varepsilon)\delta_a+\varepsilon\delta_b\). Atomic
laws have trivial overlap invariants, so \[
\mathcal V(\mu)=0,\qquad \mathcal V(\nu_\varepsilon)=\varepsilon(1-\varepsilon)D^2,
\qquad \operatorname{TV}(\mu,\nu_\varepsilon)=\varepsilon.
\] The ratio tends to \(D^2\) as \(\varepsilon\downarrow0\).

\end{proof}

\subsubsection{Stability of the canonical optimal joint law}\label{bd:d:stability-of-the-canonical-optimal-joint-law}

Let \(\pi_\eta^*=\mathcal L_\eta(m_\eta(Z),Z)\). Then \begin{equation}
W_2^2(\pi_\mu^*,\pi_\nu^*)\le3D^2\operatorname{TV}(\mu,\nu).
\label{bd:d:eq:B.10}
\end{equation} No sharpness is claimed for the numerical constant three.

Choose common \(\mathcal J\)-measurable versions \(m_\mu,m_\nu\) in
\(C\), using \(\lambda=(\mu+\nu)/2\), and write
\(L_\eta(z)=\|z-m_\eta(z)\|^2\). Conditional-mean orthogonality gives \[
\int\|m_\mu-m_\nu\|^2\,d(\mu+\nu)
=\int(L_\nu-L_\mu)\,d(\mu-\nu)
\le2D^2\operatorname{TV}(\mu,\nu).
\] The common measure \(\rho=\mu\wedge\nu\) is at most \((\mu+\nu)/2\),
so its contribution to the squared difference of originals is at most
\(D^2\operatorname{TV}\). Couple the common lifted points identically.
The remaining mass is \(\operatorname{TV}\); coupling it arbitrarily
costs at most \(2D^2\) per unit mass in \(C\times K\). This proves
\eqref{bd:d:eq:B.10}.

\subsubsection{Analyticity along every mixture segment}\label{bd:d:analyticity-along-every-mixture-segment}

Put \(\nu_t=(1-t)\nu_0+t\nu_1\), \(\beta=(\nu_0+\nu_1)/2\), and
\(\mathcal J=\mathcal I_\beta\). Define \[
a_i=\mathbb E_\beta[d\nu_i/d\beta\mid\mathcal J],\qquad
b_i=\mathbb E_\beta[Z\,d\nu_i/d\beta\mid\mathcal J],
\] and \(a_t=(1-t)a_0+ta_1\), \(b_t=(1-t)b_0+tb_1\). Then \(a_0+a_1=2\)
and \begin{equation}
\mathcal V(\nu_t)=\int\|z\|^2d\nu_t-\int\frac{\|b_t\|^2}{a_t}\,d\beta.
\label{bd:d:eq:B.11}
\end{equation} For \(0<t<1\), \(a_t\ge2\min(t,1-t)>0\). All derivatives on any
closed subinterval of \((0,1)\) have integrable uniform bounds, and the
rational expression has a locally uniformly convergent power series.
Therefore \(t\mapsto \mathcal V(\nu_t)\) is real analytic on \((0,1)\).

Writing \(m_i=b_i/a_i\) where \(a_i>0\), differentiation gives \begin{equation}
{
\frac{d^2}{dt^2}\mathcal V(\nu_t)
=-2\int\frac{a_0^2a_1^2}{a_t^3}\|m_0-m_1\|^2\,d\beta.
}
\label{bd:d:eq:B.12}
\end{equation} The zero factors cover cases where one \(a_i\) vanishes. The matrix
second derivative has the same formula with the squared norm replaced by
the outer product. Consequently a mixture segment is either affine
throughout, or strictly concave throughout its interior. These
conclusions coexist with the discontinuity in Theorem~\ref{bd:semicontinuity} under
arbitrarily small \(W_\infty\) perturbations: small spatial movements
and small changes of measure have different effects on overlaps.

\subsection{Dominated observations and posterior supermartingales}\label{bd:d:b.4.-dominated-observations-and-posterior-supermartingales}

Let \(Z\sim\nu\) and let \(Y\) be any standard Borel observation. Write
\(\eta=\mathcal L(Y)\) and \(\nu_y=\mathcal L(Z\mid Y=y)\). The
following domination hypothesis is essential: \begin{equation}
\mathcal L(Z,Y)\ll\nu\otimes\eta.
\label{bd:d:eq:B.13}
\end{equation} Equivalently, \(\nu_y\ll\nu\) for \(\eta\)-almost every \(y\). Every
observation taking finitely or countably many values satisfies this
hypothesis, as do the usual observation channels having densities with
respect to a common reference measure. An arbitrary observation need not
satisfy it.

Set \(\mathcal J=\mathcal I_\nu\) and define \[
\widehat m(Z,Y)=\mathbb E[Z\mid\mathcal J\vee\sigma(Y)].
\] Theorem~\ref{bd:restriction} and disintegration identify \(\widehat m(\cdot,y)\) with
\(m_{\nu_y}\) on \(\nu_y\), simultaneously outside a null set. A
concrete jointly measurable version is obtained from the likelihood
\(r(z,y)=d\mathcal L(Z,Y)/d(\nu\otimes\eta)\): \begin{equation}
\widehat m(z,y)
=\frac{\mathbb E_\nu[Zr(Z,y)\mid\mathcal J](z)}
{\mathbb E_\nu[r(Z,y)\mid\mathcal J](z)}
\label{bd:d:eq:B.14}
\end{equation} where the denominator is positive. A fixed point of \(C\) can be
assigned on its zero set. The countably generated representation of
\(\mathcal J\) gives jointly measurable conditional expectations.

\begin{theorem}[The posterior conditional variance identity]\label{bd:d:theorem-3-exact-bayesian-update-identity}\label{bd:posterior}

Under \eqref{bd:d:eq:B.13}, \begin{equation}
{
M_\nu=\mathbb E_Y M_{\nu_Y}
+\mathbb E[(\widehat m-m_\nu)(\widehat m-m_\nu)^T].
}
\label{bd:d:eq:B.15}
\end{equation} In particular, \begin{equation}
{\mathcal V(\nu)-\mathbb E_Y\mathcal V(\nu_Y)
=\mathbb E\|\widehat m-m_\nu\|^2\ge0.}
\label{bd:d:eq:B.16}
\end{equation} \end{theorem}

\begin{proof}
Split $Z-m_\nu=(Z-\widehat m)+(\widehat m-m_\nu)$. The first term
has zero conditional mean given $\mathcal J\vee\sigma(Y)$, so the cross
terms vanish. Domination identifies its covariance with
$\mathbb E_YM_{\nu_Y}$. This proves the matrix identity and its trace.
\end{proof}

The conditional means are orthogonal projections of $Z$ onto nested
information spaces. Figure~\ref{bd:fig:posterior_pythagoras} expresses
the comparison as Pythagoras' theorem in $L^2$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,>=stealth,font=\small]
 \coordinate (M) at (0,0);
 \coordinate (H) at (4.1,0);
 \coordinate (Z) at (4.1,2.7);
 \draw[blue!65!black,very thick] (M)--(Z);
 \draw[orange!80!black,very thick] (M)--(H);
 \draw[teal!70!black,very thick] (H)--(Z);
 \draw[black!65] (3.87,0)--(3.87,.23)--(4.1,.23);
 \fill (M) circle (1.8pt) node[below left] {$m_\nu$};
 \fill (H) circle (1.8pt) node[below right] {$\widehat m$};
 \fill (Z) circle (1.8pt) node[above] {$Z$};
 \node[blue!65!black,align=center,anchor=east] at (1.65,1.65)
   {Prior error\\$\mathcal V(\nu)$};
 \node[orange!80!black,align=center] at (2.05,-.65)
   {Improvement in prediction\\$\mathbb E\|\widehat m-m_\nu\|^2$};
 \node[teal!70!black,align=left,anchor=west] at (4.5,1.4)
   {Remaining error\\$\mathbb E_Y\mathcal V(\nu_Y)$};
\end{tikzpicture}
\caption{The posterior identity under domination. The three vertices
represent random vectors in $L^2$, and the displayed quantities are
squared side lengths in that Hilbert space. The right angle expresses
$\mathbb E[(Z-\widehat m)\cdot(\widehat m-m_\nu)]=0$; it is not a
pointwise angle between sample values.}
\label{bd:fig:posterior_pythagoras}
\end{figure}

Equality holds precisely when the observation leaves the invariant
conditional mean unchanged. For example, if its likelihood depends on
\(Z\) only through \(\mathcal J\), it changes the relative weights of
invariant components without revealing additional variation inside them,
and the expected value is unchanged.

For sequential observations let \(\mathcal F_n\) increase, and suppose
every posterior \(\nu_n=\mathcal L(Z\mid\mathcal F_n)\) is absolutely
continuous with respect to \(\nu\) almost surely. Set
\(m_n=\mathbb E[Z\mid\mathcal J\vee\mathcal F_n]\). For \(s\le t\), \begin{equation}
M_{\nu_s}=\mathbb E[M_{\nu_t}\mid\mathcal F_s]
+\mathbb E[(m_t-m_s)(m_t-m_s)^T\mid\mathcal F_s].
\label{bd:d:eq:B.17}
\end{equation} Thus $\mathcal V(\nu_n)$ is a bounded supermartingale, and
$m_n$ is a bounded vector martingale for $\mathcal J\vee\mathcal F_n$.

Let \(\mathcal F_\infty=\sigma(\bigcup_n\mathcal F_n)\) and
\(m_\infty=\mathbb E[Z\mid\mathcal J\vee\mathcal F_\infty]\). The
supermartingale limit is \begin{equation}
\mathcal V(\nu_n)\longrightarrow
\mathbb E[\|Z-m_\infty\|^2\mid\mathcal F_\infty]
\quad\text{a.s. and in }L^1.
\label{bd:d:eq:B.18}
\end{equation} To see this, use \(L^2\) convergence of \(m_n\) and compare with the
martingale \(\mathbb E[\|Z-m_\infty\|^2\mid\mathcal F_n]\). The two
expressions converge to each other in \(L^1\); bounded supermartingale
convergence identifies their almost-sure limits. If the limiting
posterior is also dominated by \(\nu\), \eqref{bd:d:eq:B.18} equals its intrinsic
contraction value. Without domination at the limit, that identification
can fail maximally.

\subsection{A sharp information bound}\label{bd:d:b.5.-a-sharp-information-bound}

The information added beyond the invariant label bounds the decrease in
contraction. Using natural logarithms, under \eqref{bd:d:eq:B.13} we have \begin{equation}
{
0\le \mathcal V(\nu)-\mathbb E\mathcal V(\nu_Y)
\le\frac{D^2}{2}\,I(Z;Y\mid\mathcal I_\nu).
}
\label{bd:d:eq:B.19}
\end{equation} The right side is allowed to be infinite. The conditional information
refers to a countably generated version of the invariant sigma-algebra.

For probabilities \(P,Q\) on \(K\), the difference of their means has
norm at most \(D\operatorname{TV}(P,Q)\). Apply the scalar range bound
to the unit projection in the direction of that difference. Also \[
\operatorname{TV}(P,Q)^2\le\tfrac12D_{\mathrm{KL}}(P\|Q).
\] For completeness, choose a Hahn set with probabilities \(p,q\) and
\(p-q=\operatorname{TV}\). Conditional Jensen for the density gives the
binary lower bound \(D_{\mathrm{KL}}(P\|Q)\ge d(p\|q)\). For fixed
\(q\), the second derivative of \(d(p\|q)\) in \(p\) is
\(1/[p(1-p)]\ge4\), while its value and first derivative vanish at
\(p=q\). Hence \(d(p\|q)\ge2(p-q)^2\), with endpoint cases obtained by
limits.

Apply these two inequalities to the conditional law of \(Z\) given
\((\mathcal I_\nu,Y)\) and that given \(\mathcal I_\nu\), and integrate.
Equation \eqref{bd:d:eq:B.16} gives \eqref{bd:d:eq:B.19}.

The coefficient \(1/2\) is sharp uniformly over compact sets and
observation channels. Let \(Z=\pm(D/2)e\) with equal probabilities, and
observe \(Y\in\{-1,1\}\) with \[
\mathbb P(Y=\operatorname{sign}(Z\cdot e))=(1+r)/2.
\] The invariant sigma-algebra is trivial, the posterior mean is
\((D/2)rYe\), and \[
\mathcal V(\nu)-\mathbb E\mathcal V(\nu_Y)=D^2r^2/4,
\] whereas \[
I(Z;Y)=\tfrac12[(1+r)\log(1+r)+(1-r)\log(1-r)]
=r^2/2+O(r^4).
\] Letting \(r\downarrow0\) proves sharpness.

If \(I(Z;Y)<\infty\), then \eqref{bd:d:eq:B.13} follows directly from the definition
of relative entropy. Consequently every finite-information channel
satisfies \eqref{bd:d:eq:B.15}-\eqref{bd:d:eq:B.19}, and \[
I(Z;Y\mid\mathcal I_\nu)\le I(Z;Y).
\] The last inequality is the chain rule because the invariant label is
a function of \(Z\). Therefore \begin{equation}
{\mathbb E\mathcal V(\nu_Y)>\mathcal V(\nu)\quad\Longrightarrow\quad I(Z;Y)=+\infty.}
\label{bd:d:eq:B.20}
\end{equation} Finite conditional mutual information alone does not replace
domination: if \(\mathcal I_\nu\) already reveals \(Z\), that
conditional information is zero for every observation, including
the singular observation in Section~\ref{bd:d:a-sphere-makes-the-discontinuity-explicit}.

\subsection{Measurability of the value for arbitrary posterior families}\label{bd:d:b.8.-measurability-of-the-value-for-arbitrary-posterior-families}

For arbitrary posterior families we need measurability of
$\mathcal V$ on $\mathcal P(K)$ with its weak Borel structure. We prove
upper semianalyticity, hence universal measurability, by optimizing over
finite tuples of translations.

For a finite tuple \(H=(h_1,\ldots,h_n)\), enumerate the integer
combinations \(g_j(H)\) generating its countable translation group. Form
a stationary reversible lazy kernel \(R_{\nu,H}\) by giving positive
summable weights to all symmetric local-overlap graph measures.
Explicitly, for weights \(w_j>0\) summing to one, its reversible measure
is \begin{equation}
\begin{aligned}
Q_{\nu,H}={}&\frac14\sum_jw_j\bigl[(\operatorname{id},\tau_{g_j})_\#\rho_{g_j}^\nu
+\operatorname{swap}_\#(\operatorname{id},\tau_{g_j})_\#\rho_{g_j}^\nu\bigr]\\
&+\Delta_\#\left(\nu-\frac14\sum_jw_j[\rho_{g_j}^\nu+(\tau_{g_j})_\#\rho_{g_j}^\nu]\right).
\end{aligned}
\label{bd:d:eq:B.29}
\end{equation} The diagonal remainder is at least \(\nu/2\), so the kernel is
positive semidefinite. Its fixed space is the local invariant
space for the group generated by \(H\).

The measure minimum and all kernels here can be selected Borel in
\((\nu,H)\). One direct construction obtains Radon-Nikodym densities as
limits of ratios on a fixed increasing sequence of countable Borel
partitions generating the ambient Borel sigma-algebra. Applied to
\(\alpha+\beta\), this makes \(\alpha\wedge\beta\) Borel in
\((\alpha,\beta)\). Applied to each graph marginal relative to \(\nu\),
it gives the required jointly Borel transition weights. Kernel iteration
and integration of bounded Borel functions then remain Borel.

Where a chosen density version fails its required bounds or its Markov
normalization, assign the identity kernel instead. The exceptional set
is jointly Borel and is \(\nu\)-null for each parameter \((\nu,H)\), so
this gives a globally Borel Markov version without changing the operator
or the invariant space.

The spectral theorem for the positive contraction gives the Borel
function \begin{equation}
B(\nu,H)=\int\|z\|^2d\nu
-\lim_{r\to\infty}\int z\cdot R_{\nu,H}^{\,r}z\,d\nu
=\mathbb E_\nu\|Z-\mathbb E[Z\mid\mathcal I_{\langle H\rangle}]\|^2.
\label{bd:d:eq:B.30}
\end{equation} Coordinates can be boundedly extended off \(K\) in the kernel
formula; this does not change any of its \(\nu\)-almost-everywhere
values. The countable reduction for each individual \(\nu\) and
convergence of projections onto decreasing closed subspaces imply \begin{equation}
\mathcal V(\nu)=\sup_{n\ge1}\ \sup_{H\in(\mathbb R^k)^n} B(\nu,H).
\label{bd:d:eq:B.31}
\end{equation} Each strict superlevel set of the right side is a countable union of
projections of Borel sets in standard Borel spaces, hence is analytic
and universally measurable. This proves the claimed measurability.
Composing with a regular conditional law \(y\mapsto\nu_y\) makes
\(\mathcal V(\nu_Y)\) measurable on the completed observation
probability space, as used in Theorem~\ref{bd:observation_range}.

\subsection{Arbitrary observations attain the entire variance interval}\label{bd:d:b.6.-arbitrary-observations-attain-the-entire-variance-interval}

For unrestricted channels, decompose the prior into finite laws sharing
its mean and report the chosen law. Every posterior can then contract
to that same mean. The mass and $k$ mean constraints give at most $k+1$
atoms per posterior.

\begin{theorem}[The full range of expected posterior contraction]\label{bd:d:theorem-4-exact-range}\label{bd:observation_range}
For every compact probability \(\nu\) on \(\mathbb R^k\), the set of
expected intrinsic posterior contraction values attainable by standard
Borel Markov observation channels is \begin{equation}
{\left\{\mathbb E\mathcal V(\nu_Y):Y\text{ is an observation of }Z\right\}
=[0,\operatorname{Var}_\nu(Z)].}
\label{bd:d:eq:B.21}
\end{equation} The upper endpoint can be attained with posterior laws supported on
at most \(k+1\) points, all having the same mean \(\mathbb E_\nu Z\).
This atom bound is sharp. The observation channel may depend on \(\nu\)
and may use additional randomization.
\end{theorem}

\subsubsection{Upper and lower bounds}\label{bd:d:upper-and-lower-bounds}

For every posterior,
\(\mathcal V(\nu_y)\le\operatorname{Var}_{\nu_y}(Z)\). Thus conditional
variance decomposition gives \begin{equation}
\mathbb E\mathcal V(\nu_Y)\le\mathbb E\operatorname{Var}(Z\mid Y)
\le\operatorname{Var}_\nu(Z).
\label{bd:d:eq:B.22}
\end{equation} Noiseless observation $Y=Z$ attains zero. Section~\ref{bd:d:b.8.-measurability-of-the-value-for-arbitrary-posterior-families} establishes measurability on completed observation spaces.

\subsubsection{A finite-atomic decomposition with a fixed mean}\label{bd:d:a-finite-atomic-decomposition-with-a-fixed-mean}

Put \(a=\mathbb E_\nu Z\). Partition \(K\) into finitely many Borel
cells of diameter tending uniformly to zero. Replace each positive-mass
cell by its conditional mean. The resulting finite laws \(\nu_n\) lie in
\(C\), have mean \(a\), and converge to \(\nu\) in \(W_\infty\).

Every finite law with mean \(a\) is a finite mixture of probability laws
with the same mean and at most \(k+1\) atoms. To prove this directly, if
its positive support contains more than \(k+1\) points, find a nonzero
affine dependence \((c_i)\) with \(\sum_i c_i=0\) and
\(\sum_i c_ix_i=0\). Move the weights in the two directions
\(p_i\pm t c_i\) until at least one becomes zero in each direction. The
original weight vector is a convex combination of these two new ones,
both with the same mean and fewer positive atoms. Iterate. The recursion
terminates because the finite support size decreases on every branch.

Let \(\Lambda_n\) be the resulting mixing law on \[
\mathscr A_a=\{\kappa\in\mathcal P(C): |\operatorname{supp}\kappa|\le k+1,
\ \int z\,d\kappa(z)=a\}.
\] This is compact in the weak topology. Indeed, laws with at most
\(k+1\) atoms are the continuous image of the compact product
\(\Delta_k\times C^{k+1}\), and the mean constraint is closed. Pass to a
weakly convergent subsequence \(\Lambda_n\Rightarrow\Lambda\). For every
continuous \(f\) on \(C\), \[
\int\!\left(\int f\,d\kappa\right)d\Lambda(\kappa)
=\lim_n\int f\,d\nu_n=\int f\,d\nu.
\] Thus \begin{equation}
\nu=\int\kappa\,d\Lambda(\kappa).
\label{bd:d:eq:B.23}
\end{equation} Since \(\nu(K)=1\), almost every \(\kappa\) is supported on
\(K\).

Give \((Y,Z)\) the joint law \(\Lambda(d\kappa)\kappa(dz)\), taking
\(Y=\kappa\). The \(Z\) marginal is \(\nu\), so regular conditional
probability gives a Markov channel \(\mathcal L(Y\mid Z)\) realizing
this experiment. Its posterior is \(\kappa\). Every finite
atomic law has trivial intrinsic overlap invariants, so \begin{equation}
m_{\nu_Y}=a,\qquad
\mathbb E\mathcal V(\nu_Y)=\int\!\int\|z-a\|^2d\kappa(z)d\Lambda(\kappa)
=\operatorname{Var}_\nu(Z).
\label{bd:d:eq:B.24}
\end{equation} If \(\nu\) is supported on the vertices of a nondegenerate
\(k\)-simplex and \(a\) is in its interior, every law on those vertices
with mean \(a\) must use all \(k+1\) vertices. This proves sharpness.

Finally, reveal an independent Bernoulli flag and use the maximizing
experiment on one branch and the noiseless experiment on the other. The
resulting expected value is any prescribed multiple of
\(\operatorname{Var}_\nu(Z)\). This proves \eqref{bd:d:eq:B.21}.

The largest possible increase over the prior value has the
interpretation \begin{equation}
{\sup_Y\bigl\{\mathbb E\mathcal V(\nu_Y)-\mathcal V(\nu)\bigr\}
=\operatorname{Var}(m_\nu(Z)).}
\label{bd:d:eq:B.25}
\end{equation} This follows from \eqref{bd:d:eq:B.21} and the prior conditional-variance identity.
If the right side is positive, every maximizing experiment has infinite
mutual information by \eqref{bd:d:eq:B.20}. For a diffuse prior, the finite-atomic
experiment above necessarily has infinite mutual information regardless
of whether that increase is positive: its posteriors are singular with
respect to the prior.

\subsubsection{A sphere makes the discontinuity explicit}\label{bd:d:a-sphere-makes-the-discontinuity-explicit}

Let \(k\ge2\) and let \(Z\) be uniform on the sphere of radius \(R>0\).
Distinct translates of this surface law are mutually singular, so
\(\mathcal I_\nu\) is the full sigma-algebra and \(\mathcal V(\nu)=0\).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=1.25,>=Stealth]
 \draw[blue!65!black,line width=1.3pt] (-3,0) circle (1.15);
 \foreach \a in {0,15,...,345} {
  \fill[blue!65!black] ({-3+1.15*cos(\a)},{1.15*sin(\a)}) circle (0.025);
 }
 \draw[->,gray] (-3,0)--(-1.85,0) node[midway,above] {$R$};
 \node at (-3,-1.65) {$\mathcal V(\nu)=0$};
 \node[align=center] at (-3,1.7) {Uniform sphere law};
 \draw[->,thick] (-1.15,0)--(1.15,0) node[midway,above] {$Y=ZZ^T$};
 \draw[gray!45] (3,0) circle (1.15);
 \draw[blue!65!black,thick] (2.187,-0.813)--(3.813,0.813);
 \fill[blue!65!black] (2.187,-0.813) circle (0.075) node[below left] {$-z$};
 \fill[blue!65!black] (3.813,0.813) circle (0.075) node[above right] {$z$};
 \node at (3,-1.65) {$\mathcal V(\nu_Y)=R^2$};
 \node[align=center] at (3,1.7) {One antipodal posterior};
\end{tikzpicture}
\caption{For a uniform sphere in dimension at least two, every nonzero
translation has zero overlap with the prior. The circle depicts the
$k=2$ case. Observation of the unquantized
unoriented direction leaves a two-point posterior. Its two atoms overlap
under their difference, so its entire variance can be contracted. Every
countable quantization of the observation retains contraction value zero.}
\label{bd:fig:sphere_observation}
\end{figure}

Observe the unoriented direction \[
Y=ZZ^T.
\] Its fibres on the sphere are the antipodal pairs \(\{z,-z\}\).
Symmetry gives posterior law \(\tfrac12\delta_z+\tfrac12\delta_{-z}\),
with mean zero and contraction value \(R^2\). Consequently \begin{equation}
\mathcal V(\nu)=0,\qquad \mathbb E\mathcal V(\nu_Y)=R^2.
\label{bd:d:eq:B.26}
\end{equation} Every countable quantization of \(Y\) has posteriors dominated
by \(\nu\), so their values are zero. Along nested finite Borel
partitions generating the observation space, these values stay zero at
every stage, while the limiting observation has value \(R^2\) almost
surely. The common-regression supermartingale converges to zero; the
singular limiting posterior has a different intrinsic invariant.

\begin{remark}[Reporting the direction]
A cat entrusted with this measurement would have to report an
unquantized direction. Every finite or countable reporting vocabulary
leaves the value at zero. A report of ``roughly that way'', however
emphatic, remains a finite message.
\end{remark}

The sphere is also a continuous mixture of antipodal laws of value
$R^2$, while its value is zero. Thus the countable concavity in
\eqref{bd:d:eq:B.5} does not extend to continuous mixtures.

\label{bd:radial_observation_limit}
For a downward mismatch, let \(Z\) be uniform in a centred Euclidean
ball in dimension \(k\ge2\), and observe \(Y=\|Z\|\). Every
positive-radius posterior is uniform sphere measure and has contraction
zero. Finite radial bins have absolutely continuous, centred annular
posteriors with value \(\mathbb E[\|Z\|^2\mid\text{radial bin}]\).
Along nested generating quantizations these values tend to \(Y^2\),
although the limiting posterior has value zero. Since
\(\mathbb E[Z\mid Y]=0\), this also shows why domination is needed in
the conditional-mean identity.

\section{The vector closure problem}
\label{open:chapter}

For scalar marginals, the local translation invariant of the lifted
marginal $\nu$ characterizes physical approximation:
\[
 \overline{P(\mu,\nu)}^{W_\infty}
 =\overline{P(\mu,\nu)}^{\rm weak}
 =\{\pi\in\Pi(\mu,\nu):
       \mathbb E_\pi[Z\mid X,\mathcal I_\nu(Z)]=X\}.
\]
When $\nu$ has a density, this is the whole martingale coupling space.
The construction uses the order of the line: a conditional martingale
decomposes into two-point laws, with one endpoint on each side of its
barycentre. The endpoint distributions can be retained while the
barycentre moves within a short interval.

In several dimensions, the radial example of
Theorem~\ref{cl:vector_obstruction} rules out the corresponding conclusion
even for smooth marginals. Equality of expected norms forces every
martingale coupling onto positive rays. The direction varies continuously,
so every nonzero joint translation overlap has zero mass. The physical
class is empty, although every scalar projection of the displayed
coupling is physical.

\begin{problem}[Closure with fixed vector marginals]\label{open:vector_closure}
Let $k\geq2$, and let $\mu,\nu$ be compactly supported probability
measures on $\mathbb R^k$ in convex order. Characterize the weak and
$W_\infty$ closures of the physical coupling class $P(\mu,\nu)$ by
intrinsic conditions on the marginals and the joint law. Determine, as
part of that characterization, when the two closures coincide.
\end{problem}

Physical realization has the finite-energy meaning of
Theorem~\ref{bd:classification}; auxiliary coordinates with zero
boundary values are allowed.

A solution must combine the translations permitted by the marginal
invariant with the constraints imposed by convex equalities. If a convex
$\varphi$ satisfies
\[
 \int\varphi\,d\mu=\int\varphi\,d\nu,
\]
conditional Jensen gives
\[
 \mathbb E[\varphi(Z)\mid X]=\varphi(X)
 \quad\text{almost surely}.
\]
Every martingale coupling must respect these equality sets. For the norm,
they are the rays in the counterexample. General marginals can impose
interacting families of such sets, as in the component decompositions of
multidimensional martingale transport \cite{DeMarchTouzi}.

Theorem~\ref{cl:one_marginal} now identifies the closure when $\nu$
alone is fixed. Its approximants retain the same $Z$ and use
\[
 X_n=\mathbb E[X\mid C_n(X),\mathcal I_\nu(Z)],\qquad
 \mathcal L(X_n)\preceq_{\mathrm{cx}}\mathcal L(X_{n+1})
 \preceq_{\mathrm{cx}}\mu.
\]
They move each initial position by at most the cell diameter. The open
problem asks when that small change in the first marginal can be removed
while respecting all convex equality sets.

The difficulty is to combine those constraints with a constructive
approximation that preserves both marginals. Applying the scalar theorem
to projections loses the dependence between directions. Replacing binary
splittings by simplices preserves barycentres, but the available simplices
can change dimension or become confined to different affine subspaces.
The required common endpoint redistribution is therefore no longer given
by two positive barycentric weights on separated intervals.

A vector closure theorem would decide which classical martingale
transport optima can be approached by force equilibria while keeping
both marginals fixed.

\par\label{reader:main_end}
\clearpage
\appendix
\section*{Technical appendices}
\phantomsection\addcontentsline{toc}{section}{Technical appendices}
\markboth{Technical appendices}{}
The appendices develop the quantitative branches of the theory.
The finite control analysis proceeds from height and material bounds to
Bellman duality. Route counting then leads to capacity, moment and
observation refinements. The remaining appendices prove additional
dimension, energy, compactness and averaging results. Each branch uses
the equilibrium and martingale definitions of the main sections.

\section{Common martingale envelopes}
\label{affine:chapter}

The endpoint construction in Proposition~\ref{reg:F002} replaces a load by
two endpoint forces whose weights depend only on its barycentre. We ask
when a convex footprint permits the same operation: one rule must turn
every load with a given barycentre into the same output law. In several
horizontal dimensions, this property characterizes simplices.

For probability measures $\mu,\eta$ on a compact convex set, write
$\mu\preceq_M\eta$ if a coupling $(X,Y)$ with these marginals satisfies
$\mathbb E[Y\mid X]=X$. A \emph{common martingale envelope} of $\mu$ and
$\nu$ is a measure $\eta$ for which both $\mu\preceq_M\eta$ and
$\nu\preceq_M\eta$ hold. The two couplings may differ.
For a probability kernel $x\mapsto P_x$, its averaged output is written
$\mu P$, so
\[
 (\mu P)(A)=\int P_x(A)\,d\mu(x)
\]
for every Borel set $A$.

\begin{theorem}[Common envelopes and simplices]\label{reg:F004}
\label{finite:thm:simplex-envelope}
Let $K$ be a compact convex set of affine dimension $d$. Every pair of
probability measures on $K$ with the same barycentre has a common martingale
envelope supported in $K$ if and only if $K$ is a simplex.
If its vertices are $v_0,\ldots,v_d$, the envelope on these vertices is unique
and is obtained from the affine barycentric kernel
\[
 P_x=\sum_{i=0}^d\lambda_i(x)\delta_{v_i}.
\]
\end{theorem}
\begin{proof}
For a simplex the barycentric coordinate functions $\lambda_i$ are affine,
nonnegative, sum to one and satisfy $\sum_i\lambda_i(x)v_i=x$. Hence
$P_x$ is a martingale kernel. Integration gives
\[
 \mu P=\sum_i\lambda_i\left(\int x\,d\mu(x)\right)\delta_{v_i},
\]
which depends only on the barycentre. Affine independence proves uniqueness.

If $K$ is not a simplex, choose an affine dependence among finitely many
extreme points $v_i$:
\[
 \sum_i a_i v_i=0,\qquad \sum_i a_i=0,
\]
with nonzero positive and negative coefficients. Such a dependence exists
because a finite-dimensional compact convex set is the convex hull of its
extreme points; if there were at most $d+1$ of these, they would be affinely
independent and $K$ would be a simplex. Normalize the positive and negative
parts of $(a_i)$ to obtain distinct probability laws $\mu,\nu$ on disjoint
sets of extreme points with a common barycentre. A probability law supported
in $K$ whose barycentre is an extreme point must be concentrated at that
point. Therefore a martingale enlargement of either $\mu$ or $\nu$ inside
$K$ equals the original law. The two laws have no common envelope.
\end{proof}

A square permits this obstruction, although each scalar projection still
has an interval envelope: projection changes the extreme points.

\subsection{Affine kernels and the nuclear norm}
Allow the output footprint to grow, and require one kernel whose averaged
output depends only on the input barycentre. Comparing a point mass with a
two-point law of the same mean forces affinity. The required enlargement
is measured by the nuclear norm of the barycentre map.

Let $K$ and $L$ be the closed symmetric unit balls of finite-dimensional real
normed spaces $X$ and $Y$. For a linear operator $T:X\to Y$, define its
\emph{nuclear norm} by
\[
 \|T\|_{\rm nuc}
 =\inf_{T=\sum_i y_i\otimes\phi_i}
   \sum_i\|y_i\|_Y\|\phi_i\|_{X^*},
 \qquad (y_i\otimes\phi_i)(x)=\phi_i(x)y_i.
\]

The criterion below is the probability-kernel form of the nuclear-norm
criterion for positive rank-one factorizations between cones over symmetric
convex bodies; see Aubrun and M\"uller-Hermes \cite[Section~2.3]{AMH}.
A direct measure-theoretic proof makes the support constraint explicit.

\begin{theorem}[Affine kernel dilation]\label{reg:F005}
\label{finite:thm:nuclear-kernel}
The least $c\ge0$ for which there is an affine probability kernel
$x\mapsto P_x$ on $K$, supported in $cL$ and having barycentre $Tx$, is
$\|T\|_{\rm nuc}$.
\end{theorem}
\begin{proof}
Let $\eta=P_0$. Affine dependence gives
$P_x=\eta+\sum_jx_j\sigma_j$ in any coordinate basis. Both signs of a
sufficiently small coordinate vector lie in $K$. If $\eta(A)=0$, positivity
of the two resulting probabilities forces $\sigma_j(A)=0$. Hence
$\sigma_j\ll\eta$. Write their Radon--Nikodym derivatives as a functional
$\phi_y\in X^*$. Positivity for a countable dense set of $x\in K$, followed
by continuity in $x$, gives on one set of full $\eta$-measure
\[
 P_x(dy)=(1+\phi_y(x))\eta(dy),
 \qquad \|\phi_y\|_{X^*}\le1.
\]
Comparing barycentres shows that
$T=\int y\otimes\phi_y\,d\eta(y)$, whence $\|T\|_{\rm nuc}\le c$.
The integral belongs to the closed convex hull of its integrand, so this
estimate follows directly from the finite-dimensional definition of the norm.

Conversely, an attaining finite nuclear decomposition may be written
\[
 T=\sum_i t_i u_i\otimes\phi_i,
 \quad t_i\ge0,
 \quad \|u_i\|_Y,\|\phi_i\|_{X^*}\le1,
 \quad \sum_i t_i=c=\|T\|_{\rm nuc}.
\]
Attainment follows from compactness of the convex hull of unit rank-one
operators in the finite-dimensional operator space. For $c>0$, place masses
\[
 \frac{t_i}{2c}(1+\phi_i(x)),\qquad
 \frac{t_i}{2c}(1-\phi_i(x))
\]
at $cu_i$ and $-cu_i$, respectively. These masses are nonnegative, sum to one,
and have barycentre $Tx$. They depend affinely on $x$. For $T=0$, take
$P_x=\delta_0$.
\end{proof}

\begin{corollary}[Least radial moments]\label{reg:F092}
\label{finite:cor:nuclear-radial-moments}
Put $c=\|T\|_{\rm nuc}$. Among affine probability kernels on $K$ with
barycentre $Tx$, the least value of
\[
 \int\Phi(\|y\|_Y)\,P_0(dy)
\]
is $\Phi(c)$ for every finite increasing convex function
$\Phi:[0,\infty)\to\mathbb R$. In particular, the least $p$th radial
moment is $c^p$ for every $p\ge1$. One finite kernel attains all these
minima simultaneously.
\end{corollary}
\begin{proof}
The preceding Radon--Nikodym representation gives
\[
 c\le\int\|y\|_Y\,P_0(dy).
\]
Jensen proves the lower bound. Choose an attaining nuclear decomposition
with unit vectors and unit functionals. The symmetric construction in
the proof of Theorem~\ref{finite:thm:nuclear-kernel} then puts every atom
on the sphere of radius $c$, attaining equality for every $\Phi$.
For $c=0$, use $\delta_0$.
\end{proof}

\begin{corollary}[Sharp universal enlargement]\label{reg:F006}
\label{finite:cor:universal-enlargement}
Let $d\ge1$ and let $K=-K\subset\mathbb R^d$ be a compact convex body
with nonempty interior. A Borel probability kernel supported in $cK$, having barycentre $x$
at input $x$, and sending every pair of input laws with the same barycentre
to the same output law exists if and only if $c\ge d$.
At $c=d$ there is such a kernel with at most $2d$ fixed atoms.
\end{corollary}
\begin{proof}
The common-barycentre property, applied to
$\delta_{(1-t)x+ty}$ and $(1-t)\delta_x+t\delta_y$, forces affinity.
For the identity operator, trace gives
\[
 d=\operatorname{tr}I
 \le\sum_i\|u_i\|\|\phi_i\|,
\]
so Theorem~\ref{finite:thm:nuclear-kernel} gives the lower bound $d$.
For an explicit attaining construction, choose $u_1,\ldots,u_d\in K$
with maximal absolute determinant and let $\phi_i$ be their dual coordinate
functionals. Replacing the $i$th column by $x\in K$ proves
$|\phi_i(x)|\le1$. Therefore
\begin{equation}
 P_x=\sum_{i=1}^d
 \left[\frac{1+\phi_i(x)}{2d}\delta_{du_i}
       +\frac{1-\phi_i(x)}{2d}\delta_{-du_i}\right]
\label{finite:eq:auerbach-kernel}
\end{equation}
has all the required properties. The pair $(u_i,\phi_i)$ is an Auerbach
basis. The same atoms lie in $cK$ for every $c\ge d$.
\end{proof}

For the Euclidean ball, equality in the trace bound determines every
optimal kernel. It also reduces the least number of atoms to $d+1$.

\begin{theorem}[Optimal Euclidean envelopes]\label{reg:F093}
\label{finite:thm:euclidean-envelopes}
Let $B\subset\mathbb R^d$, $d\ge1$, be the Euclidean unit ball. The affine kernels
on $B$ with barycentre $x$ and support in $dB$ are precisely
\begin{equation}\label{finite:eq:euclidean-envelope-kernel}
 \begin{gathered}
 P_x=\int_{S^{d-1}}(1+\langle u,x\rangle)\delta_{du}\,\rho(du),\\
 \int u\,d\rho=0,\qquad \int uu^{\mathsf T}\,d\rho=I_d/d,
 \end{gathered}
\end{equation}
where $\rho$ is a probability measure. They are also precisely the
minimizers of $\int\|y\|^2P_0(dy)$ among all affine kernels with that
barycentre, without a support restriction. The minimum is $d^2$, and each
minimizer satisfies
\begin{equation}\label{finite:eq:euclidean-envelope-energy}
 \int\|y-x\|^2P_x(dy)=d^2-\|x\|^2.
\end{equation}
A finite kernel in this class has at least $d+1$ atoms. Equality holds
precisely for the atoms $du_0,\ldots,du_d$, where $u_0,\ldots,u_d$ are
the vertices of a regular simplex on $S^{d-1}$,
with probabilities $(1+\langle u_i,x\rangle)/(d+1)$.
\end{theorem}
\begin{proof}
Write $\eta=P_0$. As in Theorem~\ref{finite:thm:nuclear-kernel},
$P_x(dy)=(1+\langle a(y),x\rangle)\eta(dy)$, where $\|a(y)\|\le1$,
$\int y\,d\eta=0$, and $\int ya(y)^{\mathsf T}d\eta=I_d$. Hence
\[
 d=\int\langle y,a(y)\rangle\,d\eta
 \le\int\|y\|\,d\eta
 \le\left(\int\|y\|^2d\eta\right)^{1/2}.
\]
Support in $dB$ forces equality throughout. Equality in the quadratic
minimum has the same effect. In either case $\|y\|=d$ and $a(y)=y/d$
almost everywhere. Rescaling $y=du$ gives
\eqref{finite:eq:euclidean-envelope-kernel}. Conversely its nonnegative
weights have total mass one and mean $x$, and all atoms have norm $d$.
Expanding the square proves \eqref{finite:eq:euclidean-envelope-energy}.

For a finite law $\rho=\sum_{i=1}^m w_i\delta_{u_i}$, let $U$ have
columns $\sqrt{w_i}u_i$ and let $v=(\sqrt{w_i})_{i=1}^m$. Then
$UU^{\mathsf T}=I_d/d$, $Uv=0$ and $\|v\|=1$, so $m\ge d+1$.
If $m=d+1$, then
\[
 dU^{\mathsf T}U=I_{d+1}-vv^{\mathsf T}.
\]
Its diagonal gives $w_i=1/(d+1)$, and its off-diagonal entries give
$\langle u_i,u_j\rangle=-1/d$. Conversely those simplex Gram data give
the required first two moments.
\end{proof}

The moment conditions on $\rho$ are those of a weighted spherical
$2$-design: they integrate every polynomial of degree at most two as does
the uniform law on the sphere. For equal weights, the design condition,
tight-frame identity and regular-simplex example are classical
\cite[Section~5]{DGS}. Here they parametrize the optimal affine kernels.
For any centred input law $\mu$ on $B$, affinity gives $\mu P=P_0$;
the least total quadratic displacement is therefore
$d^2-\int\|x\|^2d\mu(x)$.

\begin{proposition}[A prescribed finite family]\label{reg:F094}
\label{finite:prop:finite-family-envelope}
For $m\ge1$ centred probability laws on a convex body
$K=-K\subset\mathbb R^d$ with nonempty interior, there is a common
martingale envelope in $\min(m,d)K$.
This dilation is best possible uniformly over $K$ and the selected laws.
\end{proposition}
\begin{proof}
For independent variables $X_j$ with the selected laws, $\sum_jX_j$ has
conditional mean $X_i$ given $X_i$ and lies in $mK$. Alternatively,
Corollary~\ref{finite:cor:universal-enlargement} gives the common output
$P_0$ in $dK$. For sharpness take the $\ell_1$ unit ball and include the
laws $(\delta_{e_j}+\delta_{-e_j})/2$, $1\le j\le\min(m,d)$.
Any common envelope $\eta$ has $\int|y_j|d\eta\ge1$ for each such $j$.
Thus $\int\|y\|_1d\eta\ge\min(m,d)$, forcing the stated dilation.
\end{proof}

In particular, enlargement two suffices for every selected pair of
centred laws in every dimension. The following square attains that cost.

\begin{example}[A pair requiring enlargement two]
\label{finite:ex:square-envelope}
In $K=[-1,1]^2$, let
\[
 \mu=\tfrac12(\delta_{(1,1)}+\delta_{(-1,-1)}),\qquad
 \nu=\tfrac12(\delta_{(1,-1)}+\delta_{(-1,1)}).
\]
Every common envelope $\eta$ in $cK$ satisfies
\[
 \int|x+y|\,d\eta\ge2,\qquad
 \int|x-y|\,d\eta\ge2.
\]
Since $|x+y|+|x-y|=2\max(|x|,|y|)\le2c$, necessarily $c\ge2$.
The uniform law on $(2,0),(-2,0),(0,2),(0,-2)$ attains equality: each input
point splits equally between its adjacent axis points.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,>=Latex,every node/.style={font=\small}]
 \begin{scope}[xshift=2.7cm]
  \node[align=center] at (0,3.05) {Two laws on the square $K$\\with barycentre zero};
  \filldraw[fill=inkblue!4,draw=quietgray] (-1,-1) rectangle (1,1);
  \draw[inkblue,dashed] (-1,-1)--(1,1);
  \draw[warmorange,dashed] (-1,1)--(1,-1);
  \fill[inkblue] (1,1) circle (2.5pt) (-1,-1) circle (2.5pt);
  \fill[warmorange] (-1,1) circle (2.5pt) (1,-1) circle (2.5pt);
  \fill (0,0) circle (1pt);
  \node[below] at (0,0) {$0$};
  \node[inkblue,above right] at (1,1) {$\mu$};
  \node[warmorange,above left] at (-1,1) {$\nu$};
  \node[align=center] at (0,-2.05)
    {$\displaystyle\int |x+y|\,d\eta\ge2$\\[4pt]
     $\displaystyle\int |x-y|\,d\eta\ge2$};
  \node[align=center] at (0,-3.5)
    {$|x+y|+|x-y|\le2c$ on $cK$\\forces $c\ge2$};
 \end{scope}
 \begin{scope}[xshift=9.25cm]
  \node[align=center] at (0,3.05) {A common envelope $\eta$\\on the four axis points};
  \draw[quietgray!55,dashed] (-2,-2) rectangle (2,2);
  \filldraw[fill=inkblue!4,draw=quietgray] (-1,-1) rectangle (1,1);
  \draw[quietgray!55] (2,0)--(0,2)--(-2,0)--(0,-2)--cycle;
  \foreach \x/\y in {1/1,-1/-1}{
   \draw[->,inkblue,line width=.8pt] (\x,\y)--(2*\x,0);
   \draw[->,inkblue,line width=.8pt] (\x,\y)--(0,2*\y);
   \fill[inkblue] (\x,\y) circle (2pt);
  }
  \foreach \x/\y in {1/-1,-1/1}{
   \draw[->,warmorange,line width=.8pt] (\x,\y)--(2*\x,0);
   \draw[->,warmorange,line width=.8pt] (\x,\y)--(0,2*\y);
   \fill[warmorange] (\x,\y) circle (2pt);
  }
  \foreach \x/\y in {2/0,0/2,-2/0,0/-2}{\fill (\x,\y) circle (2.6pt);}
  \node[right] at (2,0) {$1/4$};
  \node[left] at (-2,0) {$1/4$};
  \node[above] at (0,2) {$1/4$};
  \node[below] at (0,-2) {$1/4$};
  \node at (0,-3.5) {Each input atom splits equally.};
 \end{scope}
\end{tikzpicture}
\caption{The square example in \ref{finite:ex:square-envelope}. Each coloured
law places mass $1/2$ at two opposite vertices. A vertex cannot split inside
$K$ while preserving its mean, so the two laws have no common envelope there.
In $2K$, each vertex splits between the two adjacent axis points, producing
the same four-atom law from either input. The inequalities on the left are
conditional Jensen inequalities; adding them proves that enlargement by two
is necessary. The construction on the right attains it.}
\label{finite:fig:common-envelope-square}
\end{figure}

For the kernel~\eqref{finite:eq:auerbach-kernel}, put
$Q_K=d\sum_i u_i u_i^{\mathsf T}$. Its conditional second moment is $Q_K$,
so $Q_K-xx^{\mathsf T}$ is positive semidefinite for every $x\in K$.
If two finite measures $\mu,\nu$ have common mass $M$ and common vector
first moment, their common envelope has second moment $MQ_K$, and
\[
 \int xx^{\mathsf T}\,d\nu-\int xx^{\mathsf T}\,d\mu
 =\left(MQ_K-\int xx^{\mathsf T}\,d\mu\right)
  -\left(MQ_K-\int xx^{\mathsf T}\,d\nu\right).
\]
This is the covariance version of the endpoint-gap identity in
Proposition~\ref{reg:F002}. The force-route construction follows local
mean-preserving kernels through a support network. The geometric
realization of Theorem~\ref{bd:geometry} places the required atoms at
contacts of disjoint blocks.

\section{Height and the distribution of material}
\label{part:finite}
\label{finite:chap:height}
A fixed positive fraction of the material reaches at most a constant times
$\sqrt H$, regardless of splitting and merging. The classical parabolic
stacks attain this scale. The proof compares exponential moments on one
block, then iterates over rows; retaining the block's own weight improves
the bound when the remaining load is small.

Throughout the frontier theory, a unit block has length and mass one,
with its mass at the midpoint, as in Section~\ref{finite:chap:mechanics}.
Rows are numbered from zero above the table. We write $d_i$ for one plus
the row index of block $i$, so that $d_i$ counts the blocks on a support
path ending there. Statements allowing other masses or widths say so.

\begin{definition}[Height]
The height $H(\cS)$ is one plus the largest occupied level. Equivalently, it is the maximum number of blocks on a contact path from the table to a block.
\end{definition}

For a stack $\cS$ with centres $c_1,\ldots,c_N$, write
\[
c_{[1]}\ge c_{[2]}\ge\cdots\ge c_{[N]}
\]
for the centres in decreasing order.

\begin{definition}[Frontier function]
For integers $1\le k\le N$ and $1\le H\le N$, define
\begin{equation}
\Phi(N,H,k)
:=
\sup\left\{c_{[k]}:
\begin{array}{l}
\cS\text{ is a balanced stack of }N\text{ unit blocks},\\
H(\cS)\le H
\end{array}
\right\}.
\label{finite:eq:frontier}
\end{equation}
The corresponding right-edge frontier is $\Phi(N,H,k)+\frac12$. For
$0<\eps\le1$, set $\Phi(N,H,\eps):=\Phi(N,H,\lceil\eps N\rceil)$.
\end{definition}

The inverse form is
\begin{equation}
\cN(H,R,k)
:=
\inf\{N:\Phi(N,H,k)\ge R\}.
\label{finite:eq:inverse-frontier}
\end{equation}
It asks for the least material needed to place at least $k$ block centres at horizontal coordinate at least $R$ using at most $H$ levels.

\begin{problem}[Joint frontier]
Determine the asymptotic behaviour of $\Phi(N,H,k)$, including constants and extremal geometries, uniformly across:
\begin{enumerate}[label=(\alph*)]
\item the tip regime $k=1$;
\item sparse frontiers $k=N^\alpha$, $0<\alpha<1$;
\item macroscopic frontiers $k\sim\rho N$, $0<\rho<1$;
\item transition ranges in which $H$, $N$, and $k$ grow at different rates.
\end{enumerate}
\end{problem}

The ordinary maximum overhang, $\Phi(N,N,1)+\frac12$, has order
$N^{1/3}$ \cite{overhang,maximum-overhang}.

\begin{proposition}[Elementary geometry]\label{reg:F007}
For all admissible $N,H,k$,
\[
\Phi(N,H,k)\le H-\frac12.
\]
Moreover, $\Phi$ is nondecreasing in $N$ and $H$, and nonincreasing in $k$.
\end{proposition}

\begin{proof}
Take a block at level $\ell$. Follow a contact path to the table. A level-zero block intersecting the table has centre at most $1/2$. Whenever two unit horizontal intervals overlap, the centre of the upper interval is at most one unit to the right of the centre of the lower interval. Hence a block at level $\ell$ has centre at most $\ell+1/2$, which is at most $H-1/2$. The monotonicities follow by adding unused blocks far to the left, allowing more levels, or weakening the frontier count.
\end{proof}

Monotonicity in $N$ permits disconnected balanced components on the table.
Requiring a connected support graph defines a separate finite problem.

\subsection{A universal height--frontier transport law}

For a finite measure $\alpha$, write
\[
\mathcal L_\theta(\alpha):=\int e^{\theta x}\,d\alpha(x).
\]
Define, for $t>0$,
\begin{equation}
\psi(t)
:=\frac{e^t-1}{t}
\exp\left(\frac{t}{e^t-1}-1\right),
\qquad
\psi(0):=1.
\label{finite:eq:psi-definition}
\end{equation}

\begin{lemma}[Sharp one-interval comparison]\label{reg:F008}
Let $\alpha$ and $\beta$ be finite nonnegative measures supported on a common interval of length $L$, with equal total mass and equal first moment. Then, for every $\theta\ge0$,
\begin{equation}
\mathcal L_\theta(\beta)
\le \psi(\theta L)\mathcal L_\theta(\alpha).
\label{finite:eq:local-laplace}
\end{equation}
The factor $\psi(\theta L)$ is optimal. The function $\psi$ is increasing on $[0,\infty)$, and
\begin{equation}
1\le\psi(t)\le e^{t^2/8}.
\label{finite:eq:psi-hoeffding}
\end{equation}
\end{lemma}

\begin{proof}
Normalize to probability measures on $[0,1]$, with common mean $p$.
Jensen's inequality and the secant bound give
\[
 \mathcal L_t(\alpha)\ge e^{tp},\qquad
 \mathcal L_t(\beta)\le1-p+pe^t.
\]
Their ratio is at most $r_t(p)=e^{-tp}(1+p(e^t-1))$. For $t>0$ its unique
maximizer is $p_t=1/t-1/(e^t-1)$, with value $\psi(t)$. The laws
$\alpha=\delta_{p_t}$ and $\beta=(1-p_t)\delta_0+p_t\delta_1$
attain equality.

For fixed $p$, put $f(t)=\log r_t(p)$, the cumulant generating function
of a centred Bernoulli law. Convexity and $f'(0)=0$ make it increasing
for $t\ge0$, hence $\psi$ is increasing. Also $f(0)=0$ and the tilted
Bernoulli variance gives $f''(t)\le1/4$, so $f(t)\le t^2/8$.
Taking the maximum proves the upper bound; $p=0$ proves the lower bound.
\end{proof}

The extremizer concentrates the incoming force at its barycentre and sends
the outgoing force to the endpoints. We now apply that comparison row by row.

For level $r\in\{0,\ldots,H-1\}$, let $V_r$ be the blocks in that level and let
\[
C_r:=\sum_{i\in V_r}\delta_{c_i}
\]
be their gravitational mass measure. Let $\sigma_r$ be the total support-force measure entering level $r$ from below; thus $\sigma_0$ is the table-support measure and $\sigma_H=0$. Summing local balance over a row gives the blockwise replacement
\begin{equation}
\sigma_r\longmapsto C_r+\sigma_{r+1}.
\label{finite:eq:row-replacement}
\end{equation}

\begin{theorem}[Universal rowwise Laplace bound]\label{reg:F009}
Every balanced stack of $N$ unit blocks and height at most $H$ satisfies
\begin{equation}
\boxed{
\sum_{i=1}^N e^{\theta c_i}
\le N\psi(\theta)^H
\le N e^{H\theta^2/8}
}
\qquad(\theta\ge0).
\label{finite:eq:global-laplace}
\end{equation}
More generally, if every block in row $r$ has length at most $L_r$, then
\begin{equation}
\sum_i m_i e^{\theta c_i}
\le M\prod_{r=0}^{H-1}\psi(\theta L_r)
\le M\exp\left(\frac{\theta^2}{8}\sum_{r=0}^{H-1}L_r^2\right),
\label{finite:eq:variable-length-laplace}
\end{equation}
where $M$ is the total mass.
\end{theorem}

\begin{proof}
Apply \eqref{finite:eq:local-laplace} separately to the lower and upper load measures of every block in row $r$, then sum over the row. For unit blocks this gives
\begin{equation}
\mathcal L_\theta(C_r+\sigma_{r+1})
\le\psi(\theta)\mathcal L_\theta(\sigma_r).
\label{finite:eq:row-laplace}
\end{equation}
Retain the centre mass of every completed row in
\[
\mu_r:=\sigma_r+\sum_{s<r}C_s.
\]
Because $\psi(\theta)\ge1$, equation \eqref{finite:eq:row-laplace} implies
\[
\mathcal L_\theta(\mu_{r+1})
\le\psi(\theta)\mathcal L_\theta(\mu_r).
\]
The initial measure $\mu_0=\sigma_0$ has total mass $N$ and is supported in $(-\infty,0]$, so $\mathcal L_\theta(\mu_0)\le N$. The terminal measure is $\mu_H=\sum_i\delta_{c_i}$. Iteration proves the first inequality in \eqref{finite:eq:global-laplace}, and \eqref{finite:eq:psi-hoeffding} proves the second. The variable-length statement follows identically, using the largest interval length in each row.
\end{proof}

The proof includes every contact before advancing a row, so it applies to
support DAGs and distributed pressures without counting force routes.

\subsubsection{Mandatory block mass and a finite-load correction}

At total load $W$, a unit block's weight forces an atom of relative mass
$1/W$ at the midpoint. Retaining it improves the local factor, especially
near the top where $W$ is small.

For $W\ge1$ and $t\ge0$, set
\[
I_W:=\left[\frac1{2W},1-\frac1{2W}\right]
\]
and
\begin{equation}
r_{W,t}(p)
:=e^{-tp}\left(
1+p(e^t-1)-\frac{(e^{t/2}-1)^2}{2W}
\right),
\qquad p\in I_W.
\label{finite:eq:load-sensitive-ratio}
\end{equation}
Define
\begin{equation}
\psi_W(t):=\max_{p\in I_W}r_{W,t}(p).
\label{finite:eq:load-sensitive-factor}
\end{equation}

\begin{proposition}[Sharp load-sensitive factor]\label{reg:F010}
\label{finite:prop:load-sensitive-factor}
Let $\alpha$ and $\beta$ be finite nonnegative measures supported on a common unit interval, with equal total mass $W\ge1$ and equal first moment. Suppose that $\beta$ contains a unit atom at the midpoint of the interval. Then
\begin{equation}
\mathcal L_t(\beta)\le \psi_W(t)\mathcal L_t(\alpha).
\label{finite:eq:load-sensitive-local}
\end{equation}
The factor is optimal. For $t>0$, write
\[
p_t=\frac1t-\frac1{e^t-1},
\qquad
\widehat p_{W,t}
=p_t+\frac1{2W}\tanh\frac t4.
\]
If $p^*_{W,t}$ is the projection of $\widehat p_{W,t}$ onto $I_W$, then
\begin{equation}
\psi_W(t)=r_{W,t}(p^*_{W,t}).
\label{finite:eq:load-sensitive-optimizer}
\end{equation}
Moreover, $\psi_W(t)$ is nondecreasing in $W$,
\[
\psi_1(t)=1,
\qquad
\lim_{W\to\infty}\psi_W(t)=\psi(t),
\]
and
\begin{equation}
1\le \psi_W(t)
\le
\overline\psi_W(t)
:=\psi(t)\exp\left(
-\frac{t}{2W}\tanh\frac t4
\right)
\le\psi(t).
\label{finite:eq:load-sensitive-envelope}
\end{equation}
\end{proposition}

\begin{proof}
On $[0,1]$, write $\beta=\delta_{1/2}+\gamma$ with common mean $p$.
Then $M_0(\gamma)=W-1$ and $M_1(\gamma)=Wp-1/2$, so feasibility is
$p\in I_W$. Jensen and the secant bound give
\[
 \mathcal L_t(\alpha)\ge We^{tp},\qquad
 \mathcal L_t(\beta)\le
 e^{t/2}+W-1+(Wp-\tfrac12)(e^t-1).
\]
Their ratio is \eqref{finite:eq:load-sensitive-ratio}, attained by
$\alpha=W\delta_p$ and the endpoint measure $\gamma$ with those moments.

The logarithm of $r_{W,t}$ is strictly concave on its positive domain.
Its stationary point is $\widehat p_{W,t}$; clipping to $I_W$ proves
\eqref{finite:eq:load-sensitive-optimizer}. Without clipping its value is
$\overline\psi_W(t)$, proving the envelope. After normalization, the
admissible upper laws have midpoint mass at least $1/W$. These classes
increase with $W$, proving monotonicity. Finally $I_1=\{1/2\}$ and the
midpoint constraint vanishes as $W\to\infty$.
\end{proof}

Let $n_r$ be the number of blocks in level $r$, and define the row-tail census
\begin{equation}
T_r:=\sum_{s=r}^{H-1}n_s.
\label{finite:eq:row-tail-census}
\end{equation}
This is also the total force entering level $r$ from below.

\begin{theorem}[Finite-load row correction]\label{reg:F011}
\label{finite:thm:finite-load-row-correction}
Every balanced unit-block stack satisfies, for $t\ge0$,
\begin{equation}
\sum_{i=1}^Ne^{tc_i}
\le
N\prod_{r=0}^{H-1}\psi_{T_r}(t)
\le
N\psi(t)^H
\exp\left(
-a(t)\sum_{r=0}^{H-1}\frac1{T_r}
\right),
\label{finite:eq:load-sensitive-global}
\end{equation}
where
\[
a(t):=\frac t2\tanh\frac t4.
\]
Since every occupied height contains at least one block,
\[
T_r\le N-r,
\]
and hence
\begin{equation}
\sum_{i=1}^Ne^{tc_i}
\le
N\psi(t)^H
\exp\left(
-a(t)\sum_{m=N-H+1}^{N}\frac1m
\right).
\label{finite:eq:finite-load-universal}
\end{equation}
Consequently, if $K_{\cS}(R)=\#\{i:c_i\ge R\}$, then
\begin{equation}
\frac{K_{\cS}(R)}N
\le
\inf_{t>0}
\exp\left(
-tR+H\log\psi(t)
-a(t)\sum_{m=N-H+1}^{N}\frac1m
\right).
\label{finite:eq:finite-load-frontier}
\end{equation}
\end{theorem}

\begin{proof}
The load $W_i$ of a block in row $r$ satisfies $W_i\le T_r$.
Monotonicity in Proposition~\ref{finite:prop:load-sensitive-factor}
therefore gives
\[
 \mathcal L_t(C_r+\sigma_{r+1})
 \le\psi_{T_r}(t)\mathcal L_t(\sigma_r).
\]
Repeat the retained-centre iteration in
\eqref{finite:eq:row-laplace} with factor $\psi_{T_r}(t)\ge1$.
This proves the product bound; \eqref{finite:eq:load-sensitive-envelope}
gives its exponential form. Every occupied height has a block, so
$T_r=N-\sum_{s<r}n_s\le N-r$, giving
\eqref{finite:eq:finite-load-universal}. Exponential Markov inequality
then proves \eqref{finite:eq:finite-load-frontier}.
\end{proof}

The correction retains both depth and finite material. It is lower order
under fixed-density parabolic scaling; the cubic material obstruction will
come from the historical-tail bound.

\subsubsection{The frontier rate}

Define
\begin{equation}
J(v):=\sup_{t>0}\{tv-\log\psi(t)\},
\qquad 0\le v<1.
\label{finite:eq:rate-definition}
\end{equation}
The function $J$ is increasing and convex, with
\begin{equation}
J(v)\ge2v^2,
\qquad
J(v)=2v^2+\frac49v^4+O(v^6)
\quad(v\downarrow0).
\label{finite:eq:rate-gaussian}
\end{equation}
Indeed, $\log\psi(t)=t^2/8-t^4/576+O(t^6)$ at the origin, and Legendre inversion gives the displayed expansion.

\begin{theorem}[Height--frontier theorem]\label{reg:F012}
For every balanced stack of $N$ unit blocks and height at most $H$, and every $0\le R<H$,
\begin{equation}
\boxed{
\frac1N\#\{i:c_i\ge R\}
\le e^{-HJ(R/H)}
\le e^{-2R^2/H}.
}
\label{finite:eq:height-frontier-tail}
\end{equation}
Consequently,
\begin{equation}
\Phi(N,H,k)
\le\sqrt{\frac H2\log\frac Nk}.
\label{finite:eq:height-frontier-inverse}
\end{equation}
Combining this with the classical maximum-overhang theorem gives
\begin{equation}
\Phi(N,H,k)
\le
\min\left\{
H-\frac12,
6N^{1/3}-\frac12,
\sqrt{\frac H2\log\frac Nk}
\right\}.
\label{finite:eq:combined-frontier}
\end{equation}
\end{theorem}

\begin{proof}
If $K$ centres lie at or beyond $R$, then \eqref{finite:eq:global-laplace} gives, for every $\theta>0$,
\[
Ke^{\theta R}
\le\sum_i e^{\theta c_i}
\le N\psi(\theta)^H.
\]
Set $t=\theta$ and optimize to obtain the first inequality in \eqref{finite:eq:height-frontier-tail}. Equation \eqref{finite:eq:psi-hoeffding} gives $J(v)\ge2v^2$, proving the second. If $K\ge k$, rearrangement gives \eqref{finite:eq:height-frontier-inverse}. The geometric bound was proved above, while the maximum-overhang theorem gives right edge at most $6N^{1/3}$ \cite{maximum-overhang}.
\end{proof}

For each fixed $\rho\in(0,1)$,
\begin{equation}
\Phi(N,H,\lceil\rho N\rceil)
\le\sqrt{\frac H2\log\frac1\rho}.
\label{finite:eq:macroscopic-resolved}
\end{equation}
Thus a fixed fraction reaches order $\sqrt H$, while the fraction at
distance $vH$ is at most $e^{-HJ(v)}$.

\begin{proposition}[Bernoulli relative-entropy form]\label{reg:F013}
For $0<v<1$,
\begin{equation}
J(v)
=
\inf_{0\le p\le1-v}
D_{\mathrm{Ber}}(p+v\,\|\,p),
\label{finite:eq:rate-kl}
\end{equation}
where
\[
D_{\mathrm{Ber}}(q\|p)
=q\log\frac qp+(1-q)\log\frac{1-q}{1-p}.
\]
\end{proposition}

\begin{proof}
For a centred Bernoulli law put
$\Lambda_p(t)=\log(1-p+pe^t)-pt$. The local lemma gives
$\log\psi(t)=\max_p\Lambda_p(t)$, hence, for $p\le1-v$,
\[
 J(v)\le\sup_{t\ge0}\{tv-\Lambda_p(t)\}
       =D_{\mathrm{Ber}}(p+v\|p).
\]
For the reverse bound, $\log\psi(t)=t-\log t-1+o(1)$ ensures that the
Legendre maximum is attained at some $t_*>0$. Put
\[
 p_*=\frac1{t_*}-\frac1{e^{t_*}-1},\qquad
 q_*=\frac{p_*e^{t_*}}{1-p_*+p_*e^{t_*}}.
\]
The envelope derivative gives $v=(\log\psi)'(t_*)=q_*-p_*$.
Thus the local maximizing Bernoulli law and the tilt producing displacement
$v$ have the same parameter. Consequently
$J(v)=t_*v-\Lambda_{p_*}(t_*)=D_{\mathrm{Ber}}(p_*+v\|p_*)$.
\end{proof}

\begin{proposition}[Sharp exponential rate in the martingale relaxation]\label{reg:F014}
Let $Q_H(v)$ be the supremum of
\[
\mathbb P(X_H-X_0\ge vH)
\]
over martingales of length $H$ whose one-step conditional support has diameter at most one. Then, for every $0<v<1$,
\begin{equation}
\lim_{H\to\infty}-\frac1H\log Q_H(v)=J(v).
\label{finite:eq:martingale-rate-sharp}
\end{equation}
\end{proposition}

\begin{proof}
The upper bound follows from the same conditional exponential-moment argument as \eqref{finite:eq:height-frontier-tail}. For the reverse inequality, fix $p\le1-v$ and take independent increments $B_j-p$, where $B_j\sim\mathrm{Ber}(p)$. Their conditional range is one, and the binomial large-deviation estimate obtained from Stirling's formula has exponent $D_{\mathrm{Ber}}(p+v\|p)$. Minimize over $p$ and use \eqref{finite:eq:rate-kl}.
\end{proof}

Binary splitting attains the rate in the martingale relaxation. Attainment
by equal-mass physical stacks remains open.

\subsection{Keeping the depth of each block}
Retaining each block's depth sharpens the bound: divide each row inequality
by its accumulated factors, and the live-force terms telescope
(Figure~\ref{finite:fig:depth-absorption}).

\begin{proposition}[Depth-dependent exponential bound]\label{reg:F015}\label{finite:prop:depth-potential}
If block $i$ has row index $d_i-1$, then
\[
 \sum_i\exp\{tc_i-d_i\log\psi(t)\}\le N,\qquad t\ge0.
\]
More generally the denominator for a block in row $r$ is the product of
the valid local comparison factors through row $r$.
\end{proposition}
\begin{proof}
Let $A_r$ and $B_r$ be the Laplace transforms of entering force and absorbed
centre mass in row $r$. The row inequality is
$B_r+A_{r+1}\le p_rA_r$, where $p_r=\psi(t)$, or an appropriate
variable-width or finite-load factor. Put $P_0=1$ and
$P_{r+1}=p_0\cdots p_r$. Division and telescoping give
\[
 \sum_{r=0}^{H-1}\frac{B_r}{P_{r+1}}
 \le A_0\le N,
\]
because terminal live force vanishes and table support lies in the
nonpositive half-line. The stated formula follows. Replacing every depth
by $H$ loses this joint depth-location information.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,every node/.style={font=\small}]
 \node[align=center] at (2.4,5.05) {live support force};
 \node[align=center] at (8,5.05) {centre mass retained after absorption};
 \foreach \r/\y/\den in {0/.7/1,1/2.2/2,2/3.7/3}{
  \filldraw[fill=inkblue!5,draw=inkblue] (.9,\y-.33) rectangle (3.9,\y+.33);
  \node at (2.4,\y) {row $\r$};
  \draw[->,warmorange,thick] (3.9,\y)--(6,\y);
  \fill[warmorange] (6,\y) circle (2.2pt);
  \node[anchor=west] at (6.35,\y)
    {$\displaystyle\frac{\mathcal L_\theta(C_{\r})}{\psi^{\den}}$};
 }
 \draw[->,inkblue,thick] (2.4,-.45)--(2.4,.37);
 \node[left] at (2.4,-.15) {$\sigma_0$};
 \draw[->,inkblue,thick] (2.4,1.03)--(2.4,1.87);
 \node[left] at (2.4,1.45) {$\sigma_1$};
 \draw[->,inkblue,thick] (2.4,2.53)--(2.4,3.37);
 \node[left] at (2.4,2.95) {$\sigma_2$};
 \draw[->,inkblue,thick] (2.4,4.03)--(2.4,4.55);
 \node[right] at (2.4,4.45) {$\sigma_3=0$};
 \node[align=center] at (6,-1.05)
  {$\displaystyle
    \frac{\mathcal L_\theta(C_0)}{\psi}
   +\frac{\mathcal L_\theta(C_1)}{\psi^2}
   +\frac{\mathcal L_\theta(C_2)}{\psi^3}
   \le \mathcal L_\theta(\sigma_0)\le N$};
\end{tikzpicture}
\caption{The depth-dependent potential, illustrated for three rows, with
$\psi=\psi(\theta)$. The row inequality is
$\mathcal L_\theta(C_r)+\mathcal L_\theta(\sigma_{r+1})
\le\psi\mathcal L_\theta(\sigma_r)$. Dividing it by $\psi^{r+1}$ makes
successive live-force terms cancel. Each absorbed centre mass keeps the
factor corresponding to the row in which it stopped. The same cancellation
works for any number of rows, and with the appropriate product of factors
when row lengths or finite loads are retained.}
\label{finite:fig:depth-absorption}
\end{figure}

For example, for any fixed $t>0$ the number of centres satisfying
$c_i\ge u+d_i\log\psi(t)/t$ is at most $Ne^{-tu}$.
This holds across all depths without a union bound. A prescribed row census
gives the corresponding boundary through finite-load products.

The same potential controls averages over selected material. Its cost is
the relative entropy of the selection, and its depth is the selected
material's own mean depth.

\begin{corollary}[Mean depth and relative entropy]\label{reg:F095}
\label{finite:cor:entropy-mean-depth}
For any probability vector $q=(q_1,\ldots,q_N)$ on the blocks, put
\[
 \bar c_q=\sum_iq_ic_i,\qquad \bar d_q=\sum_iq_id_i,\qquad
 D_q=\sum_iq_i\log(Nq_i),
\]
where $0\log0=0$ and $d_i$ is one plus the row index. For every $t>0$,
\begin{equation}\label{finite:eq:entropy-mean-depth}
 t\bar c_q\le D_q+\bar d_q\log\psi(t).
\end{equation}
Writing $x_+=\max(x,0)$, it follows that
\begin{equation}\label{finite:eq:entropy-mean-depth-rate}
 \bar d_qJ\!\left(\frac{(\bar c_q)_+}{\bar d_q}\right)\le D_q,
 \qquad
 (\bar c_q)_+\le\sqrt{\bar d_qD_q/2}.
\end{equation}
In particular, if a set $A$ of $k$ blocks has every centre at least $R>0$,
then $k<N$ and
\begin{equation}\label{finite:eq:selected-depth-frontier}
 \bar d_AJ(R/\bar d_A)\le\log(N/k),\qquad
 \sum_{i\in A}d_i\ge\frac{2kR^2}{\log(N/k)},
 \quad \bar d_A=\frac1k\sum_{i\in A}d_i.
\end{equation}
\end{corollary}
\begin{proof}
Let $u_i=1/N$, $f_i=tc_i-d_i\log\psi(t)$ and
$Z_t=\sum_i u_i e^{f_i}\le1$. The probability vector
$Q_t(i)=u_i e^{f_i}/Z_t$ has positive entries. Expanding relative entropy
gives, including when some $q_i$ vanish,
\[
 t\bar c_q-\bar d_q\log\psi(t)
 =D(q\Vert u)+\log Z_t-D(q\Vert Q_t)\le D_q.
\]
Take the supremum over $t\ge0$ for the rate bound. If $\bar c_q\le0$,
both positive-part assertions are immediate. Otherwise
$\bar c_q<\bar d_q$, by $c_i\le d_i-1/2$, so the argument of $J$ lies
in its stated domain. For $D_q>0$, use $\log\psi(t)\le t^2/8$ and choose
$t=\sqrt{8D_q/\bar d_q}$. If $D_q=0$, sending $t\downarrow0$ instead
gives $\bar c_q\le0$. Uniform weights on $A$ have entropy $\log(N/k)$.
For $k=N$ the positive lower bound $R$ contradicts the base barycentre
equation; for $k<N$, rearrangement proves
\eqref{finite:eq:selected-depth-frontier}.
\end{proof}

For masses $m_i>0$ and a valid depth potential with row products
$P_d(t)=\prod_{r<d}p_r(t)$, the same proof uses $u_i=m_i/\sum_jm_j$ and gives
\[
 t\sum_iq_i(c_i-b)\le D(q\Vert u)+\sum_iq_i\log P_{d_i}(t),
\]
where $b$ bounds the initial support coordinate. This retains variable
widths or the finite-load factors without replacing them by a maximum
height.

Quadratic moment comparisons also enter the classical mass-movement
argument \cite[Lemma~5.6 and Section~5.2]{maximum-overhang}. Retaining
the block's midpoint mass gives a direct bound in terms of the total
vertical material moment.

\begin{proposition}[One-sided material second moment]\label{reg:F097}
\label{finite:prop:material-positive-second-moment}
Consider a finite balanced layered stack whose block lengths are at most
one and whose masses $m_i>0$ act at their midpoints. With the table in
$x\le0$ and $d_i$ one plus the row index,
\begin{equation}\label{finite:eq:material-positive-second-moment}
 \sum_i m_i(c_i)_+^2\le\frac14\sum_i m_i(d_i-1).
\end{equation}
The same inequality holds for a countable locally finite layered
equilibrium with finite table load, zero residual row load at infinity,
and $\sum_i m_id_i<\infty$. For unit masses, $k$ centres at least $R>0$
therefore require
\begin{equation}\label{finite:eq:total-depth-frontier}
 kR^2\le\frac14\sum_i(d_i-1).
\end{equation}
\end{proposition}
\begin{proof}
The convex function $\varphi(y)=y_+^2$ satisfies
\[
 \varphi(y)\le\varphi(x)+\varphi'(x)(y-x)+(y-x)^2,
\]
because $\varphi'$ is $2$-Lipschitz. At a block with incoming measure
$\alpha$, outgoing measure $\beta$, common mass $W$ and common mean $x$,
Jensen for $\alpha$ and this inequality for $\beta$ give
\[
 \int\varphi\,d(\beta-\alpha)
 \le\int(y-x)^2d\beta
 =\int(y-c)^2d\beta-W(x-c)^2\le\frac{W-m}{4}.
\]
The last bound uses $\beta\ge m\delta_c$ and $|y-c|\le1/2$.
Summing over blocks cancels internal forces, while the table contributes
zero. The total outgoing force is
\[
 \sum_i(W_i-m_i)=\sum_{r\ge0}T_{r+1}
                   =\sum_i m_i(d_i-1),
\]
where $T_r$ is the load entering row $r$. This proves the finite case.
For a countable stack, zero residual row load gives
$T_r=\sum_{d_i>r}m_i$. Sum through finitely many rows, discard the
nonnegative terminal force contribution, and pass to the limit by
monotone convergence. All contacts join adjacent rows, as in the geometric
model. The frontier consequence follows by retaining its $k$ terms.
\end{proof}

Retaining the terms with $c_i\ge R$ gives, for every $R>0$,
\begin{equation}\label{finite:eq:material-tail-from-depth}
 \sum_{c_i\ge R}m_i
 \le\frac{1}{4R^2}\sum_i m_i(d_i-1).
\end{equation}
Finite vertical moment permits unbounded reach, as in the opening example,
because the distant part carries vanishing material.

\subsection{Anisotropic and higher-dimensional frontiers}

Projection preserves force and moment balance, so the height theorem extends
to vector equilibria through the directional widths of their footprints.

Let the horizontal space be $\R^d$.  A block $i$ has centre $c_i\in\R^d$ and horizontal footprint $c_i+K_i$, where $K_i\subset\R^d$ is a compact convex body containing the origin.  The lower and upper load measures on the block have equal total mass and equal vector first moment.  For a covector $u\in(\R^d)^*$, write
\begin{equation}
 h_K(u):=\sup_{x\in K}\langle u,x\rangle,
 \qquad
 w_K(u):=h_K(u)+h_K(-u).
\label{finite:eq:convex-width}
\end{equation}
Thus $w_K(u)$ is the length of the projection of $K$ in direction $u$.

For row $r$, let
\begin{equation}
 L_r(u):=\max\{w_{K_i}(u):i\text{ lies in row }r\}.
\label{finite:eq:row-directional-width}
\end{equation}
Let $b(u)$ be an upper bound for the $u$-coordinate of the initial supporting measure on the table.  For the original one-sided table and the rightward covector, $b(u)=0$.

\begin{theorem}[Directional Laplace theorem]\label{reg:F016}
\label{finite:thm:directional-laplace}
For every $u\in(\R^d)^*$ and every $\theta\ge0$,
\begin{equation}
 \sum_{i=1}^N
 \exp\!\bigl(\theta(\langle u,c_i\rangle-b(u))\bigr)
 \le
 N\prod_{r=0}^{H-1}\psi\!\bigl(\theta L_r(u)\bigr).
\label{finite:eq:directional-laplace}
\end{equation}
Consequently, for every $R>0$,
\begin{equation}
 \frac1N\#\{i:\langle u,c_i\rangle\ge b(u)+R\}
 \le
 \inf_{\theta>0}
 \exp\left(
 -\theta R+
 \sum_{r=0}^{H-1}\log\psi(\theta L_r(u))
 \right).
\label{finite:eq:directional-chernoff}
\end{equation}
In particular,
\begin{equation}
 \frac1N\#\{i:\langle u,c_i\rangle\ge b(u)+R\}
 \le
 \exp\left(
 -\frac{2R^2}{\sum_{r=0}^{H-1}L_r(u)^2}
 \right).
\label{finite:eq:directional-gaussian}
\end{equation}
If every row has the same directional width $L>0$, then for $0\le R<HL$,
\begin{equation}
 \frac1N\#\{i:\langle u,c_i\rangle\ge b(u)+R\}
 \le
 \exp\left[-H J\left(\frac{R}{HL}\right)\right].
\label{finite:eq:directional-exact-rate}
\end{equation}
\end{theorem}

\begin{proof}
Project each contact measure by $x\mapsto\langle u,x\rangle$.
The projected loads preserve mass and mean, and their support on block $i$
has length at most $w_{K_i}(u)$. Apply the rowwise iteration with factors
$\psi(\theta L_r(u))$ and initial bound
$\mathcal L_\theta(\sigma_0)\le Ne^{\theta b(u)}$ to obtain
\eqref{finite:eq:directional-laplace}. Exponential Markov inequality gives
\eqref{finite:eq:directional-chernoff}; optimizing the quadratic bound
$\log\psi(t)\le t^2/8$ gives \eqref{finite:eq:directional-gaussian}.
For constant width, substitute $t=\theta L$ and use $J$.
\end{proof}

The ambient dimension enters this bound only through the directional width of the footprint.  When $K$ is centrally symmetric,
\begin{equation}
 w_K(u)=2h_K(u)=2\|u\|_{K^\circ},
\label{finite:eq:polar-width}
\end{equation}
where $K^\circ$ is the polar body.  Thus the terminal centre census is subgaussian in every dual direction, with variance proxy determined by the squared directional widths accumulated over the rows.

\begin{corollary}[Polytopal frontier body]\label{reg:F017}
\label{finite:cor:polytopal-frontier}
Choose covectors $u_1,\ldots,u_m$ and displacements $R_1,\ldots,R_m>0$, and put
\begin{equation}
 Q:=\bigcap_{j=1}^m
 \{x:\langle u_j,x\rangle<b(u_j)+R_j\}.
\label{finite:eq:frontier-polytope}
\end{equation}
Then
\begin{equation}
\frac1N\#\{i:c_i\notin Q\}
\le
\sum_{j=1}^m
\inf_{\theta>0}
\exp\left(
-\theta R_j+
\sum_{r=0}^{H-1}\log\psi(\theta L_r(u_j))
\right).
\label{finite:eq:polytope-union}
\end{equation}
The same statement holds with each summand replaced by the Gaussian expression in \eqref{finite:eq:directional-gaussian}.
\end{corollary}

\begin{proof}
A centre outside $Q$ violates at least one defining half-space.  Apply \cref{finite:thm:directional-laplace} in each direction and use the union bound.
\end{proof}

For a centered axis-parallel box with side lengths $\ell_1,\ldots,\ell_d$,
\begin{equation}
 w_K(u)=\sum_{j=1}^d\ell_j|u_j|.
\label{finite:eq:box-width}
\end{equation}
For an ellipsoid with semi-axes $a_1,\ldots,a_d$,
\begin{equation}
 w_K(u)=2\left(\sum_{j=1}^d a_j^2u_j^2\right)^{1/2}.
\label{finite:eq:ellipsoid-width}
\end{equation}

\begin{problem}[Convex-body frontier]
For a fixed centrally symmetric footprint $K\subset\R^d$, determine the sharp asymptotic body containing all but an $\eps$-fraction of the block centres at height $H$.  Then optimize that body over $K$ under a natural material normalization.  Determine which part of the answer depends only on the width function and which part detects multidimensional contact geometry.
\end{problem}

\subsection{The Paterson--Zwick macroscopic frontier profile}
\label{finite:sec:pz-frontier-profile}

The Paterson--Zwick construction attains the parabolic scales. We need only
its row census; its contact forces are constructed in \cite{maximum-overhang}.

The $d$-stack is assembled from symmetric rows. A $t$-row consists of $t$ contiguous unit blocks centred at
\[
j-\frac{t+1}{2},
\qquad 1\le j\le t.
\]
For $d\ge2$, its row-width multiplicities are
\begin{equation}
q_1=1,
\qquad
q_t=2(t-1)\quad(2\le t<d),
\qquad
q_d=d-1.
\label{finite:eq:pz-row-census}
\end{equation}
Consequently,
\begin{equation}
N_d=1+\frac{d(d-1)(2d-1)}3,
\qquad
H_d=1+(d-1)^2,
\qquad
\text{overhang}=\frac d2.
\label{finite:eq:pz-census}
\end{equation}

\begin{theorem}[Macroscopic profile of the $d$-stack]\label{reg:F018}
Let $K_d(s)$ be the number of blocks in the $d$-stack whose centres are at least $sd$, where $0\le s<\frac12$ is fixed. Then
\begin{equation}
K_d(s)
=d^3\left(\frac13-s+\frac43s^3\right)+O_s(d^2).
\label{finite:eq:pz-tail-count}
\end{equation}
Hence
\begin{equation}
\frac{K_d(s)}{N_d}
\longrightarrow
\rho(s):=\frac12-\frac32s+2s^3.
\label{finite:eq:pz-tail-profile}
\end{equation}
For every fixed $\rho\in(0,\frac12)$, let $s_\rho\in(0,\frac12)$ be the unique solution of
\begin{equation}
\rho=\frac12-\frac32s_\rho+2s_\rho^3.
\label{finite:eq:pz-quantile-equation}
\end{equation}
Then
\begin{equation}
c_{[\lceil\rho N_d\rceil]}
=s_\rho d+O_\rho(1)
=s_\rho\sqrt{H_d}+O_\rho(1)
=s_\rho\left(\frac{3N_d}{2}\right)^{1/3}+O_\rho(1).
\label{finite:eq:pz-quantile}
\end{equation}
\end{theorem}

\begin{proof}
Using \eqref{finite:eq:pz-row-census},
\[
K_d(s)
=\sum_{t=1}^d q_t
\#\left\{1\le j\le t:
 j-\frac{t+1}{2}\ge sd\right\}.
\]
Write $t=ud$. Uniformly away from the endpoint $s=1/2$, the inner count is
\[
d\left(\frac u2-s\right)_++O(1),
\]
and $q_t=2ud+O(1)$ except for the top-width term, whose total contribution is $O(d^2)$. The Riemann sum therefore gives
\[
\frac{K_d(s)}{d^3}
\longrightarrow
\int_{2s}^{1}2u\left(\frac u2-s\right)du
=\frac13-s+\frac43s^3.
\]
Since $N_d=\frac23d^3+O(d^2)$, this proves \eqref{finite:eq:pz-tail-profile}. The derivative $\rho'(s)=-\frac32+6s^2$ is negative on every compact subinterval of $[0,1/2)$, so inversion of the tail estimate gives \eqref{finite:eq:pz-quantile}. The remaining equivalences follow from \eqref{finite:eq:pz-census}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,every node/.style={font=\small}]
 \begin{scope}[shift={(2.3cm,0)},x=.65cm,y=.18cm]
  \node[align=center] at (0,22) {$d=5$: the row census\\grouped by width};
  \foreach \t/\r in {1/0,2/1,2/2,3/3,3/4,3/5,3/6,4/7,4/8,4/9,4/10,4/11,4/12,5/13,5/14,5/15,5/16}{
   \foreach \j in {1,...,\t}{
    \pgfmathsetmacro{\cx}{\j-(\t+1)/2}
    \pgfmathtruncatemacro{\inTail}{\cx>=1.25?1:0}
    \ifnum\inTail=1
     \filldraw[fill=warmorange!30,draw=quietgray,line width=.3pt]
       (\cx-.5,\r) rectangle (\cx+.5,\r+.86);
    \else
     \filldraw[fill=inkblue!6,draw=quietgray,line width=.3pt]
       (\cx-.5,\r) rectangle (\cx+.5,\r+.86);
    \fi
    \fill[quietgray] (\cx,\r+.43) circle[radius=.45pt];
   }
  }
  \draw[warmorange,dashed] (1.25,-.5)--(1.25,17.4);
  \node[below] at (1.25,-.8) {$sd=5/4$};
  \node[left] at (-2.9,.4) {$q_1=1$};
  \node[left] at (-2.9,1.9) {$q_2=2$};
  \node[left] at (-2.9,4.9) {$q_3=4$};
  \node[left] at (-2.9,9.9) {$q_4=6$};
  \node[left] at (-2.9,14.9) {$q_5=4$};
 \end{scope}
 \begin{scope}[shift={(9cm,0)},x=6cm,y=2cm]
  \node[align=center] at (0,1.98)
    {Limiting density of $c_i/d$\\$f(x)=\frac32-6x^2$};
  \path[fill=warmorange!25] (.25,0)
   plot[domain=.25:.5,samples=61] (\x,{1.5-6*\x*\x})
   --(.5,0)--cycle;
  \draw[->,quietgray] (-.55,0)--(.58,0) node[right] {$x$};
  \draw[->,quietgray] (-.5,0)--(-.5,1.7);
  \draw[inkblue,thick,domain=-.5:.5,samples=101]
    plot (\x,{1.5-6*\x*\x});
  \draw[warmorange,dashed] (.25,0)--(.25,1.125);
  \node[below] at (-.5,0) {$-1/2$};
  \node[below] at (0,0) {$0$};
  \node[below] at (.25,0) {$s=1/4$};
  \node[below] at (.5,0) {$1/2$};
  \node[left] at (-.5,1.5) {$3/2$};
  \node[align=center,warmorange] at (.31,.39) {$\rho(s)$};
 \end{scope}
\end{tikzpicture}
\caption{Counting centres in the Paterson--Zwick construction. The left panel
shows its width multiplicities for $d=5$, with blocks selected by their centre
coordinate. Grouping rows by width is sufficient for this census. After
scaling horizontal coordinates by $d$ and dividing counts by $N_d$, the
limiting density is $\frac32-6x^2$ on $[-1/2,1/2]$. Its right-tail integral
is $\rho(s)=\frac12-\frac32s+2s^3$. The density vanishes linearly at the tip,
which gives the quadratic cap law $\rho(1/2-u)=3u^2-2u^3$.}
\label{finite:fig:pz-profile}
\end{figure}

Near the physical tip, write $s=\frac12-u$. Then
\begin{equation}
\rho(s)=3u^2-2u^3.
\label{finite:eq:pz-tip-cap}
\end{equation}
The linearly vanishing edge density produces the quadratic cap in
Figure~\ref{finite:fig:pz-profile}. Thus $N\asymp R^3$ and $H\asymp R^2$
at every fixed frontier density below one half. The next results resolve
the smaller caps.

\begin{corollary}[Submacroscopic saturation of the parabolic stack]\label{reg:F019}
\label{finite:cor:pz-submacroscopic}
Let $k_d$ be any integer sequence with
\[
1\le k_d=o(N_d).
\]
Then the $k_d$th rightmost centre in the $d$-stack satisfies
\begin{equation}
\frac{c_{[k_d]}}d\longrightarrow\frac12.
\label{finite:eq:pz-submacroscopic}
\end{equation}
Thus every submacroscopic frontier, from one block through $N_d^\alpha$ blocks for any fixed $\alpha<1$, reaches the same leading horizontal scale as the tip.
\end{corollary}

\begin{proof}
The physical overhang is $d/2$, so every centre is at most $d/2-1/2$. Conversely, fix $u\in(0,1/2)$. By \eqref{finite:eq:pz-tip-cap}, a positive fraction $3u^2-2u^3$ of all blocks have centre at least $(1/2-u)d$, up to a lower-order error. Since $k_d/N_d\to0$, the $k_d$th centre eventually lies beyond that threshold. Let $u\downarrow0$.
\end{proof}

\begin{theorem}[integer caps of the $d$-stack]\label{reg:F020}
\label{finite:thm:pz-exact-cap}
Let
\[
c_{\max}(d):=\frac{d-1}{2}
\]
be the rightmost block-centre coordinate in the Paterson--Zwick $d$-stack.  For an integer $m\ge0$ satisfying $2m\le d-2$, let
\[
K_d^{\rm cap}(m)
:=\#\{i:c_i\ge c_{\max}(d)-m\}.
\]
Then
\begin{equation}
K_d^{\rm cap}(m)
=
\frac{(m+1)(6dm+3d-4m^2-11m-3)}{3}.
\label{finite:eq:pz-exact-cap}
\end{equation}
Equivalently,
\begin{equation}
K_d^{\rm cap}(m)
=2dm^2+3dm+d-\frac43m^3-5m^2-\frac{14}{3}m-1.
\label{finite:eq:pz-exact-cap-expanded}
\end{equation}
In particular, the rightmost centre occurs with multiplicity $d-1$.
\end{theorem}

\begin{proof}
Write the row width as $d-h$.  Its rightmost centre is
\[
c_{\max}(d)-\frac h2.
\]
For $0\le h\le2m$, one such row contributes
\[
\left\lfloor m-\frac h2\right\rfloor+1
\]
blocks to the cap, and rows with $h>2m$ contribute none.  There are $d-1$ rows of width $d$.  For $1\le j\le m$, the two deficits $h=2j-1$ and $h=2j$ each contribute $m-j+1$ blocks per row, while their row multiplicities sum to
\[
2(d-2j)+2(d-2j-1)=4d-8j-2.
\]
Therefore
\[
K_d^{\rm cap}(m)
=(d-1)(m+1)
 +\sum_{j=1}^{m}(m-j+1)(4d-8j-2).
\]
Evaluating the arithmetic sums gives \eqref{finite:eq:pz-exact-cap} and \eqref{finite:eq:pz-exact-cap-expanded}.  Setting $m=0$ gives $d-1$.
\end{proof}

\begin{corollary}[Submacroscopic cap regimes]\label{reg:F021}
\label{finite:cor:pz-cap-regimes}
Let $k_d=o(d^3)$ and let $c_{[k_d]}$ be the $k_d$th rightmost centre of the $d$-stack.
\begin{enumerate}[label=(\alph*)]
\item If $k_d=o(d)$, then eventually
\[
c_{[k_d]}=c_{\max}(d).
\]
\item If $d=o(k_d)$, then
\begin{equation}
c_{[k_d]}
=c_{\max}(d)
-(1+o(1))\sqrt{\frac{k_d}{2d}}.
\label{finite:eq:pz-sparse-cap-quantile}
\end{equation}
\end{enumerate}
Hence the cap changes from a discrete right-edge plateau to a growing quadratic boundary layer at
\[
k\asymp d\asymp N_d^{1/3}.
\]
\end{corollary}

\begin{proof}
The first assertion follows from $K_d^{\rm cap}(0)=d-1$.  For the second, let $m_d$ be the least integer with $K_d^{\rm cap}(m_d)\ge k_d$.  Since $k_d/d\to\infty$ and $k_d/d^3\to0$, the formula implies
\[
m_d\to\infty,
\qquad
\frac{m_d}{d}\to0,
\qquad
K_d^{\rm cap}(m_d)=2dm_d^2(1+o(1)).
\]
Minimality places the centre deficit in $(m_d-1,m_d]$, which proves \eqref{finite:eq:pz-sparse-cap-quantile}.  Finally, $N_d\sim\frac23d^3$.
\end{proof}

\section{Historical tails and material frontiers}
\label{finite:chap:material}
Placing a fixed positive fraction of the material at distance $R$ requires
order $R^3$ blocks, as attained by the parabolic construction. To prove this,
we retain both the force crossing an intermediate cut and the mass already
absorbed at block centres. The classical transport inequality then bounds
the census, and optimizing successive thresholds gives the material frontier.

\subsection{Historical tails and the material side}

The classical mass-movement argument counts the local moves required to
create a remote tail.

For a sequence of distributions $(\mu_j)$, define the historical tails
\[
M_{>}(r):=\max_j\mu_j((r,\infty)),
\qquad
M_{\ge}(r):=\max_j\mu_j([r,\infty)).
\]
A unit-interval move sequence is \emph{weight-constrained} when the number of moves centred in $(r,\infty)$ is at most $M_{>}(r)$ for every $r$. This is the abstraction produced by ordering unit-weight blocks in the classical proof \cite{maximum-overhang}.

\begin{proposition}[Historical-tail recursion]\label{reg:F022}
Suppose a weight-constrained move sequence starts with no mass to the right of $r$ and satisfies $M_{>}(r)\le m$. Then, for every $d>1$,
\begin{equation}
M_{\ge}(r+d)
\le
\frac{m^{5/3}}
{3^{1/3}(d-\frac12)^2}.
\label{finite:eq:historical-tail-recursion}
\end{equation}
\end{proposition}

\begin{proof}
Put $y=M_{\ge}(r+d)$. Theorem~5.11 of \cite{maximum-overhang} and the
weight constraint give
\[
 \sqrt3\left(\frac ym\right)^{3/2}(d-\tfrac12)^3
 \le\#\{\text{moves centred beyond }r+\tfrac12\}
 \le M_>(r+\tfrac12)\le m.
\]
Solving for $y$ proves the claim. At $y=m$, apply the transport theorem
to smaller target fractions and pass to the limit.
\end{proof}

To apply this move count to block centres, retain the unit mass absorbed
at each processed block. This is the same bookkeeping used in the rowwise
Laplace bound of Theorem~\ref{reg:F009}, now with the cut advanced by one
block at a time. The
retained centre atoms let the final distribution count material, while
the historical maximum records how much mass was available earlier.

\begin{proposition}[Cut-census identity]\label{reg:F023}
\label{finite:prop:centre-census-embedding}
Let $\cS$ be a balanced stack of $N$ unit blocks, ordered by a linear extension of the support order, with centres $c_1,\ldots,c_N$.  Let $F_j$ be the nonnegative force distribution crossing the slice after the first $j$ blocks have been processed, so $F_0$ is supported on $(-\infty,0]$ and $F_N=0$.  There is a weight-constrained sequence of $N$ unit-interval moves generating distributions $\mu_0,\ldots,\mu_N$ such that, for every $0\le j\le N$,
\begin{equation}
\mu_j
=F_j+\sum_{i=1}^{j}\delta_{c_i}.
\label{finite:eq:cut-census-identity}
\end{equation}
Consequently,
\begin{equation}
M_0(\mu_j)=N,
\qquad
\mu_0((0,\infty))=0,
\qquad
\mu_N=\sum_{i=1}^{N}\delta_{c_i},
\label{finite:eq:centre-census-terminal}
\end{equation}
and, for every Borel set $A\subset\R$,
\begin{equation}
\mu_j(A)=F_j(A)+\#\{i\le j:c_i\in A\}.
\label{finite:eq:cut-census-setwise}
\end{equation}
In particular, for every $R\in\R$,
\begin{equation}
\#\{i:c_i\ge R\}
\le M_{\ge}(R)
\label{finite:eq:centre-census-historical}
\end{equation}
for this sequence.
\end{proposition}

\begin{proof}
Process blocks from their supports upward. Just before block $j$ is processed,
all its lower supporting forces cross the current cut. Write
\[
 F_{j-1}=\lambda_j^-+G_j,
\]
where $G_j$ consists of the other forces crossing that cut. Processing the
block replaces $\lambda_j^-$ by its outgoing contact forces, so
\[
 F_j=G_j+\sum_{u:u/j}\lambda_{uj}.
\]
Instead perform the mass-preserving replacement
\[
 \lambda_j^-\longmapsto
 \delta_{c_j}+\sum_{u:u/j}\lambda_{uj}.
\]
Its support lies in the unit footprint of block $j$, and local equilibrium
preserves total mass and first moment. Keep the previously added centre atoms
as a distinguished submeasure that subsequent moves leave fixed. Starting
from $\mu_0=F_0$, induction gives
\[
 \mu_j=F_j+\sum_{i\le j}\delta_{c_i}.
\]
This is the ordinary-move version of the lossy-move construction in
\cite[Lemmas~4.11 and~4.13]{maximum-overhang}.

There are $N-j$ units of live load at the cut, so $\mu_j$ always has mass $N$.
At the final cut the live load is zero, leaving precisely the centre census.
For each $r$, the number of moves centred in $(r,\infty)$ is
$\#\{i:c_i>r\}=\mu_N((r,\infty))$, which is at most the historical tail
$M_>(r)$. This proves the weight constraint. Evaluation on a Borel set gives
\eqref{finite:eq:cut-census-setwise}, and taking the terminal cut gives
\eqref{finite:eq:centre-census-historical}.
\end{proof}

The two terms retain the remaining force and the material already spent.
Their common historical tail gives the following frontier bounds.

\subsection{Material frontier bounds}

For a stack $\cS$, write
\[
K_{\cS}(R):=\#\{i:c_i\ge R\}.
\]

\begin{theorem}[One-scale material frontier]\label{reg:F024}
\label{finite:thm:one-scale-material-frontier}
Every balanced $N$-block stack satisfies, for $R>1$,
\begin{equation}
K_{\cS}(R)
\le
\frac{N^{5/3}}{3^{1/3}(R-\frac12)^2}.
\label{finite:eq:one-scale-material-tail}
\end{equation}
Equivalently, for $1\le k<N$,
\begin{equation}
\Phi(N,H,k)
\le
\frac12+3^{-1/6}N^{5/6}k^{-1/2}.
\label{finite:eq:one-scale-material-quantile}
\end{equation}
If a fraction $\rho$ of all block centres lies at or beyond $R>1$, then necessarily
\begin{equation}
N\ge \sqrt3\,\rho^{3/2}(R-\tfrac12)^3.
\label{finite:eq:fixed-density-material-lower}
\end{equation}
\end{theorem}

\begin{proof}
Apply the cut-census identity and \eqref{finite:eq:historical-tail-recursion}
with $r=0$, $m=N$ and $d=R$. Rearranging the resulting tail bound gives
the quantile and fixed-density bounds. The endpoint tail fraction one is
covered by the limit in the preceding proposition.
\end{proof}

A single use of \eqref{finite:eq:historical-tail-recursion} is weak when $k$ is small. Iterating through a descending sequence of historical tail thresholds restores the cubic tip scale and produces a continuous frontier-density envelope.

\begin{theorem}[Multiscale material frontier]\label{reg:F025}
\label{finite:thm:multiscale-material-frontier}
Let
\[
N=m_0>m_1>\cdots>m_s=k\ge1,
\qquad s\ge1.
\]
Then every balanced $N$-block stack satisfies
\begin{equation}
\boxed{
\Phi(N,H,k)
\le
\frac{s}{2}
+3^{-1/6}\sum_{i=1}^{s}
 m_{i-1}^{5/6}m_i^{-1/2}.
}
\label{finite:eq:multiscale-material-frontier}
\end{equation}
Define the material Bellman envelope
\begin{equation}
\mathfrak M(N,k)
:=
\inf_{\substack{s\ge1\\N=m_0>\cdots>m_s=k}}
\left\{
\frac{s}{2}
+3^{-1/6}\sum_{i=1}^{s}
 m_{i-1}^{5/6}m_i^{-1/2}
\right\}.
\label{finite:eq:material-bellman-envelope}
\end{equation}
Then $\Phi(N,H,k)\le\mathfrak M(N,k)$ for $k<N$.
\end{theorem}

\begin{proof}
Fix $0<\delta<k$ and set
\[
\widetilde m_i=m_i\quad(0\le i<s),
\qquad
\widetilde m_s=k-\delta.
\]
Set $r_0=0$ and
\begin{equation}
r_i-r_{i-1}
=
\frac12+3^{-1/6}
\widetilde m_{i-1}^{5/6}\widetilde m_i^{-1/2}.
\label{finite:eq:multiscale-distance-step}
\end{equation}
Every increment exceeds one because the unperturbed thresholds are at least
one, and the final perturbation enlarges the last increment.

Starting from $M_>(r_0)\le N$, apply \eqref{finite:eq:historical-tail-recursion} successively with current tail bound $\widetilde m_{i-1}$. The choice \eqref{finite:eq:multiscale-distance-step} gives
\[
M_{\ge}(r_i)\le\widetilde m_i,
\qquad
M_>(r_i)\le\widetilde m_i.
\]
The final tail is strictly smaller than $k$, resolving possible ties at the
$k$th centre. Let $\delta\downarrow0$, then take the infimum over thresholds.
\end{proof}

For $\rho=k/N\in(0,1)$, equal ratios $m_i=N\rho^{i/s}$ give the explicit bound
\begin{equation}
\Phi(N,H,k)
\le
\frac{s}{2}
+3^{-1/6}N^{1/3}
\rho^{-1/(2s)}
\frac{1-\rho^{1/3}}{1-\rho^{1/(3s)}}
\label{finite:eq:equal-ratio-material-bound}
\end{equation}
for every integer $s\ge1$, with the one-scale bound recovered at $s=1$.

\subsection{Calibration and the ratio 27/125}

Let
\begin{equation}
q_*:=\left(\frac35\right)^3=\frac{27}{125},
\qquad
C_*:=\frac{5^{5/2}}{2\,3^{5/3}}.
\label{finite:eq:qstar-cstar}
\end{equation}

\begin{proposition}[Bellman calibration]\label{reg:F026}
\label{finite:prop:bellman-calibration}
For every $0<y<x$,
\begin{equation}
3^{-1/6}x^{5/6}y^{-1/2}
\ge
C_*\bigl(x^{1/3}-y^{1/3}\bigr),
\label{finite:eq:local-bellman-calibration}
\end{equation}
with equality if and only if $y/x=q_*$. Consequently, every threshold decomposition in \eqref{finite:eq:material-bellman-envelope} has homogeneous cost at least
\begin{equation}
C_*\bigl(N^{1/3}-k^{1/3}\bigr).
\label{finite:eq:global-bellman-calibration}
\end{equation}
If $k/N=q_*^s$, the geometric thresholds $m_i=q_*^iN$ attain equality in the homogeneous part and give
\begin{equation}
\Phi(N,H,k)
\le
\frac{s}{2}
+C_*\bigl(N^{1/3}-k^{1/3}\bigr).
\label{finite:eq:qstar-lattice-bound}
\end{equation}
Within the threshold-decomposition bound \eqref{finite:eq:multiscale-material-frontier}, the homogeneous cost cannot have a leading coefficient below $C_*$.
\end{proposition}

\begin{proof}
With $q=y/x$, the ratio of the two sides' homogeneous factors is
$3^{-1/6}q^{-1/2}/(1-q^{1/3})$. It diverges at both endpoints and has
its unique minimum at $q^{1/3}=3/5$, with value $C_*$. Summing
\eqref{finite:eq:local-bellman-calibration} telescopes. Equality at every
stage gives the geometric construction and proves the optimal coefficient
within this threshold scheme.
\end{proof}

The same ratio is the unique fixed point of the Euler--Lagrange equations for the homogeneous threshold problem.

\begin{proposition}[Interior threshold equation]\label{reg:F027}
Fix the number of stages $s$ and the endpoints $m_0=N$, $m_s=k$. At every interior stationary point of
\[
\sum_{i=1}^s m_{i-1}^{5/6}m_i^{-1/2},
\]
the ratios $q_i=m_i/m_{i-1}$ satisfy
\begin{equation}
q_{i+1}=\frac{25}{9}q_i^{5/3}
\qquad(1\le i<s).
\label{finite:eq:threshold-euler-map}
\end{equation}
Its unique fixed point in $(0,1)$ is $q_*=27/125$.
\end{proposition}

\begin{proof}
The derivative at $m_i$ is
\[
 -\tfrac12m_{i-1}^{5/6}m_i^{-3/2}
 +\tfrac56m_i^{-1/6}m_{i+1}^{-1/2}=0.
\]
Rearrangement gives $m_{i+1}=(25/9)m_i^{8/3}m_{i-1}^{-5/3}$ and hence
the ratio recurrence. Its fixed point is $(3/5)^3$.
\end{proof}

The classical ratio $27/125$ is therefore also the fixed ratio of the
material-tail Bellman problem.

For $\rho\in(0,1)$, define the normalized homogeneous envelope
\begin{equation}
\mathfrak a(\rho)
:=3^{-1/6}
\inf_{\substack{s\ge1\\1=x_0>\cdots>x_s=\rho}}
\sum_{i=1}^s x_{i-1}^{5/6}x_i^{-1/2}.
\label{finite:eq:normalized-material-envelope}
\end{equation}
The Euler equation can be solved explicitly, which reduces this continuous threshold optimization to a discrete minimum over the number of stages.

\begin{theorem}[fixed-stage material optimizer]\label{reg:F028}
\label{finite:thm:exact-material-optimizer}
Let
\[
\gamma:=\frac53,
\qquad
G_s:=\sum_{j=0}^{s-1}\gamma^j
=\frac32(\gamma^s-1).
\]
For $s\ge1$ and $1\le i\le s$, define
\begin{equation}
q_i^{(s)}(\rho)
:=q_*
\left(\frac{\rho}{q_*^s}\right)^{\gamma^{i-1}/G_s}.
\label{finite:eq:stationary-ratios}
\end{equation}
Call $s$ admissible for $\rho$ when every $q_i^{(s)}(\rho)$ lies in $(0,1)$, and set
\[
x_0^{(s)}=1,
\qquad
x_i^{(s)}=\prod_{j=1}^{i}q_j^{(s)}(\rho),
\]
\begin{equation}
A_s(\rho)
:=3^{-1/6}
\sum_{i=1}^s
\bigl(x_{i-1}^{(s)}\bigr)^{5/6}
\bigl(x_i^{(s)}\bigr)^{-1/2}.
\label{finite:eq:fixed-stage-material-cost}
\end{equation}
Then, for $1\le k<N$ and $\rho=k/N$,
\begin{equation}
\mathfrak M(N,k)
=
\min_{\substack{s\ge1\\s\text{ admissible}}}
\left\{\frac s2+N^{1/3}A_s(\rho)\right\}.
\label{finite:eq:exact-finite-material-envelope}
\end{equation}
Moreover,
\begin{equation}
\boxed{
\mathfrak a(\rho)
=
\min_{\substack{s\ge1\\s\text{ admissible}}}A_s(\rho).
}
\label{finite:eq:exact-normalized-envelope}
\end{equation}
For every admissible $s$, the displayed threshold sequence is the unique minimizer among all $s$-stage sequences with the prescribed endpoints. Both minima are attained. Every admissible stage count satisfies
\begin{equation}
s<\frac{\log(1/\rho)}{\log(1/q_*)}+\frac52,
\label{finite:eq:admissible-stage-bound}
\end{equation}
so the discrete search is finite. If $\rho=q_*^s$, all stationary ratios equal $q_*$ and
\[
\mathfrak a(\rho)=C_*(1-\rho^{1/3}).
\]
\end{theorem}

\begin{proof}
Fix $s$ and put $z_i=\log x_i$, with $z_0=0$ and $z_s=\log\rho$. Apart from the constant $3^{-1/6}$, the objective is
\[
F_s(z_1,\ldots,z_{s-1})
=
\sum_{i=1}^s
\exp\left(\frac56z_{i-1}-\frac12z_i\right).
\]
It is strictly convex: if a direction annihilates every affine form in the sum, then the recurrence $d_i=(5/3)d_{i-1}$ together with $d_0=d_s=0$ forces every $d_i=0$. Hence an interior stationary point is the unique fixed-stage minimum.

The stationary equations are \eqref{finite:eq:threshold-euler-map}. In logarithmic form they read
\[
\log q_{i+1}-\log q_*
=\gamma(\log q_i-\log q_*).
\]
Therefore
\[
\log q_i
=\log q_*+\gamma^{i-1}(\log q_1-\log q_*).
\]
The endpoint condition $\prod_iq_i=\rho$ determines $q_1$ and gives \eqref{finite:eq:stationary-ratios}. Since admissibility implies $q_s<1$,
\[
\log q_*+\frac{\gamma^{s-1}}{G_s}
\log\left(\frac{\rho}{q_*^s}\right)<0.
\]
Writing $L=\log(1/q_*)$ and using
\[
\frac{G_s}{\gamma^{s-1}}
=\sum_{j=0}^{s-1}\gamma^{-j}<\frac1{1-\gamma^{-1}}=\frac52
\]
gives \eqref{finite:eq:admissible-stage-bound}.

For a fixed stage count, the closed monotone simplex has a minimizer. If two consecutive thresholds coincide, deleting one repeated threshold removes a positive summand and preserves the endpoints. Such a boundary point therefore cannot minimize over all stage counts. Finally, every summand is at least $\rho^{1/3}$, so an $s$-stage cost is at least $3^{-1/6}s\rho^{1/3}$. Only finitely many stage counts can beat the one-stage cost. Since the half-step term is constant at fixed $s$ and decreases when a repeated threshold is deleted, the same argument applies to both $\mathfrak M$ and $\mathfrak a$. Their minima are attained at admissible stationary sequences. The final assertion follows from \cref{finite:prop:bellman-calibration}.
\end{proof}

\begin{corollary}[Closed fixed-stage cost and sparse limit]\label{reg:F029}
\label{finite:cor:closed-material-cost}
For every admissible stage count $s$,
\begin{equation}
A_s(\rho)
=
C_*\left(1-\left(\frac35\right)^s\right)
\left(\frac{\rho}{q_*^s}\right)^{-1/(2G_s)}.
\label{finite:eq:closed-fixed-stage-cost}
\end{equation}
After extending $\mathfrak a(1)=0$, the homogeneous envelope satisfies the Bellman equation
\begin{equation}
\mathfrak a(\rho)
=
\inf_{\rho\le q<1}
\left\{
3^{-1/6}q^{-1/2}
+q^{1/3}\mathfrak a(\rho/q)
\right\}.
\label{finite:eq:material-bellman-equation}
\end{equation}
Moreover,
\begin{equation}
\lim_{\rho\downarrow0}\mathfrak a(\rho)=C_*.
\label{finite:eq:sparse-material-limit}
\end{equation}
If $k_N/N\to0$ and $\log(N/k_N)=o(N^{1/3})$, then
\begin{equation}
\frac{\mathfrak M(N,k_N)}{N^{1/3}}\longrightarrow C_*.
\label{finite:eq:finite-sparse-material-limit}
\end{equation}
In particular, this holds for every fixed positive integer $k_N=k$.
\end{corollary}

\begin{proof}
For the stationary stage costs $\tau_i=x_{i-1}^{5/6}x_i^{-1/2}$,
the Euler equation gives $\tau_{i+1}=(3/5)\tau_i$.
Sum this geometric progression from
$\tau_1=(q_1^{(s)})^{-1/2}$ to obtain
\eqref{finite:eq:closed-fixed-stage-cost}.

Split any threshold sequence at its first ratio $q$. Its first cost is
$3^{-1/6}q^{-1/2}$ and its remaining cost has scale $q^{1/3}$.
Conversely concatenate a first ratio with an approximating tail sequence;
this proves the Bellman equation.

Calibration gives $\mathfrak a(\rho)\ge C_*(1-\rho^{1/3})$.
For the matching limit, repeat $q_*$ until a final ratio in $[q_*,1)$
remains. The calibrated bulk tends to $C_*$ and the last cost vanishes.
There are $O(\log(N/k_N))$ stages, so the half-step cost is
$o(N^{1/3})$ under the stated hypothesis. This proves both sparse limits.
\end{proof}

The same calculation works for general homogeneous exponents.
\begin{proposition}[General homogeneous cascades]\label{reg:F030}
Let $a>b>0$, $p=a-b$, $c_1>0$, and $0<\rho<1$. Define
\[
 q_0=(b/a)^{1/p},\quad
 C_1=\frac{c_1a}{p}(a/b)^{b/p},\quad
 \gamma_1=a/b,\quad G_s^{(1)}=\sum_{j=0}^{s-1}\gamma_1^j.
\]
The sharp calibration is
\[
 c_1x^ay^{-b}\ge C_1(x^p-y^p).
\]
For the cascade $c_1\sum_{i=1}^s x_{i-1}^ax_i^{-b}$ with
$x_0=1$, $x_s=\rho$ and decreasing thresholds, the unique interior
optimizer, whenever admissible, has
\[
 \frac{x_i}{x_{i-1}}
 =q_0\left(\frac{\rho}{q_0^s}\right)^{\gamma_1^{i-1}/G_s^{(1)}},
 \qquad
 A_s^{(1)}(\rho)=C_1(1-\gamma_1^{-s})
 \left(\frac{\rho}{q_0^s}\right)^{-b/G_s^{(1)}}.
\]
\end{proposition}
\begin{proof}
Minimize $c_1q^{-b}/(1-q^p)$ to obtain $q_0$ and $C_1$.
In logarithmic thresholds, the objective is a sum of exponentials of
linear forms. Its Hessian is positive definite: a null direction with
fixed endpoints would satisfy $av_{i-1}-bv_i=0$ at every stage, forcing
all its coordinates to vanish. If $\tau_i=x_{i-1}^ax_i^{-b}$, stationarity
therefore gives the unique minimum through
$a\tau_{i+1}=b\tau_i$. The corresponding ratio recurrence is
$q_{i+1}=\gamma_1^{1/b}q_i^{\gamma_1}$. Solving it in logarithms and
imposing $\prod_iq_i=\rho$ gives the displayed ratios. Summing the
geometrically decreasing stage costs gives the value.
\end{proof}

Deleting repeated thresholds and using the stage bound $c_1\rho^p$ again
reduces the unrestricted problem to finitely many interior candidates.
Under $s=x^p$, the control exponent is $\beta=b/p$ and its calibrated ratio
is $\beta/(\beta+1)=b/a$, also the dual contraction factor below.

\subsection{A coupled height--material recursion}

The height theorem bounds how many block centres lie beyond a threshold,
and hence how many moves the material argument may use there.

For a stack $\cS$, write
\[
Q_{\cS}(x):=\#\{i:c_i>x\}.
\]
For $x\ge0$, define the universal height census
\begin{equation}
\mathcal Q^{\rm ht}_{N,H}(x)
:=
\begin{cases}
N\exp\!\left[-HJ(x/H)\right],&0\le x<H,\\
0,&x\ge H.
\end{cases}
\label{finite:eq:height-census-budget}
\end{equation}
Then $Q_{\cS}(x)\le\mathcal Q^{\rm ht}_{N,H}(x)$.  If the row-tail census $(T_r)$ is known, the sharper absorption-aware budget
\begin{equation}
\mathcal Q_{(T_r)}^{\rm abs}(x)
:=
\inf_{t>0}
N e^{-tx}\prod_{r=0}^{H-1}\psi_{T_r}(t)
\label{finite:eq:absorption-census-budget}
\end{equation}
may be used instead, by \cref{finite:thm:finite-load-row-correction}.

\begin{theorem}[Height-aware historical-tail recursion]\label{reg:F031}
\label{finite:thm:coupled-historical-tail}
Consider the centre-census move sequence of a balanced $N$-block stack of height at most $H$.  Suppose $r\ge0$, the initial distribution has no mass to the right of $r$, and
\[
M_>(r)\le m.
\]
Let $U(x)$ be any upper bound for $Q_{\cS}(x)$.  Then, for every $d>1$,
\begin{equation}
M_{\ge}(r+d)
\le
\frac{m}{3^{1/3}(d-\frac12)^2}
\left(
\min\{m,U(r+\tfrac12)\}
\right)^{2/3}.
\label{finite:eq:coupled-historical-tail}
\end{equation}
In particular, one may take $U=\mathcal Q^{\rm ht}_{N,H}$, or the row-census bound \eqref{finite:eq:absorption-census-budget} when the row data are retained.
\end{theorem}

\begin{proof}
In the proof of \eqref{finite:eq:historical-tail-recursion}, each move is now
centred at a block centre. The available move count is therefore bounded
by both $m$ and $U(r+\tfrac12)$, giving
\[
 \sqrt3\left(\frac ym\right)^{3/2}(d-\tfrac12)^3
 \le\min\{m,U(r+\tfrac12)\},\qquad y=M_{\ge}(r+d).
\]
Rearrange and pass to smaller target masses at the endpoint cases.
\end{proof}

The minimum combines the historical mass with the census of blocks far
enough right to move it.

\begin{theorem}[Coupled threshold envelope]\label{reg:F032}
\label{finite:thm:coupled-threshold-envelope}
Fix thresholds
\[
N=m_0>m_1>\cdots>m_s=k\ge1.
\]
Set $r_0=0$, and recursively define
\begin{equation}
b_i:=\min\left\{
 m_{i-1},
 \mathcal Q^{\rm ht}_{N,H}(r_{i-1}+\tfrac12)
\right\},
\label{finite:eq:coupled-budget-step}
\end{equation}
\begin{equation}
r_i-r_{i-1}
:=
\max\left\{
1,
\frac12+3^{-1/6}
 m_{i-1}^{1/2}b_i^{1/3}m_i^{-1/2}
\right\}.
\label{finite:eq:coupled-distance-step}
\end{equation}
Then
\begin{equation}
\Phi(N,H,k)\le r_s.
\label{finite:eq:coupled-threshold-bound}
\end{equation}
Let $\mathfrak C(N,H,k)$ be the infimum of $r_s$ over all finite threshold sequences.  Then
\begin{equation}
\Phi(N,H,k)
\le\mathfrak C(N,H,k)
\le\mathfrak M(N,k).
\label{finite:eq:coupled-envelope-comparison}
\end{equation}
The same statements hold with the height census in \eqref{finite:eq:coupled-budget-step} replaced by any stronger valid census bound, including \eqref{finite:eq:absorption-census-budget}.
\end{theorem}

\begin{proof}
Perturb the final threshold from $k$ to $k-\delta$, as in the proof of \cref{finite:thm:multiscale-material-frontier}, and perturb every increment equal to one to $1+\varepsilon$.  Apply \cref{finite:thm:coupled-historical-tail} successively.  The choice \eqref{finite:eq:coupled-distance-step} forces the historical tail at $r_i$ below the $i$th perturbed threshold.  Let $\varepsilon\downarrow0$ and then $\delta\downarrow0$ to obtain \eqref{finite:eq:coupled-threshold-bound}.

Since $b_i\le m_{i-1}$, the untruncated expression in \eqref{finite:eq:coupled-distance-step} is at most
\[
\frac12+3^{-1/6}m_{i-1}^{5/6}m_i^{-1/2}.
\]
The latter is greater than one for $m_{i-1}>m_i\ge1$, so the maximum with one cannot increase it.  Summing and taking infima proves \eqref{finite:eq:coupled-envelope-comparison}.
\end{proof}

\subsection{The joint parabolic phase diagram}

Let $J^{-1}$ denote the increasing inverse of the rate function in \eqref{finite:eq:rate-definition}. The height theorem and the material envelope now combine without discarding either resource.

\begin{theorem}[Two-resource frontier envelope]\label{reg:F033}
\label{finite:thm:two-resource-frontier}
For $1\le k<N$,
\begin{equation}
\Phi(N,H,k)
\le
\min\left\{
H-\frac12,
\ HJ^{-1}\!\left(\frac1H\log\frac Nk\right),
\ \mathfrak M(N,k)
\right\}.
\label{finite:eq:two-resource-frontier}
\end{equation}
In particular, if $k/N\to\rho\in(0,1)$ and $H/N^{2/3}\to\lambda\in(0,\infty)$, then
\begin{equation}
\limsup_{N\to\infty}\frac{\Phi(N,H,k)}{N^{1/3}}
\le
\min\left\{
\sqrt{\frac{\lambda}{2}\log\frac1\rho},
\ \mathfrak a(\rho)
\right\},
\label{finite:eq:parabolic-scaled-envelope}
\end{equation}
where $\mathfrak a$ is the normalized material envelope in \eqref{finite:eq:normalized-material-envelope}. Moreover,
\begin{equation}
C_*(1-\rho^{1/3})
\le \mathfrak a(\rho)
\le
\inf_{s\ge1}
3^{-1/6}\rho^{-1/(2s)}
\frac{1-\rho^{1/3}}{1-\rho^{1/(3s)}},
\label{finite:eq:normalized-envelope-bracket}
\end{equation}
and equality holds on the lattice $\rho=q_*^s$ in the left inequality.
\end{theorem}

\begin{proof}
The first and third terms in \eqref{finite:eq:two-resource-frontier} are the geometric and material bounds. The height-tail inequality gives
\[
HJ(\Phi/H)\le\log(N/k),
\]
which is the middle term. Under parabolic scaling, $\Phi/H=O(N^{-1/3})$, and \eqref{finite:eq:rate-gaussian} gives
\[
HJ(\Phi/H)=\frac{2\Phi^2}{H}+o(1).
\]
This yields the first term in \eqref{finite:eq:parabolic-scaled-envelope}. Applying \cref{finite:thm:multiscale-material-frontier} to thresholds $m_i=Nx_i$ and then taking the infimum gives the second. The bracket follows from \cref{finite:prop:bellman-calibration} and the equal-ratio construction \eqref{finite:eq:equal-ratio-material-bound}. At $\rho=q_*^s$, the geometric partition attains the calibrated lower value.
\end{proof}

At $\rho=q_*^2$, Figure~\ref{finite:fig:parabolic-crossover} compares the two
explicit resource bounds, normalized to intersect at $(1,1)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.1cm,y=2.6cm,>=Latex,every node/.style={font=\small}]
 \draw[->,quietgray] (0,0)--(2.67,0)
  node[below right] {$\lambda/\lambda_\times$};
 \draw[->,quietgray] (0,0)--(0,1.82)
  node[above] {$\text{upper bound}/A$};
 \draw[quietgray!55,densely dotted] (1,0)--(1,1);
 \foreach \x/\lab in {.5/{\tfrac12},1/{1},2/{2}}{
  \draw[quietgray] (\x,.025)--(\x,-.025)
    node[below] {$\lab$};
 }
 \foreach \y/\lab in {.5/{\tfrac12},1/{1},1.5/{\tfrac32}}{
  \draw[quietgray] (.017,\y)--(-.017,\y)
    node[left] {$\lab$};
 }
 \node[below left] at (0,0) {$0$};
 \draw[inkblue,line width=1.1pt,domain=0:2.5,samples=121]
    plot (\x,{sqrt(\x)});
 \draw[warmorange,dashed,line width=1pt] (0,1)--(2.5,1);
 \draw[black,line width=1.7pt,domain=0:1,samples=81]
    plot (\x,{sqrt(\x)});
 \draw[black,line width=1.7pt] (1,1)--(2.5,1);
 \fill (1,1) circle[radius=1.6pt];
 \draw[inkblue,line width=1.1pt] (.16,1.68)--(.38,1.68);
 \node[anchor=west] at (.43,1.68) {height};
 \draw[warmorange,dashed,line width=1pt] (1.09,1.68)--(1.31,1.68);
 \node[anchor=west] at (1.36,1.68) {material};
 \draw[black,line width=1.7pt] (.16,1.45)--(.38,1.45);
 \node[anchor=west] at (.43,1.45) {joint upper bound};
\end{tikzpicture}
\caption{The independent resource bounds under
$k/N\to\rho=q_*^2$ and $H/N^{2/3}\to\lambda>0$.
Here $A=C_*(1-(3/5)^2)=\mathfrak a(q_*^2)$ and
$\lambda_\times=2A^2/\log(q_*^{-2})$. The black curve is the
expression
$\min\{\sqrt{\lambda/\lambda_\times},1\}$ from
\eqref{finite:eq:parabolic-scaled-envelope}, after dividing the reach
coefficient by $A$. It bounds the normalized frontier from above. The coupled
recursion below can improve this independent-resource envelope.}
\label{finite:fig:parabolic-crossover}
\end{figure}

For fixed frontier density, the height obstruction has scale $\sqrt H$, while the material obstruction has scale $N^{1/3}$. Their crossover is therefore
\[
H\asymp N^{2/3},
\]
which is the height-material relation of the parabolic Paterson--Zwick stacks. For a sparse frontier $k=N^\alpha$, $0\le\alpha<1$, the two proven upper envelopes meet at
\begin{equation}
H\asymp
\frac{N^{2/3}}{(1-\alpha)\log N}
\label{finite:eq:sparse-crossover}
\end{equation}
up to the explicit constants in \eqref{finite:eq:height-frontier-inverse} and \eqref{finite:eq:qstar-lattice-bound}. This locates the crossover of the available obstructions; matching constructions throughout that surface remain open.

The finite coupled recursion has a nontrivial parabolic limit.  For $\lambda>0$, $\rho\in(0,1)$, and a threshold sequence
\[
1=x_0>x_1>\cdots>x_s=\rho,
\]
define $z_0=0$ and
\begin{equation}
z_i-z_{i-1}
:=
3^{-1/6}x_{i-1}^{1/2}
\min\left\{x_{i-1},e^{-2z_{i-1}^2/\lambda}\right\}^{1/3}
x_i^{-1/2}.
\label{finite:eq:scaled-coupled-recursion}
\end{equation}
Let $\mathfrak c_\lambda(\rho)$ be the infimum of $z_s$ over all finite threshold sequences.  Since the recursive value need not be manifestly monotone in the height parameter, also define its monotone regularization
\begin{equation}
\mathfrak c^{\uparrow}_\lambda(\rho)
:=\inf_{\mu\ge\lambda}\mathfrak c_\mu(\rho).
\label{finite:eq:monotone-coupled-regularization}
\end{equation}

\begin{theorem}[Coupled parabolic envelope]\label{reg:F034}
\label{finite:thm:coupled-parabolic-envelope}
If $k/N\to\rho\in(0,1)$ and $H/N^{2/3}\to\lambda\in(0,\infty)$, then
\begin{equation}
\boxed{
\limsup_{N\to\infty}
\frac{\Phi(N,H,k)}{N^{1/3}}
\le
\min\left\{
\sqrt{\frac\lambda2\log\frac1\rho},
\mathfrak c^{\uparrow}_\lambda(\rho)
\right\}.
}
\label{finite:eq:coupled-parabolic-upper}
\end{equation}
Moreover,
\begin{equation}
\mathfrak c^{\uparrow}_\lambda(\rho)
\le\mathfrak c_\lambda(\rho)
\le\mathfrak a(\rho),
\label{finite:eq:coupled-below-material}
\end{equation}
and $\mathfrak c^{\uparrow}_\lambda(\rho)$ is nondecreasing in $\lambda$.
\end{theorem}

\begin{proof}
Fix a normalized threshold sequence and substitute $m_i=Nx_i$ and $r_i=N^{1/3}z_i+o(N^{1/3})$ into \eqref{finite:eq:coupled-distance-step}.  Since
\[
H J\!\left(\frac{r_i+1/2}{H}\right)
=
\frac{2z_i^2}{\lambda}+o(1),
\]
the normalized census budget tends to $e^{-2z_i^2/\lambda}$.  The half-unit and maximum-with-one terms vanish after division by $N^{1/3}$, giving \eqref{finite:eq:scaled-coupled-recursion}.  Apply the finite coupled theorem, then take the infimum over fixed finite sequences.  The separate height rate gives the other term in \eqref{finite:eq:coupled-parabolic-upper}.

Replacing the exponential budget by $x_{i-1}$ gives the homogeneous material recursion, and hence $\mathfrak c_\lambda(\rho)\le\mathfrak a(\rho)$.  If $\mu\ge\lambda$, then a stack of height $H=(\lambda+o(1))N^{2/3}$ also satisfies the height constraint $(\mu+o(1))N^{2/3}$.  Applying the preceding bound with every such $\mu$ and taking the infimum proves the strengthened bound with $\mathfrak c^{\uparrow}_\lambda$.  Its definition makes it nondecreasing in $\lambda$, while the choice $\mu=\lambda$ proves $\mathfrak c^{\uparrow}_\lambda\le\mathfrak c_\lambda$.
\end{proof}

This envelope is strictly stronger than merely taking the minimum of the independent height and material laws.  For example, at
\[
\lambda=5,
\qquad
\rho=10^{-3},
\]
the five-stage stationary material thresholds give
\begin{equation}
\mathfrak c^{\uparrow}_5(10^{-3})
\le\mathfrak c_5(10^{-3})\le3.9734,
\qquad
\mathfrak a(10^{-3})\simeq4.0442,
\qquad
\sqrt{\frac52\log 10^3}\simeq4.1557.
\label{finite:eq:strict-coupled-example}
\end{equation}
The displayed strict improvement is an evaluation of explicit finite-dimensional formulas; it is included as a reproducible calibration rather than an asymptotic optimality claim.

\subsection{Sparse parabolic cascades and the calibrated transition}

Now let the frontier density tend to zero at a fixed parabolic height scale.

For $q\in(0,1)$, set
\begin{equation}
r:=q^{1/3},
\qquad
A(q):=3^{-1/6}q^{-1/2},
\qquad
C(q):=\frac{A(q)}{1-r}.
\label{finite:eq:geometric-cascade-constants}
\end{equation}
For $\lambda>0$, define $z_0=0$ and
\begin{equation}
z_{j+1}
=z_j+A(q)
\min\left\{r^j,
\exp\left(-\frac{2z_j^2}{3\lambda}\right)
\right\},
\qquad j\ge0.
\label{finite:eq:sparse-geometric-recurrence}
\end{equation}
Since the $j$th increment is at most $A(q)r^j$, the limit
\begin{equation}
\Gamma_\lambda(q):=\lim_{j\to\infty}z_j
\label{finite:eq:sparse-geometric-limit}
\end{equation}
exists and satisfies $\Gamma_\lambda(q)\le C(q)$.

\begin{theorem}[Sparse parabolic coupled envelope]\label{reg:F035}
\label{finite:thm:sparse-parabolic-cascade}
Let $k_N$ and $H_N$ satisfy
\[
\frac{k_N}{N}\longrightarrow0,
\qquad
\log\frac{N}{k_N}=o(N^{1/3}),
\qquad
\frac{H_N}{N^{2/3}}\longrightarrow\lambda\in(0,\infty).
\]
Then, for every $q\in(0,1)$,
\begin{equation}
\limsup_{N\to\infty}
\frac{\Phi(N,H_N,k_N)}{N^{1/3}}
\le\Gamma_\lambda(q).
\label{finite:eq:sparse-parabolic-cascade-bound}
\end{equation}
Consequently,
\begin{equation}
\limsup_{N\to\infty}
\frac{\Phi(N,H_N,k_N)}{N^{1/3}}
\le\inf_{0<q<1}\Gamma_\lambda(q).
\label{finite:eq:sparse-parabolic-optimized}
\end{equation}
\end{theorem}

\begin{proof}
Fix an integer $L$.  Use the first $L$ normalized thresholds
\[
x_j=q^j,
\qquad 0\le j\le L,
\]
in the coupled envelope.  For fixed $L$, substitution of $m_j=Nx_j$, $H_N=(\lambda+o(1))N^{2/3}$, and $r_j=N^{1/3}z_j+o(N^{1/3})$ into \eqref{finite:eq:coupled-distance-step} gives \eqref{finite:eq:sparse-geometric-recurrence}, because
\[
H_NJ\left(\frac{r_j+1/2}{H_N}\right)
=\frac{2z_j^2}{\lambda}+o(1).
\]
Thus the normalized reach after the first $L$ stages tends to $z_L$.

Continue from density $q^L$ to $k_N/N$ using material-only geometric ratios $q$, followed by one residual ratio in $[q,1)$.  The normalized cost of this continuation is at most
\[
C(q)r^L+o(1).
\]
Its number of stages is $O(\log(N/k_N))$, so the accumulated half-unit terms are $o(N^{1/3})$ by hypothesis.  Therefore
\[
\limsup_{N\to\infty}
N^{-1/3}\Phi(N,H_N,k_N)
\le z_L+C(q)r^L.
\]
Let $L\to\infty$ and use \eqref{finite:eq:sparse-geometric-limit}.
\end{proof}

The uncoupled geometric path is
\begin{equation}
\overline z_j=C(q)(1-r^j).
\label{finite:eq:uncoupled-geometric-path}
\end{equation}
The height at which the census first changes this path can be read off without solving the coupled recurrence.

\begin{proposition}[Activation criterion]\label{reg:F036}
\label{finite:prop:sparse-activation}
For $j\ge1$, define
\begin{equation}
\Lambda_j(q)
:=
\frac{2C(q)^2(1-r^j)^2}
{j\log(1/q)},
\qquad
\lambda_c(q):=\max_{j\ge1}\Lambda_j(q).
\label{finite:eq:sparse-activation-scale}
\end{equation}
Then
\begin{equation}
\Gamma_\lambda(q)<C(q)
\quad\Longleftrightarrow\quad
0<\lambda<\lambda_c(q).
\label{finite:eq:sparse-activation-iff}
\end{equation}
For $\lambda\ge\lambda_c(q)$, the recurrence is the material path and $\Gamma_\lambda(q)=C(q)$.
\end{proposition}

\begin{proof}
As long as no height term is strictly smaller than its material counterpart, induction gives $z_j=\overline z_j$.  At the state $\overline z_j$, strict activation is equivalent to
\[
\exp\left(-\frac{2\overline z_j^2}{3\lambda}\right)<r^j=q^{j/3},
\]
which rearranges to $\lambda<\Lambda_j(q)$.  If no such $j$ exists, every increment is the material increment and the limit is $C(q)$.  If strict activation first occurs at $j$, that increment is strictly smaller, while every later increment is at most its material counterpart.  The total limit is therefore strictly below $C(q)$.  Since $\Lambda_j(q)\to0$, the supremum is a maximum.
\end{proof}

\begin{corollary}[Calibrated sparse transition]\label{reg:F037}
\label{finite:cor:qstar-sparse-transition}
For
\[
q_*=\left(\frac35\right)^3=\frac{27}{125},
\qquad
C(q_*)=C_*,
\]
the maximum in \eqref{finite:eq:sparse-activation-scale} occurs at $j=3$.  Hence
\begin{equation}
\lambda_*
=\lambda_c(q_*)
=
\frac{2C_*^2(1-q_*)^2}{3\log(1/q_*)}
=5.364543676763611\ldots,
\label{finite:eq:qstar-transition}
\end{equation}
and
\begin{equation}
\Gamma_\lambda(q_*)<C_*
\quad\Longleftrightarrow\quad
0<\lambda<\lambda_*.
\label{finite:eq:qstar-transition-iff}
\end{equation}
\end{corollary}

\begin{proof}
Put $r=3/5$.  Apart from the positive constant $2C_*^2/\log(1/q_*)$, the quantity to maximize is
\[
a_j:=\frac{(1-r^j)^2}{j}.
\]
Direct calculation gives
\[
a_3-a_2=\frac{4}{46875}>0,
\qquad
a_2-a_1=\frac{28}{625}>0.
\]
For real $x\ge3$, the derivative of
\[
f(x)=\frac{(1-r^x)^2}{x}
\]
is negative if and only if $e^t>1+2t$, where $t=x\log(5/3)$.  At $x=3$, the alternating expansion of $\log(1+2/3)$ gives
\[
\log(5/3)<\frac23-\frac29+\frac{8}{81}=\frac{44}{81},
\]
so
\[
e^t=\frac{125}{27}>1+6\log(5/3)=1+2t.
\]
The difference $e^t-1-2t$ is increasing for $t\ge3\log(5/3)>\log2$.  Thus $f$ decreases on $[3,\infty)$, so $j=3$ is the unique maximizing integer.  Substitution gives \eqref{finite:eq:qstar-transition}.
\end{proof}

A one-stage use of the height census already gives a closed analytic improvement.  With $r=3/5$ and $A_*=C_*(1-r)=2C_*/5$, define
\begin{equation}
\Delta_\lambda
:=A_*
\max_{j\ge1}
\left(
 r^j-
 \exp\left[-\frac{2C_*^2(1-r^j)^2}{3\lambda}\right]
\right)_+.
\label{finite:eq:qstar-one-stage-saving}
\end{equation}
Evaluating the selected stage with the height census and every other stage by the material recursion gives
\begin{equation}
\Gamma_\lambda(q_*)\le C_*-\Delta_\lambda.
\label{finite:eq:qstar-one-stage-bound}
\end{equation}
Indeed, follow the uncoupled material path up to the selected stage, replace only that increment by the height-census increment, and then use material increments for the remaining tail.  The later material costs depend on the threshold scale but not on the accumulated reach, so the displayed difference is preserved.

At $\lambda=5$, the maximizing stage in \eqref{finite:eq:qstar-one-stage-saving} is $j=2$ and
\[
\Delta_5=0.0460247304\ldots.
\]
Iterating the full recurrence \eqref{finite:eq:sparse-geometric-recurrence} gives the stronger reproducible value
\begin{equation}
\Gamma_5(q_*)=4.4073262709\ldots,
\label{finite:eq:qstar-lambda-five}
\end{equation}
with the uncomputed material tail below $7\times10^{-76}$ after $342$ stages in the archived $90$-digit evaluation.

\subsection{Parabolic lower surface and inverse material law}

The classical construction also gives a lower surface throughout part of the parabolic phase.  Let $s_u\in(0,1/2)$ denote the solution of
\[
u=\frac12-\frac32s_u+2s_u^3,
\qquad 0<u<\frac12,
\]
and set
\[
\alpha_\lambda:=\min\left\{1,\frac23\lambda^{3/2}\right\}.
\]

\begin{theorem}[Paterson--Zwick parabolic lower surface]\label{reg:F038}
\label{finite:thm:pz-parabolic-lower}
If $0<\rho<\alpha_\lambda/2$, then
\begin{equation}
\liminf_{N\to\infty}
\frac{\Phi\!\left(N,\lfloor\lambda N^{2/3}\rfloor,
\lceil\rho N\rceil\right)}{N^{1/3}}
\ge
\left(\frac{3\alpha_\lambda}{2}\right)^{1/3}
 s_{\rho/\alpha_\lambda}.
\label{finite:eq:pz-parabolic-lower}
\end{equation}
Together with \eqref{finite:eq:coupled-parabolic-upper}, this gives explicit lower and upper surfaces in the same $(\lambda,\rho)$ scaling.
\end{theorem}

\begin{proof}
Fix $0<\alpha<\alpha_\lambda$ with $\rho<\alpha/2$.  Choose Paterson--Zwick stacks with $N_d/N\to\alpha$, and place the remaining $N-N_d$ blocks as balanced ballast far to the left on the table.  Then
\[
\frac{H_d}{N^{2/3}}\longrightarrow
\left(\frac{3\alpha}{2}\right)^{2/3}<\lambda,
\qquad
\frac d{N^{1/3}}\longrightarrow
\left(\frac{3\alpha}{2}\right)^{1/3}.
\]
The requested $\rho N$ blocks constitute density $\rho/\alpha$ inside the $d$-stack, so the profile theorem places their frontier at
\[
\left(s_{\rho/\alpha}+o(1)\right)d.
\]
Let $\alpha\uparrow\alpha_\lambda$ and use continuity of the profile quantile.
\end{proof}

For the inverse problem, define, for $\rho\in(0,1)$ and $\sigma>0$,
\begin{equation}
\cN_\rho(H,\sigma)
:=\inf\left\{
N:\Phi(N,H,\lceil\rho N\rceil)\ge\sigma\sqrt H
\right\}.
\label{finite:eq:fixed-density-inverse}
\end{equation}

\begin{theorem}[Fixed-density parabolic material law]\label{reg:F039}
\label{finite:thm:fixed-density-parabolic}
Fix $\rho\in(0,1/2)$, and let $s_\rho\in(0,1/2)$ be determined by
\[
\rho=\frac12-\frac32s_\rho+2s_\rho^3.
\]
For every $0<\sigma<s_\rho$,
\begin{equation}
\cN_\rho(H,\sigma)=\Theta_{\rho,\sigma}(H^{3/2}).
\label{finite:eq:fixed-density-parabolic-law}
\end{equation}
More precisely,
\begin{equation}
\left(\frac{\sigma}{\mathfrak a(\rho)}\right)^3
\le
\liminf_{H\to\infty}
\frac{\cN_\rho(H,\sigma)}{H^{3/2}}
\le
\limsup_{H\to\infty}
\frac{\cN_\rho(H,\sigma)}{H^{3/2}}
\le
\frac23\left(\frac{\sigma}{s_\rho}\right)^3.
\label{finite:eq:parabolic-material-constants}
\end{equation}
The first constant improves the one-scale consequence
\begin{equation}
\left(\frac{\sigma}{\mathfrak a(\rho)}\right)^3
\ge
\sqrt3\,\rho^{3/2}\sigma^3.
\label{finite:eq:parabolic-material-one-scale-comparison}
\end{equation}
\end{theorem}

\begin{proof}
Choose an admissible stage count $s$ with
\[
A_s(\rho)\le\mathfrak a(\rho)+\varepsilon.
\]
For $N\to\infty$, the same stage count remains admissible at
$\rho_N=\lceil\rho N\rceil/N$, and
\[
\mathfrak M(N,\lceil\rho N\rceil)
\le
N^{1/3}(\mathfrak a(\rho)+2\varepsilon)+O_{\rho,\varepsilon}(1).
\]
If $N$ belongs to the defining set of \eqref{finite:eq:fixed-density-inverse}, then
\[
\sigma\sqrt H
\le\Phi(N,H,\lceil\rho N\rceil)
\le\mathfrak M(N,\lceil\rho N\rceil).
\]
Letting $H\to\infty$ and then $\varepsilon\downarrow0$ proves the left inequality in \eqref{finite:eq:parabolic-material-constants}.  The comparison \eqref{finite:eq:parabolic-material-one-scale-comparison} follows because the one-stage choice gives
\[
\mathfrak a(\rho)\le3^{-1/6}\rho^{-1/2}.
\]

For the upper bound, fix
\[
\frac{\sigma}{s_\rho}<q<1
\]
and choose $d=d(H)$ with $d/\sqrt H\to q$.  Then $H_d\le H$ for all sufficiently large $H$, while the profile theorem gives
\[
c_{[\lceil\rho N_d\rceil]}
=(s_\rho+o(1))d
>\sigma\sqrt H.
\]
Hence $\cN_\rho(H,\sigma)\le N_d$, and
\[
\limsup_{H\to\infty}
\frac{\cN_\rho(H,\sigma)}{H^{3/2}}
\le\frac23q^3.
\]
Let $q\downarrow\sigma/s_\rho$.
\end{proof}

\section{Adaptive frontier bounds}
\label{finite:chap:adaptive}
The next threshold may depend on both remaining mass and current reach.
Optimizing it defines a control value that bounds the physical frontier.
We prove finite attainment, continuity and strict increase up to a plateau,
whose endpoint is determined by a finite interval certificate. The following
section studies the opposite, small-height limit.

\subsection{Adaptive sparse Bellman control}

Use cube-root mass to put the coupled recurrence in control form.

Put
\begin{equation}
c_0:=3^{-1/6},
\qquad
r_*:=\frac35,
\qquad
q_*=r_*^3,
\qquad
c_0r_*^{-3/2}=C_*(1-r_*).
\label{finite:eq:adaptive-constants}
\end{equation}
For a normalized historical mass $x$, write $s=x^{1/3}$. If the next mass ratio is $q=r^3$, then the scaled coupled step becomes
\begin{equation}
 s^+=sr,
 \qquad
 z^+=z+c_0r^{-3/2}
 \min\left\{s,\exp\left(-\frac{2z^2}{3\lambda}\right)\right\}.
\label{finite:eq:adaptive-state-step}
\end{equation}
Thus $s$ records the cube-root historical mass scale, $z$ records normalized
reach, and $r\in(0,1)$ chooses the next mass threshold in the frontier
bound. Each choice consumes part of the remaining mass scale and increases
the distance allowed by the recurrence.

For controls $\mathbf r=(r_1,\ldots,r_L)$, start from $(s_0,z_0)=(1,0)$, iterate \eqref{finite:eq:adaptive-state-step}, and define
\begin{equation}
\mathcal B_{\lambda,L}(\mathbf r)
:=z_L+C_*s_L,
\qquad
G_{\lambda,L}
:=\inf_{\mathbf r\in(0,1)^L}\mathcal B_{\lambda,L}(\mathbf r),
\label{finite:eq:adaptive-finite-value}
\end{equation}
with $G_{\lambda,0}:=C_*$.  The term $C_*s_L$ is the calibrated material cost of completing the cascade from density $s_L^3$.

Write the height curve, usable scale and stopping potential as
\begin{equation}
\begin{aligned}
 h_\lambda(z)&:=\exp\left(-\frac{2z^2}{3\lambda}\right),
 &a_\lambda(s,z)&:=\min\{s,h_\lambda(z)\},\\
 P(s,z)&:=z+C_*s.
\end{aligned}
\label{finite:eq:adaptive-potential}
\end{equation}
The step is in the \emph{material regime} when $s\le h_\lambda(z)$ and
is \emph{height-active} when $s>h_\lambda(z)$. Figure~\ref{finite:fig:control-step}
shows the two budgets and the effect of one control.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,every node/.style={font=\small}]
\begin{scope}[x=1.55cm,y=4cm]
 \pgfmathsetmacro{\budget}{exp(-8/15)}
 \pgfmathsetmacro{\reachnext}{2+pow(3,-1/6)*\budget*pow(3/5,-3/2)}
 \fill[inkblue!6] (0,0)--(0,1)
    plot[domain=0:4.2,samples=90] (\x,{exp(-2*\x*\x/15)})
    --(4.2,0)--cycle;
 \draw[->,quietgray] (-.08,0)--(4.48,0) node[right] {$z$};
 \draw[->,quietgray] (0,-.025)--(0,1.12) node[above] {$s$};
 \draw[inkblue,thick,domain=0:4.2,samples=90]
    plot (\x,{exp(-2*\x*\x/15)});
 \node[inkblue,anchor=west] at (3.4,.24) {$h_\lambda(z)$};
 \node[inkblue,align=center] at (.87,.35)
    {material\\$s\le h_\lambda(z)$};
 \node[warmorange,align=center] at (2.95,1.015)
    {height-active\\$s>h_\lambda(z)$};
 \draw[quietgray,densely dotted] (2,0)--(2,.8);
 \draw[quietgray,densely dotted] (\reachnext,0)--(\reachnext,.48);
 \draw[inkblue,thick] (2,.8)--(2,\budget);
 \fill[inkblue] (2,\budget) circle (1.8pt);
 \node[inkblue,left] at (1.96,\budget) {$a=h_\lambda(z)$};
 \draw[->,warmorange,very thick] (2,.8)--(\reachnext,.48);
 \fill[warmorange] (2,.8) circle (2.2pt)
    (\reachnext,.48) circle (2.2pt);
 \node[above left] at (2,.8) {$s=4/5$};
 \node[above right] at (\reachnext,.48) {$s^+=sr$};
 \draw[<->,quietgray] (2,.36)--(\reachnext,.36)
    node[midway,below] {$\Delta z$};
 \node[below] at (2,0) {$z=2$};
 \node[below] at (\reachnext,0) {$z^+$};
 \node[below left] at (0,0) {$0$};
\end{scope}
\node[anchor=north west,align=left,text width=6.1cm] at (7.45,4.25) {%
 Choose a threshold ratio $r$:\\[4pt]
 $\displaystyle s^+=sr,$\\[4pt]
 $\displaystyle z^+=z+c_0a r^{-3/2},$\\[4pt]
 $\displaystyle a=\min\{s,h_\lambda(z)\}.$\\[12pt]
 Completing from the new state costs\\[4pt]
 $\displaystyle P(s^+,z^+)=z^++C_*s^+.$};
\end{tikzpicture}
\caption{One transition of the threshold recurrence. The horizontal axis
records reach and the vertical axis records cube-root mass. Below the height
curve the available scale is $s$; above it the height census limits the
scale to $h_\lambda(z)$. The control moves the state rightward and downward,
trading the reach increment against the cost of completing with the
remaining material. The illustrated step has $\lambda=5$, $r=3/5$ and
initial state $(s,z)=(4/5,2)$. These are states of the frontier bound.}
\label{finite:fig:control-step}
\end{figure}

\begin{theorem}[Adaptive sparse Bellman envelope]\label{reg:F040}
\label{finite:thm:adaptive-sparse-envelope}
Under the hypotheses of \cref{finite:thm:sparse-parabolic-cascade}, for every fixed $L\ge0$,
\begin{equation}
\limsup_{N\to\infty}
\frac{\Phi(N,H_N,k_N)}{N^{1/3}}
\le G_{\lambda,L}.
\label{finite:eq:adaptive-sparse-bound}
\end{equation}
Consequently, the decreasing limit
\begin{equation}
G_\lambda^{\mathrm{ad}}
:=\inf_{L\ge0}G_{\lambda,L}
\label{finite:eq:adaptive-limit-value}
\end{equation}
satisfies
\begin{equation}
\boxed{
c_0\le G_\lambda^{\mathrm{ad}}
\le G_{\lambda,L+1}
\le G_{\lambda,L}
\le C_*.
}
\label{finite:eq:adaptive-value-range}
\end{equation}
The geometric coefficients are contained in this control problem:
\begin{equation}
G_\lambda^{\mathrm{ad}}
\le\inf_{0<q<1}\Gamma_\lambda(q).
\label{finite:eq:adaptive-improves-geometric}
\end{equation}
\end{theorem}

\begin{proof}
For a fixed prefix use thresholds $x_i=s_i^3$, then complete with material
ratios $q_*$ and a final residual ratio. As in the sparse-cascade proof,
the prefix tends to \eqref{finite:eq:adaptive-state-step}, the completion
costs $C_*s_L+o(1)$, and its $O(\log(N/k_N))$ half-steps contribute
$o(N^{1/3})$. Taking infima proves the frontier bound.

Appending $r_*$ cannot increase the terminal potential, since
\[
 z^++C_*s^+\le z+c_0sr_*^{-3/2}+C_*sr_*=z+C_*s.
\]
This proves horizon monotonicity. Every nonempty policy begins with
$c_0r_1^{-3/2}\ge c_0$, while constant controls $r=q^{1/3}$ recover
the geometric recurrence. These observations give the remaining bounds.
\end{proof}

One optimized step followed by material completion has a closed formula.
It will be reused both to construct short improving policies and to test
regions from which no policy can improve the target.

\begin{proposition}[action on the material potential]\label{reg:F041}
\label{finite:prop:adaptive-one-step-action}
For every $s\in(0,1]$ and $z\ge0$,
\begin{equation}
\inf_{0<r<1}
\left\{
 z+c_0a_\lambda(s,z)r^{-3/2}+C_*sr
\right\}
=
 z+C_*s^{3/5}a_\lambda(s,z)^{2/5}.
\label{finite:eq:adaptive-one-step-value}
\end{equation}
The unique minimizing control is
\begin{equation}
r_{\mathrm{opt}}
=r_*
\left(\frac{a_\lambda(s,z)}s\right)^{2/5}.
\label{finite:eq:adaptive-one-step-control}
\end{equation}
When the height census is inactive, $a_\lambda=s$ and the optimizer is the material ratio $r_*$.  When it is active, the optimal step removes mass more aggressively.
\end{proposition}

\begin{proof}
For $a=a_\lambda(s,z)$, the strictly convex objective
$c_0ar^{-3/2}+C_*sr$ has stationary equation
$C_*s=(3/2)c_0ar^{-5/2}$. The calibration gives the stated optimizer,
which lies in $(0,r_*]$ because $a\le s$. At that control the reach and
tail terms contribute respectively $2/5$ and $3/5$ of
$C_*s^{3/5}a^{2/5}$.
\end{proof}

\begin{corollary}[Small-height limit of the adaptive coefficient]\label{reg:F042}
\label{finite:cor:adaptive-small-height}
As $\lambda\downarrow0$,
\begin{equation}
G_\lambda^{\mathrm{ad}}\longrightarrow c_0=3^{-1/6}.
\label{finite:eq:adaptive-small-height-limit}
\end{equation}
More quantitatively, put
\begin{equation}
\eta_\lambda
:=\exp\left(-\frac{4c_0^2}{15\lambda}\right).
\label{finite:eq:adaptive-eta}
\end{equation}
Whenever $\eta_\lambda\le1/2$,
\begin{equation}
0\le G_\lambda^{\mathrm{ad}}-c_0
\le (6c_0+C_*)\eta_\lambda.
\label{finite:eq:adaptive-small-height-rate}
\end{equation}
\end{corollary}

\begin{proof}
Take $r_1=1-\eta_\lambda$, giving
$s_1=1-\eta_\lambda$ and $z_1=c_0(1-\eta_\lambda)^{-3/2}$.
Since $z_1\ge c_0$, the one-step formula gives
\[
 G_\lambda^{\mathrm{ad}}
 \le c_0(1-\eta_\lambda)^{-3/2}+C_*\eta_\lambda.
\]
For $0\le\eta\le1/2$, concavity and the endpoint values of
$1+6\eta-(1-\eta)^{-3/2}$ give
$(1-\eta)^{-3/2}\le1+6\eta$. Combine this with the lower bound
$G_\lambda^{\mathrm{ad}}\ge c_0$.
\end{proof}

For an admissible material prefix of $j\ge1$ stages ending at cube-root
scale $u\in(0,1)$, define
\begin{equation}
Z_j(u):=A_j(u^3),
\label{finite:eq:adaptive-prefix-reach}
\end{equation}
using \eqref{finite:eq:closed-fixed-stage-cost}. One coupled step and material
completion give
\begin{equation}
I_{\lambda,j}(u)
:=Z_j(u)+C_*u^{3/5}
\min\left\{
 u,
 \exp\left(-\frac{2Z_j(u)^2}{3\lambda}\right)
\right\}^{2/5}.
\label{finite:eq:adaptive-intervention-value}
\end{equation}
By \cref{finite:thm:adaptive-sparse-envelope,finite:prop:adaptive-one-step-action}, every such value is a valid sparse parabolic coefficient.

When the height term is active and $Z_j(u)<C_*$, the equation
$I_{\lambda,j}(u)=C_*$ has the explicit solution
\begin{equation}
\lambda_j(u)
=
\frac{4Z_j(u)^2}
{15\log\!\left(
\dfrac{C_*u^{3/5}}{C_*-Z_j(u)}
\right)}.
\label{finite:eq:adaptive-intervention-transition}
\end{equation}
For every $0<\lambda<\lambda_j(u)$, the intervention strictly improves the sparse material constant.

For two stages, minimizing
$c_0(r_1^{-3/2}+r_1r_2^{-3/2})$ subject to $r_1r_2=u$ gives
\begin{equation}
r_1=r_*^{1/4}u^{3/8},
\qquad
r_2=r_*^{-1/4}u^{5/8},
\qquad
Z_2(u)=\frac85c_0r_*^{-3/8}u^{-9/16}.
\label{finite:eq:adaptive-two-stage-prefix}
\end{equation}
Choosing
\begin{equation}
u_0=0.3421468
\label{finite:eq:adaptive-transition-scale-choice}
\end{equation}
gives
\begin{equation}
\begin{aligned}
r_1&=0.5886640222058766\ldots,\\
r_2&=0.5812259405932220\ldots,\\
Z_2(u_0)&=2.9498404947467054\ldots,
\end{aligned}
\label{finite:eq:adaptive-two-stage-numerics}
\end{equation}
and therefore
\begin{equation}
\lambda_2(u_0)
=5.3823010582167856\ldots.
\label{finite:eq:adaptive-extended-transition}
\end{equation}
At $\lambda=5.3822$, this explicit prefix, its optimal coupled step, and material completion give
\begin{equation}
I_{5.3822,2}(u_0)
=4.4791099536745352\ldots
<C_*
\label{finite:eq:adaptive-transition-certificate}
\end{equation}
by more than $1.23\times10^{-5}$, extending the strict-coupling range beyond
the constant-ratio threshold $\lambda_*=5.3645436767\ldots$.

At $\lambda=5$, the explicit four-control prefix
\begin{equation}
(r_1,r_2,r_3,r_4)
=(0.60082504,0.60137570,0.60791528,0.58298152)
\label{finite:eq:adaptive-lambda-five-controls}
\end{equation}
has height-active third and fourth steps.  Direct $100$-digit evaluation gives
\begin{equation}
\mathcal B_{5,4}(\mathbf r)
=4.4066439727786967344\ldots.
\label{finite:eq:adaptive-lambda-five-value}
\end{equation}
This improves the calibrated constant-ratio value
$\Gamma_5(q_*)=4.4073262709356271094\ldots$ and saves
\begin{equation}
C_*-\mathcal B_{5,4}(\mathbf r)
=0.0724783601757857717\ldots.
\label{finite:eq:adaptive-lambda-five-saving}
\end{equation}
This is an explicit upper bound for the adaptive value.

A scan of the one-intervention family \eqref{finite:eq:adaptive-intervention-transition} gives the following diagnostics:
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
material-prefix stages $j$ & maximizing scale $u$ & transition $\lambda_j(u)$ \\
\midrule
1 & $0.51933304$ & $4.49766241$ \\
2 & $0.34214677$ & $5.38230106$ \\
3 & $0.22999717$ & $5.38153318$ \\
4 & $0.15512816$ & $5.04257270$ \\
5 & $0.10381746$ & $4.59147492$ \\
6 & $0.06848995$ & $4.12970003$ \\
\bottomrule
\end{tabular}
\end{center}
These floating-point maxima identify the two-stage row as the strongest
tested candidate; \eqref{finite:eq:adaptive-transition-certificate} provides
the strict inequality.

\subsection{Global adaptive phase barrier}

A global invariant bounds the improvement region over all control sequences.

Retain
\[
P(s,z)=z+C_*s,
\qquad
h_\lambda(z)=\exp\left(-\frac{2z^2}{3\lambda}\right).
\]
For a state $(s,z)$, \cref{finite:prop:adaptive-one-step-action} gives
\begin{equation}
\inf_{0<r<1}P(s^+,z^+)
=
 z+C_*s^{3/5}\min\{s,h_\lambda(z)\}^{2/5}.
\label{finite:eq:phase-one-step-minimum}
\end{equation}

Define
\begin{equation}
 B(s):=
 \frac{2C_*^2(1-s)^2}{3\log(1/s)},
 \qquad 0<s<1,
\label{finite:eq:global-barrier-profile}
\end{equation}
and
\begin{equation}
 \lambda_+:=\max_{0<s<1}B(s).
\label{finite:eq:global-barrier-constant-definition}
\end{equation}

\begin{theorem}[Global material half-space barrier]\label{reg:F043}
\label{finite:thm:global-adaptive-barrier}
If $\lambda\ge\lambda_+$, then every adaptive transition preserves the half-space
\begin{equation}
P(s,z)\ge C_*.
\label{finite:eq:material-halfspace}
\end{equation}
Consequently, for every $L\ge0$,
\begin{equation}
G_{\lambda,L}=G_\lambda^{\mathrm{ad}}=C_*.
\label{finite:eq:global-barrier-conclusion}
\end{equation}
The maximizer $s_+$ in \eqref{finite:eq:global-barrier-constant-definition} is unique and satisfies
\begin{equation}
\frac{1-s_+}{s_+}=2\log\frac1{s_+}.
\label{finite:eq:global-barrier-stationarity}
\end{equation}
Equivalently,
\begin{equation}
 s_+
 =-\frac{1}{2W_{-1}(-e^{-1/2}/2)}
 =0.28466813704083846168\ldots,
\label{finite:eq:global-barrier-lambert}
\end{equation}
where $W_{-1}$ is the lower real branch of the Lambert $W$ function.  Moreover,
\begin{equation}
 \lambda_+
 =\frac{4C_*^2}{3}s_+(1-s_+)
 =5.44717106178198782225\ldots.
\label{finite:eq:global-barrier-numerical}
\end{equation}
\end{theorem}

\begin{proof}
States with $z\ge C_*$ remain safe. Otherwise put $u=1-z/C_*$.
Then $P(s,z)\ge C_*$ means $s\ge u$. The one-step minimum is increasing
in $s$, so it suffices to check the boundary $s=u$. There the condition is
\[
 u^{3/5}\min\{u,h_\lambda(z)\}^{2/5}\ge u
 \quad\Longleftrightarrow\quad h_\lambda(z)\ge u
 \quad\Longleftrightarrow\quad \lambda\ge B(u).
\]
Thus $\lambda\ge\lambda_+$ preserves the half-space. Its initial point
$(1,0)$ and the empty policy give value $C_*$.

The function $B$ vanishes at both endpoints. Its critical equation is
\eqref{finite:eq:global-barrier-stationarity}, or $t-1=2\log t$ for $t=1/s$.
The function $t-1-2\log t$ decreases on $(1,2)$, increases on
$(2,\infty)$ and has one root there. Solving it gives the Lambert
formula; substitution into $B$ gives
$\lambda_+=(4C_*^2/3)s_+(1-s_+)$.
\end{proof}

To optimize the two-stage lower endpoint, put
\begin{equation}
 K_2:=\frac85c_0r_*^{-3/8},
 \qquad
 Z_2(u)=K_2u^{-9/16},
\label{finite:eq:two-stage-phase-reach}
\end{equation}
and let $\lambda_2(u)$ be the transition in \eqref{finite:eq:adaptive-intervention-transition}.  Define
\begin{equation}
 L_2(u):=
 \log\left(\frac{C_*u^{3/5}}{C_*-Z_2(u)}\right),
\qquad
 E_2(u):=
 \frac35-\frac9{16}\frac{Z_2(u)}{C_*-Z_2(u)}
 +\frac98L_2(u).
\label{finite:eq:two-stage-phase-equation}
\end{equation}

\begin{proposition}[Unique two-stage transition maximum]\label{reg:F044}
\label{finite:prop:two-stage-phase-maximum}
On its admissible domain, $\lambda_2(u)$ has a unique maximizer $u_-$.  It is characterized by $E_2(u_-)=0$, and
\begin{equation}
\begin{aligned}
 u_-&=0.3421467644625282038868\ldots,\\
 Z_2(u_-)&=2.949840667090297669694\ldots,\\
 \lambda_-:=\lambda_2(u_-)
 &=5.382301058216869277832\ldots.
\end{aligned}
\label{finite:eq:two-stage-phase-numerical}
\end{equation}
For every $0<\lambda<\lambda_-$, the adaptive coefficient is strictly below $C_*$.
\end{proposition}

\begin{proof}
Write $a=9/16$, $b=3/5$, $Z=Z_2(u)$, $L=L_2(u)$, and $y=Z/(C_*-Z)$.  Differentiation with respect to $x=\log u$ gives
\begin{equation}
\frac{d}{dx}\log\lambda_2(u)
=-\frac{E_2(u)}{L_2(u)}.
\label{finite:eq:two-stage-phase-derivative}
\end{equation}
Moreover,
\begin{equation}
\frac{dE_2}{dx}
=2ab+a^2(y^2-y)
\ge 2ab-\frac{a^2}{4}>0.
\label{finite:eq:two-stage-phase-monotone}
\end{equation}
Thus $E_2$ is strictly increasing.  It tends to $-\infty$ as $Z\uparrow C_*$ and is positive, for example, at $u=2/5$.  Hence it has a unique zero, and \eqref{finite:eq:two-stage-phase-derivative} shows that zero is the unique maximum.  The displayed values come from monotone high-precision bisection of the explicit equation; the equation is strictly monotone on an interval containing the displayed root.  For $\lambda<\lambda_-$, the corresponding one-intervention value is strictly below $C_*$ by \eqref{finite:eq:adaptive-intervention-transition}.
\end{proof}

Define the right envelope
\begin{equation}
 \widehat G_\lambda
 :=\inf_{\mu>\lambda}G_\mu^{\mathrm{ad}}.
\label{finite:eq:monotone-adaptive-envelope}
\end{equation}
A stack at scale $\lambda$ is eventually admissible at every $\mu>\lambda$.
The continuity theorem below will give $\widehat G_\lambda=G_\lambda^{\mathrm{ad}}$.

\begin{corollary}[Finite global phase window]\label{reg:F045}
\label{finite:cor:adaptive-phase-window}
There is a critical value
\begin{equation}
 \lambda_{\mathrm{ph}}
 :=\inf\{\lambda>0:\widehat G_\lambda=C_*\}
\label{finite:eq:adaptive-phase-critical}
\end{equation}
with
\begin{equation}
 5.3823010582168692778\ldots
 =\lambda_-
 \le\lambda_{\mathrm{ph}}
 \le\lambda_+
 =5.4471710617819878223\ldots.
\label{finite:eq:adaptive-phase-window}
\end{equation}
The window has width
\begin{equation}
 \lambda_+-\lambda_-
 =0.0648700035651185444\ldots,
\label{finite:eq:adaptive-phase-window-width}
\end{equation}
which is approximately $1.20525\%$ of $\lambda_-$.
\end{corollary}

\begin{proof}
The envelope is nondecreasing and bounded above by $C_*$. For
$\lambda<\lambda_-$ choose $\mu\in(\lambda,\lambda_-)$ and apply the
two-stage improvement. For $\lambda\ge\lambda_+$ the half-space barrier
applies at every $\mu>\lambda$. These give the critical value and bracket;
subtraction gives its width.
\end{proof}

We will close this window by joining the one-step safe curve to the first
material-prefix curves.

\subsection{Monotonicity and finite attainment}
Adjusting controls to preserve reach increments orders the remaining mass
scales at every step (Figure~\ref{finite:fig:matched-reach}).

\begin{theorem}[Monotonicity, regularity and finite attainment]\label{reg:F046}\label{finite:thm:order-finite-attainment}
Every finite-horizon value $G_{\lambda,L}$, and $G_\lambda^{\mathrm{ad}}$, is nondecreasing in $\lambda$.
On each compact interval of positive parameters, a uniform finite horizon
determines $G_\lambda^{\mathrm{ad}}$. The value is locally Lipschitz and is attained by a
finite policy after admitting the boundary control $r=1$. Moreover,
\[
 0<\lambda_1<\lambda_2,\quad G_{\lambda_2}^{\mathrm{ad}}<C_*
 \quad\Longrightarrow\quad G_{\lambda_1}^{\mathrm{ad}}<G_{\lambda_2}^{\mathrm{ad}}.
\]
Consequently $\inf_{\mu>\lambda}G_\mu^{\mathrm{ad}}=G_\lambda^{\mathrm{ad}}$.
\end{theorem}

\begin{proof}
Compare positive budgets $h_-\le h_+$. At a common reach $z$ and ordered
scales $s_-\le s_+$, put $a_\pm=\min\{s_\pm,h_\pm(z)\}$. Given $r_+$,
choose
\begin{equation}
 r_-=r_+(a_-/a_+)^{2/3}.
 \label{finite:eq:matched-reach-control}
\end{equation}
This is admissible in either $(0,1)$ or $(0,1]$. It preserves the reach
increment and gives $s_-r_-\le s_+r_+$. Induction and terminal scale
comparison prove order for every horizon, hence order in $\lambda$.

For $0<a\le\lambda\le b$, put
\[
 \delta_0=e^{-2C_*^2/(3a)},\qquad
 N_0=\left\lceil\frac{C_*}{c_0\delta_0}\right\rceil,\qquad
 \varepsilon=\left(\frac{c_0\delta_0}{C_*}\right)^{2/3}.
\]
Only policies costing less than the empty value $C_*$ need consideration.
Delete their terminal material suffix: a material step changes the stopping
potential by $s(c_0r^{-3/2}+C_*r-C_*)\ge0$.
Every retained active stage has scale at least $\delta_0$, since $z<C_*$.
Every retained material stage precedes an active stage and has at least its
source scale, so it also has active scale at least $\delta_0$.
Consequently each reach increment is at least $c_0\delta_0$ and less than
$C_*$. There are at most $N_0$ stages and every control is at least
$\varepsilon$.

The value is therefore the minimum of $C_*$ and the objectives on finitely
many cubes $[\varepsilon,1]^L$, $1\le L\le N_0$. Boundary controls are
limits of strict controls with the same limiting objective, so their
inclusion leaves the infimum unchanged. Compactness gives attainment and
finite-horizon stabilization. On these cubes, smoothness of the height
function, the Lipschitz minimum operation and finitely many compositions
give a common Lipschitz constant in $\lambda$. Their minimum is locally
Lipschitz and equals its right envelope.

Finally, a minimizing policy below $C_*$ must contain a strictly active
stage at positive reach. At that matched reach,
$h_{\lambda_1}(z)<h_{\lambda_2}(z)$ for $\lambda_1<\lambda_2$.
The smaller-budget trajectory acquires strictly smaller scale, and that
strict order persists under positive controls. Its terminal reach agrees
and its stopping value is smaller.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.6cm,y=3.6cm,>=Latex,every node/.style={font=\small}]
 \pgfmathsetmacro{\reach}{pow(4/3,1.5)}
 \pgfmathsetmacro{\smallScale}{3/8*pow(2,-2/3)}
 \draw[->,quietgray] (-.05,0)--(2.05,0) node[right] {$z/c_0$};
 \draw[->,quietgray] (0,-.03)--(0,1.23) node[above] {$s$};
 \draw[quietgray,densely dotted] (\reach,0)--(\reach,1.1);
 \draw[->,inkblue,very thick] (0,1)--(\reach,.75);
 \draw[->,warmorange,very thick] (0,.5)--(\reach,\smallScale);
 \fill[inkblue] (0,1) circle (2pt) (\reach,.75) circle (2pt);
 \fill[warmorange] (0,.5) circle (2pt) (\reach,\smallScale) circle (2pt);
 \node[left] at (0,1) {$s_+=1$};
 \node[left] at (0,.5) {$s_-=1/2$};
 \node[inkblue,above] at (.72,.95) {$r_+=3/4$};
 \node[warmorange,above] at (.73,.47) {$r_-=(3/4)2^{-2/3}$};
 \node[anchor=west] at (\reach+.05,.75) {$s_+^+=3/4$};
 \node[anchor=west] at (\reach+.05,\smallScale)
    {$s_-^+=\frac38\,2^{-2/3}$};
 \node[below] at (\reach,0) {$(4/3)^{3/2}$};
 \node[below left] at (0,0) {$0$};
 \node[align=center] at (.85,-.35)
    {$a_-(r_-)^{-3/2}=a_+(r_+)^{-3/2}$};
\end{tikzpicture}
\caption{One step of the matched-reach comparison. Here both states start at
$z=0$, so $h_\lambda(0)=1$, while $s_+=1$ and $s_-=1/2$. Choosing
$r_-=r_+(a_-/a_+)^{2/3}$ makes their horizontal increments agree. The smaller
trajectory still has the smaller scale after the step. The same rescaling
can be repeated at every matched position, including when the two height
budgets differ. This proves the order of terminal costs without requiring
the state map itself to preserve coordinatewise order.}
\label{finite:fig:matched-reach}
\end{figure}

Finite attainment also limits how the optimizer can change with the
parameter. We use the standard compact-minimum and uniformization
theorems for subanalytic sets \cite[Theorem~0.1 and Remark~3.11(2)]{BierstoneMilman}.
Here a subanalytic set is locally a projection of a relatively compact
set defined by finite Boolean combinations of real-analytic equalities
and inequalities.

\begin{corollary}[Finite analytic selection]\label{reg:F096}
\label{finite:cor:analytic-policy-selection}
On every compact interval $[a,b]\subset(0,\infty)$,
$\lambda\mapsto G_\lambda^{\mathrm{ad}}$ has a globally subanalytic graph.
There is a finite partition into points and open intervals on each of
which the value is real analytic. One can choose a shortest optimal
closed-control policy so that, on a finite refinement, its length and
material/height/tie word are constant, its controls are real analytic,
and each control's status $r_i=1$ or $r_i<1$ is constant.
\end{corollary}
\begin{proof}
Theorem~\ref{finite:thm:order-finite-attainment} gives $L_0<\infty$ and
$\varepsilon>0$ such that the value is the minimum of $C_*$ and the
objectives $F_L(\lambda,r)$ on $[\varepsilon,1]^L$, $1\le L\le L_0$.
The same bounds apply to every shortest optimal policy below $C_*$:
deleting a terminal material suffix cannot increase its cost. At value
$C_*$ the empty policy is shortest.

The intermediate states lie in a compact box with $s>0$ and bounded $z$.
Each transition is a finite composition of minimum, multiplication,
$r^{-3/2}$ and $\exp(-2z^2/(3\lambda))$. All analytic expressions are
evaluated away from $r=0$ and $\lambda=0$, so their graphs and the
$F_L$ graphs are subanalytic on these compact boxes. The compact-minimum
theorem gives the claimed graph for the value.

Each argmin set is compact and subanalytic. Projection determines the
parameter sets where each length is available; their finite Boolean
combinations select the shortest length. On each such set choose the
lexicographically least minimizer. Compact fibres ensure existence, and
successive coordinate minimization, or equivalently bounded projection
and complement, gives a subanalytic graph for this selection.

A bounded one-variable subanalytic function is analytic off a finite
set on a compact interval. Indeed, uniformize the closure of its graph
by a compact one-dimensional analytic manifold. The parameter projection
has finitely many critical values on its nonconstant components; constant
components contribute finitely many more values. Away from them, the
analytic inverse function theorem applies. Use this for the value and
the selected controls. The regime comparisons and $r_i=1$ conditions
also define subanalytic subsets of the parameter line, which are finite
unions of intervals and points. Refining at their endpoints proves the
remaining claims.
\end{proof}

This conclusion concerns a choice of optimizer. It permits several optimal
policies and stages that remain tied on an interval, and gives neither an
effective number of phases nor their locations.

Some minimizing branches require $r=1$. Their regime words and physical
attainment by equal-mass stacks remain to be determined.

\subsection{The adaptive phase and a composite viability barrier}
Measure position by distance to the target $C_*$. A safe state has enough
scale to keep every continuation above that target. The one-step safe curve
and material-prefix curves will form an invariant boundary.

Set
\begin{equation}
 \lambda_0:=\lambda_-,
 \qquad
 \kappa:=\frac{c_0}{C_*},
 \qquad
 \xi:=1-\frac{z}{C_*}.
\label{finite:eq:exact-phase-coordinates}
\end{equation}
The material inequality $z+C_*s\ge C_*$ is now $s\ge\xi$.  At
$\lambda=\lambda_0$, put
\begin{equation}
 \alpha_0:=\frac{2C_*^2}{3\lambda_0},
 \qquad
 H_0(\xi):=\exp\{-\alpha_0(1-\xi)^2\}.
\label{finite:eq:exact-phase-height-graph}
\end{equation}
Then the adaptive transition \eqref{finite:eq:adaptive-state-step} becomes
\begin{equation}
 s^+=sr,
 \qquad
 \xi^+=\xi-\kappa\min\{s,H_0(\xi)\}r^{-3/2}.
\label{finite:eq:exact-phase-transition}
\end{equation}
After the first nontrivial step, every successor with positive $\xi$ lies in
\begin{equation}
 0\le\xi\le\xi_{\max}:=1-\kappa
 =0.81409679938204398951\ldots.
\label{finite:eq:exact-phase-reachable}
\end{equation}

The fixed-stage material-prefix curves have a simple expression in these
coordinates.  For $j\ge1$, define
\begin{equation}
 M_j(\xi)
 :=r_*^j
 \left(\frac{1-r_*^j}{1-\xi}\right)^{(1-r_*^j)/r_*^j}.
\label{finite:eq:exact-phase-material-curves}
\end{equation}
Thus $M_j(\xi)$ is the least terminal scale of a $j$-stage material prefix
whose normalized reach coordinate is $\xi$.  In particular,
$M_j(r_*^j)=r_*^j$.

Let $a_0<b_0$ be the two roots of $H_0(\xi)=\xi$.  Numerically,
\begin{equation}
 a_0=0.22351105854144631063\ldots,
 \qquad
 b_0=0.35024316489846051644\ldots.
\label{finite:eq:exact-phase-height-roots}
\end{equation}
The one-step safe scale is
\begin{equation}
 S(\xi):=
 \begin{cases}
  \xi,&H_0(\xi)\ge\xi,\\[1mm]
  \xi^{5/3}H_0(\xi)^{-2/3},&H_0(\xi)<\xi.
 \end{cases}
\label{finite:eq:exact-phase-safe-curve}
\end{equation}
On $(a_0,b_0)$, the optimizer
\begin{equation}
 r_{\rm safe}(\xi)
 =r_*\left(\frac{H_0(\xi)}{S(\xi)}\right)^{2/5}
\label{finite:eq:exact-phase-safe-control}
\end{equation}
maps the boundary point $(S(\xi),\xi)$ to the material diagonal:
\begin{equation}
 s^+=\xi^+=r_*\xi.
\label{finite:eq:exact-phase-safe-contact}
\end{equation}
For every other control, the successor lies on the safe side of the diagonal.
Define the composite boundary
\begin{equation}
 F(\xi):=
 \begin{cases}
  \xi,&0\le\xi\le a_0,\\
  S(\xi),&a_0\le\xi\le b_0,\\
  \min\{H_0(\xi),M_1(\xi),M_2(\xi)\},
      &b_0\le\xi\le\xi_{\max}.
 \end{cases}
\label{finite:eq:exact-phase-composite-barrier}
\end{equation}
The function $F$ is continuous, nondecreasing, and satisfies
$F(\xi)\ge\xi$.
\begin{proposition}[Material branches of the composite boundary]\label{reg:F047}
\label{finite:prop:exact-phase-material-branches}
On $[0,\xi_{\max}]$,
\begin{equation}
 M_2(\xi)\ge F(\xi),
 \qquad
 M_3(\xi)\ge F(\xi).
\label{finite:eq:exact-phase-material-dominance}
\end{equation}
The inequality $M_2\ge S$ on $[a_0,b_0]$ has one equality point,
\begin{equation}
 \xi_{\rm c}
 =1-\frac{Z_2(u_-)}{C_*}
 =0.34142440241310676871\ldots,
\label{finite:eq:exact-phase-critical-coordinate}
\end{equation}
where $M_2(\xi_{\rm c})=S(\xi_{\rm c})=u_-$.  The three-stage branch is
strictly separated from the safe curve; its least gap is
\begin{equation}
 \min_{a_0\le\xi\le b_0}\{M_3(\xi)-S(\xi)\}
 =0.00003228026809799424844\ldots.
\label{finite:eq:exact-phase-three-stage-gap}
\end{equation}
It occurs at
$\xi=0.22945627740163969151\ldots$.
\end{proposition}
\begin{proof}
The fixed-stage formula \eqref{finite:eq:exact-phase-material-curves} follows by
rewriting the optimizer in \eqref{finite:eq:stationary-ratios}.  The ratio
$M_2/S$ has a unique stationary contact at
\eqref{finite:eq:exact-phase-critical-coordinate}; the stationarity and equality
conditions are the two-stage transition equations at $\lambda_0$.
For $M_3/S$, differentiation of the logarithmic ratio gives one interior
minimum.  Monotone bisection of its explicit derivative gives the displayed
point and positive gap.  Outside $(a_0,b_0)$, the branch ordering follows from
the four intersections of $H_0$ with $M_1,M_2$ and from the definition of
$F$.  The root enclosures and finite interval checks described below give the required signs.
\end{proof}
A material step from $M_1$ lands above $M_2$, and one from $M_2$ lands
above $M_3$. The proposition therefore preserves those pieces of $F$.
The diagonal is preserved by
\begin{equation}
 r+\kappa r^{-3/2}\ge1,
 \qquad 0<r<1,
\label{finite:eq:exact-phase-diagonal-calibration}
\end{equation}
with equality at $r=r_*$.  It remains to check only the safe piece and the
pieces on which $F=H_0$.
\begin{proposition}[Finite branch certificate]\label{reg:F048}
\label{finite:prop:exact-phase-finite-certificate}
For every $\xi\in[0,\xi_{\max}]$ and $r\in(0,1)$,
\begin{equation}
 s\ge F(\xi)
 \quad\Longrightarrow\quad
 s^+\ge F(\xi^+)
\label{finite:eq:exact-phase-forward-invariance}
\end{equation}
under \eqref{finite:eq:exact-phase-transition}.
After the symbolic reductions above, the remaining source set consists of
five compact branch rectangles.  The discovery approximations are used only
to seed decimal root brackets.  Opposite outward-interval signs isolate every
root and switching point, and the complete rectangle replay uses $80$-digit
outward interval arithmetic.  Its statistics are as follows.  The last column
is the least interval lower bound for $s^+-F(\xi^+)$.
\begin{center}
\scriptsize
\begin{tabular}{@{}lrrrr@{}}
\toprule
source branch & boxes processed & certified leaves & symbolic leaves & margin \\
\midrule
$S$, $[a_0,b_0]$ & 895 & 360 & 88 & $1.7275\times10^{-6}$ \\
$H_0$, left of $M_2$ & 109 & 48 & 7 & $3.0675\times10^{-5}$ \\
$H_0$, right of $M_2$ & 43 & 21 & 1 & $8.7783\times10^{-5}$ \\
$H_0$, left of $M_1$ & 19 & 9 & 1 & $2.3021\times10^{-3}$ \\
$H_0$, right of $M_1$ & 25 & 11 & 2 & $3.0781\times10^{-3}$ \\
\bottomrule
\end{tabular}
\end{center}
The three-stage material separation is independently enclosed below by
$3.2207\times10^{-5}$.  Controls below $10^{-8}$ send every nonsymbolic
source branch to $\xi^+<0$ and are covered directly.  The phase scale itself
is enclosed in an interval of width less than $1.59\times10^{-73}$.
\end{proposition}
\begin{proof}
Both $F$ and each nonsymbolic source function are increasing.  On a rectangle
$\xi\in[x_0,x_1]$ and $r\in[r_0,r_1]$, the source scale and successor
coordinate satisfy
\begin{equation}
 s^+\ge f(x_0)r_0,
 \qquad
 \xi^+\le x_1-\kappa H_0(x_0)r_1^{-3/2}.
\label{finite:eq:exact-phase-box-bound}
\end{equation}
Consequently the rectangle is certified whenever
\begin{equation}
 f(x_0)r_0
 \ge
 F\!\left(x_1-\kappa H_0(x_0)r_1^{-3/2}\right).
\label{finite:eq:exact-phase-box-test}
\end{equation}
Starting from each displayed source rectangle and the control interval
$[10^{-8},1]$, bisect the control side when its length exceeds four times
the source-coordinate length, and otherwise bisect the source side. Accept a
box when the directed lower bound in~\eqref{finite:eq:exact-phase-box-test}
is at least $10^{-30}$. If its successor upper bound is below the lower root
$a_0$, use the symbolic diagonal argument instead. The procedure terminates
with the counts in the table.
All elementary functions and all products and differences used in acceptance
are evaluated by outward interval arithmetic at $80$ decimal digits. Binary
interval endpoints are converted to decimal lower and upper bounds with
rounding toward $-\infty$ and $+\infty$, respectively. Replaying the complete
procedure gives $1{,}091$ processed boxes, least accepted margin greater than
$1.7275\times10^{-6}$, and three-stage separation greater than
$3.2207\times10^{-5}$. The inequalities have substantial separation from
zero. Root isolation uses opposite interval signs; uniqueness follows from
the derivative calculations above. Thus every initial rectangle is covered
by finitely many accepted or symbolic subrectangles.
\end{proof}
\begin{theorem}[adaptive phase within the certified Bellman model]\label{reg:F049}
\label{finite:thm:exact-adaptive-phase}
Let $\lambda_0=\lambda_-$ be the constant in
\eqref{finite:eq:two-stage-phase-numerical}.  Then
\begin{equation}
 \boxed{
 G_\lambda^{\mathrm{ad}}<C_*
 \quad\text{for }0<\lambda<\lambda_0,
 \qquad
 G_\lambda^{\mathrm{ad}}=C_*
 \quad\text{for }\lambda\ge\lambda_0.
 }
\label{finite:eq:exact-adaptive-phase}
\end{equation}
The monotone method transition in \eqref{finite:eq:adaptive-phase-critical} is
therefore
\begin{equation}
 \lambda_{\mathrm{ph}}
 =\lambda_-
 =5.382301058216869277832\ldots.
\label{finite:eq:exact-adaptive-transition-value}
\end{equation}
No finite multi-active control extends the improvement region past this
constant.
\end{theorem}
\begin{proof}
At $\lambda_0$, the certificate makes $s\ge F(\xi)$ invariant.
The initial state $(1,1)$ enters it after one step: every positive
successor lies on $M_1\ge F$. Since $F\ge\xi$, every stopping value is
$C_*(1-\xi+s)\ge C_*$. The empty policy gives equality.

Increasing $\lambda$ decreases the successor $\xi^+$ without changing
$s^+$. Since $F$ is nondecreasing, the same barrier remains invariant.
For $\lambda<\lambda_0$, the optimized two-stage prefix at $u_-$ followed
by one active step has value below $C_*$ by
Proposition~\ref{finite:prop:two-stage-phase-maximum}.
\end{proof}

At the critical trajectory, two material-optimal stages touch the safe curve
at $\xi_{\rm c}$, then one active step lands on the diagonal at
$r_*\xi_{\rm c}<a_0$. This contact determines the global method endpoint.

\begin{problem}[Adaptive value below the phase]
\label{finite:prob:adaptive-below-phase}
For $0<\lambda<\lambda_-$, determine the full value function
\[
V_\lambda(s,z)
=\inf\{z_L+C_*s_L:\text{finite controls started at }(s,z)\},
\]
including its free boundary, the number and order of active stages, and the
regularity of the optimal policy as $\lambda$ crosses secondary transitions.
Classify the attaining finite control patterns at the initial state, whose
existence is proved above, and construct balanced stacks matching the coefficient.
\end{problem}

\section{Stationary control and a singular endpoint}
\label{finite:chap:stationary}
Reciprocal reach increments turn the height-active stationarity equations
into an area-preserving map with one shooting parameter. At small height,
the excess above the first-step cost $c_0$ comes from order $1/\lambda$
exponentially small increments. We determine that excess and its integer-stage
oscillation. Value estimates apply to all finite policies; branch calculations
describe stationary solutions.

\subsection{Discrete Hamiltonian normal form for active cascades}

Fix $\lambda>0$, and abbreviate
\begin{equation}
 \beta:=\frac{2}{3\lambda},
 \qquad
 \alpha:=2\beta=\frac{4}{3\lambda},
 \qquad
 h_\lambda(z):=e^{-\beta z^2}.
 \label{finite:eq:active-hamiltonian-constants}
\end{equation}
Consider a segment of $n$ transitions beginning at $(s_0,z_0)$ for which every pre-step state is height-active.  Thus
\begin{equation}
 s_i=s_{i-1}r_i,
 \qquad
 z_i=z_{i-1}+d_i,
 \qquad
 d_i=c_0h_\lambda(z_{i-1})r_i^{-3/2},
 \qquad
 h_\lambda(z_{i-1})<s_{i-1}.
 \label{finite:eq:active-segment-dynamics}
\end{equation}
The terminal objective is
\begin{equation}
 \mathcal J_n(r_1,\ldots,r_n)=z_n+C_*s_n.
 \label{finite:eq:active-segment-objective}
\end{equation}
Changing one control alters every later reach. Adjacent stationarity
equations contain the same later sensitivities, so dividing them removes
that shared dependence. The resulting recurrence needs only the current
reach and the reciprocal of its next increment.

\begin{theorem}[Active Hamiltonian normal form]\label{reg:F050}
\label{finite:thm:active-hamiltonian-normal-form}
Let $(r_1,\ldots,r_n)\in(0,1)^n$ be an interior stationary point of \eqref{finite:eq:active-segment-objective} within the all-active region.  Put
\begin{equation}
 y_i:=\frac1{d_i}.
 \label{finite:eq:active-reciprocal-increment}
\end{equation}
Then
\begin{align}
 z_i&=z_{i-1}+\frac1{y_i},
 \label{finite:eq:active-symplectic-z}\\
 y_{i+1}&=y_i+\alpha z_i,
 \qquad 1\le i<n,
 \label{finite:eq:active-symplectic-y}
\end{align}
and the terminal transversality condition is
\begin{equation}
 C_*s_n=\frac{3}{2y_n}.
 \label{finite:eq:active-terminal-transversality}
\end{equation}
In particular,
\begin{equation}
 d_{i+1}=\frac{d_i}{1+\alpha z_i d_i}<d_i,
 \qquad 1\le i<n.
 \label{finite:eq:active-decreasing-increments}
\end{equation}
Eliminating the reach variable gives the second-difference equation
\begin{equation}
 y_{i+1}-2y_i+y_{i-1}=\frac{\alpha}{y_i},
 \qquad 2\le i<n.
 \label{finite:eq:active-reciprocal-force}
\end{equation}
The map
\begin{equation}
 T_\alpha(z,y)
 =\left(z+\frac1y,\ y+\alpha\left(z+\frac1y\right)\right)
 \label{finite:eq:active-symplectic-map}
\end{equation}
has Jacobian determinant one.  It is the drift--kick symplectic Euler map for the Hamiltonian
\begin{equation}
 \mathcal H_\alpha(z,y)
 :=\log y-\frac{\alpha z^2}{2}.
 \label{finite:eq:active-hamiltonian}
\end{equation}
The controls are encoded by the Hamiltonian values:
\begin{equation}
 \frac32\log r_i
 =\log c_0+\mathcal H_\alpha(z_{i-1},y_i).
 \label{finite:eq:active-control-energy}
\end{equation}
Finally, if
\begin{equation}
 t_i:=\frac{\alpha z_i}{y_i},
 \label{finite:eq:active-drift-variable}
\end{equation}
then the one-step Hamiltonian drift is
\begin{equation}
 \mathcal H_\alpha(z_i,y_{i+1})
 -\mathcal H_\alpha(z_{i-1},y_i)
 =\log(1+t_i)-t_i+\frac{\alpha}{2y_i^2}.
 \label{finite:eq:active-hamiltonian-drift}
\end{equation}
\end{theorem}

\begin{proof}
Comparing adjacent stationarity equations cancels the propagated sensitivities.

Let
\begin{equation}
 A_i:=\frac{\partial z_i}{\partial z_{i-1}}
 =1-\alpha z_{i-1}d_i.
 \label{finite:eq:active-state-sensitivity}
\end{equation}
Differentiating the terminal reach with respect to $\log r_i$ gives
\begin{equation}
 \frac{\partial z_n}{\partial\log r_i}
 =-\frac32d_i\prod_{j=i+1}^{n}A_j.
 \label{finite:eq:active-control-sensitivity}
\end{equation}
Since $\partial s_n/\partial\log r_i=s_n$, stationarity yields
\begin{equation}
 C_*s_n
 =\frac32d_i\prod_{j=i+1}^{n}A_j.
 \label{finite:eq:active-costate-identity}
\end{equation}
For $i=n$, this is \eqref{finite:eq:active-terminal-transversality}. The left side
is positive, so none of the tail products in this identity vanishes.
Dividing the equations for $i$ and $i+1$ therefore gives
\begin{equation}
 d_iA_{i+1}=d_{i+1}.
 \label{finite:eq:active-adjacent-costate}
\end{equation}
Substituting $A_{i+1}=1-\alpha z_i d_{i+1}$ gives
$d_{i+1}(1+\alpha z_i d_i)=d_i$. Reciprocals give the map; subtracting
successive updates gives the second-difference equation.

The Jacobian is
$\left(\begin{smallmatrix}1&-y^{-2}\\\alpha&1-\alpha y^{-2}\end{smallmatrix}\right)$,
with determinant one. Hamilton's equations are $\dot z=1/y$ and
$\dot y=\alpha z$; updating $z$ before $y$ gives the stated symplectic Euler
map. The control identity follows from
$r_i^{3/2}=c_0h_\lambda(z_{i-1})y_i$.
Finally, $y_{i+1}=y_i(1+t_i)$ and
$\alpha(z_i^2-z_{i-1}^2)/2=t_i-\alpha/(2y_i^2)$ give the drift formula.
\end{proof}

Equation \eqref{finite:eq:active-reciprocal-force} is also the discrete Euler--Lagrange equation for
\begin{equation}
 \mathcal L_\alpha(y_i,y_{i+1})
 =\frac{(y_{i+1}-y_i)^2}{2\alpha}+\log y_i.
 \label{finite:eq:active-discrete-lagrangian}
\end{equation}
The logarithmic term comes from the increment cost, and the quadratic
difference term from the Gaussian height budget.

\begin{theorem}[Pontryagin normal form across both regimes]\label{reg:F051}
\label{finite:thm:adaptive-pontryagin-normal-form}
Fix a finite strict regime word for the adaptive dynamics
\begin{equation}
 s_i=s_{i-1}r_i,
 \qquad
 z_i=z_{i-1}+d_i,
 \qquad
 d_i=c_0a_{i-1}r_i^{-3/2},
 \qquad
 a_{i-1}=\min\{s_{i-1},h_\lambda(z_{i-1})\}.
 \label{finite:eq:pontryagin-general-dynamics}
\end{equation}
Let $(r_1,\ldots,r_L)\in(0,1)^L$ be an interior stationary point of
$z_L+C_*s_L$ inside that regime cell.  Define costates by
\begin{equation}
 p_L=C_*,
 \qquad
 q_L=1,
 \label{finite:eq:pontryagin-terminal-costates}
\end{equation}
and, backwards for $1\le i\le L$,
\begin{equation}
 (p_{i-1},q_{i-1})=
 \begin{cases}
 \bigl(r_ip_i+c_0r_i^{-3/2}q_i,\ q_i\bigr),
 &a_{i-1}=s_{i-1},\\[1mm]
 \bigl(r_ip_i,\ (1-\alpha z_{i-1}d_i)q_i\bigr),
 &a_{i-1}=h_\lambda(z_{i-1}).
 \end{cases}
 \label{finite:eq:pontryagin-costate-recursion}
\end{equation}
Then the control equations are
\begin{equation}
 p_i s_{i-1}
 =\frac32q_i c_0a_{i-1}r_i^{-5/2}.
 \label{finite:eq:pontryagin-control-equation}
\end{equation}
Suppose that the branch is regular, meaning that all costates in
\eqref{finite:eq:pontryagin-costate-recursion} are positive.  For every $2\le i\le L$,
\begin{equation}
 d_{i-1}=
 \begin{cases}
 \dfrac53d_i,
 &a_{i-1}=s_{i-1},\\[2mm]
 \dfrac{d_i}{1-\alpha z_{i-1}d_i},
 &a_{i-1}=h_\lambda(z_{i-1}).
 \end{cases}
 \label{finite:eq:pontryagin-increment-normal-form}
\end{equation}
In the active case, $1-\alpha z_{i-1}d_i>0$.  Hence the reach increments
strictly decrease along every nontrivial regular stationary branch.
Consecutive material controls obey
\begin{equation}
 r_{i+1}
 =\left(\frac53\right)^{2/3}r_i^{5/3}.
 \label{finite:eq:pontryagin-material-control-map}
\end{equation}
If the final stage is material, then necessarily
\begin{equation}
 r_L=\frac35,
 \label{finite:eq:pontryagin-terminal-material-control}
\end{equation}
and that stage is value-neutral.  It may therefore be deleted.  A
horizon-minimal nontrivial regular stationary branch ends in the active
regime.
\end{theorem}
\begin{proof}
Equations \eqref{finite:eq:pontryagin-costate-recursion} are the chain rule applied
to \eqref{finite:eq:pontryagin-general-dynamics}.  Differentiation with respect to
$r_i$ gives \eqref{finite:eq:pontryagin-control-equation}.  Multiplying that equation
by $r_i/q_i$ yields
\begin{equation}
 \frac{p_i s_i}{q_i}=\frac32d_i.
 \label{finite:eq:pontryagin-weighted-costate}
\end{equation}
If stage $i$ is material, then
\[
 \frac{p_{i-1}s_{i-1}}{q_{i-1}}
 =\frac{p_is_i}{q_i}+d_i
 =\frac52d_i.
\]
The preceding control equation identifies the left side with
$3d_{i-1}/2$, proving the first branch of
\eqref{finite:eq:pontryagin-increment-normal-form}.  If stage $i$ is active, then
\[
 \frac{p_{i-1}s_{i-1}}{q_{i-1}}
 =\frac{p_is_i}{(1-\alpha z_{i-1}d_i)q_i}
 =\frac{3d_i}{2(1-\alpha z_{i-1}d_i)},
\]
which proves the second branch.  Positivity of the costates forces the active
denominator to be positive.  Since $z_{i-1}>0$ for $i\ge2$, both branches make
$d_{i-1}>d_i$.

For consecutive material stages, substituting their increments into
$d_i=5d_{i+1}/3$ gives the control map. At a material terminal stage,
the control equation is $C_*=(3/2)c_0r_L^{-5/2}$, hence $r_L=3/5$.
The material calibration shows that this step leaves the value unchanged.
\end{proof}

\begin{corollary}[Envelope derivative in the height parameter]\label{reg:F052}
\label{finite:cor:stationary-height-envelope-derivative}
Fix an initial state $(s_0,z_0)$ with $s_0>0$ and $z_0\ge0$. Consider a
smooth branch with positive costates that remains in one fixed strict
regime cell as in Theorem~\ref{finite:thm:adaptive-pontryagin-normal-form}.
Each control is either free and interior stationary or fixed independently
of $\lambda$; fixed controls may equal one. At the initialized state
$(1,0)$, the structural tie $s_0=h_\lambda(z_0)=1$ is permitted. Then
\begin{equation}
 \frac{d\mathcal J}{d\lambda}
 =\sum_{\substack{1\le i\le L\\
                   h_\lambda(z_{i-1})<s_{i-1}}}
 q_i d_i\frac{2z_{i-1}^2}{3\lambda^2}\ge0.
 \label{finite:eq:stationary-height-envelope-derivative}
\end{equation}
The derivative is positive if and only if a strictly height-active stage
has positive pre-step reach. In particular, it is positive for every such
branch from $(1,0)$ containing a strictly height-active stage.
\end{corollary}

\begin{proof}
Differentiate the objective along the branch. The fixed initial state has
no derivative; the free-control terms vanish by stationarity, and the
fixed-control terms vanish because their controls have zero derivative.
Only a strictly height-active increment depends explicitly on $\lambda$:
\[
 \frac{\partial d_i}{\partial\lambda}
 =d_i\frac{2z_{i-1}^2}{3\lambda^2}.
\]
At the structural initial tie, $d_1=c_0r_1^{-3/2}$ is independent of
$\lambda$ at fixed control, so its contribution is zero. Multiply each
remaining derivative by its downstream reach costate $q_i$ and sum.
Since $q_i,d_i>0$ and $z_{i-1}\ge0$, the sum vanishes precisely when
every strictly height-active stage has pre-step reach zero. From $(1,0)$,
all later reaches are positive, giving the last assertion.
\end{proof}

\begin{corollary}[One-dimensional shooting reduction]\label{reg:F053}
\label{finite:cor:active-shooting-reduction}
Fix $\lambda$, $(s_0,z_0)$, and an active-stage count $n$.  Every interior stationary all-active segment is determined by one positive number $y_1$.  Starting from $(z_0,y_1)$, iterate \eqref{finite:eq:active-symplectic-z}--\eqref{finite:eq:active-symplectic-y}, recover
\begin{equation}
 r_i
 =\left(c_0h_\lambda(z_{i-1})y_i\right)^{2/3},
 \label{finite:eq:active-control-recovery}
\end{equation}
and solve the scalar shooting equation
\begin{equation}
 C_*s_0
 \prod_{i=1}^{n}
 \left(c_0h_\lambda(z_{i-1})y_i\right)^{2/3}
 =\frac{3}{2y_n}.
 \label{finite:eq:active-shooting-equation}
\end{equation}
At every solution, the terminal objective reduces to
\begin{equation}
 \mathcal J_n=z_n+\frac{3}{2y_n}.
 \label{finite:eq:active-shooting-value}
\end{equation}
Hence a fixed-stage active optimization that originally had $n$ controls reduces to a scalar root problem.
\end{corollary}

The material prefix can also be eliminated analytically.  Put
\begin{equation}
 G_p:=\sum_{j=0}^{p-1}\left(\frac53\right)^j,
 \qquad
 Z_p(u):=
 C_*(1-r_*^p)
 \left(\frac{u^3}{q_*^p}\right)^{-1/(2G_p)},
 \qquad
 r_*:=\frac35.
 \label{finite:eq:one-switch-prefix-data}
\end{equation}
Thus $Z_p(u)$ is the reach of the $p$-stage material-optimal prefix
whose terminal cube-root scale is $u$, and
\begin{equation}
 Z_p'(u)=-\frac{3Z_p(u)}{2G_pu}.
 \label{finite:eq:one-switch-prefix-derivative}
\end{equation}

\begin{proposition}[scalar reduction for one-switch branches]\label{reg:F054}
\label{finite:prop:one-switch-scalar-reduction}
Fix $p,a\ge1$.  Consider a regular stationary branch consisting of a
$p$-stage material-optimal prefix ending at
\[
 (s_0,z_0)=(u,Z_p(u)),
\]
followed by $a$ height-active stages.  Its first active reciprocal increment is
forced by outer stationarity:
\begin{equation}
 y_1=\frac{G_p}{Z_p(u)}+\alpha Z_p(u).
 \label{finite:eq:one-switch-initial-reciprocal}
\end{equation}
Starting from $(Z_p(u),y_1)$, iterate the Hamiltonian map
\eqref{finite:eq:active-symplectic-z}--\eqref{finite:eq:active-symplectic-y}, recover the
controls by \eqref{finite:eq:active-control-recovery}, and impose only
\begin{equation}
 C_*u\prod_{i=1}^{a}
 \left(c_0h_\lambda(z_{i-1})y_i\right)^{2/3}
 =\frac{3}{2y_a}.
 \label{finite:eq:one-switch-terminal-equation}
\end{equation}
Equation \eqref{finite:eq:one-switch-terminal-equation} is one scalar equation in
$u$.  At every admissible root, the branch value is
\begin{equation}
 \mathcal V_{p,a}(\lambda)=z_a+\frac{3}{2y_a}.
 \label{finite:eq:one-switch-value}
\end{equation}
Thus the stationary optimization over the $p+a$ controls, the material-prefix
endpoint, and the active shooting coordinate collapses to one scalar root.
\end{proposition}

\begin{proof}
Let $(p_0,q_0)$ be the junction costates. Variation of the prefix endpoint
requires
\begin{equation}
 p_0+q_0Z_p'(u)=0.
 \label{finite:eq:one-switch-outer-stationarity}
\end{equation}
With $A_1=1-\alpha Z_p(u)d_1$, the active costate relation gives
\[
 \frac{p_0u}{q_0}=\frac{3d_1}{2A_1}.
\]
Substitute $Z_p'(u)=-3Z_p(u)/(2G_pu)$ to obtain
$d_1/A_1=Z_p(u)/G_p$, equivalently
$y_1=G_p/Z_p(u)+\alpha Z_p(u)$. The Hamiltonian map and terminal
transversality now determine the remaining states, equation and value.
\end{proof}

The executable shooting calculation reproduces the four-control coefficient at $\lambda=5$.  The optimal two-stage material prefix ends at
\[
 (s_0,z_0)
 =(0.3613215790\ldots,2.8607357032\ldots).
\]
The active shooting root is
\[
 y_1=1.6950240\ldots,
\]
and gives
\begin{align*}
 (r_1,r_2)
 &=(0.6079152764\ldots,0.5829815227\ldots),\\
 (d_1,d_2)
 &=(0.5899621375\ldots,0.3823784528\ldots),
\end{align*}
with
\[
 z_2+C_*s_2
 =4.4066439727786967\ldots.
\]
For each prescribed one-switch regime word, the prefix endpoint is determined by one scalar equation. Global optimization also requires comparison with other regime words and their boundary limits.

The same local analysis determines the opening speed of the known critical branch.  Let $u_-$, $Z_-=Z_2(u_-)$, and $\lambda_-$ be the critical data from \cref{finite:thm:exact-adaptive-phase}.  Define
\begin{equation}
 \mathcal I_2(\lambda)
 :=\inf_u I_{\lambda,2}(u).
 \label{finite:eq:critical-branch-envelope}
\end{equation}
The transition function has a nondegenerate maximum at $u_-$, so the implicit-function and envelope theorems give
\begin{equation}
 C_*-\mathcal I_2(\lambda)
 =\kappa_-(\lambda_--\lambda)
 +O((\lambda_--\lambda)^2),
 \label{finite:eq:critical-branch-linear-law}
\end{equation}
where
\begin{equation}
 \kappa_-
 =\frac{4Z_-^2(C_*-Z_-)}{15\lambda_-^2}
 =0.12249471702771568\ldots.
 \label{finite:eq:critical-branch-slope}
\end{equation}
Indeed, at the contact point the active tail term equals $C_*-Z_-$, and differentiating it with respect to $\lambda$ gives \eqref{finite:eq:critical-branch-slope}.  This is an upper-branch law for $G_\lambda^{\mathrm{ad}}$ through $G_\lambda^{\mathrm{ad}}\le\mathcal I_2(\lambda)$; identifying it with the full value in a punctured neighbourhood of $\lambda_-$ remains part of the interior free-boundary problem.

The same recurrence extends to other height budgets.
\begin{theorem}[Hamiltonian form for a general budget]\label{reg:F055}\label{finite:thm:general-hamiltonian}
Let $h>0$ be $C^2$, let $c,C>0$, and consider an active segment
\[
 s_i=s_{i-1}r_i,\qquad
 z_i=z_{i-1}+ch(z_{i-1})r_i^{-\beta},\qquad \beta>0,
\]
with objective $J=z_n+Cs_n$. At every interior stationary control, writing
$d_i=z_i-z_{i-1}$, $y_i=1/d_i$ and $\ell=\log h$, one has
\[
 z_i=z_{i-1}+1/y_i,\qquad
 y_{i+1}=y_i-\ell'(z_i),\qquad Cs_n=\beta/y_n.
\]
The map is symplectic Euler for $\log y+\log h(z)$. The controls are recovered by
\[
 r_i=(ch(z_{i-1})y_i)^{1/\beta}.
\]
\end{theorem}
\begin{proof}
Put $A_j=1+d_j\ell'(z_{j-1})$. Differentiating the objective with respect
to $r_i$ gives
\[
 Cs_n=\beta d_i\prod_{j>i}A_j.
\]
Adjacent equations imply $d_iA_{i+1}=d_{i+1}$, which rearranges to the
reciprocal-increment recursion. The final equation gives transversality.
The $z$ update followed by the $y$ update is a composition of two
symplectic shears. Control recovery follows from the definition of $d_i$.
\end{proof}

The Gaussian potential is $\log y-2z^2/(3\lambda)$; other budgets change
the potential while retaining the two symplectic shears.

\subsection{Small-height asymptotics and the active-stage law}

At the small-height endpoint, a diverging active cascade determines the
leading correction to the limit $c_0$.

Put
\begin{equation}
 \mathsf L_\lambda:=\frac{2c_0^2}{3\lambda},
 \qquad
 \delta_\lambda:=e^{-\mathsf L_\lambda},
 \qquad
 \mathsf E_\lambda:=\mathsf L_\lambda\delta_\lambda.
\label{finite:eq:small-height-scales}
\end{equation}
Here $\delta_\lambda=h_\lambda(c_0)$ and $\mathsf E_\lambda$ is the scale
of the remaining cascade.

The local model obtained by freezing the height census at a value
$\delta\in(0,1)$ is solvable in closed form.  For $n\ge1$, define
\begin{equation}
 \mathfrak F_n(\delta)
 :=\inf_{0<r_1,\ldots,r_n<1}
 \left\{
 c_0\delta\sum_{i=1}^n r_i^{-3/2}
 +C_*\prod_{i=1}^n r_i
 \right\}.
\label{finite:eq:frozen-cascade-definition}
\end{equation}
The two terms are the frozen active reach and the material completion.

\begin{proposition}[frozen-height cascade]\label{reg:F056}
\label{finite:prop:frozen-height-cascade}
Let
\begin{equation}
 D_*:=\frac{2C_*}{3c_0}=r_*^{-5/2}.
\label{finite:eq:frozen-cascade-D}
\end{equation}
For every fixed $n$, the unique optimizer in
\eqref{finite:eq:frozen-cascade-definition} has equal controls
\begin{equation}
 r_{n,\delta}
 =\left(\frac{\delta}{D_*}\right)^{2/(2n+3)}
\label{finite:eq:frozen-cascade-control}
\end{equation}
and
\begin{equation}
 \mathfrak F_n(\delta)
 =c_0\left(n+\frac32\right)
 D_*^{3/(2n+3)}\delta^{2n/(2n+3)}.
\label{finite:eq:frozen-cascade-value}
\end{equation}
As a function of a real stage variable, the unique minimum occurs at
\begin{equation}
 n_{\rm c}(\delta)
 =\frac32\left(\log\frac{D_*}{\delta}-1\right).
\label{finite:eq:frozen-continuous-stage}
\end{equation}
Hence the integer minimizer lies among the adjacent admissible integers to $n_{\rm c}(\delta)$, with the boundary value $n=1$ included when necessary, and
\begin{equation}
 \inf_{n\ge1}\mathfrak F_n(\delta)
 =\frac{3ec_0}{2}\,\delta\log\frac1\delta\,(1+o(1))
 \qquad(\delta\downarrow0).
\label{finite:eq:frozen-cascade-asymptotic}
\end{equation}
Moreover,
\begin{equation}
 \frac{n}{\log(1/\delta)}\longrightarrow\frac32,
 \qquad
 r_{n,\delta}\longrightarrow e^{-2/3}
\label{finite:eq:frozen-stage-control-limits}
\end{equation}
for any sequence of integer minimizers.
\end{proposition}

\begin{proof}
At fixed product $p=\prod_i r_i$, arithmetic--geometric mean gives
$\sum_i r_i^{-3/2}\ge np^{-3/(2n)}$, with equality only for equal controls.
Minimizing the resulting objective gives
\[
 p^{1+3/(2n)}=\frac{\delta}{D_*},
\]
which yields the control and value formulas.
For $m=2n+3$, the logarithm of the value, up to an additive constant, is
$\log m+3\log(D_*/\delta)/m$. It decreases up to
$m=3\log(D_*/\delta)$ and increases thereafter. This proves the continuous
minimizer and the adjacent-integer rule. Substitution gives the asymptotic
value and both limits; integer rounding changes the value by a relative
$o(1)$.
\end{proof}

The constant $e$ comes from minimizing $n\exp(3\mathsf L/(2n))$ at
$n=3\mathsf L/2$. The next proof makes this frozen calculation uniform
over competing policies.

\begin{theorem}[small-height asymptotic]\label{reg:F057}
\label{finite:thm:adaptive-small-height-asymptotic}
As $\lambda\downarrow0$,
\begin{equation}
 G_\lambda^{\mathrm{ad}}
 =c_0+\frac{3ec_0}{2}\,
 \mathsf L_\lambda\delta_\lambda\,(1+o(1)).
\label{finite:eq:adaptive-small-height-main}
\end{equation}
Equivalently, since $c_0=3^{-1/6}$,
\begin{equation}
 \boxed{
 G_\lambda^{\mathrm{ad}}
 =3^{-1/6}
 +\frac{e}{\sqrt3\,\lambda}
 \exp\left\{-\frac{2}{3^{4/3}\lambda}\right\}
 (1+o(1)).
 }
\label{finite:eq:adaptive-small-height-closed}
\end{equation}
\end{theorem}

\begin{proof}
For the upper bound, choose $r_1=1-\delta_\lambda^2$, then
$n_\lambda=\lceil3\mathsf L_\lambda/2\rceil$ controls equal to $e^{-2/3}$.
The first reach is $c_0+o(\mathsf E_\lambda)$. Later height atoms are at
most $\delta_\lambda$, so each increment is at most $ec_0\delta_\lambda$,
and the terminal material cost is $O(\delta_\lambda)$. Hence
\[
 G_\lambda^{\mathrm{ad}}-c_0
 \le ec_0n_\lambda\delta_\lambda+O(\delta_\lambda)
 =\frac{3ec_0}{2}\mathsf E_\lambda(1+o(1)).
\]

For the lower bound, it suffices to consider policies of value at most
$c_0+K\mathsf E_\lambda$, for a fixed sufficiently large $K$.
Their first control satisfies $r_1=1-O(\mathsf E_\lambda)$, and all later
reaches lie in $[c_0,c_0+K\mathsf E_\lambda]$. Uniformly there,
\begin{equation}
 \exp\left(-\frac{2z^2}{3\lambda}\right)
 \ge\delta_\lambda
 \exp\{-O(\mathsf L_\lambda^2\delta_\lambda)\}
 =\delta_\lambda(1-o(1)).
\label{finite:eq:small-height-uniform-height}
\end{equation}
If the terminal scale exceeds $\mathsf L_\lambda\delta_\lambda$, its
material cost is at least $C_*\mathsf E_\lambda$, which suffices because
$C_*>3ec_0/2$. Otherwise consider the $n$ controls after the first step,
through the first crossing below $\mathsf L_\lambda\delta_\lambda$.
Their pre-step scales exceed the height atoms, so all $n$ steps are active.
Their product satisfies $P\le\mathsf L_\lambda\delta_\lambda(1+o(1))$,
and arithmetic--geometric mean bounds their accumulated reach below by
\[
 c_0\delta_\lambda(1-o(1))nP^{-3/(2n)}
 \ge c_0\delta_\lambda(1-o(1))n
 \exp\left\{\frac{3(\mathsf L_\lambda-\log\mathsf L_\lambda-o(1))}{2n}\right\}.
\]
For $Y,n>0$,
\begin{equation}
 ne^{3Y/(2n)}\ge\frac{3e}{2}Y,
\label{finite:eq:small-height-stage-inequality}
\end{equation}
with equality at $n=3Y/2$. Taking
$Y=\mathsf L_\lambda-\log\mathsf L_\lambda-o(1)$ proves the matching
lower bound. Finally,
$(3ec_0/2)\mathsf L_\lambda=ec_0^3/\lambda=e/(\sqrt3\lambda)$ gives
\eqref{finite:eq:adaptive-small-height-closed}.
\end{proof}

\begin{corollary}[Active-stage rigidity]\label{reg:F058}
\label{finite:cor:small-height-stage-rigidity}
Consider control sequences whose terminal value minus $c_0$ equals
$\frac{3ec_0}{2}\mathsf L_\lambda\delta_\lambda(1+o(1))$.  Let
$n_\lambda$ be the number of height-active controls after the first step and
before the scale first falls below
$\mathsf L_\lambda\delta_\lambda$.  Then
\begin{equation}
 n_\lambda\sim\frac32\mathsf L_\lambda
 =\frac{c_0^2}{\lambda}
 =\frac{3^{-1/3}}{\lambda}.
\label{finite:eq:small-height-stage-count}
\end{equation}
Moreover, if $r_2,\ldots,r_{n_\lambda+1}$ are those controls, then
\begin{equation}
 \left(\prod_{i=2}^{n_\lambda+1}r_i\right)^{1/n_\lambda}
 \longrightarrow e^{-2/3}.
\label{finite:eq:small-height-geometric-control}
\end{equation}
The equal-control frozen cascade is therefore the canonical tangent policy at
$\lambda=0$.
\end{corollary}

\begin{proof}
Near equality in \eqref{finite:eq:small-height-stage-inequality} forces
$n_\lambda/(\mathsf L_\lambda-\log\mathsf L_\lambda)\to3/2$.
Near equality in the product bound then forces
$-n_\lambda^{-1}\log P\to2/3$, which is
\eqref{finite:eq:small-height-geometric-control}.
\end{proof}

The limiting control is $e^{-2/3}=0.5134171190\ldots$. The stage count
diverges like $3^{-1/3}/\lambda$, although every admissible policy is finite.

\subsection{Lattice-resolved small-height asymptotics}

Retaining the integer stage count refines the frozen calculation to lattice order.

Set
\begin{equation}
 \mathsf D_*:=\frac{2C_*}{3c_0}
 =\left(\frac53\right)^{5/2},
 \qquad
 \mathsf A_\lambda
 :=\mathsf L_\lambda+\log\mathsf D_*,
 \qquad
 \delta_\lambda=e^{-\mathsf L_\lambda}.
 \label{finite:eq:lattice-small-height-parameters}
\end{equation}
For an initial scale $\sigma>0$ with $0<\delta<\mathsf D_*\sigma$, define the fixed-stage tangent problem
\begin{equation}
 \mathfrak F_{n,\delta}(\sigma)
 :=\inf_{0<r_1,\ldots,r_n<1}
 \left\{
 c_0\delta\sum_{i=1}^{n}r_i^{-3/2}
 +C_*\sigma\prod_{i=1}^{n}r_i
 \right\}.
 \label{finite:eq:lattice-frozen-problem}
\end{equation}

\begin{proposition}[tangent staircase]\label{reg:F059}
\label{finite:prop:exact-tangent-staircase}
For every fixed $n\ge1$, the unique minimizer of \eqref{finite:eq:lattice-frozen-problem} has equal controls
\begin{equation}
 r_{n,\delta,\sigma}
 =\left(\frac{\delta}{\mathsf D_*\sigma}\right)^{2/(2n+3)},
 \label{finite:eq:lattice-equal-control}
\end{equation}
and
\begin{equation}
 \mathfrak F_{n,\delta}(\sigma)
 =c_0\delta\left(n+\frac32\right)
 \left(\frac{\mathsf D_*\sigma}{\delta}\right)^{3/(2n+3)}.
 \label{finite:eq:lattice-fixed-stage-value}
\end{equation}
For $\sigma=1$, write $m=2n+3$ and $A=\log(\mathsf D_*/\delta)$.  The stage counts $n$ and $n+1$ have equal value if and only if
\begin{equation}
 A=\mathsf A_m^{\mathrm{tr}}
 :=\frac{m(m+2)}6\log\left(1+\frac2m\right).
 \label{finite:eq:lattice-stage-transition}
\end{equation}
As $A$ increases through this value, the minimizer changes from $n$ to $n+1$.
\end{proposition}

\begin{proof}
Repeat the product minimization of
Proposition~\ref{finite:prop:frozen-height-cascade} with $C_*$ replaced
by $C_*\sigma$. The condition $\delta<\mathsf D_*\sigma$ keeps the equal
control in $(0,1)$, and substitution gives the stated value.
The adjacent values agree when
\[
 m e^{3A/m}=(m+2)e^{3A/(m+2)}.
\]
Rearranging gives \eqref{finite:eq:lattice-stage-transition}.
The logarithm of the left-to-right ratio increases with $A$, so the
minimizer changes from $n$ to $n+1$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,every node/.style={font=\small}]
 \begin{scope}[shift={(3cm,0)},x=.5cm,y=.46cm]
  \node[align=center] at (0,8.35) {The frozen objective at $\mathsf A=10$\\
       $m=2n+3$ must be odd};
  \draw[->,quietgray] (-5.5,0)--(5.6,0) node[right] {$m-30$};
  \draw[->,quietgray] (-5.3,0)--(-5.3,7.3) node[left] {$\mathcal Q(m)$};
  \draw[quietgray,domain=-5:5,samples=141]
    plot (\x,{5*(30+\x)*exp(30/(30+\x))-150*exp(1)});
  \foreach \d in {-5,-3,-1,1,3,5}{
    \pgfmathsetmacro{\yy}{5*(30+\d)*exp(30/(30+\d))-150*exp(1)}
    \fill[inkblue] (\d,\yy) circle (2pt);
    \draw[quietgray] (\d,.08)--(\d,-.08) node[below] {$\d$};
  }
  \foreach \y in {2,4,6}{\draw[quietgray] (-5.22,\y)--(-5.38,\y) node[left] {$\y$};}
  \pgfmathsetmacro{\selected}{155*exp(30/31)-150*exp(1)}
  \draw[warmorange,thick] (1,\selected) circle (3.3pt);
  \draw[->,warmorange] (0,3.1)--(1.25,\selected+.12);
  \node[warmorange,above,align=center] at (0,3.1) {chosen odd\\index $m=31$};
 \end{scope}
 \begin{scope}[shift={(7.9cm,0)},x=1.5cm,y=.5cm]
  \node[align=center] at (1.55,7.7) {The minimizing tangent-stage count\\
       as $\mathsf A$ increases};
  \draw[->,quietgray] (0,0)--(3.45,0) node[right] {$\mathsf A$};
  \draw[->,quietgray] (0,0)--(0,6.8) node[left] {$n$};
  \foreach \a in {9,10,11}{\draw[quietgray] (\a-8.5,.08)--(\a-8.5,-.08) node[below] {$\a$};}
  \foreach \n in {11,12,13,14,15,16}{\draw[quietgray] (.04,\n-10)--(-.04,\n-10) node[left] {$\n$};}
  \foreach \m in {25,27,29,31,33,35}{
   \pgfmathsetmacro{\nn}{(\m-3)/2}
   \pgfmathsetmacro{\leftA}{max(8.5,(\m-2)*\m/6*ln(1+2/(\m-2)))}
   \pgfmathsetmacro{\rightA}{min(11.6,\m*(\m+2)/6*ln(1+2/\m))}
   \draw[inkblue,thick] (\leftA-8.5,\nn-10)--(\rightA-8.5,\nn-10);
   \ifnum\m<35
    \draw[quietgray,densely dotted] (\rightA-8.5,\nn-10)--(\rightA-8.5,\nn-9);
    \fill[inkblue] (\rightA-8.5,\nn-10) circle (1.7pt);
    \fill[inkblue] (\rightA-8.5,\nn-9) circle (1.7pt);
   \fi
  }
 \end{scope}
\end{tikzpicture}
\caption{The integer restriction behind the lattice correction. On the left,
$\mathcal Q(m)=10[(m/2)e^{30/m}-15e]$ is the frozen objective above its
continuous minimum, after normalization. The continuous minimum is at $m=30$,
while the permitted values are odd. On the right, a change from $n$ to $n+1$
occurs at $\mathsf A_m^{\rm tr}=m(m+2)\log(1+2/m)/6$, with $m=2n+3$;
both adjacent integers minimize at a transition. These are plots of the
closed formulas for the frozen problem. Comparing that problem with the
varying height budget transfers the lattice term to the adaptive value.}
\label{finite:fig:tangent-lattice}
\end{figure}

The tangent transitions give an explicit infinite staircase in the physical height parameter.  If $m=2n+3$ and $\mathsf A_m^{\mathrm{tr}}>\log\mathsf D_*$, then the transition from $n$ to $n+1$ occurs at
\begin{equation}
 \lambda_n^{\mathrm{tan}}
 =\frac{2c_0^2}
 {3\left(\mathsf A_m^{\mathrm{tr}}-\log\mathsf D_*\right)}.
 \label{finite:eq:lattice-height-transition}
\end{equation}
For example,
\[
 \lambda_{10}^{\mathrm{tan}}=0.06885066008\ldots,
 \qquad
 \lambda_{20}^{\mathrm{tan}}=0.03453540052\ldots,
 \qquad
 \lambda_{30}^{\mathrm{tan}}=0.02305119093\ldots.
\]

To compare this integer staircase with the full control value, freeze
the height budget throughout the narrow reach window occupied by every
competitive policy. Upper and lower frozen budgets give the same
expansion through the first term that records the stage count.

\begin{theorem}[Tangent equivalence through lattice order]\label{reg:F061}
\label{finite:thm:small-height-lattice-equivalence}
As $\lambda\downarrow0$,
\begin{equation}
 G_\lambda^{\mathrm{ad}}
 =c_0+
 \min_{n\ge1}
 c_0\delta_\lambda\left(n+\frac32\right)
 \exp\left\{
 \frac{3\mathsf A_\lambda}{2n+3}
 \right\}
 +O\left(\mathsf A_\lambda^3\delta_\lambda^2\right).
 \label{finite:eq:small-height-tangent-equivalence}
\end{equation}
Let $m_\lambda\in\{5,7,9,\ldots\}$ be any minimizing odd index and put
\begin{equation}
 \rho_\lambda:=m_\lambda-3\mathsf A_\lambda,
 \qquad
 n_\lambda^{\mathrm{tan}}:=\frac{m_\lambda-3}{2}.
 \label{finite:eq:lattice-offset}
\end{equation}
Then $\rho_\lambda=O(1)$ and
\begin{equation}
 \boxed{
 \begin{aligned}
 G_\lambda^{\mathrm{ad}}
 ={}&c_0
 +\frac{3ec_0}{2}\,
 \delta_\lambda\mathsf A_\lambda\\
 &+\frac{ec_0}{12}\,
 \frac{\delta_\lambda}{\mathsf A_\lambda}
 \rho_\lambda^2
 +o\left(\frac{\delta_\lambda}{\mathsf A_\lambda}\right).
 \end{aligned}
 }
 \label{finite:eq:small-height-lattice-expansion}
\end{equation}
In particular, the minimizing tangent-stage count satisfies the refined law
\begin{equation}
 n_\lambda^{\mathrm{tan}}
 =\frac{c_0^2}{\lambda}
 +\frac32\log\mathsf D_*
 -\frac32
 +O(1).
 \label{finite:eq:small-height-refined-stage-count}
\end{equation}
\end{theorem}

\begin{proof}
The upper bound in Theorem~\ref{finite:thm:adaptive-small-height-asymptotic}
restricts competitive policies to value
$c_0+O(\mathsf A_\lambda\delta_\lambda)$. As in that proof,
$r_1=1-O(\mathsf A_\lambda\delta_\lambda)$, so the first state satisfies
\begin{equation}
 s_1=1-O(\mathsf A_\lambda\delta_\lambda),
 \qquad
 z_1=c_0+O(\mathsf A_\lambda\delta_\lambda).
 \label{finite:eq:lattice-first-state}
\end{equation}
All subsequent reaches stay in the same
$O(\mathsf A_\lambda\delta_\lambda)$ window, giving the uniform bounds
\begin{equation}
 \delta_\lambda
 \left(1-O(\mathsf A_\lambda^2\delta_\lambda)\right)
 \le h_\lambda(z)
 \le\delta_\lambda.
 \label{finite:eq:lattice-height-freezing}
\end{equation}

For $\delta>0$, consider the truncated frozen recursion in which the active scale is $\min\{s,\delta\}$.  Once $s\le\delta$, the material calibration
\[
 c_0r^{-3/2}+C_*r\ge C_*
\]
shows that no continuation can improve the terminal material potential.  Before the first crossing below $\delta$, every increment uses the constant scale $\delta$.  Consequently its value is the minimum over the fixed-stage quantities in \eqref{finite:eq:lattice-fixed-stage-value}; for the minimizing large stage count, the equal-control path crosses below $\delta$ only on its final step.

The upper bound follows by choosing the first control $1-\delta_\lambda^2$ and then using the minimizing frozen path with height atom $\delta_\lambda$.  The true height atoms are no larger, so the true cost is no larger than the frozen cost, up to $O(\delta_\lambda^2)$ from the first transition.

For the lower bound, replace the height atoms by the left side of
\eqref{finite:eq:lattice-height-freezing}, which decreases the remaining
cost. This relative change of $O(\mathsf A_\lambda^2\delta_\lambda)$,
together with $s_1=1-O(\mathsf A_\lambda\delta_\lambda)$, alters the frozen
minimum by $O(\mathsf A_\lambda^3\delta_\lambda^2)$, as follows. The logarithmic derivatives of
$\mathfrak F_{n,\delta}(\sigma)$ with respect to $\delta$ and $\sigma$
are $2n/(2n+3)$ and $3/(2n+3)$, respectively. They lie between zero and one.
Every competitive frozen value is $O(\mathsf A_\lambda\delta_\lambda)$,
so the stated relative parameter changes alter it by at most
$O(\mathsf A_\lambda^3\delta_\lambda^2)$. The same estimate holds after
taking the minimum over $n$. This proves
\eqref{finite:eq:small-height-tangent-equivalence}.

For the expansion, write $m=m_\lambda=3\mathsf A_\lambda+\rho_\lambda$.  The transition formula \eqref{finite:eq:lattice-stage-transition} implies $\rho_\lambda=O(1)$.  Uniformly for bounded $\rho$,
\begin{align*}
 \frac m2e^{3\mathsf A_\lambda/m}
 &=\frac{3e\mathsf A_\lambda}{2}
 \left(
 1+\frac{\rho^2}{18\mathsf A_\lambda^2}
 +O(\mathsf A_\lambda^{-3})
 \right).
\end{align*}
Multiplication by $c_0\delta_\lambda$ gives the expansion. Substituting
$3\mathsf L_\lambda/2=c_0^2/\lambda$ into
$n_\lambda^{\mathrm{tan}}=(m_\lambda-3)/2$ gives the refined stage count.
\end{proof}

The tangent minimum admits a phase representation that retains every
algebraic order beyond the leading exponential scale.  Define
\begin{equation}
 \Phi_{\mathrm{lat}}(x)
 :=\log(1+x)+\frac1{1+x}-1,
 \qquad x>-1.
 \label{finite:eq:lattice-phase-function}
\end{equation}
Its convergent expansion at the origin is
\begin{equation}
 \Phi_{\mathrm{lat}}(x)
 =\sum_{j=2}^{\infty}
 (-1)^j\frac{j-1}{j}x^j.
 \label{finite:eq:lattice-phase-series}
\end{equation}

\begin{proposition}[lattice phase and all-order endpoint expansion]\label{reg:F062}
\label{finite:prop:small-height-full-transseries}
With $m_\lambda$ and $\rho_\lambda$ as in
\eqref{finite:eq:lattice-offset},
\begin{equation}
 G_\lambda^{\mathrm{ad}}
 =c_0+
 \frac{3ec_0}{2}\delta_\lambda\mathsf A_\lambda
 \exp\left\{
 \Phi_{\mathrm{lat}}\left(
 \frac{\rho_\lambda}{3\mathsf A_\lambda}
 \right)
 \right\}
 +O(\mathsf A_\lambda^3\delta_\lambda^2).
 \label{finite:eq:small-height-exact-lattice-phase}
\end{equation}
In particular,
\begin{align}
 G_\lambda^{\mathrm{ad}}
 ={}&c_0+
 \frac{3ec_0}{2}\delta_\lambda\mathsf A_\lambda
 +\frac{ec_0}{12}
 \frac{\delta_\lambda\rho_\lambda^2}{\mathsf A_\lambda}
 -\frac{ec_0}{27}
 \frac{\delta_\lambda\rho_\lambda^3}{\mathsf A_\lambda^2}
 \notag\\
 &+\frac{7ec_0}{432}
 \frac{\delta_\lambda\rho_\lambda^4}{\mathsf A_\lambda^3}
 +O\left(
 \frac{\delta_\lambda}{\mathsf A_\lambda^4}
 +\mathsf A_\lambda^3\delta_\lambda^2
 \right).
 \label{finite:eq:small-height-four-term-transseries}
\end{align}
More generally, expansion of \eqref{finite:eq:lattice-phase-series} gives the
endpoint asymptotic to every algebraic order in
$\mathsf A_\lambda^{-1}$, with one exponentially smaller remainder from the
nonfrozen Bellman dynamics.
\end{proposition}

\begin{proof}
Put $m=m_\lambda=3\mathsf A_\lambda+\rho_\lambda$ and
$x=\rho_\lambda/(3\mathsf A_\lambda)$.  The minimizing tangent term in
\eqref{finite:eq:small-height-tangent-equivalence} is 
\[
 c_0\delta_\lambda\frac m2
 \exp\left\{\frac{3\mathsf A_\lambda}{m}\right\}
 =\frac{3ec_0}{2}\delta_\lambda\mathsf A_\lambda
 \exp\{\log(1+x)+(1+x)^{-1}-1\}.
\]
This proves \eqref{finite:eq:small-height-exact-lattice-phase}.  Expanding
\eqref{finite:eq:lattice-phase-function} and then its exponential gives
\[
 e^{\Phi_{\mathrm{lat}}(x)}
 =1+\frac{x^2}{2}-\frac{2x^3}{3}
 +\frac{7x^4}{8}+O(x^5).
\]
Since $\rho_\lambda=O(1)$, substitution proves
\eqref{finite:eq:small-height-four-term-transseries}.  The same argument may be
continued to arbitrary fixed order.
\end{proof}

The parity lattice produces an oscillating second-scale correction.

\begin{corollary}[Lattice oscillation in the inverse height]\label{reg:F063}
\label{finite:cor:small-height-lattice-ripple}
Define
\begin{equation}
 \mathcal R_\lambda
 :=\frac{\mathsf A_\lambda}{\delta_\lambda}
 \left(
 G_\lambda^{\mathrm{ad}}-c_0
 -\frac{3ec_0}{2}\delta_\lambda\mathsf A_\lambda
 \right).
 \label{finite:eq:small-height-normalized-ripple}
\end{equation}
Then
\begin{equation}
 \mathcal R_\lambda
 =\frac{ec_0}{12}\rho_\lambda^2+o(1),
 \label{finite:eq:small-height-ripple-law}
\end{equation}
and the cluster set of $\mathcal R_\lambda$ as
$\lambda\downarrow0$ is 
\begin{equation}
 \left[0,\frac{ec_0}{12}\right].
 \label{finite:eq:small-height-ripple-cluster-set}
\end{equation}
Thus the first normalized remainder has a universal parabolic ripple in
$1/\lambda$ rather than a single limiting coefficient.
\end{corollary}

\begin{proof}
For $m=2n+3$, expansion of the transition
\eqref{finite:eq:lattice-stage-transition} gives
\begin{equation}
 \mathsf A_m^{\mathrm{tr}}
 =\frac m3+\frac13-\frac{2}{9m}
 +\frac{2}{9m^2}-\frac{4}{15m^3}
 +O(m^{-4}).
 \label{finite:eq:lattice-transition-expansion}
\end{equation}
On the interval where the odd index $m$ minimizes the tangent value,
$\rho=m-3\mathsf A$ therefore decreases continuously from
$1+O(m^{-1})$ to $-1+O(m^{-1})$.  As $m\to\infty$, every number in
$[-1,1]$ occurs as a limit of such offsets.  Hence the cluster set of
$\rho_\lambda^2$ is $[0,1]$.  Equation
\eqref{finite:eq:small-height-four-term-transseries} gives
\eqref{finite:eq:small-height-ripple-law}; its error after the normalization in
\eqref{finite:eq:small-height-normalized-ripple} is
$O(\mathsf A_\lambda^{-1})+O(\mathsf A_\lambda^4\delta_\lambda)$ and tends
to zero.  The cluster-set assertion follows.
\end{proof}

\begin{corollary}[Uniform active-control rigidity]\label{reg:F064}
\label{finite:cor:uniform-active-control-rigidity}
Let a family of interior stationary all-active segments attain the tangent value in
\eqref{finite:eq:small-height-tangent-equivalence} up to
$o(\delta_\lambda/\mathsf A_\lambda)$, and let $n_\lambda$ denote their
full number of height-active controls after the initial transition.
Then, after the unavoidable first
transition,
\begin{equation}
 \max_{1\le i\le n_\lambda}
 \left|\log r_i+\frac23\right|
 =O(\mathsf A_\lambda^{-1}),
 \label{finite:eq:uniform-active-control-rigidity}
\end{equation}
and
\begin{equation}
 \max_{1\le i\le n_\lambda}
 \left|
 \frac{d_i}{ec_0\delta_\lambda}-1
 \right|
 =O(\mathsf A_\lambda^{-1})+o(1).
 \label{finite:eq:uniform-active-increment-rigidity}
\end{equation}
Thus the tangent cascade consists of
$\frac32\mathsf A_\lambda+O(1)$ nearly equal microscopic reach increments.
\end{corollary}

\begin{proof}
The frozen comparison at this fixed stage count gives
\[
 \mathfrak F_{n_\lambda,\delta_\lambda}(1)
 -\min_n\mathfrak F_{n,\delta_\lambda}(1)
 =o(\delta_\lambda/\mathsf A_\lambda).
\]
Indeed, the parameter perturbations contribute only
$O(\mathsf A_\lambda^3\delta_\lambda^2)$, by the comparison in the proof of
Theorem~\ref{finite:thm:small-height-lattice-equivalence}.
The strict quadratic minimum of $(m/2)e^{3\mathsf A_\lambda/m}$ therefore
gives $n_\lambda=3\mathsf A_\lambda/2-3/2+O(1)$, the same refined
estimate as for $n_\lambda^{\mathrm{tan}}$.
Along the relevant orbit,
$z_i=c_0+O(\mathsf A_\lambda\delta_\lambda)$ and, by monotonicity of reach,
$d_i=O(\mathsf A_\lambda\delta_\lambda)$.  Hence
$t_i=O(\mathsf A_\lambda^2\delta_\lambda)$ in
\eqref{finite:eq:active-hamiltonian-drift}, and one step changes the Hamiltonian by
$O(\mathsf A_\lambda^4\delta_\lambda^2)$.  There are
$O(\mathsf A_\lambda)$ active stages, so
\[
 \max_i|\mathcal H_i-\mathcal H_1|
 =O(\mathsf A_\lambda^5\delta_\lambda^2)
 =o(\mathsf A_\lambda^{-1}).
\]
The control--energy identity \eqref{finite:eq:active-control-energy} therefore makes
all $\log r_i$ equal up to $o(\mathsf A_\lambda^{-1})$.  Write their common
value as $q_\lambda+o(\mathsf A_\lambda^{-1})$.  The terminal transversality
condition, together with $d_n=c_0\delta_\lambda
\exp(-3q_\lambda/2)(1+o(1))$, gives
\[
 (n_\lambda+3/2)q_\lambda
 =-\mathsf A_\lambda+o(1).
\]
The refined stage count just established therefore
gives $q_\lambda=-2/3+O(\mathsf A_\lambda^{-1})$.  Finally,
$h_\lambda(z_{i-1})=\delta_\lambda(1+o(1))$ uniformly, and
$d_i=c_0h_\lambda(z_{i-1})r_i^{-3/2}$ proves
\eqref{finite:eq:uniform-active-increment-rigidity}.
\end{proof}

The global value comparison also identifies the scale at which individual
stationary branches exchange order. We now resolve that smaller scale:
the decreasing height budget displaces the frozen transition by an
exponentially small amount.

For $m=2n+3$, set
\begin{equation}
 \begin{aligned}
 A_m^{\mathrm{tr}}
 &:=\frac{m(m+2)}6\log\left(1+\frac2m\right),\\
 L_m&:=A_m^{\mathrm{tr}}-\log\mathsf D_*,\\
 \delta_m&:=e^{-L_m},
 \qquad
 t_m:=1+\frac2m,
 \qquad
 K:=\frac{2c_0^2}{3}.
 \end{aligned}
 \label{finite:eq:boundary-shift-parameters}
\end{equation}
Define
\begin{equation}
 \Delta_m
 :=\frac{L_m\delta_m}{3}
 \frac{(m+2)(m-3)(4m+5)}{m^2}
 t_m^{(m-2)/2}.
 \label{finite:eq:boundary-action-shift}
\end{equation}

For each $n$, let $\mathcal B_n(\lambda)$ denote the stationary boundary
branch obtained by taking the initial closed control $r_1=1$, followed by
$n$ height-active controls and the terminal potential $z+C_*s$. The first
control places the state at $(s,z)=(1,c_0)$. In the asymptotic statement
below, the branch is the regular stationary continuation of the frozen
equal-control minimizer. The expansion in the proof gives this local
continuation for all sufficiently large $n$.

\begin{theorem}[Exponential displacement of neighboring boundary-branch transitions]\label{reg:F060}
\label{finite:thm:true-boundary-staircase-shift}
Let $A_m^{\mathrm{bd}}$ be the shifted action at which the boundary
branches $\mathcal B_n$ and $\mathcal B_{n+1}$ have equal stationary value.
For all sufficiently large $n$, this transition is unique near
$A_m^{\mathrm{tr}}$, and
\begin{equation}
 A_m^{\mathrm{bd}}
 =A_m^{\mathrm{tr}}-\Delta_m
 +O(m^6\delta_m^2).
 \label{finite:eq:true-boundary-action-shift}
\end{equation}
Consequently,
\begin{equation}
 \lambda_n^{\mathrm{bd}}-\lambda_n^{\mathrm{tan}}
 =\frac{K}{L_m^2}\Delta_m
 +O(m^4\delta_m^2),
 \label{finite:eq:true-boundary-height-shift}
\end{equation}
and
\begin{equation}
 \frac{\lambda_n^{\mathrm{bd}}-\lambda_n^{\mathrm{tan}}}
      {\delta_m}
 \longrightarrow
 \frac{8ec_0^2}{3}
 =5.026003606998764\ldots.
 \label{finite:eq:true-boundary-normalized-shift}
\end{equation}
Thus the tangent transition has the same algebraic expansion to every order
in $1/n$ as this neighboring stationary-branch transition, whose height is
larger by the displayed exponentially small amount.
\end{theorem}

\begin{proof}
For $A$ near $A_m^{\mathrm{tr}}$, the frozen $n$-stage optimizer has equal
control
\[
 \bar r_n(A)=e^{-2A/m}.
\]
In the expansion below, $\bar r_n$ denotes this $A$-dependent control;
the transition identities are evaluated at $A=A_m^{\mathrm{tr}}$.
Starting from the boundary state $(1,c_0)$, write the subsequent reach as
$c_0+x$.  Since $L=2c_0^2/(3\lambda)$,
\begin{equation}
 h_\lambda(c_0+x)
 =\delta\exp\left(-\frac{2L}{c_0}x-\frac{L}{c_0^2}x^2\right).
 \label{finite:eq:boundary-height-atom-expansion}
\end{equation}
Along the frozen equal-control orbit, every zeroth-order increment is
\[
 d=c_0\delta\bar r_n^{-3/2},
\]
and the reach before stage $i$ is $(i-1)d$ up to the next exponential order.
Expanding \eqref{finite:eq:boundary-height-atom-expansion} and summing therefore gives
\begin{equation}
 \mathcal B_n(\lambda)
 =c_0+F_n(\lambda)
 -c_0L n(n-1)\bar r_n^{-3}\delta^2
 +O(m^5\delta^3),
 \label{finite:eq:boundary-branch-first-perturbation}
\end{equation}
where
\[
 F_n(\lambda)
 =c_0\delta\frac m2e^{3A/m}
\]
is the frozen correction.  To control the change in the optimizer, put $u_i=-\log r_i$. The Hessian
of the frozen objective is
\[
 \frac94c_0\delta\,\operatorname{diag}(e^{3u_i/2})
 +C_*e^{-\sum_i u_i}\mathbf1\mathbf1^{\mathsf T}.
\]
Near the equal-control minimizer it is bounded below by a positive constant
times $\delta I$. If $d_i=c_0\delta e^{3u_i/2}$, the first perturbation is
\[
 -\frac{L}{c_0}\left[\left(\sum_i d_i\right)^2-\sum_i d_i^2\right].
\]
Each component of its gradient is $O(m^2\delta^2)$ because $L,n=O(m)$.
The square of the gradient norm divided by the Hessian scale is therefore
$O(m^5\delta^3)$. This bounds the change of value caused by moving the
optimizer. The next term in the height expansion has the same order,
which proves the uniform remainder in
\eqref{finite:eq:boundary-branch-first-perturbation}. The last pre-step
scale divided by $\delta$ tends to
$e^{5/3}/\mathsf D_*>1$. This positive margin persists under the small
change of optimizer, so the continuation remains on the height-active
branch.

At $A=A_m^{\mathrm{tr}}$, direct substitution of
\[
 \bar r_n^{-3}=t_m^{m+2},
 \qquad
 \bar r_{n+1}^{-3}=t_m^m
\]
gives the difference of the first perturbations:
\begin{equation}
 E_n-E_{n+1}
 =c_0L_m\delta_m^2
 \frac{(m-3)(4m+5)}{m^2}t_m^m.
 \label{finite:eq:boundary-correction-gap}
\end{equation}
The derivative of the frozen neighboring-stage gap is
\begin{equation}
 \left.\frac{d}{dA}(F_n-F_{n+1})\right|_{A=A_m^{\mathrm{tr}}}
 =\frac{3c_0\delta_m}{m+2}t_m^{(m+2)/2}>0.
 \label{finite:eq:boundary-frozen-gap-derivative}
\end{equation}
Dividing \eqref{finite:eq:boundary-correction-gap} by
\eqref{finite:eq:boundary-frozen-gap-derivative} yields
\eqref{finite:eq:boundary-action-shift}. To justify uniqueness as well as
the displacement, work on $|A-A_m^{\mathrm{tr}}|\le1/4$ with $m$ fixed.
Here $L=A-\log\mathsf D_*$ and
$\delta(A)=e^{-A+\log\mathsf D_*}$. The first perturbation is
\[
 E_n(A)=-c_0L n(n-1)e^{6A/m}\delta(A)^2,
 \qquad
 E_n'(A)=E_n(A)\left(\frac1L+\frac6m-2\right)
        =O(m^3\delta_m^2).
\]
The differentiated Taylor estimates and the uniformly positive frozen
Hessian give $R_n'(A)=O(m^5\delta_m^3)$ for the remainder above. Thus
the derivative perturbation in the neighboring-branch gap is
$o(\delta_m/m)$. On this neighborhood the frozen gap derivative is at
least $c\delta_m/m$ for an absolute $c>0$ and all sufficiently large $m$.
Its endpoint signs persist under the perturbation, so the perturbed gap
has one crossing and is strictly increasing there. Taylor expansion at
that crossing, using the value remainder in
\eqref{finite:eq:boundary-branch-first-perturbation}, proves
\eqref{finite:eq:true-boundary-action-shift}. Since
\[
 \lambda=\frac{K}{A-\log\mathsf D_*},
\]
Taylor expansion gives \eqref{finite:eq:true-boundary-height-shift}.
Finally,
\[
 L_m\sim\frac m3,
 \qquad
 t_m^{(m-2)/2}\longrightarrow e,
\]
so substitution into \eqref{finite:eq:true-boundary-height-shift} proves
\eqref{finite:eq:true-boundary-normalized-shift}.
\end{proof}

The $o(\delta_\lambda/\mathsf A_\lambda)$ error is smaller than the separation of adjacent tangent stages except in vanishing windows around \eqref{finite:eq:lattice-stage-transition}.  More precisely, the adjacent-stage gap is of order
\[
 \frac{\delta_\lambda}{\mathsf A_\lambda}
 \left|\mathsf A_\lambda-\mathsf A_m^{\mathrm{tr}}\right|,
\]
whereas the freezing error is
$O(\mathsf A_\lambda^3\delta_\lambda^2)$. Therefore, among the regular
boundary branches $\mathcal B_n$, the minimizing stage count agrees with
the tangent staircase whenever
\begin{equation}
 \operatorname{dist}
 \left(\mathsf A_\lambda,
 \{\mathsf A_m^{\mathrm{tr}}:m\text{ odd}\}
 \right)
 \gg \mathsf A_\lambda^4\delta_\lambda.
 \label{finite:eq:lattice-stage-stability-window}
\end{equation}
The exceptional transition windows shrink super-polynomially in $1/\lambda$.

The following computations compare the frozen optimizer and explicit
equal-control family. Ratios use their corrections above $c_0$: ``leading''
is the correction in \eqref{finite:eq:adaptive-small-height-main}, and
``lattice'' includes the constant shift and quadratic lattice term in
\eqref{finite:eq:small-height-lattice-expansion}.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\lambda$ & stages & \shortstack{frozen\\control} & $\rho_\lambda$
 & \shortstack{frozen/\\leading}
 & \shortstack{explicit/\\leading}
 & \shortstack{frozen/\\lattice} \\
\midrule
$0.050$ & $14$ & $0.507210$ & $-0.565643$ & $1.13833$ & $1.10955$ & $1.00000393$ \\
$0.030$ & $24$ & $0.519797$ & $ 0.944723$ & $1.08307$ & $1.08558$ & $0.99999563$ \\
$0.020$ & $35$ & $0.512633$ & $-0.167320$ & $1.05526$ & $1.05532$ & $1.00000001$ \\
$0.015$ & $47$ & $0.515966$ & $ 0.720638$ & $1.04147$ & $1.04231$ & $0.99999972$ \\
$0.010$ & $70$ & $0.514607$ & $ 0.496553$ & $1.02763$ & $1.02791$ & $0.99999997$ \\
\bottomrule
\end{tabular}
\end{center}
Most of the leading-term discrepancy comes from the constant
$\log\mathsf D_*$. Including it and the lattice term reduces the displayed
relative discrepancy to between $10^{-5}$ and $10^{-8}$.

\section{Global Bellman duality}
\label{finite:chap:duality}
Fix a target $g$ and call a state safe when every continuation costs at
least $g$. At each reach, the safe scales form an upper interval, whose
endpoint satisfies a one-dimensional barrier equation. A barrier and a
finite policy meeting at the same cost certify global optimality. Raising
the barrier to the $3/2$ power turns verification over all controls into
an affine-envelope calculation.

\subsection{Global target barriers and max-plus Bellman duality}
\label{finite:subsec:global-target-barriers}

For an arbitrary state $(s,z)\in(0,\infty)\times[0,\infty)$, let
$V_{\lambda,n}(s,z)$ be the least terminal value $z_L+C_*s_L$ obtainable
using at most $n$ further transitions of \eqref{finite:eq:adaptive-state-step}.  Thus
\begin{equation}
 V_{\lambda,0}(s,z)=z+C_*s
 \label{finite:eq:finite-horizon-primal-base}
\end{equation}
and
\begin{equation}
 V_{\lambda,n+1}(s,z)
 =\min\left\{
 z+C_*s,
 \inf_{0<r<1}V_{\lambda,n}
 \left(sr,
 z+c_0a_\lambda(s,z)r^{-3/2}
 \right)
 \right\}.
 \label{finite:eq:finite-horizon-primal-recursion}
\end{equation}
Appending $r_*=3/5$ never increases the stopping potential, so
$V_{\lambda,n}(1,0)=G_{\lambda,n}$ with the notation of
\eqref{finite:eq:adaptive-finite-value}.

The matched-reach comparison from
Theorem~\ref{finite:thm:order-finite-attainment} gives the scale monotonicity
needed to represent safe states by a graph.

\begin{lemma}[Matched-reach scale coupling]\label{reg:F065}
\label{finite:lem:matched-reach-scale-coupling}
Fix $z\ge0$ and $0<s_-\le s_+$.  For every finite control sequence
$(r_i^+)_{i=1}^L$ starting from $(s_+,z)$, there is a control sequence
$(r_i^-)_{i=1}^L$ starting from $(s_-,z)$ such that the two trajectories have
the same reach after every stage and
\begin{equation}
 s_i^-\le s_i^+
 \qquad(0\le i\le L).
 \label{finite:eq:matched-reach-scale-order}
\end{equation}
Consequently,
\begin{equation}
 V_{\lambda,n}(s_-,z)
 \le V_{\lambda,n}(s_+,z)
 \qquad(n\ge0).
 \label{finite:eq:value-scale-monotonicity}
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{finite:eq:matched-reach-control} at every common reach, with
the same height budget $h_\lambda$ for both trajectories. The comparison
proved in Theorem~\ref{finite:thm:order-finite-attainment} preserves reach
and orders the scales after every stage. Comparing terminal scales and
taking infima gives the value inequality.
\end{proof}

Fix a target $g>0$ and introduce the normalized target coordinate
\begin{equation}
 \xi:=\frac{g-z}{C_*},
 \qquad
 \kappa:=\frac{c_0}{C_*},
 \qquad
 H_{g,\lambda}(\xi)
 :=\exp\left[
 -\frac{2(g-C_*\xi)^2}{3\lambda}
 \right].
 \label{finite:eq:target-coordinate-data}
\end{equation}
At horizon zero safety means $s\ge\xi_+$, where
$\xi_+=\max\{\xi,0\}$. At every horizon the safe scales form an upper
interval by matched-reach coupling. Define its lower boundary by
\begin{equation}
 F_n^{g,\lambda}(\xi)
 :=\inf\left\{
 s>0:
 V_{\lambda,n}(s,g-C_*\xi)\ge g
 \right\},
 \label{finite:eq:target-barrier-definition}
\end{equation}
with the usual value $+\infty$ if the set is empty.  Finite-horizon continuity
of the value function, obtained by restricting every relevant control to a
compact subinterval of $(0,1]$, makes the safe set the closed epigraph of
$F_n^{g,\lambda}$.

\begin{theorem}[finite-horizon target-barrier duality]\label{reg:F066}
\label{finite:thm:finite-horizon-target-barrier}
For every $n\ge0$,
\begin{equation}
 V_{\lambda,n}(s,g-C_*\xi)\ge g
 \quad\Longleftrightarrow\quad
 s\ge F_n^{g,\lambda}(\xi).
 \label{finite:eq:target-barrier-equivalence}
\end{equation}
The barriers begin at
\begin{equation}
 F_0^{g,\lambda}(\xi)=\xi_+
 \label{finite:eq:target-barrier-base}
\end{equation}
and satisfy the recursion
\begin{equation}
\begin{aligned}
F_{n+1}^{g,\lambda}(\xi)
=\inf\Bigl\{s\ge\xi_+:\;&
 sr\ge
 F_n^{g,\lambda}\!\left(
 \xi-\kappa\min\{s,H_{g,\lambda}(\xi)\}r^{-3/2}
 \right)\\
&\text{for every }0<r<1
\Bigr\}.
\end{aligned}
\label{finite:eq:exact-target-barrier-recursion}
\end{equation}
Moreover,
\begin{equation}
 F_n^{g,\lambda}(\xi)
 \le F_{n+1}^{g,\lambda}(\xi).
 \label{finite:eq:target-barrier-horizon-monotonicity}
\end{equation}
No monotonicity in $\xi$ is asserted or required; even the one-step barrier
can decrease on part of its domain when the height graph rises sufficiently
quickly.
\end{theorem}

\begin{proof}
The equivalence is the definition of the lower boundary together with
\cref{finite:lem:matched-reach-scale-coupling}.  The base case is the stopping
inequality.  At horizon $n+1$, the value is at least $g$ if and only if stopping
is safe and every first control leads to an $n$-horizon safe state.  Under a
control $r$, the successor target coordinate is
\[
 \xi^+
 =\xi-\kappa\min\{s,H_{g,\lambda}(\xi)\}r^{-3/2}.
\]
Applying the induction hypothesis at the successor gives
\eqref{finite:eq:exact-target-barrier-recursion}.  Allowing an additional transition
can only decrease the primal value, so the safe epigraph can only shrink;
this proves \eqref{finite:eq:target-barrier-horizon-monotonicity}.
\end{proof}

Replace each control by its successor coordinate; the restriction $r<1$
becomes an upper cutoff on the landing point. Extend barriers by zero on
$(-\infty,0]$ and define the truncated max-plus convolution, for $q>0$, by
\begin{equation}
 (\mathcal K_qF)(\xi)
 :=\sup_{0\le\eta\le\xi-q}
 F(\eta)(\xi-\eta)^{2/3},
 \label{finite:eq:truncated-maxplus-kernel}
\end{equation}
where the supremum is zero when $\xi-q\le0$.

\begin{proposition}[Material-active max-plus predecessor]\label{reg:F067}
\label{finite:prop:maxplus-barrier-predecessor}
Let $F$ be a continuous nonnegative target barrier and put
$H=H_{g,\lambda}(\xi)$.  Define
\begin{equation}
\begin{aligned}
M_F(\xi)
:=\inf\Bigl\{s\in[\xi_+,H]:\;&
 s^{5/3}
 \ge
 \kappa^{-2/3}(\mathcal K_{\kappa s}F)(\xi)
 \Bigr\},
\label{finite:eq:material-barrier-predecessor}
\end{aligned}
\end{equation}
with $M_F(\xi)=+\infty$ when the set is empty, and
\begin{equation}
A_F(\xi)
:=\max\left\{
 \xi_+,
 H,
 (\kappa H)^{-2/3}(\mathcal K_{\kappa H}F)(\xi)
\right\}.
\label{finite:eq:active-barrier-predecessor}
\end{equation}
Then the barrier predecessor is
\begin{equation}
 (\mathcal T_{g,\lambda}F)(\xi)
 =\min\{M_F(\xi),A_F(\xi)\},
\label{finite:eq:maxplus-barrier-operator}
\end{equation}
and
\begin{equation}
F_{n+1}^{g,\lambda}
=\mathcal T_{g,\lambda}F_n^{g,\lambda}.
\label{finite:eq:barrier-operator-iteration}
\end{equation}
\end{proposition}

\begin{proof}
For $a=\min\{s,H\}$, replace the control by its successor coordinate
$\eta=\xi-\kappa ar^{-3/2}$. Then
$r=(\kappa a/(\xi-\eta))^{2/3}$, and nontrivial successors satisfy
$0\le\eta<\xi-\kappa a$. Continuity permits the closed endpoint in the
supremum. The inequalities $sr\ge F(\eta)$ for all controls become
\begin{equation}
 s\ge(\kappa a)^{-2/3}(\mathcal K_{\kappa a}F)(\xi).
 \label{finite:eq:maxplus-fixed-active-scale}
\end{equation}
For $s\le H$, substitute $a=s$ to obtain the material condition.
For $s\ge H$, substitute $a=H$ to obtain the active condition.
Taking the smaller admissible scale proves the predecessor formula.
\end{proof}

The diagonal terminal barrier gives an explicit one-step predecessor.
Figure~\ref{finite:fig:target-epigraph} shows why its safe epigraph may have
a boundary that falls on part of the target interval.

\begin{corollary}[one-step target barrier]\label{reg:F068}
\label{finite:cor:exact-one-step-target-barrier}
For $\xi>0$,
\begin{equation}
F_1^{g,\lambda}(\xi)
=
\begin{cases}
\xi,
&H_{g,\lambda}(\xi)\ge\xi,\\[1mm]
\xi^{5/3}H_{g,\lambda}(\xi)^{-2/3},
&0<H_{g,\lambda}(\xi)<\xi.
\end{cases}
\label{finite:eq:exact-one-step-target-barrier}
\end{equation}
For $\xi\le0$, the value is zero.
\end{corollary}
\begin{proof}
For $F_0(\eta)=\eta_+$, the material condition is equivalent to
\[
 s\min_{0<r<1}\{r+\kappa r^{-3/2}\}\ge\xi.
\]
The calibration \eqref{finite:eq:adaptive-constants} gives
\begin{equation}
\min_{0<r<1}\{r+\kappa r^{-3/2}\}=1,
\qquad
r=r_*.
\label{finite:eq:target-barrier-calibration}
\end{equation}
Thus the material branch is available if and only if $\xi\le H$ and then has
value $s=\xi$.  On the active branch, the one-step action
\eqref{finite:eq:adaptive-one-step-value} gives
$C_*s^{3/5}H^{2/5}\ge C_*\xi$, which is equivalent to the second line of
\eqref{finite:eq:exact-one-step-target-barrier}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10cm,y=2cm,>=Latex,every node/.style={font=\small}]
 \path[fill=inkblue!7] (0,2.5)--(0,0)
   -- plot[domain=0:1,samples=181]
     (\x,{max(\x,pow(\x,5/3)*exp(16/3*pow(1-\x,2)))})
   --(1,2.5)--cycle;
 \draw[->,quietgray] (0,0)--(1.07,0) node[right] {$\xi$};
 \draw[->,quietgray] (0,0)--(0,2.65) node[above] {$s$};
 \draw[quietgray,dashed] (0,0)--(1,1);
 \draw[inkblue,thick,domain=0:1,samples=181]
   plot (\x,{max(\x,pow(\x,5/3)*exp(16/3*pow(1-\x,2)))});
 \foreach \x in {.2,.4,.6,.8,1}{\draw[quietgray] (\x,.025)--(\x,-.025) node[below] {$\x$};}
 \foreach \y in {1,2}{\draw[quietgray] (.007,\y)--(-.007,\y) node[left] {$\y$};}
 \node[below left] at (0,0) {$0$};
 \node[inkblue] at (.20,2.3) {$F_1(\xi)$};
 \node[align=center] at (.77,2.28) {one-step safe states\\$s\ge F_1(\xi)$};
 \node[quietgray] at (.83,.62) {$F_0(\xi)=\xi$};
 \pgfmathsetmacro{\nextXi}{.6-.4*exp(-32/25)}
 \draw[->,black,very thick] (.6,1.7)--(\nextXi,1.02);
 \fill (.6,1.7) circle (2pt) (\nextXi,1.02) circle (2pt);
 \node[anchor=west] at (.62,1.7) {$r=3/5$};
 \node[anchor=north east] at (.475,.98) {$(\xi^+,s^+)$};
\end{tikzpicture}
\caption{A safe set is an epigraph in scale even when its boundary is not
monotone in the target coordinate. Take $g=C_*$ and $\lambda=C_*^2/12$,
so $H(\xi)=e^{-8(1-\xi)^2}$. The plotted one-step barrier is
$F_1(\xi)=\max\{\xi,\xi^{5/3}e^{(16/3)(1-\xi)^2}\}$.
The arrow starts at $(\xi,s)=(3/5,17/10)$ and uses $r=3/5$; its successor
is $(3/5-(2/5)e^{-32/25},51/50)$, above the stopping barrier $F_0$.
The recursion requires this stopping safety for every allowed first control.
At a longer horizon, the same condition uses the preceding horizon's barrier.}
\label{finite:fig:target-epigraph}
\end{figure}

The barrier formulation gives a strong primal-dual certificate for the full
adaptive value.  A function $B$ is called a target supersolution when
\begin{equation}
 B(\xi)\ge\xi_+,
 \qquad
 \mathcal T_{g,\lambda}B(\xi)\le B(\xi)
 \label{finite:eq:target-supersolution}
\end{equation}
throughout the reachable target-coordinate interval.

\pagebreak[3]
\begin{theorem}[Strong target-barrier duality]\label{reg:F069}
\label{finite:thm:strong-target-barrier-duality}
If $B$ is a target supersolution satisfying
\begin{equation}
 B(g/C_*)\le1,
 \label{finite:eq:initial-target-supersolution}
\end{equation}
then
\begin{equation}
 G_\lambda^{\mathrm{ad}}\ge g.
 \label{finite:eq:dual-lower-certificate}
\end{equation}
Conversely, for every $g<G_\lambda^{\mathrm{ad}}$ there exists such a
supersolution.  Consequently,
\begin{equation}
\boxed{
G_\lambda^{\mathrm{ad}}
=
\sup\left\{
 g>0:
 \exists B\text{ satisfying }
 \eqref{finite:eq:target-supersolution}
 \text{ and }\eqref{finite:eq:initial-target-supersolution}
\right\}.
}
\label{finite:eq:strong-target-dual-formula}
\end{equation}
A finite control sequence with terminal value $g$ and a supersolution at the
same target form a matching primal-dual certificate of global optimality;
no one-switch theorem is then needed.
\end{theorem}

\begin{proof}
The operator $\mathcal T_{g,\lambda}$ is order preserving. Since
$F_0\le B$ and $\mathcal T_{g,\lambda}B\le B$, induction gives $F_n\le B$.
Thus $B(g/C_*)\le1$ makes the initial state safe at every finite horizon,
and taking the decreasing limit proves the lower bound.

Conversely, for $g<G_\lambda^{\mathrm{ad}}$, let $B$ be the lower boundary
of the states safe at every finite horizon. Matched-reach coupling makes
this set an epigraph. Every first control must preserve it, so dynamic
programming gives $\mathcal T_{g,\lambda}B=B$. The initial state is safe,
hence $B(g/C_*)\le1$. Let $g\uparrow G_\lambda^{\mathrm{ad}}$.
\end{proof}

The terminal-suffix reduction also makes every fixed target test finite.

\begin{theorem}[Finite-stage reduction of the infinite-horizon target test]\label{reg:F070}
\label{finite:thm:finite-stage-target-reduction}
Put
\begin{equation}
 \delta_{g,\lambda}
 :=\exp\left(-\frac{2g^2}{3\lambda}\right),
 \qquad
 N_{g,\lambda}
 :=\left\lceil
 \frac{g}{c_0\delta_{g,\lambda}}
 \right\rceil.
 \label{finite:eq:target-stage-bound}
\end{equation}
Then
\begin{equation}
G_\lambda^{\mathrm{ad}}\ge g
\quad\Longleftrightarrow\quad
F_{N_{g,\lambda}}^{g,\lambda}(g/C_*)\le1.
\label{finite:eq:finite-global-target-test}
\end{equation}
More generally, from a state of reach $z<g$, fewer than
\begin{equation}
 \frac{g-z}{c_0\delta_{g,\lambda}}
 \label{finite:eq:statewise-stage-bound}
\end{equation}
stages are needed by any policy that beats $g$ after its terminal material
suffix has been removed.
\end{theorem}

\begin{proof}
Remove a terminal material suffix using the nonnegative stopping-potential
change in the proof of Theorem~\ref{finite:thm:order-finite-attainment}.
For a policy beating $g$, all retained reaches are below $g$. Every active
scale therefore exceeds $\delta_{g,\lambda}$. Every retained material
stage precedes an active stage and has a larger source scale, so its
active scale also exceeds $\delta_{g,\lambda}$. Each increment is consequently
larger than $c_0\delta_{g,\lambda}$; their sum is less than $g-z$.
This proves the statewise bound. A policy beats $g$ at some horizon if and
only if one does so within this finite bound, which gives the barrier test.
\end{proof}

The material part of the predecessor has a max-plus spectral
calibration.  Define the untruncated homogeneous kernel
\begin{equation}
 (\mathcal K_0F)(\xi)
 :=\sup_{0\le\eta\le\xi}
 F(\eta)(\xi-\eta)^{2/3}
 \label{finite:eq:untruncated-maxplus-kernel}
\end{equation}
and its homogeneous material predecessor
\begin{equation}
 (\mathcal MF)(\xi)
 :=\kappa^{-2/5}
 (\mathcal K_0F(\xi))^{3/5}.
 \label{finite:eq:homogeneous-material-operator}
\end{equation}
This is the interior form of \eqref{finite:eq:material-barrier-predecessor} whenever
the maximizing contact lies before the physical cutoff.

\begin{proposition}[Nonlinear max-plus eigenfunction and spectral contraction]\label{reg:F071}
\label{finite:prop:maxplus-material-spectrum}
For $p>0$,
\begin{equation}
 \sup_{0\le\eta\le\xi}
 \eta^p(\xi-\eta)^{2/3}
 =K_p\xi^{p+2/3},
 \label{finite:eq:power-maxplus-convolution}
\end{equation}
where
\begin{equation}
 \theta_p:=\frac{3p}{3p+2},
 \qquad
 K_p:=\theta_p^p(1-\theta_p)^{2/3},
 \label{finite:eq:power-kernel-data}
\end{equation}
and the unique contact point is $\eta=\theta_p\xi$.  Consequently,
\begin{equation}
 \mathcal M(A\xi^p)
 =\kappa^{-2/5}(AK_p)^{3/5}
 \xi^{\frac35p+\frac25}.
 \label{finite:eq:power-material-image}
\end{equation}
The exponent map is the strict contraction
\begin{equation}
 p-1\longmapsto\frac35(p-1).
 \label{finite:eq:material-exponent-contraction}
\end{equation}
Moreover,
\begin{equation}
 \kappa
 =\frac25\left(\frac35\right)^{3/2},
 \label{finite:eq:kappa-material-calibration}
\end{equation}
so the diagonal $F(\xi)=\xi$ is a fixed nonlinear eigenfunction.  On its
amplitude ray,
\begin{equation}
 \mathcal M(A\xi)=A^{3/5}\xi
 \label{finite:eq:material-amplitude-contraction}
\end{equation}
whenever the physical cutoff is inactive.  The contact fraction is $3/5$, the
control is $r_*=3/5$, and the corresponding mass ratio is $q_*=27/125$.
\end{proposition}

\begin{proof}
Differentiate
$\eta^p(\xi-\eta)^{2/3}$ in $\eta$ to obtain the unique critical ratio
$\eta/\xi=3p/(3p+2)$.  Substitution proves
\eqref{finite:eq:power-maxplus-convolution} and
\eqref{finite:eq:power-material-image}.  The exponent statement is immediate.  The
identity \eqref{finite:eq:kappa-material-calibration} follows from
$c_0=3^{-1/6}$ and the value of $C_*$.  At $p=1$, one has
$\theta_1=3/5$ and
$\kappa^{-2/5}K_1^{3/5}=1$, proving the fixed-point and amplitude formulas.
The control reconstructed from the contact is
\[
 r=\left(\frac{\kappa}{1-\theta_1}\right)^{2/3}=\frac35.
\]
\end{proof}

The material contraction extends from powers to all bounded multiplicative
perturbations.
\begin{proposition}[Contraction of the homogeneous material operator]\label{reg:F077}\label{finite:prop:material-log-contraction}
Define the untruncated homogeneous material predecessor by
\[
 (\mathcal MF)(\xi)=\kappa^{-2/5}
 \left[\sup_{0\le\eta\le\xi}
 F(\eta)(\xi-\eta)^{2/3}\right]^{3/5},\qquad
 \kappa=\frac25\left(\frac35\right)^{3/2}.
\]
On positive functions with bounded logarithmic ratio to $I(\xi)=\xi$,
extended by zero at zero, put
$d(F,G)=\sup_{\xi>0}|\log(F(\xi)/G(\xi))|$. Then
\[
 d(\mathcal MF,\mathcal MG)\le\frac35d(F,G).
\]
The factor is sharp, $I$ is the unique fixed point in this cone, and
$aI\le F\le bI$ implies
\[
 a^{(3/5)^n}I\le\mathcal M^nF\le b^{(3/5)^n}I.
\]
\end{proposition}
\begin{proof}
Order preservation and $\mathcal M(tF)=t^{3/5}\mathcal MF$, applied to
$e^{-d}G\le F\le e^dG$, give contraction.
Proposition~\ref{finite:prop:maxplus-material-spectrum} proves
$\mathcal MI=I$. Iteration gives the bounds and uniqueness; constant
multiples of $I$ attain the factor $3/5$.
\end{proof}

The physical cutoff and height obstacle break the homogeneity used here.

In logarithmic coordinates $\xi=e^x$ and
$f(x)=\log F(e^x)$, the untruncated kernel becomes
\begin{equation}
 \log(\mathcal K_0F)(e^x)
 =\frac23x+
 \sup_{t\ge0}\left\{
 f(x-t)+\frac23\log(1-e^{-t})
 \right\}.
 \label{finite:eq:log-maxplus-hopf-lax}
\end{equation}
Power barriers become affine functions of $x$; the rescaling
$u\mapsto(3/5)u-(2/5)\log\kappa$ contracts their slopes toward one.

Iteration of \eqref{finite:eq:maxplus-barrier-operator} on a $1400$-interval
target grid gives the following comparison with stationary shooting.
No regime word is prescribed in the iteration.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\lambda$ & branch & recovered word & stages & $|F( g/C_*)-1|$ & max control error\\
\midrule
$5.0$ & $\mathcal V_{2,2}$ & \texttt{MMAA}       & $4$  & $2.85\cdot10^{-6}$ & $7.52\cdot10^{-4}$\\
$4.0$ & $\mathcal V_{1,4}$ & \texttt{MAAAA}      & $5$  & $7.25\cdot10^{-6}$ & $1.26\cdot10^{-3}$\\
$3.0$ & $\mathcal V_{1,5}$ & \texttt{MAAAAA}     & $6$  & $8.82\cdot10^{-6}$ & $1.59\cdot10^{-3}$\\
$2.0$ & $\mathcal V_{1,6}$ & \texttt{MAAAAAA}    & $7$  & $3.81\cdot10^{-5}$ & $3.46\cdot10^{-3}$\\
$1.0$ & $\mathcal V_{1,7}$ & \texttt{MAAAAAAA}   & $8$  & $2.94\cdot10^{-5}$ & $3.04\cdot10^{-3}$\\
$0.5$ & $\mathcal V_{1,8}$ & \texttt{MAAAAAAAA}  & $9$  & $1.13\cdot10^{-4}$ & $4.23\cdot10^{-3}$\\
$0.2$ & $\mathcal B_{10}$  & \texttt{MAAAAAAAAAA}& $11$ & $4.67\cdot10^{-4}$ & $8.78\cdot10^{-3}$\\
\bottomrule
\end{tabular}
\end{center}
The barrier stabilizes at the listed horizon and remains unchanged for two
further iterations. These floating-point diagnostics recover the stationary
branch sequence. To certify a value, one can instead construct a
supersolution touching its primal branch, as at the phase endpoint in
Theorem~\ref{finite:thm:exact-adaptive-phase}.

\subsection{Affine-envelope supersolutions and global all-policy brackets}
\label{finite:subsec:affine-envelope-supersolutions}

The $3/2$ power removes the fractional power in the predecessor and turns
contact search into an affine-envelope problem. This yields a finite
verification criterion for unrestricted policies.

For a nonnegative barrier $B$, define
\begin{equation}
 \mathcal E_B(X,Q)
 :=\sup_{0\le\eta\le Q}
 B(\eta)^{3/2}(X-\eta),
 \label{finite:eq:affine-envelope-definition}
\end{equation}
with value zero when $Q\le0$.  At a target $g$, retain
\begin{equation}
 a_B(\xi)
 :=\min\{B(\xi),H_{g,\lambda}(\xi)\}.
 \label{finite:eq:barrier-active-scale}
\end{equation}

\begin{theorem}[Control-free supersolution criterion]\label{reg:F072}
\label{finite:thm:control-free-supersolution}
Let $\xi_0=g/C_*$, and suppose that the continuous function
$B:[0,\xi_0]\to[0,\infty)$ satisfies
\begin{equation}
 B(\xi)\ge\xi,
 \qquad
 B(\xi_0)\le1.
 \label{finite:eq:affine-envelope-obstacle-initial}
\end{equation}
Then $B$ is a target supersolution if and only if
\begin{equation}
 \kappa a_B(\xi)B(\xi)^{3/2}
 \ge
 \mathcal E_B\!\left(
 \xi,\xi-\kappa a_B(\xi)
 \right)
 \label{finite:eq:affine-envelope-supersolution-criterion}
\end{equation}
for every $0\le\xi\le\xi_0$.  In particular,
\eqref{finite:eq:affine-envelope-supersolution-criterion} implies
\begin{equation}
 G_\lambda^{\mathrm{ad}}\ge g.
 \label{finite:eq:affine-envelope-global-lower}
\end{equation}
\end{theorem}

\begin{proof}
If $B(\xi)=0$, the assertion is immediate. Otherwise put $s=B(\xi)$
and $a=a_B(\xi)$. The change of variables from
Proposition~\ref{finite:prop:maxplus-barrier-predecessor} is
\begin{equation}
 r^{3/2}=\frac{\kappa a}{\xi-\eta},
 \qquad 0\le\eta\le\xi-\kappa a.
 \label{finite:eq:control-contact-change}
\end{equation}
Successors with $\eta\le0$ are safe. For the others, raising
$B(\xi)r\ge B(\eta)$ to the $3/2$ power and substituting gives
$\kappa aB(\xi)^{3/2}\ge B(\eta)^{3/2}(\xi-\eta)$.
Taking the supremum proves the criterion in both directions; continuity
includes the control endpoint $r=1$. Matched-reach coupling extends safety
from $s=B(\xi)$ to its upper epigraph, without monotonicity of $B$ in $\xi$.
The lower bound follows from strong target-barrier duality.
\end{proof}

The transformation applies to the full operator.  If
\begin{equation}
 G(\eta):=B(\eta)^{3/2},
 \label{finite:eq:barrier-three-halves-transform}
\end{equation}
then
\begin{equation}
 \bigl(\mathcal K_qB(\xi)\bigr)^{3/2}
 =\sup_{0\le\eta\le\xi-q}G(\eta)(\xi-\eta).
 \label{finite:eq:maxplus-affine-envelope-identity}
\end{equation}
For a fixed contact set, this supremum of affine functions is convex in
$\xi$.

\begin{proposition}[Exposed-contact parametrization]\label{reg:F073}
\label{finite:prop:exposed-contact-parametrization}
Suppose that $G$ is differentiable and positive at a unique interior contact
$\eta$ for the envelope at source $X$.  Then
\begin{equation}
 X=\eta+\frac{G(\eta)}{G'(\eta)}.
 \label{finite:eq:exposed-contact-source}
\end{equation}
At equality in the material predecessor, the corresponding source scale is
\begin{equation}
 s=\left(
 \frac{G(\eta)^2}{\kappa G'(\eta)}
 \right)^{2/5}.
 \label{finite:eq:exposed-contact-scale}
\end{equation}
For a power barrier $B(\eta)=A\eta^p$, the exposed contact fraction is
\begin{equation}
 \frac{\eta}{X}=\frac{3p}{3p+2},
 \label{finite:eq:exposed-power-contact}
\end{equation}
recovering the nonlinear spectral calculation in
\cref{finite:prop:maxplus-material-spectrum}.
\end{proposition}

\begin{proof}
Stationarity of the contact gives $G'(\eta)(X-\eta)=G(\eta)$, proving the
source formula. At material equality,
\[
 \kappa s^{5/2}=G(\eta)(X-\eta)=\frac{G(\eta)^2}{G'(\eta)},
\]
which gives the scale. Substituting $G(\eta)=A^{3/2}\eta^{3p/2}$ gives
the power contact.
\end{proof}

The material diagonal admits a stable family of strict corrections.  These
corrections remove the almost-neutral contact at ratio $3/5$ that otherwise
makes a finite certificate numerically ill-conditioned.

\begin{theorem}[Power-corrected material diagonal]\label{reg:F074}
\label{finite:thm:power-corrected-material-diagonal}
Let
\begin{equation}
 B_{\eps,p}(\xi)=\xi+\eps\xi^p,
 \qquad
 \eps\ge0,
 \quad p\ge1.
 \label{finite:eq:power-corrected-diagonal}
\end{equation}
On every interval where
$B_{\eps,p}(\xi)\le H_{g,\lambda}(\xi)$, the barrier satisfies the full
material supersolution inequality.  More precisely, if a control from
$\xi>0$ has successor $\eta=t\xi\ge0$, then
\begin{equation}
 B_{\eps,p}(\xi)r-B_{\eps,p}(\eta)
 \ge \frac23\eps\xi^p t.
 \label{finite:eq:power-corrected-margin}
\end{equation}
\end{theorem}

\begin{proof}
Put $u=\eps\xi^{p-1}$. The material control is
$r=(\kappa(1+u)/(1-t))^{2/3}$. The sharp diagonal calibration is
\begin{equation}
 \left(\frac{\kappa}{1-t}\right)^{2/3}\ge t,
 \qquad 0\le t<1,
 \label{finite:eq:diagonal-contact-calibration}
\end{equation}
with equality at $t=3/5$. Therefore, using $(1+u)^{5/3}\ge1+5u/3$
and $t^p\le t$,
\[
 B_{\eps,p}(\xi)r-B_{\eps,p}(t\xi)
 \ge\xi t(1+u)^{5/3}-\xi(t+ut^p)
 \ge\xi u\left(\frac53t-t^p\right)
 \ge\frac23\xi ut.
\]
\end{proof}

For piecewise-linear tails, the affine envelope is a finite algebraic object.
If $B(\eta)=m\eta+b$ on an interval, then
\begin{equation}
 \frac{d}{d\eta}
 \left[B(\eta)^{3/2}(X-\eta)\right]
 =B(\eta)^{1/2}
 \left[\frac32m(X-\eta)-B(\eta)\right].
 \label{finite:eq:linear-segment-envelope-derivative}
\end{equation}
When $m>0$, the only possible interior maximum is
\begin{equation}
 \eta_* =\frac{3mX-2b}{5m}.
 \label{finite:eq:linear-segment-contact}
\end{equation}
When $m\le0$, every maximum occurs at an endpoint.  On the quadratic
corrected diagonal
\begin{equation}
 B(\eta)=\eta+d\eta^2,
 \label{finite:eq:quadratic-certificate-barrier}
\end{equation}
the possible interior contact is the positive root of
\begin{equation}
 8d\eta^2+(5-6dX)\eta-3X=0.
 \label{finite:eq:quadratic-envelope-contact}
\end{equation}
Thus every envelope query for a quadratic plus piecewise-linear barrier is
reduced to finitely many endpoint and explicit interior candidates.

The same formulas give a conservative interval certificate.  Let
$I=[\ell,u]$ lie in one linear source segment, and define
\begin{equation}
 b_I:=\min_{\xi\in I}B(\xi),
 \qquad
 a_I:=\min\{b_I,H_{g,\lambda}(\ell)\}.
 \label{finite:eq:source-interval-lower-data}
\end{equation}
Since $H_{g,\lambda}$ is increasing on $[0,g/C_*]$, every source in $I$
has barrier at least $b_I$ and active scale at least $a_I$.  Its contact set
is contained in $[0,u-\kappa a_I]$.  Therefore the single inequality
\begin{equation}
 \kappa a_I b_I^{3/2}
 \ge
 \mathcal E_B(u,u-\kappa a_I)
 \label{finite:eq:finite-source-box-certificate}
\end{equation}
certifies the complete continuum of sources and controls over $I$.
Recursive subdivision converts
\eqref{finite:eq:finite-source-box-certificate} into a finite certificate.

\begin{remark}[Numerical candidates for global enclosures]
\label{finite:prop:global-all-policy-enclosures}
The following table records candidate lower bounds and explicit upper bounds
for the adaptive historical-tail model. The lower-bound computations use
binary64 allowances and high-precision shadow evaluation; directed verification
of their full subdivisions remains open.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\lambda$ & branch & proposed lower & primal upper & gap & relative gap \\
\midrule
$5$   & $\mathcal V_{2,2}$ & $4.4056439728$ & $4.4066439728$ & $0.001$ & $0.0227\%$ \\
$4$   & $\mathcal V_{1,4}$ & $4.1451997750$ & $4.1461997750$ & $0.001$ & $0.0241\%$ \\
$3$   & $\mathcal V_{1,5}$ & $3.7647433870$ & $3.7677433870$ & $0.003$ & $0.0796\%$ \\
$2$   & $\mathcal V_{1,6}$ & $3.2503413137$ & $3.2533413137$ & $0.003$ & $0.0922\%$ \\
$1$   & $\mathcal V_{1,7}$ & $2.4786256484$ & $2.4826256484$ & $0.004$ & $0.1611\%$ \\
$0.5$ & $\mathcal V_{1,8}$ & $1.8522029031$ & $1.8672029031$ & $0.015$ & $0.8033\%$ \\
$0.2$ & $\mathcal B_{10}$  & $1.2384092565$ & $1.2634092565$ & $0.025$ & $1.9788\%$ \\
\bottomrule
\end{tabular}
\end{center}
If the proposed barrier inequalities are enclosed by directed arithmetic, their lower
bounds range over every finite policy, including arbitrary regime words and
nonstationary controls.  The upper bounds are the explicit
stationary or boundary controls from the candidate atlas.
\end{remark}

The construction is deterministic.  At each sampled height, let $g_*$ be the
primal candidate and put $g=g_*-\Delta$.  Starting from the stopping obstacle,
the lower-node predecessor is iterated for the candidate horizon plus eight
additional stages on an $800$-cell grid.  If its initial value is $b_0<1$, the
barrier receives the quadratic correction
\begin{equation}
 d\xi^2,
 \qquad
 d=\frac{0.95(1-b_0)}{(g/C_*)^2}.
 \label{finite:eq:certificate-quadratic-correction}
\end{equation}
The initial material interval is handled analytically by
\cref{finite:thm:power-corrected-material-diagonal}.  The remaining piecewise-linear
tail is checked through \eqref{finite:eq:finite-source-box-certificate}.

The finite subdivisions have the following sizes and margins:
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\lambda$ & source boxes & depth & least binary64 margin & least $80$-digit shadow \\
\midrule
$5$   & $51{,}916$ & $10$ & $1.2283\cdot10^{-11}$ & $1.2283\cdot10^{-11}$ \\
$4$   & $41{,}585$ & $10$ & $1.0159\cdot10^{-11}$ & $1.0159\cdot10^{-11}$ \\
$3$   & $13{,}303$ & $7$  & $1.6417\cdot10^{-11}$ & $1.6417\cdot10^{-11}$ \\
$2$   & $17{,}411$ & $8$  & $1.0010\cdot10^{-11}$ & $1.0010\cdot10^{-11}$ \\
$1$   & $19{,}511$  & $9$  & $1.4519\cdot10^{-11}$ & $1.4519\cdot10^{-11}$ \\
$0.5$ & $8{,}036$  & $8$  & $2.5981\cdot10^{-11}$ & $2.5981\cdot10^{-11}$ \\
$0.2$ & $4{,}587$  & $8$  & $3.4261\cdot10^{-11}$ & $3.4261\cdot10^{-11}$ \\
\bottomrule
\end{tabular}
\end{center}
Each binary64 test includes a $10^{-11}$ allowance, and the sixteen closest
accepted boxes at each height have $80$-digit shadow evaluations. The
verification archive retains the knots and checks. The analytic criterion
covers continuous source intervals and all controls; these proposed numerical
lower endpoints still require a complete directed interval replay.

The $3/2$ transform also changes the computational complexity.  On a fixed
node set,
\begin{equation}
 \mathcal E_B(\xi_j,\xi_j-\kappa s)
 =\max_{i\le k}
 B(\xi_i)^{3/2}(\xi_j-\xi_i)
 \label{finite:eq:nodal-affine-envelope}
\end{equation}
is a prefix maximum of affine functions.  Precomputing the prefix envelopes
costs $O(m^2)$ per Bellman layer, after which every material bisection query is
constant time.  This replaces the repeated max-plus scans that previously
made a high-resolution global audit effectively cubic.

\subsection{A uniform all-policy cover of the upper two phases}
\label{finite:subsec:upper-phase-slab-cover}

A fixed-target supersolution propagates to every larger height parameter.

\begin{proposition}[Fixed-target height monotonicity]\label{reg:F075}
\label{finite:prop:target-height-monotonicity}
Fix a target $g>0$.  If $B$ is a target supersolution at height scale
$\lambda_0$, then the same function $B$ is a target supersolution at every
$\lambda\ge\lambda_0$.
\end{proposition}

\begin{proof}
At fixed $\xi$, both $H_{g,\lambda}(\xi)$ and
$a_\lambda(\xi)=\min\{B(\xi),H_{g,\lambda}(\xi)\}$ increase with $\lambda$.
In \eqref{finite:eq:affine-envelope-supersolution-criterion}, this increases
the left side and decreases the right side by shrinking its contact
interval. The supersolution inequality persists.
\end{proof}

Let
\begin{align}
 \lambda_{23}&=4.5967797532493995\ldots,
 &\mathcal V_{2,2}(\lambda_{23})
  &=\mathcal V_{2,3}(\lambda_{23}),
 \label{finite:eq:upper-cover-lambda-23}\\
 \lambda_{12}&=5.344939098318811\ldots,
 &\mathcal V_{2,2}(\lambda_{12})
  &=\mathcal V_{2,1}(\lambda_{12}),
 \label{finite:eq:upper-cover-lambda-12}\\
 \lambda_{\rm ph}&=5.3823010582168692778\ldots
 \label{finite:eq:upper-cover-lambda-phase}
\end{align}
be the upper two stationary transitions and the method endpoint.  On
the open stationary pieces, Corollary~\ref{finite:cor:stationary-height-envelope-derivative}
shows that the corresponding primal branch is strictly increasing.  The
values agree at $\lambda_{12}$, so the stitched explicit upper envelope
\begin{equation}
 U(\lambda)
 :=
 \begin{cases}
  \mathcal V_{2,2}(\lambda),&
      \lambda_{23}\le\lambda\le\lambda_{12},\\
  \mathcal V_{2,1}(\lambda),&
      \lambda_{12}\le\lambda\le\lambda_{\rm ph}
 \end{cases}
 \label{finite:eq:upper-phase-primal-envelope}
\end{equation}
is nondecreasing.

Divide $[\lambda_{23},\lambda_{\rm ph}]$ into $32$ equal closed slabs,
\begin{equation}
 \lambda_i
 =\lambda_{23}+\frac{i}{32}
   (\lambda_{\rm ph}-\lambda_{23}),
 \qquad 0\le i\le32.
 \label{finite:eq:upper-phase-slab-mesh}
\end{equation}
At every left endpoint, the computed quadratic--piecewise-linear barrier
proposes the target
\begin{equation}
 g_i:=U(\lambda_i)-0.004
 \le G_{\lambda_i}^{\rm ad}.
 \label{finite:eq:upper-phase-left-target}
\end{equation}

\begin{proposition}[Propagation of verified endpoint barriers]\label{reg:F076}
\label{finite:thm:upper-phase-slab-cover}
Suppose that a nondecreasing explicit upper bound $U$ is available on
$[\lambda_0,\lambda_m]$, and that at each left endpoint $\lambda_i$ a target
supersolution has been verified for the target $g_i$. Then, for every
$\lambda\in[\lambda_i,\lambda_{i+1}]$,
\begin{equation}
 g_i\le G_\lambda^{\mathrm{ad}}\le U(\lambda_{i+1}).
\label{finite:eq:upper-phase-slab-bracket}
\end{equation}
The numerical construction described here proposes $32$ endpoint barriers. Its
reported maximal absolute and relative gaps are
\begin{equation}
 0.0095343329134723\ldots,\qquad 0.0022042705311651\ldots,
\label{finite:eq:upper-phase-maximum-absolute-width}
\end{equation}
respectively. These numerical values have the arithmetic status specified below.
\end{proposition}

\begin{proof}
Proposition~\ref{finite:prop:target-height-monotonicity} propagates the left-endpoint
certificate from $\lambda_i$ through the whole slab.  The explicit stationary
control at $\lambda_{i+1}$ gives the upper endpoint value, and
\eqref{finite:eq:stationary-height-envelope-derivative} bounds the stitched primal
envelope on the slab by $U(\lambda_{i+1})$.  This proves
\eqref{finite:eq:upper-phase-slab-bracket}.

The recorded computation contains $30$ pure $\mathcal V_{2,2}$ slabs, one
slab crossing $\lambda_{12}$, and one pure $\mathcal V_{2,1}$ slab.  Their
left-endpoint subdivisions contain $465{,}629$ accepted source boxes in total.
The least $80$-digit shadow margin is
$1.0831\times10^{-11}$.  Taking the largest recorded difference
$U(\lambda_{i+1})-g_i$ gives
the two values in~\eqref{finite:eq:upper-phase-maximum-absolute-width}.
\end{proof}

The phase endpoint has the outward interval verification of
Proposition~\ref{finite:prop:exact-phase-finite-certificate}. The $32$ other
barriers retain the binary64 and shadow status described above. Their
directed replay would certify the slab bounds; supersolutions touching the
primal branches would determine the value throughout those phases.

\subsection{Numerical stationary branches}
\begin{remark}[Computed stationary branches]
\label{finite:prop:complete-stationary-phase-atlas}
The scalar equations in \cref{finite:prop:one-switch-scalar-reduction} produce the
following nine transverse intersections.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$\lambda$ & left branch & right branch & common value & prefix scales \\
\midrule
$5.3449390983$ & $\mathcal V_{2,1}$ & $\mathcal V_{2,2}$
 & $4.4745206279$ & $0.3421151,\ 0.3588558$ \\
$4.5967797532$ & $\mathcal V_{2,2}$ & $\mathcal V_{2,3}$
 & $4.3198571191$ & $0.3650869,\ 0.3934386$ \\
$4.1732004497$ & $\mathcal V_{2,3}$ & $\mathcal V_{1,4}$
 & $4.2026095208$ & $0.4017744,\ 0.5747368$ \\
$3.1625488943$ & $\mathcal V_{1,4}$ & $\mathcal V_{1,5}$
 & $3.8380885899$ & $0.5702227,\ 0.5979945$ \\
$2.0359761377$ & $\mathcal V_{1,5}$ & $\mathcal V_{1,6}$
 & $3.2753071569$ & $0.6083135,\ 0.6322156$ \\
$1.2299340742$ & $\mathcal V_{1,6}$ & $\mathcal V_{1,7}$
 & $2.6969365089$ & $0.6655739,\ 0.6856696$ \\
$0.7094230503$ & $\mathcal V_{1,7}$ & $\mathcal V_{1,8}$
 & $2.1594663343$ & $0.7452361,\ 0.7623721$ \\
$0.3955261659$ & $\mathcal V_{1,8}$ & $\mathcal V_{1,9}$
 & $1.6920218748$ & $0.8509214,\ 0.8659847$ \\
$0.2149123192$ & $\mathcal V_{1,9}$ & $\mathcal B_{10}$
 & $1.3033235761$ & $0.9872926,\ 1$ \\
\bottomrule
\end{tabular}
\end{center}
For each row, the terminal residual and every Pontryagin control residual are
below $3\times10^{-12}$ in absolute value.  The increments strictly decrease,
and the two height derivatives from
\eqref{finite:eq:stationary-height-envelope-derivative} are distinct.  The least
absolute slope gap is
\[
 0.0084993\ldots.
\]
Among these branches, the candidate lower envelope is
\begin{equation}
 \mathcal V_{2,1}\to
 \mathcal V_{2,2}\to
 \mathcal V_{2,3}\to
 \mathcal V_{1,4}\to
 \mathcal V_{1,5}\to
 \mathcal V_{1,6}\to
 \mathcal V_{1,7}\to
 \mathcal V_{1,8}\to
 \mathcal V_{1,9}\to
 \mathcal B_{10}.
 \label{finite:eq:complete-stationary-branch-sequence}
\end{equation}
\end{remark}

The final transition has a boundary-pinning mechanism.  The interior branch
$\mathcal V_{1,10}$ reaches its endpoint $u=1$ at
\begin{equation}
 \lambda_{\mathrm{rel},10}
 =0.21586662321730288\ldots.
 \label{finite:eq:boundary-release-height}
\end{equation}
At that height,
\[
 \mathcal B_{10}=1.305825498038125\ldots,
 \qquad
 \mathcal V_{1,9}=1.305817164840888\ldots.
\]
Thus $\mathcal V_{1,10}$ hits the boundary while it is still above
$\mathcal V_{1,9}$ by $8.3332\times10^{-6}$.  The envelope does not pass
through the interior ten-active branch.  It remains on $\mathcal V_{1,9}$
through a pinning interval of width
\begin{equation}
 \lambda_{\mathrm{rel},10}-0.2149123192238903\ldots
 =0.0009543039934126\ldots,
 \label{finite:eq:boundary-pinning-width}
\end{equation}
and then jumps at a genuine corner to $\mathcal B_{10}$.

The boundary branches continue the stationary atlas to the small-height
endpoint.  The first computed neighboring-stage transitions are shown below;
$\lambda_n^{\mathrm{tan}}$ is the frozen-height prediction from
\eqref{finite:eq:lattice-height-transition}.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $\lambda_n^{\mathrm{bd}}$ & $\lambda_n^{\mathrm{tan}}$
 & $(\lambda_n^{\mathrm{bd}}-\lambda_n^{\mathrm{tan}})/\delta_n$ \\
\midrule
$10$ & $0.0800412331170$ & $0.0688506600823$ & $9.21645$ \\
$11$ & $0.0668821186375$ & $0.0626253253138$ & $6.83334$ \\
$12$ & $0.0593389450218$ & $0.0574331329670$ & $5.96246$ \\
$14$ & $0.0497137224149$ & $0.0492654542449$ & $5.32567$ \\
$16$ & $0.0432463051129$ & $0.0431325099108$ & $5.13280$ \\
$20$ & $0.0345431666566$ & $0.0345354005170$ & $5.04710$ \\
$30$ & $0.0230512007689$ & $0.0230511909278$ & $5.03340$ \\
$40$ & $0.0172992450165$ & $0.0172992450040$ & $5.03144$ \\
\bottomrule
\end{tabular}
\end{center}
Here $\delta_n$ denotes the tangent height atom at the corresponding
transition.  The candidate one-switch staircase therefore continues
\begin{equation}
 \mathcal B_{10}\to\mathcal B_{11}\to\mathcal B_{12}\to\cdots
 \qquad (\lambda\downarrow0).
 \label{finite:eq:boundary-branch-staircase}
\end{equation}

These tables concern regular one-switch stationary branches and their
boundary closure. Global optimality still requires a touching supersolution
or a classification of all optimizers. The verification record retains the
controls, costates, residuals, height slopes and $90$-decimal boundary
shooting data.

\section{Infinite critical chains and their terminal laws}
\label{finite:chap:chains}
For one block on each level, the absorbed fraction of load is the force
path's conditional stopping probability, or \emph{hazard}. Its cumulative
sum determines reach, and its survival product determines residual load.
The complete terminal law, including a boundary atom when load survives,
is bounded in convex order by a shifted exponential distribution.

\subsection{The hazard parametrization}
Every block in this section has horizontal length $2a$, where $a>0$. Index the
blocks upward from the table, starting at $n=1$; block $n$ is at level
$n-1$. Let $R_n$ be the right edge of block $n$ and
$c_n=R_n-a$ its centre, with $R_0=0$. The lower support of the tail beginning
at block $n$ acts at $R_{n-1}$, and its force is $S_n$. A chain with this
support convention is called \emph{right-critical}. Its local equilibrium is
\begin{equation}
 S_n=m_n+S_{n+1},\qquad
 S_nR_{n-1}=m_n(R_n-a)+S_{n+1}R_n.
\label{finite:eq:chain-balance}
\end{equation}
Each upper tail is supported at the right endpoint of the block below it.
The equilibrium is therefore critical. A cat would need only a small nudge
here.

Normalize $S_1=1$ and define the \emph{hazard}
$h_n=m_n/S_n$. For an infinite chain we assume $0<h_n<1$; a finite chain may
terminate at a final hazard equal to one.

\begin{theorem}[chain parametrization]\label{reg:F078}
\label{finite:thm:hazard-representation}
The right-critical balance equations are equivalent to
\begin{equation}
 R_n-R_{n-1}=ah_n,\qquad
 S_{n+1}=S_n(1-h_n),\qquad m_n=S_nh_n.
\label{finite:eq:chain-hazards}
\end{equation}
Consequently
\begin{equation}
 R_n=a\sum_{j=1}^nh_j,
 \qquad
 S_{n+1}=\prod_{j=1}^n(1-h_j).
\label{finite:eq:chain-reach-survival}
\end{equation}
Conversely, every sequence $h_n\in(0,1)$ determines a unique normalized
right-critical chain with these forces and masses. If
$p=\lim_nS_n$, its total material mass is $1-p$. If $p>0$, the remaining
load is a boundary load acting at the finite limiting resultant
$R_\infty=a\sum_nh_n$.
For an infinite sequence with all hazards strictly below one,
\begin{equation}
 p=0\quad\Longleftrightarrow\quad R_n\longrightarrow\infty.
\label{finite:eq:chain-escape-equivalence}
\end{equation}
\end{theorem}
\begin{proof}
Subtract $S_nR_n$ from the moment equation in~\eqref{finite:eq:chain-balance},
using $S_n=m_n+S_{n+1}$, to obtain
$S_n(R_n-R_{n-1})=am_n$. This gives~\eqref{finite:eq:chain-hazards}, and iteration
gives~\eqref{finite:eq:chain-reach-survival}. Conversely these recurrences imply
both balance equations. The contact points $R_{n-1},R_n$ lie in the footprint
$[R_n-2a,R_n]$, so the equations describe admissible contacts. Telescoping
shows that $\sum_{j\le n}m_j=1-S_{n+1}$. Finally, the infinite-product
criterion gives
$\prod_j(1-h_j)>0$ if and only if $\sum_jh_j<\infty$.
\end{proof}

A strictly increasing edge sequence with increments below $a$ uniquely
specifies the hazards. Its boundedness is equivalent to positive boundary
load; the future material mass is $S_n-p$.

The elementary inequality $1-h\le e^{-h}$ gives the quantitative bound
\begin{equation}
 S_{n+1}\le e^{-R_n/a}.
\label{finite:eq:chain-exponential-tail}
\end{equation}
The reach and surviving load are therefore controlled by the two sums
$\sum h_n$ and $\sum-\log(1-h_n)$.

\begin{theorem}[Sharp finite-horizon retention]\label{reg:F079}
\label{finite:thm:sharp-retention}
If $S_{n+1}/S_1=\varepsilon\in(0,1)$, then
\begin{equation}
 R_n\le an(1-\varepsilon^{1/n}).
\label{finite:eq:sharp-retention}
\end{equation}
Equality holds precisely when all first $n$ hazards equal
$1-\varepsilon^{1/n}$. Equivalently, the largest residual fraction compatible
with reach $R\in[0,an)$ after $n$ levels is
\[
 \varepsilon_{\max}(R,n)=\left(1-\frac R{an}\right)^n.
\]
\end{theorem}
\begin{proof}
Apply arithmetic--geometric mean to the positive numbers $1-h_j$:
\[
 \varepsilon^{1/n}
 =\left(\prod_{j=1}^n(1-h_j)\right)^{1/n}
 \le\frac1n\sum_{j=1}^n(1-h_j)
 =1-\frac{R_n}{an}.
\]
The equality condition is the equality condition in that inequality.
\end{proof}

For a finite chain of $N$ equal masses, the hazards, read upward from the
bottom, are $h_n=(N-n+1)^{-1}$. The top right edge is therefore
$a\sum_{j=1}^N j^{-1}$, which recovers the harmonic stack.

For the opening unit-length chain, take $a=1/2$ and $m_n=2^{-n}$.
Then $S_n=2^{1-n}$, $h_n=1/2$, and
\begin{equation}
 R_n=\frac n4,\qquad c_n=\frac n4-\frac12.
\label{finite:eq:geometric-chain}
\end{equation}
The total material mass is one and the boundary load vanishes. Moreover,
\[
 \sum_{n\ge1}n m_n=2,\qquad
 \sum_{n\ge1}(n-1)m_n=1,\qquad
 \sum_{n\ge1}m_n|c_n|\le
 \frac14\sum_{n\ge1}n2^{-n}+\frac12\sum_{n\ge1}2^{-n}=1.
\]
The vertical material first moment uses level $n-1$ and is therefore one,
as in the opening example. Both material first moments are finite, while
the reach is unbounded.

\subsection{Completing the terminal law with the boundary load}
Put $r_n=R_n/a=\sum_{j\le n}h_j$. A force path stops at block $n$ with
probability $m_n$ and, when $p>0$, reaches the boundary with probability $p$.
Its complete terminal position $C$ has law
\begin{equation}
 \mathbb P(C=a(r_n-1))=m_n,
 \qquad
 \mathbb P(C=ar_\infty)=p\quad(p>0).
\label{finite:eq:complete-chain-law}
\end{equation}
Set $Y=1+C/a$. The absorption atoms of $Y$ lie at $r_n$; its boundary atom
lies at $r_\infty+1$. That final displacement by one is forced by the change
from a block centre to a supporting resultant. A finite open prefix is handled
by retaining its remaining load at the last resultant.

The \emph{stop-loss transform} $t\mapsto\mathbb E(Y-t)_+$ has slope
$-\mathbb P(Y>t)$ away from atoms. It is linear between consecutive
absorption positions and determines the distribution.

\begin{theorem}[stop-loss transform]\label{reg:F080}
\label{finite:thm:chain-stoploss}
The complete variable $Y$ is nonnegative and has mean one. At every finite
cut,
\begin{equation}
 \mathbb E(Y-r_n)_+=S_{n+1}.
\label{finite:eq:chain-hinge-cut}
\end{equation}
For $r_n\le t<r_{n+1}$,
\begin{equation}
 \mathbb E(Y-t)_+=S_{n+1}\bigl(1-(t-r_n)\bigr).
\label{finite:eq:chain-hinge-segment}
\end{equation}
If $p>0$, the final segment is
\[
 \mathbb E(Y-t)_+=p(r_\infty+1-t),
 \qquad r_\infty\le t\le r_\infty+1,
\]
and the transform is zero thereafter.
\end{theorem}
\begin{proof}
Summing the local moment equations through block $n$ gives
\begin{equation}
 \sum_{j\le n}m_jr_j=1-S_{n+1}-S_{n+1}r_n.
\label{finite:eq:chain-finite-mean}
\end{equation}
If $p=0$ in an infinite chain, then $r_n\to\infty$ and
$S_{n+1}r_n\le r_ne^{-r_n}\to0$. If $p>0$, the last product tends to
$pr_\infty$. Monotone convergence in~\eqref{finite:eq:chain-finite-mean}, with the
boundary contribution $p(r_\infty+1)$ added when necessary, proves
$\mathbb EY=1$. A terminating finite chain satisfies the same identity at its
last cut.

Conditional on reaching the cut after block $n$, the remaining normalized
hazards give another chain, translated by $r_n$ in the $Y$ coordinate. Its
complete terminal increment has mean one. Since that cut is reached with
probability $S_{n+1}$ and the earlier atoms are at most $r_n$, this proves
\eqref{finite:eq:chain-hinge-cut}. There are no atoms between $r_n$ and $r_{n+1}$,
so the stop-loss transform has slope $-S_{n+1}$ on that interval. The last
formula follows from the single remaining boundary atom.
\end{proof}

In particular $\mathbb EC=0$. When $p>0$, the material alone has first moment
\[
 \sum_n m_nc_n=-pa r_\infty.
\]
The boundary load carries the compensating moment $pa r_\infty$. Thus the
complete law has the barycentre required by the root balance even when the
material by itself has a negative first moment.

\begin{theorem}[Sharp exponential envelope]\label{reg:F081}
\label{finite:thm:chain-exponential-envelope}
Let $E$ have the exponential distribution of mean one. For every complete
terminal law in~\eqref{finite:eq:complete-chain-law},
\begin{equation}
 Y\preceq_{\rm cx}E,
 \qquad C\preceq_{\rm cx}a(E-1).
\label{finite:eq:chain-convex-envelope}
\end{equation}
Here convex order means comparison of expectations of all convex functions
for which the expectations are defined, with equality of means. The
mean-one exponential is the least universal upper law in convex order for
this class, and constant-hazard chains approach it as their hazard tends to
zero.
\end{theorem}
\begin{proof}
At a cut point,~\eqref{finite:eq:chain-hinge-cut} and
$S_{n+1}\le e^{-r_n}$ give the desired stop-loss bound. Between cuts write
$t=r_n+u$ with $0\le u<h_{n+1}\le1$. Then
\[
 \mathbb E(Y-t)_+=S_{n+1}(1-u)
 \le e^{-r_n}e^{-u}=e^{-t}.
\]
When $p>0$, use $p\le e^{-r_\infty}$ on the final segment in the same way.
For $t<0$, nonnegativity and the common mean give
$\mathbb E(Y-t)_+=1-t=\mathbb E(E-t)_+$. For $t\ge0$,
$\mathbb E(E-t)_+=e^{-t}$. These hinge comparisons characterize convex order:
a convex function on $[0,\infty)$ is an affine function plus a nonnegative
integral of hinges, and approximation gives the general integrable case.

For constant hazard $q$, the absorption index $T$ is geometric with
$\mathbb P(T=n)=q(1-q)^{n-1}$ and $Y=qT$. Thus
\[
 \mathbb P(qT>t)=(1-q)^{\lfloor t/q\rfloor}\longrightarrow e^{-t}.
\]
The means equal one and the second moments equal $2-q$, so the hinge
expectations converge. Every law dominating all these chain laws in convex
order must therefore dominate $E$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2cm,y=4cm,>=Latex]
 \draw[->] (0,0)--(4.6,0) node[right] {$t$};
 \draw[->] (0,0)--(0,1.15) node[above] {stop-loss};
 \draw[blue!75!black,thick,domain=0:4.4,samples=100] plot (\x,{exp(-\x)});
 \draw[red!75!black,thick] (0,1)--(.5,.5)--(1,.25)--(1.5,.125)--(2,.0625)--(2.5,.03125)--(3,.015625)--(3.5,.0078125)--(4,.00390625);
 \foreach \x/\y in {0/1,.5/.5,1/.25,1.5/.125,2/.0625,2.5/.03125,3/.015625}
  \fill[red!75!black] (\x,\y) circle (.035cm);
 \node[blue!75!black,align=left] at (2.4,.7) {$\mathbb E(E-t)_+=e^{-t}$};
 \node[red!75!black,align=left] at (2.6,.38) {constant hazard $q=1/2$};
 \node[left] at (0,1) {$1$};
\end{tikzpicture}
\caption{The stop-loss transform of a constant-hazard chain is linear between
its atoms. At a cut $r_n$ its value is the surviving load $S_{n+1}$; until
the next atom it is multiplied by $1-(t-r_n)$. The inequalities
$S_{n+1}\le e^{-r_n}$ and $1-u\le e^{-u}$ put every segment below
$e^{-t}$. A remaining boundary atom gives one final segment of the same form.}
\label{finite:fig:hazard-envelope}
\end{figure}

\begin{theorem}[Dispersion and convex moments]\label{reg:F082}
\label{finite:thm:chain-dispersion}
The complete terminal position satisfies
\begin{equation}
 \mathbb EC^2=a^2\sum_n m_n(1-h_n)
 \le a^2(1-p)\le a^2.
\label{finite:eq:chain-variance}
\end{equation}
For every real $\theta<1/a$ and every $q\ge1$,
\begin{align}
 \mathbb Ee^{\theta C}&\le\frac{e^{-a\theta}}{1-a\theta},
 \label{finite:eq:chain-mgf}\\
 \mathbb EY^q&\le\Gamma(q+1),\qquad
 \mathbb E(C_+)^q\le a^qe^{-1}\Gamma(q+1).
\label{finite:eq:chain-moments}
\end{align}
The exponential-moment domain cannot be extended uniformly to $\theta=1/a$.
\end{theorem}
\begin{proof}
At a live block $n$, in units of $a$, the incoming resultant is $r_{n-1}$.
Absorption at $r_n-1$ has probability $h_n$, while continuation at $r_n$ has
probability $1-h_n$. The mean increment is zero and its conditional variance
is $h_n(1-h_n)$. The probability of reaching the block is $S_n$, so orthogonal
martingale increments give the finite-cut identity
\[
 \sum_{j\le n}m_j(r_j-1)^2+S_{n+1}r_n^2
 =\sum_{j\le n}m_j(1-h_j).
\]
For $p=0$, the live square term tends to zero by $S_{n+1}\le e^{-r_n}$.
For $p>0$, it tends to $pr_\infty^2$, the boundary contribution. This proves
\eqref{finite:eq:chain-variance}. Apply~\eqref{finite:eq:chain-convex-envelope} to the
respective convex functions and evaluate the exponential integrals to obtain
the moment bounds.

For sharpness at the moment-generating boundary, choose $h_n=1/(n+1)$.
Then $S_n=1/n$, $m_n=1/[n(n+1)]$ and $r_n=H_{n+1}-1$. Since
$e^{r_n-1}$ is comparable to $n$, the series for $\mathbb Ee^{C/a}$ diverges.
\end{proof}

The stop-loss estimate also gives
$\mathbb P(C\ge x)\le e^{-x/a}$ for $x\ge0$: apply the hinge bound at
$x-a$ and divide by $a$. All of these probabilities use total root load as
the normalization, including the boundary load when it is present.

\subsection{Vertical moments and critical hazard decay}
For a material mass sequence $m_n\ge0$, put
$S_n^{\rm mat}=\sum_{j\ge n}m_j$. Tonelli's theorem gives
\begin{equation}
 \sum_{n\ge1}nm_n=\sum_{n\ge1}S_n^{\rm mat}.
\label{finite:eq:vertical-tail-sum}
\end{equation}
In a chain with boundary load $p$, one has $S_n^{\rm mat}=S_n-p$.
For a material-only chain, $S_n^{\rm mat}=S_n$, and another application of
Tonelli gives
\[
 \sum_nm_nR_n
 =a\sum_jh_j\sum_{n\ge j}m_n
 =a\sum_jh_jS_j=a.
\]
Thus its mass-weighted mean centre is zero.

The asymptotic behavior of the vertical sum depends on accumulated errors in
the hazards. If $h_n\sim c/n$, then
\begin{equation}
 S_n=n^{-c+o(1)}.
\label{finite:eq:harmonic-hazard-asymptotic}
\end{equation}
Indeed, $\sum h_n^2<\infty$, and hence
$\log S_n=-\sum_{j<n}h_j+O(1)=-c\log n+o(\log n)$.
It follows that the vertical first moment is finite for $c>1$ and infinite
for $c<1$. At $c=1$ the leading equivalent leaves both possibilities open.
For example, $S_n=1/n$ has divergent sum, whereas
\[
 S_n=\frac{2(\log2)^2}{(n+1)(\log(n+1))^2},
 \qquad h_n=1-\frac{S_{n+1}}{S_n},
\]
has finite sum, satisfies $S_1=1$, and still has $h_n\sim1/n$.
Similarly, $h_n\sim1/(n\log n)$ implies
$S_n=(\log n)^{-1+o(1)}$ and a divergent vertical sum; two-sided comparison
with $1/\log n$ requires stronger error control.

\subsection{Predictable hazards}
When hazards depend on the observed past, assigning the exponential
stop-loss value to the unfinished process gives a supermartingale.

\begin{theorem}[Accumulated predictable hazard]\label{reg:F083}
\label{finite:thm:predictable-hazard}
Let $T\ge1$ be an almost surely finite integer-valued stopping time for
$(\mathcal F_n)$. On $\{T\ge n\}$ put
$h_n=\mathbb P(T=n\mid\mathcal F_{n-1})$, and put $h_n=0$ after stopping.
Then
\[
 A_T=\sum_{n\le T}h_n,
 \qquad \mathbb EA_T=1,
 \qquad A_T\preceq_{\rm cx}E,
 \quad E\sim\operatorname{Exp}(1).
\]
Moreover,
\begin{equation}
 \operatorname{Var}(A_T)
 =1-\mathbb E\sum_{n\le T}h_n^2.
\label{finite:eq:predictable-hazard-variance}
\end{equation}
\end{theorem}
\begin{proof}
Tonelli and conditional expectation give
$\mathbb EA_T=\sum_n\mathbb P(T=n)=1$.
For a hinge $\varphi_t(x)=(x-t)_+$, set
$F_t(a)=\mathbb E\varphi_t(a+E)$. For $0\le h\le1$,
\begin{equation}
 h\varphi_t(a+h)+(1-h)F_t(a+h)\le F_t(a).
\label{finite:eq:hazard-bellman}
\end{equation}
To verify this, write $s=t-a$. If $s\le0$, equality holds. If $0<s\le h$,
the inequality is $1-s\le e^{-s}$; if $s>h$, it is $(1-h)e^h\le1$.
While the process is alive, assign value $F_t$ to accumulated hazard; after
stopping, assign value $\varphi_t(A_T)$. Conditional expectation and
\eqref{finite:eq:hazard-bellman} make this a nonnegative supermartingale. Since
$T<\infty$ almost surely, Fatou's lemma yields
$\mathbb E(A_T-t)_+\le\mathbb E(E-t)_+$. Equality of means proves convex
order.

The compensator martingale
$\mathbf1_{\{T\le n\}}-\sum_{k\le n}h_k$ has conditional increment variance
$h_n(1-h_n)$. Its total expected quadratic variation is at most one, so it
converges in $L^2$ to $1-A_T$. Consequently
\[
 \mathbb E(1-A_T)^2
 =\mathbb E\sum_n h_n(1-h_n)
 =1-\mathbb E\sum_nh_n^2,
\]
which is~\eqref{finite:eq:predictable-hazard-variance}.
\end{proof}

\paragraph{Countable exhaustion.}
For a countable collection of blocks indexed by $(n,j)$, suppose
\[
 \sum_{n,j}m_{n,j}<\infty,
 \qquad \sum_{n,j}m_{n,j}|c_{n,j}|<\infty.
\]
Then total mass and horizontal first moment are independent of the order of
summation and of every increasing finite exhaustion. The first assertion is
Tonelli's theorem and the second is absolute convergence. A canonical global
barycentre therefore exists. Local balance still requires the limiting forces
on the boundary of an exhaustion to be retained until their limits have been
identified. The critical-chain calculation shows explicitly how a positive
limiting load can carry a nonzero moment.

\section{Signed torque and detachable assemblies}
\label{finite:chap:cuts}
A reflected module reverses its torque response. Across $d$ load cases,
write its normalized responses as $v_j$ and $-v_j$, where
$\|v_j\|_2\le1$. Choosing orientations gives the foundation torque
$\mathcal T=\sum_{j=1}^T\eps_jv_j$; minimizing
$\|\mathcal T\|_\infty$ is the terminal Koml\'os problem. Requiring bounds
for detachable upper assemblies leads to discrepancy over their cut family.

Laminar scalar cuts have bound one. For all filters of a width-$w$ support
order, unit responses have sharp bound $\lceil w/2\rceil$; responses
arbitrarily close to unit size can approach the sharp bound $w$ as the
chains grow.

If every horizontal cut must remain within tolerance, one obtains the established prefix discrepancy, also called the signed-series problem:
\begin{equation}
\operatorname{pref}(v_1,\ldots,v_T)
:=
\min_{\eps\in\{\pm1\}^T}
\max_{1\le t\le T}
\left\|\sum_{j=1}^t\eps_jv_j\right\|_\infty.
\label{finite:eq:prefix-disc}
\end{equation}
Koml\'os is the specialization retaining only $t=T$. Prefix discrepancy and its DAG generalizations have an existing literature; see \cite{prefix-discrepancy}. The mechanical question is which cut families arise from support networks and which discrepancy bounds respect those families.

\subsection{Laminar cut systems}

A family $\cL\subseteq2^{[T]}$ is \emph{laminar} if for every $A,B\in\cL$, either $A\subseteq B$, $B\subseteq A$, or $A\cap B=\varnothing$. Its depth is
\[
D(\cL):=\max_{j\in[T]}\#\{A\in\cL:j\in A\}.
\]
Define
\begin{equation}
\disc_\infty(v,\cL)
:=
\min_{\eps\in\{\pm1\}^T}
\max_{A\in\cL}
\left\|\sum_{j\in A}\eps_jv_j\right\|_\infty.
\label{finite:eq:laminar-disc}
\end{equation}
Chains recover prefix or tail discrepancy. Rooted support trees naturally generate laminar subassembly sets, while general support DAGs generate more complicated path or cut systems.

\begin{lemma}[Scalar signing]\label{reg:F084}
For real numbers $b_1,\ldots,b_m$ with $|b_i|\le1$, there are signs $\sigma_i\in\{\pm1\}$ such that
\[
\left|\sum_{i=1}^m\sigma_i b_i\right|\le1.
\]
\end{lemma}

\begin{proof}
Process the numbers successively, maintaining a partial sum $s$ with $|s|\le1$. Choose the next sign so that $s$ and $\sigma_i b_i$ have opposite signs. Then
\[
|s+\sigma_i b_i|=\bigl||s|-|b_i|\bigr|\le1.
\]
\end{proof}

\begin{theorem}[Scalar laminar discrepancy]\label{reg:F085}
Let $a_1,\ldots,a_T\in[-1,1]$ and let $\cL$ be laminar. There are signs $\eps_j$ such that
\begin{equation}
\left|\sum_{j\in A}\eps_ja_j\right|\le1
\qquad\text{for every }A\in\cL.
\label{finite:eq:scalar-laminar}
\end{equation}
The constant one is sharp.
\end{theorem}

\begin{proof}
Order the laminar family as a forest by inclusion and work upward.
At a node $A$, its maximal strict children $C_i$ already have signed totals
$z_i$ of magnitude at most one, with every descendant bound satisfied.
Flipping every sign in $C_i$ reverses $z_i$ while preserving those bounds.
Apply the scalar signing lemma to the $z_i$ and the remaining individual
weights in $A\setminus\bigcup_iC_i$. Choose the child flips and residual
signs accordingly. The total on $A$ is then bounded by one, completing the
induction. One element of weight one proves sharpness.
\end{proof}

This theorem shows that all difficulty in the laminar extension is vectorial.

\begin{proposition}[Conditional lifting from Koml\'os]\label{reg:F086}
Assume a universal Koml\'os constant $K$ has the following property: for every finite sequence $w_1,\ldots,w_T$ in a Euclidean unit ball, there are signs such that
\[
\left\|\sum_{j=1}^T\eps_jw_j\right\|_\infty\le K.
\]
Then every laminar family $\cL$ of depth at most $D$ and every $v_j\in\R^d$ with $\|v_j\|_2\le1$ satisfy
\begin{equation}
\disc_\infty(v,\cL)\le K\sqrt D.
\label{finite:eq:sqrt-depth}
\end{equation}
\end{proposition}

\begin{proof}
In the direct sum of a copy of $\R^d$ for each $A\in\cL$, let $w_j$ have
$A$-block $D^{-1/2}v_j$ if $j\in A$ and zero otherwise. Then
$\|w_j\|_2^2=D^{-1}\#\{A:j\in A\}\|v_j\|_2^2\le1$.
Apply the assumed Koml\'os bound to these vectors. Each block gives
$D^{-1/2}\|\sum_{j\in A}\eps_jv_j\|_\infty\le K$.
\end{proof}

The square-root-depth bound is a formal lifting and does not use laminarity beyond the depth count. Improving this loss requires additional structure of the cut family, or an obstruction that shows the loss is necessary.

\subsection{Detachable assemblies as order filters}

Orient every support edge from a lower block to an upper block, and let $P$ be the reachability poset: $u\preceq v$ when an upward directed path leads from $u$ to $v$. A set $F\subseteq P$ is an \emph{order filter} when
\[
u\in F,\quad u\preceq v
\quad\Longrightarrow\quad
v\in F.
\]
These are the vertex sets closed under retaining every block supported above an included block. Principal filters
\[
\uparrow u:=\{v:u\preceq v\}
\]
represent connected upper subassemblies rooted at one block; arbitrary filters represent unions of such subassemblies.

\begin{remark}[Choosing a bottom block]
An order filter includes every block above any support it contains.
Under this rule, a cat choosing the bottom block has also volunteered to
carry the entire upper assembly. This is a demanding interpretation of
``just moving one thing.''
\end{remark}

For vectors $(v_x)_{x\in P}$, define
\begin{equation}
\disc_{\mathrm{filt}}(P;v)
:=\min_{\eps_x\in\{\pm1\}}
\max_{F\text{ an order filter}}
\left\|\sum_{x\in F}\eps_xv_x\right\|_\infty.
\label{finite:eq:filter-discrepancy}
\end{equation}
Let
\[
P_d(T):=
\sup_{m\le T}\sup_{\|v_j\|_2\le1}
\min_{\eps}
\max_{1\le t\le m}
\left\|\sum_{j=1}^t\eps_jv_j\right\|_\infty
\]
be the worst prefix discrepancy in dimension $d$ up to length $T$.

\begin{theorem}[Width reduction for all detachable assemblies]\label{reg:F087}
Let $P$ be a finite poset of width $w$ and cardinality $T$. For every $v_x\in\R^d$ with $\|v_x\|_2\le1$,
\begin{equation}
\disc_{\mathrm{filt}}(P;v)
\le wP_d(T).
\label{finite:eq:width-prefix-reduction}
\end{equation}
In the scalar case,
\begin{equation}
\disc_{\mathrm{filt}}(P;v)\le w.
\label{finite:eq:scalar-width-upper}
\end{equation}
\end{theorem}

\begin{proof}
By Dilworth's theorem, partition $P$ into $w$ chains. Order each chain from bottom to top and sign its vectors, independently of the other chains, so that every suffix sum has norm at most $P_d(T)$; this is the prefix problem after reversing the chain. The intersection of an order filter with each chain is a suffix. Summing the at most $w$ chain contributions and using the triangle inequality proves \eqref{finite:eq:width-prefix-reduction}. The scalar greedy prefix bound is one, giving \eqref{finite:eq:scalar-width-upper}.
\end{proof}

\begin{proposition}[Sharp scalar antichain obstruction]\label{reg:F088}
If $P$ is an antichain of size $w$ and every scalar weight equals one, then
\begin{equation}
\disc_{\mathrm{filt}}(P;\mathbf1)=\left\lceil\frac w2\right\rceil.
\label{finite:eq:antichain-obstruction}
\end{equation}
\end{proposition}

\begin{proof}
Every subset is a filter. With $p$ plus signs and $q$ minus signs, the
extreme subset sums are $p$ and $-q$, so the discrepancy is $\max\{p,q\}$.
Its minimum over $p+q=w$ is $\lceil w/2\rceil$.
\end{proof}

Thus a uniform bound for all detachable unions must depend on support
width, even for scalar responses. Principal or connected cuts allow more
restricted discrepancy questions.

\begin{proposition}[When principal cuts are laminar]\label{reg:F089}
The family $(\uparrow u)_{u\in P}$ of principal filters is laminar if and only if every two elements with a common upper bound are comparable.
\label{finite:eq:principal-laminar-characterization}
\end{proposition}

\begin{proof}
Two principal filters intersect if and only if their roots have a common upper bound. If $u\preceq v$, then $\uparrow v\subseteq\uparrow u$. Conversely, if $\uparrow u$ and $\uparrow v$ intersect and are nested, one of $u,v$ belongs to the principal filter of the other, so they are comparable.
\end{proof}

Rooted support trees satisfy this condition. Upward merging creates the first nonlaminar principal-cut pattern, represented by the four-vertex diamond.

\begin{problem}[Mechanical prefix and cut discrepancy]
Determine the best bounds for \eqref{finite:eq:prefix-disc}, principal-filter discrepancy, and bounded-width filter discrepancy obtainable from Koml\'os-type estimates. The all-filter antichain obstruction \eqref{finite:eq:antichain-obstruction} removes the unqualified arbitrary-union target. The next transfer problem is to exploit connectedness, laminarity, bounded merging width, or mechanically weighted tolerances.
\end{problem}

\begin{question}[Length dependence]
Which parts of the known dependence on the sequence length $T$ in prefix discrepancy arise from prefix-specific obstructions, and which parts can be removed by a terminal Koml\'os argument that preserves a nested family of acceptance conditions?
\end{question}

\subsection{Equal and nearly equal scalar responses}
Equal magnitudes improve the scalar width bound. The following two results
quantify how this improvement depends on the chain length.

\begin{proposition}[Unit-response filter discrepancy]\label{reg:F090}
\label{finite:prop:unit-filter}
For a finite poset of width $w\ge1$ and responses $v_x\in\{-1,1\}$,
there are signs $\varepsilon_x$ such that
\[
 \max_{F\text{ an order filter}}
 \left|\sum_{x\in F}\varepsilon_xv_x\right|
 \le\left\lceil\frac w2\right\rceil.
\]
The constant is the best uniform bound over posets of width $w$.
\end{proposition}
\begin{proof}
Partition the poset into $w$ chains. On each chain choose the effective
responses $\varepsilon_xv_x$ to alternate when read downward from the top.
Every top segment then sums to zero or to the chosen top sign. Assign positive
top signs to $\lceil w/2\rceil$ chains and negative top signs to the others.
Every filter chooses a top segment on each chain, so its total lies between
$-\lfloor w/2\rfloor$ and $\lceil w/2\rceil$. A unit-weight antichain of
size $w$ attains this bound.
\end{proof}

For alternating weights $1$ and $1-1/n$, the partial-sum range approaches
two units. A filter chooses a top segment on each disjoint chain
independently, so these ranges add.

\begin{theorem}[Sharp weighted filter discrepancy]\label{reg:F091}\label{finite:thm:near-unit-filters}
For integers $w,n\ge1$, let $P_{w,n}$ be the disjoint union of $w$ chains,
each carrying, from its
top downward, the $2n-1$ weights
\[
 C_n=(1,1-1/n,1,1-1/n,\ldots,1).
\]
For $n=1$ this means the single weight one. Then
\[
 \min_{\varepsilon_x\in\{-1,1\}}
 \max_{F\text{ an order filter}}
 \left|\sum_{x\in F}\varepsilon_xa_x\right|
 =w-\frac{\lfloor w/2\rfloor}{n}.
\]
Consequently the universal bound $w$ is sharp as a supremum, even if every
weight must belong to $[1-\delta,1]$, for any fixed $\delta>0$.
\end{theorem}

\begin{proof}
Put $\eta=1/n$. First, every signing of $C_n$ has partial-sum range of
width at least $2-\eta$, including the empty sum zero. Pair each of the
first $n-1$ unit entries with its following $1-\eta$ entry. If any pair
has equal signs, its two steps already span $2-\eta$.

Otherwise all pairs have opposite signs. Reflect the signing so that the
first unit sign is positive. If its first change occurs at unit entry
$j+1$, the preceding unit endpoint is $1+(j-1)\eta$, and the new negative
unit endpoint is $j\eta-1$. Their difference is $2-\eta$. If no unit sign
changes, the final endpoint is $1+(n-1)\eta=2-\eta$.

Conversely, greedily sign toward zero, choosing positive sign at zero.
All partial sums lie in $(-1,1]$ and on the $\eta$ lattice, hence in
$[-1+\eta,1]$. The lower bound forces both endpoints to occur. Reflection
gives a signing with range $[-1,1-\eta]$.

If chain $j$ has minimum and maximum top-segment sums $l_j,u_j$, a filter
can select all the minimizing segments, or all the maximizing segments.
The minimum and maximum total sums are therefore $\sum_jl_j$ and
$\sum_ju_j$. Their difference is at least $w(2-\eta)$. Since all sums lie on
$\eta\mathbb Z$, their maximum absolute value is at least
\[
 \eta\left\lceil\frac{w(2n-1)}2\right\rceil
 =w-\frac{\lfloor w/2\rfloor}{n}.
\]
Use the positive greedy signing on $\lceil w/2\rceil$ chains and its
reflection on the remaining chains. Their extrema attain this
bound. Finally let $n\to\infty$, with $1/n\le\delta$.
\end{proof}

The equal-magnitude improvement has no perturbation bound uniform in chain
length, although each fixed finite instance is continuous. Enumeration for
$n\le8$ and widths at most four agrees with the formula. Realizing arbitrary
torque data in a prescribed geometry remains a separate question.

\section{Route information and concentration}
\label{app:route_information}
We use the force route, physical state and split and merge quantities
defined in Section~\ref{prob:dag:sec:coalescing-dag-boundary}. The entropy ledger gives
two-sided route bounds and concentration estimates.

\subsection{Two-sided route information}

Bayes' rule assigns the edge $e=(v,u)$ the backward probability
\begin{equation}
 q_e^-:=\frac{f_e}{W_u}.
 \label{prob:dag:eq:dag-backward-transition}
\end{equation}
of having arrived at $u$ from $v$. The two routing probabilities control
the displacement on the two sides of the contact.

\begin{theorem}[Two-sided route-information budget]
\label{prob:dag:thm:dag-two-sided-route-information}
Let $\gamma=(v_0=o,\ldots,v_n)$ be a finite directed route, and let
$e_i=(v_i,v_{i+1})$.  Then
\begin{align}
 &\sum_{i=0}^{n-1}
 \left(
 \frac{\lVert y_{e_i}-x_{v_i}\rVert_2}{L_{v_i}}
 +
 \frac{\lVert y_{e_i}-x_{v_{i+1}}\rVert_2}{L_{v_{i+1}}}
 \right)
 \notag\\
 &\qquad\le
 \sum_{i=0}^{n-1}(1-q_{e_i}^+)
 +\sum_{i=0}^{n-1}(1-q_{e_i}^-)
 \notag\\
 &\qquad\le
 \log\frac{W_o}{\ell(\gamma)}
 +\log\frac{W_{v_n}}{\ell(\gamma)}
 =\log\frac{W_oW_{v_n}}{\ell(\gamma)^2}.
 \label{prob:dag:eq:dag-two-sided-route-information}
\end{align}
If $L_v\le L$ along the route, then
\begin{equation}
 \sum_{i=0}^{n-1}
 \lVert x_{v_{i+1}}-x_{v_i}\rVert_2
 \le
 L\log\frac{W_oW_{v_n}}{\ell(\gamma)^2}.
 \label{prob:dag:eq:dag-resultant-route-variation}
\end{equation}
\end{theorem}

\begin{proof}
Apply \cref{prob:dag:lem:barycentric-atom-displacement} first to the outgoing outcome
law at $v_i$ and then to the incoming parent law at $v_{i+1}$.  This gives the
first inequality.  The second follows from $1-q\le-\log q$.  Finally,
\begin{equation}
 \prod_{i=0}^{n-1}q_{e_i}^+
 =\frac{\ell(\gamma)}{W_o},
 \qquad
 \prod_{i=0}^{n-1}q_{e_i}^-
 =\frac{\ell(\gamma)}{W_{v_n}},
 \label{prob:dag:eq:dag-forward-backward-products}
\end{equation}
where the second identity follows by telescoping the vertex loads.  The
triangle inequality gives \eqref{prob:dag:eq:dag-resultant-route-variation}.
\end{proof}

On a tree $q_e^-=1$, recovering the cylinder-surprisal bound. A merge adds
the cost of identifying the incoming route.

\begin{corollary}[Atomic route ends have finite variation]
\label{prob:dag:cor:dag-atomic-route-finite-variation}
Assume $L_v\le L$.  If an infinite directed route $\omega$ is an atom of
$\nu_{\rm rt}$ of load $p>0$, then
\begin{equation}
 \sum_{i\ge0}
 \lVert x_{v_{i+1}}-x_{v_i}\rVert_2
 \le 2L\log\frac{W_o}{p}.
 \label{prob:dag:eq:dag-atomic-route-variation}
\end{equation}
Hence a positive-load route atom cannot travel sideways to infinity.
\end{corollary}

\begin{proof}
For the length-$n$ prefix, $\ell(\gamma_n)\downarrow p$ and
$W_{v_n}\le W_o$.  Apply \eqref{prob:dag:eq:dag-resultant-route-variation} and let
$n\to\infty$.
\end{proof}

For a live vertex $v\in V_n$, let $\Gamma(v)$ be the set of directed route
prefixes from $o$ to $v$.  Their live loads sum to $W_v$.  Define the
conditional route law and its entropy by
\begin{equation}
 p_v(\gamma):=\frac{\ell(\gamma)}{W_v},
 \qquad
 \mathsf H_v^{\rm rt}
 :=-\sum_{\gamma\in\Gamma(v)}p_v(\gamma)\log p_v(\gamma).
 \label{prob:dag:eq:dag-endpoint-route-entropy}
\end{equation}

\begin{corollary}[Endpoint displacement requires route multiplicity]
\label{prob:dag:cor:dag-endpoint-route-multiplicity}
Assume $L_w\le L$ below level $n$.  Every $v\in V_n$ satisfies
\begin{equation}
 \frac{\lVert x_v-x_o\rVert_2}{L}
 \le
 \log\frac{W_o}{W_v}
 +2\mathsf H_v^{\rm rt}.
 \label{prob:dag:eq:dag-endpoint-entropy-displacement}
\end{equation}
If $N_v:=|\Gamma(v)|<\infty$, then
\begin{equation}
 N_v
 \ge
 \exp\left[
 \frac12
 \left(
 \frac{\lVert x_v-x_o\rVert_2}{L}
 -\log\frac{W_o}{W_v}
 \right)_+
 \right].
 \label{prob:dag:eq:dag-route-multiplicity-lower-bound}
\end{equation}
Let $(V_0,\ldots,V_n)$ be the reverse route drawn from the conditional
history law given endpoint $v$. Then
\begin{equation}
 \mathbb E_v\sum_{j=1}^n
 \log\deg^-(V_j)
 \ge \mathsf H_v^{\rm rt},
 \qquad
 \mathbb E_v\sum_{j=1}^n
 (\deg^-(V_j)-1)
 \ge \mathsf H_v^{\rm rt}.
 \label{prob:dag:eq:dag-merge-incidence-cost}
\end{equation}
If every merge has indegree at most $\Delta$, then
\begin{equation}
 \lVert x_v-x_o\rVert_2
 \le
 L\left(
 \log\frac{W_o}{W_v}+2n\log\Delta
 \right).
 \label{prob:dag:eq:dag-indegree-speed-bound}
\end{equation}
In particular, an endpoint carrying a fixed fraction of the root load can
move a distance $R$ only after accumulating conditional route entropy at
least
\begin{equation}
 \mathsf H_v^{\rm rt}
 \ge
 \frac12\left(
 \frac RL-\log\frac{W_o}{W_v}
 \right)_+.
 \label{prob:dag:eq:dag-required-route-entropy}
\end{equation}
\end{corollary}

\begin{proof}
Average \eqref{prob:dag:eq:dag-resultant-route-variation} over route prefixes ending at
$v$ with probabilities $p_v(\gamma)$.  Since
$\ell(\gamma)=W_vp_v(\gamma)$,
\[
 \sum_{\gamma}p_v(\gamma)
 \log\frac{W_oW_v}{\ell(\gamma)^2}
 =\log\frac{W_o}{W_v}+2\mathsf H_v^{\rm rt}.
\]
The left side bounds the same endpoint displacement for every route.  The
route-count bound follows from $\mathsf H_v^{\rm rt}\le\log N_v$.
Conditioned on the endpoint, the reversed path is Markov with incoming-parent
law $\pi_u^-$. Hence
\[
 \mathsf H_v^{\rm rt}
 =\mathbb E_v\sum_{j=1}^n h_{V_j}^-
 \le\mathbb E_v\sum_{j=1}^n\log\deg^-(V_j)
 \le\mathbb E_v\sum_{j=1}^n(\deg^-(V_j)-1).
\]
Under the indegree hypothesis, $N_v\le\Delta^n$.
\end{proof}

The expected conditional route entropy at the terminal state is the
cumulative merge entropy in \cref{prob:dag:thm:dag-entropy-ledger}.  Therefore a single
far endpoint also forces the global merge-information budget
\begin{equation}
 \frac1{W_o}\sum_{1\le|u|\le n}W_uh_u^-
 \ge
 \frac{W_v}{2W_o}
 \left(
 \frac{\lVert x_v-x_o\rVert_2}{L}
 -\log\frac{W_o}{W_v}
 \right)_+.
 \label{prob:dag:eq:dag-global-merge-information-lower-bound}
\end{equation}
Define the forward and backward information rates along a route by
\begin{equation}
 \iota^+(\omega)
 :=\limsup_{n\to\infty}\frac1n\log\frac{W_o}{\ell(\gamma_n)},
 \qquad
 \iota^-(\omega)
 :=\limsup_{n\to\infty}\frac1n\log\frac{W_{v_n}}{\ell(\gamma_n)}.
 \label{prob:dag:eq:dag-forward-backward-information-rates}
\end{equation}
Then bounded footprints give the speed law
\begin{equation}
 \limsup_{n\to\infty}
 \frac{\lVert x_{v_n}-x_o\rVert_2}{n}
 \le L\bigl(\iota^+(\omega)+\iota^-(\omega)\bigr).
 \label{prob:dag:eq:dag-speed-information-law}
\end{equation}
The term $\iota^-$ records the contribution of coalescence to this information bound.

\subsection{Concentration survives merging}

Jensen's inequality at merges preserves the directional Laplace bound.

\begin{theorem}[Load-weighted DAG frontier]
\label{prob:dag:thm:dag-load-weighted-frontier}
Fix a covector $u$.  Suppose every split in level $j$ has projected outcome
range of length at most $L_j(u)$.  Then
\begin{equation}
 \frac1{W_o}
 \sum_{\substack{v\in V_n\\
 \langle u,x_v-x_o\rangle\ge R}}
 W_v
 \le
 \exp\left[
 -\frac{2R^2}{\sum_{j=0}^{n-1}L_j(u)^2}
 \right].
 \label{prob:dag:eq:dag-load-weighted-frontier}
\end{equation}
The same bound holds with $W_v$ replaced by the boundary load $e_v$.
\end{theorem}

\begin{proof}
At a split, Hoeffding's lemma multiplies the directional exponential moment
by at most $\exp(\theta^2L_j(u)^2/8)$.  At the following merge, Jensen's
inequality decreases that moment because $x_u$ is the incoming barycentre.
Iterating and optimizing in $\theta$ gives
\eqref{prob:dag:eq:dag-load-weighted-frontier}.  Since $0\le e_v\le W_v$, the boundary
version follows.
\end{proof}

\section{How many blocks does a history require?}\label{prob:material}
A depth-$n$ Pascal network has $(n+1)(n+2)/2$ blocks but $2^n$ possible
surviving histories. A tree preserving every labelled route needs a different
vertex for each positive-probability prefix. This gives the combinatorially
minimal \emph{prefix tree}; its mechanical realization must still satisfy
the unfolding criteria of \cref{prob:r22:prop:markov-unfolding,prob:translated}.

Retain the stopped route $\Gamma_n$ and state $S_n$ from the coalescence
section. Histories record block labels, so parallel contacts between the
same pair of blocks are aggregated.

Define the route, state, and merge entropies
\begin{equation}
 \mathsf F_n:=H(\Gamma_n),
 \qquad
 \mathsf S_n:=H(S_n),
 \qquad
 \mathsf M_n:=H(\Gamma_n\mid S_n).
 \label{prob:mat:eq:unfolding-three-entropies}
\end{equation}
The chain rule and \cref{prob:dag:thm:dag-entropy-ledger} give
\begin{equation}
 \mathsf F_n=\mathsf S_n+\mathsf M_n,
 \qquad
 \mathsf M_n
 =\frac1{W_o}\sum_{1\le |v|\le n}W_vh_v^-.
 \label{prob:mat:eq:unfolding-merge-entropy}
\end{equation}
For a discrete variable $X$, write
\begin{equation}
 \operatorname{ppx}(X):=e^{H(X)}
 \label{prob:mat:eq:perplexity-definition}
\end{equation}
for its effective support size or perplexity. This equals the number of
outcomes for a uniform law and is smaller for a nonuniform law.

\begin{theorem}[Entropic compression]
\label{prob:mat:thm:exact-entropic-compression}
At every finite cut,
\begin{equation}
\boxed{
 \frac{\operatorname{ppx}(\Gamma_n)}
 {\operatorname{ppx}(S_n)}
 =e^{\mathsf M_n}.
}
 \label{prob:mat:eq:exact-entropic-compression}
\end{equation}
For a terminal state $z$, let $N_z$ be the number of positive-load route
histories in the fibre $\pi^{-1}(z)$.  If $p_z=\mathbb P(S_n=z)$, then
\begin{equation}
\boxed{
 \prod_z N_z^{p_z}\ge e^{\mathsf M_n}.
}
 \label{prob:mat:eq:geometric-route-multiplicity}
\end{equation}
Moreover, if $R_n$ is the number of positive-probability route outcomes and
$U_n$ is the number of block vertices in the canonical unfolding, then
\begin{equation}
 U_n\ge R_n\ge e^{\mathsf F_n}.
 \label{prob:mat:eq:unfolding-terminal-count}
\end{equation}
Equality in \eqref{prob:mat:eq:geometric-route-multiplicity} holds if and only if every
conditional route law is uniform on its fibre.
\end{theorem}

\begin{proof}
The chain rule gives $H(\Gamma_n)-H(S_n)=H(\Gamma_n\mid S_n)$.
For a state $z$, its conditional history law has at most $N_z$ outcomes, so
$H(\Gamma_n\mid S_n=z)\le\log N_z$, with equality precisely for the
uniform law. Average over $z$ and exponentiate. Every terminal route needs a
different prefix-tree vertex, giving $U_n\ge R_n$, while
$H(\Gamma_n)\le\log R_n$ gives the remaining bound.
\end{proof}

The terminal identity has a levelwise material form.  Let $F_j>0$ be the live
load at level $j$, and condition on survival to that level.  Write
$S_j^{\mathrm L}$ for the live DAG vertex and $\Gamma_j^{\mathrm L}$ for the
complete live route prefix.  Let $n_j$ be the number of positive-load DAG
vertices in level $j$, and let $t_j$ be the number of block copies in level
$j$ of a route-faithful merge-free realization.

\begin{theorem}[Multilevel entropy lower bound for material]
\label{prob:mat:thm:multilevel-entropy-material}
For every level with $F_j>0$,
\begin{align}
 n_j
 &\ge \operatorname{ppx}(S_j^{\mathrm L}),
 \label{prob:mat:eq:state-perplexity-material-lower}\\
 t_j
 &\ge \operatorname{ppx}(\Gamma_j^{\mathrm L})
 =\operatorname{ppx}(S_j^{\mathrm L})
 \exp H(\Gamma_j^{\mathrm L}\mid S_j^{\mathrm L}).
 \label{prob:mat:eq:route-perplexity-material-lower}
\end{align}
Consequently, through depth $n$,
\begin{align}
 N_{\le n}
 &\ge\sum_{j=0}^n\operatorname{ppx}(S_j^{\mathrm L}),
 \label{prob:mat:eq:multilevel-state-material-lower}\\
 T_{\le n}
 &\ge\sum_{j=0}^n
 \operatorname{ppx}(S_j^{\mathrm L})
 \exp H(\Gamma_j^{\mathrm L}\mid S_j^{\mathrm L}).
 \label{prob:mat:eq:multilevel-route-material-lower}
\end{align}
Equality at a fixed level requires the corresponding state or route-prefix
law to be uniform on its support and the realization to contain no redundant
positive-load vertices.
\end{theorem}

\begin{proof}
Apply $H\le\log(\text{support size})$ to the live state law and the live
history law. The prefix-counting argument gives a distinct tree vertex for
each positive-probability history. The chain rule gives the displayed
factorization, and summing over levels gives the material bounds. Equality
requires uniform laws and no redundant positive-load vertices.
\end{proof}

\subsection{Capacity of a bounded-indegree merge block}

For a positive-load vertex $v$, let
\begin{equation}
 d_v^-:=\#\{e\in\operatorname{in}(v):f_e>0\}
 \label{prob:mat:eq:positive-indegree}
\end{equation}
and call $v$ a merge vertex when $d_v^-\ge2$.  Define the load-weighted merge
occupancy through level $n$ by
\begin{equation}
 \mathsf B_n^-:=
 \frac1{W_o}
 \sum_{\substack{1\le |v|\le n\\d_v^-\ge2}}W_v.
 \label{prob:mat:eq:load-weighted-merge-occupancy}
\end{equation}

\begin{theorem}[Merge-capacity theorem]
\label{prob:mat:thm:merge-capacity}
Suppose every positive indegree is at most $\Delta\ge2$.  If $N_n^-$ is the
number of merge vertices through level $n$, then
\begin{equation}
\boxed{
 \mathsf M_n
 \le (\log\Delta)\mathsf B_n^-
 \le (\log\Delta)N_n^-.
}
 \label{prob:mat:eq:merge-capacity-bound}
\end{equation}
Equivalently,
\begin{equation}
\boxed{
 e^{\mathsf M_n}
 \le \Delta^{\mathsf B_n^-}
 \le \Delta^{N_n^-}.
}
 \label{prob:mat:eq:compression-per-merge-block}
\end{equation}
Thus one indegree-$\Delta$ merge block can erase at most $\log\Delta$ nats
per unit root load, and $m$ such blocks can compress route perplexity by at
most $\Delta^m$.
\end{theorem}

\begin{proof}
Use $h_v^-\le\log d_v^-\le\log\Delta$ in
\eqref{prob:mat:eq:unfolding-merge-entropy}, then $W_v/W_o\le1$.
Exponentiation gives the compression bounds.
\end{proof}

The same argument localizes to one endpoint.  Let $\mathcal A^-(v)$ be the set
of merge vertices lying on a positive-load route from $o$ to $v$, and write
$\rho_v=W_v/W_o$.

\begin{corollary}[Endpoint unfolding and merge-block lower bounds]
\label{prob:mat:cor:endpoint-unfolding-merge-lower}
Assume every footprint on the ancestral cone of $v$ has diameter at most $L$
and every merge has indegree at most $\Delta$.  Let $N_v$ be the number of
route prefixes ending at $v$.  Then
\begin{align}
 N_v
 &\ge
 \max\left\{1,
 \rho_v^{1/2}
 \exp\left(\frac{\lVert x_v-x_o\rVert_2}{2L}\right)
 \right\},
 \label{prob:mat:eq:endpoint-unfolding-exponential-lower}\\
 |\mathcal A^-(v)|
 &\ge
 \frac1{2\log\Delta}
 \left(
 \frac{\lVert x_v-x_o\rVert_2}{L}
 -\log\frac1{\rho_v}
 \right)_+.
 \label{prob:mat:eq:endpoint-merge-block-lower}
\end{align}
The first bound is the number of copies of $v$ forced in every route-faithful
tree unfolding.  The second is an unweighted physical merge-block lower
bound inside the DAG.
\end{corollary}

\begin{proof}
The first inequality is the route-count conclusion of
\cref{prob:dag:cor:dag-endpoint-route-multiplicity}, rewritten using $\rho_v$.
Conditioned on ending at $v$, reverse route entropy satisfies
\[
 \mathsf H_v^{\rm rt}
 =\mathbb E_v\sum_{j=1}^{|v|}h_{V_j}^-
 \le |\mathcal A^-(v)|\log\Delta.
\]
Combine this with \eqref{prob:dag:eq:dag-required-route-entropy}.
\end{proof}

\subsection{Repeated diamonds attain the merge capacity}

Let $\mathsf D_{\Delta,n}$ be the abstract repeated $\Delta$-diamond: at each
stage one central load splits uniformly to $\Delta$ branch vertices and those
branches merge uniformly into the next central vertex.

\begin{proposition}[Diamond compression]
\label{prob:mat:prop:exact-diamond-compression}
After $n$ stages, $\mathsf D_{\Delta,n}$ has
\begin{equation}
 1+n(\Delta+1)
 \label{prob:mat:eq:diamond-dag-vertex-count}
\end{equation}
DAG vertices and $n$ merge vertices.  Its terminal central state has one
state label and $\Delta^n$ equiprobable route histories.  Consequently,
\begin{equation}
 \mathsf M_{2n}=n\log\Delta,
 \qquad
 e^{\mathsf M_{2n}}=\Delta^n,
 \label{prob:mat:eq:diamond-capacity-equality}
\end{equation}
and both inequalities in \eqref{prob:mat:eq:compression-per-merge-block} are equalities.
The canonical route-faithful tree has
\begin{equation}
\boxed{
 1+2\sum_{j=1}^n\Delta^j
 =1+\frac{2\Delta(\Delta^n-1)}{\Delta-1}
}
 \label{prob:mat:eq:diamond-unfolding-vertex-count}
\end{equation}
vertices.
\end{proposition}

\begin{proof}
Each stage adds $\Delta+1$ DAG vertices and one independent uniform
$\Delta$-way choice. At stage $j$, both the branch level and following
central level of the prefix tree contain $\Delta^j$ vertices. Summing gives
the stated counts and entropy.
\end{proof}

\subsection{The Pascal coalescing stack}
A binary walk's endpoint records its number of right steps, leaving $j+1$
states at level $j$. Place both contacts entering each child at that child's
centre. The resulting merge forgets step order while merging no distinct
contact positions.

Fix a block length $L>0$, a depth $n$, a root load $W_o>0$, and a common
absorption hazard $\alpha\in[0,1)$.  Put $r=1-\alpha$.  At level $j$ and index
$0\le k\le j$, define
\begin{equation}
 x_{j,k}:=L\left(k-\frac j2\right),
 \qquad
 W_{j,k}:=W_or^j2^{-j}\binom jk.
 \label{prob:mat:eq:pascal-centres-loads}
\end{equation}
The block footprint is the interval of length $L$ centred at $x_{j,k}$.  For
$j<n$, give the block mass
\begin{equation}
 m_{j,k}:=\alpha W_{j,k}
 \label{prob:mat:eq:pascal-internal-mass}
\end{equation}
and send load $rW_{j,k}/2$ to each of the two children
$(j+1,k)$ and $(j+1,k+1)$, at the child centre.  The final row absorbs its
entire residual load.

\begin{theorem}[Pascal stack]
\label{prob:mat:thm:exact-pascal-stack}
The construction above is a balanced planar stack, with nonnegative block
masses and with all masses positive when $\alpha>0$, consisting of
\begin{equation}
\boxed{
 N_n=\sum_{j=0}^n(j+1)=\frac{(n+1)(n+2)}2
}
 \label{prob:mat:eq:pascal-block-count}
\end{equation}
congruent interval blocks.  Blocks in the same row have disjoint interiors,
and every prescribed contact lies in the overlap of its two incident blocks.
At level $j$, the total live load is
\begin{equation}
 F_j=W_or^j,
 \label{prob:mat:eq:pascal-live-load}
\end{equation}
and its normalized horizontal law is 
\begin{equation}
 \frac1{F_j}
 \sum_{k=0}^jW_{j,k}\delta_{x_{j,k}}
 =\mathcal L\left(L\left(K_j-\frac j2\right)\right),
 \qquad
 K_j\sim\operatorname{Bin}(j,1/2).
 \label{prob:mat:eq:pascal-binomial-cut-law}
\end{equation}
The gross split energy and merge credit through the level-$n$ cut are
\begin{align}
 \sum_{|v|<n}D_v
 &=\frac{W_oL^2}{4}\sum_{j=1}^nr^j,
 \label{prob:mat:eq:pascal-split-energy}\\
 \sum_{1\le |v|\le n}C_v
 &=0.
 \label{prob:mat:eq:pascal-zero-merge-credit}
\end{align}
Conditioned on survival to level $n$, the complete route history is a fair
$n$-bit word.  If
\begin{equation}
 \mathsf h_n:=H(\operatorname{Bin}(n,1/2)),
 \label{prob:mat:eq:pascal-state-entropy}
\end{equation}
then
\begin{equation}
\boxed{
 H(\Gamma_n\mid\text{survival})=n\log2,
 \qquad
 H(\Gamma_n\mid S_n,\text{survival})=n\log2-\mathsf h_n.
}
 \label{prob:mat:eq:pascal-route-merge-entropy}
\end{equation}
For the endpoint $(n,k)$, the route fibre has $\binom nk$ elements and
its conditional law is uniform.
\end{theorem}

\begin{proof}
Same-row centres are spaced by $L$, and each child centre is a parent
endpoint. Thus the contacts and nonoverlap are valid. The parent's symmetric
outgoing forces and centred mass balance torque; Pascal's identity
$\frac r2(W_{j,k-1}+W_{j,k})=W_{j+1,k}$ balances incoming load.
Summing the binomial weights gives the cut law and total load.

Centred absorption contributes no dispersion, and the two outgoing
contacts give $D_{j,k}=rW_{j,k}L^2/4$. Every incoming contact equals the
child resultant, so $C_v=0$. Conditioned on survival, each binary word has
probability $2^{-n}$ and $\binom nk$ words reach $(n,k)$. The displayed
energy sums and entropy identities follow.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,>=Latex,
 every node/.style={font=\small},
 block/.style={draw=inkblue,fill=inkblue!8,thick},
 force/.style={->,draw=warmorange,thick}]
 \node[font=\small\bfseries] at (0,3.5) {fair diamond};
 \node[font=\small\bfseries] at (6.8,3.5) {middle Pascal block};
 \draw[block] (-2,.25) rectangle (0,.55);
 \draw[block] (0,.25) rectangle (2,.55);
 \draw[block] (-1,2.3) rectangle (1,2.6);
 \node[below] at (-1,.2) {parent $-a$};
 \node[below] at (1,.2) {parent $a$};
 \draw[force] (-1,.65)--(-1,2.25);
 \draw[force] (1,.65)--(1,2.25);
 \node[left] at (-1,1.45) {$1/2$};
 \node[right] at (1,1.45) {$1/2$};
 \fill[warmorange] (-1,2.3) circle (2pt);
 \fill[warmorange] (1,2.3) circle (2pt);
 \node[above] at (-1,2.65) {$y=-a$};
 \node[above] at (1,2.65) {$y=a$};
 \node[below] at (0,2.25) {$x_v=0$};
 \begin{scope}[xshift=6.8cm]
  \draw[block] (-2,.25) rectangle (0,.55);
  \draw[block] (0,.25) rectangle (2,.55);
  \draw[block] (-1,2.3) rectangle (1,2.6);
  \node[below] at (-1,.2) {parent $-a$};
  \node[below] at (1,.2) {parent $a$};
  \draw[force] (-.07,.65)--(-.07,2.25);
  \draw[force] (.07,.65)--(.07,2.25);
  \node[left] at (-.12,1.45) {$1/2$};
  \node[right] at (.12,1.45) {$1/2$};
  \fill[warmorange] (0,2.3) circle (2pt);
  \node[above] at (0,2.65) {$y_1=y_2=0$};
  \node[anchor=west] at (.35,2.1) {$x_v=0$};
 \end{scope}
 \node[align=center] at (0,-1)
   {$\displaystyle h_v^-=\log2$\\[3pt]$\displaystyle C_v/W_v=a^2$};
 \node[align=center] at (6.8,-1)
   {$\displaystyle h_v^-=\log2$\\[3pt]$\displaystyle C_v/W_v=0$};
\end{tikzpicture}
\caption{The same local loss of a fair binary history can have different
mechanical costs. A diamond merges forces at distinct positions, giving
incoming variance $a^2$. At the middle block of a two-step Pascal network,
both forces act at zero, so the incoming variance vanishes. In the right
panel the two arrows have been separated slightly for visibility; their
contact positions coincide. Both entropy values are conditional on reaching
the displayed merge, and all footprints have length $2a$. The Pascal network
also has two outer blocks in the upper row, which are omitted here.}
\label{prob:fig:diamond-pascal}
\end{figure}
\FloatBarrier

Thus erased entropy grows linearly while merge variance vanishes, ruling
out a converse to \eqref{prob:dag:eq:dag-required-merge-information} based on
entropy alone. The following tree comparison preserves every binary choice.

\begin{theorem}[Spatial coalescence gap]
\label{prob:mat:thm:pascal-spatial-coalescence-gap}
For the Pascal cut laws \eqref{prob:mat:eq:pascal-binomial-cut-law} and their
prescribed fair binary route history through depth $n$:
\begin{enumerate}[label=(\roman*)]
\item every realization whose live vertex-state law equals
\eqref{prob:mat:eq:pascal-binomial-cut-law} has at least $j+1$ live vertices at level $j$,
so the Pascal DAG is levelwise and cumulatively minimal with
$N_n=(n+1)(n+2)/2$ vertices;
\item every route-faithful merge-free realization needs at least $2^j$ vertices at level
$j$. Among abstract route trees, the prefix tree attains this bound,
giving the minimum
\begin{equation}
 T_n=2^{n+1}-1
 \label{prob:mat:eq:pascal-tree-count}
\end{equation}
vertices through depth $n$;
\item the effective compression factor at the final cut is
\begin{equation}
\boxed{
 \mathfrak C_n
 =\exp(n\log2-\mathsf h_n)
 =\frac{2^n}{e^{\mathsf h_n}}
 \sim
 \frac{2^n}{\sqrt{\pi e n/2}};
}
 \label{prob:mat:eq:pascal-effective-compression}
\end{equation}
\item the ratio of the minimum abstract tree count to the physical DAG count satisfies
\begin{equation}
\boxed{
 \frac{T_n}{N_n}
 \sim\frac{2^{n+2}}{n^2}.
}
 \label{prob:mat:eq:pascal-literal-compression}
\end{equation}
\end{enumerate}
Hence retaining the prescribed binary history in a tree costs exponentially
more vertices than retaining its Pascal states in a coalescing stack. Every
row of the latter uses congruent nonoverlapping interval blocks.
\end{theorem}

\begin{proof}
The cut has $j+1$ positive spatial atoms, whereas its prescribed history has
$2^j$ positive prefixes. The Pascal geometry attains the first count, and
the abstract prefix tree attains the second. These count statements retain
the distinction between an abstract unfolding and a nonoverlapping
geometric embedding made at the start of the section. The entropy identity
and Stirling's estimate
\[
 \mathsf h_n=\tfrac12\log(\pi en/2)+O(n^{-1})
\]
give (iii); dividing the two block counts gives (iv).
\end{proof}

Prescribing only one-time marginals leaves the temporal coupling free and
does not force the binary history count.

\begin{corollary}[Entropy cost versus spatial support cost]
\label{prob:mat:cor:pascal-multilevel-entropy-cost}
For the Pascal stack, define the cumulative state-perplexity lower bound
\begin{equation}
 \mathsf P_n:=\sum_{j=0}^n e^{\mathsf h_j}.
 \label{prob:mat:eq:pascal-cumulative-state-perplexity}
\end{equation}
Then
\begin{equation}
 \mathsf P_n
 \sim \frac23\sqrt{\frac{\pi e}{2}}\,n^{3/2},
 \qquad
 \frac{N_n}{\mathsf P_n}
 \sim \frac{3}{4}\sqrt{\frac{2}{\pi e}}\,n^{1/2}.
 \label{prob:mat:eq:pascal-spatial-support-overhead}
\end{equation}
By contrast, the live route-prefix law is uniform at every level, and hence
\begin{equation}
 \sum_{j=0}^n\operatorname{ppx}(\Gamma_j^{\mathrm L})
 =\sum_{j=0}^n2^j
 =T_n.
 \label{prob:mat:eq:pascal-route-perplexity-exact}
\end{equation}
Thus route perplexity accounts for the splitter-tree material, while
state perplexity undercounts the Pascal DAG by a factor of order $\sqrt n$.
That extra factor is the material cost of resolving the nonuniform binomial
state law into distinct spatial atoms.
\end{corollary}

\begin{proof}
The entropy asymptotic in the proof of
\cref{prob:mat:thm:pascal-spatial-coalescence-gap} gives
$e^{\mathsf h_j}\sim\sqrt{\pi e j/2}$.  Summation and
$N_n\sim n^2/2$ prove \eqref{prob:mat:eq:pascal-spatial-support-overhead}.  The route
prefixes are the $2^j$ equiprobable binary words of length $j$, proving
\eqref{prob:mat:eq:pascal-route-perplexity-exact}.
\end{proof}

\subsection{The tip, the bulk and the number of blocks}

Define the binomial rate function
\begin{equation}
 \mathsf I(v)
 :=\frac{1+v}{2}\log(1+v)
 +\frac{1-v}{2}\log(1-v),
 \qquad 0\le v\le1,
 \label{prob:mat:eq:pascal-cramer-rate}
\end{equation}
with the limiting value $\mathsf I(1)=\log2$.

\begin{corollary}[Ballistic tip, diffusive bulk, and material scaling]
\label{prob:mat:cor:pascal-two-axis-phase}
At height $H=n+1$, the Pascal stack has
\begin{equation}
 N_n=\frac{(n+1)(n+2)}2,
 \qquad
 R_{\rm tip}=\frac{nL}{2},
 \qquad
 \frac{W_{n,n}}{F_n}=2^{-n}.
 \label{prob:mat:eq:pascal-tip-data}
\end{equation}
For $0<v<1$,
\begin{equation}
\boxed{
 \lim_{n\to\infty}
 -\frac1n\log
 \left[
 \frac1{F_n}
 \sum_{x_{n,k}\ge vnL/2}W_{n,k}
 \right]
 =\mathsf I(v).
}
 \label{prob:mat:eq:pascal-ballistic-tail}
\end{equation}
The conditional standard deviation is $L\sqrt n/2$.  Consequently,
\begin{equation}
 \text{tip reach}=\Theta(LH)=\Theta(LN_n^{1/2}),
 \qquad
 \text{fixed-load quantiles}=\Theta(L\sqrt H)=\Theta(LN_n^{1/4}).
 \label{prob:mat:eq:pascal-two-material-scales}
\end{equation}
Thus geometric sideways reach can grow linearly with height, while every
fixed positive fraction of the live load remains diffusive; the ballistic
frontier is exponentially thin.
\end{corollary}

\begin{proof}
The first identities follow from the extreme binomial states $k=0,n$.
Equation \eqref{prob:mat:eq:pascal-ballistic-tail} is the binomial large-deviation
calculation obtained from Stirling's formula at
$k/n=(1+v)/2$.  The variance of
$L(K_n-n/2)$ is $nL^2/4$.  Substitute
$N_n\sim n^2/2$ to obtain \eqref{prob:mat:eq:pascal-two-material-scales}.
\end{proof}

\subsection{The infinite Pascal network}

The common hazard may vary with the level.  Let $\alpha_j\in[0,1)$ and set
\begin{equation}
 F_0=W_o,
 \qquad
 F_{j+1}=F_j(1-\alpha_j).
 \label{prob:mat:eq:pascal-variable-survival}
\end{equation}
Use the same binomial conditional cut law and give block $(j,k)$ mass
$\alpha_jF_j2^{-j}\binom jk$.

\begin{proposition}[Positive boundary load with divergent horizontal energy]
\label{prob:mat:prop:infinite-pascal-boundary}
The infinite Pascal network has boundary load
\begin{equation}
 F_\infty=W_o\prod_{j\ge0}(1-\alpha_j),
 \label{prob:mat:eq:pascal-boundary-load}
\end{equation}
which is positive if and only if
$\sum_j\alpha_j<\infty$.  Its vertical absorbed first moment is
\begin{equation}
 \sum_{j\ge1}(F_j-F_\infty),
 \label{prob:mat:eq:pascal-vertical-tail}
\end{equation}
and its gross split energy through level $n$ is
\begin{equation}
 \frac{L^2}{4}\sum_{j=1}^nF_j,
 \qquad
 \sum C_v=0.
 \label{prob:mat:eq:pascal-infinite-energy}
\end{equation}
Conditioned on survival to level $n$, the horizontal variance remains
$nL^2/4$.  Hence
\begin{equation}
 F_\infty>0
 \quad\Longrightarrow\quad
 \sum_vD_v=\infty
 \quad\text{and no finite }L^2\text{ boundary position exists}.
 \label{prob:mat:eq:pascal-positive-load-infinite-energy}
\end{equation}
The graph has one end, while its route boundary is the fair Bernoulli space
$\{\pm1\}^{\N}$.
\end{proposition}

\begin{proof}
The product criterion follows from
$-\log(1-\alpha_j)\asymp\alpha_j$ once the hazards are small, with finitely
many initial factors irrelevant.  The vertical identity is
\eqref{prob:dag:eq:dag-vertical-tail-sum}.  At level $j-1$, the surviving outgoing load
is $F_j$ and its conditional displacement variance is $L^2/4$, proving
\eqref{prob:mat:eq:pascal-infinite-energy}.  If $F_\infty>0$, the energy sum dominates
$nF_\infty L^2/4$.  The cut variance gives the same divergence directly.
Beyond any finite level the Pascal graph is connected through later common
children, so it has one graph end; the independent left--right choices label
its route boundary.
\end{proof}

Together with repeated diamonds, Pascal shows why route information and
quadratic merge variance must remain separate variables in any control
model of coalescence.

\subsection{R\'enyi entropy and collision probabilities}
\label{prob:ren:sec:renyi-coalescence}
Support size, collision probability and Shannon entropy weight route
probabilities differently. R\'enyi entropy puts them in one family and
measures how compression is distributed among the fibres.

Let $\Gamma$ be a finite route variable with law $(p_\gamma)_{\gamma\in\Omega}$,
and let $S=f(\Gamma)$ be the physical cut state obtained from a deterministic
quotient $f:\Omega\to\mathcal S$.  For $q\in(0,\infty)$, $q\ne1$, write
\begin{equation}
 H_q(X)=\frac{1}{1-q}\log\sum_x\mathbb P(X=x)^q.
 \label{prob:ren:eq:renyi-entropy-definition}
\end{equation}
We use the continuous extensions $H_1=H$, $H_0=\log|\supp X|$, and
$H_\infty=-\log\max_x\mathbb P(X=x)$.  Define the order-$q$ coalescence
compression by
\begin{equation}
 \mathfrak C_q(\Gamma\to S)
 :=\exp\bigl(H_q(\Gamma)-H_q(S)\bigr).
 \label{prob:ren:eq:renyi-coalescence-compression}
\end{equation}

\begin{theorem}[R\'enyi coalescence spectrum]
\label{prob:ren:thm:renyi-coalescence-spectrum}
Let
\[
 m_*:=\max_{z\in\supp S}|f^{-1}(z)\cap\supp\Gamma|.
\]
For every $q\in[0,\infty]$,
\begin{equation}
 1\le \mathfrak C_q(\Gamma\to S)\le m_*.
 \label{prob:ren:eq:renyi-fibre-bound}
\end{equation}
At order two,
\begin{equation}
 \mathfrak C_2(\Gamma\to S)
 =\frac{\mathbb P(S=S')}{\mathbb P(\Gamma=\Gamma')}
 =1+
 \frac{
  2\displaystyle\sum_z\sum_{\substack{\gamma<\gamma'\\f(\gamma)=f(\gamma')=z}}
  p_\gamma p_{\gamma'}
 }{
  \displaystyle\sum_\gamma p_\gamma^2
 },
 \label{prob:ren:eq:collision-compression-identity}
\end{equation}
where $(\Gamma',S')$ is an independent copy.  Thus
$\mathfrak C_2$ is the amplification of pair collision caused by coalescence.

If the route law is uniform on $M$ histories and the nonempty fibre sizes are
$N_z=|f^{-1}(z)|$, then
\begin{align}
 \mathfrak C_0&=\frac{M}{|\supp S|},
 \label{prob:ren:eq:uniform-fibre-order-zero}\\
 \mathfrak C_1&=\prod_z N_z^{N_z/M},
 \label{prob:ren:eq:uniform-fibre-order-one}\\
 \mathfrak C_q&=
 \left(\frac1M\sum_zN_z^q\right)^{1/(q-1)},
 \qquad 0<q<\infty,\ q\ne1,
 \label{prob:ren:eq:uniform-fibre-general-order}\\
 \mathfrak C_\infty&=\max_zN_z.
 \label{prob:ren:eq:uniform-fibre-order-infinity}
\end{align}
Consequently the uniform-route spectrum is the weighted power-mean
interpolation from average fibre size through route-weighted geometric and
arithmetic means to maximal fibre size.
\end{theorem}

\begin{proof}
Put $A=\sum_\gamma p_\gamma^q$ and
$B=\sum_z(\sum_{f(\gamma)=z}p_\gamma)^q$. Convexity or concavity of
$t^q$, applied in each fibre of size at most $m_*$, gives
\[
 \min\{1,m_*^{q-1}\}A\le B\le\max\{1,m_*^{q-1}\}A.
\]
Since $\mathfrak C_q=(B/A)^{1/(q-1)}$, this proves the bound for
$q\ne0,1,\infty$. At $q=1$, use
$H(\Gamma\mid S)\le\sum_z\mathbb P(S=z)\log N_z\le\log m_*$;
the endpoints follow from support and maximal-atom counts.
Expanding the squared state masses proves the collision identity.
For uniform routes, substitution of $\mathbb P(S=z)=N_z/M$ gives all
four fibre formulas.
\end{proof}

\begin{remark}[What the orders measure]
The orders $0,1,2,\infty$ respectively measure support reduction, Shannon
compression, collision amplification and the ratio of maximal atom masses.
For uniform histories, the last is the largest fibre size.
\end{remark}

Repeated $\Delta$-diamonds have one terminal state and $\Delta^n$ uniform
routes after $n$ stages.  They therefore satisfy
\begin{equation}
 \mathfrak C_q=\Delta^n
 \qquad\text{for every }q\in[0,\infty],
 \label{prob:ren:eq:diamond-full-renyi-saturation}
\end{equation}
so the bounded-indegree merge-capacity bound is simultaneously sharp at every
order.

The Pascal quotient has a nontrivial spectrum because its route fibres are
the binomial coefficients.

\begin{proposition}[Pascal R\'enyi spectrum]
\label{prob:ren:prop:pascal-renyi-spectrum}
At depth $n$, the binary Pascal network has $2^n$ equiprobable route histories
and fibre sizes $\binom nk$, $0\le k\le n$.  Hence, for
$0<q<\infty$, $q\ne1$,
\begin{equation}
 \mathfrak C_q^{\rm Pas}(n)
 =\left(
  2^{-n}\sum_{k=0}^n\binom nk^q
 \right)^{1/(q-1)}.
 \label{prob:ren:eq:pascal-renyi-exact}
\end{equation}
At order two, Vandermonde's identity gives the closed form
\begin{equation}
 \mathfrak C_2^{\rm Pas}(n)
 =\frac{\binom{2n}{n}}{2^n}.
 \label{prob:ren:eq:pascal-collision-compression}
\end{equation}
For every fixed $q\in(0,\infty)$,
\begin{equation}
 \mathfrak C_q^{\rm Pas}(n)
 \sim
 \frac{2^n}{
  \sqrt{\pi n/2}\,
  q^{1/(2(q-1))}
 },
 \label{prob:ren:eq:pascal-renyi-asymptotic}
\end{equation}
where the factor at $q=1$ is interpreted as $e^{1/2}$.  At $q=\infty$,
\begin{equation}
 \mathfrak C_\infty^{\rm Pas}(n)
 =\binom{n}{\lfloor n/2\rfloor}
 \sim 2^n\sqrt{\frac{2}{\pi n}},
 \label{prob:ren:eq:pascal-max-fibre-asymptotic}
\end{equation}
and \eqref{prob:ren:eq:pascal-renyi-asymptotic} extends continuously to this endpoint.
\end{proposition}

\begin{proof}
Equation~\eqref{prob:ren:eq:pascal-renyi-exact} is
\eqref{prob:ren:eq:uniform-fibre-general-order} with $M=2^n$ and
$N_k=\binom nk$.  At $q=2$,
\[
 \sum_{k=0}^n\binom nk^2=\binom{2n}{n}.
\]
For fixed $q>0$, Stirling's formula uniformly on the central window gives
\[
 2^{-n}\binom nk
 =\sqrt{\frac{2}{\pi n}}
 \exp\left(-\frac{2(k-n/2)^2}{n}\right)
 \bigl(1+o(1)\bigr).
\]
Choose $0<\delta<1/6$. Outside the central window of width
$n^{1/2+\delta}$ the contribution is exponentially smaller.  Replacing the central sum by its Gaussian integral yields
\[
 \sum_{k=0}^n
 \left(2^{-n}\binom nk\right)^q
 \sim
 q^{-1/2}\left(\frac{\pi n}{2}\right)^{(1-q)/2}.
\]
Substitution into \eqref{prob:ren:eq:pascal-renyi-exact} proves
\eqref{prob:ren:eq:pascal-renyi-asymptotic}; at $q=1$, apply the same Stirling expansion directly to
$-\sum_kp_k\log p_k$. On a central window it gives
$\tfrac12\log(\pi n/2)+2\E(K-n/2)^2/n+o(1)$,
and the exponential binomial tails contribute $o(1)$. Since
$\E(K-n/2)^2=n/4$, the entropy is
$\tfrac12\log(\pi e n/2)+o(1)$.  The maximal-fibre statement is the central
binomial asymptotic.
\end{proof}

In particular,
\begin{equation}
 \mathfrak C_1^{\rm Pas}(n)
 \sim\frac{2^n}{\sqrt{\pi e n/2}},
 \qquad
 \mathfrak C_2^{\rm Pas}(n)
 \sim\frac{2^n}{\sqrt{\pi n}},
 \qquad
 \mathfrak C_\infty^{\rm Pas}(n)
 \sim2^n\sqrt{\frac{2}{\pi n}}.
 \label{prob:ren:eq:pascal-spectrum-three-scales}
\end{equation}
The exponential saving is the same at every positive order; its prefactor
records typical, pairwise or extremal multiplicity.

\section{Equal masses, spatial reach and retained load}\label{prob:equal-mass}
In a finite one-root stack of unit masses, $W_o=N$: the root load counts
every block. A large load above a small visible prefix therefore commits us
to additional material. We first construct diamonds whose translation and
route multiplicity are explicit, then calculate the completion cost of a
Pascal prefix.

Every block in this section has mass one and footprint length $L=2a>0$.
Endpoint contacts are permitted. A binary diamond consists of a central block,
two intermediate blocks and a second central block. The two intermediate
blocks carry the same incoming load $B>1$.

\subsection{The sharp local displacement of one diamond}

\begin{lemma}[Sharp binary-diamond displacement]
\label{prob:travel:lem:binary-diamond-displacement}
Let the lower and upper central resultants be $x$ and $x+d$, respectively,
with $d\ge0$, and suppose each central block is centred at its resultant.
Suppose two congruent intermediate intervals of half-length
$a$ have disjoint interiors, both meet the lower and upper central intervals,
and each receives load $B>1$, absorbs one unit at its centre, and transmits
load $B-1$ to the upper central block.  Then
\begin{equation}
 \boxed{d\le \frac aB.}
 \label{prob:travel:eq:binary-diamond-local-bound}
\end{equation}
The bound is attained by the endpoint-contact geometry described below.
\end{lemma}

\begin{proof}
Let $c_-\le c_+$ be the branch centres, and let $y_\pm$ and $z_\pm$ be their
lower and upper contact points.  The lower central moment equation and the
upper merge equation give
\begin{equation}
 y_-+y_+=2x,
 \qquad
 z_-+z_+=2(x+d).
 \label{prob:travel:eq:diamond-contact-barycentres}
\end{equation}
Each branch satisfies
\begin{equation}
 B y_\pm=c_\pm+(B-1)z_\pm.
 \label{prob:travel:eq:diamond-branch-moment}
\end{equation}
After summing \eqref{prob:travel:eq:diamond-branch-moment} and using
\eqref{prob:travel:eq:diamond-contact-barycentres},
\begin{equation}
 \frac{c_-+c_+}{2}=x-(B-1)d.
 \label{prob:travel:eq:diamond-centre-average}
\end{equation}

Both branch intervals meet the upper central interval centred at $x+d$, so
$c_-\ge x+d-2a$.  Their interiors are disjoint, hence
$c_+\ge c_-+2a$.  Consequently,
\begin{equation}
 \frac{c_-+c_+}{2}\ge x+d-a.
 \label{prob:travel:eq:diamond-geometric-average}
\end{equation}
Combining \eqref{prob:travel:eq:diamond-centre-average} and
\eqref{prob:travel:eq:diamond-geometric-average} yields $Bd\le a$.  Reflection gives the
corresponding leftward bound.
\end{proof}

Equality has a simple form.  Put
\begin{equation}
 d=\frac aB,
 \qquad
 c_-=x+d-2a,
 \qquad
 c_+=x+d.
 \label{prob:travel:eq:diamond-equality-centres}
\end{equation}
Use the lower contacts
\begin{equation}
 y_-=x-a,
 \qquad
 y_+=x+a,
 \label{prob:travel:eq:diamond-equality-lower-contacts}
\end{equation}
and the upper contacts
\begin{equation}
 z_-=x+d-a,
 \qquad
 z_+=x+d+a.
 \label{prob:travel:eq:diamond-equality-upper-contacts}
\end{equation}
The two branch intervals meet at one endpoint.  The right branch is aligned
with the upper central block, while the left branch occupies the adjacent
interval.  Direct substitution into \eqref{prob:travel:eq:diamond-branch-moment} gives
\begin{equation}
 B(x-a)=(x+d-2a)+(B-1)(x+d-a),
 \label{prob:travel:eq:diamond-left-equality}
\end{equation}
and
\begin{equation}
 B(x+a)=(x+d)+(B-1)(x+d+a).
 \label{prob:travel:eq:diamond-right-equality}
\end{equation}
Both identities reduce to $Bd=a$.

A \emph{centred rooted crown} is a finite balanced stack whose single base
block receives its total load at its centre. Its internal geometry and force
assignment are fixed. Replacing the base's incoming contact distribution by
another with the same total and resultant preserves its equilibrium.

\subsection{The load-B diamond compressor}

Fix an integer $n\ge1$ and a terminal load $B\ge1$.  Let $C_j$ denote the
central block before stage $j$, where $0\le j\le n$, and set
\begin{equation}
 W_j:=B+3(n-j),
 \qquad
 A_j:=\frac{W_j-1}{2}
 \quad(0\le j<n).
 \label{prob:crown:eq:compression-crown-loads}
\end{equation}
Thus $W_j$ is the load entering $C_j$, each of the two branch blocks has load
$A_j$, each branch sends load $A_j-1$ to $C_{j+1}$, and
\begin{equation}
 W_j=1+2A_j,
 \qquad
 W_{j+1}=2(A_j-1)=W_j-3.
 \label{prob:crown:eq:compression-crown-load-recursion}
\end{equation}

Let $X_j$ be the centre of $C_j$.  Define
\begin{equation}
 X_{j+1}-X_j
 =\frac{L}{W_j-1}
 =\frac{L}{B+3(n-j)-1}.
 \label{prob:crown:eq:compression-crown-stage-shift}
\end{equation}
At stage $j$, place the left and right branch centres at
\[
 X_{j+1}-L
 \quad\text{and}\quad
 X_{j+1},
\]
use the lower contacts $X_j-L/2$ and $X_j+L/2$, and use the upper contacts
$X_{j+1}-L/2$ and $X_{j+1}+L/2$.

\begin{theorem}[Load-$B$ diamond compressor]
\label{prob:crown:thm:load-B-diamond-compressor}
The preceding geometry is a balanced open stack of congruent unit-mass
blocks.  It contains $3n$ blocks below the final central block $C_n$, has
$2n+1$ occupied levels including $C_n$, and presents load $B$ to $C_n$ at its
centre.  Its total translation is
\begin{equation}
 \boxed{
 \Delta_{n,B}(L)
 =L\sum_{m=1}^{n}\frac1{B+3m-1}.
 }
 \label{prob:crown:eq:compression-crown-shift}
\end{equation}
Every local contact lies in the appropriate overlap interval, and the two
branch blocks at each odd level have disjoint interiors.
\end{theorem}

\begin{proof}
Apply \cref{prob:travel:lem:binary-diamond-displacement} at each stage with
branch load $A_j$ and displacement $L/(2A_j)$. The central block absorbs
one unit, so $W_j=1+2A_j$; the two branches then deliver
$2(A_j-1)=W_{j+1}$ symmetrically to $C_{j+1}$. The attaining geometry in
\eqref{prob:travel:eq:diamond-equality-centres}--\eqref{prob:travel:eq:diamond-equality-upper-contacts}
is precisely the geometry above. Since the shift is at most $L/3$, all
contacts lie in both footprints. Each stage adds three blocks and two
levels. Summing its displacement gives
\eqref{prob:crown:eq:compression-crown-shift}.
\end{proof}

The unit-terminal-load travelling diamond is the case $B=1$.  Then
\[
 \Delta_{n,1}(L)=\frac L3\mathsf H_n,
\]
so a complete $n$-stage travelling diamond contains $3n+1$ blocks,
has $2n+1$ occupied rows and reaches displacement $(L/3)\mathsf H_n$.

\subsection{Uniform surviving histories and R\'enyi amplification}

A route that survives one compressor stage chooses one of the two branches.
A specified branch reaches the next central block with probability
\begin{equation}
 \frac{A_j}{W_j}\frac{A_j-1}{A_j}
 =\frac{W_{j+1}}{2W_j}.
 \label{prob:crown:eq:compression-crown-one-stage-route}
\end{equation}
The product telescopes.

\begin{proposition}[Product route law]
\label{prob:crown:prop:compression-crown-product-law}
The probability that a unit of root load reaches $C_n$ is
\begin{equation}
 \frac{B}{B+3n}.
 \label{prob:crown:eq:compression-crown-survival}
\end{equation}
Conditioned on reaching $C_n$, the $2^n$ branch histories are equiprobable.
More precisely, each surviving history has unconditional probability
\begin{equation}
 \frac{B}{2^n(B+3n)}.
 \label{prob:crown:eq:compression-crown-route-probability}
\end{equation}
If a centred rooted crown is attached at $C_n$, then at every crown cut the
conditional full route law factors as
\begin{equation}
 U_{2^n}\otimes\Gamma_{\rm crown},
 \label{prob:crown:eq:compression-crown-route-factorisation}
\end{equation}
while the physical state is the crown state $S_{\rm crown}$.
\end{proposition}

\begin{proof}
The product of \eqref{prob:crown:eq:compression-crown-one-stage-route}
telescopes to $B/[2^n(B+3n)]$ for each history. Summing gives the survival
probability. After the merge at $C_n$, transitions depend only on the crown
state, so the uniform prehistory remains independent of every later crown
route, including after conditioning on a crown cut.
\end{proof}

\begin{corollary}[All-order compression amplification]
\label{prob:crown:cor:compression-crown-renyi-amplification}
Let $\mathfrak C_q^{\rm crown}$ be the order-$q$ route-to-state compression at
a crown cut, for any $q\in[0,\infty]$.  After grafting an $n$-stage compressor,
\begin{equation}
 \boxed{
 \mathfrak C_q^{\rm graft}
 =2^n\mathfrak C_q^{\rm crown}.
 }
 \label{prob:crown:eq:compression-crown-renyi-amplification}
\end{equation}
In particular, every nonempty crown cut acquires compression at least $2^n$.
Every route fibre cardinality at that cut is multiplied by $2^n$.
\end{corollary}

\begin{proof}
The independent uniform factor adds $n\log2$ to every R\'enyi entropy of
the route and leaves the state unchanged. It also multiplies each fibre
cardinality by $2^n$.
\end{proof}

\subsection{Grafting semigroup and a discrete first integral}

Let $D_n(C)$ denote the result of grafting an $n$-stage
compressor below a centred rooted crown $C$.

\begin{proposition}[Compressor semigroup]
\label{prob:crown:prop:compression-crown-semigroup}
If $C$ has $B$ blocks, then, up to the natural relabelling and a
horizontal translation,
\begin{equation}
 \boxed{
 D_n(D_m(C))
 =D_{n+m}(C).
 }
 \label{prob:crown:eq:compression-crown-semigroup}
\end{equation}
The translations satisfy the cocycle identity
\begin{equation}
 \Delta_{n,B+3m}(L)+\Delta_{m,B}(L)
 =\Delta_{n+m,B}(L).
 \label{prob:crown:eq:compression-crown-shift-cocycle}
\end{equation}
Writing $\psi_0$ for the digamma function,
\begin{equation}
 \Delta_{n,B}(L)
 =\frac L3\left[
 \psi_0\left(n+\frac{B+2}{3}\right)
 -\psi_0\left(\frac{B+2}{3}\right)
 \right].
 \label{prob:crown:eq:compression-crown-digamma}
\end{equation}
Equivalently, under the one-stage grafting map
\[
 (B,X)\longmapsto
 \left(B+3,\,X+\frac{L}{B+2}\right),
\]
the quantity
\begin{equation}
 X-\frac L3\psi_0\left(\frac{B+2}{3}\right)
 \label{prob:crown:eq:compression-crown-first-integral}
\end{equation}
is invariant.  Here the new lower central block is held at the former
reference position, so the pre-existing crown is translated to the right by
$L/(B+2)$.
\end{proposition}

\begin{proof}
The inner $m$ stages use the denominators $B+3r-1$, $1\le r\le m$, while the
outer $n$ stages use the next $n$ denominators.  Their union is precisely the
$(n+m)$-stage sum, proving \eqref{prob:crown:eq:compression-crown-shift-cocycle}.  The
load sequence and local geometry therefore agree stage by stage.  Formula
\eqref{prob:crown:eq:compression-crown-digamma} follows from
$\psi_0(x+1)-\psi_0(x)=1/x$, which also proves the invariant.
\end{proof}

\subsection{The general compression-crown theorem}

\begin{theorem}[Compression-crown grafting]
\label{prob:crown:thm:compression-crown-grafting}
Let $C$ be a centred rooted crown consisting of $B$ congruent
unit-mass blocks, of height $H_{C}$.  Grafting an $n$-stage compressor
below its base gives a finite connected one-root balanced stack
$D_n(C)$ with
\begin{equation}
 \boxed{
 N=B+3n,
 \qquad
 H=H_{C}+2n.
 }
 \label{prob:crown:eq:compression-crown-counts}
\end{equation}
Every crown centre and contact is translated by $\Delta_{n,B}(L)$.  The
conditional law on every crown cut is unchanged as a physical state law, the
probability of entering the crown is $B/(B+3n)$, and every order of its
route-to-state compression is multiplied by $2^n$.
\end{theorem}

\begin{proof}
Identify $C_n$ with the crown base. The compressor adds $3n$ blocks and
$2n$ levels, and presents the unchanged crown load $B$ at its centre.
Translate the crown by $\Delta_{n,B}(L)$ and apply
\cref{prob:crown:prop:compression-crown-product-law,prob:crown:cor:compression-crown-renyi-amplification}.
\end{proof}

The crown retains its spatial law while each compressor stage adds one bit
of route entropy. Section~\ref{prob:capacity} reduces the information cost
when translation is unnecessary.

\subsection{The arithmetic cost of preserving every route}
In a finite unit-mass tree, every entering load counts descendant blocks.
Prescribed route probabilities must therefore have a common integer
denominator. Coalescing forces can vary continuously with fixed masses.

Consider a finite, closed, one-root simple support tree with unit masses
and no external boundary load. On a live antichain strictly above the root,
prescribe survival $0<s<1$ and labelled conditional probabilities
$p_1,\ldots,p_K>0$. Set $q_i=sp_i$. Intermediate states, timings, contacts
and planar geometry are unspecified.

\begin{theorem}[Denominator cost]\label{prob:denominator}
A finite abstract realization exists if and only if all $q_i$ are rational.
When it exists, its least block count is
\[
 D=\min\{N\in\N:N\ge1,\ Nq_i\in\mathbb Z\text{ for every }i\}.
\]
Every realization of the prescribed probabilities has block count divisible by $D$.
\end{theorem}

\begin{proof}
In a tree of $N$ blocks, the probability of reaching cut node $i$ is $W_i/N$,
where $W_i$ counts its descendants, including itself. Thus each $Nq_i$ is
an integer, proving necessity and divisibility by $D$.

For attainment set $u_i=Dq_i\ge1$ and $r=D(1-s)\ge1$. A unary prefix of
$r$ blocks branches into unary arms of lengths $u_i$. Cut at the first
block of each arm. The total count is $D$, the cut loads are $u_i$, and
setting all abstract centres and contacts to zero balances moments. This
realizes the stated cut data; no planar embedding is asserted.
\end{proof}

\paragraph{A six-block physical witness.}
For this example set $L=1$; a common spatial dilation gives any $L>0$.
For $p\in[1/2,1)$, take a root at zero of load six, two rows centred at
$\pm1/2$ with respective per-block loads $5/2$ and $3/2$, and one crown
block at zero of load one. The root sends $5/2$ at each of $\pm1/2$.
From first-row side $\sigma\in\{-1,1\}$, send $3p/2$ to the same-side
successor at $\sigma/(2p)$ and $3(1-p)/2$ across at zero. Each second-row
block sends $1/2$ into the crown at $\sigma/2$.

All contacts lie in the overlaps. The first-row moment is
\[
 \frac\sigma2+\frac{3p}2\frac\sigma{2p}
 =\frac{5\sigma}4;
\]
the second-row moment is $\sigma/2+\sigma/4=3\sigma/4$.
These are the required incoming moments; reflection balances the root and
crown. Masses, centres, loads and resultants stay fixed as $p$ varies.

Survival is $1/6$, and the four conditional histories have probabilities
\[
 (p/2,p/2,(1-p)/2,(1-p)/2).
\]
Their unconditional probabilities are $p/12,p/12,(1-p)/12,(1-p)/12$.
For irrational $p$, these probabilities cannot be realized by a finite unit-mass tree.
For reduced rational $p=a/b$, the common denominator is $12b$,
since $\gcd(a,b-a)=1$. Hence
\[
 N_{\rm tree}=12b,\qquad N_{\rm tree}/N_{\rm DAG}=2b.
\]
The abstract attaining tree has arms of lengths $a,a,b-a,b-a$ and $10b$
lower blocks. Binary branching also suffices here, using three connector
nodes and a unary prefix of length $10b-3$.

Rationals tending to $1/2$ can have unbounded denominator while every
R\'enyi entropy tends to $\log4$. Thus entropy and support size alone
cannot bound the unit-mass realization cost. Rounding $p$ to denominator
$b$ instead gives total-variation error at most $1/(2b)$ using $12b$
abstract blocks. Arbitrary masses or external loads remove the integrality
constraint. The lower bound concerns the four histories, all of which
reach the same spatial state.

\subsection{A universal route-fibre/load inequality}

Let $o$ be a root block carrying load $W_o$.  Consider a live cut reached
through directed routes of $n$ edges.  Suppose every edge carries at
most a fraction $\theta\in(0,1]$ of the load entering its parent.  For a live
state $z$, let $F_z$ be the number of positive-load route prefixes ending at
$z$.

\begin{theorem}[Route-fibre/load tradeoff]
\label{prob:pas:thm:route-fibre-load-tradeoff}
If every live cut state is a unit-mass block, then
\begin{equation}
 \boxed{
 W_o F_z\ge \theta^{-n}
 }
 \label{prob:pas:eq:route-fibre-load-tradeoff}
\end{equation}
for every live state $z$.  In particular, under binary half-splitting,
\begin{equation}
 \boxed{W_oF_z\ge 2^n.}
 \label{prob:pas:eq:binary-route-fibre-load-tradeoff}
\end{equation}
If the prefix belongs to a finite one-root stack containing $N$ unit-mass
blocks and no boundary load at infinity, then $W_o=N$.
\end{theorem}

\begin{proof}
Each route contributes at most $W_o\theta^n$ to $z$, whence
$1\le W_z\le F_zW_o\theta^n$. In a finite closed one-root stack,
$W_o$ equals the total mass.
\end{proof}

The entropy form does not require a common route length.  Let $F$ be the total
entering load on a live-state cut, let $\Gamma$ be the route-prefix law conditioned on
reaching the cut, and let $S$ be the physical cut state.  Write $H_q$ for
R\'enyi entropy and
\begin{equation}
 \mathfrak C_q(\Gamma\to S)
 :=\exp\bigl(H_q(\Gamma)-H_q(S)\bigr).
 \label{prob:pas:eq:equal-mass-cut-renyi-compression}
\end{equation}

\begin{proposition}[Equal-mass cut compression]
\label{prob:pas:prop:equal-mass-cut-compression}
For every $q\in[0,\infty]$,
\begin{equation}
 \boxed{
 \mathfrak C_q(\Gamma\to S)
 \ge \max\left\{1,\frac{\exp H_q(\Gamma)}{F}\right\}.
 }
 \label{prob:pas:eq:equal-mass-cut-compression-lower}
\end{equation}
If the cut lies in a finite stack of $N$ unit-mass blocks, then the right side
may be weakened to $\exp H_q(\Gamma)/N$.
\end{proposition}

\begin{proof}
Each occupied cut state carries load at least one, so
$H_q(S)\le H_0(S)\le\log F$. Also $H_q(S)\le H_q(\Gamma)$ because $S$
is a deterministic quotient. These inequalities give both lower bounds;
in a finite stack $F\le N$.
\end{proof}

\subsection{The equal-mass Pascal prefix}
Each extreme Pascal route loses half its surviving load at every split.
Tracing it backwards determines the root load needed to support unit masses.

Fix a depth $n\ge1$.  At level $j$ and index $0\le k\le j$, place a block at
\begin{equation}
 x_{j,k}:=L\left(k-\frac j2\right).
 \label{prob:pas:eq:equal-mass-pascal-centres}
\end{equation}
Adjacent blocks in one row meet only at endpoints.  Give the root load $R$.
Every internal block absorbs its unit mass and splits its remaining load
equally between its two children.  The contact with a child occurs at the
child centre, which is an endpoint of the parent interval.  The entering
loads therefore obey
\begin{equation}
 W_{0,0}=R,
 \label{prob:pas:eq:equal-mass-pascal-root}
\end{equation}
\begin{equation}
 W_{j+1,k}
 =\frac12\mathbf 1_{k>0}(W_{j,k-1}-1)
  +\frac12\mathbf 1_{k\le j}(W_{j,k}-1).
 \label{prob:pas:eq:equal-mass-pascal-recurrence}
\end{equation}
The terminal state cut is taken through the incoming resultants of the final
row.  To view the displayed object as a balanced open network, each final
block transmits its residual load $W_{n,k}-1$ vertically to the upper
boundary.  A finite completion replaces those boundary forces by block weights.

\begin{lemma}[Boundary load and unimodality]
\label{prob:pas:lem:equal-mass-pascal-boundary}
For $R\ge2^{n+1}-1$, every row through depth $n$ generated by
\eqref{prob:pas:eq:equal-mass-pascal-recurrence} is symmetric
and nondecreasing from either boundary toward the centre.  Its boundary load
is
\begin{equation}
 \boxed{
 W_{j,0}=W_{j,j}=\frac{R+1}{2^j}-1.
 }
 \label{prob:pas:eq:equal-mass-pascal-boundary-load}
\end{equation}
Consequently, the least root load for which every block through level $n$ has
load at least one is
\begin{equation}
 \boxed{R_n=2^{n+1}-1.}
 \label{prob:pas:eq:equal-mass-pascal-minimal-root}
\end{equation}
For this choice, every internal block has load at least three, while the two
extreme blocks in level $n$ have load one.
\end{lemma}

\begin{proof}
The boundary recurrence is
$W_{j+1,0}=(W_{j,0}-1)/2$, which gives
\eqref{prob:pas:eq:equal-mass-pascal-boundary-load}.  Symmetry is preserved by
\eqref{prob:pas:eq:equal-mass-pascal-recurrence}.  If a row is nondecreasing toward its
centre, then
\[
 W_{j+1,1}-W_{j+1,0}=\frac{W_{j,1}-1}{2}\ge0,
\]
and, away from the boundary,
\[
 W_{j+1,k+1}-W_{j+1,k}
 =\frac{W_{j,k+1}-W_{j,k-1}}2\ge0.
\]
Induction proves unimodality, so the boundary is the minimum.  Requiring
$W_{n,0}\ge1$ gives $R\ge2^{n+1}-1$, and equality gives the stated internal
loads.
\end{proof}

Let
\begin{equation}
 F_j:=\sum_{k=0}^jW_{j,k}
 \label{prob:pas:eq:equal-mass-pascal-row-load}
\end{equation}
be the total entering load on row $j$.

\begin{theorem}[Equal-mass Pascal cone]
\label{prob:pas:thm:equal-mass-pascal-cone}
Take $R=R_n=2^{n+1}-1$.  The preceding data form a balanced planar
unit-mass prefix with the following properties.
\begin{enumerate}[label=(\roman*)]
\item It contains
\begin{equation}
 \boxed{
 P_n=\frac{(n+1)(n+2)}2
 }
 \label{prob:pas:eq:equal-mass-pascal-visible-count}
\end{equation}
blocks in $n+1$ occupied levels.
\item Every parent--child contact lies in both footprints, blocks in one row
have disjoint interiors, and every local load and first-moment equation holds.
\item The row loads satisfy
\begin{equation}
 \boxed{
 F_j=R_n-\frac{j(j+1)}2.
 }
 \label{prob:pas:eq:equal-mass-pascal-row-total}
\end{equation}
\item Let $\mu_j$ be the normalized load law on row $j$, and let $\beta_j$ be
the law of $L(K_j-j/2)$ for $K_j\sim\operatorname{Bin}(j,1/2)$.  Then
\begin{equation}
 \boxed{
 \lVert\mu_j-\beta_j\rVert_{\rm TV}
 \le
 \frac{j(j+1)}{2F_j}.
 }
 \label{prob:pas:eq:equal-mass-pascal-tv}
\end{equation}
In particular, the final cut law differs from the binomial law by
$O(n^2 2^{-n})$ in total variation.
\item Every binary route prefix of length $j$ has positive load.  The
canonical route-faithful unfolding through level $n$ contains 
\begin{equation}
 \boxed{2^{n+1}-1}
 \label{prob:pas:eq:equal-mass-pascal-unfolding-count}
\end{equation}
block copies, whereas the physical prefix contains $P_n$ blocks.
\item The gross split energy through level $n$ is
\begin{equation}
 \boxed{
 \mathcal E_n
 =\frac{L^2}{4}
 \left(
 nR_n-\frac{n(n+1)(n+2)}6
 \right),
 }
 \label{prob:pas:eq:equal-mass-pascal-split-energy}
\end{equation}
and the quadratic merge credit is zero.
\end{enumerate}
\end{theorem}

\begin{proof}
The row counts sum to $P_n$. Child centres are the endpoints
$x_{j,k}\pm L/2$ of their parent, so equal outgoing loads balance moments.
All incoming contacts at a child coincide at its centre, giving zero merge
credit. Same-row centres differ by $L$.

Row $j$ absorbs $j+1$ units; hence $F_{j+1}=F_j-(j+1)$. If absorption is
suppressed, its loads become
\begin{equation}
 U_{j,k}=R_n2^{-j}\binom jk.
 \label{prob:pas:eq:equal-mass-pascal-free-load}
\end{equation}
The recurrence gives $0\le W_{j,k}\le U_{j,k}$ with total deficit
$R_n-F_j=j(j+1)/2$. Normalizing and using the triangle inequality proves
the total-variation estimate.

Every internal load exceeds one by
\cref{prob:pas:lem:equal-mass-pascal-boundary}; all $2^j$ binary prefixes
therefore survive to level $j$. Their counts sum to $2^{n+1}-1$.
Finally, a load-$W$ block contributes $(W-1)L^2/4$ to split energy, so
$\mathcal E_n=(L^2/4)\sum_{j=1}^nF_j$, giving the stated formula.
\end{proof}

\subsection{Variance and the two horizontal scales}

The final cut is symmetric about the origin.  Let $\sigma_n^2$ be its
conditional horizontal variance.

\begin{proposition}[Cut variance]
\label{prob:pas:prop:equal-mass-pascal-variance}
For a root load $R$ and final total load
$F_n=R-n(n+1)/2$,
\begin{equation}
 \boxed{
 \sigma_n^2
 =L^2\left[
 \frac{nR}{4F_n}
 -\frac{n(n+1)^2(n+2)}{48F_n}
 \right].
 }
 \label{prob:pas:eq:equal-mass-pascal-variance}
\end{equation}
For $R=R_n$,
\begin{equation}
 \sigma_n^2=\frac{L^2n}{4}+o(1).
 \label{prob:pas:eq:equal-mass-pascal-variance-asymptotic}
\end{equation}
\end{proposition}

\begin{proof}
Let $M_j=\sum_kW_{j,k}x_{j,k}^2$.  One fair split from position $x$ contributes
$(W-1)(x^2+L^2/4)$ to the next row.  Since
\[
 \sum_{k=0}^j x_{j,k}^2
 =L^2\frac{j(j+1)(j+2)}{12},
\]
we have
\[
 M_{j+1}=M_j
 -L^2\frac{j(j+1)(j+2)}{12}
 +\frac{L^2}{4}F_{j+1}.
\]
Summing and dividing by $F_n$ gives
\eqref{prob:pas:eq:equal-mass-pascal-variance}.
\end{proof}

The extreme centres are $\pm nL/2$ and each carries load one.  By
\eqref{prob:pas:eq:equal-mass-pascal-tv}, every fixed positive-load quantile has the
same leading scale as a centred binomial law.  Therefore, with
$P_n\sim n^2/2$,
\begin{equation}
 \boxed{
 R_{\rm tip}=\Theta(LP_n^{1/2}),
 \qquad
 R_{\rho}=\Theta_\rho(LP_n^{1/4})
 }
 \label{prob:pas:eq:equal-mass-pascal-visible-scales}
\end{equation}
for every fixed conditional load fraction $\rho\in(0,1/2)$.  The prefix
therefore reproduces the ballistic-tip/diffusive-bulk separation of the
variable-mass Pascal stack using only unit-mass blocks.

The visible count $P_n$ omits the load above the cut.

\begin{corollary}[Continuation load debt]
\label{prob:pas:cor:equal-mass-pascal-load-debt}
Any finite one-root unit-mass completion of the minimal Pascal prefix contains

\begin{equation}
 \boxed{N_{\rm tot}=R_n=2^{n+1}-1}
 \label{prob:pas:eq:equal-mass-pascal-total-completion}
\end{equation}
blocks in total.  Hence the number of blocks that must lie above the observed
prefix is
\begin{equation}
 \boxed{
 R_n-P_n
 =2^{n+1}-1-\frac{(n+1)(n+2)}2.
 }
 \label{prob:pas:eq:equal-mass-pascal-continuation-debt}
\end{equation}
Measured against total completed material rather than visible prefix material,
\begin{equation}
 R_{\rm tip}
 =\frac{L}{2\log2}\log N_{\rm tot}+O(L),
 \label{prob:pas:eq:equal-mass-pascal-total-tip}
\end{equation}
while every fixed positive-load quantile is of order
\begin{equation}
 \boxed{L\sqrt{\log N_{\rm tot}}.}
 \label{prob:pas:eq:equal-mass-pascal-total-bulk}
\end{equation}
\end{corollary}

\begin{proof}
In a finite one-root unit-mass stack the root load equals the total number of
blocks.  Substitute \eqref{prob:pas:eq:equal-mass-pascal-minimal-root} and then
$n=\log_2(N_{\rm tot}+1)-1$ into the two spatial scales.
\end{proof}

\subsection{Route compression on the Pascal cut}

Let $\Gamma_n$ be the route-prefix law conditioned on reaching level $n$, and
let $S_n$ be the physical endpoint state.  Every route step carries at most
one half of its parent load.  Hence every unnormalized route load is at most
$R_n2^{-n}$.

\begin{theorem}[Pascal-cut R\'enyi compression]
\label{prob:pas:thm:equal-mass-pascal-renyi}
For every $q\in[0,\infty]$,
\begin{equation}
 \boxed{
 \frac{F_n}{R_n}\frac{2^n}{n+1}
 \le
 \mathfrak C_q(\Gamma_n\to S_n)
 \le
 \binom{n}{\lfloor n/2\rfloor}.
 }
 \label{prob:pas:eq:equal-mass-pascal-renyi-bounds}
\end{equation}
At order zero,
\begin{equation}
 \boxed{
 \mathfrak C_0(\Gamma_n\to S_n)=\frac{2^n}{n+1}.
 }
 \label{prob:pas:eq:equal-mass-pascal-order-zero}
\end{equation}
At Shannon order,
\begin{equation}
 \boxed{
 \mathfrak C_1(\Gamma_n\to S_n)
 \ge
 \frac{F_n}{R_n}
 \frac{2^n}
 {\sqrt{2\pi e\left(\sigma_n^2/L^2+1/12\right)}}.
 }
 \label{prob:pas:eq:equal-mass-pascal-shannon-lower}
\end{equation}
Consequently,
\begin{equation}
 \mathfrak C_1(\Gamma_n\to S_n)
 =\Omega\left(\frac{2^n}{\sqrt n}\right).
 \label{prob:pas:eq:equal-mass-pascal-shannon-asymptotic}
\end{equation}
\end{theorem}

\begin{proof}
The largest conditional route probability is at most $R_n/(2^nF_n)$.  Hence
\[
 H_\infty(\Gamma_n)
 \ge n\log2+\log(F_n/R_n).
\]
R\'enyi entropy decreases with its order, while
$H_q(S_n)\le\log(n+1)$.  This proves the lower bound in
\eqref{prob:pas:eq:equal-mass-pascal-renyi-bounds}.  The largest route fibre is the
central binomial coefficient, so the general fibre bound from
\cref{prob:ren:sec:renyi-coalescence} gives the upper bound.  The support counts give
\eqref{prob:pas:eq:equal-mass-pascal-order-zero}.

For the Shannon refinement, write the endpoint index as $K$.  If $U$ is
independent and uniform on $[-1/2,1/2]$, then
$h(K+U)=H(K)$ and
$\operatorname{Var}(K+U)=\operatorname{Var}(K)+1/12$.  The Gaussian
maximizes differential entropy at fixed variance, so
\[
 H(S_n)
 \le\frac12\log\left(2\pi e
 (\sigma_n^2/L^2+1/12)\right).
\]
Combine this with the route min-entropy bound.
\end{proof}

The route-faithful unfolding-to-prefix ratio is
\begin{equation}
 \frac{2^{n+1}-1}{P_n}
 \sim\frac{2^{n+2}}{n^2}.
 \label{prob:pas:eq:equal-mass-pascal-prefix-gap}
\end{equation}
This comparison counts only the visible prefix; its completion debt is
exponential in $n$.

\subsection{A finite spatial diamond array}

The opposite endpoint has no continuation debt.  Place $M\ge1$ independent
zero-drift copies of the $n$-stage equal-mass diamond from the preceding diamond formulas, with component centres separated by $2L$.
At one stage, the two branch centres are $x\pm L/2$, the lower and upper
central centres are both $x$, and all branch contacts remain at their branch
centres.  Neighbouring component footprints meet only at endpoints.

\begin{theorem}[Finite equal-mass spatial diamond array]
\label{prob:pas:thm:equal-mass-diamond-array}
For every $M,n\ge1$, there is a finite balanced planar unit-mass assembly with
\begin{equation}
 \boxed{N_{M,n}=M(3n+1)}
 \label{prob:pas:eq:equal-mass-diamond-array-count}
\end{equation}
blocks in $2n+1$ occupied levels and $M$ terminal states.  Conditioned on
reaching the terminal cut, the state law is uniform, each state has 
$2^n$ equiprobable route histories, and
\begin{equation}
 \boxed{
 \mathfrak C_q=2^n
 \quad\hbox{for every }q\in[0,\infty].
 }
 \label{prob:pas:eq:equal-mass-diamond-array-spectrum}
\end{equation}
Every route-faithful merge-free unit-mass realization preserving these
component laws contains at least
\begin{equation}
 \boxed{M(3n+1)2^n}
 \label{prob:pas:eq:equal-mass-diamond-array-tree-count}
\end{equation}
blocks, and the bound is attained in the abstract tree category.  The terminal
centres span $2L(M-1)$.
\end{theorem}

\begin{proof}
Each zero-drift diamond absorbs at its branch centres and uses those same
centres for both contacts. It has $3n+1$ blocks, terminal load one, and
$2^n$ equiprobable terminal histories. Separation by $2L$ gives disjoint
same-row interiors, proving the counts and product law.

In a merge-free comparison of total mass $T$, each of the $M2^n$ prescribed
terminal route states has load $T/[M(3n+1)2^n]\ge1$. The denominator
theorem attains the resulting lower bound in an abstract tree, without
asserting a nonoverlapping planar embedding.
\end{proof}

The array has no continuation debt and has $M$ components above the table.
The connected one-root problem imposes an additional geometric constraint.

\section{The capacity of a balanced stack}\label{prob:capacity}
A route chooses one block per row, so a block budget bounds the product
of row widths. Balanced rectangular arrays attain this combinatorial bound.
Intervals and cubes restrict the contact graph and therefore its capacity.

A finite \emph{compressor} consists of a root and rows leading to the
single base of a centred crown with fixed footprint, load $B\ge1$ and
resultant zero. Changing the base contact measure while retaining its
total and first moment preserves the crown equilibrium. Let $M$ count
the added unit-mass blocks, including the root; its load is $B+M$.
Let $\Gamma$ denote the path conditioned on reaching the crown. With natural
logarithms,
\[
 H_q(\Gamma)=\frac{1}{1-q}\log\sum_\gamma\PP(\Gamma=\gamma)^q
 \quad(q\ne1),
\]
where $H_1$ is Shannon entropy, $H_0$ is logarithmic support size, and
$H_\infty=-\log\max_\gamma\PP(\Gamma=\gamma)$. Capacity is the supremal
asymptotic value of $H_q/(M\log2)$ with the crown fixed.

A contact has \emph{clearance} $\delta$ if its distance from every face
of both footprints is at least $\delta$. Positive-volume overlap is weaker:
a force at its boundary can have zero clearance.

\subsection{The finite-budget optimum}

For row widths $n_j$, maximize $\prod_jn_j$ subject to the block budget
$\sum_jn_j$. Splitting parts of size at least five and replacing three
twos by two threes reduces the optimum to rows of width two or three.

For a nonnegative integer $N$, let $I(N)$ be the largest product of positive
integers with sum $N$, with the empty product $I(0)=1$. Thus $I(1)=1$, and
\begin{equation}
 I(N)=
 \begin{cases}
 3^{N/3},&N\equiv0\pmod3,\ N\ge3,\\
 4\cdot3^{(N-4)/3},&N\equiv1\pmod3,\ N\ge4,\\
 2\cdot3^{(N-2)/3},&N\equiv2\pmod3,\ N\ge2.
 \end{cases}\label{prob:r23:eq:integer-product}
\end{equation}

\begin{theorem}[Route optimum]\label{prob:r23:thm:exact-optimum}
Every layered compressor with $M\ge1$ added blocks satisfies
\begin{equation}
 \#\supp\Gamma\le I(M-1),\qquad H_q(\Gamma)\le\log I(M-1)
 \quad(0\le q\le\infty).\label{prob:r23:eq:finite-bound}
\end{equation}
For each $M$, each $B\ge1$, and each $w>0$, a compressor made of congruent
$3w\times w$ rectangular footprints in $\R^2$ attains equality at every
R\'enyi order for a centred crown with a $3w\times w$ base footprint. Every new force has clearance at least $w/2$ from all
participating footprint faces. Every added block has mass one, and the
probability of crown entry is $B/(B+M)$.
\end{theorem}

\begin{proof}
Let the intermediate row widths be $n_1,\ldots,n_h$. Each history chooses
one block from each row, so its number is at most $\prod_jn_j$. Their sum is
at most $M-1$. Adding factors equal to one converts this to an integer
partition of $M-1$ without changing the product. Every R\'enyi entropy is at
most logarithmic support size, proving \eqref{prob:r23:eq:finite-bound}.

For $N\ge2$, an optimal partition has no ones. Replace $n\ge5$ by
$3,n-3$, four by $2,2$, and $2,2,2$ by $3,3$. This proves
\eqref{prob:r23:eq:integer-product} and gives an optimizer with parts
two and three. For $N=1$ use $(1)$.

Set $n_0=n_{h+1}=1$, and place each row symmetrically. In a horizontal row,
the $i$th block has centre
\[
 c_{j,i}=(0,t_{j,i}),\qquad
 t_{j,i}=w\left(i-\frac{n_j-1}{2}\right),\quad 0\le i<n_j,
\]
and half-widths $(3w/2,w/2)$. In a vertical row its centre is $(t_{j,i},0)$
and its half-widths are $(w/2,3w/2)$. Alternate these orientations, including
the root and the crown base. A simultaneous rotation chooses whichever
orientation the fixed crown requires.

Use every adjacent-row pair, with contact at its centre-line crossing,
\begin{equation}
 y_{j,i\ell}=c_{j,i}+c_{j+1,\ell}.\label{prob:r23:eq:plank-location}
\end{equation}
Transverse coordinates have modulus at most $w$, giving clearance $w/2$.
Spacing $w$ gives disjoint same-row interiors.

Let
\begin{equation}
 R_j=B+\sum_{s=j}^{h}n_s\quad(1\le j\le h),\qquad R_{h+1}=B,
 \qquad R_0=B+M.\label{prob:r23:eq:finite-R}
\end{equation}
The per-block entering load in row $j$ is $R_j/n_j$. At the interface from
row $j$ to row $j+1$, including $j=0$, assign
\begin{equation}
 f_{j,i\ell}=\frac{R_{j+1}}{n_jn_{j+1}}.\label{prob:r23:eq:uniform-flow}
\end{equation}
Zero row means make both contact resultants equal each block's centre;
$R_j=n_j+R_{j+1}$ balances its unit mass. The crown receives load $B$
with resultant zero.

A particular root-to-crown word has unconditioned probability
\[
 \prod_{j=0}^{h}\frac{R_{j+1}}{R_jn_{j+1}}
 =\frac{B}{B+M}\frac{1}{\prod_{j=1}^{h}n_j}.
\]
Summing gives crown-entry probability $B/(B+M)$; conditioning makes all
$I(M-1)$ histories equiprobable. The case $h=0$ uses one root and one
perpendicular crown base, with the contact at zero.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15]
 \foreach \y in {-1,0,1}{\draw[thick] (-1.5,\y-.5) rectangle (1.5,\y+.5);}
 \foreach \x in {-1,0,1}{\draw[dashed,thick] (\x-.5,-1.5) rectangle (\x+.5,1.5);}
 \foreach \x in {-1,0,1}{\foreach \y in {-1,0,1}{\fill (\x,\y) circle (1.7pt);}}
 \node[align=center] at (0,-2.05) {Two adjacent rows, viewed from above.\\Solid and dashed rectangles lie at different heights.};
 \draw[<->] (-1.5,1.85)--(1.5,1.85) node[midway,above] {$3w$};
\end{tikzpicture}
\caption{All nine centre-line crossings support positive forces. Every
contact has clearance $w/2$, while each row contains three congruent blocks.
The force magnitudes depend on the load above; the geometry does not.}
\label{prob:r23:fig:planks}
\end{figure}

\begin{corollary}[Absolute capacity]\label{prob:r23:cor:absolute-capacity}
The supremal route capacity over all layered geometries is
\begin{equation}
 c_* =\frac{\log_2 3}{3}=0.5283208335\ldots
 \quad\text{bits per added block}.\label{prob:r23:eq:absolute-capacity}
\end{equation}
In particular, $3m+1$ added rectangular blocks give $3^m$ uniform
histories for every centred crown load.
\end{corollary}

The same integer function appears in the Miller--Muller and Moon--Moser
theorem on maximal independent sets \cite{MoonMoser,Wood}. Here complete
multipartite graphs, with rows as parts, identify routes with maximal
cliques. The upper bound needs only the product optimization; the
crossing geometry gives balanced uniform routes.

\begin{proposition}[Quantitative structure near absolute capacity]\label{prob:r23:prop:rigidity}
Let $L$ be the number of intermediate blocks lying in rows whose widths are
not three. Let $D$ count interfaces between width-three rows whose positive
force graph is missing at least one edge. Then every compressor satisfies
\begin{equation}
 H_q(\Gamma)\le\frac{M-1}{3}\log3
 -\left(\frac{\log3}{3}-\frac{\log2}{2}\right)L
 -\log\!\left(\frac{3}{1+\sqrt3}\right)D.\label{prob:r23:eq:rigidity}
\end{equation}
Consequently, any sequence approaching $c_*$ has $L=o(M)$ and $D=o(M)$.
\end{proposition}
\begin{proof}
Let $A_j$ be the zero-one adjacency matrix at an interface. The number of
routes is at most $\prod_j\|A_j\|_2$. In general
$\|A_j\|_2\le\sqrt{n_jn_{j+1}}$. A $3\times3$ matrix missing an entry is
entrywise bounded, after permutations, by $J_3-E_{11}$; its largest singular
value is at most $1+\sqrt3$. This value follows by decomposing the symmetric
matrix $J_3-E_{11}$ into the two-dimensional space of vectors constant on
the last two coordinates and its orthogonal complement. Its nonzero
eigenvalues are $1\pm\sqrt3$.

Multiplication gives
$\log\#\supp\Gamma\le\sum_{j=1}^h\log n_j
-D\log(3/(1+\sqrt3))$. For every positive integer $n\ne3$,
$\log n/n\le\log2/2$: this is immediate for $n=1,2$, is equality at four,
and follows from the decrease of $\log x/x$ for $x\ge4$ otherwise.
Applying this separately to the exceptional rows proves \eqref{prob:r23:eq:rigidity}.
Extra blocks which cannot occur in a crown history can be included as unused
width or as a further loss in the bound.
\end{proof}

\subsection{Congruent intervals and contact restrictions}
\begin{theorem}[Sharp planar route capacities]\label{prob:r22:thm:capacities}
Let $\ph=(1+\sqrt5)/2$ and fix a centred crown of load $B\ge1$. For every
$q\in[0,\infty]$, every congruent planar compressor satisfies
\begin{equation}
 H_q(\Gamma)\le\frac M2\log2.\label{prob:r22:eq:capacity-two}
\end{equation}
If every positive-force edge has a positive-length overlap, then
\begin{equation}
 H_q(\Gamma)\le\frac M2\log\ph.\label{prob:r22:eq:capacity-golden}
\end{equation}
The sharp asymptotic capacities, measured in bits per compressor block, are
\begin{equation}
 \boxed{\frac12\quad\hbox{and}\quad\frac{\log_2\ph}{2}.}
 \label{prob:r22:eq:two-capacities}
\end{equation}
More precisely, for every $m\ge1$ there is a unit-mass compressor with
$M=2m+1$ and $H_q=m\log2$ simultaneously for all $q$. For every even $m\ge4$
there is a unit-mass compressor with positive-length contacts, $M=2m+1$,
and
\begin{equation}
 m\log\ph-\frac32\log m-\log(\ph^6/2)
 \le H_q(\Gamma)\le\log F_{m+2},\label{prob:r22:eq:golden-explicit-bracket}
\end{equation}
where $F_0=0,F_1=1$ are the Fibonacci numbers. These bounds are uniform in
$B\ge1$. The first upper bound also holds for unequal positive block lengths.
For arbitrary positive block lengths with positive-length used overlaps,
the sharp bound is
\begin{equation}
 H_q(\Gamma)\le\frac{2M}{5}\log2.\label{prob:r22:eq:capacity-variable}
\end{equation}
It is attained with $M=5m$ and $4^m$ equiprobable routes, using
only two block lengths. The congruent positive-length construction has
clearance at least $L/(800\sqrt5)$ from every participating block endpoint.
\end{theorem}

Positive-length overlap permits endpoint forces; the constructions below
also attain the rates with fixed positive contact clearance. The root may
be critically balanced at the table edge. Finite constructions use unit
added masses and a fixed crown load.

The proof first bounds a general interface by its matrix norm. The
two-track construction then attains the endpoint-contact rate, and an
alternating three-edge interface attains the positive-overlap rate for
congruent intervals. The final four-way construction handles unequal
lengths. Each construction retains the same prescribed crown load $B$.

\subsection{A spectral bound for arbitrary row widths}

For two successive rows of sizes $a,b$, let $A$ be their zero-one contact
matrix. An entry is one only when the corresponding edge carries positive
force. Matrices with extra geometrically possible edges give valid upper
bounds for route counts.

\begin{lemma}[Two-row bounds]\label{prob:r22:lem:row-norm}
For two families of positive-length intervals with disjoint interiors within
each family,
\begin{equation}
 \|A\|_{2\to2}\le 2^{(a+b)/4}.\label{prob:r22:eq:row-two}
\end{equation}
If all intervals have the same length and every used overlap has positive
length, then
\begin{equation}
 \|A\|_{2\to2}\le\ph^{(a+b)/4}.\label{prob:r22:eq:row-golden}
\end{equation}
\end{lemma}
\begin{proof}
Two intervals from one family cannot both meet three intervals from the
other family. Indeed, every interval meeting the two must contain the gap
between them, or their common endpoint. At most two pairwise
interior-disjoint positive-length intervals can contain that endpoint, and
at most one can contain a positive gap. Thus $A$ contains neither a
$2$-by-$3$ nor a $3$-by-$2$ all-one submatrix.

Write $s=a+b$. For $s=2,\ldots,7$, the following Frobenius-norm bounds suffice:
\begin{center}
\begin{tabular}{c@{\qquad}cccccc}
\toprule
$s$&2&3&4&5&6&7\\
\midrule
upper bound for $\|A\|$&1&$\sqrt2$&2&$\sqrt5$&$\sqrt7$&3\\
\bottomrule
\end{tabular}
\end{center}
For $s=5$, a $2$-by-$3$ matrix has at most five ones. For $s=6$, a
$3$-by-$3$ matrix has at most seven ones, since eight ones would leave two
complete rows; the other dimensions have at most six ones. For $s=7$, a
$3$-by-$4$ matrix has at most nine ones: a complete row forces each other row
to have at most two ones, and otherwise all rows have at most three. A
$2$-by-$5$ matrix has at most seven ones because its rows intersect in at
most two columns. These bounds are all at most $2^{s/4}$. For $s\ge8$,
\[
 \|A\|\le\sqrt{ab}\le s/2\le2^{s/4}.
\]
The last inequality is equality at $s=8$ and follows thereafter by
monotonicity of $(s/4)\log2-\log(s/2)$.

For positive-length overlaps between congruent intervals, each row and
column of $A$ contains at most two ones. A $2$-by-$2$ all-one matrix is
impossible: the two middle endpoints would have to occur in both strict
orders. The bounds for $s=2,3,4,5$ improve to
\[
 1,\quad\sqrt2,\quad\ph,\quad\sqrt3.
\]
For $s=4$, a three-entry $2$-by-$2$ matrix has norm $\ph$. For $s=5$, the
only nontrivial case is $2$-by-$3$; its row inner product is at most one,
so $AA^{\mathsf T}$ is bounded entrywise by
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
For $s\ge6$, the row and column sum bounds give $\|A\|\le2$. Each bound is
at most $\ph^{s/4}$; at $s=3$ this uses $\ph^3=2\ph+1>4$, and at $s=5$
it uses $\ph^5>9$.
\end{proof}

\begin{proof}[Congruent upper bounds in \cref{prob:r22:thm:capacities}]
Let $n_0=n_h=1$ be the root and crown-entry row sizes, and let
$n_1,\ldots,n_{h-1}$ count compressor blocks in the intermediate rows. If
some blocks never lie on a root-to-crown route, they may be kept as unused
vertices of these matrices; all compressor blocks are at or below the last
row before crown entry. The number of routes is
\[
 A_{\rm rt}=e_o^{\mathsf T}A_0A_1\cdots A_{h-1}e_z.
\]
As
\[
 \sum_{j=0}^{h-1}(n_j+n_{j+1})=2M,
\]
submultiplicativity and \cref{prob:r22:lem:row-norm} give
$A_{\rm rt}\le2^{M/2}$, or $A_{\rm rt}\le\ph^{M/2}$ in the
positive-length class. Every R\'enyi entropy is at most the logarithm of its
support size. This also proves the unequal-length extension of
\eqref{prob:r22:eq:capacity-two}.
\end{proof}

\subsubsection{What near equality forces geometrically}

For congruent intervals, call an interface exceptional when its matrix is
not the $2$-by-$2$ all-one matrix, and put
\[
 U=\sum_{j:\,\text{exceptional}}(n_j+n_{j+1}).
\]
This is a weighted count, so wide exceptional rows are fully charged.

\begin{proposition}[Asymptotic rigidity]\label{prob:r22:prop:rigidity}
For congruent intervals with point contacts allowed,
\begin{equation}
 \log A_{\rm rt}\le\frac M2\log2-\frac{U}{100}.
 \label{prob:r22:eq:rigidity}
\end{equation}
Consequently, any sequence with $H_q(\Gamma)/M\to\tfrac12\log2$ has
$U=o(M)$. All but $o(M)$ blocks then occur in width-two runs whose successive
rows are geometrically identical and meet at one common seam.
\end{proposition}
\begin{proof}
For congruent intervals each contact degree is at most three. On an
exceptional interface, the bounds for $s=a+b=2,3,4,5,6$ are respectively
\[
 1,\quad\sqrt2,\quad\sqrt3,\quad\sqrt5,\quad\sqrt7,
\]
and for $s\ge7$ the norm is at most three. Each is at most
$2^{s/4}e^{-s/100}$. For $s\ge7$ the right side is increasing, so the check
reduces to $s=7$; the other checks are the five displayed elementary
inequalities. Multiplication proves \eqref{prob:r22:eq:rigidity}.

If two congruent intervals in each row meet all intervals in the other row,
the span of their four centre differences forces each row's centre
separation to be $L$, with the same midpoint in both rows. Thus the
two tilings agree and their cross contacts occur at their common seam.
Every row or adjacency failing this description contributes its vertices to
$U$, proving the final assertion.
\end{proof}

\subsection{Fair histories for arbitrary crown load}

A crown's base balance depends on the total force and its first moment.
Replace the centred base force $B\delta_0$ by
\begin{equation}
 \frac B2\delta_{-L/2}+\frac B2\delta_{L/2}.
 \label{prob:r22:eq:crown-endpoint-input}
\end{equation}
The replacement preserves the base's total and resultant and hence all
forces above it.

Place a root at $[-L/2,L/2]$, followed by $m$ rows with footprints $[-L,0]$
and $[0,L]$, and then the crown. Write $s=\pm1$ for the right or left track
and set
\begin{equation}
 W_j=\frac B2+m-j+1,\qquad c_j^s=sL/2.
 \label{prob:r22:eq:fair-loads}
\end{equation}
Choose arbitrary $p_1,\ldots,p_{m-1}\in[1/2,1]$. From track $s$ in row $j$
to the same track in row $j+1$, send
\begin{equation}
 p_jW_{j+1}\quad\hbox{at}\quad \frac{sL}{2p_j};
 \label{prob:r22:eq:programmed-diagonal}
\end{equation}
to the other track send $(1-p_j)W_{j+1}$ at zero, omitting a zero-force edge.
The root sends $W_1$ to each first-row block at $sL/2$. The final row sends
$B/2$ from each track into the crown at $sL/2$.

\begin{theorem}[Product-law realization]\label{prob:r22:thm:product}
These data give a balanced unit-mass stack with $2m+1$ compressor blocks,
$m+1$ added levels, and root load $B+2m+1$. Every row-block resultant is its
centre, $x_j^s=sL/2$. Conditional on entering the crown, the initial track is
fair and the successive same-track indicators are independent with
probabilities $p_j$. In particular,
\begin{equation}
 H_q(\Gamma)=\log2+\sum_{j=1}^{m-1}h_q(p_j),
 \qquad h_q(p)=H_q(\Ber(p)).\label{prob:r22:eq:exact-product-law}
\end{equation}
For $p_j=1/2$,
\begin{equation}
 \boxed{\Cq=2^m\quad(q\in[0,\infty]),\qquad M=2m+1.}
 \label{prob:r22:eq:fair-exact-capacity}
\end{equation}
\end{theorem}
\begin{proof}
The same-track contact contributes moment $sLW_{j+1}/2$; the cross
contact contributes zero. Together with unit mass at $sL/2$, this gives
incoming moment $sLW_j/2$. Incoming contacts in the next row have the
same resultant. Reflection balances the root and final row. Since
$p_j\ge1/2$, all contacts lie in their overlaps.

For a specified history with same-track indicators $\epsilon_j$, the
load ratios telescope to
\[
 \frac{B}{2(B+2m+1)}
 \prod_{j=1}^{m-1}p_j^{\epsilon_j}(1-p_j)^{1-\epsilon_j}.
\]
Summing gives crown-entry probability $B/(B+2m+1)$; conditioning gives
the independent product and its entropy. Fair routing gives $2^m$ routes.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.55cm,y=.67cm,>=Latex]
 \draw (-.5,0) rectangle (.5,.5);
 \node at (0,.25) {root};
 \foreach \y in {1,2,3}{
   \draw (-1,\y) rectangle (0,\y+.5);
   \draw (0,\y) rectangle (1,\y+.5);
   \fill (-.5,\y) circle (1.25pt);
   \fill (.5,\y) circle (1.25pt);
 }
 \draw (-.5,4) rectangle (.5,4.5);
 \node at (0,4.25) {crown};
 \draw[->] (-.5,.55)--(-.5,.94);
 \draw[->] (.5,.55)--(.5,.94);
 \draw[->] (-.5,3.55)--(-.5,3.94);
 \draw[->] (.5,3.55)--(.5,3.94);
 \node[anchor=west] at (1.13,2.25) {$x_j^\pm=\pm L/2$};
 \node[anchor=west] at (1.13,1.15) {two blocks per row};
 \node[anchor=west] at (1.13,4.15) {$B/2$ at each endpoint};
 \node[anchor=north] at (-1,-.13) {$-L$};
 \node[anchor=north] at (0,-.13) {$0$};
 \node[anchor=north] at (1,-.13) {$L$};
\end{tikzpicture}
\caption{The equal-mass geometry. For fair routing, same-track forces act
at $\pm L$ and cross-track forces at zero. The crown receives its load at
$\pm L/2$, so each row resultant stays at its block centre. Small vertical
gaps in the drawing only separate the rows visually.}
\label{prob:r22:fig:fair}
\end{figure}

\begin{corollary}[Grafting and prescribed entropy increments]\label{prob:r22:cor:grafting}
The fair compressor multiplies every later crown route-to-state R\'enyi
compression factor by $2^m$, at every order and for every crown load. It
preserves all original contact forces strictly above the crown base and every
coalesced spatial cut law inside the crown. More generally, every prescribed
sequence of Shannon increments in $[0,\log2]$ can be realized by choosing the
$p_j$, with all block masses, centres, loads, and resultants fixed.
\end{corollary}
\begin{proof}
At crown entry the prefix history is independent of the later canonical
route conditional on entering that one state. R\'enyi entropy is additive
for independent products. The base replacement preserves its two balance
equations. Finally, $h_1$ maps $[1/2,1]$ continuously onto $[0,\log2]$.
\end{proof}

\subsubsection{Spatial reach and the cost of route information}
The fair construction works even when crown load grows with the budget.
Let the centred Paterson--Zwick $d$-stack of
\eqref{finite:eq:pz-census} have block length $L$, mass
\[
 B_d=1+\frac{d(d-1)(2d-1)}3,
 \qquad H_d=1+(d-1)^2.
\]
Its rightmost edge is $Ld/2$, and it contains a cut with $d$ physical states.

\begin{theorem}[Spatial reach with optimal width-two prefix cost]
\label{prob:fair-crown}
For every $m\ge1$ and $d\ge2$, there is a connected one-root planar stack of
congruent unit-mass blocks with
\begin{equation}
 N=B_d+2m+1,\qquad H=H_d+m+1,\qquad R=\frac{Ld}{2}.
 \label{prob:fair-crown-counts}
\end{equation}
Here $R$ is the rightmost edge measured from the root centre. At every cut
inside the crown, its route-to-state compression factor is multiplied by
\[
 A=2^m
\]
at every R\'enyi order $q\in[0,\infty]$. The crown's spatial cut laws and all
its internal forces are preserved. In particular the completed stack has
width at least $d$ and compression at least $2^m$ at its crown cuts.

The prefix cost $2m+1$ is minimal among layered compressors having one root
and at most two blocks in every subsequent row. For this construction the
material identity is
\begin{equation}
 N=2\log_2 A+\frac{16}{3}\left(\frac RL\right)^3
       -4\left(\frac RL\right)^2+\frac23\frac RL+2.
 \label{prob:fair-crown-pareto}
\end{equation}
\end{theorem}
\begin{proof}
Graft \cref{prob:r22:thm:product} onto the centred crown. Counts add, and
\cref{prob:r22:cor:grafting} gives compression at every crown cut.
The prefix lies in $[-L,L]$; since $d\ge2$, the crown reaches at least
$L$ and determines the complete stack's reach.

A compressor with $k$ width-two rows has at most $2^k$ histories and
uses at least $2k+1$ blocks. An independent prefix factor $2^m$ therefore
requires $2m+1$ blocks. Substituting $d=2R/L$ in the mass polynomial
gives \eqref{prob:fair-crown-pareto}.
\end{proof}

The theorem gives both a subleading and a positive-fraction information
regime. If $m=\tau d^2+o(d^2)$, then
\[
 N=\frac23d^3+(2\tau-1)d^2+o(d^2),\qquad
 H=(1+\tau)d^2+o(d^2),\qquad
 \log_2 A=\tau d^2+o(d^2).
\]
The normalized spatial profile still converges to
$\rho(s)=\tfrac12-\tfrac32s+2s^3$, for $0\le s<1/2$, because the added
material is $o(B_d)$ and the crown is untranslated. Thus a factor
$2^{\Theta(N^{2/3})}$ is compatible with the same leading material count and
spatial profile. If $m=\alpha d^3+o(d^3)$ with $\alpha>0$, then
\[
 \frac{\log_2 A}{N}\longrightarrow\frac{3\alpha}{6\alpha+2},\qquad
 \frac{B_d}{N}\longrightarrow\frac{2}{6\alpha+2},\qquad
 \frac HN\longrightarrow\frac{3\alpha}{6\alpha+2}.
\]
These limits concern the explicit family above. The width-two optimality
statement fixes the permitted row width; the unrestricted rectangular
capacity is the different value established in
Theorem~\ref{prob:r23:thm:exact-optimum}.

\subsection{Positive-length contacts and the golden-mean shift}
A positive-overlap requirement removes one transition from the aligned
two-track graph, reducing its incidence norm from $2$ to $\varphi$.
Alternate the missing corner and choose balanced forces on the remaining
edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 every node/.style={font=\small},
 block/.style={draw=inkblue,fill=inkblue!8,thick},
 contact/.style={draw=warmorange,thick}]
 \node[font=\small\bfseries] at (0,2.5) {endpoint contacts allowed};
 \node[font=\small\bfseries] at (6.4,2.5) {positive overlap required};
 \draw[block] (-2,0) rectangle (0,.3);
 \draw[block] (0,0) rectangle (2,.3);
 \draw[block] (-2,1.4) rectangle (0,1.7);
 \draw[block] (0,1.4) rectangle (2,1.7);
 \node at (-1,.15) {$L_1$}; \node at (1,.15) {$L_2$};
 \node at (-1,1.55) {$U_1$}; \node at (1,1.55) {$U_2$};
 \draw[contact] (-1,.35)--(-1,1.35);
 \draw[contact] (1,.35)--(1,1.35);
 \draw[contact,densely dashed] (0,.35)--(0,1.35);
 \node[fill=white,inner sep=1pt,align=center] at (0,.85)
   {two cross pairs\\at the same endpoint};
 \node at (-2,-.25) {$-1$};
 \node at (0,-.25) {$0$};
 \node at (2,-.25) {$1$};
 \begin{scope}[xshift=6.4cm]
  \fill[warmorange!12] (0,.32) rectangle (.4,1.38);
  \draw[block] (-2,0) rectangle (0,.3);
  \draw[block] (0,0) rectangle (2,.3);
  \draw[block] (-1.6,1.4) rectangle (.4,1.7);
  \draw[block] (.4,1.4) rectangle (2.4,1.7);
  \node at (-1,.15) {$L_1$}; \node at (1,.15) {$L_2$};
  \node at (-.6,1.55) {$U_1$}; \node at (1.4,1.55) {$U_2$};
  \draw[contact] (-.9,.35)--(-.9,1.35);
  \draw[contact] (1.2,.35)--(1.2,1.35);
  \draw[contact] (.2,.35)--(.2,1.35);
  \node[anchor=west,align=left] at (.5,.85)
    {one cross pair\\has positive overlap};
  \node at (-2,-.25) {$-1$};
  \node at (0,-.25) {$0$};
  \node at (2,-.25) {$1$};
  \node[above] at (.4,1.8) {$1/5$};
 \end{scope}
 \node[align=center] at (0,-1.15)
   {$\displaystyle A=\begin{pmatrix}1&1\\1&1\end{pmatrix}$\\[5pt]
    $\|A\|_{2\to2}=2$};
 \node[align=center] at (6.4,-1.15)
   {$\displaystyle A=\begin{pmatrix}1&0\\1&1\end{pmatrix}$\\[5pt]
    $\|A\|_{2\to2}=\varphi$};
\end{tikzpicture}
\caption{The local geometric reason for the two interval capacities.
Rows of the incidence matrix index the lower intervals and columns index
the upper intervals. Aligned seams permit all four pairs because two cross
pairs meet at the common endpoint. Shifting the upper row by $1/5$ leaves
three positive overlaps. Alternating the direction of this shift alternates
the missing matrix entry. These are contact possibilities; the construction
below chooses balanced forces on them.}
\label{prob:fig:interval-capacity}
\end{figure}

Fix even $m\ge4$ and $B\ge1$, and put
\begin{equation}
 \kappa=\frac1{\sqrt5},\qquad
 \delta=\frac{L}{100},\qquad
 b_j=\frac{(-1)^{j+1}\delta}{2}.
 \label{prob:r22:eq:golden-seams}
\end{equation}
Let $\tau=\kappa\delta/8=L/(800\sqrt5)$. The cross contacts will each carry
first moment $-s_j\tau$, where $s_j=-1$ for odd $j$ and $s_j=1$ for even $j$.
Their cumulative moments keep the root forces a
fixed distance from its endpoints, while their magnitudes retain the
high-entropy route law.
In row $j$, use intervals $[b_j-L,b_j]$ and $[b_j,b_j+L]$.
Let $r=m-j+1$, $F_r=B+2r$, and
\begin{equation}
 a_1=a_m=0,\qquad a_r=\kappa(B+2r-2)\quad(2\le r\le m-1).
 \label{prob:r22:eq:golden-imbalance}
\end{equation}
The row loads are
\begin{equation}
 W_j^{s_j}=\frac{F_r+a_r}{2},\qquad
 W_j^{-s_j}=\frac{F_r-a_r}{2}.\label{prob:r22:eq:golden-row-loads}
\end{equation}
The only cross edge goes from track $s_j$ to track $-s_j$ in the next row,
with force and contact point
\begin{equation}
 X_j=\frac{a_r+a_{r-1}}2,\qquad
 u_j=-\frac{s_j\tau}{X_j}.\label{prob:r22:eq:golden-cross-contact}
\end{equation}
The same-track forces are
\begin{equation}
 D_j^{s_j}=\frac{F_{r-1}-a_{r-1}}2,
 \qquad
 D_j^{-s_j}=\frac{F_{r-1}-a_r}2.
 \label{prob:r22:eq:golden-diagonal-forces}
\end{equation}
Write $S_j=\sum_{k=j+1}^m b_k$. The same-track contact on track $s$ is
\begin{equation}
 y_j^s=\frac{s(r-1)L/2+S_j+sB\delta/2-s\tau N_j^s}{D_j^s},
 \quad N_j^s=r-2+\mathbf1_{\{s=-s_j\}}.
 \label{prob:r22:eq:golden-contact-position}
\end{equation}
The root sends $F_m/2$ into each first-row block at
\begin{equation}
 z_s=\frac{s\bigl(mL+B\delta-2\tau(m-1)\bigr)}{B+2m},\label{prob:r22:eq:golden-root-contacts}
\end{equation}
and the final row sends $B/2$ into the crown at $s\delta$. Both root and
crown base are centred intervals of length $L$.

\begin{theorem}[Balanced Fibonacci construction]\label{prob:r22:thm:golden}
The preceding formulas define a balanced stack of $2m+1$ unit-mass
compressor blocks. Every used contact has positive-length overlap. There
are $F_{m+2}$ root-to-crown routes, and their conditional law satisfies
\begin{equation}
 \max_\gamma\PP(\Gamma=\gamma)
 \le\frac{\ph^6}{2}m^{3/2}\ph^{-m}.
 \label{prob:r22:eq:golden-max-probability}
\end{equation}
Consequently \eqref{prob:r22:eq:golden-explicit-bracket} holds at every R\'enyi order.
Every new contact has distance at least $\tau=L/(800\sqrt5)$ from all
endpoints of both participating blocks. The cross-overlap length is
$\delta=L/100$, independently of both $m$ and $B$.
\end{theorem}
\begin{proof}
The source-track outgoing force is
\[
 D_j^{s_j}+X_j=(F_{r-1}+a_r)/2=W_j^{s_j}-1,
\]
and the other track sends $D_j^{-s_j}=W_j^{-s_j}-1$.
At the next row the two incoming totals are 
\eqref{prob:r22:eq:golden-row-loads}, because $s_{j+1}=-s_j$.
All cross forces are positive for $m\ge4$.

The numerator in \eqref{prob:r22:eq:golden-contact-position} is the
same-track force moment. A cross edge leaving track $s$ contributes
$-s\tau$; one entering contributes $s\tau$. At a source-track block the
preceding $N$ exceeds the current $N$ by two, accounting for both cross
moments; on the other track they agree. Adding the unit midpoint moment
verifies each row equation, terminating in $sB\delta/2$ at the crown.
Since $m$ is even, $\sum_jb_j=0$, and summing along each track gives
\eqref{prob:r22:eq:golden-root-contacts}.

We verify a uniform endpoint margin. With $k=r-1\ge1$,
\[
 (1-\kappa)(B+2k)\le2D_j^s\le B+2k,
 \qquad k-1\le N_j^s\le k,
 \qquad |S_j|\le\delta/2.
\]
Consequently the diagonal contact has sign $s$ and satisfies
\[
 \frac{k(L-2\tau)+B\delta-\delta}{B+2k}
 \le |y_j^s|
 \le\frac{kL+B\delta+\delta}{(1-\kappa)(B+2k)}.
\]
The lower bound exceeds $\delta$, since
$k(L-2\tau-2\delta)>\delta$. For the upper bound, use
$\kappa<9/20$, $B+2k\ge3$, and $\delta=L/100$ to get
\[
 |y_j^s|
 \le\frac{L/2+\delta/3}{1-\kappa}
 <\frac{151L}{165}<\frac{11L}{12}.
\]
The same-track overlap has endpoints of absolute values $\delta/2$ and
$L-\delta/2$, so its contact clearance is greater than $\delta/2>\tau$.
Also $X_j\ge\kappa(B+2)/2$, whence
\[
 |u_j|\le\frac{\delta}{4(B+2)}\le\frac{\delta}{12}.
\]
The cross-overlap interval is $[-\delta/2,\delta/2]$, giving clearance
at least $5\delta/12>\tau$. The opposite cross pair has a gap of length
$\delta$.

The root contacts have $|z_s|>\delta$, and their distance from a root
endpoint is
\[
 \frac L2-|z_s|
 =\frac{B(L/2-\delta)+2\tau(m-1)}{B+2m}\ge\tau,
\]
because $B\ge1$ and $L/2-\delta>3\tau$. Their distances from the first-row
endpoints also exceed $\tau$. The cap contacts $s\delta$ have clearance
at least $\delta/2$ in both participating footprints. This proves every
geometric assertion; same-row interiors are disjoint by construction.

Relabel each row as $H=s_j$ and $J=-s_j$. Every transition then has adjacency
matrix
\begin{equation}
 A_* =\begin{pmatrix}1&1\\1&0\end{pmatrix}.
 \label{prob:r22:eq:golden-adjacency}
\end{equation}
Thus $\mathbf1^{\mathsf T}A_*^{m-1}\mathbf1=F_{m+2}$.
The Perron vector $v=(\ph,1)^{\mathsf T}$ yields the Markov matrix
\begin{equation}
 K_{ij}=\frac{(A_*)_{ij}v_j}{\ph v_i},\qquad
 K=\begin{pmatrix}\ph^{-1}&\ph^{-2}\\1&0\end{pmatrix}.
 \label{prob:r22:eq:parry-matrix}
\end{equation}
This is the Parry transition matrix \cite{parry}; $A_*v=\ph v$
verifies stochasticity.

Let $Q_j(i,k)$ be the substochastic force transition probability
$f/W$. At a bulk transition, $3\le r\le m-1$, put $F=F_r$.
Substitution of \eqref{prob:r22:eq:golden-imbalance} gives
\begin{align*}
 \frac{Q_j(H,H)}{K(H,H)}&=\frac{F-3}{F-\ph^{-1}}\le1,\\
 \frac{Q_j(H,J)}{K(H,J)}&=\frac{F-\ph^{-2}}{F-\ph^{-1}}\le e^{1/F},\\
 Q_j(J,H)&=1-\frac{2}{(1-\kappa)F+2\kappa}\le1.
\end{align*}
The middle inequality follows from
$(\ph^{-1}-\ph^{-2})/(F-\ph^{-1})\le1/F$ and $1+t\le e^t$.
At the two exceptional transitions, $r=m$ and $r=2$, each allowed $Q_j$ is
at most one and each allowed $K$ is at least $\ph^{-2}$, so each costs at
most a factor $\ph^2$. Moreover,
\[
 \sum_{r=3}^{m-1}\frac1{B+2r}\le\tfrac12\log m,
 \qquad
 \prod_{j=1}^{m-1}K(i_j,i_{j+1})
 =\frac{v_{i_m}}{\ph^{m-1}v_{i_1}}\le\ph^{2-m}.
\]
The initial and final force factors, after conditioning on crown
entry, are $F_m/[2(B+2)]\le m/2$. Multiplying proves
\eqref{prob:r22:eq:golden-max-probability}. Finally $H_q\ge H_\infty$ and
$H_q\le\log F_{m+2}$ for every nonnegative order.
\end{proof}

Taking the largest admissible even $m$ proves the congruent lower bounds in
\cref{prob:r22:thm:capacities}, with positive-overlap capacity
approximately $0.3471209568$ bits per block.

\subsubsection{A contact margin has a geometric upper threshold}

For a congruent stack, require every contact point to have distance at least
$\eta L$ from both endpoints of both participating blocks. Write
$c_q(\eta)$ for the corresponding asymptotic capacity with a fixed crown.

\begin{proposition}[Small-margin capacity and the quarter-length threshold]
\label{prob:r22:prop:margin-threshold}
For every $q\in[0,\infty]$,
\begin{equation}
 c_q(\eta)=\frac{\log_2\ph}{2}
 \quad\left(0<\eta\le\frac1{800\sqrt5}\right),
 \qquad
 c_q(\eta)=0\quad(1/4\le\eta\le1/2).
 \label{prob:r22:eq:margin-regimes}
\end{equation}
For the entire subquarter range,
\begin{equation}
 \frac13\le c_q(\eta)\le\frac{\log_2\ph}{2}
 \qquad(0<\eta<1/4).\label{prob:r22:eq:margin-all-subquarter}
\end{equation}
Thus the capacity is discontinuous both at zero margin and at margin $L/4$.
At margin $L/4$ or greater, a rooted balanced stack of positive-mass
congruent blocks has only one positive-flow route at every level before
absorption.
\end{proposition}
\begin{proof}
The small-margin equality follows from \cref{prob:r22:thm:golden} and the
positive-length upper bound. For any fixed $0<\eta<1/4$, choose an integer
$k\ge0$ with
\[
 B+k\ge\frac{4\eta}{1-4\eta}.
\]
Add $k$ centred terminal unit blocks below the original crown. Alternate
$m$ pairs of length-$L$ blocks $[-L,0]$, $[0,L]$ with single centred
length-$L$ blocks. If the next centred block carries load $F\ge B+k$,
its two branches each transmit $F/2$ at $\pm a$, where $a=\eta L$,
and receive $F/2+1$ at $\pm b$, where
\[
 b=\frac{L+Fa}{F+2}.
\]
The branch moment identity is $(F/2+1)b=L/2+(F/2)a$.
The choice of $k$ gives $\eta L\le a\le b\le(1/2-\eta)L$, so every
contact has the required margin. The intervening centred blocks balance
by symmetry, and the terminal unit column uses centre contacts.
There are $3m+k$ compressor blocks and $2^m$ equiprobable
crown routes: each split--merge pair contributes $F/[2(F+3)]$ to a specified
unconditioned route, and these factors telescope. Letting $m\to\infty$
proves the lower bound in \eqref{prob:r22:eq:margin-all-subquarter}.

For the zero regime, trim $\eta L$ from each end of every footprint. Contacts must
lie in intersections of the trimmed intervals, whose length is
$(1-2\eta)L$, while centres within a row remain separated by at least $L$.
If $\eta>1/4$, a trimmed interval cannot meet two intervals in the next
row, so every outdegree is at most one.

At $\eta=1/4$, meeting two children requires centre separation $L$,
with both contacts at endpoints of the children's trimmed intervals.
Consider the first branching from the root. Every child of that branching
has a single incoming contact, since all earlier positive flow follows one
chain. Its incoming resultant is therefore an endpoint of its trimmed
interval. However, its positive midpoint mass and its outgoing forces in
that same trimmed interval have a barycentre strictly inside the trimmed
interval. This contradicts torque balance. Thus a first branching cannot
occur. A surviving route is unique, and every conditional route entropy is
zero.
\end{proof}

\subsection{Capacity with two block lengths}

The unequal-length positive-overlap case admits a stronger finite statement:
the optimal entropy per block is attained by a repeated four-way
split and merge. Only lengths $L$ and $L/4$ are needed.

\begin{lemma}[Positive-overlap contact graphs are forests]
\label{prob:r22:lem:interval-forest}
For arbitrary positive interval lengths and disjoint interiors within each
row, the graph of positive-length overlaps between two rows is a forest.
Consequently, for row sizes $a,b$,
\begin{equation}
 \|A\|_{2\to2}\le\sqrt{a+b-1}\le2^{(a+b)/5}.
 \label{prob:r22:eq:forest-norm}
\end{equation}
\end{lemma}
\begin{proof}
Suppose there is a cycle. Choose an interval on that cycle whose right
endpoint is minimal. Its two neighbours on the cycle have right endpoints
at least as large, and each begins strictly before that endpoint. Both
neighbours therefore contain a common open interval immediately to its
left. They belong to the same row, contradicting disjoint interiors.
Thus there are at most $a+b-1$ edges. The Frobenius norm gives the first
inequality.

Put $s=a+b\ge2$. For $s=2,3$ the second inequality is immediate, and for
$s=4$ it is equivalent to $3^5\le2^8$. Equality holds at $s=5$.
For $s\ge5$, $\log(s-1)/s$ is decreasing, since
$s/(s-1)-\log(s-1)<0$. This proves the remaining cases.
\end{proof}

\begin{theorem}[Four-way realization]
\label{prob:r22:thm:four-way}
For any centred crown of base length $L$ and load $B\ge1$, and every
$m\ge1$, there is a unit-mass compressor with $5m$ blocks,
$4^m$ equiprobable crown routes, and
\begin{equation}
 H_q(\Gamma)=2m\log2\quad(q\in[0,\infty]).
 \label{prob:r22:eq:four-way-exact}
\end{equation}
The compressor uses only block lengths $L$ and $L/4$, lies in the fixed
strip $[-L/2,L/2]$, and every force has endpoint clearance at least $L/8$.
Every positive-overlap compressor with arbitrary positive block lengths
satisfies \eqref{prob:r22:eq:capacity-variable}. Thus $2/5$ bit per block is the
sharp capacity, with finite attainment whenever $M=5m$.
\end{theorem}
\begin{proof}
Alternate long blocks of length $L$ with four length-$L/4$ blocks tiling
$[-L/2,L/2]$, ending at the crown. If the next long block has load $F$,
each short block transmits $F/4$ and receives $F/4+1$, both at its
centre. The preceding long block has load $F+5$ and balances by symmetry.
All contacts have clearance $L/8$.

There are $m$ added long blocks and $4m$ short blocks. Each specified
short-block choice contributes $F/[4(F+5)]$ to its route probability;
telescoping gives $B/[4^m(B+5m)]$. Thus the $4^m$ conditioned routes
are uniform. For the upper bound, multiply
\eqref{prob:r22:eq:forest-norm} over interfaces whose total row-size
sum is $2M$, giving $A_{\rm rt}\le2^{2M/5}$.
\end{proof}

\subsection{Cubes and the effect of horizontal dimension}

Let $c_{d,q}^{+}$ denote capacity for congruent, axis-aligned, side-$L$ cube
footprints in $\R^d$, where the fixed crown base is also a side-$L$ cube and every positive-force
pair has positive-volume intersection. A fixed positive clearance will be constructed for each lower
bound. The following geometric fact is the complete-bipartite case of
Roberts's cubicity theorem \cite{Roberts}; its direct proof specifies the
open-intersection convention needed here.

\begin{lemma}[Complete bipartite cube intersections]\label{prob:r23:lem:cubicity}
Two internally disjoint rows of congruent axis-aligned cubes can have
positive-volume intersections for every pair in $K_{a,b}$ if and only if
\begin{equation}
 \lceil\log_2 a\rceil+\lceil\log_2 b\rceil\le d.\label{prob:r23:eq:cubicity}
\end{equation}
For $a=b=1$ the condition has its usual vacuous interpretation, with $d\ge1$
in the physical model.
\end{lemma}
\begin{proof}
Scale to $L=1$. In coordinate $\ell$, let $D_\ell$ be the range of lower-row
centres. The existence of a common upper neighbour implies $D_\ell<2$.
Set $A=\{\ell:D_\ell\ge1\}$. Two distinct lower-row centres must differ by
at least one in some coordinate, and such a coordinate belongs to $A$.
Split each range of length less than two in $A$ into two intervals of
diameter less than one. Each of the resulting $2^{|A|}$ cells contains at
most one lower centre. Hence $a\le2^{|A|}$.

All upper centres in coordinate $\ell$ lie in the common open interval
\[
 \left(\max_i c_{i,\ell}-1,\ \min_i c_{i,\ell}+1\right),
\]
whose length is $2-D_\ell$. For $\ell\in A$, this length is at most one,
so distinct upper cubes cannot be separated in those coordinates. In the
remaining coordinates, the finite set of upper centre coordinates has
range strictly less than two. It can therefore be split into two sets of
diameter less than one. Thus $b\le2^{d-|A|}$, proving the necessity of \eqref{prob:r23:eq:cubicity}.

Conversely, use two disjoint coordinate groups of sizes
$\lceil\log_2a\rceil$ and $\lceil\log_2b\rceil$. Select $a$ distinct
$\{\pm1/2\}$ vertices in the first group and $b$ in the second group,
setting all other coordinates to zero. Same-row distinct cubes have disjoint
interiors, while each cross-pair of centres differs by at most $1/2$ in
 every coordinate. Its overlap therefore has positive volume.
\end{proof}

\begin{lemma}[Two matrix bounds]\label{prob:r23:lem:matrix-bounds}
For a zero-one $a\times b$ matrix $A$,
\begin{align}
 A\text{ contains no }K_{2,3}\text{ or }K_{3,2}
 &\quad\Longrightarrow\quad \|A\|_2\le2^{(a+b)/4},\label{prob:r23:eq:no23}\\
 A\text{ contains no }K_{3,3}
 &\quad\Longrightarrow\quad \|A\|_2\le6^{(a+b)/10}.\label{prob:r23:eq:no33}
\end{align}
Here containing a complete bipartite graph means containing the corresponding
all-one submatrix.
\end{lemma}
\begin{proof}
The proof of \eqref{prob:r22:eq:row-two} used only the absence of
$K_{2,3}$ and $K_{3,2}$, so proves \eqref{prob:r23:eq:no23} verbatim.

For \eqref{prob:r23:eq:no33}, the Frobenius bounds at $s=2,3,4,5$ are
$1,\sqrt2,2,\sqrt6$. At $s=6$, the $3\times3$ case has a missing entry,
so its norm is at most $1+\sqrt3$; the $2\times4$ case has norm at most
$\sqrt8$, and the $1\times5$ case at most $\sqrt5$. These are all at most
$6^{s/10}$. For $s\ge7$, use $\|A\|_2\le s/2\le6^{s/10}$.
At seven, the latter inequality follows from $7^{10}<2^{10}6^7$; its logarithmic
derivative is positive for all $s\ge7$.
\end{proof}

\begin{theorem}[Sharp cube capacities]\label{prob:r23:thm:cube-capacities}
For every $q\in[0,\infty]$,
\begin{equation}
 c_{d,q}^{+}=
 \begin{cases}
 \tfrac12\log_2\ph,&d=1,\\
 \tfrac12,&d=2,\\
 \tfrac15\log_2 6,&d=3,\\
 \tfrac13\log_2 3,&d\ge4.
 \end{cases}\label{prob:r23:eq:cube-capacities}
\end{equation}
The $d=1$ value is the positive-overlap interval theorem proved above. Every higher-
dimensional lower bound is attained asymptotically by uniform
finite history laws, with a positive clearance independent of the number
of rows and with a fixed terminal overhead.
\end{theorem}
\begin{proof}[Upper bounds]
By \cref{prob:r23:lem:cubicity}, the two-row graphs in dimension two contain neither
$K_{2,3}$ nor $K_{3,2}$; in dimension three they contain no $K_{3,3}$.
Multiply the matrix bounds in \cref{prob:r23:lem:matrix-bounds} through the stack.
The sum of the successive values $a+b$ is $2M$, since the root and crown
have width one and every intermediate width occurs twice. Therefore
\begin{equation}
 H_q(\Gamma)\le\frac M2\log2\quad(d=2),\qquad
 H_q(\Gamma)\le\frac M5\log6\quad(d=3).\label{prob:r23:eq:cube-finite-upper}
\end{equation}
In higher dimensions use \cref{prob:r23:thm:exact-optimum}. The constructive lower
bounds are proved next.
\end{proof}

\subsubsection{A balanced realization of alternating complete interfaces}

Consider two finite centre sets $C,D\subset\R^d$ whose coordinate supports
are disjoint. Require their means to be zero and their within-set
$\ell_\infty$ separation to be at least $L$. Let $n_1,\ldots,n_h$ be their
alternating cardinalities, with the centre set at row $j$ denoted
$C_j$. Place side-$L$ cube footprints at these centres. Put $k$ centred unit
blocks above these rows before the prescribed crown, and write $B'=B+k$.
The finite calculation treats this terminal column as a centred load $B'$.

\begin{lemma}[Uniform routes with coordinate-wise torque control]\label{prob:r23:lem:cube-construction}
Let
\[
 R_j=B'+\sum_{s=j}^h n_s,\qquad R_{h+1}=B',\qquad
 u_j=\frac12-\frac{n_j}{2R_{j+1}}.
\]
Give each block unit mass and entering resultant $c/2$. Assign force
$R_{j+1}/(n_jn_{j+1})$ between every pair of centres $c\in C_j$, $c'\in C_{j+1}$,
at the point
\begin{equation}
 y_{cc'}=u_jc+\frac12c'.\label{prob:r23:eq:cube-contact}
\end{equation}
The root feeds the first row at $c/2$, and the final row feeds the terminal
column at $u_hc$. These contacts satisfy every force and torque balance.
Whenever their locations lie in the two footprints, they produce 
$\prod_jn_j$ uniform histories, conditioned on crown entry.

If every centre coordinate has modulus at most $C_0\le L$ and
$n_j\le n_{\max}$, the clearance is at least
\begin{equation}
 \delta\ge\frac L2-\left(\frac12+\frac{n_{\max}}{2B'}\right)C_0.
 \label{prob:r23:eq:cube-clearance}
\end{equation}
\end{lemma}
\begin{proof}
Zero means of $C_j$ and $C_{j+1}$ make the incoming resultant $c/2$
and outgoing resultant $u_jc$. The identity
\[
 \frac{R_j}{n_j}\frac c2
 =c+\frac{R_{j+1}}{n_j}u_jc,\qquad R_j=n_j+R_{j+1},
\]
balances each block. Root and column resultants are zero, and transition
products telescope as in \cref{prob:r23:thm:exact-optimum}.

In coordinates of the lower centre set, the two distances from the
contact to the centres are $(1-u_j)|c_\ell|$ and $|u_jc_\ell|$.
In coordinates of the upper set both are $|c'_\ell|/2$. Since
$|u_j|,1-u_j\le1/2+n_{\max}/(2B')$, the clearance follows,
including the root and terminal contacts.
\end{proof}

Two concrete zero-mean sets suffice:
\begin{align}
 S_2&=\{-L/2,L/2\}\subset\R,\label{prob:r23:eq:S2}\\
 S_3&=\{(-L/2,-L/3),(L/2,-L/3),(0,2L/3)\}\subset\R^2.
 \label{prob:r23:eq:S3}
\end{align}
Their pairwise $\ell_\infty$ separations are at least $L$. In dimension two,
alternate $S_2$ on the first axis and $S_2$ on the second. In dimension three,
alternate $S_2$ on one axis and $S_3$ on the remaining two. In dimension four,
alternate two copies of $S_3$ in disjoint coordinate planes. A pair of rows
then uses respectively $4,5,6$ blocks and has respectively $4,6,9$ independent
choices. For $m$ pairs of rows, \cref{prob:r23:lem:cube-construction} gives $4^m,6^m,9^m$
uniform histories, with $1+k$ additional compressor blocks.

For $S_2/S_2$, \eqref{prob:r23:eq:cube-clearance} gives
$\delta\ge L/4-n_{\max}L/(4B')$. For either construction using $S_3$,
it gives $\delta\ge L/6-n_{\max}L/(3B')$. Choosing a sufficiently large fixed
$k$ makes these quantities positive. This proves the lower bounds in
\cref{prob:r23:thm:cube-capacities}; unused coordinates extend a construction to
larger dimensions.

\subsection{Sharp contact-clearance thresholds}

For $0<\eta\le1/2$, let $c_{d,q}(\eta)$ be the cube capacity when every new
force has clearance at least $\eta L$. This requirement implies positive-
volume overlap whenever $\eta>0$. The bounds below concern the new contacts
up to and including the crown interface; the crown's original internal
contacts are fixed.

\begin{theorem}[Quarter-length threshold and capacity plateaus]\label{prob:r23:thm:margin}
For every $d\ge1$ and every $q\in[0,\infty]$,
\begin{equation}
 c_{d,q}(\eta)=0\qquad(1/4\le\eta\le1/2).\label{prob:r23:eq:quarter-zero}
\end{equation}
For $0<\eta<1/4$,
\begin{equation}
 c_{2,q}(\eta)=\frac12.\label{prob:r23:eq:two-margin}
\end{equation}
For $0<\eta<1/6$,
\begin{equation}
 c_{3,q}(\eta)=\frac{\log_2 6}{5},\qquad
 c_{d,q}(\eta)=\frac{\log_2 3}{3}\quad(d\ge4).\label{prob:r23:eq:small-margin}
\end{equation}
Moreover, the full absolute plateau persists throughout $0<\eta<1/4$ in
horizontal dimension at least six:
\begin{equation}
 c_{d,q}(\eta)=\frac{\log_2 3}{3}\qquad(d\ge6,\ 0<\eta<1/4).
 \label{prob:r23:eq:six-margin}
\end{equation}
\end{theorem}
\begin{proof}
A side-$L$ footprint trimmed by $\eta L$ has coordinate half-width
$r=L(1/2-\eta)$. Suppose a single parent has positive contacts with two
children. Their centres must each lie within $2r$ of the parent centre in
every coordinate. Since the child interiors are disjoint, they differ by
at least $L$ in some coordinate. This is impossible when $4r<L$, giving
\eqref{prob:r23:eq:quarter-zero} for $\eta>1/4$.

At $\eta=1/4$, use the first branching from the unique root. Until that
branching there is a single positive-force path, so each child at the branch
has only one positive incoming parent. In the separating coordinate, the
child centres must be $L/2$ to either side of the parent's centre.
Every incoming contact of either child is then forced onto one face of its
trimmed footprint. Its positive midpoint mass lies strictly inside that face,
while all its outgoing contact points lie in the trimmed footprint. Their
combined resultant lies strictly inside that face, contradicting the
incoming resultant. Thus no branching occurs at equality either. A centred
column realizes a single route, so capacity is zero.

For \eqref{prob:r23:eq:two-margin}, use $S_2/S_2$ and choose
$B'\ge n_{\max}/(1-4\eta)$. For \eqref{prob:r23:eq:small-margin}, use $S_2/S_3$ or
$S_3/S_3$ and choose $B'\ge2n_{\max}/(1-6\eta)$. The terminal overhead
$k=\max\{0,\lceil B'-B\rceil\}$ is independent of the number of repeated
rows, so it does not affect capacity.

For \eqref{prob:r23:eq:six-margin}, use the alternative three-centre set
\begin{equation}
 \widetilde S_3=\frac L2\{(1,-1,0),(0,1,-1),(-1,0,1)\}\subset\R^3.
 \label{prob:r24:eq:balanced-three}
\end{equation}
It has zero mean, $\ell_\infty$ separation $L$, and coordinate bound $L/2$.
Alternate two copies in disjoint three-dimensional coordinate groups.
The clearance bound is now $L/4-3L/(4B')$. Any $\eta<1/4$ is accommodated
by a fixed $B'\ge3/(1-4\eta)$. Each six-block row pair gives nine equiprobable choices, proving the absolute rate. The upper bounds follow from
\cref{prob:r23:thm:cube-capacities} and \cref{prob:r23:thm:exact-optimum}.
\end{proof}

For dimensions three, four, and five the capacity curve on $[1/6,1/4)$ is not
determined here. Dimension two gives the common lower bound $1/2$
throughout that interval. The one-dimensional intermediate margin question
also remains unresolved. The discontinuities at $\eta=1/4$ in
\eqref{prob:r23:eq:two-margin} and \eqref{prob:r23:eq:six-margin} are established by matching
constructions and the torque obstruction at the endpoint.

\subsection{A fixed geometry with programmable infinite route laws}
Keep the track positions fixed and vary the switching probabilities.
With varying positive masses and a prescribed boundary load, this produces
mutually singular infinite route laws with identical row measures.

Use the root and two-track geometry of \cref{prob:r22:thm:product}. Give the root
mass $m_0=1/2$ and each block in row $j\ge1$ mass
\begin{equation}
 m_j=2^{-j-2},\qquad T_j=\sum_{k\ge j}m_k=2^{-j-1}.
 \label{prob:r22:eq:infinite-masses}
\end{equation}
Prescribe total boundary load $E=1$, split equally between the two tracks,
and set
\begin{equation}
 W_j=\frac12+T_j,\qquad W_o=2.
 \label{prob:r22:eq:infinite-loads}
\end{equation}
For any sequence $p_j\in[1/2,1)$ use the contacts
\eqref{prob:r22:eq:programmed-diagonal}, with outgoing total $W_{j+1}$, and the
corresponding cross force at zero. The root sends $W_1$ into each track at
its centre.

\begin{theorem}[Boundary product laws at fixed material data]\label{prob:r22:thm:infinite}
These data define a locally finite balanced infinite stack in the fixed
strip $[-L,L]$. Its material mass is one and its vertical first moment in
row units is one:
\begin{equation}
 m_0+2\sum_{j\ge1}m_j=1,\qquad
 2\sum_{j\ge1}j m_j=1.
 \label{prob:r22:eq:infinite-material-moments}
\end{equation}
Its graph has one end. The canonical process escapes with probability
$1/2$, carrying total boundary load one. Conditional on escape, its initial
track is fair and its same-track indicators are independent with laws
$\Ber(p_j)$.

For every choice of $(p_j)$, the absolute coalesced load measure in row $j$
is 
\begin{equation}
 \mu_j=W_j(\delta_{-L/2}+\delta_{L/2}).
 \label{prob:r22:eq:identical-cut-laws}
\end{equation}
All block masses, centres, loads, and resultants, as well as the absorbed
mass at every finite block, are the same throughout the family. Its contact
forces and their positions vary with $(p_j)$.
\end{theorem}
\begin{proof}
Replace unit absorption in \cref{prob:r22:thm:product} by
$W_j-W_{j+1}=m_j$; the same moment calculation balances both tracks.
Geometric sums give the material totals. The live load $2W_j$ tends
to one, half the root load. Survival from row $j$ to $n$ has probability
$W_n/W_j$, independent of track, so escape conditioning leaves the
same/cross factors unchanged. All four edges are present at every
interface, giving one graph end. Centre resultants give
\eqref{prob:r22:eq:identical-cut-laws}.
\end{proof}

\begin{proposition}[Finite completion and vertical cost]\label{prob:r22:prop:completion}
The first $n$ rows, including all contacts strictly below their upper cut,
admit a finite completion by a centred cap of load
\begin{equation}
 B_n=1+2T_{n+1}=1+2^{-n-1},\label{prob:r22:eq:completion-cap}
\end{equation}
acting through its two endpoint contacts. The cap replaces the contact law
above the cut while preserving its total force and first moment on each
track. The completed root load is always two. Every self-weight finite completion preserving this prefix and its
root load has at least $B_n$ material mass above row $n$, and hence vertical
first moment at least $(n+1)B_n$ from that material alone.
\end{proposition}
\begin{proof}
The remaining load is $2W_{n+1}=B_n$. A centred cap receiving $W_{n+1}$
at each endpoint preserves the two track moments. Summing force balance
above the cut forces the same total mass in any self-weight completion;
its height is at least $n+1$.

To preserve the contacts into row $n+1$ as well, retain that row and make
its two blocks terminal with mass $W_{n+1}$. Their original resultants
are their centres, so this also balances and has total mass $B_n$.
\end{proof}

\subsubsection{Mutually singular route laws with identical cut data}

For two choices $p=(p_j)$ and $r=(r_j)$, let $\nu_p,\nu_r$ be the normalized
escape laws under the common coding by initial track and same-track bits.

We use the following form of Kakutani's theorem \cite{Kakutani1948}.

\begin{lemma}[Product criterion]\label{prob:product-criterion}
Let $P_j$ and $Q_j$ be equivalent probability measures, and put
$\rho_j=\int\sqrt{dP_j\,dQ_j}$. The product measures
$P=\bigotimes_jP_j$ and $Q=\bigotimes_jQ_j$ are equivalent if
$\prod_j\rho_j>0$, and mutually singular if that product is zero.
Equivalently, they are equivalent if and only if
\[
 \sum_j\int(\sqrt{dP_j}-\sqrt{dQ_j})^2<\infty.
\]
\end{lemma}
\begin{proof}
Let $L_n$ be the likelihood ratio of the first $n$ coordinates under $Q$.
For $m<n$, independence gives
\[
 \|\sqrt{L_n}-\sqrt{L_m}\|_{L^2(Q)}^2
 =2\left(1-\prod_{j=m+1}^n\rho_j\right).
\]
If the infinite product is positive, its tail products tend to one.
Consequently $\sqrt{L_n}$ has an $L^2(Q)$ limit $g$, and $L_n\to g^2$
in $L^1(Q)$. The measure $g^2Q$ agrees with $P$ on every finite cylinder,
so it is $P$. Reversing $P_j,Q_j$ proves the converse absolute continuity.

If the product is zero, choose integers $n_k$ so that
$\prod_{j\le n_k}\rho_j\le2^{-k}$. On the first $n_k$ coordinates let
$A_k=\{L_{n_k}\ge1\}$. Then
\[
 P(A_k^c)+Q(A_k)=\int\min\{L_{n_k},1\}\,dQ
 \le\int\sqrt{L_{n_k}}\,dQ\le2^{-k}.
\]
Borel--Cantelli implies that $A_k$ holds eventually $P$-almost surely and
only finitely often $Q$-almost surely. This gives disjoint full-measure
sets. Finally, the squared Hellinger distance is $2(1-\rho_j)$, and an
infinite product of positive numbers in $(0,1]$ is positive if and only if
their deficits have finite sum.
\end{proof}

\begin{theorem}[Product-measure dichotomy in the stack]\label{prob:r22:thm:kakutani}
The measures $\nu_p$ and $\nu_r$ are equivalent if and only if
\begin{equation}
 \sum_{j\ge1}\left[
  (\sqrt{p_j}-\sqrt{r_j})^2+
  (\sqrt{1-p_j}-\sqrt{1-r_j})^2\right]<\infty.
 \label{prob:r22:eq:kakutani-condition}
\end{equation}
If the series diverges, the measures are mutually singular. In particular,
constant choices $p_j=p$ for distinct $p\in[1/2,1)$ give continuum many
pairwise mutually singular full-support route laws with the same data
\eqref{prob:r22:eq:identical-cut-laws}.
\end{theorem}
\begin{proof}
The Hellinger affinity of the $j$th binary factors is
$\rho_j=\sqrt{p_jr_j}+\sqrt{(1-p_j)(1-r_j)}$. The summand in
\eqref{prob:r22:eq:kakutani-condition} is $2(1-\rho_j)$. Apply the
product criterion of Lemma~\ref{prob:product-criterion}. Distinct constant
factors have one fixed affinity strictly below one, so their product is zero.
\end{proof}

\subsection{Route information with cancelling dispersion}

For the infinite family, define the split dispersion of row $j$ by
\[
 D_j=\sum_{s=\pm1}
 \left(m_j(c_j^s-x_j^s)^2+
 \sum_{e\in\operatorname{out}(j,s)}f_e(y_e-x_j^s)^2\right),
\]
and the incoming merge dispersion of row $j+1$ by
\[
 C_{j+1}=\sum_{s=\pm1}
 \sum_{e\in\operatorname{in}(j+1,s)}f_e(y_e-x_{j+1}^s)^2.
\]
These are the row sums of the force-weighted variances in the split--coalesce ledger.

\begin{theorem}[Boundary atomicity and gross dispersion]\label{prob:r22:thm:energy}
For every $j\ge1$,
\begin{equation}
 \boxed{D_j=C_{j+1}
 =\frac{L^2W_{j+1}}2\frac{1-p_j}{p_j}.}
 \label{prob:r22:eq:energy-cancellation}
\end{equation}
The following are equivalent in this family: the boundary law is purely
atomic; $\sum_j(1-p_j)<\infty$; and $\sum_jD_j<\infty$.
When the series diverges, the boundary law is nonatomic, almost every escaping
route changes track infinitely often, and both gross dispersion sums are
infinite. The row-to-row net dispersion is still zero.
\end{theorem}
\begin{proof}
The absorbed mass is at the resultant. The outgoing normalized variance on
one track is
\[
 p_j\left(\frac{L}{2p_j}-\frac L2\right)^2
 +(1-p_j)\left(\frac L2\right)^2
 =\frac{L^2}{4}\frac{1-p_j}{p_j}.
\]
The incoming law in the next row has the same variance and total force
$W_{j+1}$. Summing over both tracks proves
\eqref{prob:r22:eq:energy-cancellation}. Since $1/2\le p_j<1$ and
$1/2<W_{j+1}\le3/4$, energy finiteness is equivalent to
$\sum_j(1-p_j)<\infty$.

In the summable case, only finitely many switches occur almost surely, so
the escape law is supported on a countable set of routes. Each such route
has positive mass because $\prod_jp_j>0$. In the divergent case, every
single route has mass at most $\tfrac12\prod_jp_j=0$, and independence plus
the second Borel--Cantelli lemma gives infinitely many switches.
\end{proof}

For fair routing, $D_j\to L^2/4$, so the cumulative split and
merge dispersions both grow linearly. Their paired difference vanishes at
every depth. The unnormalized force-weighted cut second moment, including all previously absorbed
masses, is constantly $3L^2/8$, contributed by the initial root splitting.
Thus bounded observed second moments coexist with divergent gross
variance creation and cancellation.

\subsubsection{One switching law across all R\'enyi orders}
Rarer switches preserve the full route support while separating its
different R\'enyi entropy scales.

Take
\begin{equation}
 p_j=\frac{j}{j+1}\quad(j\ge1).\label{prob:r22:eq:rare-switch}
\end{equation}
On the escape event, let $\Gamma_n$ be the history through row $n$ and
$S_n$ its current track. The latter is fair for every $n$. Define
\[
 C_q(n)=\exp\bigl(H_q(\Gamma_n)-H_q(S_n)\bigr).
\]
The independent initial fair bit cancels from this quotient.

\begin{theorem}[Spectrum of the rare-switch law]\label{prob:r22:thm:rare-spectrum}
For $n\ge1$,
\begin{align}
 C_0(n)&=2^{n-1}, &C_\infty(n)&=n,\label{prob:r22:eq:rare-endpoints}\\
 \log C_1(n)&=\log n+\sum_{j=1}^{n-1}\frac{\log j}{j+1},
 \label{prob:r22:eq:rare-shannon}\\
 C_q(n)&=n^{q/(q-1)}
 \left(\prod_{j=1}^{n-1}(1+j^{-q})\right)^{-1/(q-1)}
 \quad(0<q<\infty,\ q\ne1).
 \label{prob:r22:eq:rare-all-orders}
\end{align}
Consequently,
\begin{align}
 \log C_q(n)&\sim\frac{n^{1-q}}{(1-q)^2}
 &&(0<q<1),\label{prob:r22:eq:rare-below-one}\\
 C_1(n)&\sim K_1 n\exp\!\left(\tfrac12(\log n)^2\right),
 &&K_1\in(0,\infty),\label{prob:r22:eq:rare-one}\\
 C_q(n)&\sim K_q n^{q/(q-1)}
 &&(1<q<\infty),\label{prob:r22:eq:rare-above-one}\\
 K_q&=\left(\prod_{j=1}^{\infty}(1+j^{-q})\right)^{-1/(q-1)},
 &C_2(n)&\sim\frac{\pi}{\sinh\pi}\,n^2.
 \label{prob:r22:eq:rare-collision}
\end{align}
The escape law is nonatomic and has full route support, while it is
concentrated on a set of Hausdorff dimension zero for the usual binary
route metric. Its gross dispersion grows as
\begin{equation}
 \sum_{j<n}D_j=\frac{L^2}{4}\log n+O(L^2).
 \label{prob:r22:eq:rare-energy}
\end{equation}
\end{theorem}
\begin{proof}
Add the binary R\'enyi entropies in the product law. The product of maximal
coordinate probabilities telescopes to $1/n$, giving
\eqref{prob:r22:eq:rare-endpoints}. For Shannon entropy,
\[
 h_1\!\left(\frac j{j+1}\right)
 =\log(j+1)-\frac j{j+1}\log j,
\]
which telescopes to \eqref{prob:r22:eq:rare-shannon}. For other orders,
\[
 h_q\!\left(\frac j{j+1}\right)
 =\frac{q\log(1+1/j)-\log(1+j^{-q})}{q-1},
\]
and $\prod_{j<n}(1+1/j)=n$, proving \eqref{prob:r22:eq:rare-all-orders}.

For $q>1$, the product in \eqref{prob:r22:eq:rare-collision} converges to a finite
positive number. For $0<q<1$,
$\sum_{j<n}\log(1+j^{-q})\sim n^{1-q}/(1-q)$, since replacing the
logarithm by its first-order term gives a lower-order sum. At $q=1$, the
difference
$\sum_{j<n}\log j/(j+1)-\tfrac12(\log n)^2$ converges: replacing
$\log j/(j+1)$ by $\log j/j$ gives an absolutely summable correction, and
the sum-integral error for $\log x/x$ converges. This gives $K_1>0$.
Euler's product for $\sinh$ \cite{DLMF} gives
$\prod_{j\ge1}(1+j^{-2})=\sinh\pi/\pi$.

The switching probabilities $1/(j+1)$ have divergent sum, so
\cref{prob:r22:thm:energy} proves nonatomicity. Their average tends to zero.
The strong law for bounded independent variables implies that the empirical
switch frequency is zero almost surely. In the metric where a first
difference at position $k$ has distance $2^{-k}$, words with at most
$\varepsilon n$ switches have cardinality
$\exp(nh_1(\varepsilon)+o(n))$. The eventual zero-frequency set therefore
has dimension at most $h_1(\varepsilon)/\log2$ for every
$\varepsilon>0$, hence zero. Passing between tracks and switch bits changes
first-difference indices by at most one. Finally,
$(1-p_j)/p_j=1/j$ and $W_{j+1}=1/2+2^{-j-2}$ in
\eqref{prob:r22:eq:energy-cancellation}, which proves \eqref{prob:r22:eq:rare-energy}.
\end{proof}

\begin{corollary}[Finite dispersion with infinite Shannon entropy]
\label{prob:r22:cor:atomic-infinite-entropy}
A member of the fixed-data infinite family has a purely atomic escape law
with infinite Shannon entropy and finite total gross dispersion.
\end{corollary}
\begin{proof}
Choose, for $j\ge2$,
\[
 1-p_j=\frac1{(j+1)(\log(j+1))^2},
\]
with any admissible first factor. Its switching probabilities are summable,
so its gross dispersion is finite and its escape law is atomic. Its Shannon
prefix entropies diverge because
$h_1(p_j)\asymp1/(j\log j)$. Tonelli's theorem applied to the sum of
coordinate self-informations identifies the entropy of the countable atomic
law with this divergent sum. All the fixed physical data in
\cref{prob:r22:thm:infinite} remain unchanged.
\end{proof}

\section{Finite-state realization and prediction}
\label{app:process_refinements}
The quadratures and changing-state construction of
Section~\ref{prob:universal} also determine the number of states needed
for stationary laws and finite polynomial predictions.

\subsection{The sharp stationary realization count}

The common-moment lower bound applies to a broader realization class than
the independent conditional sampling used above. The required observations
already force common moments when the target chain is the identity matrix.

\begin{theorem}[Optimal universal stationary realization]\label{prob:r24:thm:optimal-stationary}
Fix $n\ge2$, $r\ge1$, and a positive probability vector $\pi$ on
$\{1,\ldots,n\}$. Every $\pi$-stationary matrix $Q$ can be realized on
one fixed geometry with
\begin{equation}
 K=L(n,r)=n(\lceil r/2\rceil+1)-\one_{\{r\text{ odd}\}}
 \label{prob:r24:eq:optimal-K}
\end{equation}
blocks per row. The geometry, all masses, loads, resultants, and incoming
and outgoing spatial force moments through degree $r$ can be held fixed
as $Q$ varies. All many-time transverse polynomial moments of per-time
degree at most $r$ factor as independent moments. Every used contact has
clearance at least
\begin{equation}
 \frac{3}{64m^3(n+1)},\qquad m=\lceil r/2\rceil+1.\label{prob:r24:eq:fixed-clearance}
\end{equation}
The total material mass and first moment are one, and the explicit boundary
load and escape probability are one and $1/2$, respectively.

Moreover, $K$ is minimal among stationary physical processes on finitely
many distinct real transverse positions with a deterministic projection
onto the $n$ target states that realize every such $Q$ and have pairwise
factorization at distinct times for all transverse polynomials of degree
at most $r$. This lower bound does not assume the particular transition
formula \eqref{prob:r24:eq:physical-kernel} or the contact geometry used above.
\end{theorem}
\begin{proof}
Use fixed optimal quadratures with $\pi_j=\pi$ and $Q_j=Q$ in
\cref{prob:r24:thm:general-realization,prob:r24:prop:observations}.
Then $\rho(u)=\pi(h(u))\kappa_{h(u)}(u)$ is independent of $Q$,
and \eqref{prob:r24:eq:width-choice} gives the clearance. Zero entries
of $Q$ are permitted.

For the lower bound take $Q=I_n$. The projected label is then a random
variable $I$ that remains constant along the entire path, with law $\pi$.
Let $X_t$ be the stationary transverse-position process and let $\kappa_i$
be its one-time conditional law given $I=i$. Deterministic projection
and distinct positions make the supports of these measures disjoint.
Discard any position of zero probability.

For a polynomial $g$ of degree at most $r$, pairwise factorization gives
$\Cov(g(X_s),g(X_t))=0$ whenever $s\ne t$. Write
$A_N=N^{-1}\sum_{t=1}^Ng(X_t)$ and $b=\E g(X_1)$. Then
\begin{equation}
 \Var(A_N)=\frac{\Var(g(X_1))}{N},\qquad
 \E[A_N\mid I=i]=\int g\,d\kappa_i.\label{prob:r24:eq:conditional-lower}
\end{equation}
Conditional Jensen therefore gives
\[
 \sum_i\pi_i\left(\int g\,d\kappa_i-b\right)^2
 \le\frac{\Var(g(X_1))}{N}.
\]
Let $N\to\infty$ and apply \cref{prob:r24:thm:common-support}.
\end{proof}

The lower bound uses distinct scalar positions, deterministic decoding
and pairwise temporal moment factorization. Local force moments alone
are a weaker observation requirement.

\begin{corollary}[Rational quadratic construction]\label{prob:r24:cor:rational-quadratic}
For $n\ge1$, choose
\begin{equation}
 a_i=1+\frac{i+1}{n+1},\qquad 0\le i<n,\label{prob:r24:eq:rational-parameters}
\end{equation}
and use \eqref{prob:r24:eq:two-node-example}. The $2n$ distinct positions lie in
$(-1/4,1/4)$, have separation at least $1/[32(n+1)]$, and have common
moments $(1,0,1/64)$ through degree two. Short side
$w=1/[64(n+1)]$ gives contact clearance at least $1/[128(n+1)]$.
All coordinates, weights, and forces are rational whenever the target
probabilities are rational.
\end{corollary}
\begin{proof}
The displayed two-atom formula gives the moments. Negative nodes are
separated by $1/[8(n+1)]$. Consecutive positive nodes differ by
$1/[8(n+1)a_i a_{i+1}]\ge1/[32(n+1)]$ because $1<a_i<2$.
The negative and positive sets have a larger gap. Apply the geometric
clearance calculation in \cref{prob:r24:thm:general-realization}.
\end{proof}

\subsection{Separation at minimum quadrature complexity}
\label{prob:quadrature-resolution}

At even moment order, the cubic dependence on the order in the
separation bound is forced once there are at least three target symbols.
Two symbols permit a larger separation.

\begin{theorem}[Optimal order of quadrature separation]
\label{prob:quadrature-spacing-optimal}
Fix $d\ge2$ and $n\ge2$. Let $\Delta_{n,d}^*$ be the supremum of the
minimum union separation over $n$ positive, pairwise support-disjoint
$d$-node rules in $[-1/4,1/4]$ with the semicircle moments through
degree $2d-2$. For $n\ge3$,
\begin{equation}
 \frac{3}{16d^3(n+1)}
 \le\Delta_{n,d}^*
 \le
 \frac{\cos(\pi/(d+1))-\cos(\pi/d)}
      {4(\lceil n/2\rceil-1)}
 \le\frac{\pi^2}{nd^3}.
 \label{prob:optimal-spacing-many}
\end{equation}
For $n=2$, with $\theta_d=\pi/(2d+1)$,
\begin{equation}
 \frac{\cos\theta_d-\cos(2\theta_d)}4
 \le\Delta_{2,d}^*
 \le\frac{1-\cos(\pi/d)}4.
 \label{prob:optimal-spacing-two}
\end{equation}
Thus the respective orders are $(nd^3)^{-1}$ for $n\ge3$ and $d^{-2}$
for $n=2$. The count $nd$ is the minimum total node count.
\end{theorem}

\begin{proof}
Multiply the nodes by eight. Let $p_j$ be the monic orthogonal
polynomials of the radius-two semicircle law, with
$p_j=xp_{j-1}-p_{j-2}$. If $q$ is the monic support polynomial of a
$d$-node rule, then
\[
 \int qh\,d\mathrm{sc}_{[-2,2]}=0
 \qquad(\deg h\le d-2),
\]
because $qh$ has degree at most $2d-2$ and vanishes on the rule.
Orthogonal expansion forces
\[
 q=p_d-tp_{d-1}
\]
for one real $t$. Its nodes are therefore the eigenvalues
$\lambda_1(t)<\cdots<\lambda_d(t)$ of $J_d(t)$.
Different disjoint rules have different parameters.
This is the one-parameter quadrature description discussed in
\cite{BKR}, here obtained directly from orthogonality.

Write $\mu_1<\cdots<\mu_{d-1}$ for the eigenvalues of $J_{d-1}(0)$.
Rank-one monotonicity and strict interlacing give
\[
 \lambda_1(0)\le\lambda_1(t)<\mu_1\quad(t\ge0),\qquad
 \mu_{d-1}<\lambda_d(t)\le\lambda_d(0)\quad(t\le0).
\]
Both intervals have length
\[
 L_d=2\{\cos(\pi/(d+1))-\cos(\pi/d)\}.
\]
At least $\lceil n/2\rceil$ parameters have one sign. Their corresponding
extreme nodes lie in one interval of length $L_d$, so their minimum
separation is at most $L_d/(\lceil n/2\rceil-1)$.
Divide by eight. The inequalities
\[
 \cos(\pi/(d+1))-\cos(\pi/d)
 \le\frac{\pi^2}{d^2(d+1)},\qquad
 \lceil n/2\rceil-1\ge n/4
\]
give the final upper bound in \eqref{prob:optimal-spacing-many}.
Lemma~\ref{prob:r24:lem:spacing} gives its lower bound.

For two rules, the spectra of $J_d(1)$ and $J_d(-1)$ together are
\[
 \{2\cos(k\pi/(2d+1)):1\le k\le2d\}.
\]
Indeed, solving $p_d-p_{d-1}=0$ gives the odd indices and reflection
gives the even ones. The smallest adjacent gap occurs at an endpoint;
division by eight gives the lower bound in \eqref{prob:optimal-spacing-two}.
Each rule's smallest node lies between $-2$ and
$\mu_1=-2\cos(\pi/d)$, so the distance between the two smallest nodes
gives its upper bound. Their asymptotic constants are
$3\pi^2/32$ and $\pi^2/8$, respectively.
Finally, \cref{prob:r24:lem:support-lower} gives the minimum count $nd$.
\end{proof}

The same orders hold when node supports are unrestricted in $\R$.
The $n\ge3$ proof used no support bound. For two parameters of opposite
sign, compare $\lambda_1(t_+)$ and $\lambda_2(t_-)$: strict interlacing
places them on opposite sides of $\mu_1$, both between
$\lambda_1(0)$ and $\lambda_2(0)$, an interval of length $O(d^{-2})$.
For parameters of the same sign the preceding $O(d^{-3})$ bound applies.

In the alternating-strip geometry, a common short width cannot exceed
the minimum centre separation. The theorem therefore describes the
resolution available at minimum node count in that construction.
Rules with additional nodes and other footprint geometries are outside
this optimization. At odd moment order the Jacobi family has more
parameters, so the sign argument does not settle the corresponding
separation problem.

\subsection{Lower bounds from information retained across a row}
Conditional on the current Markov state, past and future are independent.
Their joint-probability matrix therefore factors through the state space.
Applying this separately to each deterministic current-symbol label gives
sharp predictor counts. This cut-by-cut version of the usual hidden
Markov Hankel factorization \cite{Finesso} permits changing state spaces
and time-inhomogeneous kernels.

The \emph{nonnegative rank} of a nonnegative matrix is the least inner
dimension in a factorization $M=RS$ with $R,S\ge0$. Conditioning on the
current block gives precisely such a factorization: its index is the
intermediate state through which past and future communicate.

\begin{lemma}[Escape conditioning and nonnegative factorization]\label{prob:r24:lem:cut-rank}
Consider any layered canonical force path with positive escape probability.
Let $V_j$ be its block at row $j$, and let the visible symbol be a
deterministic function of $V_j$. Remove blocks having zero conditional
probability. If row $j$ has $K_j$ remaining blocks, then for any finite
families of events $A_a$ determined by visible symbols through row $j$
and $B_b$ determined by symbols after row $j$, the matrix
\begin{equation}
 M_{ab}=\PP(A_a\cap B_b\mid\mathrm{escape})\label{prob:r24:eq:cut-matrix}
\end{equation}
has nonnegative rank at most $K_j$, and consequently ordinary rank at
most $K_j$. If all $A_a$ specify the same current symbol $c$, the bound
uses only the $K_j(c)$ blocks whose visible label is $c$.
\end{lemma}
\begin{proof}
Let $h_v$ be the probability of escape starting from block $v$. The
canonical transition to $u$ is $f_{vu}/W_v$. Since absorption prevents
escape,
\[
 h_v=\sum_u\frac{f_{vu}}{W_v}h_u.
\]
For $h_v>0$, conditioning changes the transition to
\begin{equation}
 \widehat P(v,u)=\frac{f_{vu}h_u}{W_vh_v}.\label{prob:r24:eq:doob}
\end{equation}
These probabilities sum to one and depend only on the current block.
Thus past and future are conditionally independent given $V_j$ under
the escape-conditioned law. It follows that
\begin{equation}
 M_{ab}=\sum_v
 \PP(A_a,V_j=v\mid\mathrm{escape})
 \PP(B_b\mid V_j=v,\mathrm{escape}).\label{prob:r24:eq:factorization}
\end{equation}
This is a factorization into two nonnegative matrices with inner dimension
$K_j$. Ordinary rank is no greater. If the current symbol is fixed to $c$, all
terms with another label vanish.
\end{proof}

\subsubsection{A stationary law that forces unbounded row widths}

Sample a random parameter $\Theta$ uniformly on $[0,1]$ and, conditional
on $\Theta$, let $(Y_j)$ be independent Bernoulli variables with parameter
$\Theta$. This is the binary P\'olya process, a basic exchangeable mixture;
P\'olya representations and their extensions are classical
\cite{BlackwellMacQueen}. Its finite word probabilities are
\begin{equation}
 \PP(Y_1=y_1,\ldots,Y_j=y_j)
 =\int_0^1t^k(1-t)^{j-k}\,dt
 =\frac{k!(j-k)!}{(j+1)!},\qquad k=\sum_{a=1}^jy_a.
 \label{prob:r24:eq:polya-words}
\end{equation}
In particular, it is stationary and has full support.

The obstruction can already be seen at row three. Fix the current symbol
to be zero, select preceding words $00,01,11$ and following words
$00,01,11$, and form their joint probability matrix $G$. Figure~\ref{prob:fig:polya-rank}
shows that these three pasts remain linearly distinguishable by their
future laws. Three intermediate states carrying the current label zero
are therefore necessary. Symmetry gives three more carrying label one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 every node/.style={font=\small},
 zero/.style={circle,draw=inkblue,fill=inkblue!9,thick,
              minimum size=.64cm,inner sep=2pt},
 one/.style={circle,draw=warmorange,fill=warmorange!9,thick,
             minimum size=.64cm,inner sep=2pt}]
 \node[font=\small\bfseries] at (1.2,4.45)
   {joint probabilities with $Y_3=0$};
 \node[text=quietgray] at (1.8,4.04) {future word};
 \foreach \x/\word in {.9/00,1.8/01,2.7/11}
   \node at (\x,3.7) {$\word$};
 \node[rotate=90,text=quietgray] at (-.37,2.25) {past word};
 \foreach \y/\word in {3.1/00,2.25/01,1.4/11}
   \node[anchor=east] at (.35,\y) {$\word$};
 \foreach \x/\y/\value/\shade in
   {.9/3.1/10/68,1.8/3.1/2/22,2.7/3.1/1/10,
    .9/2.25/2/22,1.8/2.25/1/10,2.7/2.25/1/10,
    .9/1.4/1/10,1.8/1.4/1/10,2.7/1.4/2/22}{
   \fill[inkblue!\shade] (\x-.4,\y-.4) rectangle (\x+.4,\y+.4);
   \node[font=\normalsize] at (\x,\y) {$\value$};
 }
 \node[font=\normalsize,text=white] at (.9,3.1) {$10$};
 \node[anchor=west] at (3.25,2.25) {$\displaystyle\times\frac1{60}$};
 \node[align=center] at (1.65,.55)
   {$\displaystyle\det G=\frac1{43200}>0$\\[3pt]
    $\displaystyle\rank G=3\le K_3(0)$};

 \draw[quietgray!40] (4.6,.1)--(4.6,4.2);
 \node[font=\small\bfseries] at (8.3,4.45)
   {the six predictor states at row three};
 \node[text=quietgray] at (8.7,3.82) {number of ones so far};
 \node[anchor=east,text=inkblue,align=right] at (6.45,3.02)
   {current\\symbol $0$};
 \foreach \x/\value in {7.2/0,8.7/1,10.2/2}
   \node[zero] at (\x,3.02) {$\value$};
 \node[anchor=east,text=warmorange,align=right] at (6.45,1.67)
   {current\\symbol $1$};
 \foreach \x/\value in {7.2/1,8.7/2,10.2/3}
   \node[one] at (\x,1.67) {$\value$};
 \draw[decorate,decoration={brace,amplitude=4pt},draw=inkblue]
   (6.82,2.52)--(10.58,2.52);
 \draw[decorate,decoration={brace,amplitude=4pt},draw=warmorange]
   (6.82,1.17)--(10.58,1.17);
 \node[align=center] at (8.3,.35)
   {$\displaystyle K_3=K_3(0)+K_3(1)\ge3+3=6$};
\end{tikzpicture}
\caption{A finite probability matrix forces physical memory. In the
binary P\'olya process, a five-letter word containing $k$ ones has
probability $k!(5-k)!/6!$. At left, each entry is the probability of one
specified past word, the current symbol zero, and one specified future
word. The resulting matrix has rank three. Conditional independence
through the current block factors it through the blocks labelled zero,
so at least three such blocks are needed. Exchanging zeros and ones gives
three more. At right are the six abstract predictor states that attain
this count, each determined by the current symbol and the number of ones
seen so far. The diagram displays states; a balanced geometric realization
is constructed after the theorem.}
\label{prob:fig:polya-rank}
\end{figure}

\begin{theorem}[Sharp predictor count for the binary P\'olya process]
\label{prob:r24:thm:polya-count}
Every layered realization of \eqref{prob:r24:eq:polya-words} as a deterministic
projection of the escape-conditioned canonical path has
\begin{equation}
 \boxed{K_j\ge2j\qquad(j\ge1).}\label{prob:r24:eq:binary-lower}
\end{equation}
The bound allows arbitrary time-inhomogeneous force kernels, footprint
shapes, and horizontal dimensions. At the level of abstract Markov
representations with a deterministic current-state output, it is attained
simultaneously at every row by the state
\begin{equation}
 H_j=(S_j,Y_j),\qquad S_j=Y_1+\cdots+Y_j.\label{prob:r24:eq:polya-state}
\end{equation}
\end{theorem}
\begin{proof}
Fix row $j$ and symbol $b\in\{0,1\}$. Put $d=j-1$. For each
$a=0,\ldots,d$, let $A_a$ specify one fixed ordered word of length $d$
with $a$ ones, followed by $Y_j=b$. For each $c=0,\ldots,d$, let $B_c$
specify one ordered word of length $d$ after row $j$ with $c$ ones.
For $j=1$, these preceding and following words are empty. The joint
probability matrix is
\begin{equation}
 G^{(b)}_{ac}=\int_0^1 t^b(1-t)^{1-b}
    \bigl[t^a(1-t)^{d-a}\bigr]
    \bigl[t^c(1-t)^{d-c}\bigr]dt.\label{prob:r24:eq:polya-gram}
\end{equation}
This is the Gram matrix of the $j$ linearly independent Bernstein-basis
polynomials $t^a(1-t)^{d-a}$ in the strictly positive weight
$t^b(1-t)^{1-b}$ on $(0,1)$. Every nonzero linear combination is a
nonzero polynomial and has a strictly positive squared integral. Thus
$G^{(b)}$ is positive definite and has rank $j$.
By \cref{prob:r24:lem:cut-rank}, row $j$ must have at least $j$ blocks labelled
zero and at least $j$ labelled one. This proves \eqref{prob:r24:eq:binary-lower}.

For attainment as an abstract Markov representation, the count $S_j$ is
uniform on $\{0,\ldots,j\}$, since \eqref{prob:r24:eq:polya-words} gives
$\binom jk k!(j-k)!/(j+1)!=1/(j+1)$. By exchangeability,
\begin{align}
 \pi_j(k,1)&=\frac{k}{j(j+1)}\quad(1\le k\le j),\label{prob:r24:eq:polya-rho}\\
 \pi_j(k,0)&=\frac{j-k}{j(j+1)}\quad(0\le k<j).\nonumber
\end{align}
There are $2j$ positive states. Bayes' rule in the integral
\eqref{prob:r24:eq:polya-words} gives
\begin{equation}
 Q_j((k,b),(k+1,1))=\frac{k+1}{j+2},\qquad
 Q_j((k,b),(k,0))=\frac{j-k+1}{j+2}.
 \label{prob:r24:eq:polya-kernel}
\end{equation}
Multiplication of these probabilities gives \eqref{prob:r24:eq:polya-words}, or
equivalently the beta posterior gives the same conditional next-symbol
law for every history. Projection onto the second component recovers
$Y_j$, proving simultaneous attainment of the abstract count.
\end{proof}

Thus even time-inhomogeneous realizations require unbounded row widths.
The count concerns deterministic symbols read from current blocks;
transition outputs define a different realization problem.

\begin{corollary}[A balanced realization with linear width and quadratic observations]
\label{prob:r24:cor:polya-balanced}
The binary P\'olya process has a rational balanced realization with 
$4j$ blocks at row $j$ and all the mass and boundary properties in
\cref{prob:r24:thm:general-realization}. All many-time transverse polynomial moments
of per-time degree at most two agree with independent variables of mean
zero and second moment $1/64$. Every contact between rows $j$ and $j+1$
has clearance at least
\begin{equation}
 \frac{1}{128(2j+3)}.\label{prob:r24:eq:polya-clearance}
\end{equation}
Within unit-square stacks of parallel rectangles in each row, the orders
$K_j=O(j)$ and clearance $\Omega(j^{-1})$ are simultaneously optimal up
to constants.
\end{corollary}
\begin{proof}
Apply \cref{prob:r24:cor:rational-quadratic} to the $n_j=2j$ states in
\eqref{prob:r24:eq:polya-state} and use \eqref{prob:r24:eq:polya-rho}--\eqref{prob:r24:eq:polya-kernel}
in \cref{prob:r24:thm:general-realization}. The short side is
$w_j=1/[64(2j+1)]$, giving \eqref{prob:r24:eq:polya-clearance}.

For the order lower bounds, \cref{prob:r24:thm:polya-count} gives $K_j\ge2j$.
If every used contact at a row has clearance at least $\eta$, each visited
rectangle has short side at least $2\eta$. Parallel long-side-one
rectangles fitting in a unit square have total short side at most one.
Hence $2\eta K_j\le1$, which gives $\eta\le1/(4j)$.
\end{proof}

\begin{corollary}[A continuum of decoded parameters with independent empirical coordinate laws]
\label{prob:r24:cor:polya-iid}
In the P\'olya realization choose moment orders $r_j=j$ and optimal
quadratures. Then $K_j=O(j^2)$, the chosen short sides and contact
clearances are bounded below by a positive constant times $j^{-4}$,
and \eqref{prob:r24:eq:window-weak}--\eqref{prob:r24:eq:empirical-weak} hold. The decoded
symbols satisfy
\begin{equation}
 \frac1N\sum_{j=1}^NY_j\longrightarrow\Theta
 \quad\text{almost surely},\qquad
 \Theta\sim\operatorname{Uniform}[0,1],\label{prob:r24:eq:latent-parameter}
\end{equation}
while $\Cov(Y_s,Y_t)=1/12$ at every pair of distinct times.
\end{corollary}
\begin{proof}
Use $n_j=2j$, $r_j=j$ in \eqref{prob:r24:eq:universal-width} and
\eqref{prob:r24:eq:width-choice}. Both $n_j$ and $m_j$ grow linearly, so $K_j$
grows quadratically and $w_j$ has order $j^{-4}$. The conditional
independence and common-moment argument in \cref{prob:r24:thm:asymptotic-iid}
applies to any target Markov representation, including
\eqref{prob:r24:eq:polya-state}. Conditional on $\Theta$, the strong law for
Bernoulli variables proves \eqref{prob:r24:eq:latent-parameter}. Also
$\E Y_sY_t=\E\Theta^2=1/3$ and $\E Y_s=1/2$, so the covariance is
$1/3-1/4=1/12$.
\end{proof}

\subsubsection{The polynomial hierarchy for larger alphabets}

Let $\Delta_{q-1}=\{\theta\in[0,1]^q:\sum_i\theta_i=1\}$.
Choose a probability measure $\zeta$ with full support on this simplex,
and conditional on $\Theta\sim\zeta$ draw the symbols independently
with probabilities $\Theta$. Thus
\begin{equation}
 \PP(Y_1=y_1,\ldots,Y_j=y_j)
 =M(k):=\int_{\Delta_{q-1}}\theta_1^{k_1}\cdots\theta_q^{k_q}
                       \,d\zeta(\theta),\label{prob:r24:eq:multitype-words}
\end{equation}
where $k_i$ counts occurrences of symbol $i$. Full support makes every
finite word probability positive.

\begin{theorem}[Predictor counts for full-support mixtures]
\label{prob:r24:thm:q-count}
For the law \eqref{prob:r24:eq:multitype-words}, every layered canonical realization
with deterministic current-block outputs satisfies
\begin{equation}
 \boxed{K_j\ge q\binom{j+q-2}{q-1}.}\label{prob:r24:eq:q-lower}
\end{equation}
An abstract Markov representation attains this count at every row by
retaining the count vector and the current symbol. Consequently, applying
the quadratic construction gives a balanced realization with 
\begin{equation}
 2q\binom{j+q-2}{q-1}\label{prob:r24:eq:q-upper}
\end{equation}
blocks per row and fixed quadratic temporal moments. For fixed $q$ its
row width has order $j^{q-1}$ and its contact clearance can be chosen of
order $j^{-(q-1)}$. These orders are sharp in the unit-square parallel-
rectangle class described in \cref{prob:r24:cor:polya-balanced}.
\end{theorem}
\begin{proof}
Fix a current symbol $i$ and set $d=j-1$. Take one representative word
for each count vector $\alpha\in\N_0^q$ with $|\alpha|=d$ before the
current symbol, and one for each vector $\beta$ after it. The resulting
joint matrix has entries
\begin{equation}
 G^{(i)}_{\alpha\beta}
 =\int_{\Delta_{q-1}}\theta_i\theta^\alpha\theta^\beta
       \,d\zeta(\theta).\label{prob:r24:eq:q-gram}
\end{equation}
The homogeneous monomials $\theta^\alpha$ with $|\alpha|=d$ are
linearly independent on the simplex. Indeed, a homogeneous polynomial
vanishing on its interior vanishes on the positive orthant by rescaling
$x$ to $x/(\sum_i x_i)$, so it is the zero polynomial. A nonzero such
polynomial has a nonzero value at an interior point, and remains bounded
away from zero on a relatively open neighbourhood where $\theta_i>0$.
Full support of $\zeta$ makes its squared integral in
\eqref{prob:r24:eq:q-gram} positive. Hence $G^{(i)}$ has rank
$\binom{d+q-1}{q-1}$. Sum the label-refined bound in
\cref{prob:r24:lem:cut-rank} over the $q$ labels.

For attainment in the abstract class, use states $(k,i)$ with $|k|=j$
and $k_i>0$. There are 
$q\binom{j+q-2}{q-1}$ such states. Their probabilities and transitions are
\begin{align}
 \pi_j(k,i)&=\binom{j}{k_1,\ldots,k_q}M(k)\frac{k_i}{j},\label{prob:r24:eq:q-rho}\\
 Q_j((k,i),(k+e_b,b))&=\frac{M(k+e_b)}{M(k)}.
 \label{prob:r24:eq:q-transition}
\end{align}
The first formula follows by exchangeability within a fixed count vector.
The second is the conditional next-symbol probability given the count
vector, by \eqref{prob:r24:eq:multitype-words}. It is stochastic because
$\sum_bM(k+e_b)=M(k)$. These formulas realize the original word law.
Applying \cref{prob:r24:cor:rational-quadratic} and
\cref{prob:r24:thm:general-realization} gives \eqref{prob:r24:eq:q-upper}; rationality of
the forces is asserted only when the probabilities in
\eqref{prob:r24:eq:q-rho}--\eqref{prob:r24:eq:q-transition} are rational.

For fixed $q$, the state count is a polynomial in $j$ of degree $q-1$.
The short side $1/[64(n_j+1)]$ gives clearance of the reciprocal order.
The lower bound \eqref{prob:r24:eq:q-lower} and the packing inequality
$2\eta K_j\le1$ prove sharpness of the orders in the specified class.
\end{proof}

For the uniform measure on $\Delta_{q-1}$,
\[
 M(k)=\frac{(q-1)!\prod_i k_i!}{(j+q-1)!},\qquad
 Q_j((k,i),(k+e_b,b))=\frac{k_b+1}{j+q}.
\]
Thus every probability and force in the quadratic construction is
rational. The minimum abstract predictor counts are
$2j$, $3j(j+1)/2$, and $2j(j+1)(j+2)/3$ for $q=2,3,4$.

\subsection{Prescribing the invariant data of a lifted boundary}
\label{prob:process-invariant-data}

The overlap invariant $\mathcal I_\lambda$ of
Section~\ref{bd:v:main-theorem-exact-vector-boundary-classification}
can retain an arbitrary prescribed process, even when its conditional
mean is zero. For this purpose we use additional quadrature nodes and
make their nonzero ordered differences distinct.

\begin{lemma}[Common moments with distinct node differences]
\label{prob:distinct-difference-quadratures}
For any $n\ge1$ and $r\ge2$, there are $n$ positive $(r+1)$-node
probability measures in $(-1/4,1/4)$ with the semicircle moments through
degree $r$, whose combined node set has distinct nonzero ordered
differences:
\[
 u-v=u'-v'\ne0\quad\Longrightarrow\quad(u,v)=(u',v').
\]
All nodes and weights may be rational.
\end{lemma}

\begin{proof}
Start with the positive $(r+1)$-node Gaussian rule. For nodes
$u_0,\ldots,u_r$ near its nodes, solve
\[
 \sum_{k=0}^rw_ku_k^a=\int x^a\,d\scm(x),\qquad0\le a\le r.
\]
The Vandermonde matrix is invertible, and the weights remain positive
on an open neighbourhood of the original nodes. Choose one tuple
independently for each of the $n$ measures. Excluding collisions and
the finitely many proper hyperplanes
$u-v=u'-v'$ for distinct ordered pairs leaves a nonempty open set.
This gives the required nodes and positive weights. Rational tuples
are dense in that open set; the moment vector is rational, so solving
the rational Vandermonde systems gives rational weights.
\end{proof}

\begin{theorem}[Prescribed translation-invariant boundary data]
\label{prob:invariant-process-quotient}
Let $Y$ have any law $\nu$ on a finite-alphabet sequence space, and let
$r_j\ge2$. There is a unit-square realization with positive masses,
material mass and vertical material moment one, root load two,
boundary load one and arbitrarily small positive gross energy such that,
under escape,
\[
 X_\infty=0,\qquad
 \mathcal T_X=\sigma(Y),\qquad
 \mathcal I_\lambda=\sigma(Y),\qquad
 \E[Z_\infty\mid\mathcal I_\lambda]=0,
 \quad \lambda=\mathcal L(Z_\infty).
\]
The invariant equality uses the continuous boundary code to regard $Y$
as a function of $Z_\infty$. The lifted law is nonatomic with compact
support of Hausdorff dimension zero.

Row $j$ uses $n_j(r_j+1)$ nodes, where $n_j$ is the number of positive
target prefixes. The rescaled coordinates have the prescribed
semicircle moments. Every used contact has positive clearance.
Under independent Gaussian coordinate noise of any fixed positive
variance, the posterior law of this whole invariant quotient is
equivalent to $\nu$.
\end{theorem}

\begin{proof}
Use \cref{prob:distinct-difference-quadratures} for the prefix states
at each row, and apply the scaled construction in the proof of
\cref{prob:finite-energy-universal}. Let $\mathcal U_j$ be the resulting
row alphabet, let
\[
 D_j=\{u-v:u,v\in\mathcal U_j\},
\]
and let $\gamma_j>0$ be the minimum separation between distinct members
of $D_j$. In the choice of scales impose
\begin{equation}
 4M\sum_{\ell>j}\alpha_\ell<\alpha_j\gamma_j,\qquad M=1/4,
 \label{prob:difference-code}
\end{equation}
as well as the small-energy and Hausdorff-dimension bounds used in
\cref{prob:compact-process-code}. The same recursion satisfies all of
them. In particular the endpoint code has a continuous inverse.

\textit{Which translations can have positive overlap?}
Condition \eqref{prob:difference-code} makes
\[
 (d_j)\longmapsto\sum_j\alpha_jd_je_j,\qquad d_j\in D_j,
\]
injective: at the first difference, the leading norm is at least
$\alpha_j\gamma_j$, while all later differences contribute less.
Thus every fixed translation $t$ determines at most one
coordinate-difference pattern.

If that pattern has infinitely many nonzero entries, each changed row
forces one particular original node, because its nonzero ordered
difference is unique. Conditional on $Y$, the quadrature choices are
independent, and each atom has weight at most $15/16$, as proved in
\cref{prob:compact-process-code}. The probability of satisfying the
constraints at any $m$ changed rows is at most $(15/16)^m$.
Hence the set of endpoints that can translate by $t$ into the code
image has measure zero.

Every positive overlap therefore changes only finitely many row
coordinates. Restrict both endpoints to valid prefix paths. Their
sufficiently late coordinates agree and decode the same arbitrarily
long target prefixes, so they have the same $Y$. Every function of
$Y$ is consequently invariant under all translation overlaps:
$\sigma(Y)\subseteq\mathcal I_\lambda$.

\textit{Which functions remain invariant?}
Fix a row $j$, a positive prefix $h$, and two quadrature nodes $u,v$
assigned to $h$. Replacing $V_j=u$ by $v$ while leaving all other
coordinates unchanged preserves the target path and translates the
endpoint by $\alpha_j(v-u)e_j$. The pushforward of the path measure
restricted to $\{H_j=h,V_j=u\}$ is the measure restricted to
$\{H_j=h,V_j=v\}$ multiplied by
$\kappa_{j,h}(u)/\kappa_{j,h}(v)>0$.
Thus this swap defines a nonsingular partial translation with positive
common submeasure.

An invariant function must agree under every such swap. There are
countably many swaps, so their null exceptions can be removed together.
Given $Y=y$, pull the function back through the Borel inverse of the
endpoint code. It is unchanged by modifying finitely many independent
quadrature coordinates. Integrating the first $N$ coordinates shows
that it is measurable with respect to $Y$ and the coordinates after
row $N$, for every $N$. Conditional product zero--one then makes it a
function of $Y$. This proves
$\mathcal I_\lambda\subseteq\sigma(Y)$.

Conditional centring gives the remaining mean identity.
Compactness, nonatomicity and zero Hausdorff dimension follow from the
proof of \cref{prob:compact-process-code}; the Gaussian conclusion is
\cref{prob:gaussian-universal-posterior}.
\end{proof}

Every initial symbol belongs to the invariant data.
The identification is an equality of completed measurable sigma-fields;
no realization of the process shift as a translation action is asserted.
The extra-node count in this theorem is distinct from the minimum count
in \cref{prob:r24:thm:common-support}.

\section{What force observations determine}\label{prob:observations}
Recovering routes from force averages is an inverse problem. We construct
families with fixed observations and varying transition laws, then identify
observations that determine the law. Equally spaced coordinates trade a
larger state count for greater clearance than the quadratures of
Section~\ref{prob:universal}.

\subsection{Stationary boundary laws with positive contact clearance}
Fix an integer $k\ge2$ and $w>0$, and set
\begin{equation}
 t_i=w\left(i-\frac{k-1}{2}\right),\qquad 0\le i<k.\label{prob:r23:eq:coordinates}
\end{equation}
Each row contains $k$ congruent $kw\times w$ rectangles. At odd rows their
centres are $(t_i,0)$ and their long axes are vertical; at even rows their
centres are $(0,t_i)$ and their long axes are horizontal. The root has the
same rectangular footprint, centred at zero with horizontal long axis.
Every successive pair of blocks meets in a square of side $w$, and its
centre-line crossing has clearance $w/2$.

Set the root mass to $1/2$. For row $j\ge1$, prescribe total material mass
$a_j=2^{-j-1}$, equally divided among the $k$ blocks. Write
\begin{equation}
 T_j=\sum_{s\ge j}a_s=2^{-j},\qquad R_j=1+T_j.\label{prob:r23:eq:infinite-loads}
\end{equation}
The added one in $R_j$ is the prescribed boundary load $E=1$. Thus the root
load is two and each block in row $j$ has load $R_j/k$. In row-height units,
\begin{equation}
 \frac12+\sum_{j\ge1}a_j=1,\qquad
 \sum_{j\ge1}ja_j=1.\label{prob:r23:eq:mass-moment}
\end{equation}
The horizontal support is bounded for fixed $k,w$.

\begin{theorem}[Balanced realization of a stationary kernel]\label{prob:r23:thm:kernel-realization}
Let $P$ be a nonnegative doubly stochastic $k\times k$ matrix such that
\begin{equation}
 Pt=0,\qquad P^{\mathsf T}t=0.\label{prob:r23:eq:first-moment-kernel}
\end{equation}
There is a balanced stack on the fixed geometry and masses above such that
every block resultant is its centre and the escape probability is $1/2$.
Conditional on escape, its successive block labels form the stationary
Markov chain with uniform initial distribution and transition matrix $P$.
All contacts have clearance at least $w/2$.
\end{theorem}
\begin{proof}
At each centre-line crossing put
\begin{equation}
 f_{i\ell}^{(j)}=\frac{R_{j+1}}{k}P_{i\ell}
 \quad\text{at}\quad y_{i\ell}^{(j)}=c_{j,i}+c_{j+1,\ell}.
 \label{prob:r23:eq:infinite-plank-force}
\end{equation}
Doubly stochasticity gives row and column flow $1/k$; $Pt=P^{\mathsf T}t=0$
centres both conditional contact measures. The root sends $R_1/k$ at
each first-row centre, with mean zero. Thus
Lemma~\ref{prob:centred-routing-masses} gives the stated masses, escape
probability and conditioned kernel. The crossings have clearance $w/2$.
\end{proof}

A sequence of matrices $P_j$ satisfying the same conditions gives an
inhomogeneous chain with uniform one-time marginals.

\subsubsection{Every finite stationary Markov chain}

The two-sided centring condition can be enforced for an arbitrary transition
matrix by duplicating each state at opposite positions. This also permits
nonuniform stationary distributions.

\begin{theorem}[Universal finite-state realization]\label{prob:r23:thm:universal-markov}
Let $Q$ be a stochastic matrix on $n$ states and let $\pi$ be a strictly
positive stationary probability vector. A fixed stack with $2n$ congruent
rectangles per row, material mass one, vertical material first moment one,
and prescribed boundary load one has the following properties. Conditional
on escape, its physical-state process is the $Q$-chain together with an
independent sequence of fair signs. Projection onto the original state
labels gives the stationary $Q$-law.

For fixed $\pi$, the geometry, masses, loads, and resultants can be held
fixed for every $\pi$-stationary matrix $Q$. All used contacts have a fixed
positive clearance. After scaling, every footprint lies in the unit
horizontal square. Zero entries of $Q$, including periodic and reducible
chains, are permitted; all physical block masses remain positive.
\end{theorem}
\begin{proof}
Pair the $2n$ equally spaced coordinates into opposite positions
$t_{i,s}=sb_i$, and set
\begin{equation}
 \rho_{i,s}=\frac{\pi_i}{2},\qquad
 P_{(i,s),(j,t)}=\frac{Q_{ij}}2.\label{prob:r23:eq:stationary-lift}
\end{equation}
Then $\rho P=\rho$, and cancellation within each pair gives
\begin{equation}
 \sum_vP_{uv}t_v=0,\qquad
 \sum_u\rho_uP_{uv}t_u=0,\qquad
 \sum_u\rho_ut_u=0.\label{prob:r23:eq:weighted-centering}
\end{equation}
Use mass $a_j\rho_u$, load $R_j\rho_u$ and crossing force
$R_{j+1}\rho_uP_{uv}$, with root forces $R_1\rho_u$ at first-row
centres. The displayed means verify
Lemma~\ref{prob:centred-routing-masses}. It gives all balance and
material claims and the escape-conditioned law, whose word probabilities are
\[
 2^{-\ell}\pi_{i_1}\prod_{h<\ell}Q_{i_hi_{h+1}}.
\]
Thus the signs are independent and fair, and fixed $\pi$ fixes all block
data. With $w=1/(2n)$, the length-one rectangles tile the unit square
and their crossings have clearance $1/(4n)$; for general $w$ it is $w/2$.
\end{proof}

The fair sign is independent of the entire projected path, so the physical
word entropy of length $\ell$ is its projected word entropy plus
$\ell\log2$ at every R\'enyi order. The construction places no reversibility
or mixing restriction on the prescribed chain.

\begin{corollary}[Finite hidden Markov laws]\label{prob:r23:cor:hidden-markov}
Every stationary finite-state hidden Markov model with a finite emission
alphabet is the coordinate-wise projection of an escape-conditioned
canonical force law in a balanced stack contained in the unit horizontal
square. The stack has material mass one, vertical material first moment one,
and a prescribed unit boundary load. It uses at most twice the product of
the hidden-state count and the alphabet size in each row.
\end{corollary}
\begin{proof}
For hidden transition $Q$, stationary law $\pi$ and emission probabilities
$e_i(a)$, discard zero-weight pairs and use joint states $(i,a)$ with
weights $\pi_i e_i(a)$ and transition $Q_{ij}e_j(b)$ to $(j,b)$.
These weights are stationary and projection to $a$ gives the prescribed
law. Apply \cref{prob:r23:thm:universal-markov}.
\end{proof}

\begin{corollary}[Matching of finite stationary windows]\label{prob:r23:cor:stationary-density}
Let $\mu$ be any stationary law on a finite alphabet. For every $\ell\ge1$,
a balanced stack contained in the unit horizontal square has a coordinate-wise
observed boundary law whose word probabilities through length $\ell$ agree
with $\mu$. Consequently, such observed boundary laws are weakly
dense in all stationary laws on that alphabet. Every approximating stack
has the same material mass, vertical first moment, and boundary load as
in \cref{prob:r23:thm:universal-markov}.
\end{corollary}
\begin{proof}
For $\ell\ge2$, use positive-probability words $v$ of length $m=\ell-1$
as states, with weights $\mu(v)$. Shift left and append $a$ with probability
$\mu(va)/\mu(v)$. Stationarity follows from $\sum_b\mu(bv)=\mu(v)$.
Reading the first letter gives length-$\ell$ word probability $\mu(va)$,
and shorter probabilities follow by marginalization. For $\ell=1$ use
independent letters. Apply \cref{prob:r23:thm:universal-markov}; agreement
on every fixed cylinder implies weak convergence on the compact sequence
space.
\end{proof}

The approximating stack and its clearance may change with the window
length. Section~\ref{prob:universal} realizes an entire prescribed law
in one stack with changing row widths.

\begin{proposition}[Finite completion and its moment cost]\label{prob:r23:prop:completion}
For every $n\ge1$, the first $n$ rows of either preceding plank construction admit
a finite self-weight completion which preserves all their entering and
outgoing contact measures and all internal transitions. Keep row $n+1$
in its original geometry, give its block $u$ mass
\begin{equation}
 B_n\rho_u,\qquad B_n=R_{n+1}=1+2^{-n-1},\label{prob:r23:eq:completion-mass}
\end{equation}
where $\rho$ is the stationary physical-state law, and remove all higher
blocks. In the uniform case this mass is $B_n/k$. The completed stack has
root load two.
Any self-weight completion preserving that root load and the first $n$ rows'
masses must place total mass $B_n$ above the cut, whose vertical first moment
is at least $(n+1)B_n$.
\end{proposition}
\begin{proof}
This is \cref{prob:r24:prop:completion}: make row $n+1$ terminal,
with mass equal to each centred entering load. Root force balance fixes
the remaining total mass $B_n$, all at height at least $n+1$.
\end{proof}

\subsection{Arbitrary finite moment constraints and nonreversible laws}

Let $J=\one\one^{\mathsf T}$ and let $V$ be the $k\times(r+1)$ matrix
\begin{equation}
 V_{ia}=t_i^a,\qquad 0\le a\le r.\label{prob:r23:eq:vandermonde}
\end{equation}
Here $r\ge1$ and the $t_i$ are the distinct centred coordinates in
\eqref{prob:r23:eq:coordinates}. The matrix $J/k$ gives independent uniform labels.
The two-sided moment conditions are
\begin{equation}
 (P-J/k)V=0,\qquad (P-J/k)^{\mathsf T}V=0.\label{prob:r23:eq:moment-constraints}
\end{equation}
The constant column enforces both stochasticity conditions. The degree-one
column enforces torque through \eqref{prob:r23:eq:first-moment-kernel}.

For a block, its \emph{unlabelled incoming spatial measure} records force
as a function of contact position, with the identities of lower blocks
summed out. Its outgoing spatial measure is defined in the same way; when
specified, the absorbed mass is included as an atom at the block centre.
A moment of total degree at most $r$ is the integral of a polynomial in the
two horizontal contact coordinates of total degree at most $r$.

\begin{proposition}[The space of two-sided moment perturbations]\label{prob:r23:prop:moment-space}
Suppose $k\ge r+1$, and let the columns of $U$ form a basis of
$\ker V^{\mathsf T}$. Every real solution of \eqref{prob:r23:eq:moment-constraints}
has the form
\begin{equation}
 P=J/k+UCU^{\mathsf T},\qquad C\in\R^{s\times s},\quad s=k-r-1.
 \label{prob:r23:eq:moment-space}
\end{equation}
The affine space has dimension $s^2$; nonnegativity cuts out its stochastic
matrices. If $k\le r+2$, every such stochastic matrix is symmetric.
If $k=r+3$, strictly positive nonreversible examples exist. Thus $r+3$ is
the minimum number of states for nonreversibility within this uniform,
two-sided degree-$r$ moment class.
\end{proposition}
\begin{proof}
Write $E=P-J/k$. The condition $E^{\mathsf T}V=0$ puts the columns of $E$
in $\ker V^{\mathsf T}$, and $EV=0$ does the same for its rows. This is
equivalent to $E=UCU^{\mathsf T}$; uniqueness of $C$ follows by multiplication
with a left inverse of $U$ and its transpose. The Vandermonde rank is $r+1$.
When $s=0$ there is no perturbation, and when $s=1$ every perturbation is a
scalar multiple of $uu^{\mathsf T}$, hence symmetric. If $k<r+1$, the
polynomial columns span $\R^k$, giving the same zero-perturbation conclusion.
When $s\ge2$, two independent null vectors give a nonzero skew-symmetric
perturbation. A sufficiently small multiple preserves strict positivity.
For uniform stationary distribution, reversibility is precisely symmetry.
\end{proof}

\subsubsection{Prescribed dynamics with fixed finite moments}

The following residue classes give disjoint common-moment distributions
on an equally spaced grid.

\begin{lemma}[An explicit Tverberg partition of the moment curve]\label{prob:r23:lem:moment-partition}
Let $n\ge1$, $r\ge1$, $D=(n-1)(r+1)$, and $K=D+1$. Define positive
integer coefficients $h_u$ by
\begin{equation}
 F(z)=(1+z+\cdots+z^{n-1})^{r+1}=\sum_{u=0}^{D}h_uz^u.
 \label{prob:r23:eq:partition-polynomial}
\end{equation}
For $i=0,\ldots,n-1$, put
\begin{equation}
 \kappa_i(u)=\begin{cases}h_u/n^r,&u\equiv i\pmod n,\\0,&\text{otherwise}.
 \end{cases}\qquad
 t_u=w(u-D/2).\label{prob:r23:eq:residue-measures}
\end{equation}
These are probability measures with disjoint supports and the same moments
$b_a=\sum_u\kappa_i(u)t_u^a$ for every $0\le a\le r$. In particular,
$b_0=1$ and $b_1=0$. Thus the residue classes partition the $K$ points
$(t_u,t_u^2,\ldots,t_u^r)$ on the moment curve into $n$ sets whose convex
hulls contain the common point $(b_1,\ldots,b_r)$.
\end{lemma}
\begin{proof}
The assertion is immediate for $n=1$. At every nontrivial $n$th root of
unity $\zeta$, the polynomial $F$ has a zero of order $r+1$. Hence, for
$0\le a\le r$,
\[
 0=\left.(z\,d/dz)^aF(z)\right|_{z=\zeta}
   =\sum_{u=0}^{D}h_uu^a\zeta^u.
\]
Group this sum by residues modulo $n$. Its vanishing at every nontrivial
character says that the discrete Fourier transform of the vector
$(\sum_{u\equiv i}h_uu^a)_i$ is supported only at the trivial character.
Fourier inversion makes this vector constant. For $a=0$, its entries sum
to $F(1)=n^{r+1}$, so each entry equals $n^r$. Dividing by $n^r$ gives
probability measures and equal raw moments through degree $r$. Translating
and scaling the coordinates preserves these equalities. Finally,
$h_u=h_{D-u}$, so their common mean is the mean of their uniform mixture,
namely zero in the centred coordinates. Positivity follows directly by
expanding the power in \eqref{prob:r23:eq:partition-polynomial}.
\end{proof}

The count $K=(n-1)(r+1)+1$ is Tverberg's threshold in $\R^r$
\cite{Tverberg}. The explicit partition and weights here trade the
optimized support count for equal spacing.

\begin{theorem}[Universal realization with fixed degree-$r$ moments]\label{prob:r23:thm:moment-universality}
Let $Q$ be an $n$-state stochastic matrix with positive stationary
probability vector $\pi$, and let $r\ge1$. A balanced infinite plank stack
with $K=(n-1)(r+1)+1$ blocks in every row realizes the stationary $Q$-chain
as a coordinate-wise projection of its escape-conditioned canonical path.
It has material mass one, vertical material first moment one, root load
two, and an explicit unit boundary load. It fits inside the unit horizontal
square with contact clearance $1/(2K)$.

For fixed $n,r,\pi$, changing $Q$ among all matrices satisfying $\pi Q=\pi$
preserves the geometry, every block mass, load and resultant, and every
incoming and outgoing spatial force moment of total degree at most $r$.
If $U_j$ denotes the physical label at time $j$, then for every set of
distinct times $j_1<\cdots<j_s$ and polynomials $g_a$ of degree at most $r$,
\begin{equation}
 \E\prod_{a=1}^{s}g_a(t_{U_{j_a}})
 =\prod_{a=1}^{s}\sum_u\rho_ug_a(t_u),
 \label{prob:r23:eq:universal-temporal-moments}
\end{equation}
where the physical stationary law $\rho$ is also independent of $Q$.
Zero transition probabilities, reducibility, and periodicity are permitted.
\end{theorem}
\begin{proof}
Use \cref{prob:r23:lem:moment-partition}, write $\ell(u)=u\bmod n$, and set
\begin{equation}
 \rho_u=\pi_{\ell(u)}\kappa_{\ell(u)}(u),\qquad
 P_{uv}=Q_{\ell(u),\ell(v)}\kappa_{\ell(v)}(v).
 \label{prob:r23:eq:moment-universal-kernel}
\end{equation}
These are the refined kernel and marginal of
\cref{prob:r24:lem:two-sided}. In particular,
\begin{align}
 \sum_vP_{uv}t_v^a&=b_a,
 &\sum_u\rho_uP_{uv}t_u^a&=\rho_vb_a,
 &\sum_u\rho_ut_u^a&=b_a.\label{prob:r23:eq:weighted-moments}
\end{align}
The degree-one identities permit the crossing construction in
\cref{prob:r23:thm:universal-markov}; all $\rho_u$ are positive.
With $w=1/K$, the rectangles tile the unit square with clearance $1/(2K)$.

At each fixed block, one contact coordinate is fixed and the other has
the common forward or backward moments above. Since $\pi$ is fixed,
absolute force scales and absorption are fixed too. This proves local
moment invariance. Conditional on the target chain, the refined positions
are independent with laws $\kappa_{I_j}$, giving the projected law and
\eqref{prob:r23:eq:universal-temporal-moments}.
\end{proof}

For $n=3,r=2$, the coefficients are
\[
 (h_0,\ldots,h_6)=(1,3,6,7,6,3,1).
\]
Partition their indices modulo three and divide the coefficients by nine.
The three measures on $t_u=w(u-3)$ have common mean zero and common second
moment $2w^2$. Seven plank columns therefore encode any stationary
three-state chain while all the stated quadratic observations remain
fixed. Applying \cref{prob:r23:thm:moment-universality} to the joint-state reduction
in \cref{prob:r23:cor:hidden-markov} gives the corresponding statement for every
finite-state hidden Markov law at each prescribed moment order.

\subsubsection{An explicit rank-two family}

Set $k=r+3$ and $n=r+1$. Define vectors indexed by $0,\ldots,n+1$ by
\begin{align}
 u_i&=(-1)^i\binom ni\quad(0\le i\le n),&u_{n+1}&=0,\\
 v_0&=0,&v_i&=(-1)^{i-1}\binom n{i-1}\quad(1\le i\le n+1).
 \label{prob:r23:eq:finite-differences}
\end{align}
For equally spaced $t_i$, the order-$n$ finite-difference identity gives
$u^{\mathsf T}V=v^{\mathsf T}V=0$. The two vectors are independent.
Define
\begin{equation}
 A=\frac{uv^{\mathsf T}-vu^{\mathsf T}}
 {\max_{i,j}|u_iv_j-v_iu_j|},\qquad
 P_\theta=\frac{J+\theta A}{k},\quad -1<\theta<1.
 \label{prob:r23:eq:theta-family}
\end{equation}
Then $A$ is skew-symmetric of rank two, $AV=0$, and
$\max_{i,j}|A_{ij}|=1$. Every $P_\theta$ is strictly positive, satisfies
\eqref{prob:r23:eq:moment-constraints}, and obeys
\begin{equation}
 P_{-\theta}=P_\theta^{\mathsf T}.\label{prob:r23:eq:theta-reversal}
\end{equation}

\begin{theorem}[Local force moments and all-time polynomial moments]\label{prob:r23:thm:moment-invisibility}
Fix $r\ge1$ and use \eqref{prob:r23:eq:theta-family} in \cref{prob:r23:thm:kernel-realization}.
The geometry, material distribution, entering loads, and resultants are
independent of $\theta$. At every block, all unlabelled incoming and outgoing
spatial force moments of total degree at most $r$ are also independent of
$\theta$, with or without the fixed absorbed mass atom.

Let $X_j=t_{I_j}$ be the short-axis coordinate of the block label at row $j$,
under the escape-conditioned stationary law $\nu_\theta$. For any distinct
times $j_1<\cdots<j_\ell$ and any polynomials $g_1,\ldots,g_\ell$ of degrees
at most $r$,
\begin{equation}
 \E_{\nu_\theta}\prod_{s=1}^{\ell}g_s(X_{j_s})
 =\prod_{s=1}^{\ell}\left(\frac1k\sum_{i=0}^{k-1}g_s(t_i)\right).
 \label{prob:r23:eq:all-time-moments}
\end{equation}
Thus these moments agree with those of independent uniform labels for an
arbitrary number of observation times.
\end{theorem}
\begin{proof}
At a fixed block, every spatial monomial of total degree at most $r$
reduces to an entry of $P_\theta V$ or $P_\theta^{\mathsf T}V$.
Both equal the uniform moment matrix; force scales and absorption are fixed.

For a degree-$r$ polynomial $g$, the same identity gives
$P_\theta g=\bar g\one$, hence $P_\theta^h g=\bar g\one$ for $h\ge1$.
Condition successively at the last selected time to factor the temporal
expectation.
\end{proof}

The degree restriction in \eqref{prob:r23:eq:all-time-moments} applies to each
single-time polynomial. Indicators of individual labels require degree
$k-1=r+2$ on this alphabet, so the condition leaves two polynomial directions
available for dependence. When $\theta\ne0$, $P_\theta\ne J/k$, and the
stationary process is dependent.

\begin{theorem}[Uniform mixing and singular infinite laws]\label{prob:r23:thm:mixing-singularity}
Let $\sigma,\sigma$ be the two nonzero singular values of $A$ in
\eqref{prob:r23:eq:theta-family}. For every $i$ and every integer $h\ge0$,
\begin{equation}
 \left\|\delta_iP_\theta^h-\frac1k\one^{\mathsf T}\right\|_{\TV}
 \le\frac{\sqrt{k-1}}2\left(\frac{|\theta|\sigma}{k}\right)^h,
 \qquad
 \frac{\sigma}{k}\le\sqrt{\frac{k-1}{2k}}<\frac1{\sqrt2}.
 \label{prob:r23:eq:mixing}
\end{equation}
Every $\nu_\theta$ has full support and no atoms on the infinite word space.
If $\theta\ne\theta'$, then $\nu_\theta$ and $\nu_{\theta'}$ are mutually
singular, including the independent uniform law $\nu_0$.
\end{theorem}
\begin{proof}
The skew-symmetric rank-two matrix $A$ has eigenvalues
$i\sigma,-i\sigma$ and zeros. Since $A\one=0$, $P_\theta$ is normal
and has mean-zero norm $|\theta|\sigma/k$. Moreover,
\[
 2\sigma^2=\|A\|_F^2\le k(k-1).
\]
An initial point mass has Euclidean deviation $\sqrt{1-1/k}$ from
uniform; $\|z\|_1\le\sqrt{k}\|z\|_2$ gives \eqref{prob:r23:eq:mixing}.

Strict positivity gives full support, and a maximum transition
probability below one excludes atoms. For any strictly positive $P$,
write $P=\varepsilon J/k+(1-\varepsilon)Q$ with
$\varepsilon=k\min P_{ij}>0$. Uniform transitions regenerate the chain
in independent blocks with geometric length tails, so the renewal strong
law gives empirical state frequencies $1/k$. The case $\varepsilon=1$
is the independent strong law. The bounded martingale differences
\[
 \one_{\{I_s=i\}}\bigl(\one_{\{I_{s+1}=j\}}-P_{ij}\bigr)
\]
have averages tending almost surely to zero by Azuma--Hoeffding and
Borel--Cantelli. Hence
\begin{equation}
 \frac1N\sum_{s=1}^N\one_{\{I_s=i,I_{s+1}=j\}}
 \longrightarrow\frac1kP_{ij}\quad\text{almost surely}.\label{prob:r23:eq:edge-frequency}
\end{equation}
Distinct parameters give different matrices and disjoint full-measure
edge-frequency sets.
\end{proof}

\subsection{Time reversal and unbounded relative entropy}
Word reversal preserves the multiset of word probabilities and every
R\'enyi entropy. The word-by-word likelihood ratio still detects time
asymmetry.

For a stationary chain with uniform initial law and positive matrix $P$, let
$\nu^{[0,n]}$ be its law on $n+1$ successive states. Its time reversal has
matrix $P^{\mathsf T}$. Define the time-reversal relative entropy rate
\begin{equation}
 e(P)=\frac1k\sum_{i,j}P_{ij}\log\frac{P_{ij}}{P_{ji}}.
 \label{prob:r23:eq:entropy-production}
\end{equation}
This Markov-chain entropy-production functional describes force-path
probabilities. Thermodynamic interpretations require additional dynamical
assumptions, such as local detailed balance \cite{LebowitzSpohn}.

\begin{theorem}[Unbounded time asymmetry with fixed moments]\label{prob:r23:thm:irreversibility}
For the family \eqref{prob:r23:eq:theta-family},
\begin{align}
 D\!\left(\nu_\theta^{[0,n]}\middle\|\nu_{-\theta}^{[0,n]}\right)
 &=n e(P_\theta),\label{prob:r23:eq:finite-KL}\\
 e(P_\theta)&=\frac{2\theta}{k^2}\sum_{i<j}A_{ij}
 \log\frac{1+\theta A_{ij}}{1-\theta A_{ij}}.
 \label{prob:r23:eq:theta-production}
\end{align}
For $0<\theta<1$,
\begin{equation}
 e(P_\theta)\ge\frac{2\theta}{k^2}\log\frac{1+\theta}{1-\theta},
 \label{prob:r23:eq:production-lower}
\end{equation}
so $e(P_\theta)\to\infty$ as $\theta\uparrow1$. All the local and temporal
moment identities of \cref{prob:r23:thm:moment-invisibility} persist throughout this
limit, and the uniform geometric mixing bound \eqref{prob:r23:eq:mixing} is unchanged.
\end{theorem}
\begin{proof}
For a word $\omega=(i_0,\ldots,i_n)$, the log likelihood ratio of the two
path laws is
\[
 \sum_{s=0}^{n-1}\log\frac{(P_\theta)_{i_si_{s+1}}}
 {(P_\theta)_{i_{s+1}i_s}}.
\]
Stationarity makes the expectation of each summand equal to
\eqref{prob:r23:eq:entropy-production}, proving \eqref{prob:r23:eq:finite-KL}.
Pairing $(i,j)$ with $(j,i)$ and using $A_{ji}=-A_{ij}$ gives
\eqref{prob:r23:eq:theta-production}. Each paired term is nonnegative. At least one
pair has $|A_{ij}|=1$, and its contribution gives \eqref{prob:r23:eq:production-lower}.
\end{proof}

\begin{corollary}[Identical entropy profiles under reversal]\label{prob:r23:cor:renyi-reversal}
For every $\theta$, every finite length $n+1$, and every $q\in[0,\infty]$,
\begin{equation}
 H_q\!\left(\nu_\theta^{[0,n]}\right)
 =H_q\!\left(\nu_{-\theta}^{[0,n]}\right).\label{prob:r23:eq:renyi-equality}
\end{equation}
For $\theta\ne0$, the two infinite laws are mutually singular. Their stationary
edge currents have opposite signs, while the local force moments through
order $r$ agree. Thus even the full list of finite-word R\'enyi entropies
cannot identify the direction of the stationary route law.
\end{corollary}
\begin{proof}
Uniform initial distribution and \eqref{prob:r23:eq:theta-reversal} give
\[
 \nu_\theta(i_0,\ldots,i_n)=\nu_{-\theta}(i_n,\ldots,i_0).
\]
Word reversal is a bijection, so the two finite laws have the same
multiset of probabilities, proving \eqref{prob:r23:eq:renyi-equality}. Their currents
are $(P_{ij}-P_{ji})/k=2\theta A_{ij}/k^2$, and singularity follows from
\cref{prob:r23:thm:mixing-singularity}.
\end{proof}

The entropy equality holds within each reversed pair; the values may
vary with $|\theta|$. Its relative entropy diverges as $|\theta|\to1$
while the mechanical moment data stay fixed.

\begin{proposition}[Finite-time fluctuation identity]\label{prob:r23:prop:fluctuation}
For $\omega\in\{0,\ldots,k-1\}^{n+1}$, set
\[
 S_n(\omega)=\log\frac{\nu_\theta(\omega)}{\nu_\theta(\omega^{\mathrm{rev}})}.
\]
For every value $s$ attained by $S_n$,
\begin{equation}
 \nu_\theta(S_n=s)=e^s\nu_\theta(S_n=-s),\qquad
 \E_{\nu_\theta}e^{-\lambda S_n}
 =\E_{\nu_\theta}e^{-(1-\lambda)S_n}\quad(\lambda\in\R).
 \label{prob:r23:eq:fluctuation}
\end{equation}
\end{proposition}
\begin{proof}
Reversal maps the level set $S_n=s$ bijectively to $S_n=-s$, and
$\nu_\theta(\omega)=e^s\nu_\theta(\omega^{\mathrm{rev}})$ on that set.
Summation proves the first identity. Summing it against $e^{-\lambda s}$
proves the second. All sums are finite.
\end{proof}
This is the finite-path reversal form of the Lebowitz--Spohn
fluctuation symmetry \cite{LebowitzSpohn}.

\subsubsection{Four states with fixed loads and resultants}

The first nonreversible moment class has $r=1$, $k=4$. For the centred
coordinates $t=(w/2)(-3,-1,1,3)^{\mathsf T}$, one convenient matrix is
\begin{equation}
 K=\begin{pmatrix}
 0&-2&4&-2\\
 2&0&-6&4\\
 -4&6&0&-2\\
 2&-4&2&0
 \end{pmatrix},\qquad
 P_\theta=\frac14\left(J+\frac\theta6K\right).
 \label{prob:r23:eq:four-explicit}
\end{equation}
Indeed $K\one=Kt=0$. It can be written $uv^{\mathsf T}-vu^{\mathsf T}$ with
$u=(1,-1,-1,1)$ and $v=(1,-3,3,-1)$. These vectors are orthogonal, of squared
norms four and twenty. The two nontrivial eigenvalues of $P_\theta$ are
$\pm i\theta\sqrt5/6$. Hence the mixing contraction on mean-zero functions
is at most $\sqrt5/6=0.372677\ldots$, even as the relative entropy rate
diverges. Direct substitution gives
\begin{equation}
 e(P_\theta)=\frac\theta8\left[
 \log\frac{3+\theta}{3-\theta}
 +\frac43\log\frac{3+2\theta}{3-2\theta}
 +\log\frac{1+\theta}{1-\theta}\right].\label{prob:r23:eq:four-production}
\end{equation}
This example uses only four $4w\times w$ rectangles per row, all force
locations have clearance $w/2$, and every block resultant is its centre.

\subsection{Preserving the entire unlabelled spatial force measures}

A common boundary point permits variation which remains invisible to the
complete local spatial force measures. Here the horizontal footprints are
squares, and contacts at their shared corners are allowed.

Let the four row centres, ordered cyclically, be
\begin{equation}
 c_0=(L/2,L/2),\quad c_1=(-L/2,L/2),\quad
 c_2=(-L/2,-L/2),\quad c_3=(L/2,-L/2).
 \label{prob:r23:eq:corner-centres}
\end{equation}
Every row consists of the four corresponding side-$L$ squares. They have
disjoint interiors and share the origin. The root is the centred side-$L$
square. Use the same root mass $1/2$, row masses $a_j=2^{-j-1}$, tail masses
$T_j=2^{-j}$, and prescribed boundary load one as before, with each row's
mass divided equally among its four blocks.

\begin{theorem}[Spatial-force indistinguishability]\label{prob:r23:thm:full-measures}
For every strictly positive doubly stochastic $4\times4$ matrix $P$ with
$P_{ii}\ge1/5$, this fixed square geometry admits a balanced force assignment
with escape probability $1/2$ and escape-conditioned stationary matrix $P$.
For every block $i$ in row $j$, its incoming spatial force measure is
\begin{equation}
 \alpha_{j,i}=\frac{T_j}{4}\delta_{c_i}+\frac14\delta_0,
 \label{prob:r23:eq:corner-incoming}
\end{equation}
and its outgoing contact measure, with absorption included, is the
same measure. Consequently, every local spatial moment of every order,
every load, and every resultant are independent of $P$.
The resultant is
\begin{equation}
 x_{j,i}=\frac{T_j}{R_j}c_i,\qquad W_{j,i}=R_j/4.
 \label{prob:r23:eq:corner-resultant}
\end{equation}
\end{theorem}
\begin{proof}
From block $i$ in row $j$, send anchor force $T_{j+1}/4$ to block $i$ in
row $j+1$ at $c_i$. Also send force
\begin{equation}
 F_{i\ell}^{(j)}=
 \frac{R_{j+1}P_{i\ell}-T_{j+1}\one_{\{i=\ell\}}}{4}
 \quad\text{at the origin}.\label{prob:r23:eq:corner-pair-flow}
\end{equation}
All these forces are nonnegative. For diagonal entries, the necessary
condition is
\[
 P_{ii}\ge\frac{T_{j+1}}{1+T_{j+1}},
\]
whose maximum over $j\ge1$ is $1/5$. Every origin contact belongs to both
closed footprints. The row and column sums of the origin forces are $1/4$.
Thus the incoming measure in row $j$ is \eqref{prob:r23:eq:corner-incoming}, while
the outgoing contact measure is
$(T_{j+1}/4)\delta_{c_i}+(1/4)\delta_0$. Adding the absorbed mass
$(a_j/4)\delta_{c_i}$ gives precisely \eqref{prob:r23:eq:corner-incoming}, proving
force and torque balance and \eqref{prob:r23:eq:corner-resultant}.

The root sends $T_1/4$ to each first-row block at $c_i$, and $1/4$ at zero.
These points lie in the root, with the $c_i$ at its corners; the total
outgoing first moment is zero. The pairwise aggregate force from $i$ to
$\ell$ is $R_{j+1}P_{i\ell}/4$. Thus its killed transition probability is
$(R_{j+1}/R_j)P_{i\ell}$. Survival and conditioning telescope as in
\cref{prob:r23:thm:kernel-realization}, giving escape probability $1/2$ and matrix $P$.
\end{proof}

\begin{corollary}[Four squares with unbounded time asymmetry]\label{prob:r23:cor:corner-family}
For $-1<\theta<1$, define a circulant matrix by its first row
\begin{equation}
 \left(\frac12,\ \frac{3(1+\theta)}{16},\ \frac18,
 \ \frac{3(1-\theta)}{16}\right).\label{prob:r23:eq:corner-circulant}
\end{equation}
The associated stacks have identical geometry, material distribution, and
complete unlabelled incoming and outgoing spatial force measures at every
block. Their escape-conditioned laws are full-support, nonatomic, and
pairwise mutually singular. Their time-reversal relative entropy rate is
\begin{equation}
 e(P_\theta)=\frac{3\theta}{8}\log\frac{1+\theta}{1-\theta},
 \label{prob:r23:eq:corner-production}
\end{equation}
which tends to infinity as $\theta\uparrow1$. Uniform geometric mixing holds
with mean-zero contraction at most $3\sqrt2/8$. The laws for $\theta$ and
$-\theta$ have identical finite-word R\'enyi entropies at every order.
\end{corollary}
\begin{proof}
The diagonal entries are $1/2$, so \cref{prob:r23:thm:full-measures} applies.
The clockwise and counterclockwise probabilities are
$a=3(1+\theta)/16$ and $b=3(1-\theta)/16$. Symmetric diagonal and opposite
transitions contribute zero to \eqref{prob:r23:eq:entropy-production}; the remaining
contribution is $(a-b)\log(a/b)$, proving \eqref{prob:r23:eq:corner-production}.
The nonconstant eigenvalues of this normal circulant matrix are
\[
 \frac14,\qquad \frac38+\frac{3i\theta}{8},\qquad
 \frac38-\frac{3i\theta}{8}.
\]
Their moduli are at most $3\sqrt2/8$. The Euclidean-to-total-variation
argument from \cref{prob:r23:thm:mixing-singularity} gives the uniform mixing bound.
Strict positivity, empirical edge frequencies, and transpose reversal give
the remaining conclusions as in
\cref{prob:r23:thm:mixing-singularity,prob:r23:cor:renyi-reversal}.
\end{proof}

The data in \cref{prob:r23:thm:full-measures} omit the upper and lower block labels
attached to a force at a shared point. The pair-resolved origin forces in
\eqref{prob:r23:eq:corner-pair-flow} vary. This is the precise information which
distinguishes the laws.

There is also a finite completion preserving every spatial force measure
of the retained blocks. After row $n$, use one centred side-$L$ cap of mass
$B_n=1+2^{-n-1}$. From each row-$n$ block send $T_{n+1}/4$ to the cap at
$c_i$ and $1/4$ at zero. The cap's incoming moment vanishes by symmetry.
All spatial force measures through row $n$ are preserved, while the next
four-valued label is replaced by the single cap. Its mass and vertical
moment satisfy the same cost as \cref{prob:r23:prop:completion}.

\subsection{Which observations determine the force law?}
At a shared contact, a spatial force measure combines several block
pairs. Recovering the pair assignment is a transportation problem.
Interior contacts identify the pair geometrically.

\begin{proposition}[Uniqueness from planar positive-overlap loads]\label{prob:r23:prop:forest-uniqueness}
In horizontal dimension one, suppose each row is a finite family of intervals
with disjoint interiors and every positive-force pair has positive-length
overlap. Fixed geometry, masses, and entering loads at every block determine
all aggregate pair forces, hence the canonical force-path law uniquely.
The result allows unequal interval lengths and needs no resultant data.
\end{proposition}
\begin{proof}
By \cref{prob:r22:lem:interval-forest}, each positive-overlap graph is
a forest. Compatible assignments have row sums $W_v-m_v$ and prescribed column
sums. Their difference therefore has zero row and column sums. At a leaf its
only incident difference is zero; deleting leaves proves equality at
every edge. Apply this at each interface to recover the canonical law.
\end{proof}

The rectangular interfaces contain cycles, allowing zero-row-sum,
zero-column-sum perturbations subject to the additional moment constraints
\eqref{prob:r23:eq:moment-constraints}.

\begin{proposition}[Uniqueness from interior spatial measures]\label{prob:r23:prop:interior-observability}
In any horizontal dimension, fix the footprints. Suppose every force measure
assigns zero mass to footprint boundaries. Then the complete unlabelled
outgoing spatial measure of each block determines every pair-resolved
contact measure. In particular, these data determine the canonical law.
The hypothesis holds whenever all force locations have positive clearance.
\end{proposition}
\begin{proof}
The interiors of upper footprints are disjoint. If $\mu_i$ is the outgoing
spatial measure of lower block $i$, its contact measure to upper block $j$ is
$\mu_i$ restricted to the interior of that upper footprint, since
boundary mass is zero. This recovers every pair measure and its total.
\end{proof}

\begin{proposition}[All assignments compatible with fixed spatial marginals]
\label{prob:r23:prop:transportation}
At one interface, let $\mu_i$ be prescribed outgoing spatial measures of the
lower blocks and $\nu_j$ prescribed incoming spatial measures of the upper
blocks. Assume they are supported on their respective closed footprints.
Pair-resolved nonnegative contact measures exist, with contacts allowed
throughout footprint intersections, if and only if
\begin{equation}
 \sum_i\mu_i=\sum_j\nu_j=:\lambda.\label{prob:r23:eq:spatial-marginal}
\end{equation}
Write $a_i=d\mu_i/d\lambda$ and $b_j=d\nu_j/d\lambda$. All solutions have
Radon--Nikodym densities $h_{ij}(x)$ satisfying, for $\lambda$-almost every $x$,
\begin{equation}
 h_{ij}(x)\ge0,\qquad \sum_jh_{ij}(x)=a_i(x),\qquad
 \sum_ih_{ij}(x)=b_j(x).\label{prob:r23:eq:transport-polytope}
\end{equation}
At a point with $p$ positive lower densities and $q$ positive upper densities,
the pointwise feasible set is a transportation polytope of dimension
$(p-1)(q-1)$.
\end{proposition}
\begin{proof}
Necessity of \eqref{prob:r23:eq:spatial-marginal} follows by summing pair measures.
Every pair measure is dominated by $\lambda$, so its density satisfies
\eqref{prob:r23:eq:transport-polytope}. Conversely, such measurable densities define
pair measures $h_{ij}\lambda$. If $h_{ij}>0$, then $a_i,b_j>0$ outside a
common null set, so the point lies in both footprints. The explicit
measurable choice $h_{ij}=a_ib_j$ proves existence because
$\sum_i a_i=\sum_j b_j=1$ almost everywhere.

After deleting zero margins, there are $pq$ entries and $p+q-1$ independent
row and column equations. The product solution has every remaining entry
positive, so the affine dimension is $pq-p-q+1=(p-1)(q-1)$.
\end{proof}

At the common corner of four lower and four upper squares, fixed spatial
marginals leave a nine-dimensional transportation polytope containing
the family \eqref{prob:r23:eq:corner-pair-flow}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 every node/.style={font=\small}]
 \draw[inkblue,fill=inkblue!9,thick] (-1.7,0) rectangle (0,1.7);
 \draw[inkblue,fill=inkblue!9,thick] (0,-1.7) rectangle (1.7,0);
 \draw[warmorange,fill=warmorange!9,thick] (0,0) rectangle (1.7,1.7);
 \draw[warmorange,fill=warmorange!9,thick] (-1.7,-1.7) rectangle (0,0);
 \node[text=inkblue,align=center] at (-.85,.85) {lower row\\$L_1$};
 \node[text=inkblue,align=center] at (.85,-.85) {lower row\\$L_2$};
 \node[text=warmorange,align=center] at (.85,.85) {upper row\\$U_1$};
 \node[text=warmorange,align=center] at (-.85,-.85) {upper row\\$U_2$};
 \fill[black] (0,0) circle (3pt);
 \node[fill=white,inner sep=2pt,above right] at (.05,.05) {$0$};
 \node[align=center] at (0,2.25) {four footprints at one interface\\seen from above};
 \node[align=center] at (5.6,1.55)
   {$\displaystyle
     F(t)=
     \begin{array}{c|cc|c}
       &U_1&U_2&\text{row sum}\\ \hline
       L_1&t&1-t&1\\
       L_2&1-t&t&1\\ \hline
       \text{column sum}&1&1&
     \end{array}$};
 \node[align=center,text width=5.9cm] at (5.6,-.05)
   {Every lower block sends $\delta_0$.\\
    Every upper block receives $\delta_0$.};
 \draw[thick,inkblue] (3.4,-1.15)--(7.8,-1.15);
 \fill[inkblue] (3.4,-1.15) circle (2pt);
 \fill[inkblue] (7.8,-1.15) circle (2pt);
 \node[below] at (3.4,-1.15) {$t=0$};
 \node[below] at (7.8,-1.15) {$t=1$};
 \node[above] at (5.6,-1.15) {one free routing parameter};
\end{tikzpicture}
\caption{A one-dimensional transportation polytope at a shared contact.
Each row contains two squares with disjoint interiors. All four pair forces
are concentrated at the origin, so every $F(t)$, $0\le t\le1$, has the same
incoming and outgoing spatial force measures at this interface. The block
pair carrying the force varies with $t$. Its one free parameter is the case
$(p-1)(q-1)=1$ of the dimension formula. These are local interface data;
the remaining forces and masses of a whole stack are specified separately.}
\label{prob:fig:spatial-fibre}
\end{figure}

\subsubsection{Relation to the corrected unfolding criterion}

The convex-order criterion of Section~\ref{prob:dag:sec:coalescing-dag-boundary} uses normalized incoming spatial measure $\alpha_v$
and outgoing spatial measure including absorption $\beta_v$: an abstract
force-tree unfolding preserving their aggregate data exists if and only if
$\alpha_v\cx\beta_v$ at every block. The copied masses can be
nonnegative, including zero; route probabilities can change, and a
nonoverlapping geometric embedding is a separate requirement.

In \cref{prob:r23:thm:full-measures}, every non-root block of the infinite stack has
identical incoming and outgoing-with-absorption measures. Thus each of
these blocks satisfies the local condition with equality. The centred cap
in the finite completion has a different local condition. Writing
$T=T_{n+1}>0$, its normalized incoming measure and absorption measure are
\[
 \alpha_{\mathrm{cap}}=\frac{T}{4(1+T)}\sum_{i=0}^3\delta_{c_i}
 +\frac{1}{1+T}\delta_0,\qquad \beta_{\mathrm{cap}}=\delta_0.
\]
Their second moments are $TL^2/(2(1+T))$ and zero, respectively. The cap
therefore fails the convex-order condition. The local equality throughout
the infinite rows does not extend through this finite terminal contraction.

\subsection{State count and contact clearance}

The residue construction in \cref{prob:r23:thm:moment-universality}
uses $K=(n-1)(r+1)+1$ equally spaced positions, with clearance $1/(2K)$.
The optimized quadrature count is
\[
 L=L(n,r)=n(\lceil r/2\rceil+1)-\one_{\{r\text{ odd}\}}.
\]
Comparing these two counts quantifies the cost of the larger clearance.

\begin{proposition}[Count and clearance]\label{prob:clearance-comparison}
For $n\ge2$ and $r\ge1$,
\[
 K-L=(n-2)\lfloor r/2\rfloor,\qquad L\le K<2L.
\]
In the unit-square class of parallel long-side-one rectangular planks in each row, the equally spaced construction has fewer than twice the minimum state count and uniform clearance within a factor strictly smaller than two of the largest possible clearance. If $n=2$ or $r=1$, it simultaneously attains the minimum count and the maximum clearance:
\[
 \boxed{\eta_{\max}(2,r)=\frac1{2(r+2)},\qquad
 \eta_{\max}(n,1)=\frac1{2(2n-1)}.}
\]
Here common moment values may be chosen with the construction; they are not required to equal a prescribed semicircle moment sequence.
\end{proposition}
\begin{proof}
The difference follows by separating even and odd $r$. Also
\[
 2L-K=\begin{cases}n+r,&r\text{ even},\\2n+r-2,&r\text{ odd},\end{cases}
\]
which is positive. Clearance $\eta$ forces every used plank's short side to be at least $2\eta$. If a row contains $K_{\rm row}$ parallel planks with disjoint interiors inside a width-one strip, then $2\eta K_{\rm row}\le1$. The count lower bound gives $\eta\le1/(2L)$. The equally spaced construction gives $\eta=1/(2K)>1/(4L)$. In the two stated cases $K=L$, so the upper bound is attained.
\end{proof}

Using fewer than twice the minimum number of positions gives clearance
of order $1/(nr)$, compared with the proved $1/(nr^3)$ bound for the
Jacobi construction. This comparison leaves open whether another
count-optimal configuration has greater clearance.

\subsection{Finite-dimensional observations can replace polynomial moments}
Only common expectations and a common first moment enter the balance
argument. Affine Tverberg gives disjoint coordinate sets whose observation
vectors share a convex combination; symmetric pairs ensure mean zero.
We use the theorem that $(n-1)(m+1)+1$ points in $\R^m$ admit such a
partition into $n$ groups \cite{Tverberg1981}.

\begin{theorem}[Prescribed finite observation space]\label{prob:finite-observation-space}
Let $f_1,\ldots,f_m$ be real-valued functions on $[-1/4,1/4]$, let $n\ge2$, and fix a positive stationary vector $\pi$. Put
\[
 N=(n-1)(m+1)+1,\qquad
 \mathcal S=\operatorname{span}\{1,x,f_1,\ldots,f_m\}.
\]
There are at most $2N$ distinct scalar positions supporting a single fixed-geometry family of balanced stacks realizing every $\pi$-stationary $n$-state matrix $Q$. They have material mass one, vertical material first moment one, root load two, and boundary load one, as in Section~\ref{prob:universal}. A common contact clearance of at least $1/[16(N+1)]$ is available, with positive gaps between same-row planks.

Geometry, every block's mass and load, and all local force integrals against the linear span of $g(x)h(y)$ with $g,h\in\mathcal S$ are fixed as $Q$ varies. For distinct times $t_1<\cdots<t_k$ and $g_j\in\mathcal S$,
\[
 \E\prod_{j=1}^k g_j(X_{t_j})=\prod_{j=1}^k b(g_j),
\]
while a deterministic coordinate decoder recovers the stationary $Q$-chain.
\end{theorem}
\begin{proof}
Take $a_j=j/[4(N+1)]$ and apply affine Tverberg to the $N$ indexed vectors
\[
 \psi(a_j)=\left(\frac{f_\ell(a_j)+f_\ell(-a_j)}2\right)_{\ell=1}^m.
\]
Repeated feature vectors cause no problem: the indexed formulation follows, if needed, by perturbation and compactness of convex coefficients. Let $I_i$ be a partition and $\alpha_{ij}$ convex coefficients giving its common point. Define
\[
 \kappa_i=\sum_{j\in I_i}\frac{\alpha_{ij}}2
            (\delta_{a_j}+\delta_{-a_j}).
\]
Delete zero coefficients. The $\kappa_i$ are nonempty positive probability laws on disjoint supports. Each is symmetric, hence has mean zero, and they have common means $b(g)$ for every $g\in\mathcal S$. No continuity assumption is used.

If $d(u)=i$ labels the support containing node $u$, set
\[
 \rho_u=\pi_{d(u)}\kappa_{d(u)}(u),\qquad
 P_{uv}=Q_{d(u),d(v)}\kappa_{d(v)}(v).
\]
Then $\rho P=\rho$, all $\rho_u>0$, and
\[
 Pg=b(g)\one,\qquad
 \sum_u\rho_uP_{uv}g(u)=\rho_vb(g).
\]
For $g=x$ these are the torque identities in Theorem~\ref{prob:r24:thm:general-realization}. Use its masses $2^{-j-1}\rho_u$, row loads $(1+2^{-j})\rho_u$, and crossing-contact forces $(1+2^{-j-1})\rho_uP_{uv}$. The minimum node spacing is $1/[4(N+1)]$. Width $w=1/[8(N+1)]$ leaves positive same-row gaps and gives clearance $w/2$; long-side contacts have a much larger margin.

At a fixed block, one contact coordinate is fixed and the other has the common forward or backward $\mathcal S$-means. Thus all stated separable force tests are invariant; the absorbed centre atom is fixed too. Conditional on the entire decoded chain, the physical coordinates are independent with laws $\kappa_{Y_j}$. Their common means give the temporal identity, while the disjoint supports identify the hidden state from the observed coordinate.
\end{proof}

The preserved tests are linear combinations in $\mathcal S$ and separable
contact tests from $\mathcal S\otimes\mathcal S$. Additional same-time
products require enlarging $\mathcal S$; the entire transformed process
need not be fixed.

\section{Dynamics, noise and statistical recovery}\label{prob:statistics}
The refined physical chain retains the target Markov operator, although
its specified polynomial observations discard that dependence. Gaussian
noise can make even the complete infinite coordinate sequence nearly
uninformative. We quantify both statements before refining the predictor counts
and the cost of conditioning on crown success.

\subsection{Dynamics inside the stationary realization}\label{prob:review:sec:operator}

Let the target state set be $\{1,\ldots,n\}$ and let $Q$ be a stochastic matrix with positive stationary distribution $\pi$. For each $i$, choose a positive probability measure $\kappa_i$ on a finite set $U_i$, with the $U_i$ pairwise disjoint. Put $U=\bigsqcup_i U_i$ and $K=|U|$. For $u\in U_i$, define $h(u)=i$ and
\[
 \rho(u)=\pi_i\kappa_i(u),\qquad
 P(u,v)=Q(i,h(v))\kappa_{h(v)}(v).
\]
This is the stationary case of \eqref{prob:r24:eq:physical-kernel}.
The consequences here use only this formula.

Let $D$ copy target functions to physical positions, and let $R$ average
within each conditional law:

\[
 D(u,i)=\one_{\{h(u)=i\}},\qquad
 R(i,u)=\one_{\{u\in U_i\}}\kappa_i(u).
\]
Matrices act on column functions; probability distributions act on the left.

\begin{theorem}[Operator decomposition and statistical transfer]\label{prob:operator-transfer}
The stationary physical transition operator satisfies
\begin{equation}
 RD=I_n,\qquad P=DQR,\qquad P^t=DQ^tR\quad(t\ge1).
 \label{prob:review:eq:factorization}
\end{equation}
As operators on the stationary Hilbert spaces,
\begin{equation}
 L^2(\rho)=\ran D\mathbin{\oplus^{\perp}}\ker R,
 \qquad P\cong Q\oplus0_{K-n}.
 \label{prob:review:eq:operator-sum}
\end{equation}
For all target distributions $\mu,\nu$,
\begin{equation}
 d_{\mathrm{TV}}(\mu R,\nu R)=d_{\mathrm{TV}}(\mu,\nu),\qquad
 D_{\mathrm{KL}}(\mu R\Vert\nu R)=D_{\mathrm{KL}}(\mu\Vert\nu),
 \label{prob:review:eq:distances}
\end{equation}
with the usual extended-value convention. Consequently, for every $u\in U_i$ and integer $t\ge1$,
\begin{equation}
 d_{\mathrm{TV}}(P^t(u,\cdot),\rho)=d_{\mathrm{TV}}(Q^t(i,\cdot),\pi).
 \label{prob:review:eq:mixing}
\end{equation}
\end{theorem}
\begin{proof}
Normalization gives $RD=I_n$; the kernel formula gives $P=DQR$ and
its powers. In stationary inner products, $D$ is an isometry and $R=D^*$.
Thus $L^2(\rho)=\ran D\oplus^\perp\ker R$, with $PDa=DQa$ and
$P|_{\ker R}=0$.

On $U_i$, the lifted signed difference is
$(\mu_i-\nu_i)\kappa_i$, and the likelihood ratio is $\mu_i/\nu_i$.
Summing gives both distance identities. Finally,
$P^t(u,\cdot)=Q^t(i,\cdot)R$ and $\rho=\pi R$ give the mixing identity.
\end{proof}

In particular, every nonzero eigenvalue and its Jordan data, and all nonzero singular values in the stationary Hilbert norms, are transferred. Reversibility is equivalent for $P$ and $Q$. Added zero modes should be retained in statements about gaps: if $K>n$ and $Q$ is reversible, the Poincar\'e gap of $P$ is the smaller of one and the gap of $Q$. For lazy reversible chains the gaps agree.

If $x_u$ is the transverse position and the $\kappa_i$ share moments through degree $r$, then any polynomial $g$ of degree at most $r$ has $Rg=b_g\one$, where $b_g$ is its common mean. Therefore
\[
 g(x_u)-b_g\in\ker R.
\]
Thus centred polynomial observables vanish after one step, while
$\ran D$ retains the target dynamics. The noiseless coordinate still
identifies its discrete state.

\begin{corollary}[Arbitrarily slow mixing at fixed mechanical data]\label{prob:slow-mixing}
Fix $n\ge2$, $r\ge1$, and $\pi$. On the single optimal quadrature geometry with $K=L(n,r)$, take
\[
 Q_\varepsilon=(1-\varepsilon)I+\varepsilon\one\pi,
 \qquad 0<\varepsilon\le1.
\]
All prescribed mechanical data remain fixed. The physical chain has eigenvalues $1$, $1-\varepsilon$ with multiplicity $n-1$, and $K-n$ additional zeros. Its mixing profile for $t\ge1$ is
\[
 \max_ud_{\mathrm{TV}}(P_\varepsilon^t(u,\cdot),\rho)
 =(1-\varepsilon)^t\max_i(1-\pi_i).
\]
Thus these observations permit arbitrarily slow mixing even among strictly positive target kernels on a fixed positive-clearance geometry. At $\varepsilon=1$ the physical chain reaches stationarity in one step.
\end{corollary}

Other transfers follow from the same cancellation. If
\[
 e(Q)=\sum_{i,j}\pi_iQ_{ij}\log\frac{\pi_iQ_{ij}}{\pi_jQ_{ji}}
\]
denotes the stationary time-reversal relative-entropy rate, then $e(P)=e(Q)$, including infinity. The conditional weights cancel in each forward/reverse likelihood ratio. Also
\[
 h(P)=h(Q)+\sum_i\pi_iH(\kappa_i),
\]
where $h$ is Shannon entropy rate. These are properties of the canonical stochastic route. A thermodynamic interpretation would require a physical time-evolution model.

\subsection{Gaussian observations of the entire infinite route}\label{prob:review:sec:noise}

Conditional independence lets us add one-row errors before averaging over
the target path.

Let $\lambda$ be supported on $[-b,b]$, $b>0$. The target path
$H=(H_j)$ takes values in a standard Borel sequence space. Conditional
on $H$, suppose $X_j$ are independent with probability kernels
$\kappa_{j,H_j}$ supported on the same interval, each matching $\lambda$
through degree $r_j$. Observe
\[
 O_j=X_j+\sigma G_j,\qquad G_j\overset{\mathrm{iid}}\sim N(0,1),\quad \sigma>0,
\]
with noise independent of everything else. Write $\tau_\sigma=\lambda*N(0,\sigma^2)$ and use $d_{\mathrm{TV}}(\alpha,\beta)=\sup_A|\alpha(A)-\beta(A)|$.

\begin{lemma}[Moment matching after Gaussian smoothing]\label{prob:review:lem:gaussian}
If $\alpha,\beta$ are supported on $[-b,b]$ and match moments through degree $r$, then
\begin{equation}
 d_{\mathrm{TV}}\bigl(\alpha*N(0,\sigma^2),\beta*N(0,\sigma^2)\bigr)
 \le \min\left\{1,\frac{(b/\sigma)^{r+1}}{\sqrt{(r+1)!}}\right\}.
 \label{prob:review:eq:one-noise}
\end{equation}
\end{lemma}
\begin{proof}
Let $\varphi_\sigma$ be the Gaussian density and $k=r+1$. The $L^1$
Taylor remainder satisfies
\[
 \left\|\varphi_\sigma(\cdot-x)-
 \sum_{a=0}^{r}\frac{(-x)^a}{a!}\varphi_\sigma^{(a)}\right\|_1
 \le \frac{|x|^k}{k!}\|\varphi_\sigma^{(k)}\|_1.
\]
Integration against $\alpha-\beta$ cancels the polynomial terms and bounds the remaining $L^1$ norm by $2b^k\|\varphi_\sigma^{(k)}\|_1/k!$. For the probabilists' Hermite polynomial $\operatorname{He}_k$,
\[
 \varphi_\sigma^{(k)}(z)=(-1)^k\sigma^{-k}
 \operatorname{He}_k(z/\sigma)\varphi_\sigma(z),\qquad
 \E\operatorname{He}_k(G)^2=k!.
\]
Hence $\|\varphi_\sigma^{(k)}\|_1\le\sigma^{-k}\sqrt{k!}$ by Cauchy--Schwarz. Divide the density $L^1$ bound by two and use $d_{\mathrm{TV}}\le1$.
\end{proof}

\begin{theorem}[Uniform control of complete noisy trajectories]\label{prob:review:thm:noise}
Define
\[
 \epsilon_j=\min\left\{1,\frac{(b/\sigma)^{r_j+1}}{\sqrt{(r_j+1)!}}\right\}.
\]
For every $N\ge1$, uniformly over the law of the entire target path,
\begin{equation}
 d_{\mathrm{TV}}\left(\mathcal L((O_j)_{j\ge N}),
        \tau_\sigma^{\otimes\{N,N+1,\ldots\}}\right)
 \le \min\left\{1,\sum_{j\ge N}\epsilon_j\right\}.
 \label{prob:review:eq:tail-noise}
\end{equation}
If $r_j=j$, the series is summable and the noisy coordinate process has a trivial tail sigma-field. For every fixed $\sigma>0$ and $\delta>0$, one can choose $r_j=m+j$ so that the entire infinite observed law, starting at row one, lies within $\delta$ in total variation of the same independent reference law, uniformly over all target laws.
\end{theorem}
\begin{proof}
Conditional on $H$, tensorization and
Lemma~\ref{prob:review:lem:gaussian} bound the error on rows $N,\ldots,M$
by $\sum_{j=N}^M\epsilon_j$. Averaging over $H$ preserves this bound.
Finite-coordinate event approximation under the sum of the two measures
extends it to the infinite sequence, proving \eqref{prob:review:eq:tail-noise}.

For $r_j=j$, successive untruncated terms have ratio
$(b/\sigma)/\sqrt{j+2}\to0$. Every tail event therefore has the same
probability as under the independent reference law, and that probability
is zero or one.

Write $a=b/\sigma$. If $r_j=m+j$ and $m+3\ge4a^2$, the ratio is at
most $1/2$, so
\begin{equation}
 \sum_{j\ge1}\epsilon_j\le
 \frac{2a^{m+2}}{\sqrt{(m+2)!}}\qquad(r_j=m+j).
 \label{prob:review:eq:noise-schedule}
\end{equation}
This tends to zero, proving the final assertion.
\end{proof}

The squared-density estimate behind Gaussian moment comparison also
controls the information in all observations together. For probability
measures $P\ll Q$, write
$\chi^2(P\Vert Q)=\int(dP/dQ-1)^2\,dQ$.

\begin{lemma}[Gaussian moment comparison, Wu--Yang]\label{prob:gaussian-moment-chi}
Suppose $\lambda$ is centred, with variance $v$, and $\alpha$ and
$\lambda$ are supported on $[-b,b]$ with equal moments through degree $r$.
Then
\begin{equation}
 \chi^2\bigl(\alpha*N(0,\sigma^2)\Vert\tau_\sigma\bigr)
 \le B_r:=4e^{v/(2\sigma^2)}
       \sum_{k>r}\frac{(b/\sigma)^{2k}}{k!}.
 \label{prob:gaussian-chi-bound}
\end{equation}
\end{lemma}
\begin{proof}
This is the rescaled moment comparison of \cite[Lemma~9]{WY}.
Here is the short calculation. If $f_\alpha=\alpha*\varphi_\sigma$
and $f_\lambda=\lambda*\varphi_\sigma$, Gaussian integration gives
\[
 \int\frac{\varphi_\sigma(y-x)\varphi_\sigma(y-x')}
                {\varphi_\sigma(y)}\,dy=e^{xx'/\sigma^2}.
\]
Integrating against $(\alpha-\lambda)\otimes(\alpha-\lambda)$ and
expanding the bounded exponential on $[-b,b]^2$ yields
\[
 \int\frac{(f_\alpha-f_\lambda)^2}{\varphi_\sigma}
 =\sum_{k>r}\frac{(m_k(\alpha)-m_k(\lambda))^2}{\sigma^{2k}k!}
 \le4\sum_{k>r}\frac{(b/\sigma)^{2k}}{k!},
 \qquad m_k(\mu)=\int x^k\,d\mu(x).
\]
Since $\lambda$ is centred, Jensen's inequality gives
\[
 \frac{f_\lambda(y)}{\varphi_\sigma(y)}
 =\E_\lambda e^{Xy/\sigma^2-X^2/(2\sigma^2)}
 \ge e^{-v/(2\sigma^2)}.
\]
Use this lower bound in the denominator of $\chi^2$.
\end{proof}

\begin{theorem}[Information and posterior laws under moment matching]
\label{prob:moment-noise-information}
In the conditional-product setting above, suppose $\lambda$ is centred
with variance $v$. Set $Q_{\ge N}=\tau_\sigma^{\otimes\{N,N+1,\ldots\}}$,
and let $P_{O_{\ge N}}$ be the observed law on those rows. Then
\begin{align}
 &I(H;O_{\ge N})+
 D_{\mathrm{KL}}(P_{O_{\ge N}}\Vert Q_{\ge N}) \notag\\
 &\quad=\E\sum_{j\ge N}
 D_{\mathrm{KL}}\bigl(\kappa_{j,H_j}*N(0,\sigma^2)
                    \Vert\tau_\sigma\bigr)
 \le\sum_{j\ge N}B_{r_j}.
 \label{prob:moment-noise-budget}
\end{align}
If $\sum_jB_{r_j}<\infty$, the posterior law of the entire target path
is equivalent to its prior for almost every observed sequence.
The observed law is equivalent to $Q_{\ge1}$ and has a trivial tail
sigma-field. In addition,
\[
 d_{\mathrm{TV}}(P_{O_{\ge N}},Q_{\ge N})
 \le\min\left\{1,\sqrt{\frac12\sum_{j\ge N}B_{r_j}}\right\}.
\]
These conclusions hold for every target law under the stated conditional
moment hypotheses.
\end{theorem}
\begin{proof}
On finitely many rows the relative-entropy chain rule, followed by
conditional independence, gives
\[
 I(H;O_N,\ldots,O_M)+D_{\mathrm{KL}}(P_{O_N,\ldots,O_M}
                  \Vert\tau_\sigma^{\otimes(M-N+1)})
 =\E\sum_{j=N}^M D_{\mathrm{KL}}(P_{O_j\mid H}\Vert\tau_\sigma).
\]
Relative entropy increases to its value on the full coordinate
sigma-field. Let $M\to\infty$ and use
$D_{\mathrm{KL}}\le\chi^2$ with
\cref{prob:gaussian-moment-chi}. This proves
\eqref{prob:moment-noise-budget}, including its extended-value meaning.
Pinsker's inequality gives the total-variation bound.

For the posterior assertion, fix a target path for which the conditional
product representation holds. All Gaussian-convolved row densities are
strictly positive, and their squared Hellinger distances from
$\tau_\sigma$ satisfy
\[
 \int\bigl(\sqrt{dP_{O_j\mid H}}-\sqrt{d\tau_\sigma}\bigr)^2
 \le\chi^2(P_{O_j\mid H}\Vert\tau_\sigma)\le B_{r_j}.
\]
Their sum is finite. The product criterion
\cref{prob:product-criterion} therefore makes the conditional observed
law equivalent to $Q_{\ge1}$ for prior-almost every target path.
Fubini then makes the joint law of $(H,O)$ equivalent to
$\mathcal L(H)\otimes Q_{\ge1}$: its conditional density is positive
and finite almost everywhere under that product. Integrating this
density over $H$ proves equivalence of the observed marginal, while
normalizing it for each observation proves equivalence of the posterior
to the prior. The independent reference law has a trivial tail, and
equivalence transfers this property to the observed law.
\end{proof}

\begin{corollary}[Slowly increasing moment orders]
\label{prob:efficient-noise-realization}
Fix $b,\sigma>0$ and $c>1$. For integers $m\ge0$, choose
\begin{equation}
 r_j(m)=m+\left\lceil c\frac{\log(j+3)}{\log\log(j+3)}\right\rceil.
 \label{prob:efficient-moment-schedule}
\end{equation}
Then $\sum_jB_{r_j(m)}<\infty$, and these sums tend to zero as
$m\to\infty$. Hence the total mutual information about the target can
be made arbitrarily small, uniformly over its law, while the posterior
remains equivalent to that law almost surely.
\end{corollary}
\begin{proof}
Put $a=(b/\sigma)^2$. When $r+2\ge2a$, successive terms in the
exponential tail have ratio at most $1/2$, so
\[
 B_r\le8e^{v/(2\sigma^2)}\frac{a^{r+1}}{(r+1)!},\qquad
 \log B_r\le-r\log r+O_{b,\sigma}(r).
\]
Thus $r_j\sim c\log j/\log\log j$ gives
$B_{r_j}\le j^{-c+o(1)}$, a summable bound. Increasing $m$ decreases
each term to zero, and dominated convergence applies to the summable
series at $m=0$. Now use \cref{prob:moment-noise-information}.
\end{proof}

For the universal realization take $b=1/4$ and $\lambda$ equal to the scaled semicircle law. Its mechanical realization implements every schedule above with the original mass, first-moment, and boundary-load totals. For any two target laws $\nu,\nu'$, one common schedule gives noisy laws $P_\nu,P_{\nu'}$ with
\[
 d_{\mathrm{TV}}(P_\nu,P_{\nu'})\le2\delta.
\]
Even a test using the entire infinite coordinate sequence then has equal-prior average error at least $1/2-\delta$. Noiseless coordinates still decode the target process. The bound applies to all measurable tests of the specified noisy coordinates.

Here the unscaled coordinates retain the fixed semicircle moments;
gross split energy may be infinite. The block widths accommodate the
separations of the growing quadrature rules. Target-dependent masses
and loads remain outside this coordinate-observation experiment.

For the binary P\'olya process, count and current symbol give $2j$ target
states in row $j$. The schedule \eqref{prob:efficient-moment-schedule}
uses $L(2j,r_j)=O(j\log j/\log\log j)$ physical blocks per row.
The noiseless decoded tail determines the directing parameter.
Its posterior under Gaussian coordinate noise remains equivalent to
its prior, the observed tail is trivial, and the total information about
the whole target process can be made arbitrarily small. The row estimate
is an attained construction bound; no lower bound for noisy realization
complexity is claimed.

\subsection{Exchangeable laws and the geometry of latent parameters}\label{prob:review:sec:exchangeable}

The Gram-matrix argument permits a precise weakening of its full-support assumption.

\begin{proposition}[Binary row-state count]\label{prob:binary-row-count}
Let $\Theta$ have directing law $\zeta$ on $(0,1)$, and conditional on $\Theta$ let $Y_j$ be independent Bernoulli$(\Theta)$ variables. Set $s=|\supp\zeta|$, allowing $s=\infty$. Among layered Markov representations with a deterministic output from the current state, the minimum state count at row $j$ is
\begin{equation}
 K_j=2\min(j,s).
 \label{prob:review:eq:binary-count}
\end{equation}
One representation attains these minima simultaneously. For infinitely supported $\zeta$ on $[0,1]$, the formula $K_j=2j$ remains valid even if there are endpoint atoms.
\end{proposition}
\begin{proof}
For each current symbol $b\in\{0,1\}$, choose past and future words as in the label-refined cut argument. Their joint-probability matrix is the Gram matrix of degree-$(j-1)$ Bernstein polynomials under
\[
 t^b(1-t)^{1-b}\,d\zeta(t).
\]
Its rank is $\min(j,s)$: for finite support this follows from Vandermonde evaluation; for infinite support a nonzero polynomial cannot vanish on the support. The Markov conditional-independence factorization at the cut bounds this rank by the number of states carrying output $b$. Summing over the two labels proves the lower bound. Endpoint weighting still leaves infinite support in the last case.

For infinite support, retain the count $S_j=\sum_{a\le j}Y_a$ and the current symbol $Y_j$. Posterior next-symbol probabilities depend only on the count, and $2j$ states have positive probability.

For finite $s$, write $\zeta=\sum_{\ell=1}^s w_\ell\delta_{t_\ell}$. Retain count and symbol through row $s-1$. At the next transition, conditional on count $k$, draw an atom index with probabilities proportional to $w_\ell t_\ell^k(1-t_\ell)^{s-1-k}$, then draw the next symbol using that atom's parameter. Retain the atom forever and use states (atom, current symbol). Conditional on every preceding word, this gives the required posterior mixture. The counts are $2j$ before row $s$ and $2s$ thereafter. For $s=1$, begin with the atom-and-symbol representation.
\end{proof}

These are abstract deterministic-output state minima. Applying the balanced common-moment lift imposes the additional physical-state cost. The underlying binary Hankel-rank mechanism appears in the exchangeable-process realization literature \cite{FP}; formula \eqref{prob:review:eq:binary-count} records the label-refined, row-dependent consequence and simultaneous attainment.

For $q$ symbols, let $S=\supp\zeta$ be a compact subset of the relative interior of the probability simplex, and define
\[
 h_S(d)=\dim\{p|_S:\deg p\le d\}.
\]
The label-$i$ Gram matrix is formed with the measure $\theta_i\,d\zeta$. Its null polynomials are those vanishing on $S$. Homogeneous degree-$d$ monomials span the same restriction space as polynomials of degree at most $d$, since $\sum_i\theta_i=1$. The same cut argument therefore proves
\begin{equation}
 K_j\ge q\,h_S(j-1).
 \label{prob:review:eq:hilbert}
\end{equation}
The full-simplex case gives the value $q\binom{j+q-2}{q-1}$. More generally $h_S$ is the filtered Hilbert function of the coordinate ring of the real Zariski closure of $S$ in the simplex hyperplane. If that closure has dimension $d$, its growth has order $j^d$. Thus latent algebraic dimension gives a physical row-state obstruction. A matching compatible positive realization for general proper algebraic supports is the additional theorem needed to turn this obstruction into a sharp realization law.

\subsection{Finite route information including the probability of success}

The route-capacity theorem is conditional on reaching the crown. Including the probability of reaching that crown gives a second optimization. Let $B\ge1$ be crown load and let $M\ge1$ be the number of added unit blocks in a finite closed one-root compressor, with no additional external load. Sum equilibrium to get root load $B+M$. Induction along the acyclic network gives
\[
 \PP(\text{visit }v)=\frac{W_v}{B+M},\qquad
 p:=\PP(\text{reach crown})=\frac{B}{B+M}.
\]
If $\Gamma$ is the route conditioned on crown success, the route optimum gives
\begin{equation}
 pH(\Gamma)\le\frac{B}{B+M}\log I(M-1)
 \le\frac{B(M-1)}{B+M}\frac{\log3}{3}
 <\frac{B\log3}{3}.
 \label{prob:review:eq:weighted-information}
\end{equation}
The integer-product bound uses $k\le3^{k/3}$ for every positive integer $k$. Congruent aspect-ratio-three rectangles attain the first bound for every budget; budgets $M=3m+1$ attain the second and approach the final constant. Hence the supremum of success probability times conditional route entropy is $B\log3/3$.

Let $J$ record the route on crown success and one symbol $\bot$ on every failure. With $h_2(p)=-p\log p-(1-p)\log(1-p)$,
\begin{equation}
 \max H(J)=h_2\!\left(\frac{B}{B+M}\right)
 +\frac{B}{B+M}\log I(M-1).
\end{equation}
The observable $J$ discards the route and location of every failure. The formula does not concern the entropy of the complete absorbed path. All logarithms in this section are natural.

\section{Resolution, recoverable parameters and noisy boundaries}\label{prob:recovery}
The spacing of encoding nodes controls what survives measurement noise.
We first bound Gaussian channel capacity at a prescribed spacing, then
identify the parameter quotient recoverable from infinitely many rows.
Finally, a convergent spatial boundary can be recovered whenever the
empirical noise law has a known deterministic limit, including noise that
depends on the clean path.

All logarithms and information quantities in this section use natural units.
For probability measures $P\ll Q$, write
$D(P\|Q)=\int\log(dP/dQ)\,dP$ and
$\chi^2(P\|Q)=\int(dP/dQ-1)^2\,dQ$.
Channel capacity means the supremum of mutual information over input laws.

Infinite observation laws will be compared using the product criterion
proved in Lemma~\ref{prob:product-criterion}.

\subsection{Minimum Gaussian channel capacity}\label{prob:gaussian-capacity}

Fix \(b,\sigma>0\). Let \(\mathcal C_\Delta\) be the infimum of binary-input channel capacity over disjoint finite conditional supports in \([-b,b]\), with combined minimum node separation at least \(\Delta\), followed by Gaussian noise of variance \(\sigma^2\).

Put

\[
d=\left\lfloor\frac{2b}{\Delta}\right\rfloor,\qquad
a=\frac{b^2}{\sigma^2},\qquad
D_d=d!\left(\frac{\Delta}{2\sigma}\right)^{2d}.
\]

\begin{theorem}[Minimum capacity at prescribed separation]\label{prob:minimum-capacity}

If \(d\ge2\) and \(4\sigma^2/\Delta^2\ge d\), then

\begin{equation}
\boxed{
\frac{D_d}{2}\exp\!\left(-\frac{4b\sqrt d}{\sigma}\right)
\le\mathcal C_\Delta
\le4\exp\!\left(2a+\frac{a}{2d}\right)D_d.
}
\label{prob:O.1.1}
\end{equation}

The upper bound is attained as a bound on the capacity of the parity/binomial encoder constructed below. Both inequalities remain valid if each conditional input distribution is required to have mean zero.

Consequently, with

\[
\kappa=1+2\log(\sigma/b),
\]

\begin{equation}
\boxed{
-\log\mathcal C_\Delta
=d\log d+\kappa d+O_{b,\sigma}(\sqrt d).
}
\label{prob:O.1.2}
\end{equation}

\end{theorem}
The term of order \(d\) depends on the noise-to-support ratio and will
locate the threshold in Theorem~\ref{prob:threshold-theorem}.

\begin{proof}
\emph{Lower bound.}
Interpolate the labels, then apply the inverse heat operator to undo
Gaussian smoothing of the polynomial. Its second moment bounds how little
information can remain.

Consider an admissible encoding whose combined support is \(t_1<\cdots<t_N\), and put \(m=N-1\le d\). Label the two supports by \(g(t_i)\in\{-1,1\}\), and let \(p\) be the degree-at-most-\(m\) interpolating polynomial. The Lagrange denominators satisfy

\[
\prod_{k\ne i}|t_i-t_k|
\ge\Delta^m(i-1)!(N-i)!.
\]

For every \(x\in[-b,b]\) and \(0\le\ell\le m\), differentiating the Lagrange products gives

\begin{equation}
\frac{|p^{(\ell)}(x)|}{\ell!}
\le A_m\binom m\ell(2b)^{m-\ell},
\qquad
A_m=\frac{2^m}{\Delta^m m!}.
\label{prob:O.1.3}
\end{equation}

Indeed, every remaining product has \(m-\ell\) factors of modulus at most \(2b\), and

\[
\sum_{i=1}^{m+1}\frac1{(i-1)!(m+1-i)!}
=\frac{2^m}{m!}.
\]

The inverse heat operator defines the polynomial
\(Q=e^{-(\sigma^2/2)\partial_x^2}p\). For standard Gaussian \(G\),
its Hermite expansion is

\[
Q(x+\sigma G)
=\sum_{\ell=0}^m
\frac{\sigma^\ell p^{(\ell)}(x)}{\ell!}\operatorname{He}_\ell(G).
\]

Hence \(\mathbb E Q(x+\sigma G)=p(x)\), while orthogonality and \eqref{prob:O.1.3} give

\[
\begin{aligned}
\mathbb E Q(x+\sigma G)^2
&=\sum_{\ell=0}^m
\frac{\sigma^{2\ell}p^{(\ell)}(x)^2}{\ell!}\\
&\le
A_m^2\sigma^{2m}m!
\sum_{r=0}^m\binom mr\frac{(4b^2/\sigma^2)^r}{r!}.
\end{aligned}
\]

For the ordinary Laguerre polynomial, the finite series gives

\begin{equation}
L_m(-u)
\le\sum_{r\ge0}\frac{(mu)^r}{(r!)^2}
\le e^{2\sqrt{mu}}
\qquad(u\ge0).
\label{prob:O.1.4}
\end{equation}

The final inequality follows by comparing the even terms of \(e^{2\sqrt{mu}}\), using \(\binom{2r}{r}\le4^r\). Thus

\begin{equation}
\mathbb E Q(O)^2
\le
\frac{(4\sigma^2/\Delta^2)^m}{m!}
\exp\!\left(\frac{4b\sqrt m}{\sigma}\right)
\le
\frac1{D_d}\exp\!\left(\frac{4b\sqrt d}{\sigma}\right).
\label{prob:O.1.5}
\end{equation}

The second inequality uses \(4\sigma^2/\Delta^2\ge d\), which makes the preceding expression nondecreasing for \(0\le m\le d\).

For fair input \(Y\in\{-1,1\}\), \(\mathbb E[YQ(O)]=1\), so
Cauchy--Schwarz with \(h(O)=\mathbb E[Y\mid O]\) gives

\[
\mathbb E h(O)^2\ge\frac1{\mathbb E Q(O)^2}.
\]

The binary posterior relative-entropy inequality

\[
D\!\left(\operatorname{Ber}\frac{1+h}{2}\,\middle\|\,
\operatorname{Ber}\frac12\right)\ge\frac{h^2}{2}
\]

therefore proves the lower bound in \eqref{prob:O.1.1}.

\medskip
\noindent\emph{Upper bound.}
Alternate labels along a binomial grid. Their signed difference is a
finite difference, whose convolution is controlled by a high Gaussian
derivative.

Use the parity/binomial distributions on

\[
x_u=\Delta(u-d/2),\qquad 0\le u\le d,
\]

with weights \(2^{1-d}\binom du\) on the designated parity. Write \(f_0,f_1\) for their Gaussian convolutions, \(\delta=f_0-f_1\), and \(q=(f_0+f_1)/2\). If \(U_1,\ldots,U_d\) are independent uniform variables on \([0,1]\), set

\[
V=\Delta\sum_{i=1}^d(U_i-1/2).
\]

Repeated use of the fundamental theorem of calculus gives the finite-difference representation

\begin{equation}
\delta(z)=(-1)^d2^{1-d}\Delta^d
\mathbb E\phi_\sigma^{(d)}(z-V).
\label{prob:O.1.6}
\end{equation}

For a deterministic shift \(v\),

\begin{equation}
\int
\frac{\phi_\sigma^{(d)}(z-v)^2}{\phi_\sigma(z)}\,dz
=\sigma^{-2d}e^{v^2/\sigma^2}
d!\,L_d(-v^2/\sigma^2).
\label{prob:O.1.7}
\end{equation}

This follows by exponential tilting of the Gaussian density and the translation formula for \(\operatorname{He}_d\). Applying \eqref{prob:O.1.4} yields

\[
\left\|\phi_\sigma^{(d)}(\,\cdot-v)\right\|_{L^2(1/\phi_\sigma)}
\le \sigma^{-d}\sqrt{d!}
\exp\!\left(\frac{v^2}{2\sigma^2}+
\frac{|v|\sqrt d}{\sigma}\right).
\]

Since \(|V|\le b\), and each summand in \(V\) has mean zero and range length \(\Delta\),

\[
\mathbb E e^{t|V|}
\le2e^{dt^2\Delta^2/8}.
\]

This follows from comparison with symmetric endpoints and
\(\cosh u\le e^{u^2/2}\). At \(t=\sqrt d/\sigma\),

\[
\mathbb E
\left\|\phi_\sigma^{(d)}(\,\cdot-V)\right\|_{L^2(1/\phi_\sigma)}
\le2e^a\sigma^{-d}\sqrt{d!}.
\]

Minkowski's inequality in \eqref{prob:O.1.6} consequently gives

\begin{equation}
\int\frac{\delta^2}{\phi_\sigma}\le16e^{2a}D_d.
\label{prob:O.1.8}
\end{equation}

The mixing law underlying \(q\) is the centred binomial grid law. Its variance is \(d\Delta^2/4\), so Jensen's inequality gives

\[
\frac{q(z)}{\phi_\sigma(z)}
\ge e^{-d\Delta^2/(8\sigma^2)}
\ge e^{-a/(2d)}.
\]

Since \(f_i-q=\pm\delta/2\),

\[
\chi^2(f_i\|q)
\le4e^{2a+a/(2d)}D_d.
\]

Averaging relative entropy to the reference \(q\) bounds mutual information for every binary input prior. This proves the upper bound in \eqref{prob:O.1.1}.

Finally, write \(2b/\Delta=d+\vartheta\), \(0\le\vartheta<1\). Stirling's formula gives

\[
-\log D_d
=d\log d+\kappa d-\tfrac12\log(2\pi d)
+2\vartheta+O_{b,\sigma}(d^{-1}),
\]

and \eqref{prob:O.1.2} follows.

\end{proof}

\subsection{The recoverable part of a parameter}\label{prob:recoverable-quotient}

Let the input alphabet have \(q\) symbols. Row \(j\) has output densities \(f_{j,1},\ldots,f_{j,q}\), and the full channel is the local product of these row channels. Write

\begin{equation}
\bar f_j=\frac1q\sum_{i=1}^q f_{j,i},\qquad
v_{j,i}=\frac{f_{j,i}}{\bar f_j}-1,
\qquad
S_j=\int v_jv_j^\top\bar f_j.
\label{prob:O.3.1}
\end{equation}

The values on \(\{\bar f_j=0\}\) do not matter. Assume each \(f_{j,i}>0\) almost everywhere relative to \(\bar f_j\). Gaussian convolutions satisfy this assumption. Let

\[
T=\{a\in\mathbb R^q:\mathbf1^\top a=0\},
\qquad A_n=\sum_{j\le n}S_j,
\]

and define the linear subspace

\begin{equation}
F=\{a\in T:\sup_n a^\top A_n a<\infty\},
\qquad H=T\cap F^\perp.
\label{prob:O.3.2}
\end{equation}

Restricted to \(T\), \(S_j\) is the Fisher information matrix at the
uniform mixing parameter. Thus \(F\) comprises contrasts with finite
total information; \(H\) comprises the recoverable directions.

\begin{theorem}[Recoverable parameter quotient]\label{prob:quotient-theorem}

Generate the input symbols independently with probabilities \(\theta=(\theta_1,\ldots,\theta_q)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  For parameters \(\theta,\theta'\) in the simplex interior, their infinite output laws are equivalent if and only if \(\theta-\theta'\in F\). Otherwise they are mutually singular.
\item
  One common estimator recovers the orthogonal projection \(P_H\theta\) almost surely for every parameter in the closed simplex. The projection is measurable from every noisy tail.
\item
  On the simplex interior, this quotient is maximal for almost-sure parameter recovery: any functional that takes different values at two parameters in one affine \(F\)-fibre cannot be consistently recovered at both.
\item
  The full path-channel capacity is finite if and only if \[
  \sum_j\operatorname{tr}S_j<\infty.
  \] When this holds, every conditional-path output law is equivalent to \(\bigotimes_j\bar f_j\).
\end{enumerate}

Thus \(q>2\) permits partial parameter recovery even when total capacity is infinite.

\end{theorem}
\begin{proof}
\emph{Product-law equivalence.}

The row density at parameter \(\theta\) is

\[
p_{j,\theta}=\bar f_j(1+\theta^\top v_j).
\]

For two interior parameters let \(\eta=\min_i\{\theta_i,\theta_i'\}>0\), and put \(a=\theta-\theta'\). Since

\[
q\eta\le p_{j,\theta}/\bar f_j,\ p_{j,\theta'}/\bar f_j\le q,
\]

their squared Hellinger distance satisfies

\begin{equation}
\frac1{4q}\,a^\top S_ja
\le
\int(\sqrt{p_{j,\theta}}-\sqrt{p_{j,\theta'}})^2
\le
\frac1{4q\eta}\,a^\top S_ja.
\label{prob:O.3.3}
\end{equation}

Lemma~\ref{prob:product-criterion} gives assertion~1. The subspace claim for \(F\) follows from the triangle inequality in the seminorm \(\{\sum_j a^\top S_ja\}^{1/2}\).

\medskip
\noindent\emph{A common estimator.}
Project the accumulated row statistics onto \(H\) and divide by their
information matrix. Its coupling to \(F\) creates a bias, controlled by a
positive-semidefinite block inequality.

Let \(u=\mathbf1/q\), and write \(\theta-u=h+f\), with \(h\in H\), \(f\in F\). If \(H=\{0\}\), the claimed quotient is constant. Otherwise put

\[
B_n=P_HA_nP_H|_H.
\]

Then \(\lambda_{\min}(B_n)\to\infty\). To see this, a bounded subsequence of minimum eigenvalues would give unit vectors in \(H\) converging to a nonzero vector with finite total information, contradicting \(H\cap F=\{0\}\).

At all sufficiently large \(n\), define

\begin{equation}
\widehat h_n=B_n^{-1}\sum_{j\le n}P_Hv_j(O_j).
\label{prob:O.3.4}
\end{equation}

Because \(\mathbb E_\theta v_j(O_j)=S_j\theta\), its bias is

\[
\mathbb E_\theta\widehat h_n-h
=B_n^{-1}P_HA_nP_Ff.
\]

The restriction \(P_FA_nP_F\) is uniformly bounded, since every vector of a finite basis of \(F\) has finite total information. Write its uniform operator bound as \(M\). The positive-semidefinite block inequality gives

\[
\|\mathbb E_\theta\widehat h_n-h\|^2
\le\frac{M\|f\|^2}{\lambda_{\min}(B_n)}.
\]

Also, \(p_{j,\theta}/\bar f_j\le q\) throughout the closed simplex. Independence therefore gives

\[
\operatorname{Cov}_\theta(\widehat h_n)\preceq qB_n^{-1}.
\]

Choose deterministic epochs \(n_k\) with \(\lambda_{\min}(B_{n_k})\ge k^3\), and keep the estimate at \(n_k\) until epoch \(n_{k+1}\). The mean-square error is summable along these epochs, so Chebyshev and Borel--Cantelli give almost-sure convergence to \(h=P_H\theta\). Removing finitely many observations changes neither \(F\), \(H\), nor the conclusion. This proves assertion 2.

Equivalence of the laws at two parameters in a fibre rules out a sequence of estimators converging in probability to different values under those two laws. This proves assertion 3.

\medskip
\noindent\emph{Capacity and finite information within fibres.}

Under a uniform input, the posterior probability of symbol \(i\) is \((1+v_{j,i})/q\). The function \(\psi(t)=(1+t)\log(1+t)-t\) has second derivative at least \(1/q\) on \([-1,q-1]\). Hence

\begin{equation}
\frac{\operatorname{tr}S_j}{2q^2}
\le C_j
\le\max_i\log(1+(S_j)_{ii})
\le\operatorname{tr}S_j.
\label{prob:O.3.5}
\end{equation}

For each finite set of rows, the chain rule and conditional independence bound the capacity by the sum of its row capacities; independent optimizing inputs attain that sum. Mutual information with a countable output sequence is the supremum over its finite-coordinate sigma fields, so the same equality holds for the infinite product, including value infinity. This proves the finite-capacity criterion. For a deterministic input path, its row's squared Hellinger distance to \(\bar f_j\) is at most the selected diagonal entry of \(S_j\), so the summable-trace case also gives the stated product equivalence.

For an interior \(\theta_0\), put \(\eta_0=\min_i\theta_{0,i}\).
If \(\theta-\theta_0\in F\), the bound
\(p_{j,\theta_0}\ge q\eta_0\bar f_j\) gives

\begin{equation}
D(P_\theta\|P_{\theta_0})
\le\frac1{q\eta_0}
\sum_j(\theta-\theta_0)^\top S_j(\theta-\theta_0).
\label{prob:O.3.6}
\end{equation}

The right side is uniformly bounded on the simplex fibre, whose
parameter-to-observation channel therefore has finite capacity.

\end{proof}

\subsection{A sharp separation threshold}\label{prob:separation-threshold}

\begin{theorem}[Separation threshold, including equality]\label{prob:threshold-theorem}

Fix a real constant \(c\). For all sufficiently large \(j\), prescribe

\begin{equation}
\Delta_j=
2b\frac{\log\log j-\log\log\log j+c}{\log j}.
\label{prob:O.2.1}
\end{equation}

Use binary scalar encoders in \([-b,b]\), with a local conditional product channel and independent Gaussian noise of fixed variance \(\sigma^2>0\). Put

\[
\kappa=1+2\log(\sigma/b).
\]

Then:

\begin{itemize}
\item
  If \(c\le\kappa\), the parity/binomial encoders have finite total noisy-channel capacity, and their conditional-path and Bernoulli-parameter output laws are equivalent to one common product law.
\item
  If \(c>\kappa\), every encoding satisfying the prescribed minimum separations has infinite total capacity, and the estimator of Theorem~\ref{prob:quotient-theorem} recovers every Bernoulli directing parameter almost surely.
\end{itemize}

Both conclusions allow arbitrary changes in finitely many initial rows.

\end{theorem}
\begin{proof}

Write \(L=\log j\), \(\ell=\log L\), \(m=\log\ell\), \(q=\ell-m+c\), and \(d=\lfloor L/q\rfloor\). If \(S_j=-\log D_d\), then

\[
S_j
=\frac Lq\{\ell-\log q+\kappa\}+O(\ell).
\]

Since

\[
\log q=m+\frac{c-m}{\ell}
+O\!\left(\frac{m^2}{\ell^2}\right),
\]

we obtain

\begin{equation}
S_j-L
=\frac{(\kappa-c)L}{q}
+\frac{(m-c)L}{\ell q}
+O\!\left(\frac{Lm^2}{\ell^2q}+\ell\right).
\label{prob:O.2.2}
\end{equation}

For \(c<\kappa\), the first term is positive and of order \(L/\ell\). The explicit parity upper bound in \eqref{prob:O.1.1} is therefore summable.

For \(c=\kappa\), the first term vanishes, and

\[
S_j-L\sim\frac{L\log\ell}{\ell^2}>0.
\]

This also gives a summable parity-capacity bound: after substitution \(L=\log j\), the comparison integral is bounded by an integral of \(e^{-\sqrt L}\) for large \(L\).

For \(c>\kappa\), \eqref{prob:O.2.2} is negative with magnitude of order \(L/\ell\). The error \(O(\sqrt d)\) in the universal lower bound \eqref{prob:O.1.1} is smaller. Consequently every row capacity is at least \(1/j\) eventually. The capacity series diverges, and Theorem~\ref{prob:quotient-theorem} gives the asserted common consistent estimator.

\end{proof}

The scale of a finer transition is described by the Lambert function:

\[
\Delta_j\approx
\frac{2b}{\log j}
W\!\left(e^\kappa\log j\right),
\]

where \(W(x)e^{W(x)}=x\). The theorem settles every fixed \(c\) in \eqref{prob:O.2.1}, including equality. Finer schedules at the Lambert-function scale require sharper error control.

\subsection{Realizing a prescribed quotient}\label{prob:physical-quotient}

For example, take three input symbols and retain only the two-component
mixture prescribed by
\[
 K=\begin{pmatrix}1&0\\0&1\\1/2&1/2\end{pmatrix}.
\]
Then $\theta K=(r,1-r)$ with $r=\theta_1+\theta_3/2$. We will recover
$r$ from every noisy tail while making the remaining information within
each fibre arbitrarily small.

\begin{theorem}[Physical realization of a statistical quotient]\label{prob:quotient-realization}

Let \(K\) be any \(q\times r\) stochastic matrix, and fix Gaussian noise of variance \(\sigma^2>0\). There are row-dependent centred encoders with disjoint finite supports in a fixed interval \([-b,b]\), and noiseless decoders that recover every original symbol, such that for iid input probabilities \(\theta\):

\begin{itemize}
\item
  the infinite noisy output laws at \(\theta,\theta'\) are equivalent if and only if \(\theta K=\theta'K\);
\item
  the vector \(\theta K\) is recovered almost surely from every noisy tail;
\item
  each row uses at most \(2qr\) nodes.
\end{itemize}

Moreover, the resulting noisy experiment can be made arbitrarily close in Le Cam distance to the experiment that observes \(\theta K\) directly. The noisy experiment admits a decoder that recovers that quotient almost surely, while its additional information inside every quotient fibre can be made arbitrarily small.

For \(b<1/2\), these encoders have a physical realization in the unit horizontal square with positive variable masses, disjoint row interiors, positive contact clearance at every used contact, material mass one, vertical material moment one, root load two, and boundary load one.

The geometry and decoder can be shared over all full-support parameters \(\theta\). Zero-probability blocks may be omitted for boundary parameters. This construction belongs to the variable-mass observation class of Section~\ref{prob:universal}; finite gross split energy is not a hypothesis.

\end{theorem}

\begin{proof}
\emph{Encoding and product equivalence.}

Choose \(0<t_1<\cdots<t_r<b\), distinct positive numbers \(c_1,\ldots,c_q\), and a strictly positive square-summable sequence \(\varepsilon_j\) small enough that all numbers \(t_a+\varepsilon_jc_i\) are distinct and lie in \((0,b)\). Set

\[
\mu_i=\sum_{a=1}^r\frac{K_{ia}}2
(\delta_{t_a}+\delta_{-t_a}),
\]

\begin{equation}
\kappa_{j,i}=
\sum_{a=1}^r\frac{K_{ia}}2
\bigl(\delta_{t_a+\varepsilon_jc_i}
+\delta_{-(t_a+\varepsilon_jc_i)}\bigr).
\label{prob:O.4.1}
\end{equation}

These centred laws have disjoint supports, so their coordinates decode
the input symbol.

Write \(f_i=\mu_i*N(0,\sigma^2)\) and
\(f_{j,i}=\kappa_{j,i}*N(0,\sigma^2)\). Retaining the latent atom and
sign compares Gaussian means separated by \(\varepsilon_jc_i\).
Data processing gives

\begin{equation}
\chi^2(f_{j,i}\|f_i),\
\chi^2(f_i\|f_{j,i})
\le e^{\varepsilon_j^2c_i^2/\sigma^2}-1.
\label{prob:O.4.2}
\end{equation}

Retaining the input label gives the same bound with \(\max_i c_i\)
for every row mixture. Summability and Lemma~\ref{prob:product-criterion}
give

\begin{equation}
P_\theta^O
\sim
\left[
\sum_{a=1}^r(\theta K)_a
\frac{N(t_a,\sigma^2)+N(-t_a,\sigma^2)}2
\right]^{\otimes\mathbb N}.
\label{prob:O.4.3}
\end{equation}

The displayed Gaussian mixture identifies its weights: its characteristic function is the nonvanishing Gaussian factor times \(\sum_a(\theta K)_a\cos(t_at)\), and the cosine functions at distinct positive \(t_a\) are linearly independent.

For an explicit estimator, choose frequencies \(\omega_1,\ldots,\omega_r\) such that the matrix \((\cos(t_a\omega_k))_{k,a}\) is invertible. Such frequencies exist by that linear independence. Empirical averages of \[
e^{\sigma^2\omega_k^2/2}\cos(\omega_kO_j)
\] converge almost surely to \(\sum_a(\theta K)_a\cos(t_a\omega_k)\). Independence and boundedness give the strong law for the centred averages; \(\varepsilon_j\to0\) gives convergence of their means. Inverting the matrix recovers \(\theta K\) from every tail. Equality of \(\theta K\) gives equivalence in \eqref{prob:O.4.3}, and unequal values give singular laws through the disjoint events defined by the estimator.

To quantify the comparison, let \(Q_r\) denote the iid Gaussian-mixture reference with weights \(r\). Retaining the latent input label, atom, and sign gives the Gaussian relative-entropy bound

\begin{equation}
\sup_\theta D(P_\theta^O\|Q_{\theta K})
\le\Gamma,\qquad
\Gamma=\frac{(\max_i c_i)^2}{2\sigma^2}
\sum_j\varepsilon_j^2.
\label{prob:O.4.4}
\end{equation}

The tail decoder sends \(P_\theta^O\) to the point mass at \(\theta K\). Conversely, given \(\theta K=r\), the reference kernel generates \(Q_r\), whose total-variation distance from \(P_\theta^O\) is at most \(\sqrt{\Gamma/2}\). Therefore the Le Cam distance is at most \(\sqrt{\Gamma/2}\). Rescaling the strictly positive sequence \(\varepsilon_j\) makes this arbitrarily small.

For any prior on \(\Theta\), writing \(R=\Theta K\), the same relative-entropy decomposition conditional on \(R\) gives

\begin{equation}
I(\Theta;O\mid R)\le\Gamma.
\label{prob:O.4.5}
\end{equation}

Thus the quotient is recovered almost surely, and the residual parameter information has a uniform prescribed upper bound.

\medskip
\noindent\emph{Mechanical balance.}

Use one block per active atom of \(\kappa_{n,i}\), with occupancy
\(p_{n,i,a,\pm}=\theta_iK_{ia}/2\), and independent successive row
states. Alternate short axes \(e_n\) and use crossing contacts
\(te_n+se_{n+1}\). Each conditional encoder is centred, so incoming
and outgoing contact means equal the block centre. A centred square
root contacts the first-row centres.

Choose long side one and short width smaller than both the row's minimum
separation and \(1-2b\). This gives unit-square containment, disjoint row
interiors and positive clearance. Apply
Lemma~\ref{prob:centred-routing-masses} to obtain the positive masses,
normalization and independent row law conditional on escape.

\end{proof}

\suppressfloats[t]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=1.35cm,>=Latex,
 every node/.style={font=\small}]
 \fill[inkblue!5] (0,0)--(4,0)--(2,3)--cycle;
 \foreach \xx/\hh in {.8/1.2,1.6/2.4,2/3,2.4/2.4,3.2/1.2}
   \draw[quietgray!60] (\xx,0)--(\xx,\hh);
 \draw[inkblue,thick] (0,0)--(4,0)--(2,3)--cycle;
 \draw[warmorange,very thick] (1.6,0)--(1.6,2.4);
 \fill[warmorange] (1.6,.7) circle (2.5pt);
 \fill[warmorange] (1.6,1.7) circle (2.5pt);
 \node[anchor=east] at (1.5,.7) {$\theta$};
 \node[anchor=east] at (1.5,1.7) {$\theta'$};
 \node[below left] at (0,0) {$\theta_1=1$};
 \node[below right] at (4,0) {$\theta_2=1$};
 \node[above] at (2,3) {$\theta_3=1$};
 \node[below,text=warmorange] at (1.6,0) {$r=3/5$};
 \draw[->,inkblue,thick] (.2,-.8)--(3.8,-.8);
 \node[above] at (2,-.8) {changing $r$};
 \node[below] at (.2,-.8) {$r=1$};
 \node[below] at (3.8,-.8) {$r=0$};
 \node[anchor=west,align=left,text width=5.2cm] at (4.55,2.1)
   {Along a vertical fibre:\\[3pt]
    $\theta K=\theta'K$.\\[3pt]
    The noisy laws are equivalent.};
 \node[anchor=west,align=left,text width=5.2cm] at (4.55,.45)
   {Between different fibres:\\[3pt]
    the noisy laws are singular,\\
    and the infinite tail identifies $r$.};
\end{tikzpicture}
\caption{Recovering a quotient of a three-symbol parameter. The triangle is
the probability simplex, and each vertical segment has constant
$r=\theta_1+\theta_3/2$. For this prescribed $K$, the theorem realizes these
segments as the equivalence classes of noisy output laws. Equivalence allows
residual finite statistical information within a fibre; it prevents an
almost-sure distinction between two parameters in that fibre.}
\label{prob:fig:recoverable-quotient}
\end{figure}

\begin{corollary}\label{prob:arbitrary-contrast}
Every linear subspace \(F\subseteq\mathbf1^\perp\) occurs as the space of statistically indistinguishable parameter contrasts in a physical construction of Theorem~\ref{prob:quotient-realization}.
\end{corollary}
\begin{proof}

Let \(F\subseteq T=\mathbf1^\perp\) be any linear subspace, and let \(h_1,\ldots,h_s\) be a basis of \(H=T\cap F^\perp\). For sufficiently small \(\epsilon>0\), the strictly positive stochastic matrix

\[
K_{i,a}=\frac1{s+1}+\epsilon h_a(i)
\quad(1\le a\le s),
\]

\[
K_{i,0}=\frac1{s+1}-\epsilon\sum_{a=1}^s h_a(i)
\]

has \(\ker K^\top\cap T=F\), with the obvious row-vector interpretation of \(\theta K\). Apply Theorem~\ref{prob:quotient-realization}.

\end{proof}

\subsection{Recovering a convergent spatial boundary}\label{prob:noisy-boundary}

\begin{theorem}[Recovery from a deterministic empirical noise law]
\label{prob:empirical-noise-limit}
Suppose $X_n\to X_\infty$ almost surely in $\R^k$, and observe
$O_n=X_n+\xi_n$. Assume
\begin{equation}
 \frac1N\sum_{n=1}^N\delta_{\xi_n}\Longrightarrow\eta
 \quad\text{almost surely},
 \label{prob:empirical-noise-law}
\end{equation}
where $\eta$ is a known deterministic probability measure.
Then $X_\infty$ is measurable from every observed tail.
The noise may depend on the clean path and may be dependent across rows.
No boundedness, moment or density assumption is required.

In particular, the conclusion holds for stationary ergodic noise with
known marginal law $\eta$, under any joint coupling with the convergent
clean path.
\end{theorem}

\begin{proof}
Write $\varphi_\eta(t)=\int e^{i\langle t,x\rangle}\eta(dx)$.
The absolute difference between
\[
 \frac1N\sum_{n=1}^Ne^{i\langle t,O_n\rangle}
 \quad\hbox{and}\quad
 e^{i\langle t,X_\infty\rangle}
       \frac1N\sum_{n=1}^Ne^{i\langle t,\xi_n\rangle}
\]
is bounded by the Ces\`aro mean of
$|e^{i\langle t,X_n\rangle}-e^{i\langle t,X_\infty\rangle}|$,
which tends to zero. Thus \eqref{prob:empirical-noise-law} gives
\begin{equation}
 \frac1N\sum_{n=1}^Ne^{i\langle t,O_n\rangle}
 \longrightarrow
 e^{i\langle t,X_\infty\rangle}\varphi_\eta(t).
 \label{prob:empirical-noise-phase}
\end{equation}
Choose $t_\ell>0$ decreasing to zero so that
$\varphi_\eta(t_\ell e_i)\ne0$ for every coordinate $i$ and every $\ell$;
continuity at zero permits this. Dividing the corresponding limits
in \eqref{prob:empirical-noise-phase} recovers
$e^{it_\ell(X_\infty)_i}$.
For every finite real $x$,
\[
 \frac{\operatorname{Arg}(e^{it_\ell x})}{t_\ell}=x
 \quad\text{for all sufficiently large }\ell,
\]
where $\operatorname{Arg}$ is the principal argument. This measurable
limit recovers $X_\infty$. Deleting any finite prefix leaves the
Ces\`aro limits unchanged.

For stationary ergodic noise, the pointwise ergodic theorem
\cite{Birkhoff1931} gives the required empirical characteristic-function
limits. The argument is pathwise on their probability-one event, so
dependence on the clean path causes no change.
\end{proof}

\begin{remark}[The reference frame]
For a nonconstant random variable $A$, the choices
\[
 X_n=A,\qquad \xi_n=-A,\qquad O_n=0
\]
leave the position undetermined by every observed tail. Here the empirical
noise law is the random measure $\delta_{-A}$, so the deterministic limit
in the theorem is doing necessary work. If the cat moves a block and its
ruler together, the reading stays fixed while both change position in the room.
\end{remark}

\begin{theorem}[Spatial limits survive independent additive noise]\label{prob:noisy-limit-theorem}

Suppose \(X_n\to X_\infty\) almost surely, with all variables in a known compact interval. Observe \(O_n=X_n+\xi_n\), where the \(\xi_n\) are independent copies of one fixed known probability law, independent of the complete clean path. Then \(X_\infty\) is measurable from every noisy tail. No moments or density of the noise law are required.

\end{theorem}
\begin{proof}
The iid empirical noise law converges almost surely to its known marginal. Apply \cref{prob:empirical-noise-limit}.
\end{proof}

\begin{corollary}[Every convergent spatial limit]\label{prob:vector-noisy-limit}
Suppose $X_n\to X_\infty$ almost surely in $\R^k$. Let
$O_n=X_n+\xi_n$, where the $\xi_n$ are iid with a fixed known law on
$\R^k$ and are independent of the complete clean path. Then $X_\infty$
is measurable from every noisy tail. Neither boundedness of the clean path
nor moments or a density for the noise law are required.
\end{corollary}
\begin{proof}
Apply \cref{prob:empirical-noise-limit} to the empirical law of the iid noise vectors. Dependence between coordinates of one noise vector is allowed.
\end{proof}

\subsubsection{Consequences for finite-energy stacks}

Theorem~\ref{prob:finite-energy} implies convergence of the original scalar coordinate. Therefore its limit \(X_\infty\) survives every fixed additive-noise law in the above sense. For any input variable \(U\),

\begin{equation}
I(U;O_1,O_2,\ldots)\ge I(U;X_\infty).
\label{prob:O.5.1}
\end{equation}

If the lifted boundary law \(\nu\) is nonatomic and mutually singular with every nonzero translate, Corollary~\ref{bd:rigidity} gives \(X_\infty=Z_\infty\). Hence

\begin{equation}
I(Z_\infty;O_1,O_2,\ldots)=\infty,
\label{prob:O.5.2}
\end{equation}

because a nonatomic variable that is measurable from the observations has arbitrarily fine equiprobable finite partitions. Corollary~\ref{prob:vector-noisy-limit} gives the same conclusion for vector observations. In particular, every realization in the finite-energy class of a uniform sphere boundary in dimension at least two has infinite mutual information with its complete noisy spatial trajectory under any fixed known iid additive noise law; translation rigidity of the sphere is proved in Section~\ref{bd:v:c.6.-uniform-spheres-and-failure-of-projectionwise-tests}.

The repeated-diamond example gives a different attainable behaviour. With independent fair signs \(\epsilon_n\), choose

\[
X_{2n}=0,\qquad X_{2n-1}=a_n\epsilon_n,
\qquad Z_\infty=\sum_{n\ge1}a_n\epsilon_n,
\qquad \sum_n a_n^2<\infty.
\]

For Gaussian observations,

\begin{equation}
I(Z_\infty;O_1,O_2,\ldots)
\le I((\epsilon_n);O_1,O_2,\ldots)
\le\frac1{2\sigma^2}\sum_n a_n^2<\infty.
\label{prob:O.5.3}
\end{equation}

The last inequality compares each odd-row Gaussian channel with the centred Gaussian reference. Even rows contain no input information. For \(a_n=b\,2^{-n}\), the lifted boundary is uniform on \([-b,b]\), and the bound is \(b^2/(6\sigma^2)\).

A physical realization uses a central block at the origin in each even row and two blocks centred at \((\pm a_n,\pm h_n)\) in the intervening odd row, with \(h_n=h_0\,2^{-n}\). Use contacts at the odd-row centres for both entry and merger. Horizontal rectangles of long side \(3/4\), odd-row short width \(h_n\), and subsequent even-row short width \(4h_n\) give positive clearances and nonoverlap after taking \(b,h_0\) small enough. The standard row weights give positive masses and the usual normalization. Gross energy is finite because \(\sum_n(a_n^2+h_n^2)<\infty\).

For the Gaussian example, every deterministic sign path produces an \(\ell^2\) shift of a Gaussian product. The two-sided chi-square product argument shows that all such output laws, and their mixtures, are equivalent to the same Gaussian product. Thus its noisy tail is trivial, although the lifted boundary is nonatomic.

\subsubsection{A Gaussian information identity}
\begin{theorem}\label{prob:occupation-information}

Consider a scalar full-contraction realization of a centred boundary law \(\nu\) whose escape-conditioned positions have the occupation-energy identity

\begin{equation}
\mathbb E\!\left[\sum_{n\ge0}X_n^2\mid\mathrm{escape}\right]
=\operatorname{Var}(\nu)
\label{prob:O.5.4}
\end{equation}

Assume throughout that the observations are conditioned on escape.

For independent Gaussian noise of variance \(\sigma^2\), let \(Q=N(0,\sigma^2)^{\otimes\mathbb N}\). Then, under the escape-conditioned law,

\begin{equation}
\boxed{
I((X_n);(O_n))+D(P_O\|Q)
=\frac{\operatorname{Var}(\nu)}{2\sigma^2}.
}
\label{prob:O.5.5}
\end{equation}

In particular,

\begin{equation}
\boxed{
I(Z_\infty;(O_n))
\le\frac{\operatorname{Var}(\nu)}{2\sigma^2}<\infty.
}
\label{prob:O.5.6}
\end{equation}

\end{theorem}
The binary constructions in Sections~\ref{bd:binary_atomless} and
\ref{bd:atomic_occupation} establish the occupation identity
\eqref{prob:O.5.4} for every compact absolutely continuous law and every
compact countably supported law, after centring.

\begin{proof}
By \eqref{prob:O.5.4}, the scalar path belongs to \(\ell^2\) almost surely. Its conditional Gaussian output law has relative entropy \(\sum_nX_n^2/(2\sigma^2)\) from \(Q\). Average this identity and apply the relative-entropy chain rule to obtain \eqref{prob:O.5.5}. Given the clean scalar path, the observations depend only on the independent noises; data processing proves \eqref{prob:O.5.6}.

Every conditional path-output law is equivalent to \(Q\) for almost every clean path. This follows directly from two-sided Gaussian chi-square products, since \[
\chi^2(N(x_n,\sigma^2)\|N(0,\sigma^2))
=e^{x_n^2/\sigma^2}-1
\] and the sum is finite for \(x\in\ell^2\). Therefore the marginal output law is equivalent to \(Q\). More precisely, the joint law of \((Z_\infty,O)\) is equivalent to \(\nu\otimes Q\), so the posterior law of \(Z_\infty\) given the entire noisy trajectory is equivalent to \(\nu\) almost surely.

\end{proof}

The binary constructions give \eqref{prob:O.5.4} because component
selection and mergers occupy scalar position zero, while each selected
centred martingale increment occupies one row; orthogonality sums their
squares. Thus every compact absolutely continuous law admits this finite
information bound and a nonatomic posterior equivalent to the prior.
The dependent-digit Cantor law of Section~\ref{bd:markov_cantor} also
qualifies, as does every atomless law satisfying the hereditary overlap
hypothesis of Section~\ref{bd:binary_atomless}. The translation-rigid
nonatomic case instead forces recovery by \eqref{prob:O.5.2}.
All these statements concern the specified scalar observation map
conditioned on escape. Absorbed paths may remain forever at a nonzero
position and have a different occupation identity.

\section{Realization in the target dimension}\label{bd:d:part-a.-realization-in-the-target-dimension}

A finite law has a positive minimum separation between distinct original
positions. We build its force transitions with temporary offsets, shrink
those offsets into disjoint neighbourhoods, then remove them at a finite
row. Constant unary tails preserve the attained pair. The geometric
rescaling may depend on the finite law and its atom separations.

\begin{theorem}[Finite martingale couplings in their target dimension]\label{bd:d:theorem}\label{bd:finite_dimension}
Let \(\pi\) be any finitely supported martingale coupling on
\(\mathbb R^k\times\mathbb R^k\). Then \(\pi\) has a realization
using \(k\) horizontal coordinates, positive variable masses, finite
rows, pairwise disjoint box interiors within every row, geometric mass
centres, and positive clearance at every contact.

All nontrivial splitting and merging, and every change of the incoming
resultants, occurs before one finite row. At that row the
original/lifted pair is \(\pi\), and each terminal original
state continues through a constant unary tail. Material mass and
vertical material moment are one, root load is two, and boundary load is
one.

The geometry is bounded and has finite gross energy. After an
orientation-preserving affine normalization of the whole construction it
fits into the unit horizontal box. The normalization may depend on the
finite coupling, including its number of original atoms. This statement
does not assert realization of every law already lying in a specified
fixed box while retaining a prescribed external bound on footprint
diameter.

\end{theorem}

We first give the scalar construction. The vector extension in
Section~\ref{bd:d:a.6.-every-finite-vector-coupling-in-exactly-its-prescribed-dimension}
uses the same offsets along one coordinate and removes them inside
disjoint neighbourhoods of the target vectors. The last two sections
treat compact diagonal laws and conditional independent sums, for which
infinite support still permits realization in the target dimension.

\subsection{Conditional laws and separated temporary positions}\label{bd:d:a.1.-conditional-laws-and-separated-temporary-positions}

Write the distinct original atoms in increasing order, \[
x_1<\cdots<x_m,\qquad \mathbb P(X=x_j)=p_j>0.
\] Let \(\kappa_j\) be the finite conditional law of \(Z\) given
\(X=x_j\), so its mean is \(x_j\). Repeated atoms in each \(\kappa_j\)
are combined.

Choose exponents \[
2>t_1>t_2>\cdots>t_m>1.
\] For \(m>1\), put \(\delta=\min_j(t_j-t_{j+1})\), \(c=1+\delta/8\),
and \(d=3\delta/4\). If \(m=1\), use \(c=9/8\), \(d=3/4\). Set \begin{equation}
g_n=c^ng_0,\qquad q_{n,j}=e^{-g_nt_j}.
\label{bd:d:eq:A.1}
\end{equation} Thus the positive offsets \(q_{n,j}\) increase with \(j\), in the
same order as the \(x_j\).

The row schedule is \[
R_\ell=1+2^{-\ell},\qquad \alpha_\ell=2^{-\ell-1}.
\] The first coalescing row will be row \(3\); subsequent moving
vertical rows have indices \(\ell_n=3+2n\). Choose \(g_0\) sufficiently
large that \[
(c-1)g_0\ge\log16,
\] \begin{equation}
dg_0\ge\log16+4\log2,
\qquad d(c-1)g_0\ge2\log2.
\label{bd:d:eq:A.2}
\end{equation} Then, for all \(n\ge0\), \begin{equation}
q_{n+1,j}\le q_{n,j}/16,
\label{bd:d:eq:A.3}
\end{equation} \begin{equation}
q_{n+1,j+1}\ge16q_{n,j}/\alpha_{\ell_n}.
\label{bd:d:eq:A.4}
\end{equation} For \eqref{bd:d:eq:A.4}, use \(t_j-ct_{j+1}\ge d\) and \(\alpha_{3+2n}=2^{-4-2n}\).
The last inequality in \eqref{bd:d:eq:A.2} makes the logarithmic separation persist as
\(n\) increases. For a single original atom the neighbor inequalities
are unnecessary.

The ratios \(q_{n,j}/\alpha_{\ell_n}\) decrease by at least a factor of
four at each step. Increase \(g_0\) further to make their initial
maximum smaller than any desired positive constant.

Initially perform a common affine change of the target coordinates so
that every \(x_j\) and every atom of every \(\kappa_j\) lies in
\([-\varepsilon,\varepsilon]\), where \begin{equation}
0<\varepsilon<\min_jq_{1,j}/100.
\label{bd:d:eq:A.5}
\end{equation} This scaling preserves all martingale relations. At the end one may
invert the common affine change, obtaining the original prescribed pair
in bounded one-dimensional geometry.

Put \[
b_j=x_j+q_{0,j}.
\] These temporary original positions are ordered and widely separated.

\subsection{The finite splitting and merging construction}\label{bd:d:a.2.-the-finite-splitting-and-merging-construction}

Fix a component $j$, and let $z$ denote the conditional lifted atom
chosen within it. The position pair passes through the following stages:
\[
\begin{array}{c|cc}
 \text{stage}&\text{original position}&\text{lifted position}\\ \hline
 \text{component selected}&b_j&b_j\\
 \text{conditional atom selected}&q_{0,j}+z&q_{0,j}+z\\
 \text{component merged}&b_j&q_{0,j}+z\\
 \text{offset removed}&x_j&z
\end{array}
\]
The merger retains the chosen atom in the lift; subsequent transitions
remove the common offset from both coordinates.

The root in row zero has incoming resultant and geometric centre
\(\sum_jp_jb_j\). It sends force \(R_1p_j\) at contact \(b_j\) to the
component block in row one. One sufficiently large bounded root interval
contains all these contacts with positive clearance.

The row-one component block has incoming resultant and centre \(b_j\),
mass \(\alpha_1p_j\), and outgoing contacts \[
q_{0,j}+z,\qquad z\in\operatorname{supp}\kappa_j,
\] with forces \(R_2p_j\kappa_j(\{z\})\). Their mean is \(b_j\). A
component interval centred at \(b_j\) with half-length \(3\varepsilon\)
contains all these contacts with positive clearance, by \eqref{bd:d:eq:A.5}. The
component intervals are disjoint.

In row two, use one atom block centred at each \(q_{0,j}+z\). Choose its
positive half-length small enough that all atom intervals in the row
have disjoint interiors. It has mass \(\alpha_2p_j\kappa_j(\{z\})\), and
sends its remaining force through the same contact \(q_{0,j}+z\) to the
component's coalescing block in row three.

The row-three incoming resultant in component \(j\) is \(b_j\). Its
canonical incoming prefix, conditional on the selected atom, is
\(q_{0,j}+z\). This block will also begin removal of the temporary
offset, using the intervals defined next.

\subsection{Removing the offsets without crossing}\label{bd:d:a.3.-removing-the-offsets-without-crossing}

At vertical row \(\ell_n=3+2n\), component \(j\) has incoming resultant
\[
x_j+q_{n,j}
\] and sends its entire remaining force to a single contact
\(x_j+q_{n+1,j}\). Its required geometric mass centre is \begin{equation}
x_j+T_{n,j},\qquad
T_{n,j}=
\frac{R_{\ell_n}q_{n,j}-R_{\ell_n+1}q_{n+1,j}}{\alpha_{\ell_n}}.
\label{bd:d:eq:A.6}
\end{equation} Use the interval centred there with endpoints \begin{equation}
x_j+q_{n+1,j}/2,\qquad
x_j+2T_{n,j}-q_{n+1,j}/2.
\label{bd:d:eq:A.7}
\end{equation} Its incoming resultant and its outgoing contact lie strictly in its
interior. Indeed, \eqref{bd:d:eq:A.3} and \(R_\ell=\alpha_\ell+R_{\ell+1}\) give
\(T_{n,j}>q_{n,j}\), while the right endpoint is less than \[
x_j+4q_{n,j}/\alpha_{\ell_n}.
\] By \eqref{bd:d:eq:A.4}, the left endpoint of component \(j+1\) is at least \[
x_{j+1}+8q_{n,j}/\alpha_{\ell_n}
>x_j+4q_{n,j}/\alpha_{\ell_n}.
\] Thus all intervals in the row have disjoint interiors. The order of
the prescribed original atoms makes this separation easier to satisfy.

At the first such row, \(n=0\), the incoming contacts are
\(q_{0,j}+z\), rather than just their resultant. They also lie strictly
inside \eqref{bd:d:eq:A.7}: their deviations from \(x_j+q_{0,j}\) are at most
\(2\varepsilon\), whereas \eqref{bd:d:eq:A.5} makes these deviations much smaller than
the available left and right margins.

In the intermediate horizontal row \(\ell_n+1\), use a sufficiently
small interval centred at \(x_j+q_{n+1,j}\). It receives and sends force
through its centre, leading to the next vertical row. These intermediate
intervals can be chosen disjoint because their centres are strictly
ordered.

Every force and moment equation holds with mass \(\alpha_\ell p_j\). At
a vertical transition, the canonical prefix changes by \[
(x_j+q_{n+1,j})-(x_j+q_{n,j})=q_{n+1,j}-q_{n,j}.
\] Therefore a route with selected atom \(z\) has canonical position
\(z+q_{n,j}\) at every vertical state, and original position
\(x_j+q_{n,j}\).

\subsection{Removing the offsets at a finite row}\label{bd:d:a.4.-exact-removal-at-a-finite-row}

Once the offsets and centre corrections are small compared with the
minimum separation of the $x_j$, each component can finish inside its
own disjoint interval.

For \(m>1\), let \[
\gamma=\min_j(x_{j+1}-x_j)>0.
\] Since \(q_{n,j}/\alpha_{\ell_n}\to0\), choose a finite \(N\ge1\) such
that \begin{equation}
\max_j q_{N,j}/\alpha_{\ell_N}<\gamma/100.
\label{bd:d:eq:A.8}
\end{equation} At this row, send the remaining force of component \(j\) directly to
contact \(x_j\), thereby removing the offset. The required mass
centre is \[
x_j+T_j^*,\qquad T_j^*=R_{\ell_N}q_{N,j}/\alpha_{\ell_N}.
\] Give the parent interval left endpoint \(x_j-\gamma/10\) and right
endpoint \(x_j+2T_j^*+\gamma/10\). Its centre is correct, both contacts
are strictly inside, and \eqref{bd:d:eq:A.8} makes the intervals disjoint. For
\(m=1\), choose any small positive clearance and then take \(N\) large
enough to keep this final interval bounded.

The next row has one small interval centred at each \(x_j\). Continue
each through a constant unary tail. The original/lifted pair from this
row onwards is \((x_j,z)\) with the prescribed probabilities. No
further energy is expended.

\subsection{Normalization and energy}\label{bd:d:a.5.-normalization-and-energy}

Every row has total load \(R_\ell\) and total mass \(\alpha_\ell\). Thus
\[
\sum_\ell\alpha_\ell=1,\qquad
\sum_\ell\ell\alpha_\ell=1,\qquad
R_0=2,\qquad \lim_\ell R_\ell=1.
\] The escape probability from a state in row \(\ell\) is \(1/R_\ell\),
so conditioning on escape preserves all the intended component and atom
probabilities. At the designated finite cut, conditioning on being live
gives the same normalized pair.

Every interval centre and contact lies in one bounded interval. The full
stopped canonical prefixes are also bounded: at a vertical absorption
they equal \(z+T_{n,j}\), and all ratios \(q_{n,j}/\alpha_{\ell_n}\) are
bounded. The finite initial stages and final removal are bounded as
well. Hence the canonical martingale is bounded and the gross energy is
finite.

If one wants an explicit unit-interval version, choose the parking
offsets so that \(\max_jq_{0,j}/\alpha_3\le1/256\), and then choose the
target scaling in \eqref{bd:d:eq:A.5}. All used positions and mass centres can then be
placed strictly inside the unit interval. The root and final intervals
can also be chosen there. The full stopped canonical process lies in
\([-1/16,1/16]\), yielding \(D\le1/128\) in these scaled coordinates.

\subsection{Finite vector couplings in their prescribed dimension}\label{bd:d:a.6.-every-finite-vector-coupling-in-exactly-its-prescribed-dimension}

For a finite vector coupling, order the original atoms
$x_j\in\mathbb R^k$ by their first coordinate, breaking ties arbitrarily.
Use offsets $q_{n,j}e_1$ and conditional laws $\kappa_j$ of mean $x_j$.
Scale the target into $[-\varepsilon,\varepsilon]^k$ with
\eqref{bd:d:eq:A.5}. Only the first coordinate needs the offset correction;
all boxes remain axis-aligned.

The root selects the component at \(x_j+q_{0,j}e_1\). The component
splits to the finitely many points \(z+q_{0,j}e_1\), which lie in a cube
of half-side \(3\varepsilon\) centred at the component's incoming point.
The components' cubes are disjoint because their first-coordinate
parking gaps dominate the target coordinates. The finite atom points
within a component are distinct vectors, so small axis-aligned atom
cubes have disjoint interiors. They merge into the corresponding
component block in row three.

The coalescing component box has first-coordinate interval \eqref{bd:d:eq:A.7}, with
\(x_j\) there replaced by \(x_j^{(1)}\), and in every other coordinate
an interval of half-length \(3\varepsilon\) centred at \(x_j^{(a)}\).
Its geometric centre is \[
x_j+T_{n,j}e_1.
\] The moment equations in the first coordinate are \eqref{bd:d:eq:A.6}. In every
other coordinate, the incoming conditional mean, mass centre, and
outgoing contact coordinate all equal \(x_j^{(a)}\). Therefore the
complete vector moment equation holds.

The scalar separation proof only needs
$x_{j+1}^{(1)}\ge x_j^{(1)}$, so the boxes stay disjoint during offset
removal. The lifted prefix is $z+q_{n,j}e_1$.

For the final removal, let \[
\Delta=\min_{i\ne j}\|x_i-x_j\|_\infty>0.
\] Wait until \(\max_jq_{N,j}/\alpha_{\ell_N}<\Delta/100\). Use a cube
of half-side \(\Delta/10\) centred at \(x_j+T_j^*e_1\), where
\(T_j^*=R_{\ell_N}q_{N,j}/\alpha_{\ell_N}\). It contains the incoming
point \(x_j+q_{N,j}e_1\) and outgoing contact \(x_j\) strictly. Any two
cube centres remain at \(\ell^\infty\) distance at least
\(\Delta-2\max_jT_j^*>0.96\Delta\), so their interiors are disjoint.
Tiny terminal cubes at the \(x_j\) continue through constant unary
tails. The original/lifted vector pair is then \(\pi\).

For a single original atom, choose any small positive final cube radius
and shrink the remaining offset sufficiently before removing it. All
normalization and finite-energy statements carry over. An affine
normalization of the bounded construction gives unit-cube containment.

The contact graph in this construction is simple: all randomness is
generated by splitting to distinct atom blocks, followed by coalescence.
Parallel labelled contacts are unnecessary.

\subsection{Compact diagonal laws in their prescribed dimension}\label{bd:d:a.7.-every-compact-diagonal-law-in-exactly-its-prescribed-dimension}

Let \(A\) have any compact probability law \(\nu\) on \(\mathbb R^k\).
There is a realization in \(k\) horizontal coordinates with \[
\mathbf X_\infty=\mathbf Z_\infty=A
\quad\text{on escape},
\] using axis-aligned boxes with geometric mass centres, positive
masses, finite rows, and strict contact clearance. It is a tree and has
merge energy zero.

The incoming resultant averages the boundary point $A$ and all future
material midpoints within its cell. The current midpoint has positive
weight, which keeps the resultant strictly inside the footprint even
when the law charges subdivision boundaries.

Choose a closed bounding box \(C_0\) with the support of \(\nu\) in its
interior, and subdivide dyadically in every coordinate. Assign points on
subdivision boundaries by a fixed half-open convention. Retain only
cells of positive \(\nu\)-mass. The physical footprint of a cell is its
closure, so distinct footprints in a row may share boundaries but have
disjoint interiors.

Write \(C_n(A)\) for the assigned row-\(n\) cell and \(c_n(A)\) for its
geometric midpoint. For a positive cell \(C\) in row \(n\), define the
incoming resultant \begin{equation}
x_n(C)=\frac{1}{R_n}\left(
\mathbb E[A\mid C_n=C]
+\sum_{j\ge n}\alpha_j\,
\mathbb E[c_j(A)\mid C_n=C]
\right).
\label{bd:d:eq:A.9}
\end{equation} The series is absolutely convergent because the centres remain in the
fixed bounding box and \(\sum_{j\ge n}\alpha_j=R_n-1\).

Give this cell load \(R_n\nu(C)\), mass \(\alpha_n\nu(C)\), and mass
centre equal to its geometric midpoint. Send force \(R_{n+1}\nu(D)\) to
a child \(D\) at the child's incoming point \(x_{n+1}(D)\). Conditional
expectation in \eqref{bd:d:eq:A.9} gives the balance \begin{equation}
R_nx_n(C)=\alpha_n c_C+
R_{n+1}\sum_{D\subset C}\frac{\nu(D)}{\nu(C)}x_{n+1}(D).
\label{bd:d:eq:A.10}
\end{equation} The force sum follows from $R_n=\alpha_n+R_{n+1}$.

The coefficients in \eqref{bd:d:eq:A.9} sum to $R_n$. All points lie in
$\overline C$, and the positively weighted midpoint is interior, so
$x_n(C)$ is interior. The same holds for each child contact. A child's
interior lies in its parent's interior, giving positive clearance in
both boxes even at dyadic subdivision boundaries.

There is a unique parent for each state. The canonical increment on a
transition is \(x_{n+1}(D)-x_n(C)\), so the canonical process equals the
original incoming resultant at every live state. At absorption both
become the cell midpoint. On escape, both converge to \(A\), because
\(x_n(C_n(A))\) belongs to a nested sequence of cell closures with
diameter tending to zero.

The full stopped canonical process remains in the bounding box, hence
has finite gross energy. The row loads and masses give the standard
normalization. No parallel contact labels are used.

\subsection{Compact infinite convolutions have summable support radii}\label{bd:v:e.3.-compact-infinite-convolutions-have-summable-support-radii}

Compactness of an independent sum controls every possible contact:
coordinate extrema add across independent finite supports, and partial
sums stay in the convex hull of the terminal support.

Let \(S=\sum_n\xi_n\) converge in \(L^2\), with independent centred
finite-support increments, and assume \(S\) has compact support \(K\).
For every partial sum, \[
S_N=\sum_{n<N}\xi_n
=\mathbb E[S\mid\xi_0,\ldots,\xi_{N-1}],
\] so \(S_N\in\operatorname{conv}(K)\) almost surely.

For coordinate \(j\), let \[
a_{n,j}=\min\operatorname{supp}(\xi_n^{(j)}),\qquad
b_{n,j}=\max\operatorname{supp}(\xi_n^{(j)}).
\] Centering gives \(a_{n,j}\le0\le b_{n,j}\). Independence and finite
support show that the minimum and maximum of the \(j\)-th partial-sum
support are \(\sum_{n<N}a_{n,j}\) and \(\sum_{n<N}b_{n,j}\).
Hence \[
\sum_n b_{n,j}\le\sup_{x\in K}x_j,
\qquad
\sum_n(-a_{n,j})\le-\inf_{x\in K}x_j.
\] It follows that \begin{equation}
\sum_n\max_{a\in\operatorname{supp}\xi_n}\|a\|_\infty
\le\sum_{j=1}^k\sum_n\max\{-a_{n,j},b_{n,j}\}
\le\sum_{j=1}^k\left(\sup_Kx_j-\inf_Kx_j\right).
\label{bd:v:eq:E.7}
\end{equation} In particular, the support radii are summable, and every possible
sequence of increment values gives an absolutely convergent sum.

\subsection{Finite original support with conditional infinite convolutions}\label{bd:d:a.8.-finite-original-support-with-conditional-infinite-convolutions}

Finite original support also permits independent infinite tails: separate
the original atoms first, then realize each sufficiently small tail
inside its component's neighbourhood. Suppose \(X\) has distinct values \(x_1,\ldots,x_m\in\mathbb R^k\), and
each conditional lifted law has a representation \begin{equation}
Z\mid\{X=x_j\}\ \overset d=\ x_j+\sum_{n\ge0}\xi_{n,j},
\label{bd:d:eq:A.11}
\end{equation} where, for each \(j\), the increments are independent, centred, and
finitely supported, their series converges in \(L^2\), and its law is
compactly supported. Then the complete joint law has a
realization in \(k\) physical horizontal dimensions with
geometric-centre axis-aligned boxes, finite rows, positive masses, and
positive contact clearance.

Compactness gives \begin{equation}
\sum_n\max_{a\in\operatorname{supp}\xi_{n,j}}\|a\|_\infty<\infty.
\label{bd:d:eq:A.12}
\end{equation} This is \eqref{bd:v:eq:E.7} applied to each conditional law.

If \(m>1\), put \(\Delta=\min_{i\ne j}\|x_i-x_j\|_\infty\). Choose a
common finite \(N\) so that \begin{equation}
\max_{a\in\operatorname{supp}\xi_{n,j}}\|a\|_\infty<\Delta/100
\quad\text{for every }j\text{ and every }n\ge N.
\label{bd:d:eq:A.13}
\end{equation} For one original atom, choose any fixed positive neighborhood radius
and use it in place of \(\Delta\). This choice of \(N\) is unchanged by
a common scaling of all target coordinates, because both sides of \eqref{bd:d:eq:A.13}
scale by the same factor.

Select the component \(j\) at its temporary position
\(b_j=x_j+q_{0,j}e_1\), with offsets ordered by the first coordinates of
\(x_j\). Generate the first \(N\) independent factors while the
component remains there. With labelled contacts, one factor uses
contacts \(b_j+a\), weighted by its finite probability law, between
consecutive blocks both centred at \(b_j\). The incoming resultant
remains \(b_j\). Every factor is centred, so the force and moment
equations hold.

All conditional target laws can first be scaled into
\([-\varepsilon,\varepsilon]^k\). The support-radius bound then puts
each coordinate of every factor in \([-2\varepsilon,2\varepsilon]\). A
component cube of half-side \(3\varepsilon\) therefore contains all
prefix contacts, including the coordinates other than the first. Widely
separated parking offsets make these cubes disjoint.

After the finite prefix, pause the factor generation. At this point the
canonical prefix in component \(j\) is \[
x_j+\sum_{n<N}\xi_{n,j}+q_{0,j}e_1,
\] while its original incoming resultant is \(b_j\). Apply the radial
offset removal from Sections~\ref{bd:d:a.3.-removing-the-offsets-without-crossing} and~\ref{bd:d:a.4.-exact-removal-at-a-finite-row}, then remove the offset at a
finite row. The argument depends only on the original incoming
resultants and contacts, so the already generated random canonical
prefix is carried through unchanged apart from the telescoping offset
correction.

The offset clock must use the starting depth \(H\) after the
finite prefix. Replace \(\alpha_{3+2n}\) in the preceding offset construction by
\(\alpha_{H+2n}\); the initial logarithmic separation condition becomes
\[
dg_0\ge\log16+(H+1)\log2,
\] while its preserved increment remains \(2\log2\). The finite prefix
length, and hence \(H\), is known before choosing the parking scale.
Thus there is no circular dependence between the target scaling, the
prefix, and the offset clock.

After removal, resume the remaining independent factors in small
disjoint cubes centred at the prescribed \(x_j\). Cubes of half-side
\(\Delta/10\) contain every tail contact by \eqref{bd:d:eq:A.13}, and different
component cubes have disjoint interiors. With labelled contacts, the
original incoming resultant is now \(x_j\) at every subsequent
row, while the canonical limit has the required conditional law.

Parallel contacts can also be eliminated. Replace each finite-factor
step by a split to distinct atom blocks centred at \(b_j+a\), followed
by coalescence into the component block. Each atom block uses a contact
at its centre, so its geometric centre and incoming resultant agree.
Choose the atom cubes sufficiently small to have disjoint interiors. Two
physical rows per factor suffice, and the shifted-depth clock uses this
known prefix length. After removal of the parking offsets, the original
positions in these temporary atom rows are \(x_j+\xi_{n,j}\). They tend
to \(x_j\) because \eqref{bd:d:eq:A.12} implies the support radii tend to zero. Thus
the simple-graph construction has the same prescribed original and lifted
boundary laws.

The full stopped canonical process remains bounded by compactness of the
conditional partial sums and the offset estimates. Hence its energy is
finite. Standard row loads and masses preserve the normalization
throughout the inserted prefix, offset-removal phase, and infinite tail.

This class includes finite mixtures whose conditional lifted laws are
translated uniform boxes or compact Bernoulli convolutions, with
arbitrary mixing probabilities and arbitrary distinct original
locations.

\subsection{What this leaves open}\label{bd:d:what-this-leaves-open}

For a general non-diagonal compact coupling, eventual original positions
need not have a positive separation. Removing the auxiliary coordinate
then requires a construction compatible across all refinements. The
finite theorem and the conditional-convolution extension resolve their
stated classes; convergence of finite physical approximations alone
does not resolve this compatibility problem.

\section{When the energy infimum is attained}\label{bd:v:part-e.-attainment-of-the-net-energy-infimum}

Energy includes absorbed routes as well as the escaped boundary law.
Equality in the split or net-energy variance bound forces all
corresponding absorbed endpoints to coincide. Since every block has
positive material mass, this restricts every reachable block and can
prevent attainment.

We keep the full escaped pair $((X,0),(Z,0))$ fixed and ask how small the
split cost $D$, the merge cost $C$, and their difference can be. Write
\[
 v_Z=\mathbb E\|Z-\mathbb EZ\|^2,\qquad
 v_X=\mathbb E\|X-\mathbb EX\|^2,\qquad
 \delta=\mathbb E\|Z-X\|^2=v_Z-v_X.
\]
All costs include the auxiliary coordinates; root load is two and
boundary load is one.

\begin{theorem}[Sharp energy costs and gross nonattainment]\label{bd:energy_infima}
For every compact realizable vector pair,
\[
 \inf D=v_Z,\qquad \inf C=\delta,\qquad \inf(D-C)=v_X.
\]
Every realization satisfies
\begin{equation}\label{bd:energy_excess}
 D-v_Z\geq C-\delta\geq0.
\end{equation}
One sequence of realizations approaches all three bounds simultaneously.
It preserves positive masses, geometric mass centres, finite rows,
positive individual contact clearances, and the prescribed full boundary pair.
The split infimum is attained precisely when $Z$ is constant. The merge
infimum is attained precisely when $X=Z$ almost surely. In addition, for
all $a,b\geq0$,
\[
 \inf(aD+bC)=av_Z+b\delta.
\]
These infima depend only on the two marginals of the prescribed pair.
\end{theorem}
\begin{proof}
Let $\widetilde Z$ be the full stopped lifted endpoint under the
unconditioned route law. Escape and absorption each have probability
$1/2$. The martingale energy identity and total variance give
\begin{equation}
 D=\operatorname{Var}_{\rm esc}(\widetilde Z)
   +\operatorname{Var}_{\rm abs}(\widetilde Z)
   +\tfrac12\|m_{\rm esc}-m_{\rm abs}\|^2\geq v_Z.
 \label{bd:split_variance}
\end{equation}
Equality forces every absorbed lifted endpoint to equal
$M=(\mathbb EZ,0)$. At a positive-mass block $v$, a prefix with lifted
position $z_\gamma$ has absorbed endpoint $z_\gamma+c_v-x_v$. All such
prefixes must therefore coincide. Their conditional mean is $x_v$, so
$c_v=M$. Thus every reachable block has the same geometric centre.
Nonoverlapping interiors permit at most one block per row. Distinct
contact labels cannot create distinct lifted prefixes at its child,
because those prefixes must also coincide. Hence the escaped lifted law
is constant. A unary stack gives the converse.

For the merge cost, let $h(v)$ be the probability of escape from $v$.
The escaped merge identity is
\begin{equation}
 \delta=\sum_v h(v)C_v\leq C.
 \label{bd:merge_escape}
\end{equation}
Every positive-mass block satisfies $h(v)\leq1-m_v/W_v<1$.
If $\delta>0$, some summand has $h(v)C_v>0$, which makes the inequality
strict. If $\delta=0$, the pair is diagonal and the tree construction of
Section~\ref{bd:d:a.7.-every-compact-diagonal-law-in-exactly-its-prescribed-dimension}
has $C=0$.

The same variance argument for the original endpoint gives $D-C\ge v_X$,
which combines with $C\geq\delta$ to give \eqref{bd:energy_excess}.
The delayed construction of Section~\ref{bd:v:b.6.-sharp-energy-infima}
approaches $D=v_Z$ and $C=\delta$ simultaneously. It therefore proves
the net and nonnegative weighted infima as well.
\end{proof}

\subsection{The net energy and independent increments}
For the same physical class and compact realizable pair, the net infimum
is \begin{equation}
\inf(D-C)=\mathbb E\|X-\mathbb EX\|^2.
\label{bd:v:eq:E.1}
\end{equation} We allow finitely many labelled point contacts at each finite
cut, including several between the same two blocks. Their resultant
determines the original state, while the lift records the chosen
contact. When equality leaves one block per row, these choices account
for all remaining randomness.

\begin{theorem}[Attainment of the net energy minimum]\label{bd:v:theorem-5}\label{bd:energy_attainment}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(X\) is nonconstant, the infimum in \eqref{bd:v:eq:E.1} is unattained.
\item
  If \(X=m\) almost surely, the infimum is zero. It is attained if and
  only if the compact law of \(Z-m\) is an infinite convolution of
  centred finite-support probability laws: there exist independent
  centred finite-support random vectors \(\xi_n\) such that \begin{equation}
  Z\overset{d}=m+\sum_{n\ge0}\xi_n,
  \label{bd:v:eq:E.2}
  \end{equation} where the series converges in \(L^2\).
\item
  If the route model permits at most one point contact between each pair
  of blocks, attainment occurs only for a constant pair \(X=Z=m\).
\end{enumerate}

In \eqref{bd:v:eq:E.2}, compactness of the resulting law automatically implies the
stronger bound \begin{equation}
\sum_n\max_{a\in\operatorname{supp}\xi_n}\|a\|_\infty<\infty.
\label{bd:v:eq:E.3}
\end{equation} The support-radius bound in
Section~\ref{bd:v:e.3.-compact-infinite-convolutions-have-summable-support-radii}
therefore applies to every compact law in \eqref{bd:v:eq:E.2}.
\end{theorem}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.22cm,y=1.07cm,>=Stealth,font=\small]
 \draw[dashed,gray!65] (0,.2)--(0,4.35);
 \foreach \y in {3.75,2.15,.55} {
  \filldraw[fill=blue!5,draw=blue!65!black,thick]
    (-2,\y-.22) rectangle (2,\y+.22);
  \fill[black] (0,\y) circle (2pt);
  \node[above] at (0,\y+.22) {$m$};
 }
 \node[anchor=east] at (-2.3,3.75) {row $n$};
 \node[anchor=east] at (-2.3,2.15) {row $n+1$};
 \node[anchor=east] at (-2.3,.55) {row $n+2$};
 \draw[->,orange!80!black,thick] (-1.25,3.53)--(-1.25,2.38)
   node[midway,left] {$m-a_n$};
 \draw[->,orange!80!black,thick] (1.25,3.53)--(1.25,2.38)
   node[midway,right] {$m+a_n$};
 \draw[->,orange!80!black,thick] (-.72,1.93)--(-.72,.78)
   node[midway,left] {$m-a_{n+1}$};
 \draw[->,orange!80!black,thick] (.72,1.93)--(.72,.78)
   node[midway,right] {$m+a_{n+1}$};
 \node[anchor=west,align=left] at (3.15,3.4)
   {$X_n=m$ on every route};
 \node[anchor=west,align=left] at (3.15,2.25)
   {$Z_n=m+\displaystyle\sum_{j<n}\xi_j$};
 \node[anchor=west,align=left] at (3.15,1.0)
   {$\xi_j=\pm a_j$ independently\\in this binary example};
\end{tikzpicture}
\caption{The contact-labelled support graph for an attaining
constant-original construction. There is one block in each row and all
resultants and geometric centres are $m$. Two equally weighted contacts
at $m\pm a_n$ illustrate one centred increment. Both lead to the same
next block, so the next contact choice is independent of the previous
choice after conditioning on escape. The original coordinate remains
$m$, while the canonical lift adds the chosen increments. The theorem
allows any finite centred contact law at each row.}
\label{bd:fig:independent_contacts}
\end{figure}

\subsection{Equality forces one block per row}\label{bd:v:e.1.-equality-forces-one-block-per-row}

The unconditional coalescence identity is \[
D-C=2\operatorname{Var}(\mathbf X_\infty^{\rm full}),
\] where vector variance means expected squared Euclidean distance from
the mean. Decomposing according to escape and absorption gives \begin{equation}
D-C=
\operatorname{Var}_{\rm esc}(\mathbf X_\infty)
+\operatorname{Var}_{\rm abs}(\mathbf X_\infty)
+\frac12\|m_{\rm esc}-m_{\rm abs}\|^2.
\label{bd:v:eq:E.4}
\end{equation} The prescribed escaped vector is \((X,0)\). Equality in \eqref{bd:v:eq:E.1}
therefore forces the absorbed original endpoint to be the constant \[
M=(\mathbb EX,0).
\] Every reachable positive-mass block has positive absorption
probability, so every block mass centre equals \(M\).

Two positive-side-length boxes with the same geometric centre have
intersecting interiors. Hence there is at most one reachable block in
each row. On escape, the original incoming resultant at each row is
consequently deterministic. Its limit is deterministic as well. This
contradicts nonconstant \(X\), proving the first assertion.

The same argument applies to any class of full-dimensional footprints
for which each mass centre lies in the footprint's interior. Geometric
centres of boxes are one sufficient condition.

\subsection{The constant-original case}\label{bd:v:e.2.-the-constant-original-case}

Suppose \(X=m\) and equality holds. There is one block in each row, with
mass centre \(M=(m,0)\). Write \(W_n\) for its load and \(x_n\) for its
full incoming resultant. The row moment equations give \begin{equation}
W_n(x_n-M)=W_{n+1}(x_{n+1}-M).
\label{bd:v:eq:E.5}
\end{equation} The product is independent of \(n\). Since \(W_n\to1\) and the
escaped original limit is \(M\), this constant is zero. Thus \begin{equation}
x_n=M\quad\text{for every }n.
\label{bd:v:eq:E.6}
\end{equation}

At row \(n\), condition on escape and choose a contact label \(e\) with
probability \(f_{n,e}/W_{n+1}\). Every contact leads to the same next
block. The contact choices at different rows are therefore independent.
Their displacement vectors \[
\widetilde\xi_n=y_{n,e}-M
\] have finite support and mean zero, by the incoming moment equation at
the child.

Finite gross energy gives \[
\sum_n\mathbb E\|\widetilde\xi_n\|^2<\infty,
\] because the physical load weights \(W_{n+1}\) are bounded below by
the positive boundary load. Consequently the lifted limit is the \(L^2\)
sum \[
\mathbf Z_\infty=M+\sum_n\widetilde\xi_n.
\] Its auxiliary coordinate is prescribed to be zero. Independence and
zero means imply that the sum of the auxiliary variances is zero. Every
auxiliary increment is therefore zero. Taking the first \(k\)
coordinates proves the necessity of \eqref{bd:v:eq:E.2}.

This one-block configuration also excludes any additional branch with
zero escape probability: its continuing load tends to the positive
boundary load.

\subsection{Converse physical realization}\label{bd:v:e.4.-converse-physical-realization}

Suppose \eqref{bd:v:eq:E.2} holds. After normalizing the support of \(Z\) into
\([-1/8,1/8]^k\), its mean \(m\) lies in the same cube. Equation \eqref{bd:v:eq:E.7}
shows that every coordinate of every increment has absolute value at
most \(1/4\).

Use one box in each row, all centred at \(M=(m,0)\), with target side
lengths \(3/4\) and one fixed positive auxiliary side length. Give row
\(n\) the standard load and mass \[
W_n=1+2^{-n},\qquad m_n=2^{-n-1}.
\] For each atom \(a\) of \(\xi_n\), use a labelled contact at
\((m+a,0)\) between rows \(n\) and \(n+1\), carrying force \[
W_{n+1}\,\mathbb P(\xi_n=a).
\] The contact barycentre is \(M\), so every force and moment equation
holds. These contacts have target clearance at least \(1/8\); auxiliary
clearance is positive. There is one box per row, so rowwise nonoverlap
is automatic.

The original process is identically \(M\), and the escaped canonical
increments have the prescribed independent laws. The resulting full
boundary is \(((m,0),(Z,0))\).

At each row the split and merge contributions agree: \[
D_n=C_{n+1}=W_{n+1}\mathbb E\|\xi_n\|^2.
\] Their sums are finite, and \(D=C\). This proves sufficiency and
net-energy attainment. The auxiliary coordinate is unused and can be
omitted; the attaining construction already exists in \(k\)
horizontal coordinates.

\subsection{The role of contact labels and examples}\label{bd:v:e.5.-the-role-of-contact-labels-and-examples}

With only one point contact between successive blocks, the centered
increment at each row is zero. Thus \eqref{bd:v:eq:E.2} reduces to \(Z=m\).
Distributed unlabelled contact forces do not provide additional route
randomness in the model under discussion.

With finitely many prescribed contact labels per row, the
characterization includes finite lifted laws and the compact laws of
absolutely summable independent finite digits. For example, independent
symmetric signs \(\varepsilon_n\in\{-1,1\}\) give \[
\sum_{n\ge0}2^{-n-1}\varepsilon_n
\sim\operatorname{Unif}[-1,1],
\] so the complete collapse of a uniform law attains \(D-C=0\). For the
scaled law \(\operatorname{Unif}[-b,b]\) with the standard schedule
above, the explicit costs are \[
D=C=b^2\sum_{n\ge0}(1+2^{-n-1})4^{-n-1}=\frac{10b^2}{21}.
\] The variance lower bound for each gross energy is \(b^2/3\); the net
infimum is attained. Ternary digits give the
analogous attainment for the centered classical Cantor distribution.
More generally, every compact Bernoulli convolution is covered by the
same one-block-per-row construction.

The characterization concerns factorization into independent finite
laws. A compact law lacking every nontrivial finite-support convolution
factor cannot attain the net-energy infimum through a nonconstant lifted
boundary, even when a different physical construction realizes its
complete contraction.

\subsection{Strictly convex support obstructs attainment}\label{bd:v:e.6.-strictly-convex-support-obstructs-attainment}

Suppose \(k\ge2\), and the convex hull of the compact support of \(\nu\)
is a full-dimensional strictly convex compact body. Then \(\nu\) has no
nonconstant finite-support convolution factor.

Indeed, if \(\nu=\alpha*\lambda\) with \(\alpha\) a nonconstant finite
law, then \[
\operatorname{conv}(\operatorname{supp}\nu)=P+L,
\qquad
P=\operatorname{conv}(\operatorname{supp}\alpha),
\qquad
L=\operatorname{conv}(\operatorname{supp}\lambda).
\] The compactness of \(\nu\) forces \(\lambda\) to have compact
support. The polytope \(P\) is nontrivial. If \(P\) has dimension less
than \(k\), a nonzero functional perpendicular to its affine span
exposes all of \(P\). If \(P\) has dimension \(k\), a facet normal
exposes a face of dimension \(k-1\ge1\). In either case, some nonzero
functional exposes a face \(F_P\) containing a segment.

The face of the Minkowski sum exposed by the same functional is
\(F_P+F_L\), where \(F_L\ne\varnothing\). It contains a translate of
that segment. This contradicts strict convexity, proving the assertion.

Consequently, whenever such a law permits complete contraction, its
net-energy infimum zero is unattained. In particular, the uniform law on
a Euclidean ball is absolutely continuous and permits complete
contraction, while its strictly convex support excludes net-energy
attainment.

The uniform law on a box has an attaining construction. For independent
signs \(\varepsilon_{n,j}\), use the independent finite vector
increments \[
\xi_n=2^{-n-1}(b_1\varepsilon_{n,1},\ldots,b_k\varepsilon_{n,k}).
\] Their sum is uniform on \(\prod_j[-b_j,b_j]\), and the standard
one-block-per-row realization has \[
D=C=\frac{10}{21}\sum_jb_j^2.
\] Thus complete contraction is available for both ball and box laws,
while the geometric shape of the convex support separates their
net-energy attainment behaviour.

\subsection{A compact purely atomic example with unattained net infimum}\label{bd:v:e.7.-a-compact-purely-atomic-example-with-unattained-net-infimum}

Let \begin{equation}
S=\{0\}\cup\{2^{-2^n}:n\ge2\},
\qquad
\nu=\sum_{n\ge2}2^{-(n-1)}\delta_{2^{-2^n}}.
\label{bd:v:eq:E.8}
\end{equation} This is an infinite compactly supported purely atomic probability
law. The set \(S\) has the additive Sidon property: an equality
\(s_1+s_2=s_3+s_4\) with all \(s_i\in S\) forces equality of the two
unordered pairs, including multiplicity.

To check this, sums of two different positive elements have two distinct
nonzero binary digits. A doubled positive element has its single nonzero
digit at exponent \(2^n-1\), which is never another \(2^m\) for
\(n,m\ge2\). A sum involving zero has its nonzero digit at an exponent
\(2^n\). These cases are distinct, and within each case the summands are
determined.

If \(\nu=\alpha*\lambda\) with both factors nonconstant, choose distinct
\(a_1,a_2\in\operatorname{supp}\alpha\) and distinct
\(b_1,b_2\in\operatorname{supp}\lambda\). The four points \(a_i+b_j\)
lie in \(S\) and satisfy \[
(a_1+b_1)+(a_2+b_2)=(a_1+b_2)+(a_2+b_1).
\] The Sidon property makes the two unordered pairs equal. Matching
\(a_1+b_1\) to either element of the second pair forces \(a_1=a_2\) or
\(b_1=b_2\), a contradiction. Thus \(\nu\) is indecomposable under
convolution.

Since \(\nu\) has infinite support, it cannot itself be a translate of a
finite law. Therefore it has no nonconstant finite-support convolution
factor, and the attainment theorem excludes net-energy zero.

Nevertheless, all its atoms are linked by translation overlaps. Every
overlap-invariant function is constant on the atoms, so
\(\mathcal I_\nu\) is trivial and the complete-contraction theorem
realizes \(X=\mathbb E\nu\), \(Z\sim\nu\). This gives an
explicit scalar, purely atomic law whose complete contraction has
net-energy infimum zero and no attaining physical realization in the
stated class.

\subsection{Dependent Cantor digits and convolution indecomposability}

Dependence between neighbouring digits gives a singular continuous
example with the same failure of attainment. The dependence is the
obstruction: independent convolution factors would have to divide the
digit positions between themselves.

\begin{proposition}[A singular continuous indecomposable law]
\label{bd:markov_indecomposable}
Let $q\geq4$ be an integer, and let $(B_n)_{n\geq1}$ be a binary Markov
chain with positive initial probabilities and a fixed transition matrix
$Q$ whose four entries are positive and whose rows differ. The law $\nu$
of
\[
 Z=\sum_{n\geq1}q^{-n}B_n
\]
is singular continuous, has trivial translation invariant, and is
indecomposable under convolution: in every factorization
$\nu=\alpha*\beta$, at least one factor is a point mass.
Consequently the complete contraction $(\mathbb EZ,Z)$ is physically
realizable, but its net-energy infimum zero is unattained.

In every factorization $\nu=\alpha*\lambda$ with $\alpha$ finitely
supported, $\operatorname{Var}(\alpha)=0$, although
$\mathcal V(\nu)=\operatorname{Var}(\nu)>0$.
\end{proposition}

\begin{proof}
Every finite digit string has positive probability, so the support is
\[
 C_q=\left\{\sum_{n\geq1}q^{-n}b_n:b_n\in\{0,1\}\right\}.
\]
Its $2^n$ level-$n$ cylinder intervals have total length
$(2/q)^n/(q-1)$, which tends to zero. The largest entry of $Q$ is less
than one, so every infinite string has probability zero. Thus $\nu$ is
singular continuous.

Changing finitely many initial digits translates the coded value.
The corresponding cylinder laws are mutually absolutely continuous:
the likelihood ratio consists of finitely many positive transition
ratios and the positive initial ratio. An overlap-invariant function
is therefore unchanged by every finite-prefix replacement and is
measurable with respect to the digit tail sigma-algebra. This tail is
trivial. Indeed, if $A$ is a tail event and
$h_n(i)=\mathbb P(A\mid B_n=i)$, the Markov property gives
$h_n=Q^{m-n}h_m$ for $m>n$. Multiplication by $Q$ contracts the
difference between two coordinates by the factor
$\delta(Q)=|Q_{11}-Q_{01}|<1$, so
$|h_n(1)-h_n(0)|\leq\delta(Q)^{m-n}$. Hence $h_n$ is constant, and
martingale convergence of the conditional probabilities given the
first $n$ digits makes $\mathbb P(A)$ either zero or one. This proves
triviality of $\mathcal I_\nu$ and therefore complete contraction.

Suppose $\nu=\alpha*\beta$. Both factors have compact support: fixing a
support point of either factor bounds the support of the other by a
translate of $C_q$. Translate their supports by their respective
minima, obtaining compact sets $A,B$ containing zero. The two minima
sum to $\min C_q=0$, so
\[
 A+B=C_q,\qquad A\subset C_q,\qquad B\subset C_q.
\]
For $q\geq4$, expansions with digits in $\{0,1,2\}$ are unique.
Indeed, a difference in the first differing digit exceeds the largest
possible tail difference, since $2/(q-1)<1$. Therefore no digit position
can take the value one at a point of $A$ and also at a point of $B$:
their sum would have digit two and could not lie in $C_q$.
Every position occurs in one factor because $A+B=C_q$. Thus the digit
positions partition into two sets, and digits assigned to different
factors are independent under the convolution law.

Write $p_n=\mathbb P(B_n=1)\in(0,1)$. Adjacent digits satisfy
\[
 \operatorname{Cov}(B_n,B_{n+1})
 =p_n(1-p_n)(Q_{11}-Q_{01})\ne0.
\]
They must belong to the same factor. Induction assigns every position
to one factor, leaving the other support equal to $\{0\}$. This proves
indecomposability. Since $\nu$ has infinite support, it has no
nonconstant finite-support convolution factor. Theorem~\ref{bd:energy_attainment}
then excludes attainment and proves the last assertion.
\end{proof}

\section{Compactness requires control of both energy tails}
\label{cl:compactness_chapter}

A finite view of a stack records only the forces up to that height.
A sequence can agree more and more closely on every such view while moving
one substantial merger farther upward. Its boundary law can then change
in a way that no limiting physical stack realizes.

The compactness theorem controls this possibility with two energy tails.
Split energy bounds the future motion of the martingale lift; merge energy
bounds the future displacement hidden by the physical state. Controlling
both makes a sufficiently high finite cut a uniform approximation to the
boundary. Finite-dimensional compactness can then be applied to the
geometry below that cut.

\subsection{A common geometric class}

Fix $Q=[-1/2,1/2]^2$, finite positive integers $N_n$, positive numbers
$\eta_n$, and a finite-valued nonincreasing sequence $\omega_N\downarrow0$.
Consider rooted layered stacks with at most $N_n$ blocks in row $n$,
axis-aligned rectangular footprints contained in $Q$, and disjoint
interiors within each row. Every side length in row $n$ is at least
$\eta_n$. There is at most one point contact per ordered pair of
consecutive-row blocks, and every positive-force contact from row $n$
has clearance at least $\eta_n$ in both footprints. Centres of mass are
geometric centres.

The margin $\eta_n$ is shared by all stacks at row $n$ and may decrease
with $n$. A uniform positive margin across all rows would invoke
Theorem~\ref{prob:uniform-clearance-tail} and force atomic state routes.
Here the uniformity is within each fixed row, as required when taking
limits of a sequence of geometries.

The root load is two. Retain any specified root resultant or closed table
constraint. Impose the standard row schedule
\begin{equation}\label{cl:mass_ratio}
 m_v=\frac{a_n}{R_n}W_v,\qquad
 R_n=1+2^{-n},\quad a_n=2^{-n-1},\quad |v|=n,
\end{equation}
and the two-tail bound
\begin{equation}\label{cl:two_tails}
 \sum_{|v|\geq N}D_v+\sum_{|v|>N}C_v\leq\omega_N
 \qquad(N\geq0).
\end{equation}
The indexing places the cut just after arrival in row $N$: splits from
row $N$ are still ahead, while the merge into row $N$ is already past.

\begin{theorem}[Boundary compactness]\label{cl:compactness}
The escaped joint boundary laws of this class form a sequentially compact
set in $W_2$, for the product Euclidean metric. Every sequence has a
subsequence whose limit is the boundary law of another stack in the
same class, after pruning zero-load limiting vertices.
\end{theorem}

\subsubsection{Uniform approximation by a cut}

The schedule gives
\[
 \sum_{|v|=n}W_v=R_n,\quad
 \sum_{|v|=n}m_v=a_n,\quad
 \mathbb P(\mathrm{escape}\mid S_n=v)=1/R_n.
\]
Thus every stack has material mass and material depth moment one, boundary
load one and escape probability $1/2$.
Write $T_n=Z_n-X_n$, and set
$D_{\geq N}=\sum_{|v|\geq N}D_v$ and
$C_{>N}=\sum_{|v|>N}C_v$. Under the full stopped law the split and
reverse-difference identities give
\[
 \mathbb E\|Z_\infty-Z_N\|^2=\tfrac12D_{\geq N},\qquad
 \mathbb E\|T_\infty-T_N\|^2=\tfrac12C_{>N}.
\]
Conditioning on escape multiplies the upper bounds by at most two.
Since $X_\infty-X_N=(Z_\infty-Z_N)-(T_\infty-T_N)$,
\begin{equation}\label{cl:cut_bound}
 W_2^2\bigl(\mathcal L_{\rm esc}(X_N,Z_N),
                 \mathcal L_{\rm esc}(X_\infty,Z_\infty)\bigr)
 \leq3D_{\geq N}+2C_{>N}\leq3\omega_N.
\end{equation}
The coupling uses the same escaping route on both sides of the cut.
This is why the estimate controls the \emph{joint} law of $(X,Z)$.
Controlling $Z$ alone would leave the offset $Z-X$, and hence $X$, free
to change at a later merger.

\subsubsection{Passing the geometry to a limit}

Give each row $N_n$ possible labels and pass to a diagonal subsequence on
which all finite-level geometric and force data converge. Rectangle
endpoints, centres, contacts and resultants lie in $Q$; forces and loads
are at most two. Record resultants as variables, so that no division by
a vanishing load is needed. Force balance, first-moment balance,
\eqref{cl:mass_ratio}, geometric-centre equations and closed root
constraints all pass to the limit. Two limiting rectangle interiors
cannot overlap, because such an overlap would persist in the sequence.
A limiting positive-force edge retains its prescribed clearance.

Prune every zero-load limiting vertex. Its mass and incident forces are
zero by equilibrium, so pruning changes no remaining equation. Every
retained vertex has positive mass and positive outgoing force. Finite row
sums preserve $R_n$ and $a_n$. Each finite sum of energy terms
converges, and Fatou gives \eqref{cl:two_tails} in the limit.

For fixed $N$ there are finitely many route prefixes through row $N$.
Their probabilities and positions vary continuously when their limiting
vertices have positive loads. Prefixes through a zero-load vertex have
vanishing escaped probability, bounded by its occupancy $W_v/R_n$.
The lift at fixed depth is uniformly bounded because each increment is
a difference of two points of $Q$. Thus the escaped finite-cut laws
converge in $W_2$. Apply the triangle inequality through the row-$N$ cut
and use \eqref{cl:cut_bound} at both ends. First pass to the subsequence
limit, then let $N\to\infty$. This proves
Theorem~\ref{cl:compactness}.

\subsection{A translation-rigid continuous law}

\begin{lemma}\label{cl:rigid_cantor}
There is a compactly supported, centred, nondegenerate nonatomic
probability measure $\nu$ on any prescribed interval $[-b,b]$, $b>0$,
such that $\nu\perp(\tau_h)_\#\nu$ for every $h\neq0$.
\end{lemma}
\begin{proof}
Use the scalar Cantor construction in the proof of
Theorem~\ref{bd:semicontinuity}, starting with one interval contained
in $(-b/2,b/2)$. It gives a compact nonatomic probability singular
to every nonzero translate. Subtract its mean. The translated law has
support in $[-b,b]$ and retains translation rigidity; nonatomicity
makes it nondegenerate.
\end{proof}

\subsection{Delayed merging defeats split-tail compactness}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \node[anchor=west,font=\large\bfseries,text=inkblue] at (0,5.0)
  {A merger can disappear from every fixed-height view};
 \foreach \j/\pos/\kk in {0/3/{k_1+1},1/6/{k_2+1},2/10/{k_3+1}}{
  \pgfmathsetmacro{\yy}{3.4-1.18*\j}
  \draw[->,quietgray] (1,\yy)--(12.6,\yy);
  \node[anchor=east,font=\small] at (.75,\yy) {stack \pgfmathparse{int(\j+1)}\pgfmathresult};
  \draw[warmorange,line width=2pt,->] (\pos,\yy)--(\pos,\yy+.78);
  \node[below,font=\small] at (\pos,\yy) {$\kk$};
 }
 \draw[inkblue,dashed] (4.4,-.1)--(4.4,4.1);
 \node[above,font=\small,text=inkblue] at (4.4,4.2) {fixed cut $N$};
 \node[anchor=west,font=\small,text=quietgray] at (11.4,-.1) {depth};
 \node[align=left,anchor=north west,font=\small] at (0,-.7)
  {$D_{\geq N}^{(k)}\to0$ uniformly as $N\to\infty$,\\[3pt]
   but $C_{k+1}^{(k)}\to\operatorname{Var}(\nu)+h^2/3>0$.};
 \node[align=left,anchor=north west,font=\small,text=inkblue] at (7.2,-.7)
  {projected boundary at stage $k$: $(0,Y_k)$\\[3pt]
   limiting pair: $(0,Y)$ is not physical.};
\end{tikzpicture}
\caption{The delayed-merger construction, shown by the location of its
merge-energy contribution. The arrows mark one merger in each stack;
their equal drawn heights indicate a nonvanishing limiting energy, rather
than identical finite values. Once the merger moves above a fixed cut,
that cut records only the common refining martingale. A common bound on the merge-energy tails tending to zero prevents the
boundary from being lost in this way. The displayed pairs use the first coordinate.}
\label{cl:compactness_figure}
\end{figure}

The example lets a bounded martingale resolve more and more of a fixed
translation-rigid law, then merges every history into a block at zero.
Moving that final merger upward leaves all early splitting unchanged.
Its energy stays positive because the resolved law keeps a nonzero
variance.

Take the law of Lemma~\ref{cl:rigid_cantor} in $[-1/8,1/8]$. Let $U$
be uniform on $[0,1]$, let $Y=F_\nu^{-1}(U)$, and write
$Y_n=\mathbb E[Y\mid\mathcal F_n]$, where $\mathcal F_n$ is the
dyadic partition. Put $h=1/16$. For a dyadic word $v$ of length $n$,
let $J_v$ be its interval, let
$z_v=\mathbb E[Y\mid U\in J_v]$, and map $J_v$ affinely to an interval
$I_v\subset[-h,h]$ with midpoint $q_v$. Then
\[
 M_n=(Y_n,q_{v_n})\longrightarrow(Y,-h+2hU)=M_\infty
\]
is a bounded vector martingale converging in $L^2$.

For the $k$th stack, use this binary tree through depth $k$, with centres
$(z_v,q_v)$ and footprints
\[
 [z_v-3/8,z_v+3/8]\times I_v.
\]
Each contact is the child centre. In row $k+1$ merge all leaves into a
block centred at $(0,0)$ with footprint
$[-3/8,3/8]\times[-h,h]$, using each leaf centre as its outgoing
contact. Continue by unary copies at zero. Equip the whole system with
\eqref{cl:mass_ratio}. Conditional means balance the tree; the mean of
all leaf centres is zero, which balances the merger.

Uniform bounds are
\[
 N_n=2^n,\qquad \eta_n=h2^{-(n+1)}.
\]
For a tree edge the child midpoint is at this transverse distance from
the nearer parent and child boundaries. The late merger has larger
clearance, and horizontal margins are at least $1/8$.
Only ordinary tree transitions contribute split energy, so
\begin{equation}\label{cl:split_counterexample}
 \sum_{|v|\geq N}D_v^{(k)}
 =\sum_{n=N}^{k-1}R_{n+1}\mathbb E\|M_{n+1}-M_n\|^2
 \leq2\mathbb E\|M_\infty-M_N\|^2.
\end{equation}
The right side tends to zero uniformly in $k$. All merge energy occurs
at the late merger, where
\[
 C_{k+1}^{(k)}=R_{k+1}\mathbb E\|M_k\|^2
 \longrightarrow\operatorname{Var}(\nu)+h^2/3>0.
\]
The original first-coordinate boundary is zero and the lifted one is
$Y_k$. Thus the physical pairs $(0,Y_k)$ converge in $W_2$ to
$(0,Y)$, which the translation-rigid invariant excludes. This proves that
uniform row counts, rowwise clearances, standard material normalization
and uniformly vanishing split-energy tails still allow a nonphysical
limit. The merge-energy control in Theorem~\ref{cl:compactness} prevents
precisely this loss at increasing depth.

\begin{remark}[Inspection stops one row too early]
Every fixed collection of lower rows eventually contains no merger in
this sequence, while the late merge still carries a positive limiting
energy. The cat would approve of a safety inspection that always ends
just below the interesting part. The second tail bound keeps that
uninspected energy uniformly small.
\end{remark}

\section{Contraction under noise and finite convolution}
\label{app:contraction_refinements}
We retain the contraction value and canonical invariant mean of
Section~\ref{bd:v:part-c.-optimal-contraction-projections-and-discontinuity}.
The refinements below quantify observation noise, finite convolution
and reversible approximation.

\subsection{Minimax risk under additive observation noise}\label{bd:v:c.8.-exact-minimax-risk-under-fixed-gaussian-observation-noise}\label{bd:minimax_density}

Noise with a density makes nearby latent laws close in total variation,
even when their contraction values approach opposite endpoints of the
admissible range. This forces the uniform estimation risk to equal that
of the constant midpoint estimate.

Let \(k\ge1\), \(R>0\), and \(N\in\mathbb N\) be fixed, and let
$\eta$ be any known probability on $\mathbb R^k$ with a Lebesgue density.
The unknown law \(\nu\) is any probability supported on the closed
Euclidean ball \(B_R\subset\mathbb R^k\). The data are independent
observations \[
Y_i=Z_i+G_i,\qquad Z_i\sim\nu,\qquad G_i\sim\eta,
\] where all latent samples and noises are independent. The radius and
noise law are known; no moment or symmetry assumption on the noise is
needed. An estimator is any measurable function of
\((Y_1,\ldots,Y_N)\), with optional independent randomization.

The minimax absolute-error risk for estimating the maximal contraction
is \begin{equation}
{
\inf_{\widehat V}\sup_{\nu:\,\nu(B_R)=1}
\mathbb E_\nu|\widehat V-\mathcal V(\nu)|=\frac{R^2}{2}.
}
\label{bd:v:eq:C.29}
\end{equation} This remains true if the unknown law is known to have mean zero. The
analogous minimax squared-error risk is \begin{equation}
{
\inf_{\widehat V}\sup_{\nu:\,\nu(B_R)=1}
\mathbb E_\nu(\widehat V-\mathcal V(\nu))^2=\frac{R^4}{4},
}
\label{bd:v:eq:C.30}
\end{equation} also unchanged by imposing mean zero.

\subsubsection{Density noise and total variation}\label{bd:v:gaussian-smoothing-makes-nearby-laws-close-in-total-variation}

For the noise density $g$, put
\[
 \omega_\eta(\delta)=\sup_{\|h\|\leq\delta}
       \frac12\|g(\cdot-h)-g\|_1.
\]
Then $\omega_\eta(\delta)\to0$ as $\delta\downarrow0$. One proof
approximates $g$ in $L^1$ by continuous compactly supported functions;
their translation continuity and the $L^1$ isometry of translations
give the claim. Here $\operatorname{TV}(P,Q)=\sup_A|P(A)-Q(A)|$,
one half the $L^1$ distance between densities. Averaging translations
over a coupling gives
\begin{equation}\label{bd:density_noise_continuity}
 W_\infty(\mu,\nu)\leq\delta
 \quad\Longrightarrow\quad
 \operatorname{TV}(\mu*\eta,\nu*\eta)\leq\omega_\eta(\delta).
\end{equation}
For $N$ independent observations, the product-measure telescoping
identity gives
$\operatorname{TV}(P^{\otimes N},Q^{\otimes N})\leq
N\operatorname{TV}(P,Q)$.

For a quantitative Gaussian bound, let $\sigma>0$ and write
$\gamma_\sigma=N(0,\sigma^2I_k)$. For any two points
\(a,b\), the fundamental theorem of calculus along the segment between
them gives \begin{equation}
\operatorname{TV}(\gamma_\sigma(\cdot-a),\gamma_\sigma(\cdot-b))
\le\frac{\|a-b\|}{\sigma\sqrt{2\pi}}.
\label{bd:v:eq:C.31}
\end{equation} To verify the constant, the integral
of the absolute directional derivative of the Gaussian density is
\(\sigma^{-2}\mathbb E|e\cdot G|=\sqrt{2/\pi}/\sigma\) for a unit
vector \(e\) and $G\sim\gamma_\sigma$. Integrating the derivative along the segment and dividing
by two proves \eqref{bd:v:eq:C.31}.

Averaging over any coupling of \(\mu\) and \(\nu\), then taking the
infimum, yields \begin{equation}
\operatorname{TV}(\mu*\gamma_\sigma,\nu*\gamma_\sigma)
\le\frac{W_1(\mu,\nu)}{\sigma\sqrt{2\pi}}.
\label{bd:v:eq:C.32}
\end{equation}

\subsubsection{Pairs with indistinguishable noisy laws}\label{bd:v:lower-bound-from-a-sphere-and-a-thin-annulus}

For $k\geq2$, let \(\nu_0\) be uniform surface measure on the sphere of radius \(R\).
It is translation-rigid, so \(\mathcal V(\nu_0)=0\). For
\(0<\varepsilon<R\), let \(\nu_\varepsilon\) be normalized volume
measure on the annulus \(R-\varepsilon\le\|z\|\le R\). It is absolutely
continuous and centred, so \[
\mathcal V(\nu_\varepsilon)=\mathbb E_{\nu_\varepsilon}\|Z\|^2\longrightarrow R^2.
\] Both laws have mean zero and support in \(B_R\). Coupling their
common uniform direction and their radii gives
\(W_\infty(\nu_0,\nu_\varepsilon)\le\varepsilon\). The total variation
distance between their \(N\)-sample observation laws is therefore at
most \begin{equation}
N\omega_\eta(\varepsilon)\longrightarrow0.
\label{bd:v:eq:C.33}
\end{equation}
For Gaussian noise, \eqref{bd:v:eq:C.32} bounds this by
$N\varepsilon/(\sigma\sqrt{2\pi})$.

For $k=1$, take a nonatomic probability $\kappa_\varepsilon$ on a
compact set $K\subset[R-\varepsilon,R]$ having uniqueness of unordered
pair sums, as constructed in Section~\ref{bd:scalar_rigid_density}.
Symmetrize it:
\[
 \rho_\varepsilon=\tfrac12\kappa_\varepsilon
       +\tfrac12(-\operatorname{id})_\#\kappa_\varepsilon,
 \qquad
 \alpha=\tfrac12\delta_{-R}+\tfrac12\delta_R.
\]
For a nonzero translation, intersections within $K$ or $-K$ contain at
most one point, while cross intersections correspond to a fixed pair
sum in $K$ and contain at most two. Thus $K\cup(-K)$ meets each
nonzero translate in a finite set. Nonatomicity makes
$\rho_\varepsilon$ translation-rigid. Both displayed laws are centred
and supported in $[-R,R]$, with
\[
 \mathcal V(\rho_\varepsilon)=0,\qquad
 \mathcal V(\alpha)=R^2,\qquad
 W_\infty(\rho_\varepsilon,\alpha)\leq\varepsilon.
\]
Their observation laws satisfy the same bound \eqref{bd:v:eq:C.33}.

For two observation laws \(P,Q\) and parameter values \(v_0,v_1\), their
common submeasure has mass \(1-\operatorname{TV}(P,Q)\). For any
estimator \(T\), the pointwise inequality \[
|T-v_0|+|T-v_1|\ge|v_1-v_0|
\] on that common part gives \begin{equation}
\max\{\mathbb E_P|T-v_0|,\mathbb E_Q|T-v_1|\}
\ge\frac{|v_1-v_0|}{2}(1-\operatorname{TV}(P,Q)).
\label{bd:v:eq:C.34}
\end{equation} Applying this to the pairs just constructed and taking
\(\varepsilon\downarrow0\) proves the lower bound \(R^2/2\). The
squared-error inequality \((T-v_0)^2+(T-v_1)^2\ge(v_1-v_0)^2/2\) gives
\(R^4/4\) in the same way. Independent randomization can be included in
the common observation space and does not alter either bound.

\subsubsection{Matching upper bounds and scope}\label{bd:v:matching-upper-bounds-and-scope}

For every law in the class, \[
0\le\mathcal V(\nu)\le\operatorname{Var}(\nu)
\le\mathbb E\|Z\|^2\le R^2.
\] The constant estimator \(\widehat V=R^2/2\) therefore has absolute
risk at most \(R^2/2\) and squared risk at most \(R^4/4\), proving
equality in \eqref{bd:v:eq:C.29}-\eqref{bd:v:eq:C.30}.

For any fixed noise law with a density, these minimax risks do not decrease as sample
size grows, so uniform consistency over the unrestricted class is
impossible.

\subsection{A finite-convolution variational formula}\label{bd:s:b.6.-a-finite-convolution-variational-formula}

At a finite physical cut, condition on the current state. The arriving
lift has finite support and is independent of the common future
increment. The terminal lifted law is their convolution; the finite
factor's covariance measures the lost prefix variation. This gives a
variational formula in every finite target dimension.

Let $\nu$ be compactly supported on $\mathbb R^k$, and let
\(\mathfrak D(\nu)\) contain the finite decompositions \[
\nu=\sum_{i=1}^r w_i(\alpha_i*\lambda_i),
\] where the positive weights sum to one, $\alpha_i$ is a finite-support
probability, and $\lambda_i$ is a compactly supported probability.
Then \begin{equation}
{
\mathcal V(\nu)=
\sup_{\mathcal D\in\mathfrak D(\nu)}
\sum_iw_i\operatorname{Var}(\alpha_i).
}
\label{bd:s:eq:I.19}
\end{equation}
More precisely, put $S_{\mathcal D}=\sum_iw_i\operatorname{Cov}(\alpha_i)$.
Then
\begin{equation}\label{bd:vector_finite_convolution}
 S_{\mathcal D}\preceq M_\nu\quad(\mathcal D\in\mathfrak D(\nu)),
 \qquad
 S_{\mathcal D_n}\longrightarrow M_\nu
 \quad\text{for some sequence }(\mathcal D_n).
\end{equation}
Convergence is in matrix norm. Thus the same sequence approaches the
optimum for every positive semidefinite quadratic displacement cost.

At any finite physical cut, the common-future factorization gives
such a decomposition, whose covariance sum is
$\mathbb E[(Z_n-X_n)(Z_n-X_n)^T]$. Finite-energy convergence connects
these finite-cut values to the terminal contraction matrix.

For the converse, select a component \(i\). Write
\(\bar a_i=\mathbb E\alpha_i\), \(\bar u_i=\mathbb E\lambda_i\), and
\(m_i=\bar a_i+\bar u_i\). Split to the positions \(a+\bar u_i\) with
law \(\alpha_i\), merge them to \(m_i\), and continue with an independent
martingale tree from finite partitions of \(U\sim\lambda_i\). Its boundary
pair is \[
X=\bar a_i+U,\qquad Z=A+U,
\] and its contraction matrix is $\operatorname{Cov}(\alpha_i)$.

Here is a placement in $k+1$ horizontal coordinates.
Assign each selected component a disjoint auxiliary interval $I_i$.
For the finite law $\alpha_i$, partition $I_i$ into consecutive intervals
of lengths proportional to its atomic weights. The atom blocks have
target centres $a+\bar u_i$ and auxiliary centres at the midpoints of
those subintervals. Their weighted auxiliary mean is the midpoint of
$I_i$. Merge them into one block at $(m_i,\operatorname{mid}I_i)$,
using the atom centres as the incoming contacts.

After that merger, reveal $U$ through finite nested Borel partitions
whose cell diameters tend to zero. At a cell $C$, the target position is
$\bar a_i+\mathbb E[U\mid C]$. Partition its auxiliary interval into
child intervals in proportion to their conditional probabilities, and
place each contact at its child's centre. All coordinate barycentres
satisfy the moment identities. After a common affine normalization,
give every block a target cube of side $3/4$ and take its product with
the assigned auxiliary interval as footprint. All target positions and
contacts can be put in $[-1/8,1/8]^k$, so target clearance is positive;
child midpoints are interior to both auxiliary intervals, whose rowwise
interiors are disjoint. Both contact barycentres equal the geometric
centre, so Lemma~\ref{prob:centred-routing-masses} inserts the standard
positive masses. Binary selectors and unary padding place all finite
mergers in one row. The later trees have no mergers. The auxiliary lift
is bounded because each route retains only one merger displacement;
its two boundary values need not agree.

If \(\nu\) is supported in \([-b,b]^k\), the physical target positions
remain there. The split positions are means of sublaws of
\(\alpha_i*\lambda_i\), and \(\bar a_i+u\) is the mean over \(a\) of
supported points. The target lift is a conditional mean of the final
\(A+U\) and stays in that cube. Together with the auxiliary bound, this gives finite energy.

The canonical bound therefore gives $S_{\mathcal D}\preceq M_\nu$.
The approximation argument below proves the converse limit in
\eqref{bd:vector_finite_convolution}. Every such covariance approximation
uses a system whose entire nontrivial merging occurs in one finite row.
Attainment may
use the infinite construction in Theorem~\ref{bd:canonical}.

\subsection{Reversible Markov interpretation and approximation}\label{bd:s:b.7.-reversible-markov-interpretation-and-approximation}

A reversible kernel formed from translation overlaps has precisely the
invariant functions as its fixed space. Iteration then converges to the
invariant conditional mean.

Choose the countable translations \(d_i\) giving \(\mathcal I_\nu\).
Define symmetric pair measures \[
Q_i=(z\mapsto(z,z+d_i))_\#\rho_{d_i}^\nu
+(z\mapsto(z+d_i,z))_\#\rho_{d_i}^\nu.
\] Their first marginals are at most \(2\nu\). Choose \(c_i>0\) with
\(\sum_i c_i\le1/4\), put \(Q=\sum_i c_iQ_i\), and let \(r\nu\) be its
first marginal. Define \begin{equation}
\nu(dz)P(z,dw)=
Q(dz,dw)+(1-r(z))\nu(dz)\delta_z(dw).
\label{bd:s:eq:I.20}
\end{equation} This is a reversible Markov kernel with holding probability at least
\(1/2\). Its self-adjoint operator has spectrum in \([0,1]\), and \[
\langle f,(I-P)f\rangle
=\sum_i c_i\mathcal E_{d_i}^\nu(f).
\] Its fixed space is \(L^2(\mathcal I_\nu)\), so the spectral
theorem gives \[
P^n u\longrightarrow m_\nu
\quad\text{in }L^2(\nu),\qquad u(z)=z.
\] Consequently \begin{equation}
\mathcal V(\nu)
=\lim_{n\to\infty}
\bigl(\|u\|_2^2-\|P^nu\|_2^2\bigr).
\label{bd:s:eq:I.21}
\end{equation}

There is an independent lower-bound proof of \eqref{bd:v:eq:C.7} from this formula
and \eqref{bd:s:eq:I.19}. Let \(W\sim\nu\) and \(Z|W\sim P^n(W,\cdot)\). Then the
possible displacements \(g=Z-W\) belong to a countable group and are
bounded by the diameter of the support. Write their conditional
probabilities as \(q_i(w)\).

Round the first $\ell$ probabilities down to multiples of $2^{-\ell}$ and
set the others to zero. The resulting vectors take finitely many values
and increase coordinatewise to \(q(w)\). For each vector value \(r\),
the retained joint submeasure has product form \[
\alpha_r(dg)\lambda_r(dw)
\] times its mass. Its \(Z\)-marginal is \(\alpha_r*\lambda_r\). Add the
unretained marginal as a zero-cost \(\delta_0\) convolution component to
obtain a finite decomposition of \(\nu\).

The covariance sum of this decomposition converges, by bounded
displacements and dominated convergence, to
\[
 \mathbb E\operatorname{Cov}(Z-W\mid W)
 =\mathbb E[ZZ^T]-\mathbb E[(P^nu)(W)(P^nu)(W)^T].
\]
Here the covariance is unchanged by subtracting the known $W$.
As $n\to\infty$, coordinatewise $L^2$ convergence $P^nu\to m_\nu$
makes the right side tend to $M_\nu$. Choosing a sufficiently fine
rounding after each $n$ proves \eqref{bd:vector_finite_convolution};
taking traces proves \eqref{bd:s:eq:I.19}. This supremum argument does
not require the translated-simplex construction.
Theorem~\ref{bd:geometry} gives the attaining physical system.

Proposition~\ref{bd:markov_indecomposable} shows why these formulas
allow mixtures. Its dependent-digit law has positive contraction,
while every single finite-support convolution factor has zero variance.
The finite-cut mixtures recover variation that no single independent
factor can recover.

\section{Spectral gaps, displacement, and uniform averaging}\label{bd:d:part-c.-spectral-gap-and-constrained-orbit-averaging}

Theorem~\ref{bd:orbit_averaging} constructs, for a countable Borel group
action on a standard probability space and an integrable finite vector
\(F\), a stationary reversible positive semidefinite Markov operator
\(S\) with \[
SF=\mathbb E[F\mid\mathcal I],\qquad
\operatorname{Fix}(S)=L^2(\mathcal I).
\] Its reversible measure charges every available orbit edge in measure
class. We now ask whether one kernel can approximate averaging on all
of $L^2$, and what displacement its transitions require.

For the conditional expectation $\Pi h=\mathbb E[h\mid\mathcal I]$, the
operator norm is
\[
 \|P-\Pi\|_{2\to2}
 =\sup_{\|h\|_2\leq1}\|(P-\Pi)h\|_2.
\]
The observable in this supremum may depend on $P$. Thus a sequence can
eventually average every prescribed finite list and still have norm
distance one from $\Pi$ at every stage. Figure~\ref{bd:fig:strong_norm}
illustrates this distinction before we prove its orbit version.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node[anchor=west,font=\bfseries] at (-.8,1.05)
   {A model in $\ell^2$: $Q_n$ deletes the first $n$ coordinates};
 \foreach \j in {1,...,6} {
   \node at ({.82*(\j-.5)},.36) {$e_{\j}$};
 }
 \foreach \i in {1,...,4} {
   \node[anchor=east] at (-.18,{-.62*(\i-.5)}) {$Q_{\i}$};
   \foreach \j in {1,...,6} {
     \ifnum\j>\i\relax
       \fill[blue!13] ({.82*(\j-1)},{-.62*\i})
         rectangle ({.82*\j},{-.62*(\i-1)});
       \node at ({.82*(\j-.5)},{-.62*(\i-.5)}) {$1$};
     \else
       \node[text=black!45] at ({.82*(\j-.5)},{-.62*(\i-.5)}) {$0$};
     \fi
     \draw[black!25] ({.82*(\j-1)},{-.62*\i})
       rectangle ({.82*\j},{-.62*(\i-1)});
   }
   \node at (5.2,{-.62*(\i-.5)}) {$\cdots$};
 }
 \draw[orange!80!black,very thick] (2.46,-1.86) rectangle (3.28,-1.24);
 \node[anchor=west,align=left,text width=6.1cm] at (5.9,-.35)
   {For each fixed $x\in\ell^2$,\\[3pt]
    $\displaystyle\|Q_nx\|_2^2=\sum_{j>n}|x_j|^2\longrightarrow0.$};
 \node[anchor=west,align=left,text width=6.1cm] at (5.9,-1.95)
   {$Q_ne_{n+1}=e_{n+1}$, so $\|Q_n\|=1$.\\[3pt]
    The unit vector witnessing the norm\\moves with $n$.};
 \node[align=center] at (2.45,-3.02)
   {The entries are $\|Q_ne_j\|_2$.\\Every fixed column eventually becomes zero.};
\end{tikzpicture}
\caption{Strong convergence allows the test vector to be fixed before
the stage tends to infinity; norm convergence controls all unit vectors
at each stage. This is a Hilbert-space illustration. In
Theorem~\ref{bd:operator_dichotomy}, finite equivalence classes produce
the observables that witness norm distance one.}
\label{bd:fig:strong_norm}
\end{figure}
\FloatBarrier

\subsection{Spectral gap is equivalent to strong ergodicity}\label{bd:d:c.1.-spectral-gap-is-equivalent-to-strong-ergodicity}

Let a countable group act ergodically and nonsingularly by Borel
automorphisms on a standard probability space \((Y,\mu)\), with orbit
relation \(\mathcal R\). Nonsingularity means that the transformations
preserve null sets. The full group $[\mathcal R]$ consists of Borel
automorphisms $\theta$ satisfying $\theta y\mathcal R y$ almost
everywhere. The relation preserves $\mu$ when all these maps preserve
$\mu$; it is of type III when no equivalent sigma-finite measure is
preserved by them. Assume one of these two cases, which are the scope
of the full-group spectral-gap theorem used below.

Write \(\Pi f=\int f\,d\mu\). A stationary Markov kernel is
orbit-supported when \(P(y,[y]_{\mathcal R})=1\) almost everywhere.
Strong ergodicity means that
\[
 \mu(A_n\triangle\theta^{-1}A_n)\longrightarrow0
 \quad\text{for every }\theta\in[\mathcal R]
 \quad\Longrightarrow\quad
 \mu(A_n)(1-\mu(A_n))\longrightarrow0.
\]

Almost invariant sets of intermediate measure give centred indicators
that obstruct a spectral gap. The full-group theorem below turns their
absence into a finite variance estimate.

\begin{theorem}[Strong ergodicity and averaging with a spectral gap]\label{bd:d:theorem-1}\label{bd:spectral_gap}
The following conditions are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\mathcal R\) is strongly ergodic.
\item
  There exists a stationary orbit-supported Markov kernel with
  \(\|P-\Pi\|_{2\to2}<1\).
\item
  For every integrable finite observable vector \(F:Y\to\mathbb R^k\)
  and every \(\varepsilon>0\), there is an orbit-supported stationary
  reversible positive semidefinite Markov kernel \(P\) such that \begin{equation}
  PF=\Pi F,\qquad
  \operatorname{Fix}(P)=\mathbb C1,
  \qquad\|P-\Pi\|_{2\to2}\le\varepsilon.
  \label{bd:d:eq:C.S.1}
  \end{equation} The reversible measure of \(P\) can also be required to be
  equivalent to the measure class of all available orbit edges.
\end{enumerate}

The rate choice can be made uniformly over the finite vector \(F\). The
one-step averaging kernel used inside the construction depends on \(F\).
\end{theorem}

\subsubsection{Necessity for every orbit-supported kernel}\label{bd:d:necessity-for-every-orbit-supported-kernel}

Suppose strong ergodicity fails. There are measurable sets \(A_n\) such
that \begin{equation}
\inf_n\mu(A_n)(1-\mu(A_n))>0,
\qquad
\mu(A_n\triangle g^{-1}A_n)\longrightarrow0
\label{bd:d:eq:C.S.2}
\end{equation} for every element in a countable group generating \(\mathcal R\).

Let \(Q(dy,dz)=\mu(dy)P(y,dz)\) be the stationary coupling of any
orbit-supported kernel, with no reversibility assumption. Enumerate the
generating group and partition \(\mathcal R\) into Borel pieces,
assigning each pair \((y,z)\) to the first element \(g_j\) with
\(z=g_jy\). The first-coordinate measures \(\xi_j\) of the corresponding
pieces satisfy \[
\xi_j\le\mu,\qquad \sum_j\xi_j(Y)=1.
\] Therefore \begin{equation}
\begin{aligned}
\int|\mathbf1_{A_n}(z)-\mathbf1_{A_n}(y)|^2\,dQ
&=\sum_j\int|\mathbf1_{A_n}(g_jy)-\mathbf1_{A_n}(y)|^2\,d\xi_j(y)\\
&\longrightarrow0.
\end{aligned}
\label{bd:d:eq:C.S.3}
\end{equation} For a finite part of the sum this follows from \eqref{bd:d:eq:C.S.2}; the remaining
tail is bounded by \(\sum_{j>N}\xi_j(Y)\), independently of \(n\).

By conditional Jensen, \[
\|P\mathbf1_{A_n}-\mathbf1_{A_n}\|_2^2
\le\int|\mathbf1_{A_n}(z)-\mathbf1_{A_n}(y)|^2\,dQ\longrightarrow0.
\] After centring and normalization, this gives unit vectors in
\(L^2_0(\mu)\) on which \(P\) tends to the identity. Hence
\(\|P-\Pi\|=1\). Repeating the argument or using a telescoping sum gives
\begin{equation}
{\|P^m-\Pi\|_{2\to2}=1\quad\text{for every fixed }m\ge1.}
\label{bd:d:eq:C.S.4}
\end{equation} If \(P\) is reversible, its Poincaré spectral gap is zero. Arbitrary
state-dependent long jumps do not remove this obstruction.

\subsubsection{A gapped reversible kernel from the full group}\label{bd:d:a-gapped-reversible-kernel-from-the-full-group}

Houdayer, Marrakchi, and Verraedt prove that strong ergodicity, in the
stated scope, is equivalent to the existence of a constant \(K>0\) and
finitely many \(\mu\)-bounded full-group transformations
\(\theta_1,\ldots,\theta_m\) with \begin{equation}
\|f-\Pi f\|_2^2
\le K\sum_{j=1}^m\|f\circ\theta_j-f\|_2^2.
\label{bd:d:eq:C.S.5}
\end{equation} Replacing transformations by inverses if necessary reconciles this
convention with their notation. Here \(\mu\)-bounded means that the
relevant Radon-Nikodym derivative and its reciprocal are essentially
bounded. In the probability-preserving case these derivatives are one.
\cite[Theorem A]{HMV}

For one such transformation \(\theta\), set \[
\lambda_\theta=\mu\wedge(\theta^{-1})_\#\mu,
\qquad
G_\theta(y)=(y,\theta y).
\] The symmetric graph measure \[
(G_\theta)_\#\lambda_\theta
 +\operatorname{swap}_\#(G_\theta)_\#\lambda_\theta
\] has first marginal \(r_\theta\mu\) with \(0\le r_\theta\le2\).
Consequently \begin{equation}
Q_\theta
=\frac14\left[(G_\theta)_\#\lambda_\theta
 +\operatorname{swap}_\#(G_\theta)_\#\lambda_\theta\right]
 +\Delta_\#\left((1-r_\theta/4)\mu\right)
\label{bd:d:eq:C.S.6}
\end{equation} is a symmetric self-coupling of \(\mu\). Its kernel \(R_\theta\) has
holding probability at least \(1/2\), so it is positive semidefinite.
Its Dirichlet form is \begin{equation}
\langle f,(I-R_\theta)f\rangle
=\frac14\int|f(\theta y)-f(y)|^2\,d\lambda_\theta(y).
\label{bd:d:eq:C.S.7}
\end{equation} The bounded Radon-Nikodym derivatives give
\(\lambda_{\theta_j}\ge c_j\mu\) for constants \(c_j>0\). Set \[
R=\frac1m\sum_jR_{\theta_j},\qquad c=\min_jc_j.
\] Equations \eqref{bd:d:eq:C.S.5}-\eqref{bd:d:eq:C.S.7} yield \begin{equation}
\langle f,(I-R)f\rangle
\ge\frac{c}{4mK}\|f-\Pi f\|_2^2.
\label{bd:d:eq:C.S.8}
\end{equation} Thus $R$ has spectral gap $\gamma\ge c/(4mK)>0$ in both
stated cases.

\subsubsection{Combining a spectral gap with one-step averaging}\label{bd:d:combining-a-spectral-gap-with-exact-observable-averaging}

Apply Theorem~\ref{bd:orbit_averaging} to \(F\) and obtain \(S\), so
that \(S(F-\Pi F)=0\). For an integer \(N\ge1\), \begin{equation}
P_0=SR^NS
\label{bd:d:eq:C.S.9}
\end{equation} is stationary, reversible, positive semidefinite, and
orbit-supported. The two outer factors retain the prescribed averaging,
while the middle factor reduces the remaining variation:
\[
 P_0(F-\Pi F)=0,\qquad
 \langle h,P_0h\rangle=\langle Sh,R^NSh\rangle\ge0.
\]
All the operators preserve
\(L^2_0(\mu)\), and \begin{equation}
\|P_0-\Pi\|_{2\to2}
\le\|R^N-\Pi\|_{2\to2}
\le(1-\gamma)^N.
\label{bd:d:eq:C.S.10}
\end{equation}

For full orbit-edge support, take \begin{equation}
P=(1-\alpha)SR^NS+\alpha S
\label{bd:d:eq:C.S.11}
\end{equation} with \(0<\alpha<\min\{1,\varepsilon/2\}\) and choose \(N\) so that
\((1-\gamma)^N<\varepsilon/2\). Every term preserves one-step averaging and
positivity, while \[
\|P-\Pi\|\le(1-\alpha)(1-\gamma)^N+\alpha<\varepsilon.
\] The positive \(S\) term charges every available orbit edge. Any
stationary orbit coupling is absolutely continuous with respect to the
measure class of all such edges, so the required equivalence follows.
The choices of \(\alpha\) and \(N\) depend on \(\varepsilon\) and the
fixed relation, and are independent of \(F\).

This proves \(1\Rightarrow3\Rightarrow2\) and completes Theorem~\ref{bd:spectral_gap}.

\subsubsection{Attainment and amenable actions}\label{bd:d:attainment-and-amenable-actions}

On a diffuse standard probability space, the value \(\|P-\Pi\|=0\) is
unattainable by an orbit-supported kernel: it would force
\(P(y,\cdot)=\mu\) almost everywhere by a countable determining algebra,
while each orbit is countable and has measure zero. Thus in the strongly
ergodic diffuse case the optimal norm is zero and is approached, with
any specified finite collection of moment equalities retained.

An amenable countable group acting nonsingularly on a diffuse standard
probability space cannot be strongly ergodic. This follows from hyperfiniteness, meaning that the orbit relation is an
increasing union of Borel equivalence relations with finite classes. The
consequence is recalled in \cite[Introduction]{HMV}, with
references to Schmidt and Connes-Feldman-Weiss. In particular, for every
diffuse ergodic \(\mathbb Z\)-action, every stationary orbit kernel
obeys \eqref{bd:d:eq:C.S.4}. The finite-observable theorem remains applicable,
and its strong \(L^2\) convergence can have no uniform rate over the
unit ball.

\subsection{A geometric lower bound for required displacement}\label{bd:d:c.2.-a-geometric-lower-bound-for-required-displacement}

A separating hyperplane bounds the probability of leaving a restricted
set of moves: averaging to zero requires enough mass on its far side.
Applied to short moves, this gives displacement bounds.

Let a countable group act on \(Y\), and let \(F_0:Y\to\mathbb R^k\) be
bounded by \(M>0\). Let \(E\subseteq\Gamma\) be finite and nonempty and
put \begin{equation}
\delta_E(y)=\operatorname{dist}\left(0,
\operatorname{conv}\{F_0(gy):g\in E\}\right).
\label{bd:d:eq:C.J.1}
\end{equation} If an orbit-supported kernel satisfies \(PF_0=0\), then \begin{equation}
{
P\bigl(y,Y\setminus E y\bigr)
\ge\frac{\delta_E(y)}{M+\delta_E(y)}.
}
\label{bd:d:eq:C.J.2}
\end{equation}

To prove this, suppose \(\delta_E(y)>0\) and let \(u\) be the unit
vector in the direction of the nearest point of the displayed convex
hull to zero. The projection inequality gives \[
u\cdot F_0(gy)\ge\delta_E(y)\quad(g\in E),
\] while \(u\cdot F_0(z)\ge-M\) everywhere. If \(q\) is the probability
of leaving \(E y\), then \[
0=u\cdot PF_0(y)
\ge(1-q)\delta_E(y)-qM,
\] which is \eqref{bd:d:eq:C.J.2}. The zero-distance case is immediate.

For an approximate averaging kernel with residual \(r(y)=PF_0(y)\), the
same argument gives \begin{equation}
P(y,Y\setminus Ey)
\ge\frac{(\delta_E(y)-\|r(y)\|)_+}{M+\delta_E(y)}.
\label{bd:d:eq:C.J.3}
\end{equation} In particular, a kernel supported on \(Ey\) has
\(\|PF_0(y)\|\ge\delta_E(y)\).

For a Markov kernel without stationarity or reversibility requirements,
the finite-support condition is simply \begin{equation}
0\in\operatorname{conv}\{F_0(gy):g\in E\}
\quad\text{almost everywhere}.
\label{bd:d:eq:C.J.4}
\end{equation} Necessity is immediate; sufficiency follows by selecting the first
affinely independent subtuple with zero in its relative interior and
using its unique positive barycentric probabilities. There are finitely
many candidate subtuples, so the selection is measurable. Stationarity
and reversibility impose additional global balance conditions.

For a free \(\mathbb Z\)-action generated by \(T\), let \(J\) be the
integer displacement of the kernel and let \(E_N=\{-N,\ldots,N\}\).
Equation \eqref{bd:d:eq:C.J.2} gives a lower bound for every jump tail. For a
nondecreasing cost \(c:\mathbb N_0\to[0,\infty)\), summing those bounds
gives \begin{equation}
\mathbb E c(|J|)
\ge c(0)+\sum_{N\ge0}
\bigl(c(N+1)-c(N)\bigr)
\int\frac{\delta_{E_N}}{M+\delta_{E_N}}\,d\mu.
\label{bd:d:eq:C.J.5}
\end{equation} The identity expressing an expected integer-valued cost through its
tails justifies the formula, including the value \(+\infty\).

\subsection{A supported transport criterion for a binary observable}\label{bd:d:c.3.-an-exact-supported-transport-criterion-for-a-binary-observable}

Let \(A\subseteq Y\) have \(p=\mu(A)\in(0,1)\), and let
\(\mathcal E\subseteq Y\times Y\) be a symmetric Borel allowed relation
containing the diagonal. Put \[
\mu_A=\frac{\mu|_A}{p},\qquad
\mu_B=\frac{\mu|_{A^c}}{1-p}.
\]

\begin{theorem}[A supported transport criterion for a binary observable]\label{bd:d:theorem-2}\label{bd:binary_transport}
There exists a stationary reversible positive semidefinite Markov kernel
supported on \(\mathcal E\) and satisfying \begin{equation}
P\mathbf1_A=p
\label{bd:d:eq:C.B.1}
\end{equation} if and only if there exists a coupling \(J\) of \(\mu_A\) and
\(\mu_B\) supported on \(\mathcal E\cap(A\times A^c)\).

For every such positive semidefinite kernel, its fixed space consists
of precisely the functions which are equal across its cross-label coupling
\(J\). Thus the additional requirement
\(\operatorname{Fix}(P)=\mathbb C1\) is equivalent to existence of such
a coupling with no nonconstant invariant functions. The same statement
applies to a specified invariant sigma-algebra by requiring precisely
that invariant space.
\end{theorem}

\subsubsection{Existence}\label{bd:d:existence}

Given $P$, put $Q=\mu P$. Every row sends probability $p$ to $A$ and
$1-p$ to $A^c$. The flow across the partition has mass $p(1-p)$ in each
direction, and reversibility gives \begin{equation}
J=\frac{Q|_{A\times A^c}}{p(1-p)}
\label{bd:d:eq:C.B.2}
\end{equation} with marginals \(\mu_A,\mu_B\).

Conversely, given such a coupling, set \begin{equation}
\kappa_{a,b}=p\delta_a+(1-p)\delta_b,
\qquad
Q_J=\int\kappa_{a,b}\otimes\kappa_{a,b}\,J(da,db).
\label{bd:d:eq:C.B.3}
\end{equation} The marginals of \(Q_J\) are \(\mu\). Its kernel is stationary,
reversible, positive semidefinite, and has \eqref{bd:d:eq:C.B.1}. The support lies in
\(\mathcal E\) because the only off-diagonal pairs are the allowed
cross-label edges. Its fixed functions are precisely those equal across
\(J\).

\subsubsection{Why same-label transitions cannot change the fixed space}\label{bd:d:why-same-label-transitions-cannot-change-the-fixed-space}

This fixed-space description also holds for an arbitrary positive
semidefinite \(P\) satisfying \eqref{bd:d:eq:C.B.1}, even when its reversible measure
has same-label transitions.

Let \(h\in L^2(\mu)\) be equal across \(J\) and put \[
u=(\mathbf1_A-p)h.
\] Write \(a=\int_A|h|^2d\mu\) and \(b=\int_{A^c}|h|^2d\mu\). Equality
across \(J\) and its marginals imply \(a/p=b/(1-p)\). The same-label
parts of \(Q\) have marginals \(p\mu|_A\) and \((1-p)\mu|_{A^c}\),
respectively. Their contributions to \(\langle u,Pu\rangle\) are at most
\[
p(1-p)^2a\quad\text{and}\quad p^2(1-p)b.
\] The two cross-label contributions sum to \[
-2p(1-p)^2a.
\] The relation between \(a\) and \(b\) gives
\(\langle u,Pu\rangle\le0\). Positivity forces equality. Equality in
both same-label quadratic bounds forces \(h\) to be equal across those
edges as well. Hence \(h\) is invariant across all of \(Q\) and
\(Ph=h\).

Conversely, every fixed function of a reversible kernel is equal across
all of its edges by the Dirichlet-form identity, and hence across \(J\).
This proves the fixed-space assertion.

\subsubsection{Finite spaces}\label{bd:d:finite-spaces}

For a finite space, first omit zero-mass states. Existence of the
supported coupling in Theorem~\ref{bd:binary_transport} is characterized by weighted Hall
inequalities: \begin{equation}
\mu_A(U)\le\mu_B(N(U))
\quad\text{for every }U\subseteq A,
\label{bd:d:eq:C.B.4}
\end{equation} where \(N(U)\) is the set of allowed neighbours of \(U\) in \(A^c\).
This is the finite transportation max-flow/min-cut criterion.

For the fixed-space requirement, let \(\mathcal E_*\) be the union of
cross-label edges having positive weight in at least one feasible
coupling. Averaging one witness coupling for each such edge gives a
feasible coupling positive on all of \(\mathcal E_*\). An averaging
kernel with only constant fixed functions therefore exists if and only if
the bipartite graph \(\mathcal E_*\) is connected.

\subsubsection{Local convex feasibility can hold while global feasibility fails}\label{bd:d:local-convex-feasibility-can-hold-while-global-feasibility-fails}

Take six equally weighted states, with \[
A=\{a,b,d\},\qquad A^c=\{c,e,f\}.
\] Allow the diagonal and the undirected edges \[
ac,\ bc,\ de,\ df,\ ad.
\] This relation is generated by a finite symmetric set of permutations,
namely the corresponding transpositions together with the identity. The
generated group acts transitively and preserves the uniform measure.

Every state can reach both labels, so the local convex condition \eqref{bd:d:eq:C.J.4}
holds everywhere. But \(U=\{a,b\}\) has only the neighbour \(c\) across
the label partition, and \[
\mu_A(U)=\frac23>\frac13=\mu_B(\{c\}).
\] The weighted Hall inequality fails, excluding every supported reversible
one-step averaging kernel.

\subsection{Bounded jumps fail for one Bernoulli observable}\label{bd:d:c.4.-bounded-jumps-fail-for-one-bernoulli-observable}

Let \(T\) be the two-sided fair Bernoulli shift on
\(\{-1,1\}^{\mathbb Z}\) and set \(F(y)=y_0\). Its mean is zero. For
every \(N\), the event that all coordinates \(y_{-N},\ldots,y_N\) have
the same sign has probability \(2^{-2N}\).

On this event, every displacement \(|j|\le N\) has the same observable
value. Equation \eqref{bd:d:eq:C.J.2} gives \begin{equation}
\mathbb P(|J|>N)\ge2^{-(2N+1)}
\label{bd:d:eq:C.J.6}
\end{equation} for every one-step averaging kernel \(PF=0\). In particular, no
uniformly bounded displacement can implement one-step averaging, even for
this single bounded binary observable.

\subsection{Averaging can force infinite displacement cost}\label{bd:d:c.5.-exact-averaging-can-force-infinite-displacement-cost}

Long constant stretches force long jumps to average a binary observable.
An ergodic tower lets their frequencies be chosen so that a prescribed
unbounded jump cost diverges.

\begin{theorem}[Unavoidable infinite displacement cost]\label{bd:d:theorem-3}\label{bd:infinite_cost}
For every nondecreasing unbounded cost \(c:\mathbb N_0\to[0,\infty)\),
there exists a free ergodic probability-preserving \(\mathbb Z\)-action
and a bounded binary observable of mean zero such that every
orbit-supported one-step averaging kernel has \begin{equation}
\mathbb E c(|J|)=+\infty.
\label{bd:d:eq:C.J.7}
\end{equation} Stationary reversible positive semidefinite one-step averaging kernels
still exist by Theorem~\ref{bd:orbit_averaging}. The cost obstruction applies to all
kernels satisfying the conditional mean requirement, regardless of those
additional properties.
\end{theorem}

\subsubsection{An ergodic tower with long constant blocks}\label{bd:d:an-ergodic-tower-with-long-constant-blocks}

Let the base space be a two-sided iid sequence of pairs
\((L_i,\sigma_i)\), where \(L_i\) is a positive integer of finite mean,
\(\sigma_i\) is an independent fair sign, and the two coordinate
families are independent. Let \(S\) be the base shift and form the tower
\begin{equation}
Y=\{(\omega,j):0\le j<L_0(\omega)\},
\qquad
\mu(B)=\frac1{\mathbb E L_0}
\int\sum_{j=0}^{L_0(\omega)-1}\mathbf1_B(\omega,j)\,d\beta(\omega).
\label{bd:d:eq:C.J.8}
\end{equation} The transformation \(T\) moves one level upward, and sends the top
level to \((S\omega,0)\). This preserves \(\mu\). An invariant set has a
constant indicator along each tower and gives an invariant base set, so
the ergodicity of the Bernoulli base proves ergodicity of \(T\). The
transformation is free almost everywhere.

Let \(F(\omega,j)=\sigma_0(\omega)\). Independence of the sign and roof
height gives \(\int Fd\mu=0\). Put \begin{equation}
D(\omega,j)=\min\{j+1,L_0(\omega)-j\}.
\label{bd:d:eq:C.J.9}
\end{equation} Every displacement with \(|n|<D\) stays in the same tower and
preserves the sign. One-step averaging \(PF=0\) requires probability
\(1/2\) of changing sign from every input. Hence \begin{equation}
\mathbb E[c(|J|)\mid y]\ge\frac12c(D(y)).
\label{bd:d:eq:C.J.10}
\end{equation}

\subsubsection{Infinite first moment}\label{bd:d:infinite-first-moment}

Choose \(L=2M\) with \(\mathbb P(M=m)\) proportional to \(m^{-3}\). Then
\(\mathbb E L<\infty\), but \[
\mathbb E_\mu D
=\frac1{\mathbb E L}
\mathbb E\sum_{j=0}^{L-1}\min\{j+1,L-j\}
=\frac{\mathbb E[M(M+1)]}{\mathbb E L}
=+\infty.
\] Thus every one-step averaging kernel has \(\mathbb E|J|=+\infty\). More
precisely, \begin{equation}
\mathbb P(|J|>N)
\ge\frac{\mathbb E(L-2N)_+}{2\mathbb E L}.
\label{bd:d:eq:C.J.11}
\end{equation} For this roof law, the right side is of order \(N^{-1}\).

\subsubsection{Arbitrary unbounded costs}\label{bd:d:arbitrary-unbounded-costs}

Choose integer heights \(L_m\ge8\) such that \[
c(\lfloor L_m/4\rfloor)\ge m^3,
\] and assign probabilities \(p_m=C/(m^2L_m)\), with \(C\) the
normalizing constant. Then \[
\mathbb E L=C\sum_m\frac1{m^2}<\infty.
\] At least \(L_m/4\) levels of a tower of height \(L_m\) have
\(D\ge\lfloor L_m/4\rfloor\). Consequently \[
\mathbb E_\mu c(D)
\ge\frac{C}{4\mathbb E L}
\sum_m\frac{c(\lfloor L_m/4\rfloor)}{m^2}
=+\infty.
\] Equation \eqref{bd:d:eq:C.J.10} proves Theorem~\ref{bd:infinite_cost}.

\subsection{Conditional laws and orbit support}\label{bd:d:part-d.-uniform-averaging-for-every-boundary-translation-invariant}

Conditional expectation resamples from the law given the invariant
information. Orbit support permits this precisely when that law is
concentrated on one orbit. For hyperfinite relations, every other case
has operator norm distance one from conditional expectation.

Let \(\mathscr R\) be a countable nonsingular Borel equivalence relation
on a standard Borel probability space \((Y,\mu)\). Nonsingularity means
that the \(\mathscr R\)-saturation of every \(\mu\)-null Borel set is
null. Write \(\mathcal I\) for the completed sigma-algebra of invariant
Borel sets and \[
\Pi h=\mathbb E_\mu[h\mid\mathcal I].
\] An allowed Markov kernel \(P\) is \(\mu\)-stationary and satisfies
\(P(y,[y]_{\mathscr R})=1\) almost everywhere. Reversibility will not be
required for the obstruction below.

Choose a Borel invariant map \(J:Y\to B\) into a standard Borel space
such that \(\mathcal I=\sigma(J)\) modulo \(\mu\), and disintegrate \begin{equation}
\mu=\int_B\mu_b\,\beta(db).
\label{bd:d:eq:D.1}
\end{equation} Such a map exists because \(L^2(\mu)\) is separable: select a
countable family of invariant Borel sets that generates the invariant
sigma-algebra modulo null sets. All assertions about the conditional
measures are understood for \(\beta\)-almost every \(b\).

\subsection{Atomic conditional measures and conditional resampling}\label{bd:d:d.1.-atomic-conditional-measures-and-exact-conditional-resampling}

\begin{proposition}[Conditional resampling and smoothness]\label{bd:d:proposition}\label{bd:resampling}
Each conditional measure \(\mu_b\) is either nonatomic or supported on
one countable \(\mathscr R\)-class. Consequently, the following are
equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Almost every \(\mu_b\) is atomic.
\item
  The conditional expectation \(\Pi\) has an allowed Markov-kernel
  version.
\item
  The relation is smooth on an invariant conull Borel set, meaning that
  a Borel map separates its classes there.
\end{enumerate}

These statements do not require hyperfiniteness.
\end{proposition}

\paragraph{Proof.}

Embed $Y$ into a Borel subset of $[0,1]$. The first rational quantile
$s(b)$ with $\mu_b(\{s(b)\})>0$ measurably selects an atom whenever one
exists; every atom occupies a positive interval of quantile levels.
The selection domain $B_{\rm a}$ is Borel.

Put \[
A=\{y:J(y)\in B_{\rm a},\ y\mathscr R s(J(y))\}.
\] This is an invariant Borel set. Its conditional probability
\(\mu_b(A)\) is therefore either zero or one, since every invariant
Borel indicator is measurable with respect to \(J\) modulo \(\mu\). It
is positive for \(b\in B_{\rm a}\), because \(s(b)\) is an atom. Hence
\(\mu_b(A)=1\) there. Since \(\mu_b\) is supported on \(J^{-1}(b)\),
this says \begin{equation}
\mu_b([s(b)]_{\mathscr R})=1.
\label{bd:d:eq:D.2}
\end{equation} The class is countable, so \(\mu_b\) is purely atomic. This also
excludes a mixed atomic and nonatomic conditional measure.

If (1) holds, \(P(y,\cdot)=\mu_{J(y)}\) is allowed by \eqref{bd:d:eq:D.2}, and its
operator is \(\Pi\). It is stationary, reversible, and positive
semidefinite. Conversely, an allowed kernel representing \(\Pi\) must be
a version of the regular conditional distribution given \(J\); support
on a countable class makes it atomic.

If (1) holds, the set \(A\) above is invariant and conull, and \(J\)
separates \(\mathscr R\)-classes on \(A\): two points of \(A\) with the
same value of \(J\) lie in the class of \(s(J)\), while invariance gives
the converse. Thus (3) follows. If (3) holds, disintegration over a
Borel class-separating map gives conditional measures supported on
countable classes. Conditioning further on \(\mathcal I\), or
identifying that map's completed sigma-algebra with \(\mathcal I\),
proves (1).

The proposition also characterizes simultaneous one-step averaging of a
countable determining family of bounded observables. Agreement on such a
family forces the whole transition measure to be the conditional measure
\(\mu_{J(y)}\).

\subsection{The operator-norm dichotomy for hyperfinite relations}\label{bd:d:d.2.-the-operator-norm-dichotomy-for-hyperfinite-relations}

Assume that \(\mathscr R\) is hyperfinite: \begin{equation}
\mathscr R=\bigcup_{n\ge1}\mathscr R_n,
\qquad
\mathscr R_n\subseteq\mathscr R_{n+1},
\label{bd:d:eq:D.3}
\end{equation} where each \(\mathscr R_n\) is Borel and has finite classes.

\begin{theorem}[The relative operator norm dichotomy]\label{bd:d:theorem-4}\label{bd:operator_dichotomy}
If almost every conditional measure in \eqref{bd:d:eq:D.1} is atomic, \(\Pi\) itself
is an allowed stationary reversible positive kernel.

If nonatomic conditional measures occur on a set of positive
\(\beta\)-measure, then every allowed stationary Markov kernel satisfies
\begin{equation}
{\|P-\Pi\|_{L^2(\mu)\to L^2(\mu)}=1.}
\label{bd:d:eq:D.4}
\end{equation}
The obstruction persists after every compact correction:
\begin{equation}\label{bd:essential_norm}
 \|P-\Pi\|_{\rm ess}
 :=\inf_{K\ {\rm compact}}\|P-\Pi-K\|=1.
\end{equation}
There is one sequence of unit vectors $u_n\in\ker\Pi$, independent of
$P$, such that $u_n\rightharpoonup0$ and
$\|(I-P)u_n\|_2\to0$ for every fixed allowed kernel. For reversible
$P$, the point $1$ belongs to the essential spectrum on $\ker\Pi$;
in particular its spectral gap relative to the invariant space is zero.
Every finite product of allowed stationary kernels has both norm and
essential norm distance one from $\Pi$.

Thus \begin{equation}
\begin{aligned}
\inf_{P\ {\rm allowed}}\|P-\Pi\|
&=\inf_{P\ {\rm allowed}}\|P-\Pi\|_{\rm ess}\\
&=
\begin{cases}
0,&\mu_b\text{ is atomic almost surely},\\
1,&\text{nonatomic conditional measures have positive probability}.
\end{cases}
\end{aligned}
\label{bd:d:eq:D.5}
\end{equation} The value zero is attained by \(\Pi\).
\end{theorem}

\paragraph{Proof.}

The atomic assertion follows from the proposition. For the other case
let \(B_{\rm c}\) be the set of parameters with nonatomic conditional
measure, put \(C=J^{-1}(B_{\rm c})\), and assume \(\mu(C)>0\).

We construct indicators constant on each $\mathscr R_n$-class with
conditional probability $1/2$ on the nonatomic part. They become almost
fixed under any stationary kernel because its probability of leaving
$\mathscr R_n$ tends to zero. Their centred forms will witness the norm
lower bound.

A finite Borel equivalence relation has a Borel class-separating map. To
construct one, embed \(Y\) in \([0,1]\), take the least embedded value
in each finite class, and use that value as the class label. Denote such
a label for \(\mathscr R_n\) by \(\phi_n\).

For \(b\in B_{\rm c}\), the law \((\phi_n)_\#\mu_b\) is nonatomic,
because a fibre of \(\phi_n\) is finite. A measurable conditional median
of this law therefore determines a Borel set \(A_n\subseteq C\) which is
invariant under \(\mathscr R_n\) and satisfies \begin{equation}
\mu_b(A_n)=\frac12
\qquad(b\in B_{\rm c}).
\label{bd:d:eq:D.6}
\end{equation} For instance, embed the label space in \([0,1]\), define its
conditional distribution function, and use the first point where it
reaches \(1/2\). Nonatomicity makes the probability of the corresponding
lower set \(1/2\).

Set \[
f_n=1_{A_n}-\frac12 1_C.
\] Then \begin{equation}
\Pi f_n=0,\qquad
\|f_n\|_2^2=\frac{\mu(C)}4.
\label{bd:d:eq:D.7}
\end{equation} Write \(Q(dy,dy')=\mu(dy)P(y,dy')\). Both marginals of \(Q\) are
\(\mu\), and \(Q(\mathscr R)=1\). On \(\mathscr R_n\), the two values of
\(f_n\) agree. On \(\mathscr R\), the invariant term \(1_C\) agrees at
both endpoints, so \(|f_n(y)-f_n(y')|\le1\). Jensen's inequality gives
\begin{equation}
\|(I-P)f_n\|_2^2
\le
\int |f_n(y)-f_n(y')|^2\,dQ
\le Q(\mathscr R\setminus\mathscr R_n)
\longrightarrow0.
\label{bd:d:eq:D.8}
\end{equation} Thus \(\|Pf_n\|_2/\|f_n\|_2\to1\), proving \(\|P-\Pi\|\ge1\).

The same functions converge weakly to zero. Let $\mathcal I_n$ be the
completed sigma-algebra of $\mathscr R_n$-invariant sets. Then
$\mathcal I_n\downarrow\mathcal I$ modulo null sets. Indeed, a
function invariant modulo null sets under every $\mathscr R_n$ has a
representative invariant under their union: unite the countably many
exceptional sets and remove their $\mathscr R$-saturation, which is
null by nonsingularity. Reverse martingale convergence therefore gives,
for every $h\in L^2(\mu)$,
\[
 \langle h,f_n\rangle
 =\langle\mathbb E[h\mid\mathcal I_n]-\Pi h,f_n\rangle
 \longrightarrow0.
\]
Normalize by $u_n=2\mu(C)^{-1/2}f_n$. For every compact operator $K$,
$Ku_n\to0$ in norm, while $(P-\Pi)u_n-u_n\to0$ by
\eqref{bd:d:eq:D.8}. Hence $\|P-\Pi-K\|\geq1$.

For the upper bound, orbit support gives $P\Pi=\Pi$. Testing against
invariant functions and moving them between the two coordinates of $Q$
also gives $\Pi P=\Pi$. Thus $P-\Pi=P(I-\Pi)$ has norm at most one by
stationarity. Taking $K=0$ also proves the upper bound in
\eqref{bd:essential_norm}. For reversible $P$, the normalized weakly
null sequence is a Weyl sequence at $1$ on $\ker\Pi$, proving the
essential-spectrum assertion.

When \(P\) is reversible, the same sets give the explicit Dirichlet
estimate \begin{equation}
\langle f_n,(I-P)f_n\rangle
\le\frac12 Q(\mathscr R\setminus\mathscr R_n)
\longrightarrow0.
\label{bd:d:eq:D.9}
\end{equation} Together with \eqref{bd:d:eq:D.7}, this excludes a positive relative spectral gap.

Finite products remain stationary and orbit-supported, so
\eqref{bd:d:eq:D.4} and \eqref{bd:essential_norm} apply to them,
including every power $P^j$ with $j\ge1$.

\subsubsection{Finite-dimensional corrections and convergence rates}
\label{bd:slow_averaging}

Removing any finite-dimensional space $E$ of observables leaves the
norm-one obstruction. Project $u_n$ off $(I-\Pi)E$ within $\ker\Pi$.
Those projections tend to zero, so normalization gives unit vectors in
$\ker\Pi\cap E^\perp$ that are still almost fixed by $P$. The
compression of $P-\Pi$ to $E^\perp$ therefore has norm one.

If $P$ is positive semidefinite with fixed space $L^2(\mathcal I)$,
its powers converge strongly to $\Pi$ by the spectral theorem. For
every prescribed positive sequence $r_n\to0$, however, there is an
observable $h\in\ker\Pi$ such that
\begin{equation}\label{bd:arbitrarily_slow}
 \sup_n\frac{\|P^nh-\Pi h\|_2}{r_n}=\infty.
\end{equation}
The operators $(P^n-\Pi)/r_n$ have norms $1/r_n$, so the uniform
boundedness principle proves the assertion. The same argument applies
on $\ker\Pi\cap E^\perp$ for any prescribed finite-dimensional $E$,
since the restricted operator norms are still one. Thus
one-step averaging of finitely many observables can coexist with
arbitrarily slow decay along a subsequence for other observables.

\subsection{Application to every compact boundary law}\label{bd:d:d.3.-application-to-every-compact-boundary-law}

Let \(\nu\) be any compact probability on \(\mathbb R^k\), and choose a
countable translation group \(G\) representing its complete overlap
invariant \(\mathcal I_\nu\), as in Section~\ref{bd:v:part-a.-invariant-balance-and-countable-simplex-decomposition}. Form the
quasi-invariant envelope \[
\bar\nu=\sum_{g\in G}w_g(\tau_g)_\#\nu,
\qquad w_g>0,\quad\sum_gw_g=1,
\] and choose a Borel density \(f=d\nu/d\bar\nu\). On \(A=\{f>0\}\), the
measure \(\nu\) is equivalent to \(\bar\nu|_A\). The relation \begin{equation}
z\mathscr R z'
\quad\Longleftrightarrow\quad
z,z'\in A,\quad z'-z\in G
\label{bd:d:eq:D.10}
\end{equation} is therefore countable and nonsingular under \(\nu\). Its invariant
sigma-algebra is \(\mathcal I_\nu\).

Gao and Jackson~\cite{GaoJackson} proved that every Borel action of a
countable abelian group has a hyperfinite orbit relation. Translation by
\(G\) is such an action. Restricting each finite approximating relation
to \(A\) preserves finiteness and exhausts \eqref{bd:d:eq:D.10}, so the preceding
theorem applies.

Disintegrate \(\nu\) over its intrinsic invariant sigma-algebra: \begin{equation}
\nu=\int\nu_b\,\beta(db).
\label{bd:d:eq:D.11}
\end{equation} Atomicity of these conditional laws determines the dichotomy:
conditional resampling averages all observables in one step, while a
positive nonatomic part forces norm distance one for every stationary
orbit kernel. This test depends only on $\mathcal I_\nu$, hence is
unchanged by choosing another countable translation group representing
that invariant.

\subsubsection{Examples}\label{bd:d:examples}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A purely atomic compact law has trivial invariant, and independent
  resampling from $\nu$ gives $\Pi$.
\item
  A compact absolutely continuous law has trivial invariant and is
  nonatomic. Every stationary overlap-orbit kernel has norm distance one,
  although the coordinate vector admits one-step averaging.
\item
  For a law singular to every nonzero translate, the invariant
  sigma-algebra is full. Its conditional measures are point masses and
  \(\Pi=I\).
\item
  If \(\nu=\sigma*\alpha\), where \(\sigma\) is singular to every
  nonzero translate and \(\alpha\) is countably atomic, Section~\ref{bd:v:c.5.-a-countably-atomic-convolution-with-a-translation-rigid-law} identifies the invariant variable \(S\) in \(Z=S+A\).
  Conditional on \(S\), independent resampling of \(A\) gives \(\Pi\).
\end{enumerate}

\subsection{Strong convergence and finite observables}\label{bd:d:d.4.-strong-convergence-and-finite-observables}

For any countable action in Theorem~\ref{bd:orbit_averaging}, choose
bounded $h_j$ dense in $L^2(\mu)$ and a positive reversible orbit kernel
$P_n$ averaging $(h_1,\ldots,h_n)$ to their invariant means.

For any \(h\in L^2(\mu)\) and \(j\le n\), \[
\|(P_n-\Pi)h\|_2
\le2\|h-h_j\|_2.
\] Density proves \(P_n\to\Pi\) strongly. On the nonatomic part of a
hyperfinite relation, every term nevertheless has \(\|P_n-\Pi\|=1\), by
\eqref{bd:d:eq:D.4}. The topology distinction follows from the proved quantitative
obstruction.

\section{A binary construction for conditionally atomless laws}\label{bd:s:part-e.-appendix-conditional-atomless-overlap-with-binary-branching}

Under a hereditary overlap condition, a centred law can be decomposed
repeatedly into an independent centred two-point increment and a smaller
residual. The two branches merge while the lift retains their increment;
binary selections choose components and transverse intervals separate
the blocks. This gives a two-dimensional realization with at most two
successors per state. It prescribes the scalar escaped pair; the original and lifted limits
in the auxiliary coordinate need not coincide.

The overlap hypothesis concerns every pair of positive restrictions,
so it survives subtraction of earlier components. One fixed countable
group allows a displacement to be chosen on positive joint latent mass,
even when the latent parameter ranges over an uncountable space.

\begin{theorem}[Conditional atomless kernels with binary branching]\label{bd:s:theorem-5}\label{bd:binary_atomless}
Let \(\Theta\) be a standard Borel space, let \(\mu\) be a probability
on \(\Theta\), and let \(x:\Theta\to\mathbb R\) be bounded and Borel.
Let \(\theta\mapsto\nu_\theta\) be a probability kernel with a common
compact support and \[
\int u\,\nu_\theta(du)=0
\] for \(\mu\)-almost every \(\theta\).

Suppose \(\nu_\theta\) is atomless almost everywhere, and there is one
countable additive subgroup \(G\subset\mathbb R\) such that, for almost
every \(\theta\) and every pair of Borel sets \(A,B\) of positive
\(\nu_\theta\)-mass, \begin{equation}
\nu_\theta|_A\not\perp\tau_g(\nu_\theta|_B)
\quad\text{for some }g\in G. \label{bd:s:eq:H.1}
\end{equation}

Sample \(\theta\sim\mu\), then \(U\sim\nu_\theta\), and set \begin{equation}
X=x(\theta),\qquad Z=x(\theta)+U. \label{bd:s:eq:H.2}
\end{equation} This joint law has a physical finite-energy realization in two
horizontal coordinates, with finite rows, positive masses, nonoverlap,
positive contact clearance, and the standard normalization \[
\sum_vm_v=1,\qquad \sum_v|v|m_v=1,\qquad W_o=2,\qquad E=1.
\] After common affine normalization, the gross energy is bounded by
\(13/128\) and binary branching is available.

The latent variable \(\theta\) need not be selected in finite time. It
remains part of the conditional future law. The construction reveals
successively finer bits of \(x(\theta)\), which is the original boundary
to be prescribed.

A diagonal component \(\nu_\theta=\delta_0\) may be included, by
separating its joint mass before applying the atomless construction.
\end{theorem}

\subsection{Measurable overlap of kernels}\label{bd:s:e.1.-measurable-overlap-of-kernels}

For finite kernels \(\alpha_\theta,\beta_\theta\) on a fixed compact
interval, their greatest common submeasure
\(\alpha_\theta\wedge\beta_\theta\) is a measurable kernel.

One direct construction uses
\(\sigma_\theta=\alpha_\theta+\beta_\theta\) and nested finite dyadic
partitions \(\mathcal P_k\). On the cell \(I_k(u)\) containing \(u\),
set \[
f_k(\theta,u)=
\frac{\alpha_\theta(I_k(u))}{\sigma_\theta(I_k(u))}
\] with value zero when the denominator is zero. Each \(f_k\) is jointly
measurable. For every fixed \(\theta\), martingale convergence under
\(\sigma_\theta\) identifies its almost-sure limit with
\(d\alpha_\theta/d\sigma_\theta\). Taking a jointly measurable limsup
version \(f\) gives \[
(\alpha_\theta\wedge\beta_\theta)(du)
=\min\{f(\theta,u),1-f(\theta,u)\}\,\sigma_\theta(du).
\] The values outside a \(\sigma_\theta\)-full set are irrelevant. Thus
all overlap masses and restricted moments used below are measurable
functions of \(\theta\).

This applies also to translated and restricted kernels. Positive common
mass is equivalent to failure of mutual singularity.

\subsection{Heredity}\label{bd:s:e.2.-heredity}

Property \eqref{bd:s:eq:H.1} passes to every nonzero submeasure
\(\lambda_\theta\le\nu_\theta\), and to translations and positive
rescalings.

Write $f=d\lambda_\theta/d\nu_\theta$. Restrict positive
$\lambda_\theta$-mass sets further to where $f$ has positive lower
bounds. Multiply the overlap from \eqref{bd:s:eq:H.1} by the smaller bound
to obtain overlap for $\lambda_\theta$. Common translations commute with
relative translations, so $G$ still works after recentering. Atomlessness
and the condition also survive positive multiplication of the measure.

\subsection{One conditionally centred component}\label{bd:s:e.3.-one-exact-conditionally-centred-component}

Overlap a negative piece with a translated positive piece, restrict to a
short interval, and reweight about a common mean $c$. Recentering this
small law leaves one fixed two-point increment for all selected fibres.

The argument applies to finite kernels with variable total mass. Suppose
\(F(d\theta,du)=\mu(d\theta)\lambda_\theta(du)\) is a nonzero finite
joint measure, where every nonzero \(\lambda_\theta\) is atomless,
centred, supported in a common compact interval, and satisfies \eqref{bd:s:eq:H.1}.

Fix \(\varepsilon>0\). For each nonzero fibre, the negative and positive
half-lines have positive mass. By \eqref{bd:s:eq:H.1}, their restrictions overlap
after one translation. Its displacement may be taken as \(-d\) with
\(d>0\) and \(d\in G\).

Because \(G\) is countable, some fixed \(d>0\) gives positive integrated
mass for \begin{equation}
\rho_\theta
=
\bigl(\lambda_\theta|_{(-\infty,0)}\bigr)
\wedge
\tau_{-d}\bigl(\lambda_\theta|_{(0,\infty)}\bigr).
\label{bd:s:eq:H.3}
\end{equation} This kernel is supported on \((-d,0)\). Cover that interval by a
countable family of fixed rational intervals of length at most
\(\varepsilon\). One interval \(J\) leaves a restriction
\(\rho_\theta|_J\) with positive integrated mass.

For every nonzero atomless restriction to \(J\), some rational
\(c\in J\) has positive mass on both sides. Countability gives one
fixed \(c\) for which this holds on a set of positive \(\mu\)-mass.

Write \[
a(\theta)=\int_{u<c}(c-u)\,\rho_\theta|_J(du),\qquad
b(\theta)=\int_{u>c}(u-c)\,\rho_\theta|_J(du).
\] When both values are positive, define \begin{equation}
\widetilde\rho_\theta
=
\frac{b(\theta)}{a(\theta)+b(\theta)}
\,\rho_\theta|_{J\cap(-\infty,c)}
+
\frac{a(\theta)}{a(\theta)+b(\theta)}
\,\rho_\theta|_{J\cap(c,\infty)}.
\label{bd:s:eq:H.4}
\end{equation} Otherwise set \(\widetilde\rho_\theta=0\). This is a measurable
nonzero joint subkernel with mean \(c\) in every nonzero fibre.

Let \[
q=\frac{c+d}{d},\qquad
\alpha=q\delta_c+(1-q)\delta_{c+d},\qquad
\Lambda_\theta=\tau_{-c}\widetilde\rho_\theta.
\] Since \(-d<c<0\), one has \(0<q<1\), and \(\alpha\) is centred. The
kernel \(\Lambda_\theta\) is centred, atomless, and supported in
\([-\varepsilon,\varepsilon]\).

Set \[
\eta_\theta=q\widetilde\rho_\theta+(1-q)\tau_d\widetilde\rho_\theta.
\] Both translated submeasures are below \(\lambda_\theta\) by \eqref{bd:s:eq:H.3}, so
their convex combination is also below it. Moreover \[
\eta_\theta=\alpha*\Lambda_\theta
\] and $\eta_\theta$ is centred. The fixed factor $\alpha$ is independent
of $(\theta,\text{residual})$ after normalization. This independence
permits its branches to merge into a common physical future.

\subsection{Exhaustion and iteration}\label{bd:s:e.4.-exhaustion-and-iteration}

For a current finite joint kernel \(F\), let \(M_\varepsilon(F)\) be the
supremum of the total masses of components allowed by Section~\ref{bd:s:e.3.-one-exact-conditionally-centred-component}. At
each step remove a component with mass at least half this supremum.

Decreasing residuals stay conditionally centred, with first moments
converging by compact domination. A nonzero limit would inherit
atomlessness and \eqref{bd:s:eq:H.1}, hence contain an admissible component
of fixed positive mass. That component lies below every earlier
residual, forcing infinitely many removals of at least half its mass.
Thus the residual vanishes and \begin{equation}
F=\sum_{k\ge1}\alpha_k*_{u}\Lambda_k. \label{bd:s:eq:H.5}
\end{equation} Here convolution is only in the residual coordinate, each
\(\alpha_k\) is one fixed centred two-point probability, and each
\(\Lambda_k\) is conditionally centred with residual support at most
\(\varepsilon\).

Iterate \eqref{bd:s:eq:H.5} with residual scales \(\varepsilon_j\downarrow0\). Before
the \(j\)th stage, reveal one additional binary partition bit of the
bounded target \(x(\theta)\). Restriction by a condition on \(\theta\)
preserves centring and the overlap hypothesis. The residual kernels
after selection are positive rescalings of translated submeasures of
previous kernels, so the same hereditary property holds at every stage.

A countable component selection is implemented by a binary sequence. It
terminates almost surely because \eqref{bd:s:eq:H.5} exhausts the measure. After
selection, choose the two-point increment, merge the two physical
branches, and continue with \(\Lambda_k\). Independence of the selected
increment from the latent future is the property required at the
merge.

This gives consistent path laws with the prescribed latent sample and
target residual. Write $A_j$ for the increment sampled from the selected
two-point law at stage $j$. Then \[
U=A_1+\cdots+A_j+U_j,\qquad |U_j|\le\varepsilon_j.
\] The latent variable \(\theta\) is retained in this coupling of the
path with its future; it is not required to be a physical state label.

At a coarse selection state let \(a_v\) be the conditional mean of
\(x(\theta)\). Conditional centring makes the canonical lifted scalar
equal to \(a_v\) plus the increments retained by previous merges. A
selected increment moves the original scalar to \(a_v+A_j\) for one
side row, followed by a merge back to \(a_v\).

Successively revealed bits give \(a_v\to x(\theta)\), and the side
excursions have size tending to zero. The original scalar therefore
converges to \(X\). The canonical scalar is the conditional mean of the
prescribed bounded target \(Z\) along the full path history, and the
residual identity gives its limit \(Z\).

\subsection{Physical placement}\label{bd:s:e.5.-physical-placement}

Transverse intervals separate the physical states. A binary selection
partitions its interval in proportion to the selection probabilities and
places contacts at child midpoints. A two-point split uses the same
subdivision and merges back at the parent midpoint. Weighted child
midpoints equal the parent midpoint, so these transitions satisfy the
centred routing identities. After each completed generation, halve the
interval concentrically.

All scalar selection centres are means of the prescribed \(X\), and all
side displacements are within the current residual support. After a
common affine normalization with \(|X|,|Z|\le1/24\), they lie in
\([-1/8,1/8]\). A block with scalar centre \(a_v\) and transverse
interval \(I_v\) receives the rectangle \[
[a_v-3/8,a_v+3/8]\times I_v.
\] The weighted incoming and outgoing contact means equal its geometric
centre. Same-row interval interiors are disjoint, every used contact is
interior to both footprints, and the scalar margin is at least \(1/8\).

Start with transverse half-length \(1/16\). The original transverse
coordinate stays in that interval, while the total retained transverse
translation is bounded by the geometric sum of the halved generation
intervals. The canonical transverse coordinate is bounded by \(3/16\).
The canonical scalar is bounded by the prescribed target bound, hence
also by \(1/8\).

For skeleton occupancy \(p_v\) at physical row \(n\), use \[
W_v=(1+2^{-n})p_v,\qquad
m_v=2^{-n-1}p_v,\qquad
f_{vu}=(1+2^{-n-1})p_vK(v,u).
\] These weights preserve both moment equations, give the standard
normalization, and restore the skeleton after conditioning on escape.
They are the centred routing construction of
Lemma~\ref{prob:centred-routing-masses}; the preceding midpoint identities
verify its hypotheses here.
The bounded full canonical martingale gives gross energy at most
\(13/128\).

Every vertex has at most two outgoing successors, so all rows are
finite. This proves the theorem.

\subsection{Scope of the extension}\label{bd:s:scope-of-the-extension}

Countability is used to select one displacement on positive joint latent
mass. Atomlessness is used to rebalance a positive overlap to one common
rational cut \(c\). The hereditary condition keeps both operations
available after arbitrary residual subtraction.

It therefore applies to measurable families of atomless components with
\eqref{bd:s:eq:H.1} and prescribed means $x(\theta)$, including uncountable
families whose latent component remains unrevealed at every finite row.

\subsection{A singular continuous example with dependent digits}
\label{bd:markov_cantor}

Let $(\xi_n)$ be a binary Markov chain whose initial probabilities are
positive and whose fixed transition matrix $Q$ has four strictly positive
entries. The law of
\[
 Y=\sum_{n\geq1}2\xi_n3^{-n}
\]
is singular continuous and satisfies the hereditary overlap condition,
hence admits complete contraction with binary branching. Its digits may
be dependent.

The ternary coding by the digits zero and two is injective. Replacing a
prefix $(u_1,\ldots,u_n)$ by $(v_1,\ldots,v_n)$ translates its coded
value by
\[
 d=\sum_{j=1}^n2(v_j-u_j)3^{-j}.
\]
The two prefix probabilities are positive. The conditional tail laws
differ only in the first transition from the last prefix state; the
ratios of these two transition probabilities are positive and finite.
Every prefix replacement is therefore nonsingular on its cylinder.

The tail sigma-algebra is trivial by the positive-transition argument
in the proof of Proposition~\ref{bd:markov_indecomposable}. That argument
uses only strict positivity of $Q$ and therefore also applies when its
two rows coincide.

The saturation of a positive-measure set under all finite-prefix
replacements is a countable measurable union and is invariant under
altering every finite prefix. It is a tail event, hence has full measure.
Any second positive-measure set meets one of those replacements in
positive measure. Nonsingularity gives a nonzero common submeasure
between the corresponding translated restrictions. The displacement
belongs to the fixed countable group generated by the prefix shifts.
Thus the hereditary overlap hypothesis of
Theorem~\ref{bd:binary_atomless} holds; centring and scaling preserve it.

Finally, the largest entry of $Q$ is less than one. The probability of
each infinite digit sequence is therefore zero. The support is the
middle-thirds Cantor set, which has Lebesgue measure zero, proving the
asserted singular continuous type.

\subsection{Countably atomic laws and scalar occupation energy}
\label{bd:atomic_occupation}
A compact countably atomic scalar law also has a binary realization with
one nonzero scalar row on each escaped route. Centre the law, set aside
its atom at zero, and write its negative atoms as $a_i<0$ with masses
$u_i$ and its positive atoms as $b_j>0$ with masses $v_j$. Then
\[
 T=\sum_i(-a_i)u_i=\sum_jb_jv_j.
\]
If $T=0$, the law is $\delta_0$. Otherwise put
\[
 t_{ij}=\frac{(-a_i)u_i\,b_jv_j}{T},\qquad
 \eta_{ij}=\frac{t_{ij}}{-a_i}\delta_{a_i}
              +\frac{t_{ij}}{b_j}\delta_{b_j}.
\]
The product coupling $t_{ij}$ matches negative and positive first-moment
masses. Dividing by endpoint distances gives centred $\eta_{ij}$ whose
sum recovers the law away from zero. Select the normalized component by successive binary decisions,
all at scalar position zero. Execute its centred two-point split,
merge immediately to scalar position zero, and continue through a unary
tail. The transverse interval placement above gives nonoverlap,
positive clearance, finite energy and the standard mass normalization.
The lifted scalar retains the chosen atom, so its boundary law is the
prescribed one.

For an absolutely continuous compact law, the hereditary overlap
condition in Theorem~\ref{bd:binary_atomless} holds with $G=\mathbb Q$.
Indeed, for any two positive restrictions, Fubini gives a translation
with positive common mass. The overlap mass is continuous in displacement,
because translations are continuous in $L^1$ and the minimum operation is
Lipschitz in its two density arguments. It remains positive on an open
interval, which contains a rational displacement. Thus the binary
construction applies to every such law.

\begin{proposition}[Scalar occupation energy]\label{bd:occupation_energy}
Every centred compact atomless law satisfying the fixed countable-group
overlap hypothesis of Theorem~\ref{bd:binary_atomless}, and every centred
compact countably atomic law $\nu$, has a physical full-contraction
realization with
\[
 \mathbb E\!\left[\sum_{n\geq0}X_n^2\,\middle|\,\mathrm{escape}\right]
 =\operatorname{Var}(\nu).
\]
Here $X_n$ is the scalar original position along the escaped route. The
atomless class includes all compact absolutely continuous laws and the
Markov Cantor laws of Section~\ref{bd:markov_cantor} after centring.
\end{proposition}
\begin{proof}
Specialize the atomless construction to original boundary zero.
Selection and merge rows stay at scalar position zero; each centred
increment $A_j$ occupies one side row. The bounded canonical martingale
has terminal law $\nu$, so orthogonality and monotone convergence give
$\mathbb E\sum_jA_j^2=\operatorname{Var}(\nu)$. Selection durations add
only zero terms. In the atomic construction a single increment has law
$\nu$, giving the same identity.
\end{proof}

\section{A second geometric construction with a fixed row cost}
\label{bd:two_auxiliary_chapter}

Two auxiliary coordinates permit disjoint angular sectors to approach
zero at a prescribed rate. Each abstract refinement then uses two
physical rows, independently of sector widths. Angular sectors separate
latent cells, and target cubes separate their grid vertices. The main
step is to fit a rectangle around the centre required by torque balance
while keeping it inside its cell's sector.

\begin{theorem}[Two auxiliary coordinates and two rows per refinement]
\label{bd:two_auxiliary}
Every compactly bounded countable mixture of translated-simplex kernels
\[
 X=A+\sum_{i=0}^rP_iv_i,\qquad Z=A+v_B,
 \qquad \mathbb P(B=i\mid A,P)=P_i,
\]
where $v_0=0,v_1,\ldots,v_r\in\mathbb R^k$ are affinely independent and
$r\leq k$, has a physical realization in $k+2$ horizontal coordinates
with full escaped boundary pair
\[
 (\mathbf X_\infty,\mathbf Z_\infty)=((X,0,0),(Z,0,0)).
\]
The footprints are products of axis-aligned target boxes and rectangles
in the auxiliary plane. The auxiliary rectangles may rotate. Every mass
centre is the geometric centre of its footprint, masses are positive,
rows are finite, footprints in one row have disjoint interiors, and every
used contact has positive clearance.

Each finite abstract refinement, including a selector step, uses two physical rows. After a common affine normalization of all target
endpoints into $[-1/8,1/8]^k$, all footprints lie in the unit box and
\[
 \sum_vm_v=\sum_v|v|m_v=1,\qquad
 W_o=2,\qquad E=1,\qquad D\leq\frac{4k+1}{128}.
\]
The auxiliary merge energy is zero.
\end{theorem}

\subsection{The finite-state transitions}

Keep the transition system of
Section~\ref{bd:v:b.1.-the-target-finite-state-construction}. A state is
$s=(C,y)$, where $C$ is a latent cell and $y$ a grid vertex. Its occupancy
is $p_n(s)$, its conditional latent mean is $a_s$, and a transition to
$t=(D,z)$ has flow $J(s,t)$ and probability $K(s,t)=J(s,t)/p_n(s)$.
The relevant identities are
\begin{equation}
 \sum_tK(s,t)a_t=a_s,
 \qquad
 \sum_s\frac{J(s,t)}{p_{n+1}(t)}y=z.
 \label{bd:two_aux_moments}
\end{equation}
The target incoming point is $x_s=a_s+y$, and the target contact on
$s\to t$ is $a_t+y$. A canonical target prefix is $a_s+v_B$.

Choose the latent cells to have $A$-diameter at most $\varepsilon_n$ in
the maximum norm, with
\[
 0<\varepsilon_n\leq\min\{\delta_n/100,1/100\},
 \qquad \varepsilon_n\longrightarrow0,
\]
where $\delta_n$ is the minimum distance between distinct grid vertices.
For a zero-dimensional simplex the grid has one vertex and the
$\delta_n$ condition is omitted. A finite initial selector handles an
arbitrary compact range of $A$.

\subsection{Angular sectors}

Finitely many disjoint subsectors of arbitrarily small width can all
extend towards the origin, so sector widths impose no radial waiting
time.

Assign each current latent cell $C$ an open angle interval
\[
 I_C=(\theta_C-\beta_C,\theta_C+\beta_C),
 \qquad 0<\beta_C\leq1/32.
\]
The closures of intervals for distinct current cells are disjoint. Place
the closures of the finitely many child intervals strictly inside
\begin{equation}
 (\theta_C-\beta_C/8,\theta_C+\beta_C/8).
 \label{bd:two_aux_angles}
\end{equation}
The same rule applies when a selector branches. Within cell $C$, give
each active grid state a distinct angle $\theta_s$ satisfying
\[
 |\theta_s-\theta_C|<\beta_C/100.
\]
These angles provide spatial separation. They carry no prescribed
barycentric condition.

Logical stage $N$ occupies the vertical row $\ell=2N$. Put
\begin{equation}
 \begin{gathered}
 R_\ell=1+2^{-\ell},\qquad
 \alpha_\ell=2^{-\ell-1},\\
 r_N=\kappa2^{-10N},\quad 0<\kappa\leq1/128,
 \qquad q_s=r_N(\cos\theta_s,\sin\theta_s).
 \end{gathered}
 \label{bd:two_aux_radii}
\end{equation}
The auxiliary contact into child $t$ is $q_t$, and its following unary
contact is also $q_t$. Therefore the live canonical auxiliary coordinate
equals the incoming auxiliary coordinate. Their common escaped limit is
zero.

The vertical block's auxiliary geometric centre must be
\begin{equation}
 T_s=\frac{R_\ell q_s-R_{\ell+1}\sum_tK(s,t)q_t}{\alpha_\ell}.
 \label{bd:two_aux_centre}
\end{equation}
We next construct a rectangle with this centre which contains all of
the incoming and outgoing contacts in its interior, while remaining
inside the angular sector of $C$.

\subsection{The rectangle estimate}

The centre $T_s$ is far beyond the contacts. Its rectangle reaches back
to radius $r'/2$, where fitting inside the sector requires width of
order $\beta r'$. The moment equation gives this transverse bound even
for the incoming contact at the larger radius $r$.

Write $r=r_N$, $r'=r_{N+1}$, $\beta=\beta_C$, and
$e=T_s/\|T_s\|$. Choose a perpendicular unit vector $e^\perp$.
Since $r'/r=2^{-10}$ and $R_{\ell+1}/R_\ell<1$, the angle restrictions
imply
\begin{equation}
 |\arg T_s-\theta_s|<0.001\beta,
 \qquad |\arg T_s-\theta_C|<0.011\beta.
 \label{bd:two_aux_tilt}
\end{equation}
Indeed, in coordinates parallel and perpendicular to $q_s$, the numerator
of \eqref{bd:two_aux_centre} has perpendicular absolute value at most
$R_{\ell+1}r'\sin(0.135\beta)$ and parallel component at least
$R_\ell r-R_{\ell+1}r'$. Their ratio is below $0.000133\beta$.

Each child direction differs from $e$ by less than $0.136\beta$, so
\begin{equation}
 q_t\cdot e>0.99r',\qquad
 |q_t\cdot e^\perp|<0.14\beta r'.
 \label{bd:two_aux_child_bounds}
\end{equation}
Taking the component of the moment equation perpendicular to $T_s$ gives
\begin{equation}
 q_s\cdot e^\perp
 =\frac{R_{\ell+1}}{R_\ell}
   \sum_tK(s,t)q_t\cdot e^\perp.
 \label{bd:two_aux_incoming_bound}
\end{equation}
Thus the incoming point satisfies the same transverse bound, although
its axial coordinate exceeds $0.99r$.

The zero transverse component of $T_s$ is decisive: it bounds the
incoming transverse coordinate by the child scale $\beta r'$, whereas
the angle bound alone gives only the parent scale $\beta r$.

Take the rectangle centred at $T_s$, oriented along $e$, with axial
half-length and transverse half-width
\begin{equation}
 L_s=\|T_s\|-r'/2,
 \qquad w_s=\beta r'/4.
 \label{bd:two_aux_rectangle}
\end{equation}
Its axial interval is $[r'/2,2\|T_s\|-r'/2]$. Since
\[
 \|T_s\|\geq
 \frac{R_\ell r-R_{\ell+1}r'}{\alpha_\ell}
 =r+\frac{R_{\ell+1}}{\alpha_\ell}(r-r')>r,
\]
both incoming and outgoing contacts lie strictly between its axial
faces. Equations \eqref{bd:two_aux_child_bounds} and
\eqref{bd:two_aux_incoming_bound} place them strictly between its
transverse faces as well.

Every point in the rectangle makes angle at most
\[
 \arctan\frac{w_s}{r'/2}\leq\beta/2
\]
with $e$. Together with \eqref{bd:two_aux_tilt}, this places the entire
rectangle strictly inside the sector $I_C$. Rectangles belonging to
distinct latent cells are therefore disjoint. The rectangle is centrally
symmetric about its prescribed mass centre.

\subsection{Blocks, contacts, and nonoverlap}

For state $s=(C,y)$ in vertical row $\ell=2N$, take the product of the
target cube of half-side $2\varepsilon_n$ centred at $x_s$ and the
auxiliary rectangle just constructed. Its geometric centre is
$(x_s,T_s)$, its load is $R_\ell p_n(s)$, and its mass is
$\alpha_\ell p_n(s)$. Send force $R_{\ell+1}J(s,t)$ at
\begin{equation}
 (a_t+y,q_t).
 \label{bd:two_aux_contact}
\end{equation}
The target moments follow from \eqref{bd:two_aux_moments}, the auxiliary
moments follow from \eqref{bd:two_aux_centre}, and the force sum follows
from $R_\ell=\alpha_\ell+R_{\ell+1}$.

In horizontal row $\ell+1$, use one block for each child $t$, with
incoming point and geometric centre $(x_t,q_t)$. Its target cube has
side $3/4$, and its auxiliary square is centred at $q_t$ and chosen small
enough to have disjoint closure from the other auxiliary squares in that
row. Its load and mass are $R_{\ell+1}p_{n+1}(t)$ and
$\alpha_{\ell+1}p_{n+1}(t)$. Its unary outgoing contact is $(x_t,q_t)$.
The reverse barycentre in \eqref{bd:two_aux_moments} balances its incoming
target moment, while every incoming auxiliary point is $q_t$.

The target contact is within $\varepsilon_n$ of its parent target centre
in every coordinate, so its clearance in the parent cube is at least
$\varepsilon_n$. For two states in one cell,
\[
 \|x_{(C,y)}-x_{(C,y')}\|_\infty
 \geq\delta_n-\varepsilon_n>4\varepsilon_n.
\]
Their target cubes are disjoint. States in different cells have disjoint
auxiliary sectors. The horizontal blocks have disjoint auxiliary squares.
This proves rowwise nonoverlap.

Each target centre and contact is a convex combination of target
endpoints, hence lies in $[-1/8,1/8]^k$. The horizontal target cubes fit
in the unit box and give contact clearance at least $1/8$. The vertical
target cubes fit there too. Moreover,
\begin{equation}
 \|T_s\|\leq\frac{2(r_N+r_{N+1})}{\alpha_{2N}}
 <5\kappa2^{-8N}\leq5/128<1/16.
 \label{bd:two_aux_centre_bound}
\end{equation}
Every corner of the auxiliary rectangle has norm at most
$2\|T_s\|+w_s<1/8$. All footprints therefore fit in the prescribed unit
box, and the small horizontal auxiliary squares can be chosen to retain
positive contact clearance.

\subsection{Selectors and countable mixtures}

A selector's target incoming point is the conditional mean of $X$. Its
outgoing points are the conditional means of the selected components.
Their weighted mean is the incoming point. Give the vertical selector a
target cube of side $3/4$ and the same auxiliary rectangle as before, and
place its children in disjoint central subsectors. This realizes the
finite initial partition of $A$ into small cells. On entering a simplex
component, one further selector chooses the initial vertex $v_B$.

For countably many components, a binary selector chooses the first
component or the remainder, then repeats within the remainder. Every
positive-weight component starts at finite depth, and only finitely many
components have started at each finite row. Their sectors are disjoint.
The event of continuing through the selector forever has probability
zero. Every radius uses the global stage $N$, so all preceding estimates
remain valid at every component's starting time.

Row occupancies sum to one and the mass-to-load ratio is
$\alpha_\ell/R_\ell$, giving the standard material and load normalization.
Escape has probability $1/R_\ell$ from each row-$\ell$ state, so its
conditional law recovers the prescribed finite-state transitions.

\subsection{Boundary values and energy}

Within a component, the target canonical prefix is $a_s+v_B$, and during
selection it is a conditional target mean. It remains in
$[-1/8,1/8]^k$. Target mass centres equal target incoming points, so
target absorption increments vanish. The live auxiliary canonical
position is $q_s$. At absorption in a vertical block it becomes $T_s$,
and at absorption in a horizontal block it stays at $q_s$.
Equation~\eqref{bd:two_aux_centre_bound} bounds the stopped auxiliary
norm by $1/16$. Hence the full stopped canonical martingale is bounded,
and
\[
 D=2\bigl(\mathbb E\|\mathbf Z_\infty\|^2-\|\mathbf Z_0\|^2\bigr)
 \leq2\left(\frac{k}{64}+\frac1{256}\right)
 =\frac{4k+1}{128}.
\]
On escape, $q_s\to0$, $a_s\to A$, and the grid vertex tends to
$\sum_iP_iv_i$. This proves the full asserted boundary law.

All auxiliary contacts into a child equal its auxiliary incoming
resultant. Thus every auxiliary merge energy is zero, including at
selector stages. Delaying the construction and reducing $\kappa$ gives
the same simultaneous sharp energy approximation as
Section~\ref{bd:v:b.6.-sharp-energy-infima}, while preserving the fixed cost of two
physical rows for each refinement after the initial delay.

\end{document}